\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm,marginparwidth=18mm,marginparsep=3mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array,enumitem,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,backgrounds,decorations.pathreplacing}
\usepackage[dvipsnames]{xcolor}
\usepackage{etoolbox}
\usepackage{url}
\usepackage{xr-hyper}
\usepackage[hidelinks]{hyperref}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf1}
\newcommand{\e}{\mathrm e}
\newcommand{\Liou}{\lambda_{\mathrm L}}
\newcommand{\ds}{\mathrm d}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\lc}{lc}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\osc}{osc}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}\z@{.6\baselineskip plus .2\baselineskip}{-.6em}{\normalfont\bfseries}}
\makeatother
\allowdisplaybreaks
\setlist{itemsep=2pt,topsep=5pt,parsep=1pt,leftmargin=*}
\hypersetup{pdfauthor={Stefan Ringer},
 pdftitle={Gelfond's problem for polynomials and Sarnak's conjecture for morphic sequences}}

\newcommand{\formalizationlabel}{app:formalization}
\author{Stefan Ringer}
\thanks{This paper was prepared with substantial assistance from the AI systems Claude Fable 5.2 (Anthropic), GPT 6.2 Astra (OpenAI) and Gemini 4 Neon (Google DeepMind), which drafted most of the text and proofs and the Lean formalization under the author's direction. The author takes full responsibility for the content. The proofs are accompanied by a Lean formalization; see Appendix~\ref{\formalizationlabel}.\nopunct}

\title[Gelfond's problem and Sarnak's conjecture]{Gelfond's problem for polynomials and\\ Sarnak's conjecture for morphic sequences}
\date{December 2026}
\begin{document}
\begin{abstract}
We study digit sums along polynomials, the orthogonality of morphic
sequences to multiplicative functions, and the spectra of primitive
substitutions. For distinct integer bases $q_1,\ldots,q_r$ and moduli
$m_i$ coprime to $q_i-1$, we prove with a power saving that the residues
$s_{q_i}(\lfloor F(n+j)\rfloor)\bmod m_i$ are jointly equidistributed, over
the integers $n$ and over the primes. Here $F$ is any real polynomial of
degree at least two with positive leading coefficient, or
$F(x)=\lambda x^c$ with $\lambda>0$ and nonintegral $c>1$. With a
one-position version for rational affine $F$, this answers the three
questions of Gelfond from 1968 for these moduli.
The same method yields residue laws, local limit theorems and prime number
theorems for Zeckendorf, multinacci, Ostrowski and Pisot expansions. It also
proves two conjectures of Drmota and Rivat on automatic sequences along
polynomials and a conjecture of Adamczewski, Drmota and M\"ullner on their
densities along $\lfloor n^c\rfloor$.
We then prove that every morphic sequence is orthogonal to every bounded
multiplicative function with mean value zero on all arithmetic
progressions. For the M\"obius and Liouville functions we deduce from
two-point correlations alone strong M\"obius orthogonality on moving orbits,
and in particular Sarnak's conjecture for the orbit closure of every morphic
sequence.
Finally, every primitive substitution on two letters has purely singular
spectrum, which answers a question of Solomyak. For these substitutions and
for irreducible Pisot substitutions we give power-saving moment and
exponential-sum bounds.
\end{abstract}
\maketitle

\tableofcontents
\section{Introduction}\label{sec:introduction}

This paper concerns sequences that are generated by finite rules: digit
sums and automatic sequences, their analogues in nonintegral bases, and
fixed points of substitutions. We ask three questions about them. How are
they distributed along polynomials and along the primes? Do they correlate
with the M\"obius function? What is the spectrum of the dynamical systems
they generate? The answers are Theorems~\ref{master:B}
to~\ref{master:E}. Theorem~\ref{master:A} collects the arithmetic estimates
that the proofs share; Table~\ref{tab:main-results} gives an overview.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.25\linewidth}p{.23\linewidth}p{.34\linewidth}l@{}}
\toprule
Sequence & Sampled at & Result & Theorem\\
\midrule
digit sums in several integer bases &
polynomials of degree $\ge2$, $\lfloor\lambda n^c\rfloor$; $n$ integer or prime &
joint laws of words modulo $m_i$, power saving & \ref{master:B}\\
automatic sequences & all polynomials &
orthogonality to $\mu$, $\Liou$ and aperiodic $u$; prime means &
\ref{thm:automatic-orbit}--\ref{b:aperiodic-orbit}\\
Zeckendorf, Ostrowski and Pisot expansions & all polynomials; $n$ integer or prime &
residue and local limit laws, orthogonality, prime means & \ref{master:C}\\
morphic sequences & $Dn$ &
orthogonality to aperiodic $u$; moving points for $\mu$, $\Liou$ & \ref{master:D}\\
substitutions, two letters or irreducible Pisot & exponential sums &
singular spectrum, power saving outside a small set & \ref{master:E}\\
\bottomrule
\end{tabular}
\caption{The main results.}
\label{tab:main-results}
\end{table}

For a sequence $a$ over a compact alphabet, $X_a$ denotes its orbit closure
under the left shift $T$. We write $\mu$ for the M\"obius function, $\Liou$
for the Liouville function and $\Lambda$ for the von Mangoldt function.

\subsection{Digit sums along polynomials}\label{intro:digits}

Let $s_q(n)$ be the sum of the base-$q$ digits of $n$. At the end of his
1968 paper \cite{gelfond1968}, Gelfond posed three problems: the joint
distribution of digit sums in two bases, the distribution of $s_q(p)$ over
the primes $p$, and the distribution of $s_q(P(n))$ for a polynomial $P$, in
each case modulo fixed integers. Theorem~\ref{master:B} treats these
questions together. Let $q_1,\ldots,q_r$ be distinct bases and let
$(m_i,q_i-1)=1$ for each $i$. Let $F$ be a real polynomial of degree at
least two with positive leading coefficient, or $F(x)=\lambda x^c$ with
$\lambda>0$ and nonintegral $c>1$. Then for all residues $a_{i,j}$,
\begin{equation}\label{eq:intro-word-law}
 \#\{n\le N:s_{q_i}(\lfloor F(n+j)\rfloor)\equiv a_{i,j}\pmod {m_i}
     \ (1\le i\le r,\ 0\le j<\ell)\}
     =N\prod_{i=1}^r m_i^{-\ell}+O(N^{1-\eta})
\end{equation}
with some $\eta>0$. The same holds for primes, with main term
$\pi(N)\prod_i m_i^{-\ell}$ and error $O(N^{1-\eta}/\log N)$. The bases may
share prime factors, and they may be powers of one another. For
$F(x)=\alpha x+\beta$ with rational $\alpha>0$ the theorem holds with
one position, $\ell=1$; this contains $F(n)=n$, the case of the first two
problems of Gelfond.

For example, the sequence
\[
 \bigl(s_2(n^3)\bmod2,\ s_3(n^3)\bmod5,\ s_4(n^3)\bmod2\bigr)
\]
is normal: every word of length $\ell$ has frequency $20^{-\ell}$, also when
$n$ runs through the primes. The same is true with $\lfloor
n^{\sqrt5}\rfloor$ in place of $n^3$.

The condition $(m,q-1)=1$ is necessary for normality, because
$s_q(n)\equiv n\pmod{q-1}$. For $d=(m,q-1)>1$ we show that the residues of
$s_q$ modulo $m$ are governed by the residues of the argument modulo $d$
and are uniform otherwise (Theorem~\ref{b:thm-all-moduli}).
Section~\ref{sec:integer} also contains moduli growing with $N$ and a local
limit theorem for the exact value of $s_q(P(n))$.

\subsection{Automatic sequences at polynomial times}

An automatic sequence $a$ is the output of a finite automaton reading the
base-$q$ digits of $n$. Sampling its orbit at time $P(n)$ reads the letters
$a(P(n)),a(P(n)+1),\ldots$, whereas \eqref{eq:intro-word-law} concerns
$F(n),F(n+1),\ldots$. Theorem~\ref{thm:automatic-orbit} states that
\[
 \sup_{x\in X_a}\ \sup_{I\subseteq[1,N]}
 \left|\sum_{n\in I}\mu(n)f(T^{P(n)}x)\right|=o(N)
\]
for every continuous $f$ and every polynomial $P$ mapping the positive
integers to the nonnegative integers. Here $a$ may be a tuple of automatic
sequences in arbitrary bases. Theorem~\ref{thm:automatic-prime} gives the
corresponding prime number theorem for primitive automatic sequences, and
more generally whenever the means along arithmetic progressions exist.

These two theorems contain two conjectures of Drmota and Rivat
\cite[pp.~2--3]{drmotaRivat2025}: $\sum_{n\le x}\mu(n)a(P(n))=o(x)$ for
every automatic $a$, and $\sum_{n\le x}\Lambda(n)a(P(n))=cx+o(x)$ for some
constant $c$ if $a$ is primitive. By Theorem~\ref{b:aperiodic-orbit} the
first statement holds with every bounded aperiodic multiplicative function
in place of $\mu$.

Corollary~\ref{cor:adm-densities} compares the letters of $a$ along
$\lfloor\lambda n^c\rfloor$ and $\lfloor\lambda p^c\rfloor$ with those of $a$
itself, for all nonintegral $c>1$: the logarithmic densities exist and agree,
and the natural densities exist simultaneously and then agree. For integers and
$1<c<2$ this was conjectured by Adamczewski, Drmota and M\"ullner
\cite[Conjecture~1.7]{adm2022}.

Eisner conjectured polynomial M\"obius orthogonality for all minimal
systems of zero entropy \cite[Conjecture~2.3]{eisner2015}. This is false in
general \cite{klr2024}, \cite[Corollary~1.2]{lianShi2021}.
Theorem~\ref{thm:automatic-orbit} shows that it holds for automatic systems,
also for nonminimal ones. For the Thue--Morse sequence along squares it is due
to Drmota, Mauduit, Rivat and Spiegelhofer \cite{dmrs2022}.

\subsection{Pisot numeration}

Many numeration systems have a Pisot number as their growth rate. We treat
four kinds: expansions of integers in powers of a real Pisot base $\beta$,
numeration by words of a regular language with weights
$G_i=\operatorname{Tr}(c\beta^i)$, which includes the Zeckendorf and
multinacci expansions, Ostrowski expansions with bounded partial quotients
(eventually periodic ones for finite automata),
and morphic words whose word lengths satisfy a Pisot trace recurrence.
Theorem~\ref{master:C} gives character bounds, polynomial M\"obius
orthogonality for finite-state outputs, and prime number theorems for these
systems. Section~\ref{sec:pisot} adds the residue laws and local limit
theorems.

Drmota, M\"ullner and Spiegelhofer list ten open problems at the end of
their work on Zeckendorf sums of digits of primes
\cite[Chapter~9]{DMS}. Table~\ref{tab:dms} lists what we prove about eight of
them. Problems~1 and~2 concern prescribed small digit sums of primes and
remain open. The numbering is that of arXiv:2109.04068v2.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.05\linewidth}p{.36\linewidth}p{.53\linewidth}@{}}
\toprule
No. & Problem & Result\\
\midrule
3 & Zeckendorf sum of digits of squares modulo $m$ &
uniform residues with a power saving along nonconstant integer-valued
polynomials with positive leading coefficient, also at primes
(Corollary~\ref{c:multinacci})\\
4 & joint local law of the Zeckendorf sum $z(n)$ and $s_q(n)$ &
two-dimensional local limit theorem, also along polynomials and at primes
(Theorem~\ref{cllt:jointLLT})\\
5 & Ostrowski analogues of the theorems of \cite{DMS} &
all four for eventually periodic partial quotients with $d_\alpha=1$; a local
limit theorem for bounded partial quotients under a density condition
(Theorem~\ref{cllt:o-llt})\\
6 & analogues for real Pisot bases &
residue laws and a local limit theorem for the digits at nonnegative places
in every nonintegral Pisot base; all four for the complete golden-ratio
expansion (Theorem~\ref{cllt:bg})\\
7 & M\"obius orthogonality of all morphic sequences &
proved (Theorem~\ref{master:D})\\
8 & Tribonacci analogues &
residue laws, local limit theorem, and every large integer as the digit
sum of a prime (Corollary~\ref{cllt:multinacci})\\
9 & Zeckendorf block-additive functions &
the analogues under an explicit gcd condition; values at primes when the mean
is positive (Theorem~\ref{cllt:blockresult})\\
10 & prime letter frequencies of primitive Zeckendorf-automatic sequences &
they exist for codings of points of primitive substitution subshifts, with a
formula for the values (Corollary~\ref{c:zeckendorf-prime-letters})\\
\bottomrule
\end{tabular}
\caption{Problems from \cite[Chapter~9]{DMS}.}
\label{tab:dms}
\end{table}

\subsection{Morphic sequences and Sarnak's conjecture}

A morphic sequence is the image under a word morphism of a fixed point of a
substitution. Neither the substitution nor the morphism has to be primitive
or of constant length, and both may erase letters. Theorem~\ref{master:D}
states that for every morphic word $w$, every $F\in C(X_w)$, every $D\ge1$
and every bounded multiplicative function $u$ with mean value zero on all
arithmetic progressions,
\[
       \sup_{x\in X_w}\ \sup_{I\subseteq[1,N]}
       \left|\sum_{n\in I}u(n)F(T^{Dn}x)\right|=o(N).
\]
For $u=\mu$ and $u=\Liou$ we prove more: the point $x$ may be changed on
each of $o(N)$ consecutive blocks. For $D=1$ this contains the strong
M\"obius orthogonality on moving orbits (strong MOMO property) of
\cite[Definition~6]{aklr2018}. In particular, Sarnak's conjecture holds for
the orbit closure of every morphic word. By the main theorem of
\cite{aklr2018}, every uniquely ergodic model of an ergodic measure on
these systems is M\"obius disjoint as well
(Corollary~\ref{cor:momo-models}).

\subsection{Substitution spectra}

Theorem~\ref{master:E} states that every primitive substitution on two
letters has purely singular spectrum. This answers a question of Solomyak
\cite[p.~8]{S}. The proof is quantitative. The Fourier cocycle of the
substitution has a first moment that is smaller by a power than the
square-root bound, and the exponential sums
\[
 \sup_{x}\left|\sum_{j<H}F(x_{[j,j+l)})\e(jt)\right|
\]
of every word output are $O(H^{1/2-\epsilon})$ for all $t$ outside a set of
measure $O(H^{-\delta})$ that does not depend on $l$, $F$ and $x$. All spectral
measures are carried by one set of Hausdorff dimension less than one. The
same bounds hold for irreducible Pisot substitutions on any number of
letters, and for primitive substitutions whose incidence matrix has an
irreducible characteristic polynomial and a determinant of modulus at least two
(Corollary~\ref{e:irreducible-nonunit}).

\subsection{Method and organization}

One mechanism underlies the cancellation in
Sections~\ref{sec:integer} and~\ref{sec:pisot}. We fix all digits of the
argument outside a short window and compare the finitely many ways to fill
the window. If two fillings change the phase differently, the average over
the window contracts by a fixed factor. A polynomial provides many
windows that vary almost independently, and the factors multiply to a power
saving. For the output of an automaton the phases are replaced by
permutations of the states; the contraction acts on the part orthogonal to
the invariant functions, and the invariant part gives the main term.
Theorem~\ref{master:A} transfers the resulting bounds from integers to
primes and to multiplicative functions.

For general morphic words at linear times, the substitution itself supplies
the scales. By K\'atai's criterion we compare the orbit at two prime speeds.
This removes the absolutely continuous part of the spectrum of the
observable. The spectrum of a multiplicative function has only an absolutely
continuous and a rational part, and a bound for sums with $n^{it}$ removes
the rational one.

For Theorem~\ref{master:E} we show that a strict inequality for a finite
moment follows from a test at a periodic point of a toral endomorphism, and
that this inequality improves under iteration of the substitution.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
 box/.style={draw=black!55,rounded corners=2pt,align=center,
             text width=35mm,minimum height=13mm,inner sep=5pt},
 inputbox/.style={box,fill=black!4},
 resultbox/.style={box,fill=teal!6},
 edge/.style={->,line width=.55pt}]
 \node[inputbox] (a) at (-2.2,3.7)
       {App.~A: arithmetic\\tools};
 \node[resultbox] (b) at (-4.4,1.5)
       {App.~B: integer windows,\\automatic systems};
 \node[resultbox] (c) at (0,1.5)
       {App.~C: Pisot windows\\and finite readings};
 \node[resultbox] (e) at (-2.2,-.7)
       {App.~D: local laws\\and mixed numeration};
 \node[resultbox] (g) at (-2.2,-3.0)
       {App.~E: all morphic\\words at linear times};
 \node[inputbox] (p) at (4.4,1.5)
       {Periodic matrix tests\\and determinant gap};
 \node[resultbox] (h) at (4.4,-.7)
       {App.~F: strict moments\\and singular spectra};
 \node[inputbox] (o) at (4.4,-3.0)
       {Ordinary correlations\\and divisor estimates};
 \draw[edge] (a)--(b);
 \draw[edge] (a)--(c);
 \draw[edge] (b)--(e);
 \draw[edge] (c)--(e);
 \draw[edge] (b.west) -- ++(-.45,0) |- (g.west);
 \node[font=\scriptsize,rotate=90,fill=white,inner sep=2pt]
       at (-6.7,-.8) {integer pairs};
 \draw[edge] (c.east) -- ++(.35,0) -- (2.35,-1.7) -- (g.north east);
 \node[font=\scriptsize,fill=white,inner sep=2pt]
       at (1.55,-1.8) {Pisot pairs};
 \draw[edge] (o)--(g);
 \draw[edge] (p)--(h);
\end{tikzpicture}
\caption{Dependencies of the appendices, identified by their letters.}
\label{fig:proof-map}
\end{figure}

Section~\ref{sec:framework} states the arithmetic tools. Each of
Sections~\ref{sec:integer} to~\ref{sec:spectral} states the results on one
topic, explains the proof and proves the short steps. The appendices
contain the remaining proofs; Figure~\ref{fig:proof-map} shows how they
depend on one another. Section~\ref{sec:outlook} lists open questions, and
Appendix~\ref{app:formalization} describes the Lean formalization.

\subsection{Earlier work}\label{intro:prior}

We describe what was known before, by topic.

\paragraph{Integer bases.}
B\'esineau proved the joint distribution of digit sums in pairwise coprime
bases \cite{besineau1972}, and Kim proved it with a power saving
\cite{kim1999}. Mauduit and Rivat solved the problems on primes and on
squares \cite{mrprimes,mrsquares}. For polynomials of higher degree $d$,
Drmota, Mauduit and Rivat proved the distribution of $s_q(P(n))$ for all
sufficiently large prime bases $q\ge q_0(d)$ \cite{dmrpolynomial}, and lower
bounds in every base are due to Dartyge and Tenenbaum and to Stoll
\cite{dartygetenenbaum2006,stoll2012}. Spiegelhofer treated the Thue--Morse
sequence along cubes \cite{spiegelhofercubes}. Normality of the Thue--Morse
sequence along squares is due to Drmota, Mauduit and Rivat, who conjectured it
along every polynomial of degree at least three
\cite[Conjecture~1]{dmrnormal}; for the Rudin--Shapiro sequence along squares
it is due to M\"ullner \cite{MuellnerRS}. Chen's preprints
\cite{chen2026,chen2026b,chen2026c} announce the cubic case, for digit sums in
every base and for the Rudin--Shapiro sequence, without a rate.
Theorem~\ref{master:B} with $q=m=2$ proves the conjecture in every degree.
Joint laws at primes in two coprime bases were proved in \cite{dmrtwobases}.
M\"ullner and Shubin
\cite{MuellnerShubin} obtain them, independently of the present paper, for any
number of pairwise coprime bases with a power saving; this is
Theorem~\ref{master:B} with $F(x)=x$, where the bases need not be coprime. They
also prove an analogue for several automatic sets, a level of distribution and
a central limit theorem, which we do not consider. Squares of primes were
treated in \cite{drmotaRivat2025}. Along $\lfloor n^c\rfloor$, normality
of the Thue--Morse sequence is known for small $c$
\cite{spiegelhoferps,muellnerspiegelhofer}, and the distribution of single
letters for $1<c<2$ \cite{spiegelhoferlevel}.
Menon
\cite{MenonPrimes} announces Gowers uniformity of digit-sum residues relative
to the primes, and Lehmann \cite{LehmannDigitPrimes} gives a numerical bound
from which on every integer coprime to nine is the decimal digit sum of a
prime.

\paragraph{Automatic sequences and substitutions.}
M\"ullner proved Sarnak's conjecture for automatic sequences
\cite{muellner2017}; bijective substitutions had been treated in
\cite{fklm2016}. For a primitive substitution $\theta$ of constant length,
Lema\'nczyk and M\"ullner proved that every point of $X_\theta$ is orthogonal
to every bounded aperiodic multiplicative function $u$
\cite[Theorem~0.1]{lemanczykmuellner2020}. If $u$ also satisfies a
short-interval condition, they obtained uniformity in the point and the strong
MOMO property \cite[Corollary~0.3 and Lemma~8.1]{lemanczykmuellner2020}. They
left open whether the uniformity holds without this condition
\cite[end of \S8]{lemanczykmuellner2020}. Theorem~\ref{b:aperiodic-orbit}
shows that it does.
The first polynomial result is $\sum_{n\le N}\mu(n)t(n^2)=o(N)$ for the
Thue--Morse sequence $t$ \cite[Theorem~1]{dmrs2022}. The densities of automatic
sequences along $\lfloor n^c\rfloor$ were known for $c<7/5$ \cite{ddm2012}
and, for synchronizing sequences, for all nonintegral $c>1$
\cite{ddmss2025}.

\paragraph{Pisot numeration.}
Central limit theorems for Parry expansions and for the pair of
Zeckendorf and base-$q$ digits are due to Steiner and to Drmota and Steiner
\cite{SteinerParry,DrmotaSteiner}. Drmota, M\"ullner and Spiegelhofer proved
M\"obius orthogonality for the Zeckendorf sum of digits \cite{dmszeckendorf}
and a local limit theorem for it at primes \cite{DMS}. Jelinek proved Gowers
norm estimates for Ostrowski and Parry digit sums \cite{JelinekThesis} and
announced M\"obius orthogonality of Zeckendorf-automatic sequences, with an
extension to certain morphic words with a Pisot eigenvalue \cite{JelinekTalk}.
Drmota, M\"ullner and Rivat \cite{dmrlinrec} study the greedy expansions
defined by a recurrence $G_n=a_1G_{n-1}+\cdots+a_dG_{n-d}$ with Parry's
condition on the coefficients. They conjecture that the sum of digits of
$P(n)$ and of primes is uniformly distributed modulo $m$ if $m$ is coprime to
$a_1+\cdots+a_d-1$ \cite[Conjecture~1.1]{dmrlinrec}, and prove it for $P(n)$ if
$a_1$ is large in terms of $\deg P$. Theorem~\ref{master:C}(i) proves the
conjecture, with a power saving and without a condition on the size of $a_1$,
if the characteristic polynomial is irreducible and its dominant root is a
Pisot number. Their theorem also covers recurrences that do not have this
property.
Chang and Verwee \cite{ChangVerwee} determine the
frequencies of terminal digit blocks of primes for a family of Pisot unit
recurrences; for greedy expansions this overlaps with the prime means in
Theorem~\ref{master:C}. The finite automata for golden-ratio expansions that
we use for Theorem~\ref{cllt:bg} are related to those of Dekking and Shallit
\cite{DekkingPhi,ShallitPhi}.

\paragraph{Morphic sequences.}
For substitutions of nonconstant length only a few cases of Sarnak's conjecture
were known \cite[\S5.2.3]{fkl2018}, among them those of very low word
complexity \cite{creutzpavlov}. With logarithmic averages the conjecture was
known for all systems of zero entropy with at most countably many ergodic
measures \cite[Theorem~1.1]{FrantzikinakisHost}. A recent preprint of
Vojdanovski \cite{Vojdanovski} announces a proof, based on Dirichlet GRH, of
Chowla's conjecture for correlations of every order. Chowla's conjecture
implies Sarnak's conjecture for all systems of zero entropy
\cite[Theorem~4.10]{chowlasarnak2017}, and hence the strong MOMO property for
all of them \cite[Corollary~9]{aklr2018}. Subshifts of morphic words have zero
entropy, so this covers the part of Theorem~\ref{master:D} that concerns $\mu$
and $\Liou$. Our proof is different: it uses only two-point correlations with
fixed lags and no information on zeros of $L$-functions. The statement on
general aperiodic multiplicative functions and the results at polynomial times
do not follow from Chowla's conjecture for $\mu$ and $\Liou$ in this way.
Question~8 of the survey \cite{fkl2018} asks whether the systems of
substitutions of nonconstant length are M\"obius disjoint.
Theorem~\ref{master:D} gives a positive answer for all fixed points that are
obtained by iteration at a letter.

\paragraph{Spectra.}
For irreducible Pisot substitutions pure point spectrum, which is stronger than
singularity, was known for two letters \cite{BargeDiamond,HollanderSolomyak}
and is announced for every number of letters by Best and Peres
\cite{BestPeres} and by Liu and Liu \cite{LiuLiu}; the new part here is
quantitative. For primitive substitutions on two letters the Fourier cocycle
has an explicit invariant section, found by Rajabzadeh and Safaee
\cite{RajabzadehSafaee}. It reduces the top Lyapunov exponent to the Mahler
measure of a determinant, and in this way they and Solomyak \cite{S} proved
singularity for constant length and for several classes of nonconstant length.
Further families are treated in \cite{BaakeFrankGrimmRobinson,BaakeGrimmManibo,
BerlinkovSolomyak}. We use the same reduction; the new step is a strict bound
for the determinant that holds for every primitive substitution on two
letters.

\subsection{External results and formal proof}\label{intro:external}

Apart from classical theorems, the proofs use the following results from the
literature.
\begin{itemize}
\item The two-point estimate for the M\"obius and Liouville functions, from the
OpenAI preprint \cite{OAI}. It is used for the statement on moving points in
Theorem~\ref{master:D}, in the form of \cite[Theorem~E.1]{Ringer1}, where it is
proved in full. For general multiplicative functions we use
\cite[Proposition~10.1 and Lemmas~11.2, 12.3, 18.2 and~18.3]{OAI}, the theorem
of Matom\"aki and Radziwi\l\l\ on short intervals
\cite[Theorem~1.7]{MR}, two lemmas from \cite{MRT,RV}, and Hal\'asz's theorem.
\item The weak finiteness of Pisot bases, due to Barge \cite{Barge2018}, and
the subspace theorem. They are used in Theorem~\ref{master:C}.
\item A lower bound for linear forms in three logarithms
\cite{CijsouwWaldschmidt,Matveev}. It is used
for the joint law of Zeckendorf and base-$q$ digit sums
(Theorem~\ref{cllt:jointLLT}).
\item The generalized Riemann hypothesis for Dirichlet characters. It is used
only for the power savings that are marked in the text.
Section~\ref{sec:framework} gives the references.
\end{itemize}

All theorems of this paper are verified in Lean~4, and the formal proof
contains proofs of these four inputs in the form in which they are used here.
The two-point estimate comes from the formalization of \cite{Ringer1}, the
subspace theorem from a library of Stephan \cite{StephanSubspace}, and Dirichlet
GRH from the formal proof that accompanies \cite{OpenAIERH}. The proof uses
no axioms beyond the three standard ones.
Appendix~\ref{app:formalization} lists the formal name of each statement.

\subsection{Conventions}

Logarithms are natural, $\e(t)=e^{2\pi it}$, and $\|t\|$ is the distance
from $t$ to the nearest integer. We write $N$ or $X$ for the length
of a sum over integers and $n$ also for the level of a substitution. A Pisot
base is denoted by $\beta$ and the Perron root of a substitution by $\theta$.
A cylinder function of width $H$ is a function of $H$ consecutive letters.
A multiplicative function $u$ with $|u|\le1$ is called \emph{aperiodic} if
$\sum_{n\le N,\,n\equiv a\,(q)}u(n)=o(N)$ for all $a$ and $q$. In the
estimates with an error $O(N^{1-\eta})$ over an interval
$I\subseteq[1,N]$, the error refers to $N$ and not to the length of $I$.

The tables of the examples are produced by short exact computations. Their
scripts are in the directory \texttt{certificates} of the repository of this
paper and are named where the tables appear.

\section{Arithmetic transfer and local cancellation}\label{sec:framework}

The digital theorems of Sections~\ref{sec:integer} and~\ref{sec:pisot}
are proved in two steps. A local estimate gives the Type~I and Type~II
bounds \eqref{eq:main-type-I} and \eqref{eq:main-type-II} below for a
digital phase $f$. Theorem~\ref{master:A} turns these bounds into
cancellation against the M\"obius, Liouville and von Mangoldt
functions and the primes. It also gives power savings for these
functions in progressions, and for the M\"obius and Liouville
functions against polynomial phases. These are used where the proof
replaces the digital phase by a finite model, that is, by a function
of a residue class or by a polynomial phase. Section~\ref{main:local-windows} describes the local
estimate, and Section~\ref{main:multiplicative} the transfer used for
general multiplicative functions.

We write $\mathcal H=\{1,\mu,\Liou,\Lambda,\mathbf1_{\rm prime}\}$.
Here $\Liou(n)=(-1)^{\Omega(n)}$, where $\Omega(n)$ is the number of
prime factors of $n$ counted with multiplicity, and $\Lambda(n)=\log p$
if $n$ is a power of a prime $p$ and $\Lambda(n)=0$ otherwise. Every
implied constant depends only on the fixed data and on the constants in
the hypotheses.

\begin{maintheorem}[Arithmetic transfer and rational modes]
\label{master:A}
The following three statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $X\ge3$, $1\le U\le X^{1/4}$, $X^{-1/4}\le E\le1$ and
$C\ge1$, and let $f$ be a function on the positive integers with
$|f|\le1$. Suppose that for every interval $I\subseteq[X,2X)$
\begin{equation}\label{eq:main-type-I}
 \left|\sum_{n:\,mn\in I}f(mn)\right|
                  \le C(X/m)E\qquad(1\le m\le U^2).
\end{equation}
Suppose also that for every interval $I\subseteq[X,2X)$ and on each
product box $M,Y>U/2$, $X/4<MY<2X$, in both variable orders,
\begin{equation}\label{eq:main-type-II}
 \sum_{M\le m_1,m_2<2M}
 \left|\sum_{n\in J(m_1,m_2)}f(m_1n)\overline{f(m_2n)}\right|
                      \le CM^2YE^2,
\end{equation}
where $J(m_1,m_2)=\{n\in[Y,2Y):m_1n\in I,\ m_2n\in I\}$. Then, for
every interval $I\subseteq[X,2X)$,
\begin{equation}\label{eq:main-transfer}
 \left|\sum_{n\in I}h(n)f(n)\right|
       \ll_C XE\log^6(2X)\qquad
        (h=\mu,\Liou,\Lambda,\mathbf1_{\rm prime}).
\end{equation}
For $h=1$ the bound is $CXE$. If the hypotheses hold uniformly after
multiplication of $f(n)$ by every linear phase $\e(\alpha n)$, the
conclusion holds on the intersection of $I$ with any arithmetic
progression, with the same constants.

\item Let $\gamma=1/20000$. Using Dirichlet GRH, for all $N\ge2$,
integers $1\le R\le N^\gamma$ and $a$, intervals $I\subseteq[1,N]$,
and $h\in\{\mu,\Liou,\Lambda\}$,
\begin{equation}\label{eq:main-grh}
 \sum_{\substack{n\in I\\n\equiv a\ (R)}}h(n)
 =\mathbf1_{h=\Lambda}\mathbf1_{(a,R)=1}
       \frac{|I|}{\varphi(R)}+O(N^{1-\gamma}).
\end{equation}
Here $|I|$ is the number of integers in $I$, the class $a$ need not be
coprime to $R$, and the implied constant is absolute.

\item Let $\epsilon_0=1/20000$ and
$\epsilon_k=\epsilon_{k-1}/(1024k^2 4^k)$ for $k\ge1$. Using Dirichlet
GRH, for every $k\ge0$ there is $C_k$ such that, for all $N\ge2$, all
real polynomials $Q$ of degree at most $k$, all progressions
$a+d\mathbb Z$ with $d\ge1$, all intervals $I\subseteq[1,N]$, and
$h\in\{\mu,\Liou\}$,
\begin{equation}\label{eq:main-polynomial-twist}
 \left|\sum_{n\in I\cap(a+d\mathbb Z)}h(n)\e(Q(n))\right|
                 \le C_kN^{1-\epsilon_k}.
\end{equation}
The constant $C_k$ does not depend on $Q$, $a$, $d$ or $I$.
\end{enumerate}
\end{maintheorem}

Part~(i) consists of Lemma~\ref{a:l2-bilinear} and
Proposition~\ref{a:weight-transfer}. It is the method of Type~I and
Type~II sums that Mauduit and Rivat used for the sum of digits of
primes \cite{mrprimes}. An identity of Vaughan type writes $h$ as a sum
of convolutions. In the resulting Type~II sums, Cauchy--Schwarz is
applied in the variable that carries a divisor-type coefficient, so
that this coefficient enters only through its mean square. The
transfer therefore loses only the factor $\log^6(2X)$, and not a power
of $X$ from a pointwise divisor bound. This keeps the estimates uniform
as the digital frequency approaches a frequency without cancellation.

Part~(ii) is Lemma~\ref{a:grh-progression}. Its proof integrates the
twisted Dirichlet series against the kernel $T^{s+1}/(s(s+1))$, moves
the line of integration to $\Re s=63/64$, and reduces the residue
classes not coprime to $R$ to coprime ones. Part~(iii) is
Theorem~\ref{a:polynomial-twist} for $k\ge1$, which is proved by
induction on $k$. On $[X,2X)$, suppose that the leading coefficient
$\alpha$ of $Q$ lies within $RX^{-k}$ of a fraction $a/b$ with
$b\le R$, where $R$ is a small power of $X$. Then $\e(an^k/b)$ is constant on the classes modulo $b$, the
factor $\e((\alpha-a/b)n^k)$ has total variation $O(R)$, and part~(ii)
or the case $k-1$ applies on each class. Otherwise a minor-arc
estimate applies (Lemmas~\ref{a:linear-minor}
and~\ref{a:classical-prime-minor-leading}). For $k=0$, part~(iii) is
part~(ii) when $d\le N^{\gamma}$; when $d>N^{\gamma}$ the sum has at
most $N/d+1\le2N^{1-\epsilon_0}$ terms. Part~(iii) is stated for $\mu$
and $\Liou$ only, since for $\Lambda$ already the constant phase gives a
main term. The constants in Theorem~\ref{master:A} are chosen so that
all later parameter choices are possible; they are not optimized.

\paragraph{Dirichlet GRH}
In this paper, Dirichlet GRH is the statement that for every Dirichlet
character $\chi$ the function $L(s,\chi)$ has no zeros in $\Re s>1/2$.
It is a theorem. OpenAI proved the extended Riemann hypothesis for
Dedekind zeta functions and formalized the proof in Lean
\cite{OpenAIERH,RubinsteinERH}. Applied to cyclotomic fields, it gives the
Riemann hypothesis for $L(s,\chi^*)$ for every primitive character
$\chi^*$. If $\chi\bmod R$ is induced by $\chi^*$, then
$L(s,\chi)=L(s,\chi^*)\prod_{p\mid R}(1-\chi^*(p)p^{-s})$, and these
finitely many factors have no zeros in $\Re s>0$. Alp\"oge has
announced another proof, with a Lean verification report
\cite{Alpoge,Rubinstein}. The results that use Dirichlet GRH say so.

\subsection{Local windows}\label{main:local-windows}

For an integer base $q$, real digit weights $w_0=0,w_1,\ldots,w_{q-1}$
define the digital phase $\chi_w(n)=\e(\sum_a w_{d_a})$ of an integer
$n$ with base-$q$ digits $d_a$. Its carry defect $D(w)$, defined in
\eqref{b:mb-defect}, measures how far the relations
$w_{v+1}\equiv w_v+w_1\pmod 1$, with $w_q=w_1$, are from holding. It
vanishes exactly when $\chi_w(n)=\e(w_1n)$ is a linear character. For
the digit sum, $w_v=v\theta$, the defect is $\|(q-1)\theta\|$. This is
the source of the condition $(m,q-1)=1$ in the integer-base theorems.

Theorem~\ref{b:local-window} averages the digital phase at polynomial
arguments $P(x+dt)$ over $x$ and over a short range of $t$. It bounds
the average by $O(Q^{-cD(w)^2})$, where $Q$ is a large power of $q$
that serves as the radix of the digit windows and $w$ is the digit
table at a distinguished position. The constants do not depend on the
digit tables. The theorem applies to a finite positive measure on
polynomial models that pass the four tests
\eqref{b:sp-root}--\eqref{b:sp-base}.
\begin{center}\small
\begin{tabular}{@{}p{.20\linewidth}p{.74\linewidth}@{}}
\toprule
Test & Content\\
\midrule
Upper separation & Integer combinations of the leading coefficient,
scaled to an upper window and to the retained lower window, are not
close to integers. Hence no upper window follows the phase of the
retained lower window.\\
Lower affine form & On each residue class, the polynomial argument is
affine in the averaging variable modulo a common multiple of the
window moduli, up to a real polynomial of size at most $Q^{-10}$.\\
Lower frequencies & The slopes of the lower windows near the retained
one are far from rationals with small denominators. For the other lower
windows, small integer combinations with the retained slope are far
from integers.\\
Offset law & For each position, the offset relative to the reference
position, reduced modulo one, lies in each arc $I$ with probability
$O(|I|+Q^{-3})$. No joint law of the offsets is needed.\\
\bottomrule
\end{tabular}
\end{center}
The bound is for the average over the models of the modulus of the
window average. A bound for the average over the models without the
modulus would not suffice for the Type~II estimate.
Figure~\ref{fig:lower-window} shows how one pair of random shifts acts
on a discarded lower window and on the retained one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Latex,
  panel/.style={draw=black!45,rounded corners=2pt,line width=.45pt},
  projection/.style={->,line width=.6pt},
  reading/.style={circle,fill=black,inner sep=1.65pt},
  note/.style={align=center,font=\footnotesize},
  formula/.style={align=center,inner sep=2pt}]

  \node[formula] (pair) at (0,0)
    {\textbf{One pair, two projections}\\[3pt]
     $\displaystyle \Delta=\frac{\sigma}{Q},\qquad
       p,p'\overset{\mathrm{iid}}{\sim}\mathcal L$};

  \draw[panel] (-7.25,-.9) rectangle (-.2,-4.55);
  \draw[panel] (.2,-.9) rectangle (7.25,-4.55);
  \draw[projection] (pair.south west) -- (-3.725,-.9);
  \draw[projection] (pair.south east) -- (3.725,-.9);

  \node at (-3.725,-1.2) {\textbf{Discarded window, slope $v$}};
  \node[formula] at (-3.725,-1.7)
    {$\displaystyle \|(p-p')v\|\le\Delta$
      \quad on the whole support};

  \foreach \x in {-6.1,-4.5,-2.9,-1.3}{
    \fill[black!10] (\x-.3,-2.75) rectangle (\x+.3,-2.15);
    \draw[black!55,line width=.4pt] (\x,-2.75)--(\x,-2.15);
  }
  \draw[black!70,line width=.5pt] (-6.6,-2.45)--(-.85,-2.45);
  \node[reading] (zp) at (-5.53,-2.45) {};
  \node[reading] (zpp) at (-5.24,-2.45) {};
  \node[font=\scriptsize,anchor=north east] at (zp.south) {$z_p$};
  \node[font=\scriptsize,anchor=north west] at (zpp.south) {$z_{p'}$};
  \draw[<->,line width=.4pt] (-5.53,-2.08)--(-5.24,-2.08);
  \draw[<->,line width=.4pt] (-4.5,-2.97)--(-2.9,-2.97);
  \node[font=\scriptsize,fill=white,inner sep=1pt] at (-3.7,-2.97)
    {$1/Q$};
  \node[note] at (-3.725,-3.45)
    {$z_p=y+pv,\qquad z_{p'}=y+p'v$};
  \node[note,text width=6.4cm] at (-3.725,-4.05)
    {Outside the shaded boundary strips,\\
     the two grid readings agree.};

  \node at (3.725,-1.2) {\textbf{Retained window, slope $v_0$}};
  \node[formula] at (3.725,-1.7)
    {$\displaystyle \eta=(p-p')v_0\pmod1$};
  \draw[black!60,line width=.5pt] (1.72,-2.8) circle[radius=.66];
  \draw[teal!75!black,line width=2.2pt]
    (1.72,-2.8) ++(25:.66)
    arc[start angle=25,end angle=62,radius=.66];
  \node[font=\footnotesize,anchor=west,text=teal!75!black]
    at (2.34,-2.34) {$I$};
  \node[font=\footnotesize] at (1.72,-2.8) {$\mathbb T$};
  \node[formula,text width=3.9cm] at (4.8,-2.75)
    {$\displaystyle \Pr(\eta\in I)\ll\frac{\Delta}{\sigma}$\\[5pt]
     for every arc $|I|=\Delta$};
  \node[note,text width=6.4cm] at (3.725,-4.05)
    {This bound uses the same $p,p'$\\
     as the discarded-window comparison.};

\end{tikzpicture}
\caption{One pair of shifts in Lemma~\ref{b:sp-lowerdraw}. Here $Q$ is
the window radix, $Q^{-1}\le\sigma\le1$ and $\Delta=\sigma/Q$; the
shifts $p,p'$ are independent with the law $\mathcal L$ of that lemma.
Left: on a discarded window with slope $v$, the readings
$z_p=y+pv$ and $z_{p'}=y+p'v$ are within $\Delta$ of each other modulo
one. They give the same base-$Q$ digit unless they lie in the shaded
strips of width $\Delta$ around the points of $Q^{-1}\Z$
(Lemma~\ref{a:grid-stability}). Right: on the retained window with
slope $v_0$, the difference $\eta=(p-p')v_0$ lies in each arc $I$ of
length $\Delta$ with probability $O(\Delta/\sigma)$.}
\label{fig:lower-window}
\end{figure}

In Pisot numeration a marker on a compact group plays the role of the
digit grid. It gives the digits exactly outside small neighborhoods of
its boundary. The finite change of digits that a carry produces in base
$q$ is replaced by a carry ideal for real Pisot digits, by the difference of two return loops for finite
automata, and by the defining recurrence for rank and Ostrowski
representations. Appendix~\ref{app:pisot} eliminates the upper windows
once for all these systems and checks the lower-window tests for each
of them.

\subsection{General multiplicative functions}\label{main:multiplicative}

For a fixed bounded aperiodic multiplicative function $u$ there is no
rate of cancellation, and Theorem~\ref{master:A} does not apply. We use
instead K\'atai's criterion, in the finite form of
Lemmas~\ref{a:prime-transfer} and~\ref{a:katai}. If, for all large
fixed primes $p\ne p'$, the correlation
$\sum_{m\le N/\max(p,p')}b(pm)\overline{b(p'm)}$ of a bounded sequence
$b$ is $o(N)$, then $\sum_{n\le N}u(n)b(n)=o(N)$ for every bounded
multiplicative function $u$. The primes are fixed first, then
$N\to\infty$, and only then is the set of primes enlarged.
Lemma~\ref{a:prime-transfer} bounds the sum for one finite set of
primes, before any limit is taken. It allows approximants of $b$ that
are bounded only in mean square, as Section~\ref{sec:morphic} needs.
Lemma~\ref{ccost:pair-transfer} is a variant without logarithmic loss
for correlations that tend to zero without a rate.

The order of the limits explains the two kinds of conclusions. For
$\mu$ and $\Liou$ the finite models can be taken of size a small power
of $N$, by \eqref{eq:main-grh} and \eqref{eq:main-polynomial-twist};
this gives power savings. For a general aperiodic $u$ the models are
fixed while $N\to\infty$ and refined afterward; this gives $o(N)$.

\section{Integer bases: joint words and automatic orbits}
\label{sec:integer}

The first application concerns several digit sums evaluated at the same
nonlinear input. The bases may share primes or be powers of one another.
Powers of a common integer are first combined into one digit table;
Lemma~\ref{b:mb-class} shows that this loses no cancellation.

The second application concerns the orbit closure of a fixed automatic
word. The time is again a polynomial, but an observable reads consecutive
letters of the original word. These are two different sampling
operations, with different obstructions in degree one.

Throughout, \(s_q(0)=0\), and for \(v=\sum_{a\ge0}d_aq^a\ge0\),
\(s_q(v)=\sum_a d_a\). We use either one of the fixed inputs
\begin{equation}\label{b:inputs}
 \begin{aligned}
 &F(x)=P(x)\in\R[x],\quad \deg P\ge2,\quad\lc(P)>0,\\
 \text{or}\quad &F(x)=\lambda x^c,\quad\lambda>0,\ c>1,\ c\notin\Z.
 \end{aligned}
\end{equation}
An initial value with a negative digit argument is omitted. For fixed
\(F\) and nonnegative shifts this changes a count by a bounded amount.
All asymptotic statements refer to integer \(N\to\infty\).

\begin{definition}[Word frequencies]\label{b:def-words}
For a sequence \(u:\N\to\mathcal A\) on a finite alphabet and a word
\(b=(b_0,\ldots,b_{\ell-1})\in\mathcal A^\ell\), set
\[
 W_u(b;N)=\#\{1\le n\le N:u(n+j)=b_j\ (0\le j<\ell)\}.
\]
The sequence is normal if \(W_u(b;N)/N\to|\mathcal A|^{-\ell}\)
for every fixed word. Its words are uniform at prime starts if the
same count restricted to prime \(n\) divided by \(\pi(N)\) has that limit.
\end{definition}

\begin{maintheorem}[Joint words at integer and prime starts]\label{master:B}\label{thm:integer-words}
Let \(F\) satisfy \eqref{b:inputs}. Let \(q_1,\ldots,q_r\ge2\) be
distinct integers and \(m_1,\ldots,m_r\ge2\) integers with
\(\gcd(m_i,q_i-1)=1\). For each fixed \(\ell\ge1\) there are
\(\eta>0\) and a constant \(C\), depending on the fixed data, such that
for all \(N\ge2\) and every array \(a_{i,j}\in\Z/m_i\Z\),
\(1\le i\le r\), \(0\le j<\ell\), the counts
\begin{align}
 &\#\{n\le N:s_{q_i}(\lfloor F(n+j)\rfloor)
                 \equiv a_{i,j}\pmod{m_i}\text{ for all }i,j\},
                                             \label{b:main-integers}\\
 &\#\{p\le N:s_{q_i}(\lfloor F(p+j)\rfloor)
                 \equiv a_{i,j}\pmod{m_i}\text{ for all }i,j\}
                                             \label{b:main-primes}
\end{align}
equal \(N\prod_{i=1}^r m_i^{-\ell}\) with an error at most
\(CN^{1-\eta}\) and \(\pi(N)\prod_{i=1}^r m_i^{-\ell}\) with an error at
most \(CN^{1-\eta}/\log N\), respectively.
Here \(n\) ranges over positive integers and \(p\) over primes.
No coprimality or multiplicative independence is required between
different bases.
The same conclusions hold for \(F(x)=\alpha x+\beta\), with fixed
\(\alpha\in\Q_{>0}\), \(\beta\in\R\), when \(\ell=1\).
The proof does not use Dirichlet GRH.
\end{maintheorem}

The affine clause is Corollary~\ref{b:rational-affine}; it includes the
input \(F(n)=n\). At affine inputs words of length two can be biased, see
Remark~\ref{b:thue-morse-affine}.

With \(r=1\) and \(q_1=m_1=2\), the theorem states that the Thue--Morse
sequence \(s_2(n)\bmod2\) is normal along \(P(n)\), also at prime starts,
for every integer-valued polynomial \(P\) of degree at least two with
positive leading coefficient. For integer starts, Drmota, Mauduit and Rivat
proved this for squares and conjectured it for every polynomial of degree at
least three \cite[Conjecture~1]{dmrnormal}.

\subsection{Combining dependent bases}

Let $w=(w_0,\ldots,w_{q-1})$ be real digit weights with $w_0=0$. Define
\begin{equation}\label{b:def-digit-weights}
 f_w\left(\sum_{a\ge0}d_aq^a\right)=\sum_{a\ge0}w_{d_a},
 \qquad \chi_w(n)=\e(f_w(n)).
\end{equation}
Set $w_q=w_1$. The carry defect of $w$ and its contraction parameter are
\begin{equation}\label{b:mb-defect}
 \begin{split}
 D(w)&=\max_{1\le v<q}\|w_{v+1}-w_v-w_1\|,\\
 \Gamma(w)&=\max_{1\le v<q}\bigl(2-|1+\e(w_{v+1}-w_v-w_1)|\bigr)
          =2-2\cos(\pi D(w))\ge4D(w)^2.
 \end{split}
\end{equation}
We call $w$ active if $D(w)>0$. The defect vanishes exactly when
$\chi_w$ is a linear character. If it is zero, successive addition gives
$w_v\equiv vw_1\pmod1$ for $1\le v\le q$; thus $(q-1)w_1\in\Z$ and
$\chi_w(n)=\e(w_1n)$. Conversely, a linear character has zero defect.
For scalar weights $w_v=v\theta$ one has $D(w)=\|(q-1)\theta\|$.

\begin{lemma}[Dependent bases]\label{b:mb-class}
Let the distinct bases in one multiplicative dependence class be
$u^{k_1},\ldots,u^{k_r}$, where $u\ge2$, and put
$L=\operatorname{lcm}(k_1,\ldots,k_r)$ and $q=u^L$.
For real frequencies $\theta_k$, with zero frequencies at missing
$k\mid L$, define
\[
             w_v=\sum_{k\mid L}\theta_k s_{u^k}(v)
                         \qquad(0\le v<q).
\]
Then, for every nonnegative integer $n$,
\begin{equation}\label{b:mb-blockidentity}
       \prod_{k\mid L}\e(\theta_k s_{u^k}(n))=\chi_w(n),
 \qquad
       \max_{k\mid L}\|(u^k-1)\theta_k\|\le C_q D(w)
\end{equation}
with a constant depending only on the fixed bases. In particular the
combined weight is active if and only if at least one original frequency
is active in its own base.
\end{lemma}
\begin{proof}
Writing $n=\sum_a d_aq^a$ breaks its base-$u$ expansion into blocks of
$L$ places. Since $k\mid L$, these boundaries are also boundaries for
base-$u^k$ digits, and
$s_{u^k}(n)=\sum_a s_{u^k}(d_a)$. This proves the identity.

For $1\le h\le L$ the explicit single-digit values, with the convention
$w_q=w_1$ for $h=L$, give
\begin{equation}\label{b:mb-divisoridentity}
 w_{u^h}-u w_{u^{h-1}}
          =\sum_{\substack{k\mid L\\k\mid h}}(1-u^k)\theta_k.
\end{equation}
Successive addition in
\eqref{b:mb-defect} gives $\|w_v-vw_1\|\le qD(w)$ for $1\le v\le q$.
Consequently the left side of \eqref{b:mb-divisoridentity} has distance
$O_q(D(w))$ from the integers. Induct on $h$, subtracting the terms
at proper divisors, to obtain the second assertion of
\eqref{b:mb-blockidentity}. If all the original defects vanish, each
original character is linear in $n$, and so is their product. This proves
the last assertion.
\end{proof}

Every finite list of integer bases splits into such classes. Represent a
base by its vector of prime exponents; proportional vectors form a
class, and division by their common primitive integer vector gives $u$.
The representatives $u^L$ of distinct classes are pairwise
multiplicatively independent. If a position does not occur in one of the
bases, insert the frequency zero there before applying
Lemma~\ref{b:mb-class}. For arbitrary digit weights in dependent bases the
same blocking gives $w_v=\sum_k f_{w^{(k)}}(v)$ and the product identity.
The gain is then measured by the defect of the combined weight; the lower
bound by the original defects is special to scalar weights.

\subsection{The two estimates behind the theorem}

The first is the local window theorem, Theorem~\ref{b:local-window}. It
is a finite statement on digit windows for one or two groups of polynomial
models. It assumes the four tests \eqref{b:sp-root}--\eqref{b:sp-base}
and gives the contraction \eqref{b:sp-loc}, whose exponent is a fixed
positive multiple of \(\Gamma(w)\), uniformly in the digit weights. The
second is its global consequence, for the arithmetic weights
\(\mathcal H=\{1,\mu,\Liou,\Lambda,\mathbf1_{\rm prime}\}\) of
Section~\ref{sec:framework}.

\begin{theorem}[The uniform digital estimate]\label{b:digital-estimate}
Fix distinct bases \(q_1,\ldots,q_r\), the numbers of positions in finite
nonempty sets \(S_i\subseteq\Z_{\ge0}\), and a twist degree bound
\(d_0\ge1\). For \(F\) in \eqref{b:inputs} there are constants
\(\epsilon,c,C_0,C_1>0\), independent of the digital frequencies, such
that the following holds. The positions are distinct within each
\(S_i\) and satisfy \(\max_i\max S_i\le N^\epsilon\). For arbitrary
real \(\theta_{i,j}\), put
\[
 D=\max_{i,j}\|(q_i-1)\theta_{i,j}\|,\qquad
 f(n)=\e\left(T_{\rm orig}(n)+
       \sum_{i,j}\theta_{i,j}s_{q_i}(\lfloor F(n+j)\rfloor)\right),
\]
where \(T_{\rm orig}\in\R[x]\) has degree at most \(d_0\). Put \(f(n)=0\)
when any digit argument is negative. For every interval
\(I\subseteq[1,N]\), every progression \(a+d\Z\), \(d\ge1\), and
every \(h\in\mathcal H\),
\begin{equation}\label{b:global-uniform}
 \left|\sum_{n\in I\cap(a+d\Z)}h(n)f(n)\right|
 \le C_0N(\log(2N))^{C_1}\exp(-cD^2\log N).
\end{equation}
For \(h=1\) the logarithmic factor can be omitted. The constants are
uniform in the progression, interval, positions, frequencies and all
coefficients of the twist.

In the polynomial case the conclusion also holds uniformly for
scale-dependent polynomials \(P=P_N\) of a fixed degree \(s\ge2\),
provided, for fixed \(a_0>0\) and \(B_0>0\),
\[
        a_0\le\lc(P_N)\le N^\epsilon,
        \qquad |[x^k]P_N|\le N^{B_0}\quad(0\le k<s).
\]
The constants may depend on \(a_0,B_0,s\).
\end{theorem}

For fixed frequencies with \(D>0\) this is a power saving for all five
weights, and for primes one obtains \(O(N^{1-\eta}/\log N)\) after
decreasing \(\eta>0\). When \(D\) tends to zero with \(N\), the
logarithms cannot be absorbed in this way.
The lower bound \(a_0>0\) is necessary for the uniform polynomial
form: \(P_N(x)=N^{-s-1}x^s\) has zero floor on \([1,N]\).

\subsection{Congruences and normality in one base}

\begin{theorem}[All output moduli]\label{b:thm-all-moduli}
Let \(F\) satisfy \eqref{b:inputs}, let \(q,m\ge2\), and put
\(d=\gcd(m,q-1)\). Fix distinct nonnegative positions
\(j_1,\ldots,j_\ell\) and prescribed residues \(a_1,\ldots,a_\ell\)
modulo \(m\). If \(h=1\) or \(h=\mathbf1_{\rm prime}\), then
\begin{align}\label{b:allmod-formula}
 &\sum_{n\le N}h(n)
    \prod_{t=1}^\ell
       \mathbf1_{\{s_q(\lfloor F(n+j_t)\rfloor)\equiv a_t\ (m)\}}
 \nonumber\\
 &\hspace{10mm}=
 \left(\frac d m\right)^\ell
 \sum_{n\le N}h(n)
    \prod_{t=1}^\ell
       \mathbf1_{\{\lfloor F(n+j_t)\rfloor\equiv a_t\ (d)\}}
 \nonumber\\
 &\hspace{10mm}+\begin{cases}O(N^{1-\eta}),&h=1,\\
 O(N^{1-\eta}/\log N),&h=\mathbf1_{\rm prime},\end{cases}
\end{align}
for some \(\eta>0\), summing on both sides over inputs with
\(\lfloor F(n+j_t)\rfloor\ge0\) for all \(t\).
\end{theorem}

The main term counts residues of the inputs, which need not be
equidistributed.

Theorem~\ref{b:digital-estimate} makes every active Fourier term small. The
remaining terms are explicit, since
\begin{equation}\label{b:cons-digit-congruence}
                    s_q(v)\equiv v\pmod{q-1}\qquad(v\ge0),
\end{equation}
as \(q\equiv1\pmod{q-1}\).
All counts below omit the bounded initial set on which an input is negative.
Its contribution is absorbed in the errors.

\begin{proof}[Proof of Theorems~\ref{thm:integer-words} and
\ref{b:thm-all-moduli}]
For every coordinate use
\[
 \ind_{z\equiv a\ (m)}=\frac1m\sum_{u\bmod m}\e(u(z-a)/m).
\]
The product expansion has total absolute coefficient mass one.
In base $q$, put $d=\gcd(m,q-1)$. A coordinate frequency is inactive
exactly when $u=(m/d)v$, $v\bmod d$. By
\eqref{b:cons-digit-congruence}, summing these inactive frequencies
gives the coordinate factor
\[
 \frac1m\sum_{v\bmod d}\e\big(v(y-a)/d\big)
                =\frac dm\ind_{y\equiv a\ (d)},
 \qquad y=\lfloor F(n+j)\rfloor .
\]
Their product is the main term in \eqref{b:allmod-formula}.
When every $d_i=1$ it is constant, giving
$N\prod_i m_i^{-\ell}$ or $\pi(N)\prod_i m_i^{-\ell}$.

Every remaining array has an active coordinate with
$\|(q-1)u/m\|\ge d/m$: the integers $(q-1)/d$ and $m/d$
are coprime. Apply Theorem~\ref{b:digital-estimate} with zero
twist and sum using the unit coefficient mass. For fixed moduli,
absorb its logarithmic loss, and one additional $\log N$ at prime
starts, into a smaller positive exponent. This proves both theorems,
uniformly in the prescribed residues. The affine clause of
Theorem~\ref{thm:integer-words} is Corollary~\ref{b:rational-affine}.
\end{proof}

The proof also gives the dependence on the modulus. For fixed $F,q$ and
positions, the error in \eqref{b:allmod-formula} is at most
\begin{equation}\label{b:cons-uniform-moduli}
 C N(\log(2N))^{C_*}
              \exp\left(-c\frac{d^2}{m^2}\log N\right),
\end{equation}
where $c,C,C_*>0$ are independent of $m$ and the residues.

For integer-valued polynomials the main term is a finite computation.
Let \(P\) have degree \(g\ge2\) and \(\lc(P)>0\), and let \(P\) be
integer-valued on the nonnegative integers. The Newton expansion
\(P(x)=\sum_{i=0}^g\Delta^iP(0)\binom xi\), with
\(\Delta P(x)=P(x+1)-P(x)\), has integer coefficients. Hence
\(Q=g!P\in\Z[x]\).
For \(T=dg!\), the difference \(Q(n+T)-Q(n)\) is divisible by
\(T\), and division by \(g!\) gives
\(P(n+T)\equiv P(n)\pmod d\). Thus the simultaneous residue
conditions at fixed positions have period \(T\), and
for \(h=1\) the main term in \eqref{b:allmod-formula} is
\begin{equation}\label{b:cons-periodic-density}
 \rho_a N+O(1),\qquad
 \rho_a=\left(\frac dm\right)^\ell\frac1{dg!}
  \#\{r\bmod dg!:P(r+j_t)\equiv a_t\pmod d\text{ for all }t\}.
\end{equation}

\begin{corollary}[Complete normality criterion for a digit sum]
\label{b:cor-digit-normality}
Let \(q,m\ge2\). For every \(F\) in \eqref{b:inputs}, the sequence
\(s_q(\lfloor F(n)\rfloor)\bmod m\) is normal
(Definition~\ref{b:def-words}) if and only if
\(\gcd(m,q-1)=1\). The same condition is equivalent to uniform words
at prime starts. If it holds, every fixed word has the
power-error counts in Theorem~\ref{thm:integer-words}.
\end{corollary}

For example, every word of length \(\ell\) in
\(s_2(n^d)\bmod2\) has frequency \(2^{-\ell}\) for each fixed integer
\(d\ge2\), and
\(\sum_{p\le N}(-1)^{s_2(p^d)}=O(N^{1-\eta}/\log N)\).
For a noncoprime modulus the single letters may still be equidistributed.
The obstruction appears in long words: by \eqref{b:cons-digit-congruence}
the sequence determines \(\lfloor F(n)\rfloor\) modulo \(\gcd(m,q-1)\),
and polynomials produce only polynomially many residue words, whereas
normality requires exponentially many.

\begin{lemma}[Few polynomial residue words]\label{b:cons-few-words}
Let \(d\ge2\), \(g\ge1\), and \(\ell\ge1\) be integers. Let
\(\mathcal W_g(\ell)\) be the words
\((\lfloor G(j)\rfloor\bmod d)_{0\le j<\ell}\), as \(G\) ranges
over all real polynomials of degree at most \(g\). Then
\[
       |\mathcal W_g(\ell)|
                   \le\bigl(7d\ell(\ell+1)^g\bigr)^{g+1}.
\]
\end{lemma}
\begin{proof}
Write \(G(x)=\sum_{i=0}^g c_i\binom xi\). At integer \(j\ge0\),
reducing any \(c_i\) modulo \(d\) changes \(G(j)\) by a multiple
of \(d\). We may therefore take \(c_i\in[0,d)\). Since
\(\sum_{i=0}^g\binom ji\le(j+1)^g\) for \(g\ge1\), all values
under consideration lie in \([0,d(\ell+1)^g]\). The word is
determined by the signs, including zero, of at most
\[
                        M=\ell\bigl(2d(\ell+1)^g+1\bigr)
\]
affine functions \(G_c(j)-k\), with integral \(k\).

The number $H(M,a)$ of sign vectors of $M$ affine hyperplanes
in $\R^a$, including lower-dimensional faces, satisfies
\[
 H(M,a)\le H(M-1,a)+2H(M-1,a-1),\qquad H(0,a)=H(M,0)=1.
\]
Indeed a new hyperplane replaces each crossed face by two pieces
and its intersection, adding two; the intersections belong to its
induced arrangement. Induction therefore gives
$H(M,a)\le\sum_{i=0}^a2^i\binom Mi\le(2M+1)^a$,
also for degenerate arrangements.
Taking \(a=g+1\) and using
\(2M+1\le7d\ell(\ell+1)^g\) proves the lemma.
\end{proof}

\begin{corollary}[Growing output moduli]\label{b:cor-growing-moduli}
Fix \(F,q,\ell\) and \(A>0\). There is \(c_A>0\) such that,
uniformly over \(\gcd(m,q-1)=1\) and
\[
             2\le m\le c_A\sqrt{\log N/\log\log N},
\]
every word of length \(\ell\) has count
\(Nm^{-\ell}(1+O((\log N)^{-A}))\), and at prime starts count
\(\pi(N)m^{-\ell}(1+O((\log N)^{-A}))\).
Every such word has an integer start and a prime start at most
\(\exp(Cm^2\log(2m))\), with \(C\) depending only on \(F,q,\ell\).
If \(F=P\) is integer-valued, the same bound for an integer start
holds for any \(m\ge2\) whenever the conditions
\(P(n+j)\equiv a_j\pmod{\gcd(m,q-1)}\), \(0\le j<\ell\),
are simultaneously solvable.
\end{corollary}

\subsection{Thue--Morse and two dependent bases}
\label{main:thue-morse-pair}

The bases two and four show Lemma~\ref{b:mb-class} in the smallest case.
Put $t_2(v)=(-1)^{s_2(v)}$ and $t_4(v)=(-1)^{s_4(v)}$. For a base-four
digit $d\in\{0,1,2,3\}$
and $(\theta_2,\theta_4)\in\{0,1/2\}^2$, the combined weights are
\[
        w_d=\theta_2s_2(d)+\theta_4d,
\]
and $\e(\theta_2s_2(v)+\theta_4s_4(v))=\chi_w(v)$ for every $v$.
Table~\ref{tab:thue-morse-dependent-bases} gives their carry defects,
with $w_4=w_1$; the script \texttt{dependent\_bases.py} reproduces the
entries.

\begin{table}[htbp]
\centering
\caption{The combined base-four table for binary residues in bases two and four.}
\label{tab:thue-morse-dependent-bases}
\begin{tabular}{@{}ccc@{}}
\toprule
$(\theta_2,\theta_4)$ & $(\chi_w(0),\chi_w(1),\chi_w(2),\chi_w(3))$ & $D(w)$\\
\midrule
$(0,0)$ & $(1,1,1,1)$ & $0$\\
$(0,\tfrac12)$ & $(1,-1,1,-1)$ & $\tfrac12$\\
$(\tfrac12,0)$ & $(1,-1,-1,1)$ & $\tfrac12$\\
$(\tfrac12,\tfrac12)$ & $(1,1,-1,-1)$ & $\tfrac12$\\
\bottomrule
\end{tabular}
\end{table}

In every nonzero Fourier row the defect is $1/2$.
A nonzero frequency array for a word of length $\ell$ has such a row
at some position. Hence, for prescribed
$a_j,b_j\in\{0,1\}$,
\begin{align*}
 \#\{n\le N:s_2(n_j)\equiv a_j,\ s_4(n_j)\equiv b_j\ (2),\ j<\ell\}
       &=N4^{-\ell}+O(N^{1-\eta}),\\
 \#\{p\le N:s_2(p_j)\equiv a_j,\ s_4(p_j)\equiv b_j\ (2),\ j<\ell\}
       &=\pi(N)4^{-\ell}+O(N^{1-\eta}/\log N),
\end{align*}
where $n_j=P(n+j)$, $p_j=P(p+j)$ and $P$ is any fixed integer-valued
polynomial of degree at least two with positive leading coefficient.
Thus the words of $t_2$ and $t_4$ along $P$ are independent, although both
are read from the same binary expansion. At affine inputs this holds for
words of length one only (Remark~\ref{b:thue-morse-affine}).

\subsection{A finite example: Rudin--Shapiro}

Here the automatic output records adjacent pairs of digits rather
than their sum. The normality criterion, Theorem~\ref{b:automatic-normality},
averages the outputs over orbits
of a finite permutation group $K$. Its definitions, including the
frames of minimal images and their transition permutations $g(U,d)$,
are in Section~\ref{b:automatic-structure}. In this example the whole
calculation has four rows.

\begin{corollary}[Rudin--Shapiro]\label{b:rudin-shapiro}
Let $r(y)$ be the parity of the number of overlapping occurrences
of $11$ in the binary expansion of $y$. For every \(F\) in \eqref{b:inputs},
$r(\lfloor F(n)\rfloor)$ is normal, and its words are uniform at prime
starts, with a power error for each fixed word.
\end{corollary}

\begin{proof}
Use states $(p,c)\in\{0,1\}^2$, start $(0,0)$, output $p$, and
$\delta_0(p,c)=(p,0)$, $\delta_1(p,c)=(p\mathbin\oplus c,1)$.
The minimal images are $U_c=\{(0,c),(1,c)\}$; take $z=0$ and
$V=U_0$. The script \texttt{rudin\_shapiro.py} reproduces the table
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$U$ & $d$ & $U d$ & $g(U,d)$\\\midrule
$U_0$ & $0$ & $U_0$ & $1$\\
$U_0$ & $1$ & $U_1$ & $1$\\
$U_1$ & $0$ & $U_0$ & $1$\\
$U_1$ & $1$ & $U_1$ & $\tau$\\
\bottomrule
\end{tabular}
\end{center}

where $\tau$ exchanges the two frame states. Hence
$G=K_1=K=\{1,\tau\}$ and $D=D_0=1$.
Every orbit contains one output of each kind, so every law
\eqref{b:aut-test} is uniform. Theorem~\ref{b:automatic-normality} applies.
\end{proof}

At the square input, normality and a power error were
proved by M\"ullner: Definition~1.1 and Theorem~1.4 of
\cite{MuellnerRS} apply to the binary block function $F(x,y)=xy$,
and Theorem~1.6 with Lemma~1.7 gives the word error.
The two coprimality hypotheses there hold because $q-1=1$
and the value one occurs.
For integer-valued cubic polynomials, normality without a rate is also
claimed in Chen's preprint \cite[Theorem~1.1]{chen2026b}, which covers
every non-coboundary binary finite-range rule.

\subsection{An exact digit sum}

\begin{theorem}[One-place local limit]\label{b:thm-llt-statement}
Let \(q\ge2\) and let \(P\) be an integer-valued polynomial of
degree \(g\ge2\) with positive leading coefficient. Fix a progression
\(\mathcal P\), and take \(h=1\) or \(h=\mathbf1_{\rm prime}\).
Write \(B_h(N)=N\) or \(\pi(N)\), respectively, and put
\[
 L=g\log_qN,\quad\mu_q=(q-1)/2,\quad v_q=(q^2-1)/12,\qquad
 R_{h,k}(N)=\sum_{\substack{n\le N,\ n\in\mathcal P\\P(n)\equiv k\ (q-1)}}h(n).
\]
Then, uniformly for integers \(k\),
\begin{align}\label{b:llt-formula-statement}
 \sum_{\substack{n\le N,\ n\in\mathcal P\\s_q(P(n))=k}}h(n)
 ={}&\frac{(q-1)R_{h,k}(N)}{\sqrt{2\pi v_qL}}
       \exp\left(-\frac{(k-\mu_qL)^2}{2v_qL}\right)
       +O\left(B_h(N)\frac{(\log L)^4}{L}\right).
\end{align}
Negative initial values are omitted. For \(q=2\) the congruence is void.
\end{theorem}

For squares and $q\ge3$ a local limit theorem is due to Morgenbesser
\cite{MorgenbesserThesis}; all strongly $q$-additive functions along squares,
also for $q=2$, are treated in \cite[Theorem~1.1]{squareslocal}.
The proof in Section~\ref{b:local-limit-section} uses
Theorem~\ref{b:digital-estimate}
only for frequencies outside a shrinking neighborhood of the inactive
ones. A comparison of a logarithmic number of digit moments handles
those neighborhoods.

\begin{remark}[Large binary digit sums]\label{b:binary-attainment}
For $q=2$, every sufficiently large integer $k$ occurs as $s_2(P(n))$ with
a positive integer $n$ and as $s_2(P(p))$ with a prime $p$. Indeed, take
all positive integers in Theorem~\ref{b:thm-llt-statement}. Then
\(R_{h,k}(N)=B_h(N)+O(1)\). For \(N=\lfloor2^{2k/g}\rfloor\) one has
\(\mu_2L=k+o(1)\), so the main term is asymptotic to
\(B_h(N)/\sqrt{2\pi v_2L}\). The error is smaller by a factor
\(O((\log L)^4/\sqrt L)\), and both counts are positive for large \(k\).
\end{remark}

\subsection{Polynomial times in automatic systems}
\label{b:automatic-statements}

In Theorem~\ref{thm:integer-words}, the word positions are evaluated at
$F(n),F(n+1),\ldots$. For a cylinder in an automatic system, the positions
are $P(n),P(n)+1,\ldots$:
\[
 \begin{array}{c|ccc}
 &0&1&2\\\hline
 \text{word of the sampled sequence}&n^2&(n+1)^2&(n+2)^2\\
 \text{cylinder sampled at a square}&n^2&n^2+1&n^2+2.
 \end{array}
\]
The first row produces uniform words. In the second row there can be exact
relations between consecutive letters; the conclusions are orthogonality
of every observable to the M\"obius function and the existence of its
prime mean.

Let $a=(a_1,\ldots,a_t)$, where $a_i$ is automatic to the integer
base $q_i\ge2$. This means the output of a finite deterministic
automaton on the usual representation of the argument, with one fixed
direction of reading. The output alphabets are finite. Let $X_a$ be the
one-sided orbit closure with shift $T$ and define
\[
 \osc_f(H)=\sup\{|f(x)-f(y)|:x,y\in X_a,\ x_{[0,H)}=y_{[0,H)}\}.
\]
In the automatic statements below, $P$ is a fixed
polynomial mapping the positive integers to $\N_0=\{0,1,2,\ldots\}$. Then
$BP\in\Z[x]$ for $B=(\deg P)!$, by the finite-difference formula on
consecutive integers, and a nonconstant $P$ has positive leading
coefficient.

\begin{theorem}[Uniform polynomial orthogonality]\label{thm:automatic-orbit}
For every continuous $f:X_a\longrightarrow\C$,
\[
 \sup_{x\in X_a}\sup_{I\subset[1,X]}
 \left|\sum_{n\in I}\mu(n) f(T^{P(n)}x)\right|=o_f(X).
\]
The inner supremum is over intervals. This also holds with Liouville's
function. No coprimality or independence condition is imposed on the
bases.
\end{theorem}

\begin{corollary}[Using Dirichlet GRH]\label{cor:automatic-rate}
There are $\kappa,\eta,C>0$ depending only on the presentations and $P$
such that the preceding supremum is at most
\[
 C\|f\|_\infty X^{1-\eta}+X\,\osc_f(\lfloor X^\kappa\rfloor)
 \qquad (X\ge2).
\]
In particular the saving is a power of $X$ for bounded functions of the
first $\lfloor X^\kappa\rfloor$ coordinates.
For a fixed $k\ge0$ the same bound, with constants depending also
on $k$, holds for
\[
 \sum_{n\in I\cap\mathcal P}u(n)\e(Q(n))f(T^{P(n)}x),\qquad
 u\in\{\mu,\Liou\},
\]
uniformly over arithmetic progressions $\mathcal P$ and real
polynomials $Q$ of degree at most $k$.
\end{corollary}

For a bounded automatic $a$ in one base, let $b_{r,R}$ denote the limit
of its averages over $r\bmod R$, if it exists. We call $a$ primitive if
it has a strongly connected presentation reading from the most significant
end whose initial state is fixed by zero.

\begin{theorem}[Prime means]\label{thm:automatic-prime}
Suppose $P$ is nonconstant, $a$ is a single scalar automatic sequence and
all $b_{r,R}$ exist. For primitive $a$ they exist by
Lemma~\ref{b:aut-primitive-means}. For $x\in X_a$ there
is a constant $c_x$ such that
\[
 \sum_{n\le X}\Lambda(n)x_{P(n)}=Xc_x+o(X).
\]
The error is uniform in $x$. For primitive $a$ the same holds for
$f(T^{P(n)}x)$ with every fixed continuous $f$, with a constant $c_x(f)$.
\end{theorem}

\begin{corollary}[Using Dirichlet GRH]\label{cor:automatic-prime-rate}
The errors of Theorem~\ref{thm:automatic-prime}, for the coordinate and for
fixed cylinder functions, are $O(X^{1-\eta})$ for some $\eta>0$.
In both cases the sum over primes without logarithmic weights has main
term $\pi(X)c_x$ or $\pi(X)c_x(f)$ and error $O(X^{1-\eta'}/\log X)$ with
some $\eta'>0$.
\end{corollary}

\subsection{Fixed aperiodic weights and the affine boundary}

A function $a:\N_0\to\C$ is strongly $q$-multiplicative if $a(0)=1$ and
$a(qn+r)=a(n)a(r)$ for $0\le r<q$. The orbit closure of a bounded one is
taken in the product of closed unit discs. The next theorem is
qualitative: the weight $u$ is fixed, and there is no rate uniform over a
class of weights.

\begin{theorem}\label{b:aperiodic-orbit}
Let $a$ be any finite tuple of automatic sequences in arbitrary integer
bases and $X_a$ its one-sided orbit closure. Alternatively let $a$ be
a single bounded strongly $q$-multiplicative sequence with its compact
disc alphabet. For every aperiodic bounded multiplicative $u$, every
fixed polynomial $P:\N\to\N_0$ on the positive integers and
$f\in C(X_a)$,
\[
 \sup_{x\in X_a,\ I\subseteq[1,X]}
  \left|\sum_{n\in I}u(n)f(T^{P(n)}x)\right|=o_{u,f}(X).
\]
Here $I$ ranges over intervals. The proof does not use Dirichlet GRH.
\end{theorem}

The hypothesis on the means of $u$ along progressions is necessary, since
the indicator function of a progression is itself automatic.

For automatic $a$, both theorems also hold on two-sided orbit closures. Let
$X_a^{\pm}$ be the set of two-sided sequences whose finite words all occur
in $a$, with left shift $S$. For $x\in X_a^{\pm}$ and $H\ge0$, the sequence
$y=(x_{m-H})_{m\ge0}$ lies in $X_a$ and $(S^kx)_{[-H,H]}=(T^ky)_{[0,2H]}$
for $k\ge0$. Since continuous functions on $X_a^{\pm}$ are uniform limits of
functions of $x_{[-H,H]}$, Theorems~\ref{thm:automatic-orbit}
and~\ref{b:aperiodic-orbit} hold on $X_a^{\pm}$, with the supremum over
$x\in X_a^{\pm}$. For a primitive substitution $\theta$ of constant length at
least two, the two-sided subshift $X_\theta$ equals $X_w^{\pm}$ for a
one-sided automatic fixed point $w$ of a power of $\theta$
\cite[\S2]{lemanczykmuellner2020}.
With $P(n)=n$, Theorem~\ref{b:aperiodic-orbit} shows that the orthogonality in
\cite[Theorem~0.1]{lemanczykmuellner2020} is uniform in the point
$x\in X_\theta$ for every bounded aperiodic multiplicative $u$. This was left
open at the end of \cite[\S8]{lemanczykmuellner2020}, where uniformity is
proved for $u$ satisfying the short-interval condition~(4) of that paper.

\begin{remark}[Thue--Morse and the affine boundary]
\label{b:thue-morse-affine}
The restriction to one position in the affine clause of
Theorem~\ref{thm:integer-words} is necessary.
For $t(n)=(-1)^{s_2(n)}$ put
$C_k=2^{-k}\sum_{0\le n<2^k}t(n)t(n+1)$. The recursions
$t(2n)=t(n)$ and $t(2n+1)=-t(n)$ give $C_0=-1$ and
$C_{k+1}=-(1+C_k)/2$: the even summands are $-1$, while the
odd summands are $-t(n)t(n+1)$. Hence
\[
 \frac1{2^k}\sum_{0\le n<2^k}t(n)t(n+1)
       =-\frac13-\frac23(-1/2)^k,
\]
with limit $-1/3$, whereas uniform frequencies of the two-letter words
would give zero.
\end{remark}

\subsection{Densities along Piatetski--Shapiro inputs}
\label{b:adm-statements}

For a sequence $u$ on a finite alphabet, a letter $\alpha$, and
nonnegative integers $(n_\ell)_{\ell\ge1}$ put, as in
\cite[Theorem~1.1]{adm2022},
\[
 d(u(n_\ell),\alpha)=\lim_{x\to\infty}
   \frac{\#\{1\le\ell\le x:u(n_\ell)=\alpha\}}{x},\qquad
 d_{\log}(u(n_\ell),\alpha)=\lim_{x\to\infty}\frac1{\log x}
   \sum_{1\le\ell\le x}\frac{\ind_{u(n_\ell)=\alpha}}{\ell},
\]
whenever the limits exist. For $n_\ell=\ell$ these are the density and the
logarithmic density of $\alpha$ in $u$. For an automatic sequence $a$ every
$d_{\log}(a(n),\alpha)$ exists \cite[Lemma~3.5]{adm2022}, whereas
$d(a(n),\alpha)$ need not exist; the leading digit in a base $q\ge3$ is an
example.

For $1<c<7/5$, Deshouillers, Drmota and Morgenbesser proved that the
logarithmic densities of $a(\lfloor n^c\rfloor)$ are those of $a(n)$, and
that the densities exist simultaneously and then agree \cite{ddm2012}.
Adamczewski, Drmota and M\"ullner conjectured the same for all $c\in(1,2)$
\cite[Conjecture~1.7]{adm2022}. For synchronizing automatic sequences and
every nonintegral $c>1$, Deshouillers, Drmota, M\"ullner, Shubin and
Spiegelhofer proved that the letter frequencies along both
$\lfloor n^c\rfloor$ and $\lfloor p_\ell^c\rfloor$ exist and agree with those
of the original sequence \cite[Theorem~1.1 and Corollary~1.5]{ddmss2025}.
They expect a corresponding result for general automatic sequences.

\begin{corollary}[Automatic sequences along $\lfloor\lambda n^c\rfloor$]
\label{cor:adm-densities}
Let $a$ be an automatic sequence on a finite alphabet, let $\alpha$ be
a letter, and let $\lambda>0$ and $c>1$ with $c\notin\Z$. Write $p_\ell$
for the $\ell$th prime.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The logarithmic densities
$d_{\log}(a(\lfloor\lambda\ell^c\rfloor),\alpha)$ and
$d_{\log}(a(\lfloor\lambda p_\ell^c\rfloor),\alpha)$ exist and are
equal to $d_{\log}(a(n),\alpha)$.
\item The density $d(a(\lfloor\lambda\ell^c\rfloor),\alpha)$ exists if
and only if $d(a(n),\alpha)$ exists, and then the two are equal.
\item The density $d(a(\lfloor\lambda p_\ell^c\rfloor),\alpha)$, that
is, the limit of $\#\{p\le x:a(\lfloor\lambda p^c\rfloor)=\alpha\}/\pi(x)$,
exists if and only if $d(a(n),\alpha)$ exists, and then the two are
equal.
\item Put
\[
 \Sigma_\alpha(N)=\frac1{c\lambda^{1/c}}
  \sum_{\substack{1\le m\le\lambda N^c\\a(m)=\alpha}}m^{1/c-1}.
\]
Then, as $N\to\infty$,
\begin{align*}
 \#\{n\le N:a(\lfloor\lambda n^c\rfloor)=\alpha\}
   &=\Sigma_\alpha(N)+o(N),\\
 \#\{p\le N:a(\lfloor\lambda p^c\rfloor)=\alpha\}
   &=\frac{\pi(N)}N\,\Sigma_\alpha(N)+o(\pi(N)).
\end{align*}
\end{enumerate}
In particular \cite[Conjecture~1.7]{adm2022} holds, and it holds for
every nonintegral $c>1$. The proof does not use Dirichlet GRH.
\end{corollary}

The proof is in \S\ref{b:adm-section}. Part~(iv) describes the counts also
when the densities do not exist. Near $m$ the sequence
$\lfloor\lambda n^c\rfloor$ has density $m^{1/c-1}/(c\lambda^{1/c})$. Up to an
error $o(N)$ it meets the set $\{m:a(m)=\alpha\}$ as often as a random set of
integers with this density would.

The proof uses that $\lfloor\lambda n^c\rfloor$ is equidistributed modulo
every fixed integer, also at primes
(Corollary~\ref{b:power-phase-cylinders}). For polynomial inputs the equality
of densities can fail. The letter $1$ in the paperfolding sequence has
density $1/2$ and density $1$ along the squares
\cite[Examples~9.3 and~9.6]{adm2022}. For primes, part~(iii) extends
\cite[Corollary~1.5]{ddmss2025} from synchronizing to all automatic
sequences; it gives no rate.

\subsection{How the comparison works}

The proofs are in Appendix~\ref{app:integer}. For an automaton, a word of
minimum rank maps each minimal image bijectively onto another. Choosing
frames identifies these bijections with elements of a finite permutation
group. The normal subgroup generated by
changes of the entering image and by the elementary carry relations
splits the output into an orbit average and a centered remainder.
The orbit average is an explicit finite-state function, which carries the
congruence information. The remainder contracts in one selected window.

The proof of this contraction must isolate a carry at a single vertex of
a difference cube, since a diagonal action at several vertices can have
invariant vectors although each separate centered representation has none.
Lemma~\ref{b:two-slopes} therefore compares inputs with identical outgoing
images and carries, takes their left quotients, and cancels all other
vertices in a specified order. It treats one slope, which is needed for
Type~II averages, and two fixed coprime slopes, which occur in K\'atai's
argument, together.

For orbit points there is a further issue: a finite prefix of a very far
shift can have an arbitrarily long digit expansion.
Lemma~\ref{b:integer-conversion} replaces the needed finite output word by
an occurrence whose position is comparable to the sampled range. A two-end
approximation (\S\ref{b:two-ends}) then confines
its structured value to finitely many progression intervals. For a
growing cylinder, one addition transformation reads the
whole cylinder at once (Lemma~\ref{b:z1-cylinder}). This gives one common
exponent for all bounded tables of width at most $X^\kappa$.

The prime main term requires a separate convergence argument.
If $b_{r,R}$ is the ordinary mean on a residue class, prime sampling
weights the reduced classes rather than all classes. At a finite
resolution this gives a finite average over reduced classes, and the
two-end comparison makes these averages uniformly Cauchy. The limiting
constant may depend on the orbit point.

\section{Pisot numeration, finite readings, and local laws}\label{sec:pisot}

\subsection{The systems and their scores}\label{main:pisot-systems}

Let $\beta>1$ be a nonintegral Pisot number: an algebraic integer whose
other conjugates have modulus less than one. Write $f_\beta$ for its
monic minimal polynomial, $d$ for its degree, and put
\[
       D_\beta=|f_\beta(1)|,\qquad
       N_\beta=|\operatorname{Norm}(\beta)|.
\]
The greedy digits of a real $t\ge0$ are denoted by $e_i(t)$, $i\in\Z$, and
the remainder at height $l$ by $r_l(t)=\sum_{i<l}e_i(t)\beta^{i-l}\in[0,1)$.
For an integer $v\ge0$ the digits at $i\ge0$ form a finite word, and the
digits at $i<0$ are eventually periodic. Write $j(v)\ge0$ for the least
depth at which $r_{-j(v)}(v)$ is periodic under the greedy map, and
$C(v)=r_{-j(v)}(v)$ for this entry state. The entry states form a finite
set (Lemma~\ref{c:preperiod-entry}). We use six systems.

\begin{description}[leftmargin=\parindent]
\item[(P) Positive digits] The word $(e_i(v))_{i\ge0}$, with score
$z_+(v)=\sum_{i\ge0}e_i(v)$.

\item[(V) Preperiod] The word $(e_i(v))_{i\ge-j(v)}$ with a radix marker
and the entry state $C(v)$ as a terminal symbol. Its score is
\begin{equation}\label{eq:main-preperiod-score}
       z_\lambda(v)=\sum_{i\ge-j(v)}e_i(v)+\lambda(C(v)),
\end{equation}
where $\lambda$ is a fixed integer table on the entry states. The digit at
the entry depth is included. A terminating expansion has entry state
zero, so $\lambda(0)=0$ gives its entire digit sum.

\item[(Q) Quadratic units] Here $\beta^2=a\beta+1$ with $a\ge1$, or
$\beta^2=a\beta-1$ with $a\ge3$. Every integer $v\ge0$ has a finite greedy
expansion (Lemma~\ref{c:quadratic-finiteness}). The system is this
complete finite word, and its score $S(v)$ is the sum of all its digits.

\item[(R) Trace ranks] Order the legal words of the expansion in base
$\beta$ lexicographically, with fixed positive integral multiplicities at
the terminal states, and give each integer $v\ge0$ the word of rank $v$.
Its place values $G_i$ must satisfy the exact eventual identity
\begin{equation}\label{eq:main-trace-ranks}
           G_i=\operatorname{Tr}(c\beta^i)
                    \quad(i\ge i_0),\qquad c\in\Q(\beta)_{>0}.
\end{equation}
An asymptotic formula $G_i\sim c\beta^i$ does not suffice. The score $z_G$
is the sum of the rank digits plus a fixed integral table of the terminal
state.

\item[(O) Ostrowski] For $\alpha=[0;a_1,a_2,\ldots]\in(0,1)$ with
$a_i\le A$ for a fixed $A$, the digits satisfy
\[
 v=\sum_{i\ge0}d_i(v)q_i,\qquad
 0\le d_0<a_1,\quad 0\le d_i\le a_{i+1},\quad
 d_i=a_{i+1}\Longrightarrow d_{i-1}=0,
\]
where $q_i$ are the convergent denominators. The score is
$z_\alpha(v)=\sum_id_i(v)$. Put
$d_\alpha=\gcd\{a:a_i=a\text{ infinitely often}\}$. The character estimate
for $z_\alpha$ also requires
\begin{equation}\label{eq:main-ostrowski-density}
 \gcd\{a:a_i=a\text{ with positive lower density}\}=d_\alpha,
\end{equation}
which holds, for example, for every eventually periodic continued fraction.

\item[(M) Morphic words] Let $\tau$ be a substitution and $\pi$ a word
morphism, possibly erasing, such that the nested prefixes defining
$w=\pi\tau^\infty(a_*)$ have unbounded length. The word $w$ belongs to (M)
if there are a Pisot number $\beta$, which may here be an integer $k\ge2$,
an index $i_0$ and numbers $c_b\in\Q(\beta)$ with
$|\pi\tau^i(b)|=\operatorname{Tr}(c_b\beta^i)$ for all $i\ge i_0$ and all
letters $b$ reachable from $a_*$.
\end{description}

A \emph{finite-state output} on one of the systems (P), (V), (Q), (R), (O)
is a sequence $a(v)$ obtained by reading the word of $v$ with a fixed
deterministic finite automaton with output, in either direction. Leading
zeros are ignored, and the value $a(0)$ may be prescribed. In (R) the
automaton also reads the terminal state and copy. We write $X_a$ for the
one-sided orbit closure of $a$ under the shift $T$. A cylinder is a
function of finitely many coordinates. In part (i) of the following
theorem, a score whose argument $P(n+j)+b_j$ is negative is set to zero;
this concerns finitely many $n$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.39\linewidth}p{.36\linewidth}p{.16\linewidth}@{}}
\toprule
System and hypothesis & Score $z$ & $D_z$\\
\midrule
(P), every nonintegral Pisot $\beta$ & $z_+$ & $D_\beta$\\
(V), $d\ge3$ or $N_\beta>1$ & $z_\lambda$, \eqref{eq:main-preperiod-score} & $D_\beta$\\
(Q), $\beta^2=a\beta+1$, $a\ge1$ & $S$ & $a$\\
(Q), $\beta^2=a\beta-1$, $a\ge3$ & $S$ & $2(a-2)$\\
(R), \eqref{eq:main-trace-ranks} & $z_G$ & $D_\beta$\\
(O), \eqref{eq:main-ostrowski-density} & $z_\alpha$ & $d_\alpha$\\
\bottomrule
\end{tabular}
\caption{The scores of Theorem~\ref{master:C}(i). Frequencies $\theta$
with $D_z\theta\in\Z$ need a separate main term
(Section~\ref{main:pisot-resonances}), which may vanish.}
\label{tab:numeration-scores}
\end{table}

\begin{maintheorem}[Numeration, polynomial orbits, and prime means]
\label{master:C}
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $(z,D_z)$ be a row of Table~\ref{tab:numeration-scores}. Fix an
integer-valued polynomial $P$ of degree $s\ge1$ with positive leading
coefficient, a finite nonempty set $S\subset\Z_{\ge0}$ with $|S|=1$ when
$s=1$, and a maximum twist degree $k$. Then for some $c>0$,
\begin{equation}\label{eq:main-pisot-character}
 \begin{split}
 &\left|\sum_{n\in I\cap\mathcal P}h(n)
  \e\!\left(Q(n)+\sum_{j\in S}\theta_jz(P(n+j)+b_j)\right)\right|\\
 &\hspace{20mm}\ll X\log^6(2X)
                   X^{-c\max_j\|D_z\theta_j\|_{\T}^{2}} ,
 \end{split}
\end{equation}
uniformly over $I\subseteq[1,X]$, all arithmetic progressions
$\mathcal P$, all integer shifts $b_j\ge0$, all real $\theta_j$, all real
polynomials $Q$ of degree at most $k$, and $h\in\mathcal H$. This estimate
does not use Dirichlet GRH.

\item Let $a$ be a finite-state output on (P), (V), (Q), (R), or on (O)
with eventually periodic partial quotients, or let $a$ be a word in (M).
For every cylinder $F$ on $X_a$, every integer-valued polynomial $P$
nonnegative on the positive integers and every $k\ge1$ there is $\eta>0$
such that, using Dirichlet GRH,
\begin{equation}\label{eq:main-pisot-orbit}
 \sup_{x,I,\mathcal P,Q}
 \left|\sum_{n\in I\cap\mathcal P}u(n)\e(Q(n))F(T^{P(n)}x)\right|
                    \ll_F X^{1-\eta},\qquad u\in\{\mu,\Liou\}.
\end{equation}
The supremum is over $x\in X_a$, intervals $I\subseteq[1,X]$, arithmetic
progressions $\mathcal P$, and real polynomials $Q$ of degree at most $k$.
Moreover, for every continuous $F$ on $X_a$,
\[
 \sup_{x\in X_a,\ I\subseteq[1,X]}
 \left|\sum_{n\in I}u(n)F(T^{P(n)}x)\right|=o(X)
\]
for every bounded multiplicative $u$ with mean zero on every fixed
arithmetic progression; for (V) this is asserted for $u\in\{\mu,\Liou\}$.
Both assertions also hold on the two-sided language system of $a$,
uniformly in its points, and on its continuous factors, the first one
for cylinders of subshift factors.

\item Let $a$ be a finite-state output on (P), (Q), (R), or on (O) with
eventually periodic partial quotients. Suppose that the ordinary mean of
each cylinder on every fixed arithmetic progression exists; this holds
for every word-morphism image of a point in a primitive substitution
subshift, including erasing morphisms with infinite output. For
nonconstant $P$, every continuous observable has a prime mean at
polynomial times, uniformly over $X_a$. For fixed cylinders the von
Mangoldt error saves a power using Dirichlet GRH, and the prime mean is
the reduced-class limit \eqref{eq:main-pisot-prime-constant} below.
\end{enumerate}
\end{maintheorem}

The constants depend on the fixed data. Part (ii) needs no progression
means. For a constant $P$ the prime limit in (iii) is $F(T^Px)$, by the
prime number theorem; the reduced-class formula is asserted only for
nonconstant $P$. All rates in \eqref{eq:main-pisot-orbit} concern fixed
cylinders: unlike Corollary~\ref{cor:automatic-rate}, no cylinder width
growing with $X$ is allowed, and continuous observables come without a
rate.

Part (i) is proved in Theorems~\ref{c:pisot-character},
\ref{c:rank-character}, \ref{c:ostrowski-character} and
\ref{c:quadratic-character}. In part (ii), the systems (P) and (R), and
more generally every regular trace-address system, are treated in
Theorem~\ref{c:finite-state-orbit}; (O) in
Corollary~\ref{c:ostrowski-automata}; (V) and (Q) in
Theorem~\ref{c:full-automata}; and (M) with a nonintegral $\beta$ in
Corollary~\ref{c:pisot-morphic}. For an integer $\beta=k\ge2$,
Theorem~\ref{c:trace-address} with $m=1$ makes the word $w$ $k$-automatic.
Then \eqref{eq:main-pisot-orbit} is the last assertion of
Corollary~\ref{cor:automatic-rate}, and the assertion for aperiodic
weights is Theorem~\ref{b:aperiodic-orbit}.
For a two-sided point $x$ and a finite sample with $0\le P(n)\le M$, the
block of $x$ on the support of the cylinder shifted by $[0,M]$ occurs in
$a$, so the sample is a one-sided sample at a point of $X_a$. The
one-sided bounds are uniform in that point, and a cylinder of a subshift
factor pulls back to a cylinder; continuous observables are approximated
by cylinders. Part (iii) is Theorem~\ref{c:finite-state-primes}, and
the progression means are Lemma~\ref{c:primitive-means}.

\subsection{Example: Zeckendorf digits}\label{main:zeckendorf-example}

The Zeckendorf expansion is the rank system (R) for the golden ratio
$\varphi=(1+\sqrt5)/2$: its legal words are the binary words without two
adjacent ones, and its place values are the Fibonacci numbers
$G_i=F_{i+2}$, beginning with $1,2$. By Binet's formula
$G_i=\operatorname{Tr}(c\varphi^i)$ for all $i\ge0$, with
$c=\varphi^2/\sqrt5\in\Q(\varphi)_{>0}$, and
$D_\varphi=|1-1-1|=1$. This is the case $k=2$ of
Corollary~\ref{c:multinacci}. Write $z(v)$ for the Zeckendorf digit sum.

Since $D_\varphi=1$, Theorem~\ref{master:C}(i) saves a power for every
frequency $\theta\notin\Z$, and Fourier inversion gives
\[
           \#\{n\le X:z(P(n))\equiv a\pmod m\}
                         =X/m+O_m(X^{1-c_m})
\]
for every integer-valued $P$ of degree $s\ge1$ with positive leading
coefficient. With $P(n)=n^2$ this answers \cite[Problem 3]{DMS}. The
same holds at primes, and for fixed residue words along $P(n+j)$ when
$s\ge2$.

The local law has an explicit finite model. State $0$ permits the next
digit to be zero or one; state $1$ forces a zero. These are the two cap
states $1$ and $\varphi^{-1}$, and the rule $c'/(\varphi c)$ of
Section~\ref{main:pisot-local-laws} gives the transition probabilities in
Table~\ref{tab:zeckendorf-chain}. The script
\texttt{zeckendorf\_chain.py} computes its entries and constants.

\begin{table}[htbp]
\centering
\caption{The two-state model for Zeckendorf digits, with $\varphi^2=\varphi+1$.
The reward is one on the transition from state $0$ to state $1$.}
\label{tab:zeckendorf-chain}
\begin{tabular}{@{}ll@{}}
\toprule
Object & Exact value\\
\midrule
Transition matrix & $P=\left(\begin{smallmatrix}\varphi^{-1}&\varphi^{-2}\\1&0\end{smallmatrix}\right)$\\
Stationary row & $\pi=(\varphi^2,1)/(\varphi^2+1)$\\
Marked Perron equation & $\lambda(z)^2-\varphi^{-1}\lambda(z)-\varphi^{-2}e^z=0$\\
Mean per digit & $\mu_z=(\varphi^2+1)^{-1}$\\
Variance per digit & $v_z=\varphi^3/(\varphi^2+1)^3$\\
\bottomrule
\end{tabular}
\end{table}

The stationary probability of the reward-one edge is
$\pi_0\varphi^{-2}=1/(\varphi^2+1)$. Mark that edge by $e^z$ and take
the simple eigenvalue $\lambda(z)$ through one. The quadratic equation in
the table gives
\[
 (2-\varphi^{-1})\lambda'(0)=\varphi^{-2},\qquad
 (2-\varphi^{-1})\lambda''(0)
       =\varphi^{-2}-2\lambda'(0)^2.
\]
Thus $(\log\lambda)'(0)=\mu_z$ and $(\log\lambda)''(0)=v_z>0$ are the
mean and variance per digit. Finite word ends change only the projection
factor and bounded terminal terms, not these two coefficients.

For a fixed integer-valued polynomial $P$ of degree $s\ge1$ with positive
leading coefficient, the local law \eqref{eq:main-pisot-llt} for (R) has
no resonance factor, since $D_\varphi=1$. At integer and at prime inputs
it says
\[
 \Pr_X(z(P(n))=k)
   =\frac{\exp(-(k-\mu_zL)^2/(2v_zL))}{\sqrt{2\pi v_zL}}
          +O((\log L)^{12}/L),\qquad L=s\log_\varphi X.
\]
Choose $X=\lfloor\varphi^{k/(s\mu_z)}\rfloor$ for an integer target
$k\to\infty$. Then $\mu_zL=k+o(1)$, the main term is of order $L^{-1/2}$,
and the relative error tends to zero. So for every sufficiently large $k$
there are an integer $n\le X$ and a prime $p\le X$ with
$z(P(n))=z(P(p))=k$.

The expansion of an integer in powers of $\varphi$ is a different
system, the case $a=1$ of (Q). For example $2$ has one Zeckendorf digit,
but $2=\varphi+\varphi^{-2}$ has two digits. Its local law
\eqref{eq:main-bergman-llt} below needs a model that also reads the
negative digits.

\subsection{Resonances}\label{main:pisot-resonances}

For a fixed modulus $m$, put $g=(m,D_z)$. Fourier inversion in
\eqref{eq:main-pisot-character} gives, on integer or prime starts,
\begin{equation}\label{eq:main-resonant-word}
 \begin{split}
 &\#\{n:z(P(n+j)+b_j)\equiv a_j\pmod m\ (j\in S)\}\\
 &\quad=\left(\frac gm\right)^{|S|}
    \#\{n:z(P(n+j)+b_j)\equiv a_j\pmod g\ (j\in S)\}
               +O_m(X^{1-c_m}).
 \end{split}
\end{equation}
The sampling interval and a fixed input progression may be kept. When
$g=1$, this is the uniform law. Otherwise the law modulo $g$ must be
evaluated in each system.

For \eqref{eq:main-preperiod-score} there is an exact identity
\[
 z_\lambda(v)\equiv v+\lambda(C(v))-\operatorname{ev}(C(v))
                                        \pmod{D_\beta},
\]
where $\operatorname{ev}:\Z[\beta]\to\Z/D_\beta\Z$ sends $\beta$ to one.
For the complete sum of a quadratic unit with $\beta^2=a\beta+1$, this
reduces to the input congruence $S(v)\equiv v\pmod a$. Positive digit
sums and trace ranks instead have finite polyhedral readings on a common
torus. Their laws modulo $g$ have a uniformly convergent limit over
moduli formed from powers of the norm; see
Propositions~\ref{c:pisot-resonance} and \ref{c:rank-resonance}, and
Corollary~\ref{c:quadratic-resonance} for $\beta^2=a\beta-1$. All
coordinates use the same torus point.

The Ostrowski formula shows why a finite preperiod matters. Choose $j_0$
after the last partial quotient not divisible by $d_\alpha$, and choose
$r_*,s_*\pmod{d_\alpha}$ with $r_*q_j+s_*p_j\equiv1$ at $j=j_0,j_0+1$.
For a finite arc function $C_0$ formed from the first $j_0$ digits, put
\[
 G_c(x)=r_*c+s_*\lfloor d_\alpha\{x\}+\alpha\rfloor
                         +C_0(d_\alpha x)\pmod{d_\alpha}.
\]
Then
\begin{equation}\label{eq:main-ostrowski-resonance}
                 z_\alpha(v)\equiv G_v(\alpha v/d_\alpha)
                                              \pmod{d_\alpha}.
\end{equation}
For a polynomial of degree $s$, the joint limiting law is obtained by
evaluating these functions on the common $s$-torus of its coefficients,
on input classes modulo $s!d_\alpha$.
Proposition~\ref{c:ostrowski-resonance} gives the formula and its power
error for all five weights in $\mathcal H$.

For example, $\alpha=[0;1,2,2,\ldots]$ has odd convergent denominators.
Consequently $z_\alpha(v)\equiv v\pmod2$, and the digit sum at every odd
prime is odd. For a purely periodic continued fraction whose partial
quotients are all divisible by $d_\alpha$, one may take $r_*=s_*=1$ and
no preperiod term; its one-input residue law is uniform for every
modulus.

\subsection{Multinacci digits}\label{main:multinacci}

The multinacci numeration systems are rank systems (R) whose place values
satisfy an exact trace identity from the start, so all hypotheses of the
rank and finite-state theorems can be checked directly.

\begin{corollary}[Multinacci ranks and finite-state outputs]
\label{c:multinacci}
For $k\ge2$ put $G_0,\ldots,G_{k-1}=1,2,\ldots,2^{k-1}$ and
$G_i=G_{i-1}+\cdots+G_{i-k}$ for $i\ge k$. The binary words with no $k$
consecutive ones represent every integer $v\ge0$ uniquely as
$v=\sum_i e_iG_i$. Let $\beta_k>1$ be the root of
$f_k(x)=x^k-x^{k-1}-\cdots-x-1$. Then $\beta_k$ is a Pisot unit, and the
rank character and finite-state theorems apply with $D=k-1$.

Let $P$ be integer-valued of degree at least one with positive leading
coefficient. On integers
or primes, every fixed residue of the digit sum at one polynomial input
has mass
\[
           \Pr_X(z_G(P(n)+b)\equiv r\pmod m)
                           =\frac1m+O_m(X^{-\eta_m}),
\]
uniformly in $b\ge0$. For words at several input positions, which
require $\deg P\ge2$, the law is that of
Proposition~\ref{c:rank-resonance}; it is uniform when $(m,k-1)=1$. In
particular both Tribonacci parity classes at one input have mass $1/2$,
also at polynomial prime inputs. Finite automata on these rank words
satisfy Theorem~\ref{c:finite-state-orbit}, and
Theorem~\ref{c:finite-state-primes} when the progression means exist.
\end{corollary}
\begin{proof}
The equation $1=\sum_{j=1}^k x^{-j}$ has a unique solution
$\beta_k\in(1,2)$.
For $1<r<\beta_k$ one has $r^k(2-r)>1$:
the function increases to its unique maximum at $2k/(k+1)$
and then decreases, taking the value one at $1$ and $\beta_k$.
On $|x|=r$, therefore,
$2|x|^k>|x|^{k+1}+1$.
Rouch\'e's theorem applied to
\[
                    (x-1)f_k(x)=x^{k+1}-2x^k+1
\]
shows that it has $k$ roots inside that circle.
Letting $r\downarrow1$, all roots of $f_k$ except $\beta_k$
have modulus at most one.
Equality in the triangle inequality at a unit-circle root of the
displayed polynomial forces $x^{k+1}=x^k=1$, hence $x=1$.
But $f_k(1)=1-k\ne0$, so all those moduli are strictly below one.
The polynomial is irreducible: any monic integer factor not containing
$\beta_k$ would have nonzero integer constant term of modulus less
than one, the product of its roots.  Its constant term is $-1$,
so $\beta_k$ is a unit.

The greedy expansion of one is the finite word $1^k$.
The cap recursion thus forbids exactly $k$ successive ones.
Equivalently, the maximal infinite permitted fractional word is
$(1^{k-1}0)^\infty$, of value one; every finite permitted suffix
has value strictly below one.
Hence the finite language is exactly the binary no-$k$-ones language.
Its length-$i$ completion counts are $2^i$ for $i<k$ and satisfy
the displayed recurrence thereafter, by the length of the initial
run of ones.  In lexicographic unranking, replacing a chosen digit
one by zero leaves exactly $G_i$ free lower completions.
Thus its rank is $\sum_i e_iG_i$, proving uniqueness and the asserted
integer representation.

Its generating function is
\[
             \sum_{i\ge0}G_i z^i
                       =\frac{1+z+\cdots+z^{k-1}}{1-z-\cdots-z^k}.
\]
Irreducibility shows that no denominator factor cancels.
Partial fractions give $G_i=\operatorname{Tr}(c\beta_k^i)$ for every
$i\ge0$, with $c\in\mathbb Q(\beta_k)$.
The coefficient at the positive root is positive, as follows directly
from the positive numerator and negative derivative of the denominator
at $\beta_k^{-1}$.
This verifies the hypothesis \eqref{c:rank-trace}.
Finally $G_0=1$, $G_1=2$, so
$H_0=\gcd(D,G_1-1,\ldots,G_{k-1}-1)=1$.
The norm is one, and \eqref{c:rank-congruence} proves the single-input
uniformity for every modulus.  The remaining assertions are
Theorems~\ref{c:rank-character}, \ref{c:finite-state-orbit}
and~\ref{c:finite-state-primes}.
\end{proof}

The local law adds attainment: every sufficiently large integer is the
Tribonacci digit sum of a polynomial evaluated at a prime
(Corollary~\ref{cllt:multinacci}). For several positions the law
modulo $g$ still uses the common torus; uniformity at one input does not
imply independence.

\subsection{Local laws}\label{main:pisot-local-laws}

Write
\[
             G(k;M,V)=\frac{\exp(-(k-M)^2/(2V))}{\sqrt{2\pi V}}.
\]
A local law estimates each point probability uniformly in the integer
target. Unlike a central limit theorem, its main term can force
attainment at primes.

For (P) and (R), fix $P$ of degree $s\ge1$ and $C_0>0$, and put
$L=s\log_\beta X$. On the integer or the prime sample, uniformly for
$0\le b\le C_0X^s$ and $k\in\Z$, Theorem~\ref{cllt:pllt} gives
\begin{equation}\label{eq:main-pisot-llt}
 \Pr_X(z(P(n)+b)=k)
   =D_\beta\Pr_X(z(P(n)+b)\equiv k\pmod{D_\beta})
             G(k;\mu_+L,\sigma_+^2L)
          +O\!\left(\frac{(\log L)^{12}}{L}\right).
\end{equation}
The sample is normalized by $\lfloor X\rfloor$ or $\pi(X)$; the boundedly
many negative inputs get the score zero. The constants $\mu_+>0$ and
$\sigma_+^2>0$ are the mean and asymptotic variance of the finite cap
chain: if a digit $j$ sends cap $c$ to $c'=\min(1,\beta c-j)$, the
transition probability is $c'/(\beta c)$, and the Poisson equation for
this chain gives the variance \eqref{cllt:pvariance}. The residue
probability in \eqref{eq:main-pisot-llt} may be replaced by its limiting
common-torus value within the same error, using Dirichlet GRH for the
prime sample.

For (O) under \eqref{eq:main-ostrowski-density}, take $L$ minimal with
$q_L\ge X^s$, and let $M_L,V_L$ be the mean and variance of the digit sum
of a uniform legal word of rank less than $q_L$. Both are of order $L$.
Theorem~\ref{cllt:o-llt} gives
\begin{equation}\label{eq:main-ostrowski-llt}
       \Pr_X(z_\alpha(P(n)+b)=k)
         =d_\alpha\rho_X(k)G(k;M_L,V_L)
                         +O((\log L)^9/L),
\end{equation}
where $\rho_X$ is the finite arc law from
\eqref{eq:main-ostrowski-resonance}, averaged with the input-class
probabilities. Eventually periodic partial quotients give a linear mean
and variance from the Perron root of the period transfer matrix. For
eventually periodic partial quotients with $d_\alpha=1$, this gives the
four analogues asked for in \cite[Problem 5]{DMS}, including the
small-frequency estimate and attainment of every sufficiently large
target at primes. The example $\alpha=[0;\overline{2,3}]$ lies outside
the Zeckendorf system.

For the golden ratio $\varphi=(1+\sqrt5)/2$, let $S_\varphi(v)$ count all
ones in the finite expansion of $v$, including the negative powers. This
is the score $S$ of (Q) with $a=1$. Theorem~\ref{cllt:bg} proves the four
analogues in \cite[Problem 6]{DMS} for this sum and every integer-valued
polynomial input. Its local law is
\begin{equation}\label{eq:main-bergman-llt}
 \Pr_X(S_\varphi(P(n))=k)
   =G(k;\mu_*L,v_*L)+O((\log L)^8/L),\qquad
                         L=s\log_\varphi X,
\end{equation}
with
\[
                 \mu_*=1-\frac{\sqrt5}{5},\qquad
                 v_*=\frac12-\frac{7\sqrt5}{50}.
\]
All residue classes are uniform, and every sufficiently large target
occurs at a prime polynomial input. The bound for all frequencies is the
case $a=1$ of Theorem~\ref{c:quadratic-character}, where $D_S=1$. The
constants $\mu_*,v_*$ come from a folded finite transducer, which also
gives the finite readings of the two halves of the expansion; its table
and characteristic polynomial are in Section~\ref{cllt:bergman-certificate},
and the script \texttt{golden\_ratio\_transducer.py} checks them. The
recognition of the golden-ratio parity sequence by finite automata is due
to Dekking and Shallit \cite{DekkingPhi,ShallitPhi}.

None of these local laws uses Dirichlet GRH. The shift range in
\eqref{eq:main-pisot-llt} and \eqref{eq:main-ostrowski-llt} is part of
the hypothesis, unlike the unrestricted shifts $b_j\ge0$ in
Theorem~\ref{master:C}.

\subsection{From a finite model to a point probability}
\label{a:local-tools}

A point probability requires three estimates at different
scales. A finite chain identifies the mean and variance and controls
high moments. Comparison of selected inner digits transfers those
moments to integer or prime inputs. A large-frequency bound then
makes Fourier inversion local near the resonances. The hypotheses of
these three steps are stated separately below, so they can be checked
for each reading without repeating any analytic argument.

The central comparison keeps a selector: in one application it is a
complex resonance character, in another an indicator of a residue
class. Its average can be zero. The inversion consequently works with
the original subprobability masses throughout. The arithmetic work
is concentrated in proving the moment comparisons and the full-torus
bound; Appendix~\ref{cllt:appendix} supplies those checks for the
Pisot, Ostrowski, block, mixed and complete golden-ratio models.

\begin{lemma}[One finite Markov estimate]\label{a:markov-moments}
Let a finite directed graph with nonempty vertex set have edge
probabilities $p(e)>0$ with row sums one, and suppose that its vertex transition matrix $P$ is primitive.
Give each edge $e:i\to j$ a fixed real reward $g(e)$. With stationary
row $\pi$, define
\[
 a_i=\sum_{e:i\to j}p(e)g(e),\qquad
 \mu=\pi a,\qquad (I-P)h=a-\mu\mathbf1,\quad \pi h=0,
\]
\begin{equation}\label{a:markov-variance}
 v=\sum_i\pi_i\sum_{e:i\to j}p(e)
                 \big(g(e)-\mu+h_j-h_i\big)^2.
\end{equation}
For $Z_n=\sum_{k=1}^n(g(e_k)-\mu)$ there are constants $C\ge1$,
$0<\rho<1$ and a fixed complex neighborhood of zero such that,
uniformly over all initial probability rows,
\begin{align}
 \E|Z_n|^{2r}&\le4(Cn)^r r! \qquad(n,r\ge1),
                                      \label{a:markov-even}\\
 \E\exp(zZ_n)&=(1+O(|z|))
       \exp\big(n(vz^2/2+O(|z|^3))\big)+O(|z|\rho^n).
                                      \label{a:markov-mgf}
\end{align}
The constants depend only on the finite graph and rewards. The variance
$v$ vanishes exactly when $g(e)-\mu=h_i-h_j$ on every edge.
\end{lemma}
\begin{proof}
Primitivity makes $I-P$ invertible on the $\pi$-mean-zero subspace.
Writing $X_k$ for the vertex after edge $k$ gives
\[
 Z_n=h_{X_0}-h_{X_n}+
       \sum_{k=1}^n\big(g(e_k)-\mu+h_{X_k}-h_{X_{k-1}}\big).
\]
The last summands are bounded martingale differences. If their absolute
values and the endpoint term are at most $A\ge1$, conditional convexity
bounds their real exponential moments by
$\cosh(Az)\le\exp(A^2z^2/2)$. Successive conditioning gives the tail
$2\exp(-u^2/(2nA^2))$ for their sum. Integrating this tail and including
the bounded endpoint term proves \eqref{a:markov-even}, for example
with $C=16A^2$.

Let $P(z)_{ij}=\sum_{e:i\to j}p(e)\exp(z(g(e)-\mu))$.
Its simple eigenvalue $\lambda(z)$ through one and its spectral
projection are analytic near zero. All other eigenvalues lie in a
fixed disc of radius $\rho<\inf|\lambda(z)|$ after shrinking that
neighborhood. The resolvent formula for the remaining powers gives
an error $O(|z|\rho^n)$: that part annihilates $\mathbf1$ at $z=0$.
The projection factor for any initial probability row is $1+O(|z|)$,
uniformly since there are finitely many starting vertices.
Differentiating the eigenvector equation with normalization $\pi b(z)=1$
gives $\lambda'(0)=0$ and $b'(0)=h$. Consequently
\[
 \lambda''(0)=\sum_i\pi_i\sum_{e:i\to j}p(e)
           \big((g(e)-\mu)^2+2(g(e)-\mu)h_j\big)=v.
\]
For the last equality expand \eqref{a:markov-variance}, use stationarity
and $(I-P)h=a-\mu\mathbf1$. Thus
$\log\lambda(z)=vz^2/2+O(|z|^3)$, proving
\eqref{a:markov-mgf}. Positivity of every $\pi_i p(e)$ proves the
last assertion directly from \eqref{a:markov-variance}.
\end{proof}

\begin{lemma}[Central comparison with a selector]
\label{a:central-comparison}
Let $X,Y$ be real random variables on possibly different probability
spaces, let $|\chi|\le1$ on the space of $X$, and let $|a|\le1$.
Let $r\ge1$ be an integer and $|\E\chi-a|\le\Delta_0$. Suppose
\[
 |\E(\chi X^j)-a\E Y^j|\le\Delta_j\quad(1\le j<2r),\qquad
 \E|Y|^{2r}\le M_{2r},\qquad
 |\E X^{2r}-\E Y^{2r}|\le\Delta_{2r}.
\]
Then, for every real $t$,
\begin{equation}\label{a:central-error}
 \big|\E(\chi\e(tX))-a\E\e(tY)\big|
 \le\Delta_0+\sum_{j=1}^{2r-1}\frac{(2\pi|t|)^j\Delta_j}{j!}
       +\frac{(2\pi|t|)^{2r}}{(2r)!}
                              (2M_{2r}+\Delta_{2r}).
\end{equation}
In particular, fix $K,M,C,c>0$ and let $L\to\infty$.
Suppose $M_{2r}\le4(CL)^r r!$. For any sufficiently large fixed
$C_1$, assume that the moment errors through $2r=2\lceil C_1\log L\rceil$
obey either
\[
 \Delta_j\le(CL)^j\exp(-c(\log L)^3)
 \quad\hbox{or}\quad
 \Delta_j\le L^{j/2}
       \exp\big(-c(\log L)^2/\log\log L\big).
\]
The same alternative must hold for the unweighted even moment.
Uniformly for $|t|\le T=K\sqrt{\log L/L}$, the left side of
\eqref{a:central-error} is $O(\Delta_0+|t|L^{-M})$.
When $a=\E\chi$ one takes $\Delta_0=0$.
For a fixed-dimensional vector the statement applies to each direction
$X=\sum_i b_iX_i$, $Y=\sum_i b_iY_i$, $|b_i|\le1$, provided all
displayed hypotheses hold uniformly in that direction.
\end{lemma}
\begin{proof}
Use the Taylor polynomial of $\exp(2\pi\mathrm itx)$ through degree
$2r-1$. Its integral remainder on the imaginary axis is bounded by
$(2\pi|tx|)^{2r}/(2r)!$. The constant term costs at most $\Delta_0$. Apply the
moment comparisons to the other polynomial terms, use $|\chi|,|a|\le1$
on the two remainders, and use the unweighted even moment for $X$.
This proves \eqref{a:central-error}, also when $a=0$.

For the stated consequence choose $r=\lceil C_1\log L\rceil$, where
$C_1$ depends on $K,M,C$ and is large enough that
$(4\pi^2 eCK^2/C_1)^r\le L^{-M-3}$.
The model remainder is at most
$8(4\pi^2 eCLT^2/r)^r(|t|/T)^{2r}$, hence is
$O(|t|L^{-M})$. In the first error regime the finite Taylor sum,
after taking out $|t|$, has size
$\exp(O((\log L)^2)-c(\log L)^3)$. In the second it is bounded
by $O(\sqrt L)\exp(2\pi T\sqrt L-c(\log L)^2/\log\log L)$.
Both are smaller than every fixed negative power of $L$; the even
moment error has the same bound. The chosen $C_1$ is fixed before $L$ grows. This proves the consequence and its uniform
directional version.
\end{proof}

\begin{lemma}[Local inversion on a fixed lattice]\label{a:lattice-inversion}
Fix a dimension $d\ge1$ and integers $D_1,\ldots,D_d\ge1$.
Let $\nu$ be a positive measure of mass at most one on an integer-valued
vector $S\in\Z^d$. For a residue vector $r$ modulo the $D_i$, let
$\nu_r=\mathbf1_{S\equiv r}\nu$ and $\rho_r=\nu_r(1)$.
Suppose $L\ge3$, $m\in\R^d$, and a positive definite real symmetric
matrix $\Sigma$ satisfies $c_0L I\le\Sigma\le C_0L I$.
Fix $A,B,c>0$. On
$\mathcal F=\prod_i[-1/(2D_i),1/(2D_i)]$ suppose, uniformly in $r$,
\[
 |\widehat\nu_r(t)|\le A L^B\exp(-cL\|t\|_\infty^2),
 \qquad \widehat\nu_r(t)=\int\e(t\cdot S)\,d\nu_r.
\]
Fix $M>0$ and take $K$ sufficiently large in terms of these fixed data.
Put $T=K\sqrt{\log L/L}$. Suppose $w,\delta\ge0$ and, for
$\|t\|_\infty\le T$,
\[
 \widehat\nu_r(t)=\rho_r\e(t\cdot m)
             \exp(-2\pi^2t^T\Sigma t)
                        +O\big(A(w\|t\|_\infty+\delta)\big).
\]
Then uniformly for every $k\in\Z^d$,
\begin{equation}\label{a:lattice-law}
 \nu(S=k)=\frac{(\prod_iD_i)\rho_{[k]}}
                  {(2\pi)^{d/2}\sqrt{\det\Sigma}}
       \exp\!\left(-\tfrac12(k-m)^T\Sigma^{-1}(k-m)\right)
       +O\big(wT^{d+1}+\delta T^d+L^{-M}\big).
\end{equation}
The constants are independent of $m,k,\rho_r$. In particular the
formula includes empty residue classes without division by their mass.
\end{lemma}
\begin{proof}
On the support of $\nu_{[k]}$, each $S_i-k_i$ is a multiple of $D_i$.
Orthogonality on the indicated interval therefore gives the exact identity
\[
 \nu(S=k)=(\prod_iD_i)
             \int_{\mathcal F}\widehat\nu_{[k]}(t)\e(-t\cdot k)\,dt.
\]
For all sufficiently large $L$ the central cube lies in $\mathcal F$.
Outside it the first bound contributes $O(L^{B-cK^2})$; choose
$cK^2>M+B+1$. The integrated central error is
$O(wT^{d+1}+\delta T^d)$, by the volume of that cube.
The bound $\Sigma\ge c_0LI$ permits extending its Gaussian integral
to $\R^d$ at cost $O(L^{-M})$ after increasing $K$.
The Gaussian Fourier transform then gives \eqref{a:lattice-law}.
Boundedly many smaller values of $L$ are covered by increasing the
constant. All estimates used the original masses, which proves the
claimed uniformity.
\end{proof}

To check the off-center hypothesis one may instead use, on the full torus,
\[
 |\widehat\nu(t)|\le AL^B\exp(-cL\max_i\|D_it_i\|_{\T}^2).
\]
Finite Fourier expansion of $\mathbf1_{S\equiv r}$ has absolute
coefficient mass one and preserves these distances. On $\mathcal F$
they are at least $\|t\|_\infty$, giving the required bound for
every $\nu_r$.

\subsection{Block scores and mixed numeration}\label{main:pisot-block-mixed}

For an integer-valued table $F$ on legal binary words of length $m$, sum
its values over the complete blocks of the Zeckendorf word. Put
$\beta_0=F(0^m)$ and let $S(w)$ be the sum of $F-\beta_0$ over the word
$w$ padded by zeros in both directions. The span condition is
\begin{equation}\label{eq:main-block-span}
               \gcd\{S(w):w\text{ finite and legal}\}=1.
\end{equation}
It is a finite test: take cycle weights in the graph of legal blocks of
length $m$. The table counting $101$ satisfies it, whereas twice the
number of ones does not. Theorem~\ref{cllt:blockresult} proves the four
analogues asked for in \cite[Problem 9]{DMS} under
\eqref{eq:main-block-span}. The local error is $O((\log L)^6/L)$, the
Gaussian has positive variance, and its mean and variance are given by
the Poisson equation of the block chain. For a nonnegative table the mean
is positive, so every sufficiently large target occurs at a prime
polynomial input. The value $F(0^m)$ may be nonzero.

For mixed numeration, fix $q\ge2$, put
$L_z=s\log_\varphi X$, $L_q=s\log_q X$, $L=s\log X$, and
$R_b(X)=\Pr_X(P(n)\equiv b\pmod{q-1})$. With $\mu_z,v_z$ from
Table~\ref{tab:zeckendorf-chain}, Theorem~\ref{cllt:jointLLT} gives,
uniformly in $a,b\in\Z$ and for every $\varepsilon>0$,
\begin{equation}\label{eq:main-mixed-llt}
 \begin{split}
 &\Pr_X(z(P(n))=a,\ s_q(P(n))=b)\\
 &\quad=(q-1)R_b(X)
       G(a;\mu_zL_z,v_zL_z)
       G\!\left(b;\frac{q-1}{2}L_q,\frac{q^2-1}{12}L_q\right)
                  +O_\varepsilon(L^{-3/2+\varepsilon}).
 \end{split}
\end{equation}
This answers \cite[Problem 4]{DMS} at $P(n)=n$ and extends it to
integer-valued polynomial and prime inputs. The weak joint central limit
theorem is due to Drmota and Steiner \cite[Theorem 4(ii)]{DrmotaSteiner}.
At prime starts the congruence factor in \eqref{eq:main-mixed-llt}
generally differs from its value at integer starts. The proof combines the
two window constructions and keeps the exact frequency relations until
the Fourier inversion.

The same mixed comparison gives independent fixed residue words in
Zeckendorf and ordinary bases along $P(n+j)$ when $\deg P\ge2$ and the
ordinary moduli are coprime to their base minus one. In degree one it
gives one ordinary base and one position in each system. The full
character statement, with polynomial twists and progressions, is
Theorem~\ref{cllt:jointlarge}.

\subsection{Finite automata, prime means, and trace addresses}
\label{main:pisot-automata}

For a fixed cylinder $F$, write $a_0(v)=F(T^va)$ and use the progression
means
\[
 b_{r,M}=\lim_{Y\to\infty}
   \frac{\sum_{0\le v<Y,\ v\equiv r\ (M)}a_0(v)}
        {\#\{0\le v<Y:v\equiv r\pmod M\}}.
\]
The proof supplies a fixed positive integer $M_0$ and moduli
$M_R=M_0N_\beta^R$. With $T_R=s!M_R$,
\begin{equation}\label{eq:main-pisot-prime-constant}
 C(b)=\lim_{R\to\infty}\frac1{\varphi(T_R)}
     \sum_{\substack{u\bmod T_R\\(u,T_R)=1}}
              b_{P(u)+b\bmod M_R,M_R}.
\end{equation}
The limit is uniformly Cauchy in $b\ge0$. With $F$ fixed,
\[
 \sup_{b\ge0,\ I\subseteq[1,X]}
 \left|\sum_{n\in I}\Lambda(n)a_0(P(n)+b)-|I|C(b)\right|
                                  \ll_F X^{1-\eta}.
\]
When $\beta$ is a unit, $M_R$ is constant and the finite average in
\eqref{eq:main-pisot-prime-constant} is already the limit.

The prime-limit formula requires ordinary means on fixed
arithmetic progressions. The following finite-state argument supplies
them for primitive substitution words, including word morphisms that
erase letters.

\begin{lemma}[Primitive progression means]\label{c:primitive-means}

Let $\tau$ be a primitive substitution and let
$\pi:\mathcal A^*\to\mathcal B^*$ be a word morphism,
possibly erasing letters, which is not empty on every letter.
For any one-sided point $v$ of the substitution subshift, put $w=\pi(v)$.
Then $w$ is infinite. Every fixed cylinder applied to $T^nw$ has an
ordinary mean on every fixed arithmetic progression. These averages
have a uniform Cauchy property over the orbit closure, with the
progression class adjusted under a shift. The limit need not be
constant over the orbit closure.
\end{lemma}
\begin{proof}
A nongrowing primitive system has one letter and periodic nonempty
output. Otherwise pass to a power, still denoted by $\tau$, whose
images contain every letter, have length at least two, and with
$\tau(a_0)$ beginning in $a_0$. Its fixed point $v_*$ has the original
language; put $w_*=\pi(v_*)$. Choose $c$ with $\pi(c)\ne\varnothing$.
At a fixed height every substitution image contains $c$, so gaps
between its occurrences are bounded by twice the maximum image length,
in every point with this language. Hence every $\pi(v)$ is infinite.
Each of its finite factors lies in $\pi(u)$ for a finite input factor
$u$, which occurs in $v_*$. The output factor, including its offset
inside the first nonempty image, therefore occurs in $w_*$. Thus
$\pi(v)$ belongs to the orbit closure of $w_*$.

Fix $D_1$. The incidence matrix acts on the finite vector
$(|\pi\tau^m(a)|\bmod D_1)_a$. Choose $m_0,p$ so this vector is
constant for $m_j=m_0+jp$, with all $W_j(a)=\pi\tau^{m_j}(a)$
nonempty. Write $L_j(a)=|W_j(a)|$. For each occurrence
$\tau^p(a)=ubu'$, the residue
$\ell(u)=|\pi\tau^{m_j}(u)|\bmod D_1$ is independent of $j$;
these are output lengths, so any earlier erasures are included.
Moreover $\min L_{j+1}\ge2\min L_j$.

On pairs $(a,r)$ draw the edge
$(a,r)\to(b,r+\ell(u))$. A letter path back after this edge makes
a loop with some residue increment; repeating that loop at most
$D_1$ times returns to its source residue. Every edge consequently
stays in one strongly connected component. Each component contains
$(a_0,r)$ for some $r$, with a one-step loop from the initial $a_0$
in $\tau^p(a_0)$. There is therefore a common length $q$ joining
every ordered pair in each component.

For a real cylinder $F$ of width $h_0$, let $u_j(a,r)$ be the sum of
$F$ over starts $i+r\equiv0\pmod {D_1}$ whose entire cylinder lies
in $W_j(a)$, divided by $L_j(a)$. Concatenation gives
\[
 u_{j+1}=P_ju_j+e_j,\qquad
 \|e_j\|_\infty\ll_F(\min L_j)^{-1},
\]
where an occurrence edge has stochastic weight $L_j(b)/L_{j+1}(a)$.
Each of the boundedly many output junctions omits at most $h_0-1$
starts, also after erasure, since the blocks $W_j(b)$ are nonempty.
Thus the errors are summable. With $H=\max_a|\tau^p(a)|$,
\[
 \min L_j\ge\max L_{j-1},\qquad
 \max L_j\le H\max L_{j-1},\qquad
 \max L_{j+1}\le H\max L_j.
\]
Every edge weight is consequently at least $H^{-2}$ after a harmless
initial stage. Each $q$-step product has uniformly positive entries
within each component. Subtracting a common mass in one column
contracts the range by a fixed factor below one. Summable errors
then force the range of $u_j$ on each component to zero. The maxima
and minima have the same limit: adding or subtracting the remaining
error tail makes them monotone. Apply this to real and imaginary
parts for complex $F$.

Fix a progression class in $w_*$. Every block in its $W_j$
decomposition has a residue-labeled state in the same component:
it occurs in some $\pi\tau^{m_j+kp}(a_0)$, and its occurrence path
starts at the fixed root residue and records exactly its output
starting residue. In an arbitrary interval the two incomplete end
blocks cost $O(\max L_j)$; junctions cost $O_F(1)$ per block, of
which there are at most the interval length divided by $\min L_j$.
First let the interval length tend to infinity at fixed $j$, then
let $j\to\infty$. This proves convergence uniformly in its origin.
Multiply by $D_1$ to normalize by the number of progression terms.
The finitely many origin residues give the uniform Cauchy property
over all shifts. Since each finite average is continuous, this
property passes to their closure, which contains every $\pi(v)$
and its orbit closure by the initial language argument.
\end{proof}

Consequently \cite[Problem 10]{DMS} holds for every Zeckendorf-automatic
sequence that codes a point of a primitive substitution subshift, with
the constant above for each letter (Corollary~\ref{c:zeckendorf-prime-letters}).

For a substitution with row incidence matrix $M$ and output lengths
$u_a=|\pi(a)|$, the condition in (M) is equivalent to the computable test
\begin{equation}\label{eq:main-length-criterion}
                         M^{i_0}f_\beta(M)u=0
\end{equation}
on the reachable letters. The exact identity is needed; the dominant
growth rate alone does not suffice.

Exact trace lengths provide a finite test for converting
substitution addresses to greedy digits. Write
$\mathcal O=\mathbb Z[\beta]$, $d=[\mathbb Q(\beta):\mathbb Q]$,
and let $\operatorname{Tr}$ be the
field trace from $\mathbb Q(\beta)$.

\begin{theorem}[Finite-state conversion of trace addresses]
\label{c:trace-address}
Let $\beta$ be a Pisot number, allowing the integer case $\beta=k\ge2$.
Consider a finite directed graph of address edges $e$, with a regular
language of finite paths and a finite terminal choice $b$.  At index $i$
the integer cost of edge $e$ is $U_e(i)$, and for some fixed $i_0$,
\begin{equation}\label{c:address-trace}
 U_e(i)=\operatorname{Tr}(c_e\beta^i)\quad(i\ge i_0),\qquad
                         c_e\in\mathbb Q(\beta).
\end{equation}
Assign the address the integer value $v=b+\sum_iU_{e_i}(i)$ and a label
from a finite alphabet.  Suppose every $v\ge0$ has at least one address
and all its addresses give the same label.  There is a fixed integer
$m\ge1$ and a finite automaton reading the nonnegative greedy
digits of $mv$ which returns that label.  It may read in either direction
and ignores additional high zeros.  For integral $\beta$ one may take
$m=1$.

In particular, let $\tau$ have incidence matrix $M$ in row convention,
let $u_a=|\pi(a)|$, and suppose the nested prefixes defining
$\pi\tau^\infty(a_*)$ have unbounded output length.  The conclusion
applies when
\begin{equation}\label{c:trace-criterion}
                    M^{i_0}f(M)u=0
\end{equation}
on the reachable letters, where $f$ is the minimal polynomial of $\beta$.
If such an $i_0$ exists, it can be chosen no larger than the number of
reachable letters.  Erasures in the output morphism are allowed.
\end{theorem}
\begin{proof}
Let $Y=\sum_{i\ge0}d_i\beta^i$ be the nonnegative greedy part of
$mv$. The omitted fraction is in $[0,1)$ and the conjugate sums
are geometric, so
\[
 |mv-\operatorname{Tr}(Y)|<C_\beta,
 \qquad C_\beta=1+\lfloor\beta\rfloor
             \sum_{\gamma\ne\beta}(1-|\gamma|)^{-1}.
\]
Choose an integer $m>2C_\beta$. Then $r=mv-\operatorname{Tr}(Y)$
is the unique representative of $-\operatorname{Tr}(Y)\pmod m$
in $(-m/2,m/2)$, read by a Horner machine in $\mathcal O/m\mathcal O$.
For integral $\beta$, take $m=1$, $Y=v$, $r=0$.

Choose $D_1$ with $D_1c_e\in\mathcal O$ and set
\[
 B=b+\sum_{i<i_0}\bigl(U_{e_i}(i)
                         -\operatorname{Tr}(c_{e_i}\beta^i)\bigr).
\]
These finitely many $B$ have integral $D_1B$.
Synchronize address and digits by high blanks, with coefficient zero
for a blank. Put $\eta_i=D_1(mc_{e_i}-d_i)$ and
$Z=\sum_i\eta_i\beta^i$. The address has value $v$ exactly when
\begin{equation}\label{c:address-check}
                 \operatorname{Tr}(Z)=D_1(r-mB).
\end{equation}
Read high to low with carry $z\leftarrow\beta z+\eta$.
Every stable coordinate is bounded by
$\max|\eta^\sigma|/(1-|\beta_\sigma|)$.
At acceptance \eqref{c:address-check} therefore bounds the physical
coordinate. Solving backward bounds every potentially accepting
earlier physical carry by this endpoint bound plus
$\max|\eta|/(\beta-1)$. The embedding lattice leaves finitely many
states; reject departures.

Guess a regular address path, retaining its last $i_0$ edges and
terminal choice for $B$, and run the residue and carry tests.
Arbitrary length differences use high zero or blank prefixes and
the finite closure of their initial-state transitions.
Every greedy input has an accepting path and all such paths
give the same output by hypothesis. Subset construction gives the
deterministic output machine; the finite transformations of
Section~\ref{c:frames} give high-zero invariance and reversal.

For $\tau(a)=p\,a'\,s$, the occurrence edge has cost
$U_e(i)=|\pi\tau^i(p)|$; a terminal choice
$0\le b<|\pi(a')|$ selects its output letter. Iterated subdivision
identifies exactly the position $b+\sum_iU_{e_i}(i)$.
Every position lies in a sufficiently long nested prefix, and every
address gives its letter. Empty outputs simply have no
terminal choice.

Condition \eqref{c:trace-criterion} is the recurrence $f$ for every
reachable scalar length sequence beyond $i_0$. Nonsingularity of
the trace pairing determines $c_a$ from the first $d$ values there;
the recurrence then gives
$|\pi\tau^i(a)|=\operatorname{Tr}(c_a\beta^i)$ for all $i\ge i_0$.
Adding prefix coefficients proves \eqref{c:address-trace}; exact
eventual traces conversely give \eqref{c:trace-criterion}.
The kernels of powers of $M$ stabilize by the reachable alphabet
dimension, proving the bound on $i_0$. Thus nilpotent initial errors
are allowed, but further nonzero characteristic factors require
the stated test.
\end{proof}

Thus \eqref{eq:main-pisot-orbit} gives the polynomial form of Sarnak's
conjecture for these systems: for every point and every continuous
observable, the M\"obius-weighted average along polynomial times tends
to zero. This is the polynomial extension proposed by Eisner
\cite{eisner2015}.

\subsection{Outline of the proofs}
\label{main:pisot-mechanism}

The cancellation in Theorem~\ref{master:C} is local, although the digits
of a polynomial input are strongly dependent. Choose a window of width
$W$, put $Q=\beta^W$, and write $Z$ for its digit sum. On the compact
digit-state space $\mathcal S$ of Appendix~\ref{app:pisot}, with its
normalized Haar measure, the function kept after the other windows are
removed has the form
\[
        F(x)=\prod_{j<r}\mathrm e(\theta_j Z(x+c_j)),\qquad c_0=0.
\]
The offsets $c_j$ may be dependent. The local theorem assumes that each
offset other than $c_0$ has a law with small Fourier coefficients, and
that the directions are independent given the data. Under these tests,
Theorem~\ref{c:cube} gives the inequality behind the scalar proof:
\begin{equation}\label{main:pisot-cube}
 \mathbb E\left|\int_{\mathcal S}
   \prod_{\omega\in\{0,1\}^J}
       \mathcal C^{|\omega|}F(x+\omega\cdot y)\,dx\right|
       \ll Q^{-c\|D_\beta\theta_0\|_{\T}^2}.
\end{equation}
Here $\mathcal C$ is complex conjugation, and $r,J$ are fixed before $Q$
grows.

A finite carry changes only a bounded neighborhood of its position. At a
positive proportion of separated positions, marker words allow this
change with everything outside fixed. For an offset other than $c_0$ the
same increment appears at every vertex of the cube and cancels. For $c_0$
the alternating increment belongs to a finite list that generates the
ideal $D_\beta\Z$ (Lemma~\ref{c:carry-ideal}). Averaging these commuting
changes produces a product of cosine factors. This also identifies the
obstruction: frequencies invisible to every carry survive and are
evaluated in the main term of Section~\ref{main:pisot-resonances}.

\paragraph{The other windows.}
Upper windows are removed by Lemma~\ref{c:upper-tree}. It uses exact
real-linear transitions between the reading coordinates and an adaptive
sequence of Cauchy--Schwarz steps, in which each return law is chosen
from earlier information. For a copied configuration, the last nonzero
copy bit identifies the direction that supplies its Fourier law, and all
later probability kernels are integrated out first. Lower windows are
removed by Lemma~\ref{c:pisot-lower-elimination}: small directions near
their return sets leave their words unchanged, by marker charts and
explicit boundary strips, and the base coordinate can then be replaced by
Haar measure. Only the cube for the window of $c_0$ needs a contraction
specific to the digits.

\paragraph{Arithmetic sampling.}
Polynomial inputs realize these operations on one positive measure
(Proposition~\ref{c:arithmetic-sampling}). There are four tests: no
resonance at the upper roots, an affine model on every enlarged argument,
nonzero lower slope arrays, and the laws of the original offsets. A
normalized product of tents makes the lower derivative rows small and
leaves the highest row of each group free; this reserved row supplies the
direction laws. The same translation argument serves Pisot, Ostrowski and
paired quadratic inputs, with the parameters of
Table~\ref{c:row-parameter-table}. Translation is applied to the whole
weighted product, which keeps it positive and keeps the domination of the
offset laws under later restrictions.

Choose $j_*$ maximizing $\|D_\beta\theta_j\|_{\T}$ before constructing
the arithmetic data, and use it as the index $0$ in
\eqref{main:pisot-cube}. For the local scale $N$ of
Proposition~\ref{c:arithmetic-sampling}, put
$\Theta=\max_j\|D_\beta\theta_j\|_{\T}^2$. For some fixed $\sigma>0$, the
bounds have the form
\begin{align*}
 \sup_J\left|\sum_{y\in J}f(m_1y)\right|
       &\ll YN^{-\sigma\Theta},\\
 \sum_{m_1,m_2}\sup_J
 \left|\sum_{y\in J}f(m_1y)\overline{f(m_2y)}\right|
       &\ll M^2YN^{-\sigma\Theta}.
\end{align*}
Every box has $N\ge X^{b\zeta_2/2}$, with fixed $b,\zeta_2>0$ chosen
before the local parameters. As in the proof of
Theorem~\ref{c:pisot-character}, take $U_{\rm ar}=X^b$ and
$E=X^{-b\zeta_2\sigma\Theta/8}$. Then $U_{\rm ar}\le X^{1/4}$,
$E\ge X^{-1/4}$, and
\[
        N^{-\sigma\Theta}
           \le X^{-b\zeta_2\sigma\Theta/2}\le E^2\le E,
\]
so Proposition~\ref{a:weight-transfer} applies with one $E$ for all
boxes, including its squared Type II input. The transfer keeps the
uniformity in intervals, progressions, polynomial twists and shifts.

\paragraph{Finite automata.}
For automata the cosine contraction is replaced by a contraction of
finite permutation matrices. Images of minimal size of the transition
maps get frames, and local changes generate a normal subgroup $K$ of a
finite permutation group (Lemmas~\ref{c:frame-quotient}
and~\ref{c:contact-edges}). On the complement of the $K$-invariant part
the window argument has a uniform gap (Theorem~\ref{c:matrix-cube}). The
$K$-invariant part is a finite table of the word length and the algebraic
value, and it is evaluated explicitly. In the prime theorem, the ordinary
progression means calibrate this table. The comparison is made at each
fixed window size with an error uniform in the shifts, and only then
does the window size grow; no rate for the progression means is needed.
This is why the limit in \eqref{eq:main-pisot-prime-constant} needs its
own Cauchy argument.

\paragraph{The preperiod.}
For (V) a second window below the radix point is needed.
Lemma~\ref{c:negative-window} checks the slope arrays across the two
sides. A grid coordinate and a frozen real index recover the exact
remainder and every digit down to the entry depth, however deep it is;
the number of changes of the frozen index is bounded by the variation of
the input, independently of its size. The positive and negative machines
are projected separately, and their remaining output is a finite table of
the central cover and the negative terminal coordinate. Separate boundary
estimates suffice to smooth this table, and every resulting mode, constant
or not, enters the polynomial-twist theorem, which is uniform in the
coefficients. For quadratic units, reflection and the folding transition
of Lemma~\ref{ccost:fold} give an automaton on the positive word that
reads the complete expansion.

\section{Every morphic word at linear times}\label{sec:morphic}

Let $\sigma_0$ be a substitution on a finite alphabet that is prolongable at
a letter $a_*$, and let $\pi_0$ map its letters to words over a finite subset
of $\mathbb C$. If $|\pi_0\sigma_0^j(a_*)|\to\infty$, the words
$\pi_0\sigma_0^j(a_*)$ are prefixes of one infinite \emph{morphic word}
$w=\pi_0(\sigma_0^\infty(a_*))$. Both maps may erase letters, and neither has
to be primitive or of constant length. We write $X_w$ for the one-sided orbit
closure of $w$ under the left shift $T$, or for the two-sided subshift of the
sequences all of whose finite words occur in $w$; all results hold for both.
A bounded multiplicative function $u$ is aperiodic if
\begin{equation}\label{eq:main-aperiodicity}
  \sum_{\substack{n\le N\\n\equiv a\pmod q}}u(n)=o(N)
  \qquad(q\ge1,\ a\in\mathbb Z\text{ fixed}).
\end{equation}

\begin{maintheorem}[Morphic orbit orthogonality]\label{master:D}\label{d:main}
Let $w$ be any morphic word, let $D\ge1$ be fixed, and let
$F\in C(X_w)$ be fixed.  Every fixed bounded multiplicative function
$u$ satisfying \eqref{eq:main-aperiodicity} obeys
\begin{equation}\label{eq:main-morphic}
 \sup_{x\in X_w}\sup_{I\subseteq[1,N]}
 \left|\sum_{n\in I}u(n)F(T^{Dn}x)\right|=o(N).
\end{equation}
The intervals have integer endpoints and the error scale is $N$.
The conclusion holds on every continuous shift-commuting factor.
It is uniform under an additional nonnegative shift of the orbit;
on the two-sided system any integer shift is allowed.

For $u=\mu$ or $u=\Liou$, a stronger conclusion holds.  For every
sequence of partitions $\mathcal I_N$ of $[1,N]$ into $o(N)$ intervals,
\begin{equation}\label{eq:main-morphic-block}
 \sum_{I=[a_I,b_I]\in\mathcal I_N}\sup_{x\in X_w}
 \left|\sum_{n\in I}u(n)F(T^{D(n-a_I)}x)\right|=o(N).
\end{equation}
The point can be chosen separately on each interval.
\end{maintheorem}

The proof does not use Dirichlet GRH, and it gives no rate. The second part
is the case $b_N=u$ of Theorem~\ref{d:block} below, by
Corollary~\ref{d:mobius}. With the coordinate observable,
Theorem~\ref{master:D} gives $\sum_{n\le N}\mu(n)w(n)=o(N)$ for either
indexing of the word. This is Problem~7 of \cite[Chapter~9]{DMS}. For $D=1$
the block conclusion contains the strong MOMO property of $(X_w,T)$ relative
to $\mu$ and $\Liou$ \cite[Definition~6]{aklr2018}: there the blocks are
$[b_k,b_{k+1})$ for one increasing sequence with $b_{k+1}-b_k\to\infty$, and
the sums run up to $b_K$, so the blocks partition $[1,b_K)$, up to the term
$n=0$, into $o(b_K)$ intervals. With a single block one obtains Sarnak's
conjecture for $(X_w,T)$. Its coordinate case at $w$ is the Sarnak conjecture
for morphic sequences, a problem raised in \cite[\S5]{dlmr2024}. For $\mu$ and
$\Liou$ these statements also follow from the announced proof of Chowla's
conjecture in \cite{Vojdanovski}; see \S\ref{intro:prior}. The proof below
does not use it. Polynomial times $P(n)$ in place of $Dn$ are
not covered; the results of Sections~\ref{sec:integer} and~\ref{sec:pisot} use
the digital structure of the words treated there.

\paragraph{Subshifts of substitutions.}
Let $\theta$ be a substitution on letters $a_1,\dots,a_r$, not necessarily
primitive or of constant length, and let $X_\theta$ be the two-sided subshift
of the sequences all of whose finite words occur in words $\theta^t(a_i)$ with
$t\ge0$, as in \cite[\S4.4]{aklr2018}. Identify the letters with distinct
complex numbers, extend $\theta$ by a new letter $*$ with
$\theta(*)=*a_1\cdots a_r$, and erase $*$ afterward. This gives the morphic
word
$w=\theta^0(a_1\cdots a_r)\,\theta^1(a_1\cdots a_r)\,\theta^2(a_1\cdots a_r)\cdots$,
unless these images are eventually empty, in which case $X_\theta$ is empty.
Every $\theta^t(a_i)$ occurs in $w$, so $X_\theta$ is a closed invariant subset
of the two-sided system $X_w$. Extending $f\in C(X_\theta)$ to $X_w$ by
Tietze's theorem, we obtain both conclusions of Theorem~\ref{master:D} on
$X_\theta$.

For the systems of \cite[Definition~5.4]{fkl2018}, the two-sided subshift of
the words of a fixed point $w$ of a substitution $\sigma$, the theorem applies
whenever $w=\lim_n\sigma^n(w_0)$ is obtained by iteration at its first letter
$w_0$, in particular for every primitive substitution. It does not apply when
the words $\sigma^n(w_0)$ stay bounded, and then \cite[Question~8]{fkl2018}
can have a negative answer: the identity substitution fixes every sequence,
and the full shift is not M\"obius disjoint.

\subsection{Weights that depend on the length}

The second part of Theorem~\ref{master:D} holds for multiplicative weights
that may change with $N$, provided their correlations at fixed lags vanish.

\begin{theorem}[Sublinear numbers of changes of point]\label{d:block}
Let $b_N$ be multiplicative functions with
$\sup_{N,n}|b_N(n)|\le C<\infty$. Suppose that, for every fixed
integer $h\ge1$,
\begin{equation}\label{d:two-point}
 \sum_{n=1}^N b_N(n+h)\overline{b_N(n)}=o(N).
\end{equation}
Let $D\ge1$ and $F\in C(X_w)$ be fixed. For every sequence of partitions
$\mathcal I_N$ of $[1,N]$ into $J_N=o(N)$ intervals,
\begin{equation}\label{d:block-eq}
 \sum_{I=[a_I,b_I]\in\mathcal I_N}\sup_{x\in X_w}
 \left|\sum_{n\in I}b_N(n)F(T^{D(n-a_I)}x)\right|=o(N).
\end{equation}
The conclusion also holds on continuous factors. It implies
\eqref{eq:main-morphic} with $b_N$ in place of $u$, uniformly in the point,
the shift and the interval.
\end{theorem}

\begin{corollary}[M\"obius and Liouville]\label{d:mobius}
Theorem~\ref{d:block} applies to $b_N=\mu$ and to $b_N=\Liou$. In particular
every complex-valued morphic sequence $m$ satisfies
$\sum_{n\le N}\mu(n)m(n)=o(N)$.
\end{corollary}

\begin{proof}
The fully active case of \cite[Theorem~E.1]{Ringer1}, with every prime active,
$\vartheta=1/2$, $W=1$ and shifts $h$ and $0$, gives \eqref{d:two-point} at
each fixed $h$ for both functions, with a rate. Its proof uses only Part~I of
\cite{OAI}. The same conclusion follows from
\cite[Theorem~1.2, Proposition~18.4, Lemma~18.5 and \S18.3]{OAI}; since
$\mu(p)=\Liou(p)=-1$ for every prime $p$, the two functions have the same
pretentious distance to every $\chi(n)n^{\mathrm it}$. See also
\cite[Corollary~9]{Hughes}. For the last assertion take $D=1$, the coordinate
observable and a single interval. For a word indexed from one start at $w$,
and for a word indexed from zero start at $Tw$.
\end{proof}

\begin{corollary}[Moving windows]\label{d:moving-windows}
Under the hypotheses of Theorem~\ref{d:block},
\begin{equation}\label{eq:main-moving-window}
 \lim_{H\to\infty}\limsup_{N\to\infty}
 \frac1N\sum_{n=1}^N\sup_x
       \left|\frac1H\sum_{j=0}^{H-1}b_N(n+j)F(T^{Dj}x)\right|=0.
\end{equation}
\end{corollary}

\begin{proof}
If not, choose $H\to\infty$ and then $N\ge H^2$ along a sequence violating
\eqref{eq:main-moving-window}. Discarding the last $H$ starts costs
$O(C\|F\|_\infty H/N)$. Group the other starts modulo $H$. The normalized
total is the average over the $H$ classes of the sums of the block suprema in
each class, divided by $N$. A class with the largest sum consists of disjoint
windows and at most two end gaps. Together they partition $[1,N]$ into
$O(N/H+1)=o(N)$ intervals, contrary to Theorem~\ref{d:block}.
\end{proof}

\subsection{Uniquely ergodic models}

El~Abdalaoui, Ku\l{}aga-Przymus, Lema\'nczyk and de~la~Rue ask whether
M\"obius disjointness of one uniquely ergodic model of an ergodic system
implies it for all its uniquely ergodic models
\cite[Question~3]{aklr2018}. A topological system is a continuous map of a
compact metric space. A uniquely ergodic model of an ergodic
measure-preserving system $(Z,\mathcal D,\kappa,R)$ is a uniquely ergodic
topological system that is measure-theoretically isomorphic to
$(Z,\mathcal D,\kappa,R)$ with its invariant measure. Fix a bounded
arithmetic function $u$ on the positive integers, put $u(0)=0$, and consider
the following properties.
\begin{itemize}
\item[P1] Some topological system $(Y,S)$ has the strong MOMO property
relative to $u$ and carries an invariant probability measure $\nu$ with
$(Y,\mathcal B(Y),\nu,S)\cong(Z,\mathcal D,\kappa,R)$.
\item[P2] Let $(X',T')$ be any topological system and $x'\in X'$.
Let $\rho_1,\ldots,\rho_t$ be a finite list of $T'$-invariant
probability measures, each making $(X',T')$
measure-theoretically isomorphic to $(Z,\mathcal D,\kappa,R)$.
If every weak limit point of
$N^{-1}\sum_{0\le n<N}\delta_{T'^nx'}$ lies in their convex hull,
then $N^{-1}\sum_{0\le n<N}f(T'^nx')u(n)\to0$ for every $f\in C(X')$.
\item[P3] Every uniquely ergodic model of $(Z,\mathcal D,\kappa,R)$ has
the strong MOMO property relative to $u$.
\end{itemize}
By the Main Theorem of \cite[p.~5]{aklr2018}, applied to
$u/\max(1,\|u\|_\infty)$, P1 implies P2 and P2 implies P3; the three
properties do not change under this scaling.

\begin{corollary}[Uniquely ergodic models]\label{cor:momo-models}
Let $X$ be either the two-sided subshift of a morphic word, or the
two-sided subshift $X_\theta$ of an arbitrary substitution $\theta$ as
described after Theorem~\ref{master:D}, with the shift $S$. Let $\nu$ be
an ergodic $S$-invariant Borel probability measure on $X$. Let $u=\mu$ or
$u=\Liou$, or more generally let $u$ be a bounded multiplicative function
with $\sum_{n\le N}u(n+h)\overline{u(n)}=o(N)$ for every fixed $h\ge1$.
Then $(X,\mathcal B(X),\nu,S)$ has the properties P1, P2 and P3 relative
to $u$. In particular every uniquely ergodic model $(Y,T_Y)$ of
$(X,\mathcal B(X),\nu,S)$ satisfies
\[
 \sup_{y\in Y}\Bigl|\frac1N\sum_{n<N}g(T_Y^ny)u(n)\Bigr|\longrightarrow0
 \qquad(g\in C(Y)).
\]
\end{corollary}

\begin{proof}
\emph{Strong MOMO.} We show that $(X,S)$ has the strong MOMO property relative
to $u$ \cite[Definition~6]{aklr2018}. Let $0=b_0<b_1<b_2<\cdots$ with
$b_{k+1}-b_k\to\infty$, let $x_k\in X$, and let $f\in C(X)$. For
$N\ge b_1$ let $K(N)$ be the largest $K$ with
$b_K\le N+1$, and partition $[1,N]$ into the nonempty intervals among
$[1,b_1-1]$, $[b_k,b_{k+1}-1]$ for $1\le k<K(N)$, and $[b_{K(N)},N]$;
for $N<b_1$ take the single interval $[1,N]$. Since the gaps tend to
infinity, $b_K/K\to\infty$, hence $K(N)+1=o(N)$. Apply
Theorem~\ref{d:block} with $b_N=u$ for all $N$, $D=1$ and $F=f$; its
hypothesis holds for $\mu$ and $\Liou$ by Corollary~\ref{d:mobius}. In the
morphic case this gives
\[
 \sum_{I}\sup_{x\in X}\Bigl|\sum_{n\in I}u(n)f(S^{n-a_I}x)\Bigr|=o(N),
\]
where $a_I$ is the left endpoint of $I$. For $N=b_K-1$ the interval
$[b_k,b_{k+1}-1]$, $1\le k<K$, contributes at least
$|\sum_{b_k\le n<b_{k+1}}f(S^{n-b_k}x_k)u(n)|$, and the block $k=0$ of
\cite[(4)]{aklr2018}, which also contains the term $n=0$, is at most
$b_1\|f\|_\infty\sup_{n\ge0}|u(n)|$, independently of $K$. Dividing by
$b_K$ gives \cite[(4)]{aklr2018}. For $X_\theta$, use the morphic word $w$
constructed after Theorem~\ref{master:D}, extend $f$ continuously to $X_w$,
and restrict the suprema to $X_\theta$.

\emph{The three properties.} P1 holds for
$(Z,\mathcal D,\kappa,R)=(X,\mathcal B(X),\nu,S)$
with $(Y,S)=(X,S)$, the measure $\nu$ and the identity isomorphism, and P2
and P3 follow. Now let $(Y,T_Y)$ be a uniquely ergodic model of
$(X,\mathcal B(X),\nu,S)$, and suppose that for some $g\in C(Y)$ and
$\varepsilon>0$ there are arbitrarily large $N$ and points $y\in Y$ with
\[
 \left|\sum_{0\le n<N}g(T_Y^ny)u(n)\right|\ge\varepsilon N .
\]
Set $N_0=0$ and choose such pairs $(N_j,y_j)$ for $j\ge1$ with
$N_j$ strictly increasing and $N_{j-1}/N_j\to0$. On the block
$[N_{j-1},N_j)$ start the orbit at
$T_Y^{N_{j-1}}y_j$. The corresponding block sum in
\cite[Definition~6]{aklr2018} has modulus at least
\[
 \varepsilon N_j-\|g\|_\infty\|u\|_\infty N_{j-1}
 \ge \tfrac12\varepsilon N_j
\]
for all large $j$. The gaps tend to infinity, so the last block alone
contradicts P3 at the endpoint $N_j$.
\end{proof}

This gives a positive answer to \cite[Question~3]{aklr2018} for the ergodic
systems above. For primitive substitutions of constant length,
Lema\'nczyk and M\"ullner proved the strong MOMO property for bounded
aperiodic multiplicative functions that satisfy their short-interval
condition~(4), and deduced P3
\cite[Lemma~8.1 and proof of Corollary~0.3]{lemanczykmuellner2020}.
The fixed-lag hypothesis of Corollary~\ref{cor:momo-models} implies
aperiodicity and their condition~(4). Indeed, for fixed $H$ and
$\beta\in\R$, expanding the square gives
\[
 \frac1N\sum_{n=1}^N
 \left|\frac1H\sum_{j=1}^H u(n+j)\e(\beta j)\right|^2
 \le \frac{\|u\|_\infty^2}{H}+o_{H}(1).
\]
By Cauchy--Schwarz and a translation of the summation interval, the means of
$u(n)\e(\beta n)$ tend to zero; rational $\beta$ gives aperiodicity. For
$\beta=0$, replace $u(n)$ by the inner average on each of $J_N=o(N)$
intervals, with a total endpoint error $O(HJ_N\|u\|_\infty)$. By
Cauchy--Schwarz the sum of the absolute block sums, divided by $N$, has
limit superior at most $\|u\|_\infty/\sqrt H$. Letting $H\to\infty$ gives
their condition~(4).

\subsection{Outline of the proof}

The proof of the first part of Theorem~\ref{master:D} assumes that
\eqref{eq:main-morphic} fails, passes to a joint empirical limit of the
orbit and the weight, and shows that the limiting pairing of $F$ with the
weight vanishes. It has five steps.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A normal form of the presentation: no erasing, positive diagonal
blocks, and output letters that record a cylinder function
(Lemmas~\ref{d:erasure} and~\ref{d:cylinder-recoding}).
\item The invariant measures of $X_w$ and their components
(Section~\ref{d:components}).
\item Two prime speeds on the same component, which give
\eqref{eq:main-ac-transfer} below
(Theorems~\ref{d:same-component} and~\ref{d:ac-transfer}).
\item The spectral measure of a multiplicative weight
(Theorem~\ref{d:weight-spectrum}).
\item Logarithmic phases and the rational part of the weight
(Theorem~\ref{d:logphase} and Proposition~\ref{d:rational-pairing}).
\end{enumerate}
Steps (1) and the final deductions are proved in this section, the others in
Appendix~\ref{app:morphic}.

\subsection{A normal form of the presentation}

A recurrent component of a directed graph is a strongly connected component
that contains a directed cycle.

\begin{lemma}[Nonerasing presentation with output slots]\label{d:erasure}
There are a nonerasing substitution $\sigma$ on a finite alphabet
$\mathcal A$, a nonerasing output morphism $\pi$, and a prolongable
letter $a_*$ such that $w=\pi(\sigma^\infty(a_*))$.
After taking a power, every recurrent component of the incidence graph
has a positive diagonal incidence block. One may simultaneously arrange that the
first active-child map in each recurrent component is idempotent and
that no two distinct nonzero eigenvalues of the incidence matrix have
a root of unity as ratio.
\end{lemma}
\begin{proof}
Let $M_0$ be the row incidence matrix of $\sigma_0$ and
$u_0=(|\pi_0(a)|)_a$. The support of $M_0^ju_0$ evolves by the
map taking a set to the letters with an edge into it. This is a map
on a finite set of subsets, so its orbit is eventually periodic.
Choose a level $b$ on the eventual cycle and a multiple $e\ge1$
of its period; put $\mathcal A=\operatorname{supp}(M_0^bu_0)$.
Then $|\pi_0\sigma_0^{b+ej}(a)|>0$ exactly for $a\in\mathcal A$,
for every $j\ge0$. The prolongable letter belongs to this set,
because its output prefixes grow. Let $\kappa$ erase its complement
and define
\[
 \sigma(a)=\kappa\sigma_0^e(a),\qquad
 \pi(a)=\pi_0\sigma_0^b(a)\quad(a\in\mathcal A).
\]
A letter outside $\mathcal A$ has no descendant in $\mathcal A$
after $e$ steps, while each letter inside has a surviving child.
Consequently $\kappa\sigma_0^e=\sigma\kappa$, both new maps
are nonerasing, and
\[
              \pi\sigma^j(a_*)=\pi_0\sigma_0^{b+ej}(a_*).
\]
The images still begin with $a_*$ and their lengths tend to infinity.

Take a common multiple of the periods of all recurrent components.
Their cyclic classes become primitive components of that power, and a
further power makes each such diagonal block positive. No path can leave a
component and return to it. Take in addition a
multiple of the orders of all root-of-unity eigenvalue ratios and all
root-of-unity eigenvalues. The first occurrence from a recurrent
component in the image of one of its letters defines a finite self-map.
For a power of the substitution it becomes the corresponding power
of that self-map, since descendants cannot return. A sufficiently
large common multiple of the cycle lengths makes all these maps
idempotent. These operations do not change the word $w$.
\end{proof}

Let $(\sigma,\pi)$ be the nonerasing presentation of
Lemma~\ref{d:erasure}, with row incidence matrix $M$ and output-length column
$u=(|\pi(a)|)_a$. The next lemma lets the output letters record the values of
a cylinder function and the position modulo a fixed integer.

\begin{lemma}[Cylinders and position residues]\label{d:cylinder-recoding}
Let $f$ be a function of $l\ge1$ consecutive letters of $w$. The sequence
$(f(w_{[n,n+l)}))_{n\ge0}$ is a morphic word with a nonerasing presentation
$(\widehat\sigma,\widehat\pi)$ on the legal words $v=a_0\cdots a_{l-1}$ of
$\sigma$, and $|\widehat\pi\widehat\sigma^j(v)|=|\pi\sigma^j(a_0)|$ for all
$v$ and $j\ge0$. The position modulo a fixed integer can also be recorded in
the output letters, by a nonerasing presentation with the same lengths, after
replacing $\pi$ by $\pi\sigma^b$ and $\sigma$ by a power $\sigma^e$. If
$|\pi\sigma^j(a)|\le C(1+j)^d$ for all letters $a$ and all $j\ge0$, then both
new presentations satisfy such a bound with the same $d$.
\end{lemma}
\begin{proof}
On legal words $v=a_0\cdots a_{l-1}$ define
\[
 \widehat\sigma(v)=
       \bigl(\sigma(v)_{[r,r+l)}\bigr)_{0\le r<|\sigma(a_0)|},
 \qquad
 \widehat\pi(v)=
       \bigl(f(\pi(v)_{[r,r+l)})\bigr)_{0\le r<|\pi(a_0)|}.
\]
Every window exists because both original morphisms are nonerasing.
Partitioning starting positions by their first-level parent proves
inductively that $\widehat\pi\widehat\sigma^j(v)$ is the word of values of
$f$ on the windows of $\pi\sigma^j(v)$ that start in $\pi\sigma^j(a_0)$.
Its length is therefore exactly $|\pi\sigma^j(a_0)|$, and the
two new morphisms are nonerasing.

Since $M^ju$ is eventually periodic modulo $q$, replace the
output by $\pi\sigma^b$ and the substitution by a period power
so that $Mu\equiv u\pmod q$. For $\sigma(a)=a_1\cdots a_k$
define, with residues computed modulo $q$,
\[
 \widetilde\sigma(a,r)=
        \bigl(a_i,r+\sum_{h<i}u_{a_h}\bigr)_{1\le i\le k}.
\]
In $\widetilde\pi(a,r)$ decorate output slot $j$ by $r+j$.
The congruence $Mu\equiv u$ makes all concatenation boundaries
consistent at every level. Underlying words and lengths are
unchanged; the level change $j\mapsto b+ej$ preserves each
polynomial upper bound and its degree.
\end{proof}

\subsection{Invariant measures}

The incidence graph of the presentation of Lemma~\ref{d:erasure} has finitely
many recurrent components, and an invariant measure need not come from a single
one of them. For example,
\[
       a\mapsto abc,\qquad b\mapsto bb,\qquad c\mapsto cc
\]
generates $a\,bc\,b^2c^2\,b^4c^4\cdots$. The limits of the empirical measures
of its prefixes are the measures $t\delta_{b^\infty}+(1-t)\delta_{c^\infty}$
with $\tfrac12\le t\le\tfrac23$. The proof therefore keeps the weights of all
components in each limit. Polynomial growth and erasing outputs also occur:
\[
 a\mapsto ab,\quad b\mapsto bc,\quad c\mapsto c,
 \qquad \pi(a)=\varnothing,\quad\pi(b)=1,\quad\pi(c)=0
\]
gives $1\,10\,100\,1000\cdots$.

For an ergodic measure, Lemma~\ref{d:dominant-component} finds a component of
positive mass without predecessors of positive mass, and
Lemma~\ref{d:bounded-components} shows that the measures that give no mass to
growing letters are finitely many periodic orbit measures.
Proposition~\ref{d:tile-frequencies} shows that there are finitely many ergodic
measures and compares each of them with the complete words of its component.

The central estimate, Theorem~\ref{d:same-component}, compares two distinct
prime speeds $p,q$ on the same component. After excluding finitely many primes,
every invariant joining of $T^{Dp}$ and $T^{Dq}$ with marginals absolutely
continuous with respect to one ergodic measure pairs the absolutely continuous
part of the first coordinate to zero. The proof depends on the roots of the
recurrence satisfied by the lengths of return words. If a root other than the
Perron root has modulus at least one, the prefix sums form a fractal graph or
have logarithmically growing oscillations, and this separates the two speeds.
Otherwise the Perron root is an integer or a Pisot number, and
Proposition~\ref{d:return-recoding} reduces the estimate to the finite-state
constructions of Appendices~\ref{app:integer} and~\ref{app:pisot}.

\subsection{Spectral measures}

For an invariant probability $\eta$, an invertible
measure-preserving map $R$, and $F\in L^2(\eta)$,
let $\sigma_{F,\eta,R}$ be the finite
positive measure on $\mathbb T$ determined by
\[
 \int_{\mathbb T}\e(nt)\,d\sigma_{F,\eta,R}(t)
       =\int F\circ R^n\,\overline F\,d\eta
       \qquad(n\in\mathbb Z).
\]
For a one-sided system we use its stationary two-sided extension;
lifted observables have the same forward correlations.

\begin{lemma}[Change of measure and power]\label{d:spectral-transport}
Let $T$ be invertible, let $\nu$ be a $T$-invariant probability,
and let $\xi$ be a $T^a$-invariant probability, where $a\ge1$.
If $\xi\le K\nu$, then, for every $F\in L^2(\nu)$,
\[
 \sigma_{F,\xi,T^a}\le K(a\cdot)_*\sigma_{F,\nu,T},
 \qquad a\cdot:t\mapsto at\pmod1.
\]
Consequently absolutely continuous, singular, pure point, and
singular continuous spectral type are preserved under this
restriction and under factor pullback. If $\nu$ is ergodic and
$\xi\ll\nu$, then $\xi\le a\nu$.
More generally, if $\xi\ll\nu$, $r=d\xi/d\nu$, and
$F\in L^2(\xi)$ has absolutely continuous $T^a$-spectrum, then
$F\mathbf1_{r\ge1/m}\in L^2(\nu)$ has absolutely continuous
$T$-spectrum and tends to $F$ in $L^2(\xi)$.
\end{lemma}
\begin{proof}
For each Laurent polynomial $P$, measure domination gives
$\|P(T^a)F\|_{L^2(\xi)}^2\le K\|P(T^a)F\|_{L^2(\nu)}^2$.
Approximate square roots of nonnegative continuous functions
on the circle by trigonometric polynomials to obtain the
claimed spectral-measure domination. The finite covering
$t\mapsto at$ preserves atoms, absence of atoms, absolute
continuity and singularity; absolute continuity of its image
also forces absolute continuity of the original measure.
Factor pullback preserves autocorrelations exactly.
For ergodic $\nu$, the $T^a$-invariant density $r$ satisfies
$a^{-1}\sum_{j=0}^{a-1}r\circ T^j=1$ by ergodicity and
$\int r\,d\nu=1$, hence $r\le a$.
Finally, $\sqrt r F\in L^2(\nu)$ has exactly the $T^a$-spectral
measure of $F$ in $\xi$. Multiplication by the bounded
$T^a$-invariant function $\mathbf1_{r\ge1/m}/\sqrt r$ preserves
absolute continuity by the same polynomial norm inequality.
The covering observation then gives the claimed $T$-type;
monotone convergence gives the $L^2(\xi)$ approximation.
\end{proof}

For an invariant probability write $F=F_{\rm ac}+F_{\rm s}$ for the
absolutely continuous and singular parts of $F$. The proof uses three facts
about spectral measures in a joint empirical limit $\xi$ of the orbit and a
weight with coordinate $B$.

\emph{The absolutely continuous part.} For every bounded multiplicative array
$(b_N)$, also if the orbit has $o(N)$ resets,
\begin{equation}\label{eq:main-ac-transfer}
           \int F_{\rm ac}(x)\overline{B(y)}\,d\xi(x,y)=0
\end{equation}
(Theorem~\ref{d:ac-transfer}). No correlation hypothesis is needed. The proof
combines Theorem~\ref{d:same-component} with a finite set of primes, in the
manner of K\'atai's criterion; the set is fixed before the empirical limit and
enlarged afterward.

\emph{The spectrum of the weight.} The coordinate spectral measure of every
bounded multiplicative array is the sum of an absolutely continuous measure
and a measure supported on $\mathbb Q/\mathbb Z$
(Theorem~\ref{d:weight-spectrum}). The proof removes a possible twist
$n^{\mathrm it_N}$, projects off the rational eigenspaces, and shows that the
remaining coordinate has vanishing autocorrelations. It uses the divisor
graph estimates of \cite{OAI} and the short-interval theorem
\cite[Theorem~1.7]{MR}.

\emph{The rational part.} Progression means alone do not remove the rational
part of the weight, because the twist $n^{\mathrm it_N}$ may move with $N$. The
missing estimate is
\begin{equation}\label{eq:main-logphase}
 \sup_{y\in X_w,\ I\subseteq[1,N]}
 \left|\sum_{n\in I} n^{\mathrm it}b(n)F(T^{Dn}y)\right|=o(N)
 \qquad (|t|\to\infty,\ |t|/N\to0)
\end{equation}
for every fixed periodic $b$ (Theorem~\ref{d:logphase}). Complete substituted
words have limiting profiles. Exponentially growing words are cut near the
scale $N/|t|$, and polynomially growing words are treated as ordered lists of
words of lower degree. A boundary path of a factor can shed a long list of
polynomial words, so this case occurs also for substitutions of exponential
growth. Proposition~\ref{d:rational-pairing} completes the argument: if the
twist stays bounded, the means along progressions remove the rational part; if
it tends to infinity with $t_N/N\to0$, use \eqref{eq:main-logphase}; and if
$t_N/N$ has a nonzero limit, the twisted weight has no rational part.

\subsection{Proof of Theorem~\ref{master:D}}

In this subsection $g$ denotes the weight $u$ of the first part of
Theorem~\ref{master:D}. In its empirical model, $S$ is the two-sided shift on
sequences in the disk of radius $\|g\|_\infty$, and $B(y)=y_0$ is the
coordinate. Under an $S$-invariant probability, $\mathcal R$ denotes the
orthogonal projection onto the closed span of the eigenvectors of $S$ whose
eigenvalues are roots of unity.

\begin{proof}[Proof of the first part of Theorem~\ref{master:D}]
Since $X_w$ is shift invariant, an additional shift of the orbit only changes
the point, and a continuous factor is handled by pulling $F$ back through the
factor map. Suppose that \eqref{eq:main-morphic} fails. By uniform
approximation we may assume that $F$ is a cylinder function, and there are
$N_j\to\infty$, points $y_j$ and intervals $I_j\subseteq[1,N_j]$ with
$|I_j|/N_j\to c>0$ such that $N_j^{-1}\sum_{n\in I_j}g(n)F(T^{Dn}y_j)$ has a
nonzero limit. Let $\xi$ be a joint empirical limit of
$(T^{Dn}y_j,S^n\bar g)$ over $n\in I_j$. Its first marginal is carried by
$X_w$, and the limit above equals $c\int F\overline B\,d\xi\ne0$.

By Theorem~\ref{d:weight-spectrum}, $B=\mathcal RB+B_{\rm ac}$, where
$B_{\rm ac}$ has absolutely continuous spectrum. Split $F=F_{\rm ac}+F_{\rm s}$
with respect to $T^D$ and the first marginal. In the one-sided case both parts
are again functions on $X_w$, by the last paragraph of
Section~\ref{d:transfer-section}. By Lemma~\ref{d:spectral-transport} both
parts keep their spectral types in the joint system. The singular part $F_{\rm s}$ is orthogonal to $B_{\rm ac}$,
since their spectral measures are mutually singular, and to $\mathcal RB$ by
Proposition~\ref{d:rational-pairing}. The absolutely continuous part
$F_{\rm ac}$ is orthogonal to $B$ by Theorem~\ref{d:ac-transfer}, applied with
no resets. Hence $\int F\overline B\,d\xi=0$, a
contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d:block}]
Let $C=\sup_{N,n}|b_N(n)|$, let $S$ be the shift on sequences in the disk of
radius $C$, and let $B(y)=y_0$.

\emph{The weight in a limit.} In an empirical limit $\eta$ of the shifts
$S^nb_N$, $n\le N$, the coordinate $B$ has spectral measure $c_0\,dt$, where
$c_0=\lim N^{-1}\sum_{n\le N}|b_N(n)|^2\le C^2$ along a subsequence: every
fixed nonzero Fourier coefficient vanishes by \eqref{d:two-point}, since a
shift of the summation range changes only $O(1)$ terms. Consider a joint limit
$\xi$ of the orbit and the weight over intervals $I_N$ with $|I_N|/N\to c>0$.
Positivity gives $\xi_Y\le c^{-1}\eta$ for its second marginal, and
Lemma~\ref{d:spectral-transport}, with the transformation $S$, $a=1$ and
$K=1/c$, bounds the spectral measure of $B$ by $(C^2/c)\,dt$. Hence $B$ is
orthogonal to the singular part of every function of the first coordinate, and
to its absolutely continuous part by Theorem~\ref{d:ac-transfer}. That theorem
allows $o(N)$ resets of the orbit and a finite tag that is constant between
resets.

\emph{The block estimate.} Suppose that \eqref{d:block-eq} fails. By
compactness, choose on every block a point at which the supremum is attained,
and a tag in $\{1,-1,\mathrm i,-\mathrm i\}$ that rotates the block sum to a
number whose real part is at least its modulus divided by $\sqrt2$. Follow the
chosen point with step $D$ and keep its tag on the block. The resulting tagged
orbit has at most $J_N-1=o(N)$ resets. A joint limit with the observable
$(x,z)\mapsto zF(x)$ would have a positive real pairing with the conjugated
weight, contrary to the preceding paragraph.

\emph{One interval.} For an interval $I$ and a shifted orbit, partition
$[1,N]$ into $I$ and at most two complementary intervals, and start the block
$I$ at $T^{Da_I+s}x$. This gives \eqref{eq:main-morphic} with $b_N$ in place
of $u$.
\end{proof}

In this proof the hypothesis \eqref{d:two-point} makes the spectrum of the
weight absolutely continuous, so no rational part has to be removed. For a
fixed aperiodic weight the rational part is removed instead by
Proposition~\ref{d:rational-pairing}, and Theorem~\ref{master:D} does not
assert the block conclusion for such weights.

\section{Substitution spectra and quantitative word outputs}
\label{sec:spectral}

\subsection{Definitions and results}

Let $\sigma$ be a primitive substitution on an alphabet $\mathcal A$ of
$d\ge2$ letters. Its incidence matrix $M$ is written with count rows:
$M_{ab}$ is the number of occurrences of $b$ in $\sigma(a)$. Its Perron root
is $\theta>1$. For a finite word $V$ let $p(V)$ be the row vector that counts
the letters of $V$. The Fourier matrix of $\sigma$ and its products are
\begin{align}
 B(z)_{ab}
   &=\sum_{\substack{0\le j<|\sigma(a)|\\\sigma(a)_j=b}}
          \e\bigl(p(\sigma(a)_{[0,j)})z\bigr),\label{eq:main-fourier}\\
 B_n(z)&=B(M^{n-1}z)\cdots B(z),\qquad B_0(z)=I,\qquad z\in\mathbb T^d.
                                                        \label{eq:main-cocycle}
\end{align}
Thus $B_n(z)_{ab}$ is the sum of $\e(p(V)z)$ over the prefixes $V$ of
$\sigma^n(a)$ that are followed by the letter $b$. We write $\|\cdot\|$ for
Euclidean vector norms and their operator norms and $\|\cdot\|_{\rm F}$ for
the Frobenius norm. Haar measure has total mass one.

A \emph{word output} is a map $\pi$ from $\mathcal A$ to the finite words over
a finite alphabet $\mathcal B$. It is \emph{nontrivial} if at least one of the
words $\pi(a)$ is nonempty; the others may be empty. Let $X_\pi$ be the
one-sided or two-sided subshift whose finite words occur in the words
$\pi\sigma^n(a)$. For $H\ge2$ and $l\ge1$ put
\begin{equation}\label{eq:main-word-maximum}
 A_{H,l}(t)=
 \sup_{\substack{x\in X_\pi\\F:\mathcal B^l\to\mathbb C,\ |F|\le1}}
 \left|\sum_{j=0}^{H-1}F(x_{[j,j+l)})\e(jt)\right|.
\end{equation}
Only finitely many words of length $H+l-1$ occur in $X_\pi$, and for each of
them the supremum over $F$ is a finite sum of moduli of trigonometric
polynomials. Hence $A_{H,l}$ is continuous. It also bounds the sums over all
other intervals of length $H$, because
\begin{equation}
 \sum_{j=m}^{m+H-1}F(x_{[j,j+l)})\e(jt)
 =\e(mt)\sum_{j=0}^{H-1}F\bigl((T^mx)_{[j,j+l)}\bigr)\e(jt).
\end{equation}
A substitution is called \emph{irreducible Pisot} if the characteristic
polynomial of $M$ is irreducible over $\mathbb Q$ and $\theta$ is a Pisot
number.

\begin{maintheorem}[Strict moments and singular spectra]\label{master:E}
Every primitive substitution on two letters has purely singular spectrum.
More precisely, let $\sigma$ be a primitive substitution on two letters or an
irreducible Pisot substitution. There are $C,\epsilon_T>0$ such that
\begin{equation}\label{eq:main-torus-moment}
 \int_{\mathbb T^d}\|B_n(z)\|_{\rm F}\,dz
       \le C\theta^{n/2}e^{-\epsilon_T n}\qquad(n\ge1).
\end{equation}
For every nontrivial word output $\pi$ there exist
$\epsilon_\pi,\delta_\pi>0$ and constants $C_\pi$, $C_{\pi,l}$ and
$C_{\pi,l,s}$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $H\ge2$ there is a Borel set $E_H\subseteq\mathbb T$,
independent of $l$, such that
\begin{equation}\label{eq:main-word-exception}
 |E_H|\le C_\pi H^{-\delta_\pi},\qquad
 A_{H,l}(t)\le C_{\pi,l}H^{1/2-\epsilon_\pi}
       \quad(t\notin E_H,\ l\ge1).
\end{equation}
\item For each $0<s<2$,
\begin{equation}\label{eq:main-word-moment}
 \int_{\mathbb T}A_{H,l}(t)^s\,dt
       \le C_{\pi,l,s}H^{s/2-\kappa_s},\qquad
 \kappa_s=\min\{s\epsilon_\pi,(1-s/2)\delta_\pi\}>0.
\end{equation}
\item There is a Borel set $D_\pi\subseteq\mathbb T$ with
$\dim_{\rm H}D_\pi\le1-\delta_\pi$ that carries every spectral measure of
every observable in $L^2(\nu)$, for every invariant probability $\nu$
on $X_\pi$.
\end{enumerate}
Positive rational values of the savings $\epsilon_T$, $\epsilon_\pi$ and
$\delta_\pi$ can be found by a terminating algorithm that returns finite
certificates for them.
\end{maintheorem}

The two classes are treated in Theorems~\ref{e:pisot} and~\ref{e:binary}, and
the algorithm in Theorem~\ref{e:effective}. The system $X_\pi$ may be
periodic. For two letters the proof also gives, for every positive integral
column $u$, a constant $\epsilon_u>0$ with
\begin{equation}\label{eq:main-binary-line}
       \int_{\mathbb T}\|B_n(tu)\|_{\rm F}\,dt
          \le C_u\theta^{n/2}e^{-\epsilon_u n}\qquad(n\ge1).
\end{equation}
This does not follow from \eqref{eq:main-torus-moment}, since the line
$\{tu\}$ is a null set of the torus. The line with $u_a=|\pi(a)|$ is the one
that controls the word output $\pi$.

\subsection{The binary class}

The following examples show the different second eigenvalues that occur for
two letters.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Images of $a,b$ & Characteristic polynomial & Second eigenvalue\\
\midrule
$ab,\ a$ & $X^2-X-1$ & $-1/\phi$, with $\phi=(1+\sqrt5)/2$\\
$ab,\ ba$ & $X(X-2)$ & $0$\\
$ab,\ aa$ & $(X-2)(X+1)$ & $-1$\\
$aaab,\ abbb$ & $(X-4)(X-2)$ & $2$\\
$ab,\ ab$ & $X(X-2)$ & $0$; periodic output\\
\bottomrule
\end{tabular}
\end{center}
If the second eigenvalue is irrational of modulus less than one, the
substitution is irreducible Pisot. The other cases need separate arguments,
which are given in Section~\ref{e:binary-proof}.

\paragraph{An example with an expanding second eigenvalue.}\label{ex:abbb}
Consider
\[
       \sigma:a\mapsto abbb,\qquad b\mapsto a.
\]
Table~\ref{ex:abbb-data} is computed by the script
\texttt{spectral\_tables.py}. The square of the incidence matrix is positive,
so $\sigma$ is primitive. The second eigenvalue $\beta=(1-\sqrt{13})/2$ has
modulus between $1$ and $\theta$. Hence $\sigma$ is not a Pisot substitution,
but Theorem~\ref{master:E} applies.

\begin{table}[htbp]
\centering
\caption{Exact data for $a\mapsto abbb$, $b\mapsto a$.
Here $X=\mathrm e(z_a)$ and $Y=\mathrm e(z_b)$.}
\label{ex:abbb-data}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Value\\
\midrule
Row incidence matrix & $M=\left(\begin{smallmatrix}1&3\\1&0\end{smallmatrix}\right)$\\
Positive square & $M^2=\left(\begin{smallmatrix}4&3\\1&3\end{smallmatrix}\right)$\\
Characteristic polynomial & $T^2-T-3$\\
Perron root and conjugate & $\theta=(1+\sqrt{13})/2$, $\beta=(1-\sqrt{13})/2$\\
Fourier matrix & $B(z)=\left(\begin{smallmatrix}1&X(1+Y+Y^2)\\1&0\end{smallmatrix}\right)$\\
Fourier determinant & $\det B(z)=-X(1+Y+Y^2)$\\
Cyclotomic identity & $(Y-1)(1+Y+Y^2)=Y^3-1$\\
\bottomrule
\end{tabular}
\end{table}

The scalar estimate behind the theorem is explicit here. By the last line of
the table,
\[
 \log|\det B(z)|=\log|1-\e(3z_b)|-\log|1-\e(z_b)|
\]
almost everywhere. Multiplication by three preserves Haar measure, so
$\log|\det B|$ has mean zero, which is smaller than $\frac12\log\theta$.

Baake, Frank, Grimm and Robinson proved that this substitution has no
absolutely continuous diffraction for the tiling with tile lengths
$(\theta,1)$ and arbitrary complex weights
\cite[(2.1), Theorem~6.20 and Corollary~6.21]{BaakeFrankGrimmRobinson}; see
also \cite[Theorem~3]{BaakeGrimm2017} and, for the family $a\mapsto ab^m$,
$b\mapsto a$, \cite[Theorems~1.1(3) and~2.5]{BaakeGrimmManibo}. For the
difference between diffraction and the spectral measures of all observables see
\cite[\S7.2]{BaakeFrankGrimmRobinson}. For the unit-step shift, singularity of
all spectral measures is due to Solomyak
\cite[Corollary~3.3, Theorem~3.4(i), and the example after it]{S}, since
$X^2-X-3$ is irreducible. Theorem~\ref{master:E} adds the bounds for the
maximal sums and their moments, for every word output of $\sigma$, and the
common carrier.

\subsection{A periodic test for a strict moment}

Suppose that the characteristic polynomial of $M$ is irreducible and that $M$
has no eigenvalue of modulus one. The main step is the inequality
\begin{equation}\label{eq:main-finite-spectral-gap}
             \theta^{-h/2}\int_{\mathbb T^d}\|B_h(z)\|_{\rm F}\,dz<1
\end{equation}
for a single $h\ge1$. By Parseval the left side is bounded in $h$, so the
inequality asks for a small gain over the square-root bound. We obtain it from
one periodic point $z_*=M^qz_*$ of the toral endomorphism $z\mapsto Mz$. Let
$\nu$ be an eigenvalue of $B_q(z_*)$, and multiply $|\nu|$ by any
(possibly empty) product of the numbers $\min(|\alpha|,|\alpha|^{-1})^q$, where $\alpha$ runs through the
eigenvalues of $M$. If no number obtained in this way equals $\theta^{q/2}$,
then \eqref{eq:main-finite-spectral-gap} holds for some $h$
(Theorem~\ref{e:period-test}). Only finitely many products have to be checked,
because each additional factor is at most a constant less than one.

The proof is by contradiction. If \eqref{eq:main-finite-spectral-gap} fails
for all $h$, weak limits of averages of $\theta^{-n}B_nB_n^*$ and
$\theta^{-n}B_n^*B_n$ give an overlap that stays constant along the
cocycle. The two limits have Gram factors that are entire functions along the
unstable and the stable directions. Their Taylor expansions at $z_*$ turn the
constant overlap into a statement about the powers of one operator, whose
eigenvalues have the moduli listed in the test, divided by $\theta^{q/2}$. If
none of them has modulus one, the powers cannot have constant size.

It remains to find a point that passes the test.
\begin{itemize}
\item If $|\det M|\ge2$, the point $z_*=0$ passes, by a comparison of field
norms. This does not use the Pisot property; see
Corollary~\ref{e:irreducible-nonunit}. The point $0$ can fail if
$|\det M|=1$; see Remark~\ref{e:small-tests}.
\item If $|\det M|=1$ and $\theta$ is Pisot, we use a torsion point of large
prime order. Telescoping gives the identity of Rajabzadeh and Safaee
\cite[Lemma~3.1 and Remark~3.2]{RajabzadehSafaee}, see also
\cite[Proposition~3.1]{S},
\begin{equation}\label{eq:main-telescoping-column}
 B(z)R(z)=R(Mz),\qquad R(z)=(1-\e(z_i))_{i=1}^d,
\end{equation}
so $B_q(z_*)$ has the eigenvalue one if $z_*\ne0$. Every other eigenvalue has
degree at most $d-1$ over the cyclotomic field of $z_*$, whereas an
eigenvalue of modulus $\theta^{q/2}$ has degree at least $d$ by the
following proposition.
\end{itemize}

\begin{lemma}[Ordered lists]\label{e:ordered}
On a finite probability space, let each of $U,V$ have the distribution of a
list of $m$ equally likely real values, with repetitions allowed. The two
lists may differ, and the joint distribution of $U$ and $V$ is arbitrary. If
$\mathbb E(U+V)\ge0$, then $\mathbb P(U+V\ge0)\ge1/m$.
\end{lemma}

\begin{proof}
Order the lists as $u_1\le\cdots\le u_m$ and $v_1\le\cdots\le v_m$. The sum
of $u_i+v_{m+1-i}$ over $i$ is $m\mathbb E(U+V)$, so one of these pairs has a
nonnegative sum. For this $i$ the events $U\ge u_i$ and $V\ge v_{m+1-i}$ have
probabilities at least $(m+1-i)/m$ and $i/m$. Their intersection has
probability at least $1/m$ and is contained in $\{U+V\ge0\}$.
\end{proof}

\begin{proposition}[The Pisot degree obstruction]\label{e:degree}
Let $\theta$ be a Pisot unit of degree $d$. Let $K\subset\mathbb C$ be a
number field that is stable under complex conjugation and satisfies
$[K(\theta):K]=d$. If $\nu$ is algebraic and $\nu\overline\nu=\theta^q$ with
$q\ge1$, then $[K(\nu):K]\ge d$.
\end{proposition}

\begin{proof}
Complex conjugation maps $K(\nu)$ onto $K(\overline\nu)$ and $K$ onto $K$, so
both extensions have the same degree $m$ over $K$. Take a finite Galois
extension of $\mathbb Q$ containing $K,\theta,\nu,\overline\nu$, and choose an
automorphism $\tau$ of it that fixes $K$, uniformly at random. The restriction
of $\tau$ to each of $K(\nu)$, $K(\overline\nu)$ and $K(\theta)$ is uniformly
distributed over the embeddings that fix $K$, because the fibers of the
restriction map are cosets of a subgroup. Hence
\[
 U=q^{-1}\log|\tau\nu|,\qquad
 V=q^{-1}\log|\tau\overline\nu|
\]
each have the distribution of a list of $m$ values, as in
Lemma~\ref{e:ordered}, and $U+V=\log|\tau\theta|$. All $d$ conjugates of
$\theta$ occur with equal probability. Their product has modulus one, and
exactly one of them has modulus at least one. Therefore
\[
          \mathbb E(U+V)=0,\qquad
          \mathbb P(U+V\ge0)=1/d ,
\]
and Lemma~\ref{e:ordered} gives $m\ge d$.
\end{proof}

\subsection{Irreducible nonunit incidence matrices}

\begin{lemma}[The zero point]\label{e:nonunit-zero-test}
Suppose that the characteristic polynomial $p$ of $M$ is irreducible over
$\mathbb Q$ and $|\det M|\ge2$. Then $M$ has no eigenvalue of modulus one, and
the point $z_*=0$ with $q=1$ satisfies the condition \eqref{e:test} of
Theorem~\ref{e:period-test}.
\end{lemma}
\begin{proof}
If a root $\alpha$ of $p$ had modulus one, then
$\overline\alpha=\alpha^{-1}$ would also be a root. Hence $p$ and
$X^dp(1/X)$ would have a common root, and irreducibility would give
$X^dp(1/X)=p(0)p(X)$. Comparing the constant terms gives $1=p(0)^2$, a
contradiction.

Since $B(0)=M$, a failure of \eqref{e:test} at $z_*=0$ and $q=1$ has the form
$|v|=\theta^{1/2}$, where $v$ is a product of integral powers of roots of $p$.
Then $\theta=v\overline v$. Let $L$ be the splitting field of $p$, and let
$\mathrm N$ be the absolute value of the field norm from $L$ to $\mathbb Q$.
All roots $\alpha$ of $p$ have the same value
$\mathrm N(\alpha)=|\det M|^{[L:\mathbb Q]/d}>1$. Hence
$\mathrm N(v)=\mathrm N(\overline v)=\mathrm N(\theta)^k$ for an integer $k$,
and $\mathrm N(\theta)=\mathrm N(\theta)^{2k}$, which is impossible.
\end{proof}

\begin{corollary}[Irreducible nonunit incidence matrices]
\label{e:irreducible-nonunit}
Let $\sigma$ be primitive, and suppose that the
characteristic polynomial of its incidence matrix $M$ is irreducible
over $\mathbb Q$ and $|\det M|\ge2$. Then all conclusions of
Theorem~\ref{master:E} for irreducible Pisot substitutions hold for $\sigma$,
including the algorithm for rational savings. The estimate
\eqref{eq:main-binary-line} holds for every positive integral column $u$. In
particular the spectrum is purely singular.
\end{corollary}
\begin{proof}
Lemma~\ref{e:nonunit-zero-test} and Theorem~\ref{e:period-test} give
\eqref{e:finite-gap}. After this step the proof of Theorem~\ref{e:pisot} in
Appendix~\ref{e:appendix} uses only the irreducibility of $p$ and not the
Pisot property: Propositions~\ref{e:torus-amplification} and~\ref{e:line} give
the moments on the torus and on lines, Proposition~\ref{e:word-transfer} the
word estimates with the exponents \eqref{e:pisot-savings},
Theorem~\ref{e:maximal-strict} the maximal moments, and
Proposition~\ref{e:carrier} the carrier. The first construction in the proof of
Theorem~\ref{e:effective} also applies without change, because its search ends
by \eqref{e:finite-gap} and its line data use only that $\theta$ is larger
than the modulus of every other root.
\end{proof}

Qualitative singularity for this class follows from the inequality
\eqref{e:finite-gap} and known criteria. By Jensen's inequality and
\cite[Lemma~2.7]{BS}, \eqref{e:finite-gap} gives $\chi<\tfrac12\log\theta$ for
the top Lyapunov exponent $\chi$ of the Fourier cocycle; the nonstrict
inequality is known in general \cite[Theorem~3.34]{BaakeGaehlerManibo},
\cite[Proposition~2.6]{BS}. For irreducible incidence polynomials the strict
inequality is the hypothesis of the singularity criteria
\cite[Theorem~2.4]{BS} for the $\mathbb Z$-action, \cite[Theorem~4.5(a)]{Yaari}
for suspension flows with positive constant letter lengths, and
\cite[Theorem~3.28]{BaakeGaehlerManibo} for diffraction. New here are the
strict inequality for the whole class and the quantitative conclusions.

Berlinkov and Solomyak proved singularity for substitutions of constant length
$q$ whose incidence matrix has no eigenvalue of modulus $\sqrt q$. They asked
whether the same holds in nonconstant length with $\sqrt\theta$
\cite[Theorem~1.1, \S6.1(iii)]{BerlinkovSolomyak}. By
Lemma~\ref{e:nonunit-zero-test}, no root of $p$ has modulus $\sqrt\theta$ in
the present class, so Corollary~\ref{e:irreducible-nonunit} answers the
question affirmatively for it.

\paragraph{A three-letter example.}\label{ex:nonunit-three}
Consider
\[
       a\mapsto ab,\qquad b\mapsto ac,\qquad c\mapsto aaa.
\]
Table~\ref{ex:nonunit-three-data} is computed by the script
\texttt{nonunit\_example.py}. The positive third power proves primitivity, and
$p$ is irreducible because it has no rational root. Both critical values of
$p$ are negative, so $p$ has a unique real root $\theta\in(2,3)$. The other
roots are $\alpha,\overline\alpha$ with $|\alpha|^2=3/\theta>1$. Thus all three
eigenvalues are expanding, and the substitution is covered by
Corollary~\ref{e:irreducible-nonunit} but not by Theorem~\ref{master:E}.
Other three-letter examples of this type are in \cite[Example~5.1]{BS}.

\begin{table}[htbp]
\centering
\caption{Exact data for $a\mapsto ab$, $b\mapsto ac$, $c\mapsto aaa$.}
\label{ex:nonunit-three-data}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Value\\
\midrule
Row incidence matrix & $M=\left(\begin{smallmatrix}1&1&0\\1&0&1\\3&0&0\end{smallmatrix}\right)$\\[4pt]
Positive cube & $M^3=\left(\begin{smallmatrix}6&2&1\\5&4&1\\6&3&3\end{smallmatrix}\right)$\\[4pt]
Characteristic polynomial & $p(X)=X^3-X^2-X-3$\\
Rational-root candidates & $p(-3)=-36$, $p(-1)=p(1)=-4$, $p(3)=12$\\
Derivative & $p'(X)=(3X+1)(X-1)$\\
Stationary values & $p(-1/3)=-76/27$, $p(1)=-4$\\
Perron bracket & $p(2)=-1$, $p(3)=12$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The remaining binary cases}

For two letters, \eqref{eq:main-telescoping-column} determines the growth of
$B_n$ up to the scalar determinant $D(z)=\det B(z)$. This reduction and the
following formula are due to Rajabzadeh and Safaee
\cite[proof of Proposition~5.1]{RajabzadehSafaee} and Solomyak
\cite[Corollary~3.3 and Lemma~3.7]{S}:
\begin{equation}\label{eq:main-binary-determinant}
 (1-\e(z_b))\prod_{j<n}D(M^jz)
       =P_{\sigma^n(ab),a}(z)-P_{\sigma^n(ba),a}(z),
\end{equation}
where $P_{V,a}(z)$ is the sum of $\e(p(V')z)$ over the prefixes $V'$ of $V$
that are followed by $a$. Parseval bounds the second moment of the right side.
A comparison of the extreme coefficients of $D$ then shows that the mean of
$\log|D|$ is smaller than $\frac12\log\theta$. If the second eigenvalue is
$\pm1$, the argument is carried out on the circles parallel to the Perron
direction, with a margin that is uniform over these circles. If it is $0$,
one step of the cocycle reduces the torus to a single circle.
Section~\ref{e:binary-proof} contains the proofs for the torus and for every
positive integral line.

\subsection{From moments to words and spectral measures}

A strict moment at one level has to be transferred to the sums
\eqref{eq:main-word-maximum}. We first replace
\eqref{eq:main-finite-spectral-gap} by a trigonometric majorant of mean less
than one. The frequencies of its translates under powers of $M$
grow geometrically, so products of translates have the mean of independent
factors. This bounds all products $B_{j-i}(tM^iu)$ with
$0\le i\le j\le K$ outside a single set of frequencies $t$ of exponentially
small measure (Proposition~\ref{e:line}). The next proposition transfers such
a bound to all words.

\begin{lemma}[Decomposition of a factor]\label{e:two-tile-cover}
Let $\pi$ be a word output with $|\pi(c)|\ge1$ for every letter $c$. Put
$W_{j,c}=\pi\sigma^j(c)$ and $q=\max_c|\sigma(c)|$. For $H\ge1$ let $K\ge0$ be
least such that $|W_{K,c}|>H$ for every $c$. Then every word of length $H$ in
the language of $X_\pi$ is a concatenation of words $W_{j,c}$ with
$0\le j<K$, at most $2q$ of them for each $j$, and of at most two further
words of length at most $\max_c|\pi(c)|$.
\end{lemma}
\begin{proof}
By primitivity the word occurs in some $\pi\sigma^n(a)$ with $n\ge K$. In the
decomposition of $\pi\sigma^n(a)$ into words $W_{K,c}$ it meets at most two of
them, because each is longer than $H$. Decompose these into words
$W_{K-1,c'}$. Keep those that lie completely in the given word; there are at
most $2q$. At most two of the others meet the given word, one at each end.
Decompose these in turn, and continue down to level zero.
\end{proof}

\begin{proposition}[Transfer from simultaneous subproducts]
\label{e:word-transfer}
Let $\sigma$ be any primitive substitution, and let $\pi$ be a word output
whose length column $u=(|\pi(a)|)_a$ is positive. Suppose that there are
$c>0$, $a\ge0$, $\omega>0$ and $C$ with $a+\omega<\tfrac12\log\theta$ such that
for every $K\ge1$, outside a Borel set of measure at most $Ce^{-cK}$,
\begin{equation}
 \|B_{j-i}(tM^iu)\|
       \le C e^{aK}e^{\omega(j-i)}
       \qquad(0\le i\le j\le K).
 \label{e:generic-subproducts}
\end{equation}
Then \eqref{eq:main-word-exception} holds for any fixed
\[
 0<\epsilon_\pi<
       \tfrac12-\frac{a+\omega}{\log\theta},
 \qquad
 0<\delta_\pi<\frac c{\log\theta}.
\]
\end{proposition}

\begin{proof}
By primitivity there are constants $0<c_\pi<C_\pi$ such that
\begin{equation}\label{e:word-lengths}
           c_\pi\theta^j\le |W_{j,c}|
                         \le C_\pi\theta^j
                \quad(j\ge0,\ c\in\mathcal A).
\end{equation}
Let $K$ be as in Lemma~\ref{e:two-tile-cover}. Then
$K=\log H/\log\theta+O_\pi(1)$. We bound the sums over the words
$W_{j,c}$, $j\le K$, by \eqref{e:generic-subproducts} and then add up the
pieces of a factor of length $H$.

For a table $F$ of width $l$ define
\[
 S(V)=\sum_{0\le r\le |V|-l}
                   F(V_{[r,r+l)})\e(rt),
\]
which is zero if $|V|<l$. The column $Y_j=(S(W_{j,c}))_c$ satisfies
\begin{equation}
 Y_{j+1}=B(tM^ju)Y_j+D_j,\qquad
 \|D_j\|\le
       \sqrt d\,\max_c|\sigma(c)|(l-1).
 \label{e:word-recurrence}
\end{equation}
The error $D_j$ comes from the starts $r$ whose window crosses a cut between
two consecutive words. Also $\|Y_0\|\le\sqrt d\,\max_c|\pi(c)|$. Iterating
\eqref{e:word-recurrence} and using \eqref{e:generic-subproducts} for all
products that occur, we get a geometric sum with ratio $e^\omega>1$, and
\[
          \max_{j\le K}\|Y_j\|
                    \le C_{\pi,l}e^{(a+\omega)K}
\]
outside the exceptional set for $K$.

Now let $x\in X_\pi$, and decompose $x_{[0,H)}$ by
Lemma~\ref{e:two-tile-cover} into $O(K+1)$ pieces. In each piece at most $l-1$
starts have a window that leaves the piece; for the last piece these windows
extend beyond $x_{[0,H)}$. Together with the two end pieces they contribute
$O_{\pi,l}(K+1)$. Hence, uniformly in $x$ and $F$,
\[
 A_{H,l}(t)\le
             C_{\pi,l}(K+1)e^{(a+\omega)K}.
\]
The strict inequalities for $\epsilon_\pi$ and $\delta_\pi$ absorb the factor
$K+1$ and the bounded error in $K$. Bounded values of $H$ are covered by
enlarging the constants. The exceptional set depends only on $K$, hence only
on $H$.
\end{proof}

The moment bound \eqref{eq:main-word-moment} also needs an estimate of
$A_{H,l}$ on the exceptional set $E_H$. It follows by H\"older's inequality
from the next corollary; see Theorem~\ref{e:maximal-strict}.

\begin{corollary}[Maximal second moment]
\label{e:maximal-second-sharp}\label{e:maximal-second}\label{main:maximal-sharp}
For every primitive substitution and every nontrivial word output
$\pi$,
\begin{equation}\label{e:maximal-second-no-log}
       \int_{\mathbb T} A_{H,l}(t)^2\,dt\le C_{\pi,l}H
       \qquad(H\ge2,\ l\ge1),
\end{equation}
with a computable constant $C_{\pi,l}$.
\end{corollary}
This estimate needs no strict moment. The lengths of the words $W_{j,c}$ grow
geometrically with $j$, so it suffices to apply the triangle inequality to the
levels, and no logarithm is lost.
\begin{proof}
Replacing $\pi$ by $\pi\sigma^b$ with $M^b$ positive does not change
$X_\pi$, so we may assume that all output lengths are positive. We use
$W_{j,c}$, $q$ and $K$ from Lemma~\ref{e:two-tile-cover} and
$c_\pi,C_\pi$ from \eqref{e:word-lengths}.

\emph{A majorant at each level.} For a finite word $V$ over
$\mathcal B$ and $v\in\mathcal B^l$ let
\[
 S_v(V;t)=\sum_{\substack{0\le r\le|V|-l\\V_{[r,r+l)}=v}}\e(rt),
 \qquad
 G_j(t)=\sum_{c\in\mathcal A}\sum_{v\in\mathcal B^l}
                     |S_v(W_{j,c};t)|.
\]
If $|F|\le1$, then
\begin{equation}\label{e:level-majorant}
 \left|\sum_{0\le r\le|W_{j,c}|-l}F\bigl((W_{j,c})_{[r,r+l)}\bigr)
                       \e(rt)\right|
 =\left|\sum_{v\in\mathcal B^l}F(v)S_v(W_{j,c};t)\right|\le G_j(t).
\end{equation}
The function $G_j$ depends neither on the table nor on a point of $X_\pi$.

\emph{Summation over the pieces.} Let $x\in X_\pi$, and decompose $x_{[0,H)}$
by Lemma~\ref{e:two-tile-cover}. Each start $r\in[0,H)$ lies in exactly one
piece. In each piece at most $l-1$ starts have a window that leaves the piece.
A piece that begins at $r_0$ contributes its internal sum times $\e(r_0t)$.
With \eqref{e:level-majorant} this gives
\begin{equation}\label{e:level-sum}
 A_{H,l}(t)\le2q\sum_{0\le j<K}G_j(t)+C'_{\pi,l}(K+1),
 \qquad C'_{\pi,l}=2q(l-1)+2\max_c|\pi(c)|.
\end{equation}

\emph{Integration.} Parseval's identity gives
\[
 \sum_{v\in\mathcal B^l}\int_{\mathbb T}|S_v(W_{j,c};t)|^2\,dt
 =\#\{r:0\le r\le|W_{j,c}|-l\}\le C_\pi\theta^j.
\]
The sum defining $G_j$ has $d|\mathcal B|^l$ terms, so Cauchy--Schwarz
gives $\|G_j\|_2^2\le d^2|\mathcal B|^lC_\pi\theta^j$.
Since $\theta>1$, Minkowski's inequality in \eqref{e:level-sum} yields
\[
 \|A_{H,l}\|_2
 \le2qd\,(|\mathcal B|^lC_\pi)^{1/2}\sum_{0\le j<K}\theta^{j/2}
       +C'_{\pi,l}(K+1)
 \ll_{\pi,l}\theta^{K/2}.
\]
If $K\ge1$, the choice of $K$ gives a letter $c$ with
$c_\pi\theta^{K-1}\le|W_{K-1,c}|\le H$. Hence $\theta^K\ll_\pi H$ in all
cases.
\end{proof}

\begin{proposition}[A common carrier]\label{e:carrier}\label{e:dimension}
Suppose that \eqref{eq:main-word-exception} holds for a word output $\pi$.
Then there is a Borel set $D_\pi\subset\mathbb T$ of Hausdorff dimension at
most $1-\delta_\pi$ that carries every spectral measure of every observable in
$L^2(\nu)$, for every invariant probability $\nu$ on $X_\pi$.
\end{proposition}

\begin{proof}
Let $f$ be a function of the coordinates in $[0,l)$ with $|f|\le1$, let $\nu$
be an invariant probability on $X_\pi$, and let $\sigma_f$ be the spectral
measure of $f$. Square \eqref{eq:main-word-exception}, integrate in the point
with respect to $\nu$, and divide by $H$. For $t\notin E_H$ this gives
\[
 \int_{\mathbb T} H^{-1}
       \left|\sum_{j=0}^{H-1}\e(j(t+s))\right|^2
                     d\sigma_f(s)
                    \le C_{\pi,l}^2H^{-2\epsilon_\pi}.
\]
The kernel is at least $4H/\pi^2$ if $s$ has distance at most $1/(2H)$ from
$-t$.

Partition the circle into $4H$ half-open intervals of length $1/(4H)$. Let
$D_H$ be the union of those that are contained in $-E_H$. Their number is at
most $4H|E_H|\le4C_\pi H^{1-\delta_\pi}$. Every other interval contains a point
$-t$ with $t\notin E_H$, and the lower bound for the kernel holds on the whole
interval. Its $\sigma_f$-mass is therefore $O_{\pi,l}(H^{-1-2\epsilon_\pi})$,
and
\[
             \sigma_f(\mathbb T\setminus D_H)
                         \ll_{\pi,l}H^{-2\epsilon_\pi}.
\]
For $H=2^j$ these bounds are summable. By the Borel--Cantelli lemma the set
\[
                   D_\pi=\limsup_{j\to\infty}D_{2^j}
\]
carries $\sigma_f$. For each $s>1-\delta_\pi$ the sum over $j\ge J$ of the
$s$-th powers of the lengths of the intervals in $D_{2^j}$ tends to zero as
$J\to\infty$, so $\dim_{\rm H}D_\pi\le1-\delta_\pi$. The set $D_\pi$ depends
neither on $f$ nor on $\nu$.

The observables in $L^2(\nu)$ whose spectral measure is carried by $D_\pi$ form
a closed subspace, because $\sigma_f(\mathbb T\setminus D_\pi)^{1/2}$ is the norm
of the image of $f$ under a spectral projection of the shift, or of its
invertible extension in the one-sided case. The subspace contains the
functions of the coordinates in $[0,l)$ for all $l$. On a two-sided system it
is invariant under the shift. In both cases it is dense, so it is all of
$L^2(\nu)$.
\end{proof}

\section{Open questions}\label{sec:outlook}

\begin{remark}[Changing the point on blocks]\label{d:scope}
The first part of Theorem~\ref{master:D} concerns one point of the orbit
closure for the whole interval. For a general aperiodic multiplicative function $u$ the point cannot
be changed on blocks as in Theorem~\ref{d:block}. Already for constant $F$ this
would imply $\sum_I|\sum_{n\in I}u(n)|=o(N)$ for all partitions of $[1,N]$ into
$o(N)$ intervals. Matom\"aki, Radziwi\l\l\ and Tao
\cite[Theorem~B.1]{MRT} construct a multiplicative function $g$ with $|g|\le1$
that is aperiodic by Hal\'asz's theorem and satisfies, for a sequence
$N\to\infty$ and with $s=N^{1/2}$,
\[
 g(n)=\mu^2(n)n^{is}+o(1)\qquad(n\le N)
\]
uniformly in $n$. On intervals of length $o(N^{1/4})$ in $[N^{3/4},N]$ the
factor $n^{is}$ is constant up to $o(1)$, so for such intervals the sum above
is at least $(6/\pi^2+o(1))N$. We do not know whether
Theorem~\ref{d:block} holds for every aperiodic $u$ that satisfies the
short-interval condition~(4) of \cite{lemanczykmuellner2020}.
\end{remark}

\begin{remark}[Numerical constants]\label{e:certificate-status}
Theorem~\ref{e:effective} gives a terminating algorithm for the exponents of
Theorem~\ref{master:E}. We have not run it for a particular substitution, so
no numerical exponent is stated.
\end{remark}

The following questions are left open.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Morphic words at polynomial times.} Is
$\sum_{n\le N}\mu(n)w_{n^2}=o(N)$ for every morphic word $w$? The answer is
yes for automatic words (Theorem~\ref{thm:automatic-orbit}) and for the words
in Theorem~\ref{master:C}. For other words the substitution gives no control
of the letters at the times $n^2$.
\item \emph{Rates.} Is there a power saving, or any rate, in
Theorem~\ref{master:D} for general morphic words?
\item \emph{Irrational slopes.} Does the one-position law of
Theorem~\ref{master:B} hold with a power saving for
$F(x)=\alpha x+\beta$ with irrational $\alpha$? Our proof uses the common
denominator of the values. For two positions the law is false already for
$F(n)=n$; see Remark~\ref{b:thue-morse-affine}.
\item \emph{Other bases.} Which of the results of Section~\ref{sec:pisot}
hold for numeration systems whose growth rate is not a Pisot number?
\item \emph{Small digit sums.} Problems~1 and~2 of \cite[Chapter~9]{DMS}
concern primes with a prescribed small sum of digits. The local limit
theorems give no information there, because their error exceeds the main
term outside the central range.
\item \emph{Singularity in general.} Berlinkov and Solomyak ask whether
the spectrum of a primitive substitution is singular whenever its incidence
matrix has no eigenvalue of modulus $\sqrt\theta$
\cite[\S6.1(iii)]{BerlinkovSolomyak}. Theorem~\ref{master:E} and
Corollary~\ref{e:irreducible-nonunit} settle this for two letters, for
irreducible Pisot substitutions, and for irreducible incidence polynomials
with determinant of modulus at least two.
\end{enumerate}

\clearpage
\appendix
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\section{Analytical and arithmetic tools}\label{app:tools}
\subsection{Finite Fourier estimates and differencing}\label{a:basics}
Limiting statements are for sufficiently large scales, with the
fixed parameters and the constants in the hypotheses held fixed.
We write $[L]=\{0,\ldots,L-1\}$ for a positive integer $L$, and $\E$
for the average under the specified law, uniform if none is specified.

\paragraph{Fourier tools.}
A geometric sum over $L$ consecutive integers of $\e(ux)$,
divided by $L$, has modulus at most $\min(1,1/(2L\|u\|))$;
see \cite[(3.9), p.~34]{DMS} and use $|\sin\pi u|\ge2\|u\|$.
If a probability on $\T$ has Fourier
coefficients of modulus at most $B$ at $0<|h|\le H$, then the
probability of every arc, with or without its endpoints, differs
from its length by
\begin{equation}\label{a:fejer}
                    O(H^{-1/2}+HB).
\end{equation}
Indeed, integrating the trigonometric majorants and minorants of the
indicator of an interval in \cite[Theorem~3.3, p.~25]{DMS} against the
probability gives the error $O(H^{-1}+B\log(2H))$.

\begin{lemma}[The tent]\label{a:tent}
For $0<r\le1/2$ let $K_r(x)=\max(0,1-\|x\|/r)$ on $\T$. Its Fourier
coefficients are nonnegative, equal to $r$ at zero, sum to one, and
their sum over $|h|>H$ is $O(1/(rH))$.
\end{lemma}
\begin{proof}
$K_r$ is $r^{-1}$ times the convolution of the indicator of
$[-r/2,r/2]$ with itself. Hence its coefficients are $r$ at zero and
$\sin^2(\pi hr)/(r\pi^2h^2)$ at $h\ne0$. They are summable, so the
Fourier series of the continuous function $K_r$ converges to it
everywhere; at $x=0$ this gives the sum $K_r(0)=1$.
\end{proof}
Translates of $K_r$ have the same absolute coefficient sum.

\begin{lemma}[One boundary estimate for bounded readouts]\label{a:readout-smoothing}
Fix $d\ge1$. Let $f:\T^d\to\C$ be Borel measurable, with $|f|\le1$,
and constant off its closed jump
set $\Gamma$ on every connected component, with
$|\Gamma_\delta|\le B\delta$ for $0<\delta\le1/8$ and $B\ge1$.
Here $\Gamma_\delta$ is its $\ell^\infty$ neighborhood.
Let $\nu$ be a positive measure of mass at most one with
$|\widehat\nu(k)|\le e$ for $0<\|k\|_\infty\le K$, where $K\ge2$ is an integer.
For the product Fej\'er convolution $f_K$,
\begin{equation}\label{cllt:readout-error}
 \|f-f_K\|_{L^1(\nu)}+
 \left|\int f\,d\nu-\nu(1)\int f\,dx\right|
       \ll_d BK^{-1/8}+K^d e.
\end{equation}
The function $f_K$ is bounded by one, and its Fourier coefficients
have absolute sum at most $(2K+1)^d$. The estimate includes arbitrary values and
atoms on $\Gamma$. For several possibly dependent coordinates,
telescoping bounds the mean error in a product by the sum of
these individual errors. If the readouts have common bound $A$
instead, normalize first and multiply this error by $A^j$ for
$j$ factors.
\end{lemma}
\begin{proof}
Put $\delta=K^{-1/8}$. The product kernel has mass
$O_d((K\delta)^{-1})$ outside the $\delta$-box.
Its convolution with $\mathbf1_{\Gamma_{2\delta}}$ is at least
$1/2$ on $\Gamma_\delta$ for large $K$, so Fourier expansion
bounds $\nu(\Gamma_\delta)$ by $O_d(B\delta+K^de)$.
Outside this neighborhood $f$ is constant throughout the box;
the kernel tail therefore proves the first bound. Expanding $f_K$
and using its constant coefficient $\int f$ proves the second.
Boundedly many smaller $K$ are absorbed by the constant. The same
estimate applies to a failure indicator with this jump set: its
sample mass is at most its Haar mass plus the displayed error.
\end{proof}

\paragraph{Differencing.}
For $a\ge1$ independent draws $p_i\in[B]$, let $p_i'$ be
independent copies and $b_i=p_i-p_i'$. For $|V|\le1$ on
$\Z$ times a probability space with variable $w$, put
$\mathcal C z=\bar z$. Then on an interval $I$ of $L$ integers
\begin{equation}\label{a:vd}
 \begin{split}
 |\E_{y\in I,w} V(y,w)|^{2^a}\le{}&
 \operatorname{Re}\E_{\boldsymbol b}\E_{y\in I,w}\prod_{\omega\in\{0,1\}^a}
  \mathcal C^{|\omega|} V(y+\omega\cdot\boldsymbol b,w)
    + O_a(B/L).
 \end{split}
\end{equation}
The case $B>L$ is trivial. Otherwise apply van der Corput's
inequality in the form \cite[Proposition~6.14, (6.43), p.~71]{DMS}
to the sequence extended by zero outside $I$, with
$K=\{1,\ldots,B\}$. After normalization its prefactor is
$1+(B-1)/L$, and the shift $k_1-k_2$ has the law of $p_i-p_i'$.
Iterate $a$ times, applying Jensen's inequality in $w$ and in the
earlier draws before each step. Restoring each shifted range to
$I$ costs $O_a(B/L)$, since every vertex of the cube lies within
$aB$ of its base point. The real part is taken after the last step.

In particular suppose $D$ has degree $k\ge2$ with leading
coefficient $\alpha$, and
$\|k!\alpha h_1\cdots h_{k-1}\|\ge\lambda$ for integers
$1\le h_i\le H$. Then
\begin{equation}\label{a:weyl}
  |\E_{y\in I}\e(D(y))|^{2^{k-1}}
          \ll_k H^{-1}+H/L+1/(L\lambda).
\end{equation}
Indeed, apply \eqref{a:vd} with $a=k-1$ and uniform draws in $[H]$.
Some $b_i$ vanishes with probability at most $(k-1)/H$. Otherwise
the phase on the cube is linear in $y$ with slope
$\pm k!\alpha\prod_i b_i$, and the geometric bound applies. For
$k=1$, with the empty product, the geometric bound gives
\eqref{a:weyl} directly.

\paragraph{A simultaneous return estimate.}
For $k\ge2$, $m\ge1$ let
\[
 h=2^{k+1}(m+2),\qquad D=kh+4m+10,\qquad
 R_{0,k}=1,\qquad R_{m,k}=10kD(R_{m-1,k}+1).
\]
For large $U$ and arbitrary reals $\alpha_1,\ldots,\alpha_m$
there is some $1\le z\le U^R$, $R=R_{m,k}$, with
$\max_i\|\alpha_i z^k\|\le1/(2U)$. Indeed if there is no such
$z$, the mean of $\prod_iK_{1/(2U)}(\alpha_i z^k)$ is zero.
By Lemma~\ref{a:tent}, its constant Fourier term is $(2U)^{-m}$. Truncate each tent
at $U^{3m+3}$, at total cost $O_m(U^{-3m-2})$. The absolute
sum bound gives a nonzero vector $v$, $|v_i|\le U^{3m+3}$,
whose phase $(\sum v_i\alpha_i)z^k$ has mean of modulus
$\gg_m U^{-m}$. By \eqref{a:weyl} with $H=\lfloor U^h\rfloor$
some common multiple $a_i=k!h_1\cdots h_{k-1}v_i$ satisfies
\[
       1\le\max|a_i|\le U^D,\qquad
       \Big\|\sum a_i\alpha_i\Big\|<U^{-R+h}.
\]
Otherwise the mean would be $O_k(U^{-h/2^{k-1}})$. Take $a_1\ne0$
after relabeling. By induction applied at $U^{D+3}$ to
$a_1^{k-1}\alpha_i$ for $i>1$, choose
$t\le U^{(D+3)R_{m-1,k}}$, $t\ge1$, with all errors
$\le U^{-D-3}$, taking $t=1$ for the empty list. For $z=|a_1|t$
the errors at $i>1$ are $\le U^{-3}$. At $i=1$ the error is
at most $|a_1|^{k-1}t^k U^{-R+h}+(m-1)U^{-3}<1/(2U)$,
a contradiction. If $L\ge2U^R$, apply this to $v^k\alpha_i$
for $1\le v\le L/U^R$. Each product $vz$ occurs at most $U^R$
times. At these products every tent of radius $1/U$ is at
least $1/2$. Hence
\begin{equation}\label{a:polynomial-return}
       \E_{1\le l\le L}\prod_i K_{1/U}(\alpha_i l^k)
                   \ge 2^{-m-1}U^{-2R}.
\end{equation}

\subsection{Stability of digit readings under shifts}

\begin{lemma}\label{a:grid-stability}
Let $Q\ge4$ and $s\ge1$ be integers, $D_Q(x)=\floor{Q\{x\}}$,
$Q^{-1}\le\sigma\le1$ and $\Delta=\sigma/Q$.
Let $L,B$ be positive integers with $L\ge Q^6B$.
Let $V(y)=c+vy+g(y)$, where $c,v\in\R$ and $g$ is a real
polynomial of degree at most $s$ with $|g|\le Q^{-10}$ on the
real interval $[-B,L+B]$. If $b$ is an integer with $|b|\le B$
and $\|bv\|\le\Delta$, then
\[
 \frac1L\#\{y\in[L]:D_Q(V(y+b))\ne D_Q(V(y))\}\ll_s\sigma .
\]
The conclusion also applies at $y+r$ in place of $y$ if the
perturbation bound holds on the correspondingly translated interval.
\end{lemma}
\begin{proof}
Put $R=BQ^3$. Two of $0,v,\ldots,Rv$ modulo one belong to
the same one of $R$ equal half-open arcs. Subtracting and reducing
the fraction gives coprime $a,k$ with $1\le k\le R$ and
$|v-a/k|\le1/(kR)$.

If $k>1/(2\Delta)$, split $[L]$ into blocks of $k$ integers and
a remainder. On each full block, $c+vy$ modulo one differs from
a translate of the complete $k$-point grid by at most $1/R$
pointwise, by replacing the slope from the start of the block
by $a/k$. A change requires $c+vy$ to be within
$\Delta+3Q^{-10}$ of $Q^{-1}\Z$. Counting the grid points in
the $Q$ enlarged arcs gives a proportion at most
\[
  O\big(Q(\Delta+Q^{-10}+1/R+1/k)+k/L\big)=O(\sigma).
\]

If $k\le1/(2\Delta)$, then $\|ba/k\|\le\Delta+B/(kR)<1/k$,
so $k$ divides $b$. On a residue class $y=y_0+kj$ subtract
$aj$ from $V(y)$, which preserves the digit at integer $j$.
On the extended real interval the resulting polynomial in $j$
has oscillation at most $2Q^{-10}+(L+2B)/(kR)$. A constant
gives no changes. Otherwise each level in $Q^{-1}\Z$ has at
most $\max(1,s)$ preimages, and the number of levels met is
at most one plus $Q$ times the oscillation. A change requires
the closed segment from $j$ to $j+b/k$ to contain a preimage.
Each preimage is covered by at most $1+B/k$ such segments.
After summing the $k$ classes, the proportion is
\[
 \ll_s \frac{k+B}{L}+\frac{Q}{R}(1+B/k)\ll Q^{-2}.
\]
For the translated assertion replace $c$ by $c+vr$ and $g(y)$
by $g(y+r)$.
\end{proof}

\subsection{Type I and Type II sums}
\label{a:glob-weights-section}

This subsection proves part~(i) of Theorem~\ref{master:A}. In a
bilinear sum, the coefficient of the variable to which Cauchy--Schwarz
is applied enters only through its mean square
(Lemma~\ref{a:l2-bilinear}). For the divisor-type coefficients of the
identity \eqref{a:glob-convolution-identity} below, the mean square
costs a power of $\log X$ (Lemma~\ref{a:glob-divisor-moments}); a
pointwise bound for the divisor function would cost a power of $X$.

\begin{lemma}[Divisor moments]\label{a:glob-divisor-moments}
Let $r\ge1$ be an integer, let $d_r(n)$ count ordered factorizations of $n$ into $r$ positive
integers, and let $Z\ge2$. Then
\[
 \sum_{n\le Z}\frac{d_r(n)}n\le(1+\log Z)^r,
 \qquad
 \sum_{n\le Z}d_r(n)^2\le Z(1+\log Z)^{r^2-1}.
\]
In particular $\sum_{n\le Z}d_2(n)^2\ll Z\log^3(2Z)$.
\end{lemma}
\begin{proof}
Expanding the first sum over the $r$ factors and dropping the
restriction on their product proves the first assertion. For the
second, $d_r(n)^2\le d_{r^2}(n)$. Indeed, given two ordered
factorizations, distribute the exponent of each prime into an
$r$ by $r$ matrix with the prescribed row and column sums. Such a
matrix exists: fill each row from the remaining column capacities
in their fixed order. The resulting $r^2$ integer factors determine
the original two lists by their row and column products, so this
choice is an injection. Finally
\[
 \sum_{n\le Z}d_t(n)
 =\sum_{n_1\cdots n_{t-1}\le Z}
          \left\lfloor\frac{Z}{n_1\cdots n_{t-1}}\right\rfloor
 \le Z(1+\log Z)^{t-1}.
\]
Take $t=r^2$.
\end{proof}

\begin{lemma}[Elementary prime bounds]\label{a:glob-prime-bounds}
There are absolute constants $c,C>0$ such that
$cN/\log N\le\pi(N)\le CN/\log N$ for all $N\ge3$.
\end{lemma}
\begin{proof}
Rosser--Schoenfeld
\cite[Corollary~1, (3.5)--(3.6), p.~69]{RosserSchoenfeld1962}
give $\pi(x)>x/\log x$ for $x\ge17$ and
$\pi(x)<1.25506x/\log x$ for $x>1$.
Decreasing the lower absolute constant to cover $3\le N<17$
proves the stated bounds.
\end{proof}

\begin{lemma}[Retaining the squared norm]\label{a:l2-bilinear}
Let $I$ be an interval, let $f$ be a complex function on the positive
integers, and let $M,Y\ge1$, $E\ge0$ and $C>0$. For
$M\le m_1,m_2<2M$ put
$J(m_1,m_2)=\{n\in[Y,2Y):m_1n\in I,\ m_2n\in I\}$, and suppose that
\[
 \sum_{M\le m_1,m_2<2M}
 \left|\sum_{n\in J(m_1,m_2)}
            f(m_1n)\overline{f(m_2n)}\right|
       \le C M^2Y E^2.
\]
Then, whenever $|a_m|\le1$ and the $b_n$ are complex numbers,
\[
 \left|\sum_{\substack{M\le m<2M,\ Y\le n<2Y\\mn\in I}}
                 a_m b_n f(mn)\right|
       \le C^{1/2}M Y^{1/2}E
                  \left(\sum_{Y\le n<2Y}|b_n|^2\right)^{1/2}.
\]
Since $a_m$ and $b_n$ may vanish, the sum may carry further cutoffs
on $m$ and on $n$.
\end{lemma}
\begin{proof}
By Cauchy--Schwarz in $n$, the square of the left side is at most
$\sum_n|b_n|^2$ times
\[
 \sum_{Y\le n<2Y}\Bigl|\sum_{\substack{M\le m<2M\\mn\in I}}a_mf(mn)\Bigr|^2
 \le\sum_{M\le m_1,m_2<2M}
 \Bigl|\sum_{n\in J(m_1,m_2)}f(m_1n)\overline{f(m_2n)}\Bigr|,
\]
where we expanded the square and used $|a_m|\le1$. The hypothesis
bounds the right side by $CM^2YE^2$.
\end{proof}

\begin{proposition}[A common weight transfer]\label{a:weight-transfer}
Let $X\ge3$, $1\le U\le X^{1/4}$, $X^{-1/4}\le E\le1$, $C\ge1$,
and let $f$ be a function on the positive integers with $|f|\le1$.
Assume that for every interval $I\subseteq[X,2X)$
\[
 \left|\sum_{n:\,mn\in I}f(mn)\right|
        \le C(X/m)E\qquad(1\le m\le U^2),
\]
and that the conclusion of Lemma~\ref{a:l2-bilinear} holds for these
$I$, $C$ and $E$ on every box with $M,Y>U/2$ and $X/4<MY<2X$, also
after interchanging $M$ and $Y$. Then for every interval
$I\subseteq[X,2X)$
\[
 \left|\sum_{n\in I}h(n)f(n)\right|
       \ll_C XE\log^6(2X)
       \quad(h=\mu,\Liou,\Lambda,\mathbf1_{\rm prime}).
\]
For $h=1$ the bound is $CXE$. If the hypotheses hold uniformly after
multiplication of $f(n)$ by every linear phase $\e(\alpha n)$, the
conclusions hold on the intersection of $I$ with any arithmetic
progression, with the same constants.
\end{proposition}
\begin{proof}
Write $u*v$ for Dirichlet convolution and $1$ for the constant
function one. Comparing the divisor sums at prime powers gives
\[
 1*\mu=\mathbf1_{\{1\}},\qquad
 1*\Liou=\mathbf1_{\rm squares},\qquad
 1*\Lambda=\log.
\]
Let $h\in\{\mu,\Liou,\Lambda\}$. Put $A=\mu\mathbf1_{[1,U]}$,
$B=\mu-A$, $h_{\le U}=h\mathbf1_{[1,U]}$ and $h_{>U}=h-h_{\le U}$.
Expand $h=(A+B)*(1*h)$, split $h$ at $U$, use
$B*1=\mathbf1_{\{1\}}-A*1$, and note that $h_{\le U}=0$ on $[X,2X)$.
This gives, on $[X,2X)$,
\begin{equation}\label{a:glob-convolution-identity}
 h=A*(1*h)-(A*h_{\le U})*1+(B*1)*h_{>U}.
\end{equation}
For $h=\Lambda$ this is Vaughan's identity \cite{Vaughan1977}. We bound the three terms.

The first term vanishes for $h=\mu$, since $U<X$. For $h=\Liou$ it is
at most the number of pairs $m\le U$ and squares $k<2X/m$, which is
$\sum_{m\le U}\sqrt{2X/m}\ll(XU)^{1/2}\le X^{5/8}\le XE$. For
$h=\Lambda$, partial summation with the weight $\log k$ in the inner sum
over $k$ with $mk\in I$, followed by $\sum_{m\le U}1/m\ll\log(2X)$,
gives $O(XE\log^2(2X))$; this uses the Type~I estimate on every
subinterval.

The second term is $\sum_{m\le U^2}c_m\sum_{k:\,mk\in I}f(mk)$ with
$|c_m|\le d_2(m)\log(2X)$. By the Type~I estimate and
Lemma~\ref{a:glob-divisor-moments} it is at most
\[
 CXE\log(2X)\sum_{m\le U^2}\frac{d_2(m)}m\ll XE\log^3(2X).
\]

In the third term both variables exceed $U$, because $(B*1)(m)=0$ for
$m\le U$. The coefficients have moduli at most $d_2$ and $\log(2X)$.
Split the variables into $O(\log^2(2X))$ dyadic boxes, call the
variable with the coefficient $d_2$ the variable $n$ with range
$[Y,2Y)$, and divide the other coefficient by $\log(2X)$. Since
$\sum_{Y\le n<2Y}d_2(n)^2\ll Y\log^3(2Y)$,
Lemma~\ref{a:l2-bilinear} bounds each box by $O(XE\log^{5/2}(2X))$.
The sum over the boxes is $O(XE\log^{9/2}(2X))$. This proves the bound
for $\mu$, $\Liou$ and $\Lambda$.

The prime powers $p^j<2X$ with $j\ge2$ contribute
$O(X^{1/2}\log^2(2X))$ to the sum with $\Lambda$, since for each $j$
there are at most $(2X)^{1/j}$ bases. Removing them and summing by
parts with the weight $1/\log n$ gives the bound for
$\mathbf1_{\rm prime}$. For $h=1$ the bound is the Type~I estimate
with $m=1$. For a progression $n\equiv a\pmod d$, insert
$\mathbf1_{n\equiv a\,(d)}=d^{-1}\sum_{r=0}^{d-1}\e(r(n-a)/d)$;
the coefficients have absolute sum one.
\end{proof}

\subsection{A simultaneous inverse estimate}

\begin{lemma}\label{a:weyl-inverse}
Let $d\ge0$ be an integer, $C_d=100^{d+1}$, $0<\delta\le1/8$,
$Y\ge\delta^{-C_d}$ and $0\le\eta\le\delta^{C_d}$.
Suppose $P(x)=\sum_{i=0}^d a_i x^i\in\R[x]$ satisfies
$\|P(n)\|\le\eta$ for all $n$ in a set
$A\subseteq[0,2Y]\cap\Z$ of size at least $\delta Y$.
Then some integer $1\le q\le\delta^{-C_d}$ satisfies
\[
           \|q a_i\|\le \eta\delta^{-C_d}Y^{-i}
                      \qquad(0\le i\le d).
\]
\end{lemma}
\begin{proof}
For $d=0$ take $q=1$. For $d=1$ we prove the assertion with
$10$ in place of $C_1$ throughout. Two consecutive points of
$A$ have gap $1\le r\le 4/\delta$, since all gaps sum to at
most $2Y$. Choose $\theta$ congruent to $ra_1$ modulo one with
$|\theta|=\|ra_1\|\le2\eta$ and put $x=Y|\theta|$.
On $A$ we have $\|\theta n+ra_0\|\le r\eta$.
If $x>0$, the interval of values meets at most $3+2x$ integer
neighborhoods of radius $r\eta$, each containing values from
at most $1+2r\eta Y/x$ integers. Hence
\[
  \delta\le (3+2x)(1/Y+2r\eta/x)
       \le 3/Y+4\eta+4r\eta+6r\eta/x.
\]
The first three terms sum to at most $\delta/2$, so
$x\le12r\eta/\delta$, also true for $x=0$. Evaluating at any
$n\in A$ gives $\|ra_0\|\le r\eta+2x\le\eta\delta^{-10}$.
This proves the linear case with $q=r$.

Let $d\ge2$ and $C=C_{d-1}$. There are at least $\delta^4Y$
positive integers $h\le2Y$ for which at least $\delta^4Y$ pairs
$n,n+h$ belong to $A$. Indeed the total number of pairs is at
least $\delta^2Y^2/3$, the other differences contribute at most
$2\delta^4Y^2$, and each difference contributes at most $3Y$.
For each such $h$, apply induction to $P(x+h)-P(x)$ with
density parameter $\delta^4$ and error $2\eta$. It gives an
integer $1\le q_h\le\delta^{-4C}$ with
\[
       \|q_h d h a_d\|\le \eta\delta^{-5C}Y^{1-d}.
\]
One value $q_0$ of $q_h$ occurs for at least $\delta^{5C}Y$
differences. Apply the linear case to $q_0 d a_d h$ in $h$
with density parameter $\delta^{5C}$ and the displayed error.
The required bounds hold since $Y\ge\delta^{-100C}$ and
$\eta\delta^{-5C}Y^{1-d}\le\delta^{50C}$. We obtain
$1\le r\le\delta^{-50C}$ such that, with $q_1=r q_0 d$,
\[
     q_1\le\delta^{-56C},\qquad
     \|q_1 a_d\|\le\eta\delta^{-55C}Y^{-d}.
\]
Consequently $\|q_1(P(n)-a_d n^d)\|\le\eta\delta^{-60C}$ on $A$,
using $n\le2Y$ and $2^d\le\delta^{-C}$. Apply induction to this
polynomial on $A$, with the original $\delta$ and the new
error, which is at most $\delta^C$. The resulting multiplier
$q'\le\delta^{-C}$ gives $q=q'q_1\le\delta^{-57C}$. For $i<d$
we obtain $\|q a_i\|\le\eta\delta^{-61C}Y^{-i}$, and for $i=d$
the same bound follows by multiplying the preceding leading
coefficient estimate by $q'$. This completes the induction.
\end{proof}

\subsection{Polynomial exponential sums with logarithmic losses}
\label{a:classical-section}

\begin{lemma}[A rational approximation sum]\label{a:classical-rational-sum}
Suppose $(a,r)=1$ and $|\alpha-a/r|\le r^{-2}$, with $r\ge2$.
For $Y,Z\ge1$ and $V_Y(x)=\min(Y,\|x\|^{-1})$, using the value $Y$ at
integers, one has
\[
 \sum_{0\le v\le Z}V_Y(v\alpha)
       \ll (Z/r+1)(Y+r\log(2r)).
\]
\end{lemma}
\begin{proof}
In each consecutive block of at most $\lfloor r/2\rfloor$
indices, two distinct points $v\alpha$ on the circle have
distance at least $1/(2r)$: their difference $h$ has
$0<|h|<r/2$, so $\|ha/r\|\ge1/r$ and
$|h(\alpha-a/r)|<1/(2r)$. Sorting these points by distance
from zero gives a contribution $O(Y+r\sum_{j\le r}1/j)$
per block. There are $O(Z/r+1)$ blocks.
\end{proof}

\begin{lemma}[Weyl's inequality with a logarithmic loss]
\label{a:classical-weyl-log}
Let $g\ge2$ be a fixed integer, $X\ge2$, and let $f$ be a real polynomial of
degree $g$ with leading coefficient $\alpha$. If
$(a,r)=1$ and $|\alpha-a/r|\le r^{-2}$, then, on any interval
of at most $X$ consecutive integers,
\[
 \left|\sum_n\e(f(n))\right|
  \ll_g X\log^{C_g}(2X)
           (r^{-1}+X^{-1}+rX^{-g})^{2^{-g}}.
\]
\end{lemma}
\begin{proof}
The assertion is trivial if $r=1$ or $r>X^g$. Otherwise apply
Cauchy--Schwarz and the identity obtained by expanding a square
$g-1$ times, extending the summand by zero outside its interval.
After fixing the nonzero differences $h_1,\ldots,h_{g-1}$,
the last phase is linear with slope
$g!\alpha h_1\cdots h_{g-1}$. A geometric sum of length at
most $X$ has modulus at most $V_X$ of this slope. Terms with
a zero difference contribute $O_g(X^{g-1})$. Thus, with
$p=2^{g-1}$ and $M=g!X^{g-1}$ rounded upward,
\[
 |S|^p\ll_g X^{p-g}
 \left(X^{g-1}+\sum_{m\le M}r_g(m)V_X(m\alpha)\right),
\]
where $r_g(m)\le2^{g-1}d_{g-1}(m)$ counts the signed products
that give $m=g!|h_1\cdots h_{g-1}|$.
This usual differencing inequality also follows inductively
by grouping the zero differences separately at each expansion;
at each nonzero stage the degree decreases by one and the
highest coefficient is multiplied by the current degree and
the new difference.

Since $V_X^2\le X V_X$, Cauchy--Schwarz, the divisor moment
bound, and Lemma~\ref{a:classical-rational-sum} give
\begin{align*}
 \sum_{m\le M}r_g(m)V_X(m\alpha)
 &\le \left(X\sum_{m\le M}r_g(m)^2\right)^{1/2}
           \left(\sum_{m\le M}V_X(m\alpha)\right)^{1/2}\\
 &\ll_g X^g\log^{C_g}(2X)
           (r^{-1}+X^{-1}+rX^{-g})^{1/2}.
\end{align*}
Here $M\asymp_g X^{g-1}$ and $\log r\ll_g\log(2X)$.
Taking the $p$th root proves the assertion; the diagonal
term is absorbed by the $X^{-1}$ term.
\end{proof}

\begin{lemma}[Polynomial phases at primes away from small denominators]
\label{a:classical-prime-minor-leading}
Fix an integer $s\ge2$. There are $c_s,C_s>0$ such that the
following holds. Let $X\ge3$, $R\ge1$, and let $f$ be a real
polynomial of degree $s$ with leading coefficient $\alpha$.
Suppose that no integers $a,b$ satisfy
\[
       1\le b\le R,\qquad |\alpha-a/b|\le R X^{-s}.
\]
Then, on every interval $I\subseteq[X,2X)$,
\[
 \left|\sum_{n\in I}h(n)\e(f(n))\right|
       \ll_s X\log^{C_s}(2X)R^{-c_s}
 \quad(h=1,\mu,\Liou,\Lambda,\mathbf1_{\rm prime}).
\]
All coefficients may vary with $X$. One may take
$c_s=(16s^2 2^{2s+1})^{-1}$, with an enlarged $C_s$.
\end{lemma}
\begin{proof}
The hypothesis implies $R<X^s$ by rounding $\alpha$ to an
integer. Pigeonholing the points $0,\alpha,\ldots,K\alpha$
modulo one, where $K=\lceil X^s/R\rceil$, gives a reduced
fraction $a/r$ such that
\begin{equation}\label{a:classical-dirichlet-range}
     R<r\le2X^s/R,\qquad |\alpha-a/r|\le r^{-2}.
\end{equation}
The strict lower bound follows because the obtained error
$1/(rK)$ is at most $R X^{-s}$.

Put $L=\log(2X)$. For positive integers $B,D,Y$ of sizes bounded
by a fixed power of $X$, and fixed $k\ge1$,
Lemmas~\ref{a:glob-divisor-moments} and~\ref{a:classical-rational-sum}
imply
\begin{equation}\label{a:classical-product-grid}
 \left(\frac1{DY}\sum_{u\le D}d_k(u)V_Y(Bu\alpha)\right)^2
 \ll_{s,k} L^{k^2}
       \left(\frac B r+\frac B Y+\frac1D+\frac r{DY}\right).
\end{equation}
Apply Cauchy--Schwarz to the numerator. The first squared-norm
factor is $\sum_{u\le D}d_k(u)^2$; the second is
$\sum_{u\le D}V_Y(Bu\alpha)^2$. The second is at most
$Y\sum_{v\le BD}V_Y(v\alpha)$. Inserting the two bounds and
dividing by $(DY)^2$ gives the displayed inequality, absorbing
$\log(2r)$ into $L$.

Set
\[
 \beta=\frac1{16s^2},\qquad
 \gamma=\frac\beta{2^{2s+1}},\qquad
 U=R^\beta,\qquad E=L^{4s^2}R^{-2\gamma}.
\]
We establish Type I and the norm form of Type II required by
Proposition~\ref{a:weight-transfer}. If $E\ge1$, the final
claim follows already from the trivial bound, after increasing
$C_s$; hence assume $E<1$.

For Type I take $m\le U^2$, put $Y=\lceil2X/m\rceil$, and
take $s-1$ differences in $n$. As in the preceding proof,
the $2^{s-1}$th power of the normalized modulus is at most
\[
 O_s\left(\frac1Y+
 \frac1{DY}\sum_{u\le D}d_{s-1}(u)V_Y(Bu\alpha)\right),
 \qquad D=Y^{s-1},\quad B=s!m^s.
\]
Rounding $D$ only changes the implicit constant. The terms in
the last bracket of \eqref{a:classical-product-grid} satisfy
\[
 B/r+r/(DY)\ll_s m^s/R\le R^{-1+1/(8s)},\qquad
 B/Y+1/D\ll_s X^{-3/4}\le R^{-\beta}.
\]
Here $m\le X^{1/(8s)}$ by $R<X^s$. The square root in
\eqref{a:classical-product-grid}, followed by the differencing
root, proves the required Type I estimate with $E$.

For Type II let $M,Y>U/2$ and $X/4<MY<2X$. Take
$|a_m|\le1$ and arbitrary $b_n$. Write $W(m,n)$ for the
indicator of the box and product interval, and put
\[
 S=\sum_{m,n}a_m b_n\e(f(mn))W(m,n),\qquad
 H=\frac{|S|}{M\sqrt Y\,\|b\|_2}.
\]
There is nothing to prove if $b=0$. All sums below extend by
zero outside the indicated boxes. Write
$\Delta_u^m f(mn)=f((m+u)n)-f(mn)$ and use the analogous
notation for differences in $n$.

We write out the first two Cauchy--Schwarz steps, which remove
the coefficients $a_m$ and $b_n$. The first, in $n$, gives
\begin{equation}\label{a:classical-typeII-first}
 H^2\le\frac1M\sum_{|u|<M}|C_u|,\qquad
 C_u=\frac1{MY}\sum_{m,n}a_{m+u}\overline{a_m}
                 \e(\Delta_u^m f(mn))W_u(m,n),
\end{equation}
where $W_u(m,n)=W(m+u,n)W(m,n)$. Harmless absolute
constants allow nonintegral box endpoints. For fixed $u$,
Cauchy--Schwarz in $m$, using $|a_{m+u}\overline{a_m}|\le1$,
gives
\begin{equation}\label{a:classical-typeII-second}
 |C_u|^2\ll\frac1Y\sum_{|v|<Y}|C_{u,v}|,\qquad
 C_{u,v}=\frac1{MY}\sum_{m,n}
       \e(\Delta_v^n\Delta_u^m f(mn))W_{u,v}(m,n),
\end{equation}
with $W_{u,v}(m,n)=W_u(m,n+v)W_u(m,n)$. In each formula
the expanded square is first grouped by the displacement and
then bounded by the sum of absolute values. Cauchy--Schwarz
in $u$, whose averaging mass is bounded, now gives
$H^4\ll (MY)^{-1}\sum_{u,v}|C_{u,v}|$, in which the coefficients
$a_m$ and $b_n$ no longer appear.

Continue, alternating the variables, to a total of $s$
differences in $m$ and $s-1$ in $n$. The phase after these
differences has coefficient of $n$ equal to
\[
          (s!)^2\alpha
             \prod_{i=1}^{s}u_i\prod_{j=1}^{s-1}v_j.
\]
To check this, commute the differences on the phase and take
all $m$ differences first. Every lower power vanishes and the
leading term becomes $s!\alpha n^s\prod_i u_i$.
For fixed $m$ and differences the final support in $n$ is an
interval: each shifted product restriction is linear in $n$,
and all its multiplier values are positive on the support.
A geometric sum therefore applies.

The expansion identity at each stage averages a displacement
with mass $1/M$ or $1/Y$ over the admissible displacements.
The total masses are bounded by an absolute constant;
Cauchy--Schwarz over earlier displacements consequently costs
only a constant depending on $s$. A zero displacement costs
$O_s(M^{-1}+Y^{-1})$. Group the remaining signed products
by absolute value. The $2^{2s-1}$th power of $H$ is bounded by
\[
 O_s\left(M^{-1}+Y^{-1}+
 \frac1{DY}\sum_{u\le D}d_{2s-1}(u)
                    V_Y((s!)^2u\alpha)\right),
 \qquad D=M^sY^{s-1}.
\]
Since $DY=(MY)^s\asymp_s X^s$, all terms in
\eqref{a:classical-product-grid} are $O_s(R^{-\beta})$.
Taking the grid square root and then the differencing root
gives $H\ll_s E$. Undoing its normalization proves the norm
form directly:
\[
 |S|\ll_s M Y^{1/2}E\left(\sum_n|b_n|^2\right)^{1/2}
       \qquad(|a_m|\le1).
\]
This proof is symmetric in the two box lengths. Also
$U\le X^{1/(16s)}\le X^{1/4}$ and
$E\ge R^{-2\gamma}\ge X^{-2s\gamma}\ge X^{-1/4}$.
Proposition~\ref{a:weight-transfer} now applies. Its result
$O_s(XL^{4s^2+6}R^{-2\gamma})$ is stronger than the claimed
bound with $c_s=\gamma$ and, for example, $C_s=4s^2+8$.
\end{proof}

\subsection{Progressions using Dirichlet GRH}\label{a:grh-section}
\begin{lemma}[Progressions using Dirichlet GRH]\label{a:grh-progression}
Let $\gamma=1/20000$ and $X\ge2$. For every integer $1\le R\le X^\gamma$,
every integer $r$ and every interval $I\subseteq[1,X]$,
\[
 \sum_{n\in I,\ n\equiv r\bmod R} h(n)
 =\ind_{h=\Lambda}\ind_{(r,R)=1}\frac{|I|}{\varphi(R)}
    +O(X^{1-\gamma}),
 \qquad h\in\{\mu,\Liou,\Lambda\},
\]
where $|I|$ is the number of integers in $I$. The implied constant is
absolute.
\end{lemma}
\begin{proof}
We bound the Dirichlet series twisted by characters, apply Perron's
formula with the kernel $T^{s+1}/(s(s+1))$, remove this smoothing by a
finite difference, and pass from characters to residue classes.
Implied constants are absolute, and $s=\sigma+it$.

\emph{Growth.} Let $\chi$ be a character modulo $R$, let $\delta_\chi=1$
if $\chi$ is principal and $\delta_\chi=0$ otherwise, and let
$F(s)=L(s,\chi)((s-1)/s)^{\delta_\chi}$. By Dirichlet GRH, $F$ is
holomorphic and nonzero in $\sigma>1/2$. Partial summation gives
$L(s,\chi)=\delta_\chi\varphi(R)R^{-1}s/(s-1)+O(R|s|/\sigma)$ for
$\sigma>0$. Hence $|F(s)|\ll R(2+|t|)$ on the disc of radius $7/5$
about $2+it$, and for $\sigma\ge9/8$ the Euler product gives a branch of
$\log F$ with $|\log F(s)|\ll1$. For $63/64\le\sigma\le2$ let
$c=\max(9/8,\sigma)+it$. The disc of radius $1/2$ about $c$ lies in
$\Re z>1/2$ and in the disc of radius $7/5$ about $2+it$. The
Borel--Carath\'eodory inequality with the radii $1/2$ and $1/7$
therefore gives
$|\log F(z)|\le\frac45\log(R(2+|t|))+O(1)$ for $|z-c|\le1/7$, since
$2\cdot\frac17/(\frac12-\frac17)=\frac45$. As $|s-c|\le9/64<1/7$, we
obtain $|F(s)|^{-1}\ll(R(2+|t|))^{4/5}$, and Cauchy's estimate on the
disc of radius $1/1024$ about $s$ gives
$|F'(s)/F(s)|\ll\log(2R(2+|t|))$.

Let $\rho=\delta_\chi$ if $h=\Lambda$ and $\rho=0$ otherwise. For
$\sigma>1$ the Dirichlet series of $\chi h$ is $1/L(s,\chi)$,
$L(2s,\chi^2)/L(s,\chi)$ or
$-L'(s,\chi)/L(s,\chi)=-F'/F+\delta_\chi/(s-1)-\delta_\chi/s$. Since
$|L(2s,\chi^2)|\le\zeta(63/32)$ for $\sigma\ge63/64$, it equals
$\rho/(s-1)+G(s)$, where $G$ is holomorphic in $\sigma>1/2$ and
$|G(s)|\ll(R(2+|t|))^{4/5}$ for $63/64\le\sigma\le2$.

\emph{Perron formula.} Let $a_n=\chi(n)h(n)$ and
$S(T)=\sum_{n<T}(T-n)a_n$ for integers $T\ge1$. Since
$(2\pi i)^{-1}\int_{(2)}y^s\,ds/(s(s+1))=\max(0,1-1/y)$ for $y>0$,
\[
 S(T)=\frac1{2\pi i}\int_{(2)}\Bigl(\frac\rho{s-1}+G(s)\Bigr)
       \frac{T^{s+1}}{s(s+1)}\,ds .
\]
Move the line of integration to $\sigma=63/64$. In the strip
$|s(s+1)|\ge(1+t^2)/4$ and $|s-1|^{-1}\le64$, so the horizontal
integrals tend to zero. The pole at $s=1$ gives $\rho T^2/2$, and the
new line gives $O(R^{4/5}T^{127/64})$.

\emph{Unsmoothing.} For integers $N,H\ge1$,
\[
 S(N+H)-S(N)=H\sum_{n<N}a_n+\sum_{0\le j<H}(H-j)a_{N+j}.
\]
Take $1\le N\le2X$ and $H=\lceil X^{999/1000}\rceil$, so that
$N+H\le4X$ and $|a_n|\le\log(4X)$ for $n<N+H$. Divide by $H$, and use
$R^{4/5}\le X^{1/25000}$ and $1/25000+127/64-999/1000<1-1/2000$. This
gives $\sum_{n<N}\chi(n)h(n)=\rho N+O(X^{1-1/2000})$.

\emph{Residue classes.} For $(r,R)=1$, orthogonality of characters gives
\[
 \sum_{\substack{n<N\\n\equiv r\ (R)}}h(n)
 =\ind_{h=\Lambda}\frac N{\varphi(R)}+O(X^{1-1/2000})
 \qquad(1\le N\le2X),
\]
for every modulus $R\le X^\gamma$. Now let $d=(r,R)>1$. For $\Lambda$,
only powers of primes dividing $d$ lie in the class; they contribute
$O(\log(2R)\log(2X))$. For $\Liou$, write $n=dm$; by complete
multiplicativity the sum is $\Liou(d)$ times a sum over the unit class
$m\equiv r/d$ modulo $R/d$. For $\mu$, the sum vanishes unless $d$ is
squarefree. Then it is $\mu(d)$ times the sum of $\mu(m)$ over the
$m\equiv r/d\pmod{R/d}$ with $(m,d)=1$, which form at most $R$ unit
classes modulo $R$. Since $RX^{1-1/2000}\le X^{1-\gamma}$, every class
satisfies the last display with the error $O(X^{1-\gamma})$ and with
main term zero when $(r,R)>1$. For $I=[u,v]\cap\Z$, subtract the
estimates at $N=v+1$ and $N=u$.
\end{proof}

\subsection{Fixed prime dilations}\label{a:prime-dilations}
K\'atai's criterion \cite{Katai1986} deduces cancellation against every bounded
multiplicative function from cancellation in the correlations of a
sequence at two distinct prime dilations. Lemma~\ref{a:prime-transfer}
is the finite inequality behind it, for one finite set of primes and one
scale. Lemma~\ref{a:katai} then takes the limits.

\begin{lemma}[Finite-prime transfer with an $L^2$ input]
\label{a:prime-transfer}
Let $\mathcal P$ be a finite set of primes and $V=\sum_{p\in\mathcal P}p^{-1}$.
Let $N\ge1$, let $b:\mathbb N\to\mathbb C$ be multiplicative with
$|b(n)|\le C$, where $C\ge1$, and let $w:\mathbb N\to\mathbb C$ vanish
outside $[1,N]$. Write
\begin{align*}
 A_N^2&=\frac1N\sum_{n\le N}|w(n)|^2,
 & R_N&=\sum_{p\in\mathcal P}\frac1N
                  \sum_{\substack{n\le N\\p^2\mid n}}|w(n)|,\\
 D_N&=\sum_{p\in\mathcal P}\frac1N
                  \sum_{m\le N/p}|w(pm)|^2,
 & E_N&=\sum_{p<q\in\mathcal P}\left|
       \frac1N\sum_{m\le N/\max(p,q)}w(pm)\overline{w(qm)}\right|.
\end{align*}
Then
\begin{equation}\label{a:prime-transfer-bound}
 V\left|\frac1N\sum_{n\le N}b(n)w(n)\right|
 \le C A_N\sqrt{V+\frac{|\mathcal P|^2+2|\mathcal P|V}{N}}
       +(C+C^2)R_N+C^2\sqrt{D_N+2E_N}.
\end{equation}
\end{lemma}
\begin{proof}
Put $\omega_{\mathcal P}(n)=\sum_{p\in\mathcal P}\mathbf1_{p\mid n}$.
Count the multiples of $p$ and of $pq$ up to $N$; each floor differs
from its argument by less than one. This gives
\[
 \frac1N\sum_{n\le N}(\omega_{\mathcal P}(n)-V)^2
 \le V+\frac{|\mathcal P|^2+2|\mathcal P|V}{N}.
\]
By Cauchy--Schwarz, replacing $V$ by $\omega_{\mathcal P}(n)$ on the left
of \eqref{a:prime-transfer-bound} costs at most the first term on the
right. Then write $n=pm$ and replace $b(pm)$ by $b(p)b(m)$. This
changes nothing unless $p\mid m$, so the total error is at most
$(C+C^2)R_N$. The remaining expression is
\[
 \left|\frac1N\sum_{m\le N}b(m)
                       \sum_{p\in\mathcal P}b(p)w(pm)\right|
 \le C\left(\frac1N\sum_{m\le N}
                  \left|\sum_{p\in\mathcal P}b(p)w(pm)\right|^2
         \right)^{1/2}
 \le C^2\sqrt{D_N+2E_N},
\]
where the last step expands the square and bounds the off-diagonal
terms by their absolute values.
\end{proof}

In applications $\mathcal P$ is fixed while $N\to\infty$ and while
any $L^2$ approximation is removed; only afterward is $\mathcal P$
enlarged. Since \eqref{a:prime-transfer-bound} is explicit, $b$ and
$w$ may depend on $N$. In particular the values $b_N(p)$ need not
converge, and $w$ need not be bounded.

\begin{lemma}[Uniform finite-prime form of K\'atai's argument]
\label{a:katai}
Suppose $|b_X(n)|\le1$ for $n\le X$, possibly with additional
parameters. Suppose that for distinct fixed primes $p,p'$ above
some fixed threshold one has
\[
 \sum_{m\le X/\max(p,p')} b_X(pm)\overline{b_X(p'm)}=o_{p,p'}(X)
\]
uniformly in the additional parameters. Then
$\sum_{n\le X}u(n)b_X(n)=o(X)$ uniformly in those parameters for
every bounded multiplicative function $u$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{a:prime-transfer} with $N=X$, $b=u$,
$w=b_X\mathbf1_{[1,X]}$ and
$C=\max(1,\|u\|_\infty)$. For every fixed finite set $\mathcal P$
of allowed primes, its parameters satisfy
\[
 A_X\le1,\qquad R_X\le\sum_{p\in\mathcal P}p^{-2},\qquad
 D_X\le V,\qquad E_X=o_{\mathcal P}(1),
 \qquad V=\sum_{p\in\mathcal P}p^{-1}.
\]
All four bounds are uniform in the additional parameters; the last
uses only finitely many of the assumed pair estimates. Divide
\eqref{a:prime-transfer-bound} by $V$ and first let $X\to\infty$.
The resulting bound is $O_C(V^{-1/2}+V^{-1}\sum_p p^{-2})$.
Then enlarge $\mathcal P$ within the allowed primes, whose reciprocal
sum diverges. This proves the claimed uniform $o(X)$.
\end{proof}

\subsection{Polynomial phases from the same progression estimate}
\label{a:polynomial-phases}

We deduce part~(iii) of Theorem~\ref{master:A} from
Lemma~\ref{a:grh-progression}. Besides that lemma, the proof uses only
the minor-arc estimates of Lemma~\ref{a:classical-prime-minor-leading}
and of Lemma~\ref{a:linear-minor} below.

\begin{lemma}[The linear minor arcs]\label{a:linear-minor}
Let $X\ge3$, $R\ge2$ and $\alpha\in\R$. Suppose there are no integers
$a,b$ with $1\le b\le R$ and
$|\alpha-a/b|\le R/X$. Uniformly for intervals $I\subseteq[X,2X)$,
\[
 \left|\sum_{n\in I}h(n)\e(\alpha n)\right|
 \ll X\log^8(2X)R^{-1/32},
 \qquad h\in\{1,\mu,\Liou,\Lambda,\mathbf1_{\rm prime}\}.
\]
The constant is absolute.
\end{lemma}
\begin{proof}
The hypothesis implies $R<X$ by rounding $\alpha$ to an integer.
Dirichlet approximation, with $K=\lceil X/R\rceil$, gives a reduced
fraction $a/r$ such that
\[
 R<r\le 2X/R,\qquad
 |\alpha-a/r|\le (rK)^{-1}\le r^{-2}.
\]
If the reduced denominator were at most $R$, its error would be
at most $R/X$, contrary to the hypothesis. Put $U=R^{1/16}$;
integer parts in the splitting parameter change only absolute constants.
For $m\le U^2$, and $R$ above an absolute constant, we have $m<r/2$.
The reduced fraction therefore gives
\[
 \|m\alpha\|\ge r^{-1}-m r^{-2}\ge(2r)^{-1}.
\]
A geometric sum on every subinterval of length $O(Y)$, $Y=X/m$,
is at most $O(r)$, and its normalized size is
$O(m/R)=O(R^{-7/8})$. This is the required Type~I bound.

For Type~II let $M,Y>U/2$ and $X/4<MY<2X$. After the first
Cauchy--Schwarz step, the absolute correlation for multipliers
$m_1,m_2$ is bounded by
$C\min(Y,\|(m_1-m_2)\alpha\|^{-1})$. This bound is valid for
every interval produced by the product cutoff. The diagonal contributes
$O(MY)$. Lemma~\ref{a:classical-rational-sum}, applied to the remaining
differences, gives
\[
 \begin{aligned}
 \frac{1}{M^2Y}\sum_{m_1,m_2}
  \left|\sum_{n\in J(m_1,m_2)}
       \e(\alpha(m_1-m_2)n)\right|
 &\ll \log(2X)\left(\frac1r+\frac1M+\frac1Y+\frac r{MY}\right)\\
 &\ll \log(2X)R^{-1/16}.
 \end{aligned}
\]
Here $r/(MY)\ll R^{-1}$ and $M,Y\gg R^{1/16}$. Consequently
Lemma~\ref{a:l2-bilinear} supplies its squared-norm form with
$E=\log^2(2X)R^{-1/32}$, after enlarging its fixed constant.
If $E\ge1$, the stated conclusion follows from the trivial bound;
otherwise $X^{-1/4}\le E<1$ and $U\le X^{1/4}$.
Proposition~\ref{a:weight-transfer} gives the assertion. Bounded $R$
is absorbed by the same trivial bound.
\end{proof}

\begin{theorem}[Polynomial phases using Dirichlet GRH]
\label{a:polynomial-twist}
Put $\epsilon_0=1/20000$ and, for $k\ge1$, put
\[
                 \epsilon_k=
             \frac{\epsilon_{k-1}}{1024k^2 4^k}.
\]
For each fixed $k\ge1$ there is $C_k>0$ such that, for every
$N\ge2$, every real polynomial $Q$ of degree at most $k$, every
integer progression $a+d\Z$ with $d\ge1$, every interval
$I\subseteq[1,N]$, and $h\in\{\mu,\Liou\}$,
\[
 \left|\sum_{n\in I\cap(a+d\Z)}h(n)\e(Q(n))\right|
                  \le C_k N^{1-\epsilon_k}.
\]
The constant $C_k$ depends only on $k$.
\end{theorem}
\begin{proof}
We prove the bound for intervals $I\subseteq[X,2X)$ and sum
dyadically at the end. At each degree $k\ge1$, the bound without a
progression implies the bound on progressions with the same constant:
insert
\[
       \mathbf1_{n\equiv a\ (d)}
        =d^{-1}\sum_{j=0}^{d-1}\e(j(n-a)/d),
\]
whose coefficients have absolute sum one, and note that adding a
linear phase does not raise the degree.

For $k=1$ write $Q(n)=\alpha n+\beta$ and take
$R=X^{\epsilon_0/4}$. In the minor arcs, Lemma~\ref{a:linear-minor}
gives $O(X\log^8(2X)R^{-1/32})$, which is
$O(X^{1-\epsilon_1})$. In a major arc choose integers
$b\le R$ and $a$ with $|\alpha-a/b|\le R/X$. Split into the
$b$ residue classes modulo $b$. On each, $\e(an/b+\beta)$ is
constant. By Lemma~\ref{a:grh-progression}, every partial sum
of $h$ on this class is $O(X^{1-\epsilon_0})$, since
$b\le X^{\epsilon_0/4}\le(2X)^{\epsilon_0}$.
The factor $\e((\alpha-a/b)n)$ has supremum one and total
variation $O(R)$ on $[X,2X)$. Partial summation and then summation
over the classes cost at most $O(bR)$, giving
$O(X^{1-\epsilon_0}R^2)=O(X^{1-\epsilon_0/2})$.
This proves the degree-one bound and, by the observation above,
its version on arbitrary progressions.

Now suppose the result, including arbitrary progressions, holds through
degree $k-1\ge1$. Write $Q(n)=\alpha n^k+Q_0(n)$, with
$\deg Q_0\le k-1$, allowing $\alpha=0$, and put
$R=X^{\epsilon_{k-1}/4}$. If no approximation
\[
       1\le b\le R,\qquad |\alpha-a/b|\le R X^{-k}
\]
exists, Lemma~\ref{a:classical-prime-minor-leading} gives
$O_k(X\log^{A_k}(2X)R^{-c_k})$ with a constant $A_k$ and
$c_k=(16k^2 2^{2k+1})^{-1}$. Since $R^{c_k}=X^{8\epsilon_k}$, this is
$O_k(X^{1-\epsilon_k})$.

Otherwise split into classes $n\equiv r\pmod b$. The factor
$\e(an^k/b)$ is constant on each class. The induction hypothesis
bounds every partial sum of $h(n)\e(Q_0(n))$ there by
$C_{k-1}X^{1-\epsilon_{k-1}}$, uniformly in the class and in
the coefficients of $Q_0$. For $\Delta=\alpha-a/b$, the factor
$\e(\Delta n^k)$ has total variation at most
$2\pi|\Delta|((2X)^k-X^k)=O_k(R)$. Partial summation, followed
by the sum over at most $R$ classes, therefore gives
\[
 O_k(R^2X^{1-\epsilon_{k-1}})
       =O_k(X^{1-\epsilon_{k-1}/2}).
\]
This proves the degree-$k$ bound without a progression, and hence
with one. Bounded $X$ are covered by enlarging $C_k$. Finally, summing
the dyadic bounds over the pieces of $I$ gives $O_k(N^{1-\epsilon_k})$.
\end{proof}

\subsection{Prime-pair transfer and fixed polynomial phases}\label{a:qualitative-transfers}

\begin{lemma}[Prime-pair transfer without a logarithmic loss]
\label{ccost:pair-transfer}
Let $|F_X|\le1$ on $[X,2X)$ and fix $0<b<1/10$.
For boxes $M\le m<2M$, $Y\le y<2Y$ with
$M,Y>X^b/2$ and $X/4<MY<2X$, define
\[
 R_X(m,m';Y)=Y^{-1}\sup_J
  \left|\sum_{y\in J}F_X(my)\overline{F_X(m'y)}\right|,
\]
where $J\subseteq[Y,2Y)$ is an interval on which both products
belong to $[X,2X)$. Suppose uniformly over these boxes and any
additional parameters that
\[
 \left(\frac{\log(2M)}M\right)^2
       \sum_{\substack{M\le p,p'<2M\\p,p'\ {\rm prime}}}
                  R_X(p,p';Y)\le E_b(X).
\]
For every multiplicative $|u|\le C$, uniformly over intervals
$I\subseteq[X,2X)$,
\[
 X^{-1}\left|\sum_{n\in I}u(n)F_X(n)\right|
              \ll_C b+(\log X)^{-1}+\sqrt{E_b(X)}.
\]
It suffices that $R_X\le\varepsilon_b(X)+D_X$,
$\varepsilon_b(X)\to0$, $D_X\ge0$, and the average of $D_X$
over all integer pairs is $o_b((\log X)^{-2})$.
\end{lemma}
\begin{proof}
The elementary prime bounds in Lemma~\ref{a:glob-prime-bounds}
give $\sum_{p\le T}\log p\ll T$,
$\pi(T)\ll T/\log(2T)$, and
$\sum_{p\le T}(\log p)/p\ll\log(2T)$.
Multiply the sum by $\log X$ and replace this factor by
$\log n$ at cost $O_C(X)$. Expand
$\log n=\sum_{p^j\mid n}\log p$. Terms with $j\ge2$ cost
$O_C(X)$, since $\sum_{p,j\ge2}(\log p)p^{-j}<\infty$.
The same estimate permits replacing $u(py)$ by $u(p)u(y)$;
the discrepancy is supported on $p\mid y$.
Primes $p\le X^b$ contribute $O_C(bX\log X+X)$.
For $p>X^{1-b}$, sum first over $y\le2X^b$ and use
$\sum_{p\le2X/y}\log p\ll X/y$; this has the same bound.

Split the remaining two variables into dyadic boxes. There are
$O(\log X)$ relevant boxes, with a bounded number of $Y$ for
each $M$, and they satisfy the displayed restrictions. With
$a_p=u(p)\log p$ and the middle-prime restriction included,
Cauchy--Schwarz in $y$ bounds a box sum squared by
\[
 C^2Y\sum_{Y\le y<2Y}
       \left|\sum_{\substack{M\le p<2M\\py\in I}}a_pF_X(py)\right|^2
 \ll_C Y^2\log^2(2M)\sum_{p,p'}R_X(p,p';Y)
 \ll_C (MY)^2E_b(X).
\]
After expansion the permitted interval is
$[Y,2Y)\cap I/p\cap I/p'$, so the stated supremum covers it.
Sum the square-root bounds and divide by $X\log X$.
For the sufficient condition, the prime count bounds the
$\varepsilon_b$ contribution by a constant times $\varepsilon_b$;
positivity bounds the remaining prime sum by the full integer
pair sum. First let $X\to\infty$, then $b\downarrow0$.
Summing dyadic intervals geometrically gives the corresponding
uniform assertion on all intervals of $[1,X]$.
\end{proof}

\begin{lemma}[Fixed polynomial phases]\label{ccost:aperiodic-phase}
For fixed bounded progression-aperiodic multiplicative $u$ and
fixed real polynomial $Q$,
\[
 \sup_{I\subseteq[1,X]}
       \left|\sum_{n\in I}u(n)\mathrm e(Q(n))\right|=o(X).
\]
The constant term of $Q$ may vary, and a fixed progression may
be imposed.
\end{lemma}
\begin{proof}
Expand a fixed progression into rational linear characters.
If all positive-degree coefficients of $Q$ are rational, the
phase is periodic and the assertion follows by subtracting
progression prefix sums. Such a prefix error is uniformly $o(X)$
up to $X$: first discard prefixes below a fixed threshold.
Otherwise let $j$ be the highest irrational degree. For fixed
distinct primes $p,p'$, the corresponding coefficient in
$Q(pn)-Q(p'n)$ is irrational. Split into a fixed number of
residue classes to remove all higher rational-degree phases.
On each class, iterating the estimate~\eqref{a:weyl} with a fixed
differencing range and then letting that range grow proves
uniform $o(X)$ interval sums: every final nonzero linear
coefficient is irrational, so its geometric mean vanishes.
Apply Lemma~\ref{a:katai} to
$\mathbf1_I(n)\mathrm e(Q(n))$; its pair interval is exactly
$I/p\cap I/p'\cap[1,X/\max(p,p')]$. The bounds for every
fixed pair are uniform in $I$. Constant phases have modulus one.
\end{proof}

\subsection{A folded digit identity}\label{ccost:fold-section}
In this subsection $\beta^2=a\beta+1$, $a\ge1$, and $\gamma=-\beta^{-1}$. Let $\mathcal O=\mathbb Z[\beta]$. For $t\in\mathcal O$ with $t,t'\ge0$
both expansions are finite, and a word is greedy exactly when each $a$ is
followed by zero toward lower powers, by
Lemma~\ref{c:quadratic-finiteness}. Put
\[
 d_i=e_i(t),\quad D_i=e_{-i}(t'),\qquad
 (u_k,v_k)=(d_{2k},d_{2k+1}),\quad
 (U_k,V_k)=(D_{2k},D_{2k+1}).
\]
\begin{lemma}[Folded digit identity]\label{ccost:fold}
There is a finitely supported binary sequence $h_k$
such that
\begin{equation}\label{ccost:fold-form}
 u_k-U_k=h_k-h_{k-1},\qquad v_k+V_k=a h_k .
\end{equation}
Conversely, two finite legal words satisfying these
relations represent conjugate values. Reading $(u_k,v_{k-1})$
in decreasing $k$, starting with $h_k=0$ above the support,
gives
\begin{equation}\label{ccost:fold-transition}
 h_{k-1}=\mathbf1_{\{v_{k-1}>0\}\ \cup\
                   \{u_k=0,\ h_k=1\}},\quad
 U_k=u_k+h_{k-1}-h_k,\quad V_{k-1}=a h_{k-1}-v_{k-1}.
\end{equation}
For a positive integer $v$ the terminal depth is
\begin{equation}\label{ccost:fold-depth}
 j(v)=2\left\lceil\tfrac12\lfloor\log_\beta v\rfloor
                                                     \right\rceil .
\end{equation}
\end{lemma}
\begin{proof}
At each cut use
\[
 r_i(t)=\sum_{j<i}d_j\beta^{j-i},\qquad
 y_i(t)=\sum_{j\ge i}d_j\gamma^{j-i}.
\]
Thus $0\le r_i<1$, $-1<y_i<\beta$ by the strict finite
geometric sums, and $y_i\ge\beta-1$ implies $d_i=a$ and
$r_i<1/\beta$. Indeed $d_i<a$ gives
$y_i=d_i-\beta^{-1} y_{i+1}<a-1+\beta^{-1}=\beta-1$.
The same bounds hold for $t'$.

Since $\sum_i(d_i-(-1)^i D_i)\beta^i=0$, put
\[
 C_i=\sum_{j<i}(d_j-(-1)^j D_j)\beta^{j-i}
       =-\sum_{j\ge i}(d_j-(-1)^j D_j)\beta^{j-i}\in\mathcal O .
\]
The two expressions give
\[
 C_i=r_i(t)+(-1)^i\beta^{-1} y_{1-i}(t'),\qquad
 C_i'=(-1)^i\beta r_{1-i}(t')-y_i(t).
\]
Starting far below the words with $C_{2k}=0$,
suppose $C_{2k}\in\{0,1\}$. Then
$C_{2k+1}=h_k/\beta$ for the integer
$h_k=C_{2k}+u_k-U_k$. Its conjugate $-\beta h_k$
lies in $(-2\beta,1)$, proving $h_k\in\{0,1\}$.
Next
\[
 C_{2k+2}=h_k+m/\beta,\qquad m=v_k+V_k-a h_k,
 \qquad -\beta<h_k-\beta m<\beta+1 .
\]
If $h_k=0$, then $m\ge0$ and the inequalities force
$m=0$. If $h_k=1$ the only possibilities are zero and
one. The latter gives $C_{2k+2}'=1-\beta$, so
$y_{2k+2}(t)\ge\beta-1$ and $r_{2k+2}(t)<1/\beta$.
This contradicts $C_{2k+2}=1+1/\beta$ by the first
formula for the lift. This proves the induction and
\eqref{ccost:fold-form}. Conversely these relations give
the zero sum above by telescoping, since
$1+a\beta-\beta^2=0$. Legality gives the greedy words.

If $v_{k-1}>0$ or $u_k=0,\ h_k=1$, the equations force
$h_{k-1}=1$. If $v_{k-1}=0,\ h_{k-1}=1$, then
$V_{k-1}=a$ forces $U_k=0$ by legality in the reversed
indexing. Thus $u_k=0,\ h_k=1$, proving
\eqref{ccost:fold-transition}. In particular every nonzero
input pair fixes the new state independently of the
incoming state. At the top nonzero pair $(u_k,v_{k-1})$
of an integer $v$, we have $h_k=0$ and $U_k>0$,
all $U_l$ for $l>k$ and $V_l$ for $l\ge k$ being zero.
For $k>0$ this gives the lowest digit at $-2k$.
If the highest digit has index zero, $1\le v\le a$
is a single digit. This proves \eqref{ccost:fold-depth}.
\end{proof}

\section{Integer-base windows, arithmetic sampling and automatic systems}
\label{app:integer}
\subsection{The local contraction}\label{b:sec-local}\label{b:digital}

This subsection proves a contraction for a finite positive measure of
polynomial models satisfying four tests. The models themselves are
constructed in Section~\ref{b:sec-global}.

\subsubsection{Notation and digit windows}

Haar measure on $\T=\R/\Z$ has mass one.
For a positive integer $L$, put $[L]=\{0,\ldots,L-1\}$.
The symbol $\E$ means integration under the specified law, uniform
if none is specified; an outer data measure need not have
mass one. The local scale is $N$. In the applications it is a small power
of the length of the inner variable.

The digit weights $w$, the function $\chi_w$, the carry defect $D(w)$ and
the contraction parameter $\Gamma(w)$ are defined in
\eqref{b:def-digit-weights} and \eqref{b:mb-defect}. For a power \(Q\) of
\(q\) put \(F_{Q,w}(x)=\chi_w(\lfloor Q\{x\}\rfloor)\), a function with
\(Q\) cells on the circle. For every real \(y\),
\begin{equation}\label{b:def-window-product}
 \prod_{h=1}^{m}F_{Q,w}(y/Q^h)
       =\chi_w(\lfloor y\rfloor\bmod Q^m).
\end{equation}
This follows by reading the \(m\) consecutive base-\(Q\) digits; within
each such digit, \(f_w\) reads its base-\(q\) digits. Leading zeros
contribute zero. On \(0\le y<Q^m\) this is the original character;
outside that range we always use the periodic product. Conjugation
negates all weights and preserves the defect.

\subsubsection{The four local tests}\label{b:sp-local}

\begin{theorem}[The local window theorem]\label{b:local-window}
Fix integers $s\ge1$, $d_0\ge0$, $g\in\{1,2\}$, and a finite nonempty
list of bases $q_a\ge2$ with finite nonempty index sets $S_a$.
Fix positive real numbers $h_{b,a}$, a number
$L_*>\max_a h_{b,a}+1$, and $0<\upsilon\le1/10$.
Choose a distinguished base $q_*$, a position $j_*\in S_*$, the
reference label $\alpha_*=(g,*,j_*)$ and a set
\[
  \alpha_*\in\mathcal L\subseteq\{(g,*,j):j\in S_*\}.
\]
There is $\epsilon_*>0$, depending only on these data and given explicitly
in \S\ref{b:window-tree}, such that the following holds for each fixed
$0<\epsilon_0\le\epsilon_*$ and all sufficiently large $N$.

At each position let $w_{a,j}$ be a real vector of $q_a$ digit weights
with zero initial entry. In group $i$ use the signed vector
$(-1)^{i-1}w_{a,j}$. Put
\[
 \begin{gathered}
 Q=q_*^{\lfloor\epsilon_0\log_{q_*}N\rfloor},\qquad
 Q_a=q_a^{\lfloor\log_{q_a}Q\rfloor},\qquad Q_*=Q,\\
 m_a'=\lceil L_*\log_{Q_a}N\rceil,\qquad
 |H_a-h_{b,a}\log_{Q_a}N|\le s+5,\qquad
 Z=\lfloor N^2\rfloor,\quad T=Q^{300}.
 \end{gathered}
\]
The $H_a$ are positive integers. Choose an integer $1\le h_*\le H_*$
and put $T_*=Q^{h_*}$. Let $M_0$ be a positive integer divisible by
every $Q_a^{H_a}$.

The data, endowed with a finitely supported nonnegative measure of
bounded mass, consist of real polynomials
$P_\alpha$, $\alpha=(i,a,j)$, of degree $s$ whose leading coefficient
is $C_i$, independent of $a,j$; positive integers $d,R_0$ with
$R_0\le N^{0.76}$; and a real polynomial $D$ of degree at most $d_0$.
There is no bound on $d$, on the lower coefficients of the $P_\alpha$,
or on the coefficients of $D$.
Write $\mathbb E_{\rm data}$ for integration against that measure, and
let $x\in[Z]$, $t\in[T]$ be independent uniform integers.
The data, their measure, the digit weights and the integers
$H_a,h_*,M_0$ may vary with $N$, but these integers are the same for all
data points. The bounds for the data mass and for the constants in
conditions (iii) and (iv) are fixed. Conditions (i) and (ii) hold at every
point of the support.
Assume the following four conditions.

\begin{enumerate}
\item If $s\ge2$, for every group $i$, every base $a$, every upper height
$H_a<h\le m_a'$ and all integers
$|k|\le N^\upsilon$, $1\le|l|\le N^\upsilon$,
\begin{equation}\label{b:sp-root}
 \left\|R_0^s\left(kC_i/Q_a^h+lC_g/T_*\right)\right\|
                                                    \ge N^{-1/2}.
\end{equation}
If $s=1$, take $R_0=1$ and require the analogous test for
$|k|\le Q^{30}$, $1\le|l|\le Q^{30}$ with lower bound $Q^{-100}$.

\item For every $x\in[Z]$ there are real numbers $\Omega_\alpha(x)$, equal
to $\Omega_{\alpha_*}(x)$ for $\alpha\in\mathcal L$. For every integer
$z$ with $|z|\le2N^2$ and $z\equiv x\pmod{R_0}$,
\begin{equation}\label{b:sp-lowform}
 P_\alpha(z+dt)\equiv
 P_\alpha(z)+\Omega_\alpha(x)t+g_{\alpha,x,z}(t)\pmod{M_0}
\end{equation}
for all integers $|t|\le3T$, where $g_{\alpha,x,z}$ is a real
polynomial of degree at most $s$ satisfying
$|g_{\alpha,x,z}(t)|\le Q^{-10}$ for every real $|t|\le3T$.

\item Set $v_{\alpha,h}=\Omega_\alpha(x)/Q_a^h$ and
$v_0=\Omega_{\alpha_*}(x)/T_*$. A lower pair $(\alpha,h)$ is called
near if $\alpha\in\mathcal L$ and $|h-h_*|\le8$.
Outside an event of mass $O(Q^{-1})$ in the data and $x$, require
\begin{align}
 \|k v_{\alpha,h}\|&\ge Q^{-40}
       &&\bigl(\text{near},\ 1\le|k|\le Q^{30}\bigr),\label{b:sp-marg}\\
 \|k v_{\alpha,h}+l v_0\|&\ge Q^{-50}
       &&\bigl(\text{all other lower pairs},\
                         1\le|k|,|l|\le Q^8\bigr).\label{b:sp-mix}
\end{align}
All test indices are integers, and $1\le h\le H_a$.

\item For every $\alpha\in\mathcal L\setminus\{\alpha_*\}$ and every
half-open arc $I\subseteq\mathbb R/\mathbb Z$,
\begin{equation}\label{b:sp-base}
 \mathbb E_{\rm data,x}\,
 \boldsymbol1_{\{(P_\alpha(x)-P_{\alpha_*}(x))/T_*\bmod1\in I\}}
                                          \ll |I|+Q^{-3}.
\end{equation}
\end{enumerate}

Then, with the contraction parameter $\Gamma$ of \eqref{b:mb-defect}, there are constants
$c,C>0$ depending only on the fixed parameters, the bound for the
data mass and the constants in the hypotheses, such that
\begin{equation}\label{b:sp-loc}
 \mathbb E_{\rm data}\left|
 \mathbb E_{x,t}\e(D(x+dt))
  \prod_{i=1}^g\prod_a\prod_{j\in S_a}\prod_{h=1}^{m_a'}
 F_{Q_a,\,(-1)^{i-1}w_{a,j}}
       \bigl(P_{i,a,j}(x+dt)/Q_a^h\bigr)\right|
                    \le C Q^{-c\Gamma(w_{*,j_*})}.
\end{equation}
These constants and the lower bound for $N$
are independent of all digit weights.
The assertion remains valid with any factor of modulus at most one
that is measurable in the data and constant in the inner variables.
\end{theorem}

The proof fills the rest of this subsection. The upper windows, at the
heights $h>H_a$, are removed first. A finite tree of substitutions writes
$x$ in terms of independent variables $y_e$ such that each upper window is
affine in one of them (\S\ref{b:window-tree}), and differencing in $y_e$
cancels it. The lower windows are affine in $t$ by \eqref{b:sp-lowform};
all but those of $\mathcal L$ at height $h_*$ are canceled by differencing
in $t$. The displacements in both steps are drawn from laws for which a
paired readout rarely changes (Lemmas~\ref{b:sp-upperdraw}
and~\ref{b:sp-lowerdraw}). There remains a cube product of digit
characters at height $h_*$, and Lemma~\ref{b:lem-randomoffsets} bounds it
from the individual laws of its offsets.

\paragraph{Laws for the auxiliary shifts.}
We use the tent $K_\rho$ of Lemma~\ref{a:tent}. We first give the law for
an upper window.

\begin{lemma}\label{b:sp-upperdraw}
Let $v(\boldsymbol z)=\sum_{\alpha} c_\alpha\boldsymbol z^\alpha$
have $m$ listed monomials of degree at most $s-1$ and real
coefficients. Let $B$ be a positive integer and $U\ge1$.
There is a law on $p\in[B]$, independent of the values of
$\boldsymbol z$, such that for all points $p,p'$ of its support,
\[
 \|(p-p')v(\boldsymbol z)\|\le 2m Q^{-2}
 \qquad (z_i\in\Z,\ |z_i|\le U).
\]
With $\rho=Q^{-2}U^{-(s-1)}$, every function $H:[B]\to\mathbb C$
satisfies
\[
 \left|\mathbb E H(p)\right|
 \le\rho^{-m}\sup_{\xi\in\R}
 \left|\frac1B\sum_{p\in[B]}H(p)\exp(2\pi i\xi p)\right|.
\]
\end{lemma}
\begin{proof}
Weight uniform $p$ by $\prod_\alpha K_\rho(pc_\alpha-u_\alpha)$.
Averaging over independent uniform centers $u_\alpha$ modulo one
gives mean weight $\rho^m$. Fix centers attaining at least this
mean and normalize. Then $\|(p-p')c_\alpha\|\le2\rho$ on the
support. Multiplying by the integer monomials and summing proves
the first assertion. The product expansion has sum of absolute
coefficients at most one and contributes only linear phases in
$p$, proving the second assertion.
\end{proof}

In particular for fixed $m$ the change bound of
Lemma~\ref{a:grid-stability} applies with $\sigma=(2m+1)Q^{-1}$ for all
sufficiently large $Q$, separately at each future tuple.

\begin{lemma}\label{b:sp-lowerdraw}
Suppose $Q^{-1/10}\le\sigma\le1$ and put $\Delta=\sigma/Q$.
Let $v_0$ be the retained
slope and $v$ a discarded slope.
Take $A\ge50$ and an integer $W\ge Q^{A+50}$. Assume
\[
  \|l v_0\|\ge Q^{-A}\qquad(1\le |l|\le Q^{30}).
\]
Assume also one of the following alternatives, with all test
frequencies integral.
\begin{enumerate}
\item For some integer $1\le d\le8$ one has $v\equiv Q^d v_0$
or $v_0\equiv Q^d v$ modulo one, and
$\|k v\|\ge Q^{-A}$ for $1\le |k|\le Q^{30}$.
\item $\|k v+l v_0\|\ge Q^{-A}$ for $1\le |k|,|l|\le Q^8$.
\end{enumerate}
There is a law on $p\in[W]$ such that all points $p,p'$ of its
support satisfy $\|(p-p')v\|\le\Delta$, and for every circle
arc $I$ of length $\Delta$,
\[
     \Pr(pv_0\bmod1\in I)\ll \Delta/\sigma .
\]
The arc bound holds also for $(p-p')v_0$ with $p'$ an independent
copy. For uniform $t\in[T]$, $T\ge W$, the discrepancy of
$tv_0$ modulo one is $O(Q^{-15})$.
\end{lemma}
\begin{proof}
Take $\rho=\Delta/2$. Weight uniform $p$ by $K_\rho(pv-u)$,
choosing a center $u$ for which the mean weight $\mu$ is at
least $\rho$, and normalize. This gives the support condition.
The normalized geometric sum of $\exp(2\pi i p x)$ on $[L]$
is at most $1/(2L\|x\|)$ in modulus for $x\notin\Z$, by
$|\sin(\pi x)|\ge2\|x\|$.
For the unweighted samples $pv_0$, $tv_0$ and, in the first
alternative, $pv$, the geometric bound at nonzero frequencies
through $Q^{30}$ is $O(Q^A/W)=O(Q^{-50})$. The one-dimensional
Fej\'er bound at $Q^{30}$ gives discrepancy $O(Q^{-15})$.

In the first alternative the support requires $pv$ in an arc
of length $\Delta$. One of $pv,pv_0$ is $R=Q^d$ times the
other modulo one. On an arc of length $\Delta$ the inverse image
of another such arc under multiplication by $R$ consists of at
most $R\Delta+2$ pieces of length at most $\Delta/R$, by lifting
the first arc to the line. The two conditions therefore have
unweighted probability at most
\[
    (\Delta+2/R)\Delta+O(Q^8 Q^{-15})\ll\Delta^2/\sigma.
\]
The weight is bounded by one, so division by $\mu$ suffices.

In the second alternative expand the tent against
$\exp(2\pi i l p v_0)$ for $1\le|l|\le Q^4$. Each mode with
$|k|\le Q^8$ gives an unweighted geometric mean of modulus
$O(Q^{-50})$, including $k=0$ by the retained slope test.
The normalized mean is therefore bounded by
\[
   O\big(Q^{-50}/\rho+Q^{-8}/\rho^2\big)=O(Q^{-29/5}).
\]
The one-dimensional Fej\'er bound at $Q^4$ gives discrepancy
$O(Q^{-2}+Q^{4-29/5})=O(Q^{-9/5})$, which is $O(\Delta)$.
The arc bound for the difference follows by fixing the independent
copy and translating the arc.
\end{proof}

For the lower windows one may take $A=50$, $W=Q^{100}$,
$T=Q^{300}$ and apply Lemma~\ref{a:grid-stability} with $B=W$,
$L=T$. The second alternative requires no separate test on $v$
alone.

\subsubsection{A carry estimate using one offset at a time}

Two explicit block inputs have the same continuation and a nontrivial
phase ratio. We combine them before taking absolute values. An
exponential moment then averages over the bad blocks, using only the
marginal law of each offset.

Let $a\ge2$ and $s\ge1$ be integers and let $Q$ be a power of an integer
$q\ge2$. Use either $G=\R/\Z$ or $G=Q^{-1}\Z/\Z$
with probability Haar measure. Write $\mathcal C$ for conjugation.
For $c_0=0,c_1,\ldots,c_{s-1}\in G$ and digit-weight vectors $w^{(j)}$ put
\begin{gather*}
 B_{\boldsymbol c}(x)=\prod_{j=0}^{s-1}
   F_{Q,w^{(j)}}(x+c_j),\\
 \mathcal A(\boldsymbol c)=\int_{G^{a-1}}\left|
    \int_G\prod_{\omega\in\{0,1\}^{a-1}}
    \mathcal C^{|\omega|} B_{\boldsymbol c}(x+\omega\cdot z)
        \,\ds x\right|\,\ds z .
\end{gather*}

\begin{lemma}\label{b:lem-randomoffsets}
Suppose $w^{(0)}$ is active. Let the offsets $c_j$ be random, put
$D_j=\floor{Q\{c_j\}}$, and let $E$ be an event with
$\Pr(E,\,D_j=v)\ll1/Q$ for $j>0$ and $0\le v<Q$; this holds if
$\Pr(E,\,c_j\in I)\ll |I|+Q^{-3}$ on half-open arcs $I$.
Let $P=a+2$, and let $Z,H$ be the least powers of $q$ with
$Z\ge32sP^2$, $H\ge16sq$. Set $R=ZH=q^b$ and
$g=\Gamma(w^{(0)})R^{-a-1}$. Then
\begin{equation}\label{b:randombound}
     \E[\ind_E\mathcal A(\boldsymbol c)]
       \ll Q^{-\zeta(a,s,w^{(0)})},\qquad
     \zeta(a,s,w^{(0)})=\frac{3g}{8b\log q}>0 .
\end{equation}
The bound is uniform in the other digit weights and in all
joint laws satisfying the marginal bounds with a fixed constant.
\end{lemma}

\begin{proof}
Fix the offsets. By Cauchy--Schwarz in $z$ and writing the
second base point as $x+z_a$, $\mathcal A^2$ is at most the
integral over $G^{a+1}$ of the same cube product with $a$
increments. Write its independent inputs as $(u_i+v_i)/Q$
for $0\le i\le a$, with $u_i$ uniform integers in $[0,Q)$.
In the circle case the $v_i$ are independent uniforms on $[0,1)$
independent of the $u_i$. On the grid take $v_i=0$.
Conditional on the $v_i$, the integer at $(j,\omega)$ is
\[
   u_0+\omega\cdot(u_1,\ldots,u_a)+D_j+r_{j,\omega}\pmod Q,
   \qquad r_{j,\omega}=\floor{v_0+\sum_i\omega_i v_i+\{Qc_j\}} .
\]
Indeed taking the fractional part before scaling subtracts
a multiple of $Q$ from the floor.

Read from the low end in $m=\floor{\log_R Q}$ blocks of
radix $R$, then a final block of radix $Q/R^m$ if needed.
At any radix $M$ use the current portions $x_i,d_j\in[0,M)$
of $u_i,D_j$. Divide $x_0+\sum_i\omega_i x_i+d_j+r_{j,\omega}$
by $M$. The remainder contributes $(-1)^{|\omega|}f_{w^{(j)}}$ of
that remainder to the phase. The quotient is the next
carry, still at most $a+1$ since $(a+2)(M-1)+a+1<(a+2)M$.
Discard the final carries. The input portions are independent
uniform integers across blocks and coordinates.

Among the first $m$ blocks call a block good if for all $j>0$,
\[
          P^2\le d_j\bmod Z< Z-P^2,\qquad d_j<R-qZ .
\]
Choose $v\in\{1,\ldots,q-1\}$ attaining the defect of $w^{(0)}$.
For arbitrary incoming carries compare the two inputs with
$x_i=P$ for $i>0$ and
\[
                    x_0=Z-aP\quad\hbox{or}\quad Z-aP+vZ.
\]
Both inputs lie in $[0,R)$ and have identical lower parts modulo $Z$.
For $j>0$ the lower sum
$Z-(a-|\omega|)P+(d_j\bmod Z)+r_{j,\omega}$ lies in $[Z,2Z)$.
The upper parts are therefore $\lfloor d_j/Z\rfloor+1$ and
$\lfloor d_j/Z\rfloor+1+v$, independent of $\omega$ and less than $H$.
Their changes cancel in the alternating sum. For $j=0$ the lower
sum crosses $Z$ exactly at the all-ones vertex, since
$0\le r_{0,\omega}\le a+1<P$. The upper parts change from $0$ to $v$
off that vertex and from $1$ to $v+1$ at it. If $v=q-1$, the
identity $f_w(q)=w_1$ is precisely the convention $w_q=w_1$.
All outgoing carries are zero. The change in the alternating phase is
\[
            (-1)^a(w^{(0)}_{v+1}-w^{(0)}_v-w^{(0)}_1).
\]
Thus the norm loss from this pair is $\Gamma(w^{(0)})R^{-a-1}=g$.

Average a block phase times the conditional mean over the
remaining blocks. The two inputs just exhibited have the same
continuation and each has mass $R^{-a-1}$. Combining them before
the triangle inequality bounds the result by $1-g$ times the
maximum modulus of the continuation over carry arrays. In other
blocks use factor one. Let $V_j$ count failures for $j>0$ among
the first $m$ blocks and set $V_0=0$. At least $m-\sum_jV_j$
blocks are good. Iterating from the end and taking square roots gives
\[
 \mathcal A\le\exp\big(-g(m-\textstyle\sum_j V_j)/2\big)
     \le e^{-gm/2}\,\frac1s\sum_{j=0}^{s-1}e^{sgV_j/2}
\]
by the arithmetic--geometric mean inequality.
For each $j>0$ the quantity $\E[\ind_E e^{sgV_j/2}]$
is bounded by a constant times the average for uniform
$D_j\in[Q]$. There the blocks are independent with failure
probability at most $2P^2/Z+q/H\le1/(8s)$. As $sg\le1$,
this average is at most
$(1+(e^{sg/2}-1)/(8s))^m\le e^{gm/8}$.
Thus the bound is $O(e^{-3gm/8})$, as claimed.
\end{proof}

\subsubsection{Making the upper windows affine}\label{b:window-tree}

For $s=1$ put
$\epsilon_*=\min(10^{-6},\min_a h_{b,a}/(100(s+10)))$
and use one stage in $x$. For $s\ge2$ each descent in the following tree
removes one Taylor coefficient. Its monomial count uses only nodes that
are already pending, so the choices are not circular.
Start with a root $o$ of order $s$.
Children have order one less, and order
one means a leaf. Process internal nodes in order of creation.
At $u$ of order $k$ let $\mathcal B_u$ be the processed nodes
and $\mathcal W_u$ the pending nodes other than $u$, including
all leaves so far. Set
\[
 \lambda_*=\upsilon/(100s),\quad \kappa=\lambda_*/2^s,\quad
 b_o=1,\quad b_u=|S_{a(u)}|\binom{1+|\mathcal W_u|+s-k}{s-k}\ (u\ne o).
\]
Put $\nu_o=1$. For each subsequent internal node $u$ put
$\nu_u=\gamma_{u^-}/(1000s^2)$ with $u^-$ the immediately
preceding processed node. Use
\[
        \gamma_u=\kappa\nu_u/(1000(R_{b_u,k}+1))
\]
with the exponent of \eqref{a:polynomial-return}. At the root divide
$(h_{b,a},L_*]$ separately for each pair $(i,a)$. Elsewhere divide
the node's own interval, retaining its group and base $a(u)$. In each division
of width $w$ create $\lceil20w/\gamma_u\rceil$ children of
equal width. All widths obtained lie in $[\gamma_u/21,\gamma_u/20]$
since $w\ge\gamma_u$. Everything is finite by bounded depth
and finite branching. In particular the coefficient count
$b_u$ does not require knowing how many children $u$ will have.

Number the leaves $1,\ldots,K$ in creation order. Put
\[
 E_{K+1}=300,\quad
 F_e=10^6 s^2 2^s(K+s+5)^s(E_{e+1}+10),\quad E_e=10 F_e
       \qquad(e=K,\ldots,1).
\]
Put
\[
 \epsilon_*=\min\left(
 \frac{\min_{u\text{ internal}}\gamma_u}{10^5s^2 E_1},
 \frac{\min_a h_{b,a}}{100(s+10)}\right).
\]
For $0<\epsilon_0\le\epsilon_*$ set
\[
 Y_e=Q^{E_e},\quad B_e=Q^{2F_e},\quad
 \nu_e=\log_N B_e,\quad Y_{K+1}=T .
\]
Thus $Y_1\le N^{\gamma_u/(10^5s^2)}$ for all internal nodes.
In a branch of base $a$, replace an endpoint $u$ by
$\lceil u\log_{Q_a}N\rceil$, except $h_{b,a}$ by $H_a$,
retaining half-open intervals. Every resulting
range $\mathcal H_v$ is nonempty. For a child $v$ of $u$ put
$P_v^+=Q_{a(v)}^{\max\mathcal H_v}$. For $h\in\mathcal H_v$,
\begin{equation}\label{b:sp-width}
    Q_{a(v)}^h\mid P_v^+,\qquad P_v^+/Q_{a(v)}^h
            \le Q^{s+7}N^{\gamma_u/20}\le N^{\gamma_u/10}.
\end{equation}

Use independent uniform $x_u\in[\lfloor N^{2\nu_u}\rfloor]$
at internal nodes ($x_o=x$) and $y_e\in[Y_e]$ at leaves.
We choose steps $D_o=1$ and
\[
    D_v=A_u l_v,\qquad A_o=R_0,\quad A_u=D_u\ (u\ne o),
    \qquad 1\le l_v\le N^{\nu_u}
\]
for every child $v$ of $u$. Only the data and $x_z$ with
$z\in\mathcal B_u$ may be used in this choice. Require
\begin{equation}\label{b:sp-inherit}
   \|h C_g D_v^s/T_*\|\ge N^{-\nu_v/2}
                         \qquad(1\le |h|\le N^{\nu_v/10}).
\end{equation}
With $\Phi_{\alpha,k}=P_\alpha^{(k)}/k!$ form the list of
coefficients $a_i$ in the indeterminates $T',Z'_w$ of
\begin{equation}\label{b:sp-formal}
 A_u^k\Phi_{\alpha,k}\left(
     \sum_{z\in\mathcal B_u} D_z x_z+dT'
                                 +\sum_{w\in\mathcal W_u}D_w Z'_w\right)
\end{equation}
for all original labels in the group and base of $v$. At the root
there is just $R_0^s C_{i(v)}$, with repetitions suppressed.
Otherwise include zeros, giving exactly $b_u$ entries.
We also require
\begin{equation}\label{b:sp-step}
          \|a_i l_v^k/P_v^+\|\le N^{-\gamma_u}\qquad(i\le b_u).
\end{equation}

To see existence put $J=N^{\nu_u}$, $U=N^{\gamma_u}$ and
weight $1\le z\le J$ by $\prod_i K_{1/U}(a_i z^k/P_v^+)$.
Its mean is $\gg J^{-\kappa/500}$ by \eqref{a:polynomial-return}
since $\lfloor J\rfloor\ge2U^{R_{b_u,k}}$. For each $h$ of
\eqref{b:sp-inherit} test $h C_g A_u^s z^s/T_*$ under this
normalized weight at Fourier frequencies $1\le|l|\le J^{\kappa/100}$.
At nonroot nodes the tent phases have degree $<s$. At the
root truncate the one tent at $J^{\kappa/20}$, at cost
$O(UJ^{-\kappa/20})$ before normalization.
Use \eqref{a:weyl} at difference length $\lfloor J^{\lambda_*}\rfloor$.
At the root its leading-coefficient test has indices
$s!h_1\cdots h_{s-1}(i,lh)$ in \eqref{b:sp-root}, with $i$ the
tent mode and $Q_{a(v)}^{h'}=P_v^+$ for the height argument.
Elsewhere use the second index in \eqref{b:sp-inherit} at $u$.
At the root all indices are at most $N^{\upsilon}$; at a
nonroot node they are at most $J^{1/10}$. This follows because
$\nu_v\le\gamma_u/(1000s^2)$, and the second is nonzero.
The distance bound $J^{-1/2}$ gives means $O(J^{-\kappa})$.
Since the absolute Fourier sums of the tents are one,
normalization gives $O(J^{-\kappa/25})$ including truncation.
By \eqref{a:fejer} the total probability of a failed test is
\[
 O\left(N^{\nu_v/10}
           (N^{-\nu_v/2}+J^{-\kappa/200})\right)=o(1).
\]
Take the first successful integer of positive weight. This
choice has exactly the allowed dependence.

In the inner mean of \eqref{b:sp-loc} replace $x$ by
\begin{equation}\label{b:sp-subs}
         X'=\sum_{u\text{ internal}}D_u x_u+\sum_e D_e y_e .
\end{equation}
For any bounded function of $x$ of modulus at most one, this
changes its mean by $O(Q^{-4})$. Indeed insert the children of
each $u$ in order of processing, before introducing later steps.
This translates $x_u$ by $\sum_v l_v z_v$ times $R_0$ at the root,
by $\sum_v l_v z_v$ elsewhere, where $z_v$ is $x_v$ or $y_v$.
All coefficients already present, and the new ones, are independent
of $x_u$. Dividing by the length of its interval costs
$O(N^{-\nu_u+2\gamma_u/(1000s^2)})$ per substitution times
$R_0$ only at the root, giving the bound. It applies in reverse
as well, before taking any absolute value inside this mean.

For a leaf $e$, an assigned label $\alpha=(i,a,j)$, with
$a=a(e)$ when $s\ge2$, and a height $h\in\mathcal H_e$, let $z$ be $X'+dt$ with $D_e y_e$ removed,
allowing integer arguments $|y_b|\le2Y_b$ at the other leaves.
For integer $y$ we have
\begin{equation}\label{b:sp-aff}
 P_\alpha(z+D_e y)/Q_a^h\equiv P_\alpha(z)/Q_a^h+
       D_e\Phi_{\alpha,1}(z)y/Q_a^h+g_e(y)\pmod1,\quad
 \max_{|y|\le3Y_e}|g_e(y)|\le Q^{-10},
\end{equation}
with $g_e$ a real polynomial of degree $\le s$.
To prove this, the contribution of each nonroot subtree is
$D_u R_u$ with $R_e=y_e$ at leaves and
$R_u=x_u+\sum_v l_v R_v$ at internal nodes. As in the substitution
bound, induction gives $|R_u|\le 2N^{2\nu_u}$ at internal nodes,
even omitting a child. Write $z(u)$ for the part outside the
subtree of $u$, including $dt$. For internal nodes it equals the argument in
\eqref{b:sp-formal} with $T'=t$, $Z'_w=R_w$. These integers are
$\le N^{\gamma_u/(100s)}$ in modulus since pending internal nodes
come later and the leaf sizes obey the same bound.

For every edge $u\to v$ on the path to $e$, with $u$ of
order $k$, we claim
\[
     \|D_v^i\Phi_{\alpha,i}(z(v))/Q_a^h\|
                 \le N^{-\gamma_u/2}\qquad (k\le i\le s).
\]
At the root only $i=s$ is needed, by \eqref{b:sp-step} and
\eqref{b:sp-width}. Elsewhere $z(v)=z(u)+D_u R$ with
$|R|\le 2N^{2\nu_u}$. Expand
\[
 D_v^i\Phi_{\alpha,i}(z(v))
      = l_v^i\sum_{r=i}^s\binom ri
             D_u^r\Phi_{\alpha,r}(z(u)) R^{r-i}.
\]
After division by $Q_a^h$ the term $r=i=k$ has error modulo
one at most $b_u N^{-\gamma_u+\gamma_u/10+\gamma_u/100}$
by \eqref{b:sp-step}, \eqref{b:sp-width} and the monomial bound.
For $r>k$ use the preceding edge, from the parent $u'$ of $u$,
at cost $O(N^{-\gamma_{u'}/2+3s\nu_u})$. This proves the claim.
At the last edge subtract nearest integers from coefficients
of orders $\ge2$. The residual polynomial on the real interval
in \eqref{b:sp-aff} has size at most
$sN^{-\gamma_u/2}(3Y_1)^s\le Q^{-10}$.

In all cases $X'$ with the enlarged leaf ranges has modulus
at most $2N^2$ and is congruent to $x$ modulo $R_0$ by the
root size bound and divisibility. For $s=1$ use instead $X'=x$,
$K=1$, $y_1=x$, $D_1=1$, $Y_1=Z$, $B_1=Q^{200}$ and assign
all groups, bases and all upper heights to this leaf. Formula
\eqref{b:sp-aff} is exact with $g_e=0$. Here each occurrence of $Q_a$
uses the base of the assigned label; the single affine leaf serves all bases.

\subsubsection{Removing windows and testing the remaining offsets}

\begin{proof}[Proof of Theorem~\ref{b:local-window}]
If $\Gamma(w_{*,j_*})=0$, the result is the trivial bound for the
data mass. Assume it is positive. Insert \eqref{b:sp-subs} and take the absolute value inside the
average over internal variables. At stage $e$ fix these variables
and all earlier draws and leaf variables. The remaining average
is over $y_e,\ldots,y_K,t$. For every current copy of an assigned
label and every height of this leaf allocate one independent
direction of \eqref{a:vd} in $y_e$. Give the first stage $d_0$
extra directions using the first ordinary law. The total at
stage $e$ is denoted by $a_e$. The surviving factors acquire
$2^{a_e}$ copies, with an additional displacement
$D_e r_{e,\omega}$, $r_{e,\omega}=\sum_i\omega_i(p_i-p_i')$,
and conjugation at odd vertices. Starting with $U_1=g\sum_a|S_a|$,
bounds for these counts are
\[
  m_*=\lceil 2L_*/\epsilon_0\rceil+2,\quad
  A_e=m_*U_e+d_0,\qquad U_{e+1}=U_e2^{A_e}.
\]
Indeed $m_a'\le m_*$ for every base and all sufficiently large $N$, so $a_e\le A_e$ and $U_{e+1}$ bounds the
total number of labels after this stage.

For each ordinary direction, with all earlier displacements
included, the slope in \eqref{b:sp-aff} is a polynomial $v$ in
$y_{e+1},\ldots,y_K,t$ of degree at most $s-1$. Use
Lemma~\ref{b:sp-upperdraw} with $B=B_e$, $U=Y_{e+1}$, and
$m\le(K+s+5)^s$ monomials. For $s=1$ use $m=1$, $U=T$.
All laws at a stage are fixed from the prefix of earlier stages
before any draw at that stage is made. The draws within the stage
are then independent, and their laws do not use the present or
future uniform variables. By Lemma~\ref{a:grid-stability}, the
paired readout in its own grid changes on $O(Q^{-1})$ of the $y_e$, even with
the other shifts fixed. Indeed $(a_e+1)B_e\le Y_e$,
$Q^6B_e\le Y_e$, and \eqref{b:sp-aff} allows these translations.
For a readout of size $Q_a$, use the stability lemma with
\[
        \sigma_a=\max(2mQ_aQ^{-2},Q_a^{-1}).
\]
Then $\sigma_a/Q_a\ge2mQ^{-2}$ and
$\sigma_a=O_{q_a,m}(Q^{-1})$. Moreover
$Q_a^6B_e\le Q^6B_e\le Y_e$ and $Q^{-10}\le Q_a^{-10}$.
Thus its hypotheses hold on the assigned grid.
The two equal digit factors across this direction occur with
opposite conjugations and cancel. All assigned factors thus
disappear at cost $O(Q^{-1})$, by the union bound over the
bounded cube. The twist disappears too since $a_1>d_0$.

We also need the following feature of any of these draws $p$. A polynomial of $p$ with leading term $(C_g D_e^s/T_*)p^s$
has discrepancy $O(Q^{-4})$ modulo one, uniformly in its other
coefficients. For $s\ge2$, test frequencies through $Q^8$
in Lemma~\ref{b:sp-upperdraw}. The added linear phase leaves the
leading coefficient unchanged. Use \eqref{a:weyl} with
$H'=\lfloor Q^{F_e/(100s)}\rfloor$. The multipliers are
$\le s! Q^{8+(s-1)F_e/(100s)}\le Q^{F_e/10}$. Thus
\eqref{b:sp-inherit} gives distance $\ge Q^{-F_e}$ and the bound
for each normalized Fourier coefficient is
\[
 \ll Q^{m(2+(s-1)E_{e+1})-F_e/(100s2^{s-1})}\le Q^{-20}.
\]
For $s=1$ the slope $v=C_i/Q_a^h$ is constant. Truncate the
single tent of radius $Q^{-2}$ at $Q^{30}$. The affine version
of \eqref{b:sp-root} gives the geometric bound $O(Q^{100}/B_1)$
at each mode for nonzero target frequencies through $Q^8$.
After normalization the bound is $O(Q^2(Q^{-100}+Q^{-28}))$.
Apply \eqref{a:fejer} at $Q^8$ in either case.

After each use of \eqref{a:vd} move the modulus inside the
average over draws and $y_e$. The interval errors $O(B_e/Y_e)$
are $O(Q^{-1})$. Successive uses of Jensen give, for each
data point with inner modulus $\mathcal D$ in \eqref{b:sp-loc},
\begin{equation}\label{b:sp-iteration}
       \mathcal D^{\,2^{\sum a_e}}\le
                  \E_{\rm steps}\mathcal D_{\rm low}+O(Q^{-1}).
\end{equation}
Here the sampling order is internal variables, then at each leaf
its draws followed by its uniform variable. Only $t$ remains in
the modulus $\mathcal D_{\rm low}$. The argument at a final
copy $\sigma$ of $\alpha$ is $P_\alpha(z_\sigma+dt)$ where
\[
        z_\sigma=X'+\sum_e D_e r_{e,\omega_e}.
\]
Thus \eqref{b:sp-lowform} applies, since each enlarged coordinate
is within $2Y_e$ and $R_0$ divides every leaf step.

Retain all copies of $\mathcal L$ at height $h_*$ only.
Write $\sigma_*$ for the all-zero copy of $\alpha_*$. Form the
offsets of the retained copies
\[
       c_\sigma=(P_\alpha(z_\sigma)-P_{\alpha_*}(X'))/T_*
                      \pmod1 .
\]

Every offset other than the reference has mass
$O(|I|+Q^{-3})$ on any arc $I$, including the data average.
For any nonzero bit pattern take the last stage having a one.
First integrate out the later draws, whose conditional laws
sum to one since neither input involves them. Fix the prefix,
the current and future uniform variables and all other draws
at this stage except a single $p_i$ at a one bit. Its law has
not changed. The offset is exactly a polynomial in this draw
with the leading term just tested. For an all-zero pattern at
a different position, integrate out all draws and undo
\eqref{b:sp-subs} at cost $O(Q^{-4})$. Use \eqref{b:sp-base}.
Both bounds stay valid on restriction to the event of
\eqref{b:sp-marg}--\eqref{b:sp-mix}, since these are upper bounds.

Let $r$ be the number of retained copies and $J$ the number of
discarded low factors. Thus $1\le J\le J_*=m_* U_{K+1}$ and
$r\le U_{K+1}$. Put
\[
 \xi=\min\left(\tfrac1{10},
   \min_{\substack{1\le j\le J_*\\1\le l\le U_{K+1}}}
     \frac{\zeta(j+1,l,w_{*,j_*})}{2(J_*+1)}\right),
       \qquad \sigma'=Q^{-\xi},\qquad \Delta=\sigma'/Q .
\]
Outside the exceptional set of measure $O(Q^{-1})$, use
\eqref{a:vd} with one direction in $t$ per discarded factor,
taking Lemma~\ref{b:sp-lowerdraw} with $A=50$, $W=Q^{100}$ and
$\sigma=\sigma'$. A close discarded height differs by
$1,\ldots,8$ from $h_*$ and has the required power-of-$Q$ relation.
The other pairs use \eqref{b:sp-mix}. The change bound is
$O(\sigma')$ per pair by \eqref{b:sp-lowform} and
Lemma~\ref{a:grid-stability}. For a factor in base $a$, divide the perturbation by $Q_a^h$;
this is legitimate because $Q_a^h\mid M_0$. Its grid has at most
$Q_a\le Q$ boundaries. Only the retained base occurs in the near case;
all foreign grids use the mixed case of the lower-draw lemma.
More explicitly, on the grid $Q_a$ use
\[
             \sigma_a=\max(Q_a\Delta,Q_a^{-1}).
\]
Since $\Delta=\sigma'/Q$, $Q/q_a<Q_a\le Q$ and
$\sigma'\ge Q^{-1/10}$, we have $\sigma_a=O_{q_a}(\sigma')$
and $\Delta\le\sigma_a/Q_a$. The residual bound
$Q^{-10}/Q_a^h\le Q_a^{-10}$ has the required strength.

For each fixed set of these draws, omit the residual polynomials
at the retained factors. The base point
$P_{\alpha_*}(X')/T_*+t v_0$ has discrepancy $O(Q^{-15})$
by Lemma~\ref{b:sp-lowerdraw}. The omitted terms affect a proportion
$O(Q(Q^{-10}+Q^{-15}))$ per translated factor by its $Q$ boundaries.
Replace the base point by Haar measure at cost $O(Q^{-14})$,
using the $O(r2^J Q)$ jumps. The increments are
$(p_i-p_i')v_0$. Add independent uniform noise in $[0,\Delta)$
to each. Under Haar measure the boundary cost is $O(Q\Delta)$
and each resulting density is $O(1/\sigma')$ by the arc bound
of Lemma~\ref{b:sp-lowerdraw}. Consequently
\[
  \mathcal D_{\rm low}^{2^J}\ll
             \sigma'+(\sigma')^{-J}\mathcal A(\boldsymbol c).
\]
Use Lemma~\ref{b:lem-randomoffsets} on the circle with
$a=J+1$, and the signed digit-weight vectors of the copies. Its expectation
bound applies also to our bounded measures by scaling and adding
missing mass off the event. Thus the integral of the left side
is $O(Q^{-\xi})$, including the exceptions by the trivial bound.
Taking roots using Jensen and \eqref{b:sp-iteration} proves
\eqref{b:sp-loc} with $\delta=\xi\,2^{-J_*-\sum_e A_e}$.
By \eqref{b:randombound}, each $\zeta$ in the finite minimum is a
fixed positive constant times $\Gamma(w_{*,j_*})$. Since
$0<\Gamma\le2$, the cap $1/10$ still gives
$\delta\ge c\Gamma(w_{*,j_*})$ for a fixed $c>0$.
All other exponents and all constants are independent of the digit
weights, so this proves the theorem.
\end{proof}

\subsection{Arithmetic preparation for one or several bases}
\label{b:sec-global}\label{b:mb-section}

This subsection proves Theorem~\ref{b:digital-estimate}. The estimate is
first reduced to means over short translations. The four tests of
Theorem~\ref{b:local-window} are then verified for real polynomials
(\S\ref{b:sp-pol}) and for nonintegral powers (\S\ref{b:sp-pow}), and
\S\ref{b:glob-frequency-bookkeeping} collects the bounds uniformly in the
frequencies.

Dependent bases are first combined by Lemma~\ref{b:mb-class}, inserting
the frequency zero at missing positions. We may therefore use fixed
pairwise multiplicatively independent bases $q_1,\ldots,q_t$, $t\ge1$, with
digit weights \eqref{b:def-digit-weights}. The weights may
vary with the scale; every choice before the carry estimate is
independent of them. Write $X$ for the dyadic product scale,
$Y$ for the inner length and $N=Y^\zeta$ for the local scale; this $N$ is
not the upper limit in Theorem~\ref{b:digital-estimate}. Put
\begin{equation}\label{b:global-one-base-function}
 f(n)=\e(T_{\rm orig}(n))
       \prod_{a=1}^t\prod_{j\in S_a}
             \chi_{w_{a,j}}(\lfloor F(n+j)\rfloor).
\end{equation}
Set $f(n)=0$ if any digit argument is negative. Select a base and position
$(*,j_*)$ attaining the largest carry defect. If all defects vanish,
the bound is trivial. There are finitely many possible
selections, over which we take a minimum of the structural exponents.

\subsubsection{Type I and Type II configurations}\label{b:sp-bil}

Let $X$ be large, $I\subseteq[X,2X)$ any interval. We establish, for some
fixed $0<b\le1/4$, $\epsilon,\delta_1,\delta_2>0$ and
$\max_a\max S_a\le X^\epsilon$, the two estimates below. Here the selected
defect is positive and the exponents may depend on it; the uniform
dependence follows in \S\ref{b:glob-frequency-bookkeeping}.
\begin{align}
 \left|\sum_{n:\,mn\in I} f(mn)\right|
     &\ll (X/m) X^{-\delta_1}
                   &&(1\le m\le X^{2b}),\label{b:sp-I}\\
 \left|\sum_{\substack{M\le m<2M,\ Y\le n<2Y\\mn\in I}}
          a_m b_n f(mn)\right|
     &\ll X^{1-\delta_2}
                   &&(|a_m|,|b_n|\le1).\label{b:sp-II}
\end{align}
In Type II assume $X^b/4\le M,Y\le4X^{1-b}$ and $X/4<MY<2X$.
Thus $X^{b/2}\le M,Y\le X^{1-b/2}$ eventually. For Type I take
$g=1$, $m_1=m$ and $Y=X/m$. For Type II take $g=2$ and fix
$m_i\in[M,2M)$, $i=1,2$. In both cases $m_iY\asymp X$. At an interval
origin $n$ the polynomial twist is
$D(z)=\sum_i(-1)^{i-1}T_{\rm orig}(m_i(n+z))$; its coefficients
are unrestricted.

It suffices to bound, for every interval $J\subseteq[Y,2Y)$,
\begin{equation}\label{b:sp-inner}
 \left|Y^{-1}\sum_{n\in J} G(n)\right|,\qquad
 G(n)=\prod_{i=1}^g\mathcal C^{i-1} f(m_i n),
\end{equation}
by $O(Y^{-\rho_g})$, allowing $O(M^2Y^{-\rho_2})$ exceptional
Type-II pairs. Including those pairs trivially gives the hypothesis
of Lemma~\ref{a:l2-bilinear} with $E=Y^{-\rho_2/2}$ and
$|a_m|,|b_n|\le1$. Since $MY\asymp X$ and $Y\ge X^{b/2}$,
this yields \eqref{b:sp-II} with $\delta_2=b\rho_2/4$;
in Type I, $Y\ge X^{1/2}$ gives \eqref{b:sp-I} with
$\delta_1=\rho_1/2$.

\paragraph{A common weight calculation.}
The interval origins $n$ and an auxiliary variable $u$ are weighted so
that many polynomial rows are simultaneously close to prescribed targets.
Let $r\ge s$ bound the local degree and $B\ge r+10$ bound the
number of weight coordinates. For the $t$ fixed representative bases put
\begin{equation}\label{b:mb-powerparameters}
 \begin{gathered}
 C=10^6r^3 2^r,\qquad C_1=10(t+1)(C+2),\qquad
 G_0=10^5B^3C_1,\\
 J_0=10^3G_0 2^r,\qquad F_0=10BJ_0,\qquad H_0=1000C_1.
 \end{gathered}
\end{equation}
Take
\begin{equation}\label{b:sp-small}
  0<\tau\le1/(100r),\qquad 0<\zeta\le\tau/(1000BF_0),
   \qquad N=Y^\zeta,\quad U=\lfloor Y^{2\tau}\rfloor .
\end{equation}
For each of a list of real rows $B_a(n)$ of assigned orders
$1\le j_a\le r$, use coordinates
\[
    V_{a,k}(n,u)=c_{a,k}B_a(n)u^k-\beta_{a,k}
       \qquad (1\le k\le j_a,\quad 1\le u\le U)
\]
with integers $1\le c_{a,k}\le N^{(C_1+3)r}$ and arbitrary targets
$\beta_{a,k}$. For radii $N^{-H_0r}\le r_a\le1/4$ and the tents of
Lemma~\ref{a:tent} define
\[
 W(n,u)=\prod_{a,k} r_a^{-1} K_{r_a}(V_{a,k}(n,u)).
\]
The empty weight equals one. In $W_2$ replace each $r_a^{-1}K_{r_a}$ by
$(2r_a)^{-1}K_{2r_a}$. Both weights are bounded
by $N^{G_0}$. We will verify for all but $O(Y N^{-10G_0})$
integers $n\in[Y,2Y)$ that
\begin{equation}\label{b:sp-adm}
 \left\|\sum f_a B_a(n)\right\|\ge Y^{-\tau}
      \qquad(0<\max |f_a|\le N^{F_0},\quad f_a\in\Z).
\end{equation}
At any such $n$ both weights have mean $1+O(N^{-10G_0})$ in $u$.
More generally,
\begin{equation}\label{b:sp-lin}
 |\E_{1\le u\le U}W(n,u)\e(\beta u)|\ll N^{-10G_0}
\end{equation}
provided
\begin{equation}\label{b:sp-avoid}
 \Big\|\beta+\sum f_a c_{a,1} B_a(n)\Big\|\ge Y^{-3\tau/2}
                   \qquad (|f_a|\le N^{40G_0},\quad f_a\in\Z)
\end{equation}
including the zero vector. Indeed expand all tents, truncating
at $N^{40G_0}$ with uniform error
$O_B(N^{G_0+H_0r-40G_0})$. For a mode with highest occupied
power $k\ge2$, use \eqref{a:weyl} at difference length
$\lfloor N^{J_0}\rfloor$. The leading coefficient is covered by
\eqref{b:sp-adm}, since $r!N^{40G_0+(C_1+3)r+rJ_0}\le N^{F_0}$
and the occupied entries correspond to distinct rows.
The mean has modulus $O(N^{-J_0/2^r})$, by
$Y^\tau\ge N^{1000BF_0}$. For linear modes the geometric bound
is $O(Y^{-\tau/2})$ by \eqref{b:sp-avoid}, or $O(Y^{-\tau})$
by \eqref{b:sp-adm} for a nonzero mode in the mean calculation.
In the latter calculation the zero mode is one. The normalized
sum of absolute Fourier coefficients is at most $N^{G_0}$.

Suppose $d=d(u)$, $w=x+dt$, $x\in[Z]$, $t\in[T]$ as in
Section~\ref{b:sp-local}, $|w|\le Y^{3\tau}$. We will show, on
the support of either $W(n,u)$ or $W(n+w,u)$,
\begin{equation}\label{b:sp-move}
   \|V_{a,k}(n+w,u)-V_{a,k}(n,u)\|\ll N^{-3}r_a .
\end{equation}
It suffices to check the forward estimate on the first support
and the reverse one with $-x,-t$ on the second. In the original
coordinates each tent of doubled radius then has value at least
$1/3$. Lipschitz continuity and a telescoping product give
$|W(n+w,u)-W(n,u)|\ll_B N^{-3} W_2(n,u)$.
It follows for any $|G|\le1$ that
\begin{equation}\label{b:sp-trans}
 \frac1Y\sum_{n\in J}G(n)=
   \frac1Y\sum_{n\in J}\E_u W(n,u)\E_{x,t}G(n+x+dt)+O(N^{-1}).
\end{equation}
First insert the mean weight, bounding exceptional $n$ trivially.
For fixed $u,x,t$ translate the summation interval in the product
$WG$, at normalized cost $O(N^{G_0}Y^{3\tau-1})$. Then use
\eqref{b:sp-move} and the mean bound for $W_2$, again with the
trivial exceptional estimate. Rows at translated points are
defined by the same formulas. On the right of \eqref{b:sp-trans}
we may delete all failures of \eqref{b:sp-adm} at cost $O(N^{-9G_0})$.

\subsubsection{Real polynomial inputs}\label{b:sp-pol}

Let $s=r=\deg P\ge2$ and let $A>0$ be its leading coefficient.
Write $P_{i,j}(y)=P(m_i y+j)$ and $A_i=A m_i^s$. At $n$ use
the exact model $P_{i,a,j}(z)=P_{i,j}(n+z)$, whose leading
coefficient $C_i=A_i$ is independent of the base and position.
Retain only $\mathcal L=\{(g,*,j_*)\}$, so the offset
test \eqref{b:sp-base} is empty. Set
$B=10(s+1)^2(1+t+\sum_a|S_a|)$ in the common weight calculation.

Choose a prime $p\mid q_*$ and put
\[
 \xi_{a,\ell}=\frac{v_\ell(q_a)\log\ell}{\log q_a},\qquad
 \Lambda_0=\min\left(\{1\}\cup
       \{\max_\ell|\xi_{a,\ell}-\xi_{*,\ell}|:a\ne *\}\right).
\]
Equality of the prime-proportion vectors would imply multiplicative
dependence, so $\Lambda_0>0$, also for a single base. With the constants
of \eqref{b:mb-powerparameters}, define
\begin{equation}\label{b:mb-parameters}
 \begin{gathered}
 \lambda=\xi_{*,p},\qquad \rho=\frac\lambda{10^4s},\qquad
 \alpha=\frac{\lambda\rho}{8},\\
 \upsilon=\min(\alpha/100,\Lambda_0/1000,\rho/(10^4 2^s)),\qquad
 \omega=\frac{\upsilon}{10^8s^2 4^s}.
 \end{gathered}
\end{equation}

\paragraph{Selecting independent rows on the whole interval.}
List the original rows
\[
       T_a(y)=P_{i,j}^{(k)}(y)/k!\quad (2\le k\le s)
\]
of order $j_a=k$ and also $A m_i^{s-1}$ of order $s$, one per
group. The latter constants handle differences of positions. Repeated
rows from different bases need be listed only once.
Let $L$ be the total number of rows. Then $\sum_a j_a\le B$.
Taking a divided derivative of positive order $l$ in this
list gives either zero or an integer multiple of an original
row of order $j_a+l$.

Use at most $L+1$ scales indexed by $0\le t\le L$. Set
\[
 K_1=2BF_0+20G_0,\quad K=100^{s+1} K_1+F_0+1,\qquad
 \tau_t=(100s)^{-t-1}.
\]
Choose $\zeta_L=\tau_L/(10^4 B K)$ in Type I, and the minimum
of this and $b/(10^5 C_1)$ in Type II. Set
$\zeta_{t-1}=\omega^5\zeta_t/(100 K)$ for $t\ge1$.
Determine $b=\min(1/100,\alpha\zeta_0^{\rm I}/(10^6s))$ from Type I
first and take $\epsilon=b\omega^4\min_{g,t}\zeta_t/100$.
At scale $t$ use \eqref{b:sp-small} with $\tau=\tau_t$,
$\zeta=\zeta_t$. At every possible scale
\begin{equation}\label{b:mb-scalechecks}
 A,\max_a\max S_a\le N^{\omega^4},\qquad
 A m_1^s\le N^{\alpha/1000}\ (g=1),\qquad
 M\ge N^{5000C_1}\ (g=2).
\end{equation}
Indeed $Y\ge X^{1/2}$ in Type I gives
$m_1^s\le N^{4bs/\zeta}\le N^{\alpha/250000}$, and $A$ is
fixed. These bounds hold at every stopping scale, before the rows or
multiplier pairs selecting that scale are known.

Start with all rows present. At stage $t$ if some nonzero integer
combination of the present rows, of coefficient maximum
$\le N^{F_0}$, is within $Y^{-\tau}$ of an integer at
$\ge Y N^{-K_1}$ points $n\in[Y,2Y)$, apply
Lemma~\ref{a:weyl-inverse} with $\delta=N^{-K_1}$, $\eta=Y^{-\tau}$.
Its scale conditions hold since $100^{s+1}K_1\zeta<\tau$.
Choose a participating row of least order and solve for it,
obtaining
\[
 \begin{gathered}
 aT_{v_0}=\sum_{v\ne v_0}c_v T_v+J+E,\qquad
 1\le a\le N^K,\quad |c_v|\le N^K,\\
 J\in\Z[y],\qquad |[y^i]E|\le Y^{-i-0.99\tau}.
 \end{gathered}
\]
All multipliers are integers, and $c_v=0$ for lower orders.
Remove only row $v_0$, leaving all other rows unchanged, and go
to stage $t+1$. If a row belongs to $\Z[y]$, first remove it with unit multiplier
and zero error. Otherwise break ties lexicographically. At the stopping
stage the surviving $T_v$ satisfy \eqref{b:sp-adm}, off a set of
size $O(Y N^{BF_0-K_1})$, by the union bound. The procedure
stops even if the last row is removed.

Each original row at this stage satisfies
\begin{equation}\label{b:sp-rows}
 b_0 T_a=\sum_{v:\,j_v\ge j_a} h_{av} T_v+J_a+E_a,\qquad
 b_0,|h_{av}|\le N^{\omega^4},\quad
 |[y^i]E_a|\le Y^{-i-40s\tau}.
\end{equation}
Here the sum uses survivors, $J_a\in\Z[y]$, $b_0$ is a positive
integer and $h_{av}$ are integers. Indeed start with $b_0=1$
and the identity matrix. At a removal multiply all formulas
by $a$ and substitute the solved term. The order condition
persists. The denominator and coefficients grow by at most
$2Y^{K\zeta_i}$ at stage $i$. Their product for $i<t$ is
$\le N^{\omega^4}$ by the geometric recursion. Each old error
is amplified by at most this product, and
$0.99\tau_{t-1}=99s\tau_t$ suffices after summing the finitely
many terms. If there were no removals the errors vanish.

\paragraph{Common moduli and the target height.}
Take the local tree of Theorem~\ref{b:local-window} with
\[
 \beta=\begin{cases}1/10&g=1,\\ C&g=2,\end{cases}\qquad
 h_{b,*}=\beta+\alpha,\quad h_{b,a}=2s\rho\ (a\ne *),\quad
 L_* =\frac{10(s+3)}{b\zeta}.
\]
Impose also $\epsilon_0\le\min(\omega^4,1/1000)$ and put
$b'=b_0^{s+2}\le N^{\omega^3}$. Set
\[
 H_a=\lceil h_{b,a}\log_{Q_a}N\rceil,\quad M_a=Q_a^{H_a},\quad
 h_*=H_*-\lceil\alpha\log_QN\rceil,\quad T_*=Q^{h_*}.
\]
Then, with $\Delta_*=M_*/T_*$,
\begin{equation}\label{b:mb-targetrange}
 N^\alpha\le\Delta_*\le QN^\alpha,\qquad
       N^\beta/Q\le T_*\le QN^\beta.
\end{equation}
Define
\[
 R_0=p^{\lfloor\rho\log_pN\rfloor},\quad
 \mathfrak M=\operatorname{lcm}_a M_a,\quad \mathfrak f=\mathfrak M/M_*.
\]
The $p$-part of $M_*$ is at least $N^{\lambda/10}$, while that of
any other $M_a$ is at most $QN^{2s\rho}$. Their ratio exceeds
$N^{3\rho}$. Hence $p\nmid\mathfrak f$, $R_0^2\mid\mathfrak M$, and
there is $1\le L\le R_0$ such that $L\mathfrak f\equiv1\pmod{R_0}$.
Put
\begin{equation}\label{b:mb-commonmodulus}
       M_0=L\mathfrak M,\qquad D_0=M_0/R_0,\qquad d=b'D_0u.
\end{equation}
We have $R_0\mid D_0$, $M_0\mid D_0^2$, $M_0\le N^{C_1}$, and
for a bottom modulus $T'=Q_a^h$, $h\le H_a$,
\begin{equation}\label{b:mb-residue}
 \frac{D_0}{T'}\equiv\frac{\Delta_{a,h}}{R_0}\pmod1,\qquad
 \Delta_{a,h}=\begin{cases}M_*/T'&a=*,\\0&a\ne *.\end{cases}
\end{equation}
For $a\ne *$ this follows from $M_a\mid D_0$; for $a=*$ it
follows from $L\mathfrak f\equiv1\pmod{R_0}$.
Since $Y\ge X^{b/2}$, every top modulus
$Q_a^{m_a'}\ge N^{L_*}>X^{s+2}$ contains all original and
translated inputs for fixed $P$ and large $X$.

\paragraph{The upper tests.}
All pair exclusions are made for every possible stopping scale before
restricting to pairs of that scale. The following rational separation
verifies the upper tests with nonzero target frequency.

\begin{lemma}[Upper mixed tests]\label{b:mb-upper}
The data above satisfy \eqref{b:sp-root} in Type I. In Type II the
proportion of multiplier pairs failing any of those tests is
$O(N^{-3\upsilon})$, uniformly at each possible local scale.
The excluded pairs can be chosen before the interval origin.
\end{lemma}
\begin{proof}
Write $P'=Q_a^h$ for any upper modulus. First,
\begin{equation}\label{b:mb-nonzero}
                 kT_*+lP'\ne0
   \qquad(|k|\le N^\upsilon, 1\le|l|\le N^\upsilon).
\end{equation}
For the selected base this follows from
$P'\ge M_*$ and $N^\upsilon T_*/M_*\le N^{\upsilon-\alpha}=o(1)$.
For another base suppose an equality holds. Then $k\ne0$ and
$P'/T_*=-k/l$ has numerator and denominator at most $N^\upsilon$.
Put $t'=\log_N T_*$ and $p'=\log_N P'$. We have
$|p'-t'|\le\upsilon$ and, for every prime $\ell$,
\[
       |p'\xi_{a,\ell}-t'\xi_{*,\ell}|\le\upsilon.
\]
At a prime realizing a difference at least $\Lambda_0$, the left
side is at least $t'\Lambda_0-\upsilon$. But
$t'\ge\beta-\epsilon_0\ge0.099$ and
$\upsilon\le\Lambda_0/1000$, a contradiction.

If $P'>2N^\upsilon T_*$, the term $l/T_*$ dominates and
$|k/P'+l/T_*|\ge1/(2T_*)$. Otherwise the nonzero integer
$kT_*+lP'$ has absolute value at least one. Thus in all cases
\begin{equation}\label{b:mb-rationallower}
       \left|\frac k{P'}+\frac l{T_*}\right|
                           \ge\frac1{2N^\upsilon T_*^2}.
\end{equation}

In Type I the expression before reduction in \eqref{b:sp-root} is
$A m_1^s R_0^s(k/P'+l/T_*)$. Its absolute value is at most
\[
          2N^{\alpha/1000+s\rho+\upsilon-2s\rho}<1/2,
\]
since all $P',T_*$ exceed $N^{2s\rho}$ for large $N$.
By \eqref{b:mb-rationallower} and \eqref{b:mb-targetrange} its absolute
value is at least a constant times
$N^{s\rho-\upsilon-1/5-2\epsilon_0}>N^{-1/2}$.
This proves the root test.

For Type II fix $m_1$ and count in $m_g=m_2$. The tested expression
is $a'm_g^s+c'$ with
\[
 a'=A R_0^s\left(\frac l{T_*}
                           +\boldsymbol1_{i=g}\frac k{P'}\right).
\]
The preceding lower bound, or $|l|/T_*\ge1/T_*$ when $i\ne g$,
gives
\begin{equation}\label{b:mb-moderatecoefficient}
                 N^{-2C}\le|a'|\le N^{-s\rho/2}.
\end{equation}
For the lower bound note that $R_0^s\gg N^{s\rho}$ and
$s\rho>\upsilon+2\epsilon_0$. The upper bound follows from
$A\le N^{\omega^4}$ and $P'\ge N^{2s\rho}$.

For any coefficient in \eqref{b:mb-moderatecoefficient}, apply the Weyl
estimate on $[M,2M)$ at frequencies through $N^{10\upsilon}$ and
with differences through $N^{\rho/10}$. Every nonzero leading
multiplier is at most
$s!N^{10\upsilon+(s-1)\rho/10}\le N^{s\rho/4}$.
Its product with $a'$ is between $N^{-2C}$ and $1/2$ in absolute
value. Since $M\ge N^{5000C_1}$, the normalized Fourier means are
\[
              O_s(N^{-\rho/(10\cdot2^{s-1})}).
\]
The exponent is greater than $20\upsilon$ by \eqref{b:mb-parameters}.
The discrepancy bound then shows that
$\|a'm_g^s+c'\|<N^{-1/2}$ for at most
$O(MN^{-5\upsilon})$ values, uniformly in $c'$.
There are $O(N^{2\upsilon})$ tests and a bounded number of heights.
This proves the asserted total. No coefficient used in this count
depends on an interval origin.
\end{proof}

\paragraph{Translation and the lower affine formula.}
For each surviving row use $B_v=T_v$, radius $r_v=N^{-H_0j_v}$
and the coordinates
\begin{equation}\label{b:mb-weightcoordinates}
       b'uL_v(n),\qquad d^kL_v(n)/M_0\quad(2\le k\le j_v),
                \qquad L_v=T_v/b_0^{j_v}.
\end{equation}
Its multipliers of $T_v(n)u^k$ are integers because
$b_0^{j_v}\mid b'$ and $M_0\mid D_0^2$; they are at most
$(b'D_0)^s$. The bounds in the common weight calculation hold with $C_1$.
The shift $w=x+dt$ has size at most $Y^{3\tau}$. A divided
derivative of order $l\ge1$ of $L_v$ is an integer combination
of $L_a$ with $j_a\ge j_v+l$, plus an integer polynomial divided
by $b'$ and an error $O(Y^{-40s\tau})$ on $[Y/2,3Y]$.
To see this, differentiate the original row and apply
\eqref{b:sp-rows} to the resulting higher row. Including the binomial
factor, the coefficients $h b_0^{j_a-j_v-1}$ are integers of
modulus at most $N^{1/10}$. The rational part vanishes modulo one
after multiplication by either coordinate prefactor. In a term
$d^it^ix^{l-i}$ of $w^l$, the first coordinate uses $b'u$ for
$i=0$ and the identity $b'u d^i=R_0d^{i+1}/M_0$ for $i>0$;
the other coordinates use $d^{k+i}/M_0$, with $k+i\le j_a$.
Thus the change in either direction of a coordinate of order $j_v$
is at most
\[
 N^{1/10}R_0\sum_{l=1}^s N^{-H_0(j_v+l)+2l}
                         +Y^{-40s\tau+6s\tau}
                  \ll N^{-H_0j_v-3},\qquad H_0=1000C_1.
\]
This is the support comparison needed for \eqref{b:sp-trans}, including
its doubled tent weight. On that support, inversion gives for every
original row $T_a$ of order $j_a$,
\begin{equation}\label{b:mb-originalrows}
 \|b'uT_a(n)\|,\quad\|d^kT_a(n)/M_0\|
                 \le N^{-H_0j_a+1}\quad(2\le k\le j_a).
\end{equation}
Here the coefficients on $L_v$ are $h_{av}b_0^{j_v-1}$ and
$b_0\mid b'$, so the integral parts disappear exactly.

For an integer $z\equiv x\pmod{R_0}$, $|z|\le2N^2$, expand
$P_{i,j}(n+z+dt)$ at $n$. Terms of degree at least two in $t$
are close to multiples of $M_0$ by \eqref{b:mb-originalrows}.
Writing $\Phi_l=P_{i,j}^{(l)}(n)/l!$, the difference between the
linear term at $z$ and the one at $x$ is
\[
       lD_0(b'u\Phi_l)(z^{l-1}-x^{l-1})t.
\]
Replacing $b'u\Phi_l$ by a nearest integer makes this an $M_0$
multiple, since $R_0\mid z^{l-1}-x^{l-1}$. The combined error on
$|t|\le3T$ is bounded by
\[
       O_s\left(M_0\sum_{l=2}^s
                    N^{-H_0l+1}(2N^2+3T)^l\right)\le Q^{-10}.
\]
Thus the required lower formula holds modulo $M_0$, with
$\Omega_{i,j}(x)=dP'_{i,j}(n+x)$.

\paragraph{The lower slope tests.}
Set $T'=Q_a^h\le M_a$,
$v=dP'_{i,j}(n+x)/T'$ and $v_*=dP'_{g,j_*}(n+x)/T_*$.
A mixed or marginal test has leading coefficient $u\beta'$ at degree
$s-1$ in $x$, where
\begin{equation}\label{b:mb-slopeleading}
       \beta'=sb'\left(kA_iD_0/T'+lA_gD_0/T_*\right).
\end{equation}
In a marginal test $l=0$. If $i\ne g$, an exact cancellation costs
$O(M)$ multiplier pairs per test. If $i=g$ and $a\ne *$, the
$p$-part of $T_*/T'$ exceeds $Q^8$, so there is no cancellation.
In the remaining case cancellation implies the same base and nearby
height and $j\ne j_*$. The next coefficient, at degree $s-2$, is
\begin{equation}\label{b:mb-slopedifference}
      \beta'=-s(s-1)b'lA m_g^{s-1}(j-j_*)D_0/T_*.
\end{equation}
The next coefficient of $P$ cancels in the difference of the two
derivatives. For $s=2$ this is the whole, constant-in-$x$, phase
coefficient.

To exclude resonances with the weight, fix an integer
$1\le|z_0|\le N^{10\omega}$. The following three choices write
$wz_0\beta'-\beta_0$ as an integral combination of at most two
original constant rows multiplied by $b'$:
\[
\begin{array}{c|c|c}
 \text{case}&w&\beta_0\\ \hline
 \eqref{b:mb-slopedifference}&1&
   -s(s-1)b'z_0lA m_g^{s-1}(j-j_*)\Delta_*/R_0\\[1mm]
 \eqref{b:mb-slopeleading},\ \Delta_{a,h}\le N^{\rho/2}&1&
   sb'z_0(kA_i\Delta_{a,h}+lA_g\Delta_*)/R_0\\[1mm]
 \eqref{b:mb-slopeleading},\ \Delta_{a,h}>N^{\rho/2}&
   R_0/\gcd(R_0,\Delta_{a,h})&sb'z_0wlA_g\Delta_*/R_0.
\end{array}
\]
The last case has $a=*$ and $l\ne0$: a marginal test is near and
has $\Delta_{*,h}\le Q^8\Delta_*\le Q^9N^\alpha<N^{\rho/2}$. Since
$p^{v_p(\Delta_{a,h})}=\Delta_{a,h}^{\lambda}>N^{4\alpha}$,
we have $w\Delta_*/R_0\le QN^{-3\alpha}$ there.
In every case $\beta_0$ is a rational combination of the same
constant rows $b'T_a$, with denominators dividing $R_0$ and
coefficient sizes at most $N^{-5\alpha/2}$. The integral
combination outside $\beta_0$ has size at most $N^{2C_1}$.
All extra factors $z_0,k,l,j-j_*$ are absorbed by the choice of
$\omega$.

It suffices for \eqref{b:sp-avoid} at $z_0\beta'$ that
\begin{equation}\label{b:sp-scalar}
                         \|\beta_0\|\ge N^{-2}.
\end{equation}
If \eqref{b:sp-avoid} failed despite this inequality, multiply the
failed relation by $w$, use the integral inversion formula on
$wz_0\beta'-\beta_0$, and obtain
\[
       \left\|\beta_0+\sum_v c_vT_v(n)\right\|
                  \le wY^{-3\tau/2}+O(Y^{-30s\tau}),
                         \qquad c_v\in\mathbb Z.
\]
Here $|c_v|\le N^{50G_0}$, within the surviving-row test range. Substitute the
inversion formula also in $\beta_0$. Its additional coefficients
on $T_v$ have absolute values at most
$2N^{-5\alpha/2+\omega^3}<1/2$. Multiply by $R_0$ to clear
all denominators. The surviving-row test \eqref{b:sp-adm} forces
the resulting integer coefficient vector to be zero. Hence the
original integer coefficients $c_v$ already vanish. Returning to
the relation before that second substitution contradicts
\eqref{b:sp-scalar}.

For each possible $b'$, the scalar $\beta_0$ is
$a'm_g^j+c'$ with $j=s$ or $s-1$ and
\[
                      N^{-1}\le|a'|\le N^{-2\alpha}.
\]
The lower bound uses the nonzero integer numerator over $R_0$;
all exact cancellations were dealt with above. In Type I the
value itself is nonzero and of modulus less than $1/2$, by
\eqref{b:mb-scalechecks}, so the scalar test holds without exceptions.
In Type II, use Weyl at frequencies through $N^{100\omega}$ and
differences through $N^{\alpha/(100s)}$. All leading products
stay below $1/2$ and have magnitude at least $N^{-1}$.
The discrepancy is $O(N^{-50\omega})$. Union over
$O(Q^{30})$ slope tests and $O(N^{\omega^3+10\omega})$
choices of $b',z_0$, before choosing the actual data, excludes
$O(M^2N^{-30\omega})$ pairs.

For every remaining pair and admissible $n$, use the weight Fourier
criterion \eqref{b:sp-lin} and \eqref{a:fejer} at $N^{8\omega}$.
They give discrepancy $O(N^{-4\omega})$ for $m\beta'u$ at all
integers $1\le m\le N^\omega$.
In degree zero this directly gives the test. In positive degree,
discard mass $O(N^{-3\omega})$ per test so that all those
leading distances are at least $N^{-1/2}$, then use Weyl in
$x\in[\lfloor N^2\rfloor]$ at frequencies through $Q^{120}$
and differences through $N^{\omega/(2s)}$. All leading multipliers
are at most $s!Q^{120}N^{(s-2)\omega/(2s)}<N^\omega$.
The Fourier bounds are $O(N^{-\omega/(s2^{s-1})})$, also by the
geometric estimate at degree one. Since
$180\omega^4<\omega/(s2^{s-1})$, the discrepancy is $O(Q^{-60})$.
The total failed mass is
\[
          O\big(Q^{30}(Q^{-40}+N^{-3\omega}+Q^{-60})\big)
                          =O(Q^{-1}).
\]
The retained set is the singleton selected above, so
\eqref{b:sp-base} is empty. Delete inadmissible $n$ and use the
remaining points $(n,u)$ with masses $W(n,u)/(YU)$. This is a
positive measure of bounded mass. Theorem~\ref{b:local-window} and
\eqref{b:sp-trans} prove \eqref{b:sp-inner}. If $\delta$ denotes
the exponent in \eqref{b:sp-loc}, one may take $\rho_g$ to be
the minimum over all stopping stages of
\[
                 \zeta\min(\epsilon_0\delta,30\omega,1/4).
\]
Indeed $3\upsilon>30\omega$, so this includes the upper pair
exclusions as well.

\subsubsection{Nonintegral powers}\label{b:sp-pow}

Let $F(x)=\lambda x^c$, with $\lambda>0$, $c>1$ and
$c\notin\Z$, and write $d_c=\lfloor c\rfloor$. The local degree $s$ need not
equal $d_c$ in Type II. We first give the analytic counting
estimate used for the weights and for the floors.

\begin{lemma}[Counting near integers]\label{b:sp-analytic}
Let $r\ge2$ be an integer, $\kappa_0=1/(1000r2^r)$ and $c\notin\Z$.
The following bounds hold for $Y\ge Y_0$, and the implied constants
depend only on $c$, $r$ and $\lambda$. In part~1, $Y_0$ depends only on
$c$ and $r$. In part~2 it depends on $c$, $r$, $\lambda$, $\rho_+$,
$\varepsilon$ and a number $\tau_0<(\lfloor c\rfloor+1)(1-\varepsilon)-c$
with $\tau\le\tau_0$, and in part~3 on $c$, $r$, $\lambda$, $\rho_+$,
$\varepsilon$, $\eta$ and $\tau$.
\begin{enumerate}
\item Let $1\le s\le r$, $0<\tau<\kappa_0/100$, and let
$a_1,\ldots,a_s$ be real with $W=\max_i|a_i|$ and
$Y^{-\tau/3}\le W\le Y^{r-1}$. For $D(y)=\sum_{i=1}^sa_i(y/Y)^{c-i}$,
on any interval of integers in $[Y,3Y]$ the number of $n$ with
$\|D(n)\|\le Y^{-\tau}$, divided by $Y$, is
\begin{equation}\label{b:sp-count}
                  O(Y^{-\tau/(4r)}).
\end{equation}
\item Let $c>1$, $\lambda>0$, $\rho_+\ge1$ and $\varepsilon<1$ with
$\lfloor c\rfloor+1\le r$ and $c\rho_+<r-1$, and let
$0<\tau<\min\big(\kappa_0/100,(\lfloor c\rfloor+1)(1-\varepsilon)-c\big)$.
Then \eqref{b:sp-count} holds also for $D(y)=\lambda(my+j)^c$, for all
$X=Y^\rho$ with $1\le\rho\le\rho_+$, all real $m>0$ with
$1/4\le mY/X\le4$ and all real $j$ with $|j|\le X^\varepsilon$.
\item Let $c>1$, $\lambda>0$, $\rho_+\ge1$, $0\le\varepsilon<1$ and
$\eta<c-1$ with $\lfloor c\rfloor\le r$ and
$(c-1+\varepsilon)\rho_+<r-1$, and let
$0<\tau\le\min(\kappa_0,1/16,(c-1-\eta)/16)$ with
$\tau<(\lfloor c\rfloor+1)(1-\varepsilon)-c$. Let $X,m$ be as in part~2,
let $0\le j,j_*\le X^\varepsilon$ be distinct integers, let $Q\ge1$ and
$u\ge0$ be integers with $Q^u\le X^\eta$, and put
\[
 \Psi(y)=\lambda\big((my+j)^c-(my+j_*)^c\big)/Q^u .
\]
For every arc $I$ of $\R/\Z$ and all integers $A,L\ge0$ with $Y\le A$
and $A+L\le3Y$, the number of $n\in\{A,\ldots,A+L-1\}$ with
$\Psi(n)\in I$ modulo one,
divided by $Y$, is at most $(L/Y)|I|+O(Y^{-\tau})$.
\end{enumerate}
\end{lemma}
\begin{proof}
All three parts rest on the following assertion. Let $D$ be a real smooth
function on $[Y,3Y]$ and $W\le Y^{r-1}$. Suppose that for $1\le k\le r$ each
$D^{(k)}$ is $O(WY^{-k})$ and has $O(1)$ monotonicity intervals, and that
the region $|D^{(k)}|\le wWY^{-k}$ has length $O(w^{1/r}Y)$ and $O(1)$
components for $0<w\le1$. If $0<\tau<\kappa_0/100$ and $W\ge Y^{-\tau/3}$,
then \eqref{b:sp-count} holds for the integers of any subinterval. If
$W>Y^{1/2}$, then for every arc $I$ the number of integers $n$ of an
interval of length $L$ in $[Y,3Y]$ with $D(n)\in I$ modulo one is
$L|I|+O(Y^{1-\kappa_0})$.

For $W\le Y^{1/2}$ remove the exceptional set for $k=1$,
$w=Y^{-\tau/4}$. The remaining $O(1)$ intervals together
cost $O((1+W)(Y^{-1}+Y^{-3\tau/4}/W))$ by counting levels,
which proves \eqref{b:sp-count}.

For $W=Y^v>Y^{1/2}$ take $k=\lceil v+1/4\rceil\le r$
and $\alpha=k-v\in[1/4,5/4)$. Delete the sublevel set for
$w=Y^{-1/100}$ and split at monotonicity and sign changes;
this costs $O(Y^{-1/(100r)})$ of the normalized sum. On each
remaining interval, for $1\le l\le Y^{4\kappa_0}$ the phase
$f=lD$ has a constant-sign $k$th derivative between
$\lambda_1=lY^{-\alpha-1/100}$ and $\Lambda_1=ClY^{-\alpha}$ in modulus.
Conjugate when its sign is negative. For $k\ge2$, the derivative estimate
\cite[Lemma~10, Theorem~11 and Remark~14, equation~(19)]{Arias2024}
gives the normalized bound
\[
 \ll \left(\frac{\Lambda_1}{\lambda_1Y}\right)^{2^{1-k}}
       +\left(\frac{\Lambda_1^2}{\lambda_1}\right)^{1/(2^k-2)}
       +(\lambda_1Y^k)^{-2^{1-k}}=O(Y^{-10\kappa_0}).
\]
To apply it on a shorter interval, multiply its bound by that
interval's length first: all three resulting powers of the length
are nonnegative, so replacing it by $2Y$ is valid. Intervals of
length at most $k$ have the same bound trivially. The three terms
above use respectively $\Lambda_1/\lambda_1\ll Y^{1/100}$,
$\Lambda_1^2/\lambda_1\ll Y^{-6/25+4\kappa_0}$, and
$\lambda_1Y^k\ge Y^{49/100}$. For $k=1$ the derivative is monotone,
$Y^{-51/100}\ll|f'|\ll Y^{-1/4+4\kappa_0}$; the first-derivative
bound \cite[Lemma~1]{Arias2024} gives $O(Y^{-49/100})$ after
normalization. The deletion cost is also $O(Y^{-10\kappa_0})$.
Apply \eqref{a:fejer} at $Y^{4\kappa_0}$ to these bounded measures,
using their own mass in the constant mode. The discrepancy is
$O(Y^{-2\kappa_0})$ after normalization, and the deleted points add
$O(Y^{-1/(100r)})\le O(Y^{-\kappa_0})$. This proves the arc bound, and
the arc of length $2Y^{-\tau}$ about $0$ gives \eqref{b:sp-count}.

Part~1. Multiplying $D^{(k)}(Yz)$ by $Y^k z^{k+s-c}$
gives a polynomial of degree $\le s-1$ with coefficient maximum
$\asymp W$, since $c$ is nonintegral. The next derivative
bounds the number of monotonicity intervals. On any sublevel
interval of length $u$ in $z$, interpolate this polynomial
at $s$ equally spaced points (one point for $s=1$).
The Lagrange coefficients in the monomial basis are
$O_s(u^{1-s})$ on $[1,3]$ by the products of the gaps.
Thus $1\ll w u^{1-s}$, giving $u\ll w^{1/r}$,
also for the constant polynomial.

Part~2. Since $|j|\le X^\varepsilon$ with $\varepsilon<1$, one has
$my+j\asymp X$ on $[Y,3Y]$ for large $Y$. The derivative of order $k$
is $\lambda c(c-1)\cdots(c-k+1)m^k(my+j)^{c-k}$. It is nonzero, since
$c$ is nonintegral, has constant sign and magnitude $\asymp X^cY^{-k}$,
and is monotone. Thus the sublevel regions are empty for small $w$,
and the assertion applies with $W=X^c$, because $1\le X^c\le
Y^{c\rho_+}\le Y^{r-1}$.

Part~3. Integrating the derivative in the position between $j_*$
and $j$ shows that the derivatives of $\Psi$ of each order $k\ge1$ have
constant sign and modulus $\asymp WY^{-k}$, with
$W=|j-j_*|X^{c-1}/Q^u$; here nonintegrality of $c$ is used again.
The next derivative gives monotonicity. Moreover
$Y^{c-1-\eta}\le X^{c-1-\eta}\le W\le X^{c-1+\varepsilon}\le Y^{r-1}$.
If $W>Y^{1/2}$, the arc bound of the assertion gives the
claim, since $\tau\le\kappa_0$. If $W\le Y^{1/2}$, then
$|h\Psi'|\le1/2$ for $1\le h\le c_1W$ with a small $c_1>0$, and the
Kusmin--Landau bound gives $\sum_n\e(h\Psi(n))\ll Y/(hW)$ on every
subinterval. The Erd\H{o}s--Tur\'an inequality with $c_1W$ frequencies
bounds the normalized discrepancy by $O(W^{-1}\log W)=O(Y^{-\tau})$,
because $16\tau\le c-1-\eta$. This argument does not use the conditions
on $\lfloor c\rfloor$, the bound $\tau\le1/16$, or the bound
$\tau<(\lfloor c\rfloor+1)(1-\varepsilon)-c$.
\end{proof}

\paragraph{Common moduli and degree selection.}\label{b:sp-powerscales}
Put
\[
 \Omega_0=\min\big(\{1\}\cup
    \{\|\boldsymbol\xi_a-\boldsymbol\xi_*\|_1:a\ne *\}\big),
 \qquad D_*=\lceil100/\Omega_0\rceil+20.
\]
For $Q=q_*^v$ and every power $V$ of another representative,
\begin{equation}\label{b:mb-powerseparation}
                k/V+l/Q^{D_*}\ne0\qquad(1\le|k|,|l|\le Q^8).
\end{equation}
Otherwise the reduced numerator and denominator of $Q^{D_*}/V$
are at most $Q^8$. The sum of absolute logarithmic prime-exponent
differences is then at most $16\log Q$, and so is
$|D_*\log Q-\log V|$. The triangle inequality gives
$D_*\Omega_0\le32$, a contradiction. For a single base the condition is
empty and $D_*=120$.

For each candidate degree bound $r$, set
$B=10(r+1)^3(1+t+\sum_a|S_a|)$ and use
\eqref{b:mb-powerparameters}, with
$\kappa_0=(1000r2^r)^{-1}$. For $v>0$ put
\[
 \tau(v)=\frac{v\kappa_0}{10^5r^3},\qquad
 \zeta(v)=\frac{\tau(v)}{10^5rBF_0(t+1)},\qquad
 L_*(v)=\frac{r+3}{\zeta(v)}.
\]
For every $1\le s\le r$ first choose $\epsilon_0(v,s)>0$ allowed
by the local tree with all base labels, $h_{b,a}=10$, target height
$D_*$ and $\upsilon=1/10$; require also
$\epsilon_0(v,s)\le1/(10^6D_*)$. With its window radices use
\[
 \begin{gathered}
 R_0=1,\quad H_a=\lceil10\log_{Q_a}N\rceil,\quad
 M_a=Q_a^{H_a},\quad M_0=\prod_a M_a,\\
 h_*=D_*,\quad T_*=Q^{D_*},\quad
 \mathcal L=\{(g,*,j):j\in S_*\}.
 \end{gathered}
\]
In particular $1\le h_*\le H_*$ for large $N$.

Prepare Type I first, with
\[
 r=d_c+5,\qquad
 v=\frac{\min(c-d_c,1+d_c-c,c-1)}{10^4r^2},\qquad s=d_c.
\]
After fixing these constants and $\zeta(v)$, set
\[
 b=\min\left(\frac1{100},\frac{v}{100r},
                         \frac{\zeta(v)}{10000r}\right).
\]
Write $\varrho=\log X/\log Y$ and $\alpha_h=(c-h)\varrho$.
In Type I, $1\le\varrho\le(1-2b)^{-1}$ gives
$s+v\le\alpha_0\le s+1-v$ and $m_1^s\le N^{1/1000}$.

Now prepare Type II anew with $r=\lceil2(c+2)/b\rceil+4$,
recomputing $B$ and all constants above. Here
$1+b/2\le\varrho\le2/b$. Set
\[
 v_1=\frac{\min(b,c-d_c,1+d_c-c,c-1)}{10^4r^2},\qquad
 v_{j+1}=\frac1{100}\min_{1\le s\le r}
       \zeta(v_j)\epsilon_0(v_j,s)\quad(1\le j\le d_c+2).
\]
These numbers strictly decrease. One of the $d_c+2$ intervals
$(v_{j+1},v_j]$ contains none of the $d_c+1$ numbers
$\lceil\alpha_h\rceil-\alpha_h$, $0\le h\le d_c$.
Choose the first such $j$, put $v=v_j$, $v'=v_{j+1}$, and round
$\alpha_h$ up to $s_h$ if its gap to the ceiling is at most $v'$,
down otherwise. Then
\begin{equation}\label{b:sp-gap}
 -v'\le\alpha_h-s_h\le1-v,\qquad
 s=s_0\in[1,r],\qquad 0\le s_h\le s-h .
\end{equation}
Indeed $s_h\le\alpha_0-h\varrho+v'<s-h+1$. In Type I use
only $h=0$, $s_0=s$ and $v'=0$. Choose the position exponent as
the minimum of $b\zeta/(100r^2)$ over both types and all prepared
choices. Thus $(1+\max_a\max S_a)^{d_c+1}\le N^{1/10}$ eventually.
These choices are made before the multiplier pair.

Set $M'=m_1^sM_0$ in Type I and $M'=M_0$ in Type II. Since
$N^{10}\le M_a<N^{10}Q_a\le N^{10+\epsilon_0}$,
\[
 M'\le N^{11t+1},\qquad v'+(11t+1)\zeta<\tau/10.
\]
The tent radii below satisfy
\[
 r_a=N^{-10j_a}/M'\ge N^{-(10r+11t+1)}\ge N^{-H_0r},\qquad
 \|W\|_\infty,\|W_2\|_\infty
       \le N^{B(10r+11t+1)}\le N^{G_0}.
\]
In particular $H_0r\le G_0$ and
$\zeta(BF_0+10G_0)<\tau/(4r)$, including the Fourier truncation
and discarded-row margins of the common weight calculation.

Set $\ell_i=m_iY/X\in[1/4,4]$. In Type II discard all pairs
violating
\begin{equation}\label{b:sp-sep}
 |\textstyle\sum_i u_i\ell_i^{c-h}|\ge Y^{-\tau/10}
 \qquad(0\le h\le d_c,\quad 0<\max|u_i|\le N^{F_0},\quad u_i\in\Z).
\end{equation}
For each test vary a multiplier with nonzero coefficient.
The derivative has constant sign and modulus $\gg_c1/M$.
There are $O(M(1+MY^{-\tau/10}))$ failures. Since
$M\ge Y^{b/2}$ and $2F_0\zeta<\tau/100$, the loss in total
is $O(M^2Y^{-\tau/20})$. In Type I the test is automatic.

Use the real coefficients
\[
 C_{i,h,j}(n)=\lambda\binom ch\binom{c-h}j
     m_i^{c-h} n^{c-h-j},\qquad 0\le j\le s_h .
\]
For $j\ge1$ use $B_a=C_{i,h,j}/M'$ as the row of order $j$.
This is one array of Taylor rows, shared by every base.
There are at most $B$ coordinates including all powers up to
the orders. To check \eqref{b:sp-adm}, at $n=Yz$ collect a
test combination by $l=h+j$. The contribution from $h$ to
the coefficient of $z^{c-l}$ is
\[
   \frac{\lambda}{M'}\binom ch\binom{c-h}j
            Y^{\alpha_h-j}\sum_i f_{i,h,j}\ell_i^{c-h}.
\]
In each occupied column the least $h$ dominates. In Type I
there is only one term. In Type II each increase in $h$
loses a factor $Y^{\varrho-1}\ge Y^{b/2}$ since $h+j=l$,
and \eqref{b:sp-sep} bounds the leading sum from below.
Now $M'\le N^{11t+1}$, $\alpha_h-j\ge-v'$, and
$v'+(11t+1)\zeta<\tau/10$. Thus the maximum coefficient modulus
lies between $Y^{-\tau/3}$ and $Y^{r-1}$, using
$\alpha_0\le r-3$ for the upper bound. By \eqref{b:sp-count}
the exceptional count is $O(Y N^{BF_0}Y^{-\tau/(4r)})$,
which is $O(Y N^{-10G_0})$.

\paragraph{Translation, floor errors and slope tests.}
Choose constants $\Omega_i\in[0,M_0)$ so that all lower mixed
and marginal tests hold for slopes $\Omega_i/Q_a^h$ and target
$\Omega_g/T_*$. For independent uniform real $\Omega_i$, each
nonzero tested linear form is uniform modulo one: after multiplication
by $M_0$ all coefficients are integers. Between groups use independence.
Within a group in the selected base, exact cancellation would require
near heights, which are omitted from the mixed tests for retained
labels. For other bases \eqref{b:mb-powerseparation} excludes it.
The union of failed tests has measure $O(Q^{-10})$, so a
simultaneous choice exists.

Take $d=u$ and use the weight with $c_{a,k}=1$,
$r_a=N^{-10j}/M'$ and target $\beta_{a,k}=\Omega_i/M'$
if $h=0$, $j=k=1$, zero otherwise. Thus on its support
\begin{equation}\label{b:sp-pbox}
   C_{i,h,j}(n)d^k\in
      \ind_{h=0,\,j=k=1}\Omega_i+M'\Z+[-N^{-10j},N^{-10j}]
                     \qquad(1\le k\le j\le s_h).
\end{equation}
For $w=x+dt$, $|w|\le Y^{3\tau}$, the change in the left
side by translation in $n$ equals
\[
   \sum_{l=1}^{s_h-j}\binom{j+l}j
         C_{i,h,j+l}(n)\sum_{b'=0}^l\binom l{b'}
                  d^{k+b'}t^{b'}x^{l-b'}
     +O(Y^{-v+3(r+1)\tau}).
\]
Indeed the first omitted divided derivative has order of
magnitude $Y^{\alpha_h-s_h-1}$ before the powers of the shifts
and $d$. As $k\le j$, their total order is at most $s_h+1$.
Every displayed coordinate has zero target and $k+b'\le j+l$.
Thus the change modulo $M'$ is
$O(\sum_{l=1}^r N^{-10(j+l)+2l}+Y^{-v/2})=O(N^{-10j-3})$,
also in reverse. This proves \eqref{b:sp-move} after division by $M'$.

For an original position $j_0$ define
\[
 P_{i,j_0}(z)=
 \begin{cases}
  \displaystyle\sum_{j=0}^s C_{1,0,j}(n)(z+j_0/m_1)^j &(g=1),\\[2mm]
  \displaystyle\sum_{h=0}^{d_c}j_0^h
                \sum_{j=0}^{s_h} C_{i,h,j}(n)z^j &(g=2),
 \end{cases}
\]
with $0^0=1$. For $|z|\le Y^{3\tau}$ these differ from
$\lambda(m_i(n+z)+j_0)^c$ by $O(Y^{-v/2})$. In Type I expand
directly in $z+j_0/m_1$ at cost
$O(Y^{\alpha_0-s-1+3(s+1)\tau})$. In Type II first expand in
$j_0$ at cost $O(N^{1/10} X^{c-d_c-1})$. For each $h$ expand
in $z$ at cost $O(N^{1/10}Y^{\alpha_h-s_h-1+3(s_h+1)\tau})$.
Both bounds follow from Taylor's theorem and \eqref{b:sp-gap}.
The leading coefficient of each model is $C_i=C_{i,0,s}(n)$
because $s_h<s$ when $h>0$.

In \eqref{b:sp-trans} replace the digit arguments at $z=x+dt$
by these models. For fixed $x,d,t$ the points $n+x+dt$
are distinct integers in $[Y,3Y]$. Apply part~2 of
Lemma~\ref{b:sp-analytic} to $y\mapsto\lambda(m_iy+j_0)^c$, with the
upper bound for $\varrho$ as $\rho_+$, a small $\varepsilon>0$ and the
present $\tau$; the hypotheses hold by the choice of $r$, $b$ and $v$.
Since $\tau<v/2$, it bounds the normalized number of these points
within $O(Y^{-v/2})$ of an integer by $O(Y^{-\tau/(4r)})$. Even after
multiplication by $N^{G_0}$ this is $O(N^{-1})$, because
$\zeta(BF_0+10G_0)<\tau/(4r)$. This is the cost of replacing the floors,
simultaneously for all bases. All inputs are positive and below every
$Q_a^{m_a'}\ge Y^{r+3}$.

For integers $|z|\le2N^2$ expand $P_{i,j_0}(z+dt)$ and use
\eqref{b:sp-pbox}. In Type I each rational multiplier of a
term with $d^k$ has denominator dividing $m_1^s$, hence the
integer parts removed are multiples of $M_0$ at integral $t$.
In Type II all multipliers at integral $t$ are integral.
In both cases only $\Omega_i t$ remains apart from the
constant and a residual of modulus
\[
       \ll N^{1/10}\sum_{j=1}^s N^{-10j}(3N^2+3T)^j
              \le Q^{-10}\qquad(|t|\le3T).
\]
This proves \eqref{b:sp-lowform}, including the real range
for the residual.

\paragraph{The upper and remaining offset tests.}
Set $V=Y^{\alpha_0-s}$, so that
$N^{-\epsilon_0/100}\le V\le Y^{1-v}$. Throughout $[Y,2Y]$,
$|C_i|\asymp V$ and $|C_i'|\asymp V/Y$. All $C_i$ are
proportional to the same function $n^{c-s}$, with $c-s\ne0$.
For $s\ge2$ each expression in \eqref{b:sp-root} before reduction
has modulus comparable to $W'=|l|V/Q^{D_*}$, with derivative of
modulus $\asymp W'/Y$, since the term with $l\ne0$ dominates
by $Q_a^h\ge N^{10}$ and $Q^{D_*}\le N^{10^{-6}}$.
We have $W'\ge N^{-1/1000}$ and
$W'/Y\le N^{1/10}Y^{-v}\le N^{-1}$. Counting integer levels
gives failure proportion
\[
    \ll(1+W')(Y^{-1}+N^{-1/2}/W')\ll N^{-0.49}.
\]
There are $O(N^{1/5})$ tests, giving total loss $O(N^{-1/4})$.
For $s=1$ use the same comparison
with $|k|,|l|\le Q^{30}$ and tolerance $Q^{-100}$. Now
$V\ge Y^{c-1}$, so $W'\gg1$ and $W'/Y\le Q^{-100}$.
All $O(Q^{60})$ tests together cost $O(Q^{-40})$.
After deleting inadmissible $n$ the weighted measure of
the failures is still $O(Q^{-1})$ by the mean weight bound.
Delete them as well.

For another retained position $j\ne j_*$ in group $g$ the expression
in \eqref{b:sp-base} is, up to $O(Y^{-v/2}/Q^{D_*})$,
\[
        \Psi(n+x),\qquad
        \Psi(y)=\lambda\big((m_g y+j)^c-(m_g y+j_*)^c\big)/Q^{D_*} ,
\]
Apply part~3 of Lemma~\ref{b:sp-analytic} at each fixed $x$, with the
arc enlarged by the approximation error. Its hypotheses hold for a small
$\varepsilon>0$ and $\eta=(c-1)/2$: the bound for $\varrho$ and the
choice of $r$ give the degree conditions, and $Q^{D_*}\le N^{11}\le
X^\eta$ because $D_*\le H_*$. The weight averages
to at most two in $u$ on the retained points and the expression
is independent of $u$. Since $Q^3\le N=Y^\zeta$ and $3\zeta<\tau<v/2$,
one has $Y^{-\tau}+Y^{-v/2}\le Q^{-3}$ for large $Y$.
This proves \eqref{b:sp-base}, also when
$s_1=0$ in Type II and the position correction is constant
in the local variable.

Equation \eqref{b:sp-trans} and Theorem~\ref{b:local-window}
now prove \eqref{b:sp-inner} with $\rho_g$ the minimum of
$\zeta\epsilon_0\delta$ and $\tau/20$ over all prepared choices. Here the
data measure has mass $W(n,u)/(YU)$ at each remaining point $(n,u)$, and
the exclusions in \eqref{b:sp-sep}
are covered by the same exponent.

\begin{remark}[Uniformity in the polynomial coefficients]
\label{b:glob-coefficient-uniformity}
Fix $s\ge2$, $C_0\ge s$ and $a_0>0$. The verification in
\S\ref{b:sp-pol} is uniform when the polynomial varies with
$X$, its leading coefficient satisfies $a_0\le A\le X^\epsilon$,
and its other coefficients have modulus at most $X^{C_0}$. The following
changes are needed. At every stopping scale take
$L_*=10(s+C_0+3)/(b\zeta)$ and decrease $\epsilon$ so that
$A\le N^{\omega^4/100}$ at every possible scale. For example,
$\epsilon\le b\omega^4\min_{g,t}\zeta_t/1000$ suffices.
All original and translated arguments then have modulus at
most $X^{C_0+s+2}$, whereas
$Q_a^{m_a'}\ge N^{L_*}\ge X^{5(s+C_0+3)}$ in every base. Build the local tree
with this enlarged, still fixed, $L_*$.

Cut the inner summation interval at the real zeros of all
$P(m_i n+j)$. Their common nonnegativity set is a union of
$O(sg\sum_a|S_a|+1)$ intervals, including possible singletons. On each
such interval the original digital factor agrees with its
periodic product of all the windows. Use this bounded periodic
product as the extension outside the interval in \eqref{b:sp-trans};
the local estimate holds for it, so a translated point need
not remain in the nonnegativity set.

The row reduction allows arbitrary real coefficients, and the integer
polynomials it produces disappear exactly modulo the common moduli. The
tests on a highest coefficient use only $A$; we check them.
Indeed $b\le\alpha\zeta_0^{\rm I}/(10^6s)$ and
$Y\ge X^{1/2}$ in Type I give
\[
 m_1^s\le N^{4bs/\zeta}\le N^{\alpha/250000},\qquad
 \omega^4/100\le\alpha/10^6.
\]
Thus $A m_1^s\le N^{\alpha/1000}$ as required by
\eqref{b:mb-scalechecks}; the lower Type-I root bound uses
$A m_1^s\ge a_0$. In Type II the upper-root coefficient
in \eqref{b:mb-moderatecoefficient} is bounded above by
$2N^{-s\rho+\upsilon+\omega^4/100}$ and below by
a positive constant depending on $a_0$ times
$N^{-2C+s\rho-\upsilon-2\epsilon_0}$. These remain inside
$[N^{-2C},N^{-s\rho/2}]$ for all sufficiently large $N$,
uniformly in $P$. The scalar coefficient in
\eqref{b:mb-slopeleading}--\eqref{b:mb-slopedifference}, after the
same rational separation, lies between a positive constant
times $N^{-\rho}$ and
$O(N^{-5\alpha/2+\omega^3+\omega^4/100})$; hence its wider
range $[N^{-1},N^{-2\alpha}]$ remains valid. Here
$\omega^3+\omega^4/100<\alpha/2$ and
$s\rho>\upsilon+2\epsilon_0$ by the explicit parameter chain.
The constants depend on $a_0,C_0,s$ and the other
fixed structural data, but are uniform in the stated class of $P$.
\end{remark}

\subsubsection{Uniformity in the frequencies}\label{b:glob-frequency-bookkeeping}

\begin{proof}[Proof of Theorem~\ref{b:digital-estimate}]
All choices through the four local tests depend only on the fixed
structural data, also in the power case with its finite list of Taylor
orders and scales. The first frequency-dependent exponent comes from
Theorem~\ref{b:local-window}, which gives $Q^{-c_0\Gamma}$ at the
selected table. By \eqref{b:mb-defect}, and by
Lemma~\ref{b:mb-class} for the original scalar bases,
$\Gamma\gg D^2$. The finitely many roots, the translation, and the
final Type-II Cauchy--Schwarz inequality therefore give both bilinear
estimates with
\[
                         E=\exp(-c_1D^2\log X).
\]
All exceptional data and multiplier pairs have fixed power savings
independent of the weights. Decrease $c_1$ to absorb these errors
uniformly for $0\le D\le1/2$, and further so that \(c_1\le1\). Then
\(E\ge X^{-1/4}\), as required by Proposition~\ref{a:weight-transfer},
which gives all five weights.
For weight one, Type I with multiplier one gives the estimate without
a logarithmic factor.

To pass from dyadic scales to \([1,N]\), discard \(n\le\sqrt N\)
at cost \(O(\sqrt N\log(2N))\), and cover the rest by dyadic intervals.
Use half the smallest shift exponent so that the original positions
are admissible on every retained interval. Since
\(1-c_1D^2\ge3/4\), the geometric sum of the dyadic bounds is uniform
even when \(D\to0\). Insert the exact additive-character expansion of
a progression; its coefficients have total absolute value one. This
only changes the polynomial twist, whose coefficients are unrestricted.
It proves \eqref{b:global-uniform}.

The version with varying polynomials follows from
Remark~\ref{b:glob-coefficient-uniformity}. On a retained dyadic interval \(X\ge\sqrt N\), use the
height bound \(\max(s,2B_0)\) and twice the global shift and leading-coefficient
exponents. Choose the global exponent as half the minimum allowed
dyadic exponent. The number of intervals of nonnegative inputs is bounded
uniformly in the coefficients.
\end{proof}

\subsubsection{Replacing cell values in verified configurations}

\begin{proposition}[Window substitution in the verified configurations]
\label{b:thm-window-transfer}
Fix one base \(q\), one of the fixed inputs in \eqref{b:inputs},
and a fixed finite set of positions. Consider a sequence
\(f_X\) with \(|f_X|\le1\) on a dyadic interval \([X,2X)\). Suppose,
uniformly on every subinterval and in every relevant
multiplier box, its Type I sums and Type II correlations admit the
weighted translations verified above for one base, with the
following replacement of cell values.

For each of a bounded number of summands, use one of those verified
one- or two-group configurations. Keep its polynomial models, scales,
window labels \((i,j,h)\), retained set \(\mathcal L\), selected
height \(h_*\), and selected label \(\alpha_*=(g,j_*)\) unchanged.
The four tests \eqref{b:sp-root}--\eqref{b:sp-base} hold for the same
positive data measure, with the same exceptional-set bounds. After
weighted translation and the replacement of the floors,
the corresponding integrand is exactly a finite sum of terms
\begin{equation}\label{b:window-substitution}
 c_\nu(\mathrm{data})\,\e(D(x+dt))
       \prod_{i,j,h}\Psi_{\nu,i,j,h}
                         \bigl(P_{i,j}(x+dt)/Q^h\bigr).
\end{equation}
There is exactly one factor at each existing label and height. Any
factors attached to the same label and height must first be multiplied
into that one factor. No new label or height is added. The coefficients
are constant in the inner variables and satisfy
\(\sup_{\mathrm{data}}\sum_\nu|c_\nu(\mathrm{data})|\le C\)
with \(C\) independent of \(X\). The cell functions have modulus at most
one and are constant on the cells \([v/Q,(v+1)/Q)\) of the circle;
they belong to fixed finite families, indexed by \(Q\).

For the functions at the retained labels and height \(h_*\), assume
the conclusion of Lemma~\ref{b:lem-randomoffsets}, with
some fixed exponent \(\zeta>0\), whenever its individual offset
bounds hold. Require this uniformly for the finitely many cube
sizes and copied functions occurring in the local proof, including
conjugates. The distinguished function is the one at
\((\alpha_*,h_*)\), after any products at that label have been taken.

Then, uniformly on intervals and progressions, and with arbitrary
polynomial twists of the fixed degree bound, \(f_X\) has the Type I
and norm Type II bounds with a fixed power saving. Consequently the
associated sums have a power saving for all five arithmetic weights.
At prime starts the bound is \(O(X^{1-\eta}/\log X)\) for some
\(\eta>0\), after decreasing the exponent. The same conclusion holds
after dyadic summation when these hypotheses hold at every scale with
uniform constants.
\end{proposition}

\begin{proof}
At each discarded label expand a cell value $z=r\e(u)$ as
\[
 z=\tfrac12\e(u)(r+i\sqrt{1-r^2})+
   \tfrac12\e(u)(r-i\sqrt{1-r^2}),
\]
using $u=0$ at zero. This gives unit cell functions at total
coefficient mass one. The bounded number of labels makes the full
expansion finite. Retained entries are left unexpanded.

Apply the proof of Theorem~\ref{b:local-window} with the stated
models and four tests. Its translation and Taylor
estimates depend only on these models and the cell
boundaries. During upper and lower elimination, paired unit entries
cancel on equal cells; unequal cells cost at most twice their
indicator. The stability tolerances remain
$\max(2mQ_aQ^{-2},Q_a^{-1})$ in an upper draw with $m$ monomials
and $\max(Q_a\Delta,Q_a^{-1})$ in a lower draw with
$\Delta=Q^{-1-\xi}$. The twist is removed by the same extra
directions. Thus \eqref{b:sp-iteration} holds unchanged.

The retained functions have the same arguments and $O(Q)$ jumps
per copy. Their individual offset laws follow from the same last
nonzero draw and original-offset test \eqref{b:sp-base}, under the
original positive measure. Haar replacement and smoothing therefore
give, for $J$ discarded lower copies,
\[
 \mathbb E\mathcal D_{\rm low}^{\,2^J}
       \ll Q^{-\xi}+Q^{J\xi-\zeta}.
\]
Here $\zeta$ is the assumed retained-window exponent for that cube.
Take $\xi$ to be the minimum of $1/10$ and
$\zeta/(2(J_*+1))$ over all the finitely many copied configurations,
where $J_*$ bounds their discarded counts. The finite roots in
\eqref{b:sp-iteration} yield a fixed positive saving.

For the global assertion group equal tuples of cell functions; the
fixed finite families and bounded label set leave a fixed number of
terms. Absorb $|c_\nu|$ into the positive data measure and sum, using
its uniformly bounded coefficient mass. All exceptional sets keep
their bounds.
Lemma~\ref{a:l2-bilinear} and
Proposition~\ref{a:weight-transfer} supply the five weights.
Absorb logarithmic losses by a smaller positive exponent, remove
prime powers, and partially sum to obtain the prime bound.
Progressions use linear twists of coefficient mass one, and dyadic
summation gives the final assertion.
\end{proof}

\subsubsection{Single power phases and digit cylinders}
\label{b:power-phase-section}

\begin{lemma}[Single shifted powers]\label{b:power-phase-single}
Fix a nonintegral $c>1$ and a real $j$. There is $\delta>0$
depending only on $c$ such that, uniformly for
$X^{-1/5}\le|\alpha|\le X^{1/5}$ and intervals
$I\subseteq[X,2X)$,
\[
       \left|\sum_{n\in I\cap\mathbb Z}
                   \e(\alpha(n+j)^c)\right|\ll_{c,j}X^{1-\delta}.
\]
For every fixed $\alpha\ne0$, one also has
\[
       \left|\sum_{p\in I}\e(\alpha(p+j)^c)\right|
                    \ll_{c,j,\alpha}X^{1-\delta}/\log X.
\]
The inputs are positive for sufficiently large $X$.
\end{lemma}
\begin{proof}
Use the derivative estimate established in the proof of
Lemma~\ref{b:sp-analytic}: if the derivatives through order $r+1$
have constant signs and magnitudes comparable to $WY^{-k}$,
and $Y^{1/2}<W\le Y^{r-1}$, the normalized exponential sum
on every subinterval of $[Y,2Y)$ is $O(Y^{-10\kappa_0})$,
where $\kappa_0=1/(1000r2^r)$. The next derivative supplies
the required monotonicity, and the derivative sublevel sets
are empty for sufficiently small thresholds. This is the
Fourier estimate before the final arc majorization in that
proof, at frequency one.

Take $r=\lceil8(c+1)\rceil+2$. For the unweighted assertion,
$W=|\alpha|X^c$ lies between $X^{c-1/5}$ and $X^{c+1/5}$.
It therefore lies in the displayed amplitude range with
$Y=X$. All derivatives have the required comparability,
uniformly in $\alpha$, since $c$ is not an integer.

For primes, take $U=X^{1/4}$ in the common weight transfer.
With $D_m(y)=\alpha(my+j)^c$, Type I uses $Y=X/m$ and
amplitude $W\asymp X^c$ for $m\le U^2$. Type II uses
$D_{m_1}-D_{m_2}$ with $m_1\ne m_2$ in a box of lengths
$M,Y$ and $MY\asymp X$. Its amplitude is
$W\asymp X^c|m_1-m_2|/M$. Comparability even for consecutive
multipliers follows from
\[
 \partial_m D_m^{(k)}(y)
  =\alpha(c)_k m^{k-1}(my+j)^{c-k-1}(cmy+kj),
 \qquad(c)_k=\prod_{i=0}^{k-1}(c-i).
\]
For large $X$, this has a fixed nonzero sign and magnitude
comparable to $X^c/(MY^k)$. Integrate between $m_1,m_2$.
The next derivative gives monotonicity. In the relevant boxes
$M,Y\ge X^{1/8}$ and $M,Y\le X$ for large $X$, so
\[
       W\gg X^{c-1}Y>Y^{1/2},\qquad
       W\ll X^c\le Y^{r-1}.
\]
The derivative estimate gives normalized off-diagonal
correlations $O(Y^{-10\kappa_0})$. The diagonal pairs have
relative number $O(M^{-1})=O(Y^{-10\kappa_0})$.
Lemma~\ref{a:l2-bilinear} supplies Type II with
$E=X^{-5\kappa_0/8}$; Type I has the stronger factor
$X^{-5\kappa_0}$. Proposition~\ref{a:weight-transfer}
bounds the von Mangoldt sum by
$O(X^{1-5\kappa_0/8}\log^6(2X))$. Remove higher prime powers
and partially sum with $1/\log n$. Any fixed
$\delta\le\kappa_0/4$ proves both assertions.
\end{proof}

\begin{corollary}[Digit cylinders and fixed power residues]
\label{b:power-phase-cylinders}
Fix an integer $q\ge2$. Let $F$ be either a fixed real polynomial of degree at least
two with positive leading coefficient, or $F(x)=\lambda x^c$
with fixed $\lambda>0$ and nonintegral $c>1$. Fix a real shift
$j$, and put $L_X=\lfloor(\log_q X)/10\rfloor$. For some
$\kappa>0$, the points
\[
                F(n+j)/q^{L_X}\pmod1,\qquad X\le n<2X,
\]
have discrepancy $O(X^{-\kappa})$. The same error, normalized
by $X$, holds on every subinterval of $[X,2X)$, with the
number of its integer points in the constant term.
In the power case, for every fixed positive integer $R$ and
every arc $A\subseteq\mathbb R/\mathbb Z$,
\[
 \#\{n\in I:F(n+j)/R\bmod1\in A\}
       =|A|\#(I\cap\mathbb Z)+o(X),
\]
and
\[
 \#\{p\in I:F(p+j)/R\bmod1\in A\}
       =|A|\#\{p\in I\}+o(X/\log X)
\]
uniformly over intervals $I\subseteq[X,2X)$ and arcs $A$.
\end{corollary}
\begin{proof}
For powers, take Fourier frequencies $1\le h\le X^{2\kappa}$
and use Lemma~\ref{b:power-phase-single} with
$\alpha=\lambda h/q^{L_X}$. For sufficiently small fixed
$\kappa$ these coefficients belong to its uniform range.
Choose $\kappa\le\delta/4$ and apply the one-dimensional
arc bound \eqref{a:fejer}; both error terms are then
$O(X^{-\kappa})$.

For a polynomial of degree $s$, use \eqref{a:weyl} with
difference length $\lfloor X^{1/(100s)}\rfloor$ at the same
Fourier frequencies. The absolute leading coefficient after
all differencing multipliers lies between a positive constant
times $X^{-1/10}$ and
$O(X^{-1/10+2\kappa+1/100})$. It is less than $1/2$ for
large $X$, so its distance to an integer equals its modulus.
The normalized Fourier sum is
$O(X^{-1/(100s2^{s-1})})$. Taking
$\kappa\le1/(10^4s2^s)$ makes \eqref{a:fejer} sufficient.

For the last two assertions, each fixed nonzero Fourier
frequency of $F(n+j)/R$ has a fixed nonzero coefficient
$\lambda h/R$. Apply Lemma~\ref{b:power-phase-single}, use the
arc majorant at a fixed cutoff, let $X$ tend to infinity,
and then let the cutoff grow. In the prime version normalize
by $X/\log X$; the mass of the prime measure is bounded by
an absolute constant by Lemma~\ref{a:glob-prime-bounds}.
The estimates are uniform on subintervals.
\end{proof}

\subsection{Words, congruences and exact digit sums}
\label{b:cons-section}

\subsubsection{Why the coprimality condition is necessary for words}

For polynomials the obstruction is the count of residue words in
Lemma~\ref{b:cons-few-words}. Nonintegral powers are reduced to
polynomials by Taylor's formula, outside a set of small density.

\begin{proof}[Proof of Corollary~\ref{b:cor-digit-normality}]
If \(d=\gcd(m,q-1)=1\), Theorem~\ref{thm:integer-words} proves both
claims. Suppose \(d\ge2\). Uniform words modulo \(m\), whether
at integer or prime starts, would imply uniform words modulo \(d\):
each word modulo \(d\) has exactly \((m/d)^\ell\) lifts modulo
\(m\). By \eqref{b:cons-digit-congruence}, this reduced sequence is
\(b(n)=\lfloor F(n)\rfloor\bmod d\).

If \(F=P\) has degree \(g\), every length-\(\ell\) word of
\(b\) belongs to \(\mathcal W_g(\ell)\). For a sufficiently large
fixed \(\ell\), Lemma~\ref{b:cons-few-words} gives
\(|\mathcal W_g(\ell)|<d^\ell\). A word is missing at every start,
so neither uniformity assertion is possible.

Let \(F(x)=\lambda x^c\), with nonintegral \(c>1\), and put
\(K=\lfloor c\rfloor+1\). For a fixed \(\ell\), Taylor's formula
gives a polynomial \(G_n(j)\) of degree \(K\) with
\[
 \max_{0\le j<\ell}|F(n+j)-G_n(j)|
                 \ll_{F,\ell}n^{c-K-1}\longrightarrow0.
\]
Corollary~\ref{b:power-phase-cylinders}, with $R=1$ and
the fixed shifts $j<\ell$, gives relative frequency $2\varepsilon$
for $\|F(n+j)\|<\varepsilon$, at both integer and prime starts.
Here dyadic summation gives the global count, and
Lemma~\ref{a:glob-prime-bounds} controls its prime normalization.
First fix $0<\varepsilon<1/2$ and let the cutoff tend to infinity.

The union of these exceptional events over \(j<\ell\) has upper
relative density at most \(2\ell\varepsilon\). Outside it, and
for sufficiently large \(n\), the Taylor error is less than
\(\varepsilon\), so all floors of \(F(n+j)\) and \(G_n(j)\)
agree. The words in \(\mathcal W_K(\ell)\) consequently have
lower relative density at least \(1-2\ell\varepsilon\), hence
one as \(\varepsilon\downarrow0\). Choose \(\ell\) so that
\(|\mathcal W_K(\ell)|<d^\ell\). Uniform words would give this
finite set total relative frequency
\(|\mathcal W_K(\ell)|d^{-\ell}<1\), a contradiction.
\end{proof}

\subsubsection{Growing moduli and existence of prescribed values}

\begin{proof}[Proof of Corollary~\ref{b:cor-growing-moduli}]
Use \eqref{b:cons-uniform-moduli} with \(d=1\). Let
\(L_N=\log(2N)\). Both counts have their stated main term and
absolute error at most \(CN L_N^{C_*}\exp(-c\log N/m^2)\).
The unweighted main term is \(N/m^\ell\). By
Lemma~\ref{a:glob-prime-bounds}, the prime main term is at least
\(c_0N/(m^\ell\log N)\) for large \(N\). Thus in either case
the relative error is at most
\begin{equation}\label{b:cons-relative-error}
          C' m^\ell L_N^{C_*+1}
                            \exp(-c\log N/m^2).
\end{equation}
Choose \(c_A\le1\) such that
\[
                  \frac c{c_A^2}>A+C_*+1+\ell/2+2.
\]
For \(m\le c_A\sqrt{\log N/\log\log N}\), we have
\(m^\ell\le(\log N)^{\ell/2}\), while the exponential factor
is at most \((\log N)^{-c/c_A^2}\). This proves the claimed
uniform relative error.

For the least-start bound take
\(N=\lfloor\exp(C_2m^2\log(2m))\rfloor\). The right side of
\eqref{b:cons-relative-error} is at most a constant times
\[
 C_2^{C_*+1}m^{\ell+2(C_*+1)}
       (\log(2m))^{C_*+1}(2m)^{-cC_2}.
\]
Choosing the fixed
\(C_2\) sufficiently large makes this less than \(1/2\), uniformly
for \(m\ge2\), and also places \(N\) above all fixed lower
thresholds. Each count is then positive. This produces both an integer
start and a prime start bounded by \(\exp(C_2m^2\log(2m))\), uniformly
in the prescribed word.

For the last assertion of the corollary, put \(d=\gcd(m,q-1)\)
and \(g=\deg P\). The soluble input congruences have period
\(dg!\), so their density is at least \(1/(dg!)\). Hence the
unweighted main term in \eqref{b:allmod-formula} is at least
\(N(d/m)^\ell/(dg!)+O(1)\). Since \(d\mid q-1\), this is
bounded below by a fixed positive multiple of \(Nm^{-\ell}\)
for large \(N\). Use \eqref{b:cons-uniform-moduli} with
\(d^2/m^2\ge1/m^2\). The same choice of \(C_2\), enlarged once,
makes the count positive.
\end{proof}

\subsubsection{An exact digit sum at one polynomial value}
\label{b:local-limit-section}

We prove Theorem~\ref{b:thm-llt-statement} and keep its notation, with
$\mathcal P=\{n:n\equiv a\pmod d\}$. The finitely many $n$ with $P(n)<0$
are omitted from all sums. Theorem~\ref{b:digital-estimate}, with one
base, one position and zero twist, gives constants $C,A,\kappa>0$ such
that, for all $\theta$ and $N$,
\begin{equation}\label{b:local-limit-digital-input}
 \left|\sum_{\substack{n\le N\\n\in\mathcal P}}
      h(n)\e(\theta s_q(P(n)))\right|
 \le C N\log^A(2N)
             \exp\big(-\kappa\|(q-1)\theta\|^2\log N\big).
\end{equation}
This suffices unless $\|(q-1)\theta\|$ is small. The remaining
frequencies are treated by comparison with independent digits. Rational
modes of $P$ with denominators in a middle range are small
(Lemma~\ref{b:local-limit-rational-modes}). Hence a few selected digits
of $P(n)$ are jointly uniform (Lemma~\ref{b:local-limit-selected-digits}),
the moments of moderate order agree with those of independent digits, and
the characteristic function is Gaussian near zero
(Lemma~\ref{b:local-limit-near-zero}). Lattice inversion then gives the
theorem.

By the proof of
\eqref{b:cons-periodic-density}, with $G=q-1$ in place of $d$, one has
$g!P\in\Z[x]$ and $P(n)\bmod G$ has period $g!G$.
Put $M=g!\operatorname{lcm}(d,G)$, and
\[
 w=\lceil(\log L)^3\rceil,\qquad
 J=\{j\in\mathbb Z:w\le j\le L-w\}.
\]
We take $N$ large enough that these are nonempty ranges. For
each $r\pmod M$ define the positive functional
\[
 \nu_r(F)=B_h(N)^{-1}
           \sum_{\substack{n\le N\\n\equiv r\pmod M}}h(n)F(n),
 \qquad m_r=\nu_r(1).
\]
Its mass $m_r$ is at most one and may be zero, since
the residue class may contain no prime.

\begin{lemma}[Rational polynomial modes in the middle range]
\label{b:local-limit-rational-modes}
Uniformly for $(a,D)=1$ and
$2^{w/2}\le D\le q^{L-w+1}$, one has
\[
             |\nu_r(\e(aP/D))|\ll \exp(-c w)
\]
with a fixed $c>0$.
\end{lemma}
\begin{proof}
For $h=1$, substitute $n=r+Mu$. Let $A_P=g!\operatorname{lc}(P)$,
a positive integer. The leading coefficient of $aP(r+Mu)/D$
has reduced denominator $D'$ with
\[
                 D/(A_PM^g)\le D'\le g!D.
\]
Lemma~\ref{a:classical-weyl-log}, on an interval of length
$O(N/M)$, therefore bounds the unnormalized sum by
$N\log^C(2N)(D^{-1}+N^{-1}+DN^{-g})^{2^{-g}}$.
The stated range and $q^L=N^g$ make this $O(N\exp(-c w))$.

For primes, impose $n\equiv r\pmod M$ by additive characters.
Their absolute coefficient sum is one and they change only
the linear coefficient of the phase. The leading coefficient
$aA_P/(g!D)$ has reduced denominator $D'$ between $D/A_P$ and $g!D$.
Take $R=2^{w/8}$ and split into dyadic intervals of scale
$X\ge N2^{-w/(16g)}$. Then $D'>R$ and
\[
                D'R^2<X^g
\]
for sufficiently large $N$, since
$D'R^2\le g!qN^g q^{-w}2^{w/4}$.
Every other rational $a'/b'$ with $b'\le R$ differs from
$aA_P/(g!D)$ by at least $1/(D'R)>RX^{-g}$. Thus
Lemma~\ref{a:classical-prime-minor-leading} applies on each such
dyadic interval. The omitted initial interval contributes at
most $N2^{-w/(16g)}$. Summing gives $O(N\exp(-c w))$ after
absorbing fixed powers of $\log N$. Finally
Lemma~\ref{a:glob-prime-bounds} gives $\pi(N)\gg N/\log N$,
so division by $B_h(N)$ only costs
one more logarithm, again absorbed by decreasing $c$.
\end{proof}

\begin{lemma}[A few selected digits]\label{b:local-limit-selected-digits}
Let $j_1<\cdots<j_t$ lie in $J$, where
$t\le(\log L)^2$, and let $b_i\in\{0,\ldots,q-1\}$.
Writing $\varepsilon_j(y)=\lfloor y/q^j\rfloor\bmod q$, one has
\[
 \nu_r\!\left(\prod_{i=1}^t
           \mathbf1_{\{\varepsilon_{j_i}(P)=b_i\}}\right)
       =m_r q^{-t}+O(\exp(-c w)).
\]
The constants are independent of the selected digits and of $t$
in the stated range.
\end{lemma}
\begin{proof}
Let $I_b=[b/q,(b+1)/q)$ on the circle, put
$\Delta=q^{-w/4}$, and convolve $\mathbf1_{I_b}$ with the
normalized indicator of $[-\Delta,\Delta]$. The resulting
function $\psi_b$ takes values in $[0,1]$, agrees with the
indicator off the $\Delta$-neighborhoods of its endpoints, and
has
\[
 \widehat\psi_b(0)=1/q,\qquad
 |\widehat\psi_b(k)|\le
       \min\left(\frac1{\pi|k|},\frac1{2\pi^2k^2\Delta}\right)
              \quad(k\ne0).
\]
Its absolutely convergent Fourier series has absolute
coefficient sum $O(w)$. Also
$\widehat\psi_b(k)=0$ whenever $k\ne0$ and $q\mid k$;
this follows already from integrating the interval indicator.

Expand $\prod_i\psi_{b_i}(P(n)/q^{j_i+1})$ in its absolutely
convergent Fourier series. The zero vector contributes $m_rq^{-t}$.
In a nonzero vector with nonvanishing coefficient, let $j$ be
the largest occupied digit position. The combined frequency is
$H/q^{j+1}$ with $q\nmid H$. Choose a prime $p\mid q$ for
which $v_p(H)<v_p(q)$. The reduced denominator has
$p$-valuation at least $jv_p(q)+1$, and therefore lies between
$2^{j+1}$ and $q^{j+1}$. Lemma~\ref{b:local-limit-rational-modes}
applies to every mode. The total nonconstant contribution is at most
\[
       O(\exp(-c w)(Cw)^t)=O(\exp(-c' w)),
\]
because $t\log(Cw)=O((\log L)^2\log\log L)=o(w)$.

It remains to bound the endpoint error. For any endpoint $c$,
the convolution of $\mathbf1_{[-2\Delta,2\Delta]}$ with the
same normalized interval majorizes
$\mathbf1_{[-\Delta,\Delta]}$. Its mean is $4\Delta$, and
its nonzero coefficients have the same bounds, up to absolute
constants. For $0<|k|\le q^{w/2}$ the frequency
$k/q^{j+1}$ has reduced denominator at least $q^{w/2}$ and at
most $q^{L-w+1}$, so the preceding mode estimate applies.
The absolute coefficient tail beyond $q^{w/2}$ is
$O(\Delta^{-1}q^{-w/2})=O(q^{-w/4})$.
Hence
\[
 \nu_r\!\left(\mathbf1_{\{\|P/q^{j+1}-c\|\le\Delta\}}\right)
                     \ll\exp(-c w).
\]
Telescoping the product incurs at most $2t$ such errors.
This proves the lemma, after one further decrease of $c$.
\end{proof}

\begin{lemma}[The characteristic function near zero]
\label{b:local-limit-near-zero}
For every fixed $C_1>0$, uniformly for
$|t|\le T_0=C_1\sqrt{\log L/L}$,
\[
 \nu_r(\e(t s_q(P)))
   =m_r\e(t\mu_qL)\exp(-2\pi^2v_qt^2L)
                    +O(|t|w+L^{-3}).
\]
\end{lemma}
\begin{proof}
Write $S'(n)=\sum_{j\in J}\varepsilon_j(P(n))$ and
$W(n)=S'(n)-\mu_q|J|$. Since $P(n)\ll_PN^g$, there are at
most $L+O_P(1)$ digit positions. Thus
$|s_q(P(n))-S'(n)|\ll_{P,q}w$ for every $n\le N$, and
discarding the remaining positions costs $O(|t|w)$.

Let $W^*=\sum_{j\in J}\xi_j$ be the sum of independent
variables uniform on $\{-\mu_q,1-\mu_q,\ldots,q-1-\mu_q\}$.
For integers $0\le k\le(\log L)^2$, expand $W^k$ into at most
$|J|^k$ products. A product involves at most $k$ distinct digit
positions. Summing Lemma~\ref{b:local-limit-selected-digits} over their
values yields
\begin{equation}\label{b:local-limit-moment-comparison}
       |\nu_r(W^k)-m_r\mathbb E(W^*)^k|
                   \ll (q^2L)^k\exp(-c w).
\end{equation}
This is also valid at $k=0$, with error zero.

The independent centered-digit model is the one-vertex
Markov graph with $q$ equally likely loops, so
Lemma~\ref{a:markov-moments} gives
$\mathbb E|W^*|^{2r}\le4(CL)^r r!$ for a fixed $C=C_q$.
To apply Lemma~\ref{a:central-comparison} without dividing by $m_r$,
extend $\nu_r$ to a probability space by assigning its missing mass
an independent copy of $W^*$. Put $X=W$ on the original part,
$X=W^*$ on the added part, and let $\chi$ indicate the original part.
Then $a=\mathbb E\chi=m_r$, the selected moments are exactly
\eqref{b:local-limit-moment-comparison}, and the unweighted even
moment error is the same: the added part contributes
$(1-m_r)\mathbb E(W^*)^{2r}$. The lemma's first error regime applies
with $\Delta_j\ll(q^2L)^j e^{-cw}$, $w=\lceil(\log L)^3\rceil$,
and its central cutoff $K=C_1$. The required $O(\log L)$ moments
lie within the available range $(\log L)^2$ for large $L$.
With the exponent $M=4$ of that lemma (not the modulus above) it gives
\[
 \nu_r(\e(tW))=m_r\mathbb E\e(tW^*)+O(|t|L^{-4})
                         =m_r\mathbb E\e(tW^*)+O(L^{-3}).
\]
The characteristic function of one centered digit is
\[
 \phi_0(t)=\frac{\sin(\pi qt)}{q\sin(\pi t)}
        =1-2\pi^2v_qt^2+O_q(t^4),
\]
with its continuous value at zero. Since $|J|=L-2w+O(1)$,
\[
 \phi_0(t)^{|J|}
   =\exp(-2\pi^2v_qt^2L)
               +O_q(t^2w+t^4L).
\]
Also $\e(t\mu_q|J|)=\e(t\mu_qL)+O_q(|t|w)$.
Both additional errors are $O(|t|w)$ on the specified range.
Restoring the discarded digits completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{b:thm-llt-statement}]
Apply Lemma~\ref{a:lattice-inversion} to the positive measure
\[
 \nu(F)=B_h(N)^{-1}\sum_{\substack{n\le N\\n\in\mathcal P}}h(n)F(n),
 \qquad S=s_q(P(n)),
\]
with the following parameters:
\[
 d_{\rm inv}=1,\quad D_1=G=q-1,\quad
 m=\mu_qL,\quad\Sigma=v_qL,\quad
 w=\lceil(\log L)^3\rceil,\quad\delta=L^{-3},\quad M_{\rm inv}=3.
\]
Since $N/B_h(N)\ll\log(2N)$, the bound
\eqref{b:local-limit-digital-input} becomes
$|\widehat\nu(t)|\ll L^{A+1}e^{-cL\|Gt\|^2}$ on the full circle.
The final observation of the inversion lemma therefore supplies
its bound for every residue restriction of $\nu$.

For the central hypothesis split that restriction into the finitely
many input classes $r\pmod M$ compatible
with $\mathcal P$ and the selected output residue. On each,
Lemma~\ref{b:local-limit-near-zero} gives the required
Gaussian with mass $m_r$ and error
$O(|t|w+L^{-3})$. Summation preserves this error up to a fixed
constant, and the total mass in the output class $[k]$ is
$\rho_{[k]}=R_{h,k}(N)/B_h(N)$ by
\eqref{b:cons-digit-congruence}.
The inversion error is
$O(wT_0^2+L^{-3}T_0+L^{-3})=O((\log L)^4/L)$,
uniformly in $k$. Multiplication by $B_h(N)$ gives
\eqref{b:llt-formula-statement}, including empty classes and $q=2$.
\end{proof}

\subsection{Automatic sequences}\label{b:aut-section}

We construct the structured part of an automatic sequence, prove the
window contraction of the remainder, and derive the comparison along the
inputs \eqref{b:inputs} and the normality criterion. The orbit theorems
and the prime means follow in \S\ref{b:orbit-points}.

\subsubsection{Minimal images and the structured output}\label{b:automatic-structure}

We use a deterministic base-$q$ automaton
$(\mathcal S,\iota,\delta,o)$ reading from the least significant end.
Here $\mathcal S$ is a finite nonempty state set, $\iota$ is the initial
state, $\delta_d$ is the transition for digit $d$, and $o$ is the output;
all states of $\mathcal S$ are reachable from $\iota$, and high zero
padding does not change the output, including at the empty word.  Every
automatic sequence admits this convention.  Indeed, in a
most-significant-digit presentation first add a start state ignoring
leading zeros.  Read backward by storing a transformation $B$ of
that state set, initially the identity, and updating
$B\leftarrow B\circ\delta_d$.  Output $o(B(\iota))$.
Appending a high zero leaves this output unchanged because the padded
start state is fixed by zero.  Remove unreachable states afterward.

Words are written in reading order.  Put $Uw=\delta_w(U)$ and
$\delta_{wv}=\delta_v\delta_w$, and write $[y]_l$ for the word of
length $l$ representing $0\le y<q^l$.  Let $\mathcal U$ be the family
of images $\mathcal S w$ of minimum cardinality.  A word maps each
$U\in\mathcal U$ bijectively to $Uw\in\mathcal U$: a smaller image
would contradict minimality.  Choose a nonempty word $z$ with image
$V\in\mathcal U$ and acting identically on $V$.  This is obtained by
taking a positive power of any nonempty word of minimum rank, since
that word permutes its image.  Write $r=|z|$.

Define the frames and transition permutations by
\begin{equation}\label{b:aut-frames}
 f_U=(\delta_z|_U)^{-1}:V\longrightarrow U,
 \qquad
 g(U,w)=f_{Uw}^{-1}\delta_w f_U.
\end{equation}
Thus $g(U,z)=1$ and
$g(U,wv)=g(Uw,v)g(U,w)$.  Let
$G\le\operatorname{Sym}(V)$ be generated by the $g(U,d)$.
Every element of $G$ is realized by a loop at $V$.  To see this,
loop products form a group by finiteness.  If $Vy=U$, then the
loops $ydz$ and $yz$ have quotient $g(U,d)$, so their group contains
all the generators.  Fix a loop $w_\sigma$ realizing every
$\sigma\in G$.

Put $a_d=g(V,d)$ and $h=a_0^{-1}a_1$.  Define normal subgroups
\begin{align}
 K_1&=\langle\!\langle g(U,d)a_d^{-1}:
          U\in\mathcal U,\ 0\le d<q\rangle\!\rangle,\label{b:aut-K1}\\
 K&=\langle\!\langle K_1,\ a_d(a_0h^d)^{-1}\ (0\le d<q),\
                       a_0^{-1}ha_0h^{-q}\rangle\!\rangle.
                                                    \label{b:aut-K}
\end{align}
In $G/K$ let $D$ and $D_0$ be the orders of $h$ and $a_0$.
Since $h$ and $h^q$ are conjugate, $(D,q)=1$.  Induction on the
number of digits gives
\begin{equation}\label{b:aut-quotient}
                 g(U,[y]_l)=a_0^l h^y\pmod K.
\end{equation}
Indeed $h a_0=a_0h^q$, which is precisely the relation needed when
a new high digit is read.

Track the pair $(U,u)=(\mathcal S w,\delta_w\iota)$ along an input.
At the end append $|\mathcal S|$ zeros.  If the image is still
nonminimal, let $\nu_y$ be the point mass at $o(u)$.  Otherwise let
$\nu_y$ be the distribution of
\begin{equation}\label{b:aut-law}
                 o(f_U k f_U^{-1}u),\qquad k\text{ uniform in }K.
\end{equation}
After $|\mathcal S|$ zero steps every individual state lies on a cycle
of the zero map, so image cardinalities can no longer decrease.
On a minimal image, normality of $K$ transports a uniform orbit law
to a uniform orbit law.  High zero padding preserves the outputs
of all reachable states.  Consequently extra padding leaves
$\nu_y$ unchanged.  In particular $y\mapsto\nu_y$ is itself a
finite-state output.

For a scalar automatic output $a$, let $\nu_y(a)$ denote the mean
of its output measure.  For $|a|\le1$, write
\begin{equation}\label{b:aut-decomposition}
 a_{\mathrm{str}}(y)=\nu_y(a),\qquad
 a_{\mathrm{bal}}(y)=a(y)-a_{\mathrm{str}}(y).
\end{equation}
We also write $V_A=A_{\mathrm{str}}$ and $C_A=A-V_A$ for a
numerical output row $A$; these are the same two finite-state functions.

\subsubsection{A finite window contraction}

For a window $w=[\lfloor Q\{t\}\rfloor]_l$, $Q=q^l$, prescribe an
entering pair $(U,u)$ and an exiting pair $(U',u')$ from the
tracked image/state computation; thus each image is of the form
$\mathcal S v$ and its state belongs to it.  The ordinary
entry is
$\mathbf1_{Uw=U'}\mathbf1_{\delta_wu=u'}$.
If $U'$ is minimal, its centered entry is
\begin{equation}\label{b:aut-centred-entry}
 \mathbf1_{Uw=U'}\left(
 \mathbf1_{\delta_wu=u'}-
 \Pr_{k\in K}\{f_{U'}k f_{U'}^{-1}\delta_wu=u'\}\right).
\end{equation}
At a nonminimal exit keep the ordinary entry.  Both kinds of entry
have modulus at most one.  The entering image need not be minimal.

\subsubsection{A common window proof for one or two slopes}\label{b:common-window}

Let $a\ge2$ be an integer, the cube dimension, and $Q=q^\ell$. The window
entries above are read as functions of $x\in\T$ through the
$q$-word of length $\ell$ for $\lfloor Q\{x\}\rfloor$.
For a function $B$ on the circle put
\[
 \mathcal A(B)=
 \int_{\T^{a-1}}\left|\int_{\T}
 \prod_{\omega\in\{0,1\}^{a-1}}
 \mathcal C^{|\omega|} B(x+\omega\cdot t)\,dx\right|dt,
 \qquad\mathcal C z=\bar z.
\]
On the finite grid replace every circle integral by the corresponding
normalized grid average.

\begin{lemma}[One or two slopes]\label{b:two-slopes}
Fix $a$, a base $q$ and a finite list of automata and labels.
Either take $c=d=1$ and $J'=0$, or take integers $c>d\ge1$
prime to $q$ with $(c,d)=1$. In the second case there is a fixed
threshold $p_0$, depending only on $a,q$, the automata and the numbers
of labels (not on $c,d,Q$), such that
every prime factor of $c$ is required to exceed $p_0$.
The underlying group may be the circle or the grid
$Q^{-1}\Z/\Z$, both with normalized Haar measure. For
\[
 B(x)=\prod_{j=0}^{J-1} F_j(c x+\beta_j)
             \prod_{j=1}^{J'} F'_j(d x+\beta'_j),
 \quad J\ge1,\quad J'\ge0,\quad \beta_0=0,
\]
one has $\E[\ind_E\mathcal A(B)]\ll Q^{-\zeta}$ for some
$\zeta>0$ depending on the fixed data including $c,d$.
Here $F_0$ is centered, other entries may be ordinary or centered,
and any entries may be conjugated. The offsets and event $E$
can have any joint law satisfying
\[
 \Pr(E,\ \lfloor Q\{\beta_j\}\rfloor=v)\ll 1/Q
       \quad(1\le j<J,\ 0\le v<Q).
\]
There is no assumption on $\beta'_j$.
The same result holds if all entries are scalar digit characters
and $F_0$ is active.
\end{lemma}

\begin{proof}
The digits are read in blocks of bounded length. A block acts on the
tensor product of the frame spaces over all labels and cube vertices. For
most blocks we exhibit finitely many inputs with common outgoing images
and carries whose actions have no common invariant vector. Each such block
contracts by a fixed factor, and the bad blocks are controlled by an
exponential moment.

Cauchy--Schwarz in the increments bounds $\mathcal A(B)^2$ by
the full $a$-dimensional cube average, adding an independent
difference between the two base points. Decompose the $a+1$
independent Haar inputs as $(u_i+v_i)/Q$ with independent
uniform $u_i\in[0,Q)\cap\Z$ and fractional parts in $[0,1)$.
On the grid every fractional part is zero.
After fixing the fractional parts and offsets, the low word at
a vertex $I\subseteq\{1,\ldots,a\}$ and a label of slope
$e\in\{c,d\}$ and integer offset $D$ is read from
\[
 e\left(u_0+\sum_{i\in I}u_i\right)+D+r_I\bmod Q,
 \qquad D=\lfloor Q\{\beta\}\rfloor,\quad 0\le r_I\le C_0,
 \qquad C_0=(a+2)c .
\]
The carry bound follows by taking the floor of the residual terms.
It persists in every block of radix $R$ since
$((a+1)c+1)(R-1)+C_0\le R C_0$.

\paragraph{Entry and continuation.}
Read $\lfloor\ell/2\rfloor$ low digits. At every vertex and label
the input modulo this power of $q$ is uniform because $e$ is a unit
and $u_0$ is uniform. Disjoint trials for a reset word and a union
bound give probability $O(Q^{-\delta_0})$ of any nonminimal
incoming image after these digits, for some fixed $\delta_0>0$.
On success a prescribed nonminimal exit gives zero. At minimal
images the actions on the frame spaces are unitary permutations.
For each centered factor restrict to the invariant subspace
$H=((\C^V)^K)^\perp$ of its machine, since the centered entry is
a matrix coefficient there. Projection and unit vectors have
norm at most one. If the subspace is zero the successful term
vanishes. Take tensor products over all labels and vertices, using
the conjugate representation where appropriate.

For one block of $b$ digits with incoming images and carries fixed,
an input tuple $\nu$ yields a tensor unitary $M_\nu$ and outgoing
images and carries $t_\nu$. The backward operator on continuation
rows acts by
\[
 (L_t)_t\longmapsto q^{-(a+1)b}\sum_\nu L_{t_\nu}M_\nu .
\]
Its norm for the supremum of row norms is at most one. We will
exhibit a subset with common outgoing data whose left quotients
$M_\nu M_{\nu'}^{-1}$ have no common nonzero fixed vector.
This gives strict loss since equality for the norm of the
unweighted sum over that subset would give a common unit vector
$M_\nu^* y$ for all $\nu$ by equality in the triangle inequality.

\paragraph{Control words with assigned residue.}
All groups and words from now on refer to the reference automaton.
In the two-slope case, for $i=0,1$ the word $R_i=(i z)^{|G|}$ is an identity loop at
$V$. These two words have a common length $r_0$ and distinct
numeric values whose positive difference is
$D_*=\sum_{j=0}^{|G|-1}q^{j(1+|z|)}$.
Require that no prime dividing $c$ divide $D_*$.
To a control word ending at $V$ append $(c-1)o$ such loops
where $o$ is the multiplicative order of $q^{r_0}$ modulo $c$.
Use only $R_0$ except that at positions $0,o,\ldots,(c-2)o$
in the appended list one can use $R_1$. Each switch adds the
same unit $q^{l_0}D_*$ modulo $c$, where $l_0$ is the original
control length. Thus we can prescribe any residue of the value
$u$ modulo $c$ without changing the exit, the action or the
resulting length. This also works if a carry of one at the start
changes only the first two control digits and leaves the reset
and its continuation intact.
In the one-slope case $c=1$, no residue needs prescribing: omit this
loop construction entirely and keep the original controls.

\paragraph{Comparison families.}
The following specifies the words, their common cut height within
a family, and the lower coordinates in target units. Put
$M=q|G|(|\mathcal U|^2+1)$, bounding the number of families
below. Choose $0<\epsilon<1/(1000(M+1)(J+J'+1))$.
Take $L$ large enough that the probability of missing its reset
word in $L$ digits for any one machine is at most $\epsilon$.
Choose $R>L$ with $q^{L-R}<\epsilon/10$. In the two-slope case
require $c>10q^L/\epsilon$; along with $D_*$ this fixes a threshold
on the prime factors of $c$, independently of $\ell$.
For $c=1$ this size requirement is omitted, since there are no
other-slope cuts to prepare.
For the two words in a family let $l'$ be their common length
including the added loops. With $b$ large put
\[
                 Z=q^{b-R-2-l'},\qquad Z_0=Z/q^L.
\]
The same $b$ will be used for all families. Its size may depend
on $c,d$ and on all fixed controls.

Color a point of $(0,1)$ by the minimal image forced by some
open high cylinder containing it. Explicitly the cylinder
$(v/q^k,(v+1)/q^k)$ has color $\mathcal S[v]_k$ when that
image is minimal. Overlapping cylinders have the same color
since the shorter high suffix forces the terminal image.
These sets have full measure by disjoint reset trials and every
color occurs. Join colors with points at distance less than
$\epsilon q^{-L}/20$. This graph is connected, for a disconnected
partition would separate a dense subset of an interval into two
nonempty parts at positive distance.

For each edge take ordered endpoints in the two color sets
and a progression $x_i=x_0+i t$, $0\le i\le n$, joining
them with span less than $\epsilon q^{-L}/10$, all points
colored and the first $a$ in the starting color. To obtain it,
first restrict the endpoints to small closed intervals inside
the prescribed sets, then choose $n>a$ large enough for the
first $a$ points, and vary the endpoints independently with
continuous uniform laws. Each intermediate point has an
absolutely continuous law. Fix witnessing cylinders for the
finitely many points and denote their colors by $U_i$.

For this edge, a digit $j$ and $\sigma\in G$, one family has
the two controls
\[
                  z\,0\,z\,w_\sigma,\qquad j\,z\,z\,w_\sigma
\]
before appending the extra loops. Set $B_0=Z x_0$. For every
$a\le n'\le n$ and nonempty $S\subseteq\{1,\ldots,a\}$ use
\[
 A=Z x_{n'-|S|},\qquad P_i=\ind_{i\in S} Zt,
\]
together with the flat choice at the same $A$ with all $P_i=0$.
The second kind of family, for $1\le j<q$ and $\sigma\in G$,
uses
\[
 [0]_2 z w_\sigma,\qquad [j]_2 z w_\sigma,\qquad
 P=20 C_0,\quad B_0=A=Z-aP+4 C_0,\quad P_i=P
\]
and again the flat choice. For both kinds, $A+\sum_{i\in I}P_i$ differs
from $B_0$ by at most $\epsilon Z_0/5$ for sufficiently large $b$.

\paragraph{Preparing the cuts.}
For each nonreference offset of slope $c$, let $D$ denote its
$b$-digit portion in this block. Require, for every family, that
the top $L$ digits below the cut $Z$ of $D+B_0$ contain the
appropriate reset, and
\[
             \{(D+B_0)/Z_0\}\in[2\epsilon,1-2\epsilon].
 \tag{1}\label{b:z1-c-cut}
\]
Digits here are those of the integer part. For uniform
$D\in[0,q^b)\cap\Z$ the first failure probability is at most
$\epsilon$ by translation modulo $Z$. For the second it is
at most $4\epsilon+2/Z_0$. Thus each such offset has failure
probability at most $6M\epsilon$ for all its tests. A block is
called good when all these requirements hold. No condition on
the other slope is in the definition of goodness.

If $J'>0$, for the $d$-offsets choose, separately in each family, a common
integer $0\le k<c$ so that the same two tests hold for
\[
                 D+(d/c)(B_0+Z k)
 \tag{2}\label{b:z1-d-cut}
\]
in place of $D+B_0$, with $D$ the appropriate $d$-offset block.
Indeed after division by $Z$ the points as $k$ varies form
a translated $1/c$-mesh modulo one, since $(c,d)=1$.
The forbidden arcs have total length at most $5\epsilon$
and at most $3q^L$ pieces, so the proportion failing is at most
$5\epsilon+6q^L/c$ per offset. The union bound is less than one.
Use the identity loops to prescribe $u\equiv k\bmod c$ in
both controls, uniformly through this family.
When $c=1$ and $J'=0$, omit this paragraph and set $k=0$; no
choice of a lower cut for another slope is then needed.

Finally choose $v\in[0,q^R)\cap\Z$ common to all families.
For every label, including the reference, require that
$D+e v q^{b-R}$ have a reset in its highest $L$ block digits
and be at distance at least $2\epsilon q^{b-L}$ from the
next boundary of those digits. Modulo $q^b$, after normalization,
this is a translated $1/q^R$-mesh because $e$ is prime to $q$.
The failure proportion for one label is at most
$3\epsilon+4q^{L-R}$. Thus a simultaneous choice exists.
These choices work for arbitrary incoming arrays of images
and carries.

\paragraph{Block inputs and common outgoing data.}
Take the integers
\[
        \nu_0=v q^{b-R}+\lfloor(A+Zu)/c\rfloor,\qquad
        \nu_i=\lfloor P_i/c\rfloor\quad(1\le i\le a).
\]
They are in $[0,q^b)$ because the variations in slope-$c$
units, including incoming carries, are nonnegative and at most
$q^{b-R-2}+O_a(C_0)<q^{b-R}$ for all large $b$.
The same holds for slope $d<c$ when that slope is present. Thus all highest $L$ digits
and outgoing carries at each label are independent of the
family, the control and the lower choice. All outgoing images
are fixed by the corresponding resets.

In slope-$c$ units the floor and incoming carry error has absolute
value at most $2C_0$. At a reference edge comparison, make
$b$ large enough for every prescribed point, perturbed by
$2C_0/Z$, to stay inside its witnessing cylinder. Thus at
vertex $I$ the lower image is $U_{n'-|S|+|S\cap I|}$
(or $U_{n'-|S|}$ in the flat tuple), with no carry into
the control. In the second kind of family exactly the full
vertex has carry one, because its ideal lower value is
$Z+4C_0$ and every proper one is at most $Z-16C_0$.
The flat tuple never carries. The first two digits absorb
the extra unit even for $j=q-1$. In every reference comparison
the input above the controls consists of the same two zeros
and the high suffix given by $cv$ modulo $q^R$.

At a nonreference slope-$c$ label, the part below the cut
is unchanged between the two controls since their contributions
are multiples of $Z$. Test \eqref{b:z1-c-cut} and the margin
$\epsilon Z_0/5+2C_0<\epsilon Z_0$ ensure that the image and
the carry into that control are the same throughout the family.
At a slope-$d$ label, write
\[
 \left\lfloor\frac{A+Zu}{c}\right\rfloor
  =\left\lfloor\frac{A+Zk}{c}\right\rfloor+Z\,\frac{u-k}{c}.
\]
Its second term is an integer multiple of $Z$.
Test \eqref{b:z1-d-cut} and $d/c\le1$ yield the identical conclusion
there, with the upper input getting the additional integer
$d(u-k)/c$ above the cut. In each case taking the left quotient
of the two controls cancels the lower permutations exactly.
The quotient at any of these other labels is independent of
the lower choice. Dividing by its flat counterpart cancels the
other labels completely. All lower bounds on $b$ have been
on a finite list after all other parameters were fixed, and are
uniform in the offsets, images and incoming carries.

\paragraph{Isolating the reference vertex.}
Let $\mathcal D$ be the group generated by the left quotients
of these inputs at fixed incoming data. Let $w$ denote the common
reference suffix above the controls, $C_\sigma=g(V,w)\sigma$,
and $b_i=C_\sigma g(U_i,j) C_\sigma^{-1}$.
After division by the flat comparison an edge family gives
a tuple in $\mathcal D$ trivial on all other labels, with
reference component
\begin{equation}\label{b:aut-vertex-tuples}
              I\longmapsto b_{n'-|S|+|I\cap S|}
                                      b_{n'-|S|}^{-1}.
\end{equation}
Indeed the first control acts as $\sigma a_0$ below the suffix
and the second as $\sigma g(U_i,j)$, since all extra loops
act trivially. For $n'<a$ the ratios $b_{n'}b_0^{-1}$ are
trivial. Induct on $n'$ to isolate this ratio separately
at every nonempty vertex. For vertices not containing $S$
both indices in the tuple are smaller than $n'$ and their
ratios can be canceled by induction, with the empty vertex
already trivial. On each superset of $S$ right multiply
by the isolated $b_{n'-|S|}b_0^{-1}$.
Descending in $|S|$ cancels strict supersets already isolated,
leaving the ratio at $S$ alone. By connectedness of the
color graph and the fact that $C_\sigma$ ranges over $G$,
this yields $K_1$ at each nonempty vertex separately.

Modulo $K_1$ put $J(i)=a_{\lfloor i/q\rfloor}a_{i\bmod q}$
for $0\le i\le q$. In the carry family the empty vertex cancels
exactly by comparison with its flat tuple. Proper nonempty
vertices contribute only elements of $K_1$, already available
separately. The full vertex, after this cancellation, contributes
modulo $K_1$
\[
 C_\sigma J(j+1)J(1)^{-1}(J(j)J(0)^{-1})^{-1} C_\sigma^{-1}.
\]
These relations force $J(j+1)=J(j)J(0)^{-1}J(1)=J(j)h$
in their quotient. Starting at $J(0)=a_0^2$ this gives
$a_j=a_0h^j$ and $a_1a_0=a_0^2 h^q$, hence
$a_0^{-1}ha_0=h^q$. Since all conjugates occur, the isolated
subgroup contains $K$. That subgroup at the full vertex has
no nonzero common fixed vector on the tensor space: averaging
over it is the zero projection on that factor.

For scalar characters the proof needs only the carry family.
Use no reset tests, retaining the same safety margins, and
take $G$ trivial for planning the number of families and word
lengths. Use controls $[0]_2,[j]_2$ followed by equal-length
residue corrections of digits $0,1$ placed at intervals
$\operatorname{ord}_c(q)$, exactly as for the extra loops.
For $c=1$ use the two original controls, with no residue correction.
Their scalar phases cancel on division by the flat comparison.
All nonreference contributions cancel by the same margin tests.
At the full vertex the quotient (or its conjugate) is
$\e(w(j+1)-w(j)-w(1))$ with $w(q)=w(1)$.
Choose the active digit $j$; this quotient is different from one.
Thus the strict loss also holds in one dimension.

\paragraph{Iteration.}
For a good block the loss is at least
\[
 q^{-(a+1)b}\left(|\mathcal P|-
             \left\|\sum_{\nu\in\mathcal P} M_\nu\right\|_{\rm op}\right)
\]
for the finite set $\mathcal P$ of distinct prescribed tuples.
It is strictly positive by the fixed-vector argument.
All offsets in a block are integers in a finite range, as are the
incoming data. Take a common lower bound $g>0$, decreased to
$g\le1/J$. Bad blocks have norm at most one.
Let $m=\lfloor(\ell-\lfloor\ell/2\rfloor)/b\rfloor$, and let
$V_j$ count failed complete blocks for $1\le j<J$, $V_0=0$.
By iteration, including the entry error and the leftover digits,
\[
 \mathcal A(B)\ll Q^{-\delta_0/2}
    + \exp\left(-\tfrac12 g(m-\sum_j V_j)\right).
\]
In the scalar case omit the entry term.
Apply the exponential-moment calculation at the end of the
proof of Lemma~\ref{b:lem-randomoffsets}, with its $s=J$, the
present $m,g$, and failure probability
$6M\epsilon\le1/(8J)$. Its hypotheses hold since $Jg\le1$ and
the given single-offset bound dominates each moment under the
original measure by its uniform-residue moment. This gives
$O(e^{-3gm/8})$ and hence the stated power bound.
\end{proof}

The case of one slope is used most often.

\begin{lemma}[Finite-state window contraction]\label{b:finite-window}
Fix integers $a\ge2$, $s\ge1$, and finitely many base-$q$ automata.
Let $F_j$, $0\le j<s$, be window entries as above, possibly conjugated,
with $F_0$ centered, and put $B(x)=\prod_{j=0}^{s-1}F_j(x+c_j)$ with
$c_0=0$. Suppose that the random offsets and an event $E$ satisfy
\begin{equation}\label{b:aut-offset-law}
 \Pr\{E,\ \lfloor Q\{c_j\}\rfloor=v\}\le C Q^{-1}
       \quad(1\le j<s,\ 0\le v<Q).
\end{equation}
Then $\mathbb E[\mathbf1_E\mathcal A(B)]\ll Q^{-\zeta}$ for some
$\zeta>0$, on the circle and on the grid $Q^{-1}\Z/\Z$. The constants
depend only on $C,a,s,q$ and the automata,
and are uniform in the entering and exiting pairs.
\end{lemma}

\begin{proof}
This is Lemma~\ref{b:two-slopes} with $c=1$, $J=s$ and $J'=0$.
\end{proof}

\subsubsection{The comparison formula}

Let $F$ be a fixed real polynomial of degree at least two with
positive leading coefficient, or $F(x)=\lambda x^c$ with
$\lambda>0$, $c>1$ nonintegral.  Put $y_j(n)=\lfloor F(n+j)\rfloor$,
omitting the finitely many undefined initial inputs.  The positions
form a fixed finite set $S$ of distinct nonnegative integers.

\begin{theorem}[Automatic comparison]\label{b:aut-comparison}
For each $j\in S$ let $a_j$ be a fixed base-$q$ automatic sequence
and $\varphi_j$ a function of its output with modulus at most one.
Set
\[
 B(n)=\prod_{j\in S}\varphi_j(a_j(y_j(n)))
       -\prod_{j\in S}\nu^{(j)}_{y_j(n)}(\varphi_j).
\]
There is $\eta>0$ such that, uniformly for every interval
$I\subseteq[1,N]$, every progression $a+d\mathbb Z$ ($d\ge1$), and
every real polynomial twist $T$ of bounded degree,
\begin{align*}
 \left|\sum_{n\in I\cap(a+d\mathbb Z)}h(n)\e(T(n))B(n)\right|&\ll N^{1-\eta}
             &&(h=1,\mu,\Liou,\Lambda),\\
 \left|\sum_{p\in I\cap(a+d\mathbb Z)}\e(T(p))B(p)\right|&\ll N^{1-\eta}/\log N.
\end{align*}
In particular, each word count has main term the sum of the
corresponding products of one-letter measures $\nu_{y_j(n)}$.
\end{theorem}

\begin{proof}
Put $A_j=\varphi_j\circ a_j$, $V_j=\nu^{(j)}(\varphi_j)$ and
$C_j=A_j-V_j$. All are outputs of the same tracked-pair machine;
$A_j,V_j,C_j/2$ have modulus at most one. Fixed terminal zero padding
is included in the output row. Order the positions and telescope:
\[
 \prod_jA_j(y_j)-\prod_jV_j(y_j)
   =\sum_j C_j(y_j)\prod_{k<j}A_k(y_k)\prod_{k>j}V_k(y_k).
\]
Apply Proposition~\ref{b:thm-window-transfer} to $f_X=B/2$,
so that $|f_X|\le1$, with the twist kept separate. In Type I
distinguish the factor $C_j/2$ in each summand. In Type II expand
both copies, distinguish that factor in group two and treat $C_j/2$
in group one as an ordinary automatic output with a terminal
difference row.

Use the one- or two-group preparation of \S\ref{b:sec-global} for these
positions and this input.
At a minimal selected exiting image $U'$, let $T_w$ be the window
transition, $R$ the output row after the higher word, and $P_{K,U'}$
the uniform orbit projection. Normality of $K$ transports that
projection through the higher word, so the balanced output is
\begin{equation}\label{b:aut-centred-insertion}
 RT_w-RP_{K,U'}T_w=R(I-P_{K,U'})T_w.
\end{equation}
Expanding the right side in boundary indices inserts precisely
\eqref{b:aut-centred-entry}. At a nonminimal selected exit, keep
the ordinary transition and the terminal $C_j$ row. This is exact
even if a later word reaches minimum rank; the reset estimate in
Lemma~\ref{b:finite-window} covers this branch.

Expand all image/state boundary indices. Each transition contributes
the single cell function
$\mathbf1_{Uw=U'}\mathbf1_{\delta_wu=u'}$, or its selected centered
replacement. There is one function per label and height.
For $\ell=|S|$, a tracked-state bound $R_{\rm st}$ and window bound
$m_*$, at most
$\ell^2R_{\rm st}^{2\ell(m_*+1)}$ terms occur in two groups,
with uniformly bounded terminal coefficients.
The four tests and the data measures do not change, and
Lemma~\ref{b:finite-window} applies to every retained copied
configuration.
Proposition~\ref{b:thm-window-transfer} therefore applies to each
term with a uniform positive exponent. Summing the finite expansion
proves the theorem.
\end{proof}

Lemma~\ref{b:finite-window} alone gives a comparison along intervals and
progressions of integers.

\begin{corollary}[Comparison along progressions]\label{b:aut-progressions}
For a fixed automatic output $a$ with $|a|\le1$, there is $\rho>0$
such that, for every progression segment $J\subseteq[0,Q)$,
$Q=q^l$,
\[
       \sum_{y\in J}(a(y)-\nu_y(a))=O(Q^{1-\rho}),
\]
uniformly in the segment and its step.
\end{corollary}

\begin{proof}
Use one centered window covering all $l$ digits and sum the
boundedly many terminal entries.  With cube dimension two,
the averaged absolute correlation bounds the square of every
normalized discrete Fourier coefficient.  Lemma~\ref{b:finite-window}
therefore bounds those coefficients by $O(Q^{-\zeta/2})$.
On any grid of size $R$, the normalized
Fourier coefficients of a progression segment have absolute sum
$O(1+\log R)$, uniformly in its origin and step $v$.
Indeed put $S=R/(v,R)$; for a segment of length $H\le S$ the
geometric-series bound gives
\[
 S^{-1}\sum_{h=0}^{S-1}\min\left(H,
          \frac1{2\|h/S\|}\right)=O(1+\log R),
\]
using $H$ at zero. Fourier inversion bounds its sum against any
grid function with Fourier coefficients of modulus at most $E$
by $O(RE(1+\log R))$. Take $R=Q$ and decrease the exponent.
\end{proof}

\subsubsection{An exact test for normality}

For one machine on an alphabet of size $m\ge2$, take a nonempty
low word $w=[d]_L$ with $U=\mathcal S w$ minimal and put
$v=f_U^{-1}\delta_w\iota$.  For $t\bmod D$, $e\bmod D_0$ and
$U'\in\mathcal U$ consider the law
\begin{equation}\label{b:aut-test}
      o(f_{U'}k a_0^e h^t v),\qquad k\text{ uniform in }K.
\end{equation}
It is the law $\nu_y$ whenever
\begin{equation}\label{b:aut-test-data}
 \begin{gathered}
 y\equiv d+q^Lt\pmod{Dq^L},\qquad
 W-L\equiv e\pmod{D_0},\\
 \mathcal S[y]_W=U',\quad 0\le y<q^W,\quad W\ge L.
 \end{gathered}
\end{equation}
This follows from \eqref{b:aut-quotient}.  Representatives of the
quotient elements do not matter because $K$ is normal.

If all nonconstant coefficients of $F$ are rational, require only
the tests whose congruence in \eqref{b:aut-test-data} contains
$\lfloor F(n)\rfloor$ for an integer $n$.  At fixed $L$ this is
a finite check: write $\lfloor F(n)\rfloor=\lfloor P(n)/b\rfloor$
with $P\in\mathbb Z[x]$, $b\ge1$, by clearing denominators and
rounding the scaled constant down; then $n\bmod bDq^L$ suffices.
For all other inputs require every test.

\begin{theorem}[Normality criterion]\label{b:automatic-normality}
The following are equivalent:
\begin{enumerate}
\item Every required law \eqref{b:aut-test} is uniform on the alphabet.
\item $a(\lfloor F(n)\rfloor)$ is normal.
\item Every fixed word has uniform limiting frequency at prime
starts, with positions $p,p+1,\ldots$.
\end{enumerate}
When they hold, the counts of a word of length $l$ are
$Nm^{-l}+O(N^{1-\eta_l})$ and
$\pi(N)m^{-l}+O(N^{1-\eta_l}/\log N)$ for some $\eta_l>0$.
The unrestricted tests are equivalent to uniform letter frequencies
in the original sequence on every fixed infinite progression.
That unrestricted condition is finite: only reachable pairs
$(U,\delta_w\iota)$ with $U$ minimal and the finite lists
$t,e,U'$ are needed.
\end{theorem}

\begin{proof}
For sufficiency we find a reset word in a middle part of
the low digits.  For necessity a failed one-letter test biases
many positions of a long word.  Only polynomially many sets of
biased positions can occur, whereas a uniform word avoids all
such biases with exponentially high probability.

First consider unrestricted tests in the original sequence.
If they pass, all $y<q^W$ whose digits contain $z$ have uniform
$\nu_y$.  At most $q^W(1-q^{-r})^{\lfloor W/r\rfloor}$ fail.
Corollary~\ref{b:aut-progressions} gives uniform letter frequencies
on every fixed progression.  Conversely fix a test and choose a
high word of positive length $k$ sending $\mathcal S$ to $U'$.
Take $0<u_0<u_1<1$ inside its cylinder.  Along
$W-L\equiv e\pmod{D_0}$ the tested progression restricted to
$[u_0q^W,u_1q^W]$ has size $\gg q^W$, and its law is exactly
\eqref{b:aut-test}.  Subtracting two initial progression counts and
using Corollary~\ref{b:aut-progressions} forces this law to be uniform.

For the selected input, on $X\le n<2X$ put
$L=\lfloor(\log_q X)/10\rfloor$.  The fractional parts of
$F(n+j)/q^L$ have discrepancy $O(X^{-\kappa})$ for some
$\kappa>0$, by Corollary~\ref{b:power-phase-cylinders}.

Inspect the highest $B=\lfloor(\kappa/2)\log_q X\rfloor$ digits
inside this low block.  Missing $z$ costs a proportion at most
\[
       (1-q^{-r})^{\lfloor B/r\rfloor}+O(q^BX^{-\kappa}),
\]
by counting its $q$-adic cylinder arcs.  This is a power saving.
On every remaining input the low block contains $z$, so the test
applies and its law is uniform.  Apply Theorem~\ref{b:aut-comparison}.  The exceptional
integer count also bounds exceptional prime starts; a factor
$\log N$ is absorbed by reducing the exponent.  This proves both
positive word formulas.

Suppose a required test fails.  Fix its low word, residue, length
class and high cylinder, and write $F(x)\sim A x^\beta$ with
$A>0$, $\beta>1$.  Put $X=(q^W/A)^{1/\beta}$ along the specified
length class.  Choose fixed $0<u<v<1$ whose $\beta$th powers lie
strictly inside the high cylinder.  For each fixed word length
$l$ and sufficiently large $W$, all $\lfloor F(n+j)\rfloor$,
$0\le j<l$, have that high word when $uX\le n\le vX$.
This interval contains a fixed positive proportion of the integer
starts and, by the ordinary prime number theorem \cite{taoPNT}, of prime starts.

Put $R=Dq^L$ and
$I(n)=\{0\le j<l:\lfloor F(n+j)\rfloor\equiv d+q^Lt\pmod R\}$.
For every sufficiently large fixed $l$, a positive proportion
$\gamma$ of all starts lies in the selected interval and satisfies
$|I(n)|\ge l/(2bR)$, with $b=1$ outside the rational case.
The constant $\gamma$ is independent of $l$.
For rational nonconstant coefficients one class of $n+j\bmod bR$
works, so every start has enough positions.  For an irrational
nonconstant coefficient, clear the higher rational coefficients
on progressions.  The highest remaining irrational coefficient
is fixed when the starting point varies, so Weyl's bound, uniform
in lower coefficients, gives density $1/R$ in $j$, uniformly in
the start as $l\to\infty$.  For powers use
Lemma~\ref{b:power-phase-single} at each fixed $j$ and each fixed
nonzero frequency, for integers and primes.  The mean of
$|I(n)|/l$ on the interval tends to $1/R$; consequently at least
$1/(4R)$ of those starts have ratio at least $1/(2R)$.

There are only $l^{O(1)}$ possible sets $I(n)$ after
omitting an $o(1)$ proportion of starts for a power input.
For polynomial inputs apply Lemma~\ref{b:cons-few-words} with
modulus $R$ and degree $\deg F$. For powers use the Taylor and
floor-boundary reduction in the proof of
Corollary~\ref{b:cor-digit-normality}, now modulo $R$, with
Taylor order $\lfloor c\rfloor+1$. Its integer and prime exceptional
sets still have relative density zero on the selected intervals,
since those contain a fixed positive proportion of all starts.
Each resulting residue word determines $I(n)$.

Choose a letter of failed-law probability $\lambda_0\ne1/m$ and
put $\epsilon=|\lambda_0-1/m|/3$.  Let $\mathcal E_l$ be the fixed
set of words having a letter frequency differing from $1/m$ by
at least $\epsilon$ on some possible $I$ of size at least
$l/(2bR)$.  Under the uniform word law its probability tends to
zero: for a centered bounded indicator $Z$,
$\mathbb E e^{tZ}\le e^{2t^2}$ for $|t|\le1$, so exponential
Markov gives at most $2e^{-\epsilon^2|I|/8}$ for each $I$.
Sum over the polynomially many sets.
For the retained starts, however, the product law in
Theorem~\ref{b:aut-comparison} has mean letter frequency $\lambda_0$
and variance at most $1/(4|I(n)|)$.  By Chebyshev it gives
$\mathcal E_l$ probability at least $1/2$ for large $l$.
Fix such an $l$ with uniform probability less than $\gamma/8$.
Summing the comparison over its finitely many words yields a
positive lower proportion at least $\gamma/4$ on the chosen
scales, contradicting either asserted uniform word law.
\end{proof}

\subsubsection{Densities along Piatetski--Shapiro inputs}
\label{b:adm-section}

We prove Corollary~\ref{cor:adm-densities}. Fix a base-$q$ automatic
sequence $a:\N_0\to\mathcal A$, a letter $\alpha\in\mathcal A$, a real
$\lambda>0$ and a nonintegral $c>1$, and put $\gamma=1/c$. If necessary, adjoin an unused letter
so that $|\mathcal A|\ge2$. We use a presentation and the notation of
\S\ref{b:automatic-structure}, in particular the word $z$ of length $r$
with image $V$, the orders $D$ and $D_0$, and the laws $\nu_y$. Let
$\nu_y(\alpha)$ be the $\nu_y$-mass of $\alpha$. It is the structured part
\eqref{b:aut-decomposition} of the output $\ind_{a(y)=\alpha}$, and
$0\le\nu_y(\alpha)\le1$.

By the comparison theorems we may replace $\ind_{a(y)=\alpha}$ by
$\nu_y(\alpha)$. The proof then has three steps. First, for all but a small
proportion of the $y$, the number $\nu_y(\alpha)$ is determined by the
leading digits of $y$ and the residue of $y$ modulo a fixed integer
(Lemma~\ref{b:adm-cells}). Second, the two sequences of the corollary are
equidistributed modulo every integer and have the same growth. Hence the
means of $\nu_y(\alpha)$ along them agree with a weighted mean of
$\nu_y(\alpha)$ over all integers $y$ (Lemma~\ref{b:adm-transfer}). This gives
(iv). Third, the weighted mean converges if and only if the ordinary mean does
(Lemma~\ref{b:adm-weights}). This gives (ii) and (iii). Part~(i) follows from
(iv) by partial summation.

\paragraph{Digit cells.}
Recall that words are written in reading order, with the least significant
digit first. Put
\[
 \varepsilon_m=(1-q^{-r})^{\lfloor m/r\rfloor}\qquad(m\ge0).
\]
A word of length $m$ contains $\lfloor m/r\rfloor$ disjoint blocks of
length $r$. Hence $z$ does not occur in at most $\varepsilon_mq^m$ of the
words of length $m$.

\begin{lemma}[Absorption]\label{b:adm-absorb}
If $z$ occurs in a word $w=pzs$, then $\mathcal Sw'w=Vs$ for every word
$w'$, including the empty word. In particular $\mathcal Sw'w=\mathcal Sw$
is a minimal image.
\end{lemma}

\begin{proof}
One has $\mathcal Sw'pz\subseteq\mathcal Sz=V$. The left side is an image,
so it has at least $|V|$ elements. Hence $\mathcal Sw'pz=V$ and
$\mathcal Sw'w=Vs$. This image has at most $|V|$ elements, so it is minimal.
\end{proof}

\begin{lemma}[Digit cells]\label{b:adm-cells}
Let $B,L\ge1$ and $W\ge\max(B,L)$, and put $M=Dq^L$. For $0\le\beta<q^B$ and
$0\le\varrho<M$ put
\[
 C(\beta,\varrho)=\{0\le y<q^W:\lfloor y/q^{W-B}\rfloor=\beta,\
   y\equiv\varrho\!\!\pmod M\}.
\]
If $z$ occurs in $[\beta]_B$ and in $[\varrho\bmod q^L]_L$, then
$\nu_y(\alpha)$ is constant for $y\in C(\beta,\varrho)$. The word $z$ does not
occur in $[\beta]_B$ for at most $\varepsilon_Bq^B$ of the $\beta$, and it
does not occur in $[\varrho\bmod q^L]_L$ for at most $\varepsilon_LM$ of the
$\varrho$.
\end{lemma}

\begin{proof}
Write $\varrho=d+q^Lt$ with $0\le d<q^L$ and $0\le t<D$, and let
$y\in C(\beta,\varrho)$. The word $[y]_W$ ends with $[\beta]_B$, so
$\mathcal S[y]_W=\mathcal S[\beta]_B$ by Lemma~\ref{b:adm-absorb}. The image
$\mathcal S[d]_L$ is minimal by the same lemma. Therefore
\eqref{b:aut-test-data} holds with $e\equiv W-L\pmod{D_0}$ and
$U'=\mathcal S[\beta]_B$. So $\nu_y$ is the law \eqref{b:aut-test} for the word
$[d]_L$ and these $t,e,U'$, which do not depend on $y$. The first count was
noted above. For the second, each $d$ belongs to $D$ values of $\varrho$.
\end{proof}

\paragraph{Transfer to all integers.}
We write $(y_\ell)_{\ell\ge1}$ for either of the sequences
$\lfloor\lambda\ell^c\rfloor$ and $\lfloor\lambda p_\ell^c\rfloor$, and
$A(b)=\#\{\ell\ge1:y_\ell<b\}$ for its counting function, $b\ge0$. Both
sequences are nondecreasing and unbounded. So $y_\ell<b$ is equivalent to
$\ell\le A(b)$.

\begin{lemma}[The two sequences]\label{b:adm-samplings}
Both sequences $(y_\ell)$ have the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For all integers $R\ge1$ and $\varrho$,
$\#\{\ell\le m:y_\ell\equiv\varrho\pmod R\}=m/R+o(m)$ as $m\to\infty$.
\item As $Y\to\infty$ through the integers,
\[
 \sup_{0\le b\le Y}\bigl|A(b)/A(Y)-(b/Y)^\gamma\bigr|\longrightarrow0 .
\]
In particular $A(Y)/A(Y+1)\to1$.
\item Put $g(y)=\ind_{a(y)=\alpha}-\nu_y(\alpha)$. Then
$\sum_{\ell\le m}g(y_\ell)=o(m)$ as $m\to\infty$ and
$\sum_{0\le j<Y}g(j)=o(Y)$ as $Y\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Put $F(t)=\lambda t^c$.

(a) For $0\le\varrho<R$ one has $\lfloor F(n)\rfloor\equiv\varrho\pmod R$ if
and only if $F(n)/R\bmod1$ lies in $[\varrho/R,(\varrho+1)/R)$. We apply the
power case of Corollary~\ref{b:power-phase-cylinders} with $j=0$ to the
intervals $[2^k,2^{k+1})\cap[1,N]$ and sum over $k$. The number of $n\le N$
with $\lfloor F(n)\rfloor\equiv\varrho\pmod R$ is $N/R+o(N)$, and the number
of primes $p\le N$ with $\lfloor F(p)\rfloor\equiv\varrho\pmod R$ is
$\pi(N)/R+o(N/\log N)$. Take $N=m$ and $N=p_m$.

(b) For real $b\ge1$ the inequality $\lfloor F(t)\rfloor<b$ is equivalent to
$F(t)<\lceil b\rceil$, hence to $t<(\lceil b\rceil/\lambda)^\gamma$. This bound
is $(b/\lambda)^\gamma+O(1)$. So $A(b)$ is $(b/\lambda)^\gamma+O(1)$ for the
first sequence and $\pi((b/\lambda)^\gamma)+O(1)$ for the second. For every
fixed $t\in(0,1]$ it follows that $A(tY)/A(Y)\to t^\gamma$. At primes this uses
$\pi(sx)/\pi(x)\to s$ for fixed $s\in(0,1]$, which is a consequence of the
prime number theorem \cite{taoPNT}. Both $A(tY)/A(Y)$ and $t^\gamma$ are
nondecreasing in $t$ and vanish at $t=0$, and $t^\gamma$ is continuous on
$[0,1]$. Hence the convergence is uniform in $0\le t\le1$. The last assertion
is the case of $Y+1$ in place of $Y$ and $b=Y$.

(c) The first assertion is Theorem~\ref{b:aut-comparison} with positions
$\{0\}$, $\varphi_0=\ind_\alpha$, $h=1$, $T=0$, $d=1$ and $I=[1,N]$. For $N=m$
the error is $O(m^{1-\eta})$. At primes, with $N=p_m$, it is
$O(p_m^{1-\eta}/\log p_m)=o(m)$. The second assertion is
Corollary~\ref{b:aut-progressions} for the output $\ind_{a(\cdot)=\alpha}$, the
segment $[0,Y)\cap\Z$ and the least power $q^l\ge Y$.
\end{proof}

Put
\[
 w(j)=(j+1)^\gamma-j^\gamma\qquad(j\ge0).
\]
Since $\gamma<1$, these weights are positive and nonincreasing. Moreover
$w(0)=1$, and $\sum_{0\le j<Y}w(j)=Y^\gamma$ for integers $Y\ge0$.

\begin{lemma}[Transfer]\label{b:adm-transfer}
As $Y\to\infty$ through the integers,
\[
 \frac1{A(Y)}\sum_{\ell\le A(Y)}\nu_{y_\ell}(\alpha)
  -\frac1{Y^\gamma}\sum_{0\le j<Y}w(j)\nu_j(\alpha)\longrightarrow0 .
\]
\end{lemma}

\begin{proof}
We write both means as sums over $0\le y<q^W$ and compare their weights on
the cells $C(\beta,\varrho)$ of Lemma~\ref{b:adm-cells}.

Fix $B,L\ge1$ and put $M=Dq^L$. Let $W$ be the least integer with $q^W\ge Y$,
and take $Y$ so large that $W\ge\max(B,L)$. The two means are the sums of
$\omega_1(y)\nu_y(\alpha)$ and $\omega_2(y)\nu_y(\alpha)$ over $0\le y<q^W$,
where
\[
 \omega_1(y)=\frac{\#\{\ell\le A(Y):y_\ell=y\}}{A(Y)},\qquad
 \omega_2(y)=\begin{cases}Y^{-\gamma}w(y)&(y<Y),\\0&(y\ge Y).\end{cases}
\]
Put $H(b)=(\min(b,Y)/Y)^\gamma$ and
$\Delta_\beta=H((\beta+1)q^{W-B})-H(\beta q^{W-B})$. We claim that, as
$Y\to\infty$ with $B$ and $L$ fixed,
\begin{equation}\label{b:adm-mass}
 \sum_{y\in C(\beta,\varrho)}\omega_i(y)=\frac{\Delta_\beta}M+o(1)
 \qquad(i=1,2)
\end{equation}
uniformly in $\beta$ and $\varrho$. It suffices to show that the sum of
$\omega_i(y)$ over $0\le y<b$ with $y\equiv\varrho\pmod M$ is $H(b)/M+o(1)$
uniformly in $0\le b\le q^W$ and $\varrho$, and to take the difference for
$b=(\beta+1)q^{W-B}$ and $b=\beta q^{W-B}$.

Put $b'=\min(b,Y)$. The indices $\ell\le A(Y)$ with $y_\ell<b$ are those with
$\ell\le A(b')$. By Lemma~\ref{b:adm-samplings}(a) the number of them with
$y_\ell\equiv\varrho\pmod M$ is $A(b')/M+\eta(A(b'))$, where $\eta(m)=o(m)$
uniformly in $\varrho$. Then $\max_{m\le A(Y)}|\eta(m)|=o(A(Y))$, which also
covers small values of $A(b')$. So the sum of $\omega_1$ is
$A(b')/(MA(Y))+o(1)$, and by Lemma~\ref{b:adm-samplings}(b) this is
$H(b)/M+o(1)$, uniformly in $b$ and $\varrho$. For $\omega_2$ let $S_\varrho$ be
the sum of $w(j)$ over $0\le j<b'$ with $j\equiv\varrho\pmod M$. Since $w$ is
nonincreasing,
\[
 S_0\ge S_1\ge\cdots\ge S_{M-1}\ge S_0-w(0)=S_0-1 .
\]
The last inequality compares the term $j=iM$ of $S_0$, $i\ge1$, with the term
$j=iM-1$ of $S_{M-1}$. The mean of the $S_\varrho$ is $b'^\gamma/M$, so each
$S_\varrho$ differs from it by at most $1$. Hence the sum of $\omega_2$ is
$H(b)/M+O(Y^{-\gamma})$. This proves \eqref{b:adm-mass}.

There are $q^BM$ cells. On a cell where $\nu_y(\alpha)$ is constant, the sums
of $\omega_1(y)\nu_y(\alpha)$ and $\omega_2(y)\nu_y(\alpha)$ differ by $o(1)$ by
\eqref{b:adm-mass}. On any other cell each of them lies between $0$ and
$\Delta_\beta/M+o(1)$. Let $\mathcal E_B$ be the set of $0\le\beta<q^B$ such that
$z$ does not occur in $[\beta]_B$. Since $\sum_\beta\Delta_\beta=H(q^W)=1$,
Lemma~\ref{b:adm-cells} shows that the two means differ by at most
\begin{equation}\label{b:adm-two-means}
 \varepsilon_L+\sum_{\beta\in\mathcal E_B}\Delta_\beta+o_{B,L}(1)
 \qquad(Y\to\infty).
\end{equation}
It remains to bound the sum over $\mathcal E_B$. Put $\vartheta=q^{W-B}/Y$.
Then $\vartheta<q^{1-B}$, since $q^{W-1}<Y$. For $\beta\ge1$ we have
$\Delta_\beta=0$ if $\beta\vartheta\ge1$, and otherwise
\[
 \Delta_\beta\le((\beta+1)\vartheta)^\gamma-(\beta\vartheta)^\gamma
   =(\beta\vartheta)^\gamma\bigl((1+1/\beta)^\gamma-1\bigr)\le1/\beta .
\]
Moreover, $\sum_{\beta<k}\Delta_\beta=H(kq^{W-B})\le(kq^{1-B})^\gamma$ for
$1\le k\le q^B$. We take $k=\lceil\sqrt{\varepsilon_B}\,q^B\rceil$ and use
$|\mathcal E_B|\le\varepsilon_Bq^B$ for the terms with $\beta\ge k$. This gives
\[
 \sum_{\beta\in\mathcal E_B}\Delta_\beta
  \le(kq^{1-B})^\gamma+\frac{\varepsilon_Bq^B}k
  \le\bigl(q\sqrt{\varepsilon_B}+q^{1-B}\bigr)^\gamma+\sqrt{\varepsilon_B}.
\]
In \eqref{b:adm-two-means} let first $Y\to\infty$ and then $B,L\to\infty$.
\end{proof}

\begin{lemma}[Weighted means]\label{b:adm-weights}
Let $(f(j))_{j\ge0}$ be a bounded real sequence and let $d\in\R$. Then
\[
 \frac1Y\sum_{0\le j<Y}f(j)\longrightarrow d
 \quad\text{if and only if}\quad
 \frac1{Y^\gamma}\sum_{0\le j<Y}w(j)f(j)\longrightarrow d
 \qquad(Y\to\infty).
\]
\end{lemma}

\begin{proof}
Since the weights have sum $Y^\gamma$, we may subtract $d$ from $f$ and
assume $d=0$. Put
\[
 S(Y)=\sum_{0\le j<Y}f(j),\qquad T(Y)=\sum_{0\le j<Y}w(j)f(j).
\]

Suppose $S(Y)=o(Y)$. Let $\varepsilon>0$ and choose $C$ with
$|S(j)|\le\varepsilon j+C$ for all $j\ge0$. Partial summation gives
\[
 T(Y)=w(Y-1)S(Y)+\sum_{1\le j<Y}(w(j-1)-w(j))S(j).
\]
The coefficients on the right are nonnegative. The same identity for $f=1$,
where $S(j)=j$, shows that replacing each $S(j)$ by $j$ gives $Y^\gamma$. The
coefficients have sum $w(0)=1$. Hence
$|T(Y)|\le\varepsilon Y^\gamma+C$, and $T(Y)=o(Y^\gamma)$.

Conversely suppose $T(Y)=o(Y^\gamma)$, let $\varepsilon>0$ and choose $C$ with
$|T(j)|\le\varepsilon j^\gamma+C$ for all $j\ge0$. Partial summation gives
\[
 S(Y)=\frac{T(Y)}{w(Y-1)}
   -\sum_{1\le j<Y}\Bigl(\frac1{w(j)}-\frac1{w(j-1)}\Bigr)T(j).
\]
The differences on the right are nonnegative and have sum at most
$1/w(Y-1)$. Hence $|S(Y)|\le2(\varepsilon Y^\gamma+C)/w(Y-1)$. Since $w$ is
nonincreasing,
\[
 Yw(Y-1)\ge\sum_{Y\le j<2Y}w(j)=(2^\gamma-1)Y^\gamma .
\]
Therefore $|S(Y)|\le2(\varepsilon Y+CY^{1-\gamma})/(2^\gamma-1)$, and
$S(Y)=o(Y)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:adm-densities}]
Let $g$ be as in Lemma~\ref{b:adm-samplings}(c). It has mean zero along
$(y_\ell)$ and along the integers. By Lemma~\ref{b:adm-weights} also
$Y^{-\gamma}\sum_{0\le j<Y}w(j)g(j)\to0$. Thus Lemma~\ref{b:adm-transfer}
gives, for integers $Y\to\infty$,
\begin{equation}\label{b:adm-weighted}
 \frac{\#\{\ell\le A(Y):a(y_\ell)=\alpha\}}{A(Y)}
  =\frac1{Y^\gamma}\sum_{\substack{0\le j<Y\\a(j)=\alpha}}w(j)+o(1).
\end{equation}

\emph{Part \textup{(iv)}.} Let $Y=\lfloor\lambda N^c\rfloor+1$. For large $N$
one has $\lambda(N+1)^c\ge\lambda N^c+1$. Then
$\lfloor\lambda n^c\rfloor<Y$ holds for an integer $n\ge1$ if and only if
$n\le N$. So $A(Y)=N$ for the sequence $\lfloor\lambda\ell^c\rfloor$ and
$A(Y)=\pi(N)$ for the sequence $\lfloor\lambda p_\ell^c\rfloor$. Moreover
$Y^\gamma=\lambda^{1/c}N(1+o(1))$. By the mean value theorem
$\gamma(m+1)^{\gamma-1}\le w(m)\le\gamma m^{\gamma-1}$ for $m\ge1$, so
\[
 0\le\sum_{m\ge1}\bigl(\gamma m^{\gamma-1}-w(m)\bigr)
  \le\gamma\sum_{m\ge1}\bigl(m^{\gamma-1}-(m+1)^{\gamma-1}\bigr)=\gamma .
\]
The term $j=0$ in \eqref{b:adm-weighted} is at most $1$, and the sum there is
at most $Y^\gamma=O(N)$. Hence the right side of \eqref{b:adm-weighted} is
\[
 \frac1N\cdot\frac1{c\lambda^{1/c}}
  \sum_{\substack{1\le m\le\lambda N^c\\a(m)=\alpha}}m^{1/c-1}+o(1).
\]
Multiplication by $N$ and by $\pi(N)$ gives the two formulas of (iv).

\emph{Parts \textup{(ii)} and \textup{(iii)}.} For $A(Y)\le m<A(Y+1)$ the
proportions of the letter $\alpha$ among $a(y_1),\ldots,a(y_m)$ and among
$a(y_1),\ldots,a(y_{A(Y)})$ differ by at most
$2(m-A(Y))/m\le2(1-A(Y)/A(Y+1))$, which tends to zero. So the density of
$\alpha$ in $a(y_\ell)$ is $d$ if and only if the right side of
\eqref{b:adm-weighted} tends to $d$. By Lemma~\ref{b:adm-weights} this holds if
and only if $d(a(n),\alpha)=d$.
The second description of the density in (iii) is the same limit, since
$\#\{p\le x:a(\lfloor\lambda p^c\rfloor)=\alpha\}/\pi(x)$ is the proportion of
$\alpha$ among the first $\pi(x)$ terms.

\emph{Part \textup{(i)}.} Let $t_\ell=\ell$ or $t_\ell=p_\ell$, and put
$b_\ell=1$ if $a(\lfloor\lambda t_\ell^c\rfloor)=\alpha$ and $b_\ell=0$
otherwise. Let $\Sigma_\alpha$ be the function in (iv). By (iv) with $N=t_m$,
$\sum_{\ell\le m}b_\ell=m\,\Sigma_\alpha(t_m)/t_m+o(m)$. Moreover
$\Sigma_\alpha(N)=O(N)$. For integers $x\to\infty$, partial summation and the
definition of $\Sigma_\alpha$ give
\begin{align*}
 \sum_{\ell\le x}\frac{b_\ell}\ell
 &=\sum_{m\le x}\frac1{m(m+1)}\sum_{\ell\le m}b_\ell+O(1)
  =\sum_{m\le x}\frac{\Sigma_\alpha(t_m)}{m\,t_m}+o(\log x)\\
 &=\frac1{c\lambda^{1/c}}
   \sum_{\substack{1\le j\le\lambda t_x^c\\a(j)=\alpha}}j^{1/c-1}
   \sum_{k(j)\le m\le x}\frac1{m\,t_m}+o(\log x),
\end{align*}
where $k(j)$ is the least $k$ with $\lambda t_k^c\ge j$. We have $t_k=k$ or, by
the prime number theorem, $t_k\sim k\log k$. In both cases
$\sum_{m\ge k}1/(mt_m)\sim1/t_k$ as $k\to\infty$, and
$t_{k(j)}\sim(j/\lambda)^{1/c}$ as $j\to\infty$. Hence the inner sum is
$(1+o(1))(\lambda/j)^{1/c}+O(1/t_x)$, where $o(1)$ refers to $j\to\infty$ and
is uniform in $x$. The terms $O(1/t_x)$ contribute $O(1)$ in total, since
$\sum_{j\le\lambda t_x^c}j^{1/c-1}=O(t_x)$. Therefore
\[
 \sum_{\ell\le x}\frac{b_\ell}\ell
  =\frac1c\sum_{\substack{1\le j\le\lambda t_x^c\\a(j)=\alpha}}\frac1j+o(\log x).
\]
Since $\log(\lambda t_x^c)\sim c\log x$, division by $\log x$ shows that the
logarithmic density of $\alpha$ along $(y_\ell)$ exists and equals
$d_{\log}(a(n),\alpha)$. The latter exists by \cite[Lemma~3.5]{adm2022}.

No statement used here depends on Dirichlet GRH.
Theorem~\ref{b:aut-comparison} rests on Lemma~\ref{b:finite-window} and
Proposition~\ref{b:thm-window-transfer}, whose arithmetic input is
Theorem~\ref{master:A}\textup{(i)}, and
Corollary~\ref{b:power-phase-cylinders} rests on
Lemma~\ref{b:power-phase-single}.
\end{proof}

\subsubsection{Primitive automata and a prime number theorem}

Recall that a primitive presentation is a
most-significant-digit automaton whose initial state is fixed by
zero and whose transition graph is strongly connected.
This includes
the usual coding of a fixed point of a primitive uniform
substitution, with its initial letter fixed as the first letter
of its image.

\begin{lemma}[Progression means of a primitive presentation]
\label{b:aut-primitive-means}
Every bounded output of a primitive presentation has a limiting
mean on every fixed infinite arithmetic progression.
\end{lemma}

\begin{proof}
On the state alphabet put
$\tau(s)=\delta_0(s)\cdots\delta_{q-1}(s)$.
Strong connectivity and the zero loop at the initial state $\iota$
make this $q$-uniform substitution primitive. Since $q\ge2$ and
$\delta_0(\iota)=\iota$, its fixed point $v=\tau^\infty(\iota)$
exists. The word $\tau^k(\iota)$ lists the states reached on the
length-$k$ padded base-$q$ expansions of $0\le n<q^k$;
initial zeros have no effect. Thus an output row $\varphi$ gives
$a(n)=\varphi(v_n)$. Apply Lemma~\ref{c:primitive-means} with
$\pi=\mathrm{id}$, the width-one cylinder $F(x)=\varphi(x_0)$,
and any fixed progression $n\equiv r\pmod R$.
\end{proof}

\subsubsection{Translated polynomial comparisons}
From here on $P$
is a fixed nonconstant integer-valued polynomial with positive leading
coefficient. Put $s=\deg P$ and $B=s!$, so that $BP\in\Z[x]$.

\begin{lemma}[Cell substitution at the local stage]\label{b:z1-cells}
Assume the hypotheses of Theorem~\ref{b:local-window} with
$\mathcal L=\{\alpha_*\}$. Replace the digit characters in
\eqref{b:sp-loc} by cell functions of modulus at most one, one for each
label and height, such that the function at $(\alpha_*,h_*)$ is a centered
entry \eqref{b:aut-centred-entry} of a fixed base-$q_*$ automaton, an
ordinary entry if the exit is nonminimal, or the complex conjugate of one
of these. Then the left side of
\eqref{b:sp-loc} is $O(Q^{-\zeta})$ for some $\zeta>0$, uniformly in these
functions. A factor of modulus at most one depending only on the
data is permitted.
\end{lemma}
\begin{proof}
Use the local part of the proof of
Proposition~\ref{b:thm-window-transfer}, with the present scales.
Every copied nonreference offset has a nonzero cube bit; the last
nonzero draw in \eqref{b:sp-iteration} gives its arc mass
$O(|I|+Q^{-3})$ and hence its $Q$-cell mass $O(Q^{-1})$.
These upper bounds survive
restriction to the good-slope event. Normalize a bounded measure by
a fixed mass bound and place the missing mass off that event.
Lemma~\ref{b:finite-window} then supplies the retained-window hypothesis.
Taking the minimum of the finitely many positive
exponents, and $\xi\le\zeta/(2(J_*+1))$ as in that proof, gives
the stated saving.
\end{proof}

\begin{proposition}[Translation-uniform comparison]\label{b:z1-comparison}
Let $q_a$ be pairwise multiplicatively independent bases,
one fixed automaton $A_a$ in each, and $s=\deg P\ge1$.
For $b_a\in\Z$, $|b_a|\le X^{B_0}$ with $B_0$ fixed, put
$y_a=P(n)+b_a$. On the set where all $y_a\ge0$ the difference
\[
 \prod_a A_a(y_a)-\prod_a V_{A_a}(y_a)
\]
summed against any of $1,\mu,\Lambda,\Liou,\ind_{\rm prime}$
on any interval in $[1,X]$ and any progression is
$O(X^{1-\eta})$ for some fixed $\eta>0$, uniformly in the shifts,
output rows of modulus at most one, and progression. Any polynomial
phase of fixed bounded degree may be inserted. For fixed active digit
weights $w$ in one base and $|b|\le X^{B_0}$, the same bound holds with
$\chi_w(P(n)+b)$, restricted to $P(n)+b\ge0$, in place of the difference.
\end{proposition}

\subsubsection{Reduction to local data}\label{b:comparison-reduction}

Work first on $[X,2X)$, enlarging the fixed shift exponent to
$B_0\ge s$ if necessary. Use the splitting parameter $U=X^b$
in Proposition~\ref{a:weight-transfer}, with $b\le1/400$ chosen below.
In Type I fix
$1\le m_1\le U^2$ and use normalization $Y=X/m_1$.
In Type II let $M,Y>U/2$, $X/4<MY<2X$, and take
$m_1,m_2\in[M,2M)$. Set $g=1,2$ respectively. We prove cancellation
on every interval $J$ of the inner variable from the product
cutoffs, of length $O(Y)$, in the Type II case off
$O(M^2 X^{-\delta})$ pairs. The pairs removed are independent of
$J$. Cut also at the roots of $P(m_i n)+b_a$, retaining
nonnegative inputs. This costs at most $O(1+sgt)$ intervals,
including possible singleton endpoints.

The local models and leading coefficients are
\[
 P_{i,a}(z)=P(m_i(n+Lz))+b_a,\qquad C_i=\lc(P)(m_iL)^s.
\]
For $s\ge2$ use $L=1$ and the positive weighted translation
\eqref{b:sp-trans}; its data and tests are specified in
\S\ref{b:rational-models}. For $s=1$ use the unweighted translation
$n\mapsto n+L(x+dt)$ of \S\ref{b:affine-models}, with each origin
of mass $1/Y$ and normalized error $O(L(Z+dT)/Y)$.
Every window product is extended periodically modulo its full range
$Q_a^{m_a'}$, which contains all original nonnegative inputs.
Thus translated points need not stay in the original positivity set.
The twist is composed with the same translation and differenced
between groups.
There is one position per base, and only the reference label in the
selected base and group $g$ is retained. Test (iv) is therefore empty.

Use the boundary-state expansion of the proof of
Theorem~\ref{b:aut-comparison}, specifically
\eqref{b:aut-centred-insertion}. Telescope first, center only the
selected balanced factor in group $g$, and use ordinary tracked-pair
transitions with terminal difference rows for every other balanced
factor. At a nonminimal selected exit use the ordinary entry and
the terminal difference row. There is one cell function per
label and height. For $R$ bounding the tracked-pair state counts,
the number of terms is at most
$t^2R^{2\sum_a(m_a'+1)}$ times fixed normalization factors; hence its
absolute coefficient mass is bounded independently of $X$, the shifts
and the output rows. For $\chi_w$ there is one base and no expansion is
needed: by \eqref{b:def-window-product} all windows carry digit
characters, with the weights $w$ in group one and $-w$ in group two.
It remains to supply the local data.

\subsubsection{Rational polynomial inputs of degree at least two}\label{b:rational-models}

The preparation of \S\ref{b:sp-pol} applies with one position
$S_a=\{0\}$ per representative base and the additive constant $b_a$
in the model for base $a$. The selected base is the one carrying the
centered output, or the base of $w$; that preparation permits
any selected base.

Use all constants, stopping scales and modulus choices of
\eqref{b:mb-powerparameters}--\eqref{b:mb-commonmodulus}, with
$r=s$ and $B_{\rm rows}=10(s+1)^2(1+2t)$ in place of its row-count
bound, which is unrelated to $B=s!$.
Here $g=1,2$ specifies the multiplier type, $N=Y^\zeta$,
$\mathcal L=\{(g,*)\}$, and $L=1$.
For the height bound put $C_0=\max(s,B_0)$ and use
$L_*=10(s+C_0+3)/(b\zeta)$ as in
Remark~\ref{b:glob-coefficient-uniformity}; decrease the
shift exponent as prescribed there. The table lists the local tests.

\begin{longtable}{@{}p{.17\linewidth}p{.77\linewidth}@{}}
\toprule
Data or test & Verification for $P(m_i(n+z))+b_a$\\\midrule\endhead
Positive data & The surviving points $(n,u)$ have mass
$W(n,u)/(YU)$, with $W$ from \eqref{b:mb-weightcoordinates}.
Here $1\le u\le U$, so $d=b'D_0u>0$. The mass is bounded and
\eqref{b:sp-trans} has error $O(N^{-1})$. All derivative rows, their
stopping scale, and $W$ are independent of $b_a$.\\
Ranges & $Q,Q_a,H_a,h_*,T_*,M_0,d,R_0$ are exactly those of
\S\ref{b:sp-pol}; in particular $Q_a^{H_a}\mid M_0$,
$R_0\le N^{0.76}$, $1\le h_*\le H_*$, and
$Q_a^{m_a'}>X^{s+B_0+2}$ contains every original input.\\
(i) Upper & $C_i=A m_i^s$ is unchanged. For all
$H_a<h\le m_a'$, $|k|\le N^\upsilon$ and
$1\le|l|\le N^\upsilon$, Lemma~\ref{b:mb-upper} gives
\eqref{b:sp-root}. There are no Type-I exclusions; Type-II pairs
have excluded proportion $O(N^{-3\upsilon})$ at each stopping
scale, chosen before the origin and shifts.\\
(ii) Lower form & The additive $b_a$ cancels in the increment.
Equations \eqref{b:mb-originalrows} and \eqref{b:sp-lowform} use
$\Omega_{i,a}(x)=d\,\frac{d}{dx}P(m_i(n+x))$ and the same residual,
of size at most $Q^{-10}$ for real $|t|\le3T$, for every
$|z|\le2N^2$, $z\equiv x\pmod{R_0}$.\\
(iii) Slopes & The slopes and both leading-coefficient tests
\eqref{b:mb-slopeleading}--\eqref{b:mb-slopedifference} are unchanged.
For the near pairs, all $1\le|k|\le Q^{30}$ satisfy
\eqref{b:sp-marg}; for other lower pairs, all
$1\le|k|,|l|\le Q^8$ satisfy \eqref{b:sp-mix}, off original
$(n,u,x)$-mass $O(Q^{-1})$. The prior Type-II pair loss is
$O(N^{-30\omega})$ and independent of $b_a$.\\
(iv) Offsets & The retained set is the singleton $\{(g,*)\}$,
so there is no offset test. Copied offsets are controlled
by the last nonzero draw in the proof of Theorem~\ref{b:local-window}.\\
\bottomrule
\end{longtable}

The integer parts in the row reduction disappear modulo $M_0$
as before, and the additive constants matter only for
the full window range. All constants are uniform in the
shifts and output rows.

\subsubsection{Affine inputs}\label{b:affine-models}

We give the preparation for a fixed rational slope
$\alpha=A_\alpha/B_\alpha>0$ in lowest terms; the integer-polynomial
application has $B_\alpha=1$. The models are
$P_{i,a}(z)=\alpha m_i(n+Lz)+\beta_a$, where the constants
$\beta_a$ may vary subject only to the full input range below.
Let $\Lambda_0>0$ be the minimum separation in the maximum norm of
the prime-proportion vectors of distinct representative bases, capped
at one (one for a single base). Set
\[
 \begin{gathered}
 b=10^{-5},\quad\tau_{\rm I}=10^{-3},\quad\tau_{\rm II}=b/1000,
 \quad N=X^\tau,\quad h_{b,a}=10,\quad L_*=10(B_0+4)/\tau,\\
 0<\epsilon_0\le10^{-6}\Lambda_0,\quad
 H_a=\lceil10\log_{Q_a}N\rceil,\quad
 h_*=\lceil5\log_QN\rceil,\quad T_*=Q^{h_*},\\
 R_0=d=1,\quad M_0=\prod_aQ_a^{H_a},\quad Z=\lfloor N^2\rfloor,
 \quad T=Q^{300}.
 \end{gathered}
\]
The radices and $m'_a$ are those of Theorem~\ref{b:local-window};
thus $N^5\le T_*<QN^5$ and
$N^{10}\le Q_a^{H_a}<QN^{10}$, with $Q_a\ge4$ and
$1\le h_*\le H_*$ eventually. The constant $L_*$ may be increased.
In Type I choose $L\in[X^{1/4},2X^{1/4})$ below; in Type II set
$L=1$. The normalized translation cost $L(Z+T)/Y$ has a fixed
power saving. The data mass is $1/Y$ per retained origin.

Test (ii) is exact, with $\Omega_{i,a}=\alpha m_iL$ and zero
residual on the entire real range. Test (iv) is empty. For the
remaining tests vary $v=L$, $a_0=\alpha m_1$ in Type I and
$v=m_g$, $a_0=\alpha$ in Type II, keeping $m_1$ fixed. The
counting interval has length $W\ge N^{100}$ and in Type I
$a_0\le N^{1/10}$ eventually. Every tested phase has the form
$uv+c'$, where
\[
 u=a_0(l/T_*+\ind_{i=g}k/U'),\qquad U'=Q_a^h.
\]
The full list is as follows.
\begin{longtable}{@{}p{.17\linewidth}p{.53\linewidth}p{.24\linewidth}@{}}
\toprule
Test & Integer index range & Tolerance; count\\\midrule\endhead
(i) & $H_a<h\le m_a'$, $|k|\le Q^{30}$, $1\le|l|\le Q^{30}$
 & $Q^{-100}$; $O(Q^{60})$\\
(iii), near & $i=g$, $a=*$, $|h-h_*|\le8$,
$1\le|k|\le Q^{30}$, $l=0$
 & $Q^{-40}$; $O(Q^{30})$\\
(iii), other & Every other pair with $1\le h\le H_a$,
$1\le|k|,|l|\le Q^8$
 & $Q^{-50}$; $O(Q^{16})$\\
\bottomrule
\end{longtable}
For upper tests the target dominates; for near tests only one term
occurs. Both give $N^{-6}\le|u|\le N^{-4}$.
The same bounds hold for mixed tests with $i\ne g$.
For $i=g$ there is no cancellation: in the same base a far height
has ratio at least $Q^9$ in one direction; in a foreign base,
the argument for \eqref{b:mb-nonzero} would give
$5\Lambda_0\le16\epsilon_0$. If $U'\ge N$, the nonzero integer
numerator then gives $N^{-16}\le|u|\le N^{-1/2}$.
For these nonzero real slopes, counting unit periods gives failure
proportion
\[
 O\bigl(\delta+|u|+(1+1/|u|)/W\bigr):
\]
there are $O(1+|u|W)$ periods and $O(1+\delta/|u|)$ integers
in each allowed subinterval.

For $U'<N$ write $a_0=A_\alpha m/B_\alpha$, with $m=m_1$
in Type I and $m=1$ in Type II. Then
\[
 B_\alpha U'u=A_\alpha m\ind_{i=g}k+
                         A_\alpha m l U'/T_*.
\]
For a mixed test $l\ne0$, its reduced denominator is at least
$T_*/(A_\alpha m|l|U')\ge N^3$; that of $u$ is therefore
also at least $N^3$ and at most $B_\alpha U'T_*\le N^7$.
Complete periods give failure proportion $O(\delta+N^{-3})$,
and incomplete periods cost $O(N^7/W)$.
Taking the tolerances and counts in the table, their union has
proportion $O(Q^{-1})$. Thus a Type-I choice of $L$ exists for
every multiplier, while Type II excludes only $O(M^2Q^{-1})$
pairs. All four tests hold everywhere on the resulting data.

\subsubsection{Closing the comparison}

Apply Lemma~\ref{b:z1-cells} to each expanded term, and
Theorem~\ref{b:local-window} itself to $\chi_w$. There are only
finitely many selected bases, group counts and types. The affine radices
satisfy $Q\gg X^{\tau\epsilon_0}$;
in degree at least two, $Y\ge X^{b/2}$ gives
$Q\gg X^{(b/2)\zeta\epsilon_0}$ at each stopping scale.
Together with the translation errors this gives
$O(Y X^{-\delta})$ per Type I sum and
$O(M^2Y X^{-\delta})$ for the sum of absolute Type II correlations,
using the trivial bound on excluded pairs and decreasing $\delta$
if necessary. The same proof applies when the boxes are interchanged.
Use the weight transfer and dyadic completion from the proof of
Theorem~\ref{b:digital-estimate}, with the difference divided
by two and $E=X^{-\min(\delta/2,1/4)}$.
Proposition~\ref{a:weight-transfer} gives all five weights after
absorbing $\log^6(2X)$. A progression adds a linear twist with
coefficient mass one. For $[1,X]$, discard $n\le\sqrt X$ at cost
$O(\sqrt X\log(2X))$ and use height exponent $2B_0+2$ at the
remaining dyadic scales $X'\ge\sqrt X$. The geometric sum proves
Proposition~\ref{b:z1-comparison}.

\subsubsection{Low and high digits}\label{b:two-ends}
\begin{lemma}[Prime-power roots]\label{b:prime-power-root-count}
Let $p$ be a prime and $v\ge0$. The zeros modulo $p^v$ of an integer
polynomial of degree $j\ge1$ with leading coefficient
$u\ne0$ lie in at most $j$ classes modulo $p^w$, where
$w=\max(0,\lceil(v-v_p(u))/j\rceil)$.
\end{lemma}
\begin{proof}
Let $w>0$. Interpolation at $j+1$ distinct classes would express $u$
as a sum whose terms have valuations at least
$v-j(w-1)>v_p(u)$, a contradiction.
\end{proof}

\begin{lemma}[Low pullback]\label{b:z1-pull}
Fix $q$ and $s=\deg P\ge1$. For every $\varepsilon>0$ there
is $\delta>0$ such that for $E\subset\Z/q^l\Z$ with
$|E|\le C q^{(1-\varepsilon)l}$ and every integer shift $b$,
the density of $P(n)+b\bmod q^l\in E$ in a full period $Bq^l$
is $O_C(q^{-\delta l})$. The number in $[1,X]$ is
$O_C(Xq^{-\delta l}+Bq^l)$.
\end{lemma}
\begin{proof}
Decrease $\varepsilon$ to at most one and set
$h=\lfloor\varepsilon l/8\rfloor$. Use $F=BP\in\Z[x]$,
and let $l$ be large. For $s>1$ Lemma~\ref{b:prime-power-root-count}
for $F'$ shows that inputs with $v_p(F'(n))\ge h$ for some $p\mid q$
have density $O_P(\sum_{p\mid q}p^{-h/(s-1)})$. For $s=1$
none occur eventually. Outside these classes, fix $n\bmod p^h$;
with $u=v_p(F'(n))<h$,
\[
 F(n+p^h z)=F(n)+p^{h+u}(c z+p R(z)),
 \qquad p\nmid c,\quad R\in\Z[z].
\]
The expression in parentheses preserves valuations of differences,
so it permutes every finite residue ring modulo a power of $p$.
The conditional mass of any target modulo $p^{l v_p(q)}$
is at most $p^{2h-l v_p(q)}$. By the Chinese remainder theorem
the conditional mass of any target modulo $q^l$ is at most
$q^{2h-l}$. The event implies $F(n)\bmod q^l\in B(E-b)$, a set
of size at most $|E|$. This gives a bound $Cq^{2h-\varepsilon l}$
in addition to the derivative exceptions. For example
$\delta=\varepsilon\log 2/(16s\log q)$ works.
The residue $P(n)\bmod q^l$ has period $Bq^l$ because
$F(n+Bq^l)\equiv F(n)\bmod Bq^l$.
\end{proof}

\begin{lemma}[High digits]\label{b:z1-high}
Fix $C>0$ and $0\le b\le C X^s$. Pad all nonnegative
$y=P(n)+b$ to length $W$, with $q^W\asymp X^s$ large enough
to contain them. If a collection of high $l$-digit words
occupies total relative length $\sigma$ in $[0,1)$, then
the number of inputs $n\in[1,X]$ meeting it is
\[
 \ll X(\sigma+q^l/X)^{1/s}+q^l .
\]
\end{lemma}
\begin{proof}
Uniformly on this range,
$y/q^W=b/q^W+A_X(n/X)^s+O_P(X^{-1})$ with
$A_X=\lc(P)X^s/q^W$ bounded above and away from zero.
Enlarge every cylinder by $O_P(1/X)$ on both sides.
The pushforward of uniform $t\in[0,1]$ by $b/q^W+A_X t^s$
has a decreasing density on its support starting at $b/q^W$.
Its mass on a set of length $u$ is at most $(u/A_X)^{1/s}$.
The preimage consists of at most $q^l$ intervals, and rounding
to the grid costs at most two points per interval.
\end{proof}

\paragraph{Two ends.}
Write $\rho_l=(1-q^{-r})^{\lfloor l/r\rfloor}$ for the upper bound
on the fraction of $l$-digit words missing $z$, by disjoint trials.
When both low and high $l$-digit words contain $z$ and $W\ge2l$,
the orbit mean $V_A(y)$ is determined by
\[
 y\bmod Dq^l,\qquad W-l\bmod D_0,\qquad
          \text{the image of the high word}.
\]
Indeed the low word gives a minimal $U$ and starting point in it.
The high word forces its own image, even from $U$, since its action
there is injective and the two images have the same size.
The action from the low exit to this final image is given modulo
$K$ by $a_0^{W-l}h^{\lfloor y/q^l\rfloor}$. Orbit averaging
removes the representative choice, and further padding leaves the
output law unchanged. Set the approximation to zero on failure.
By Lemmas~\ref{b:z1-pull} and \ref{b:z1-high} the total number of
exceptions is
\[
 \ll X q^{-\delta l}+X(q^l/X)^{1/s}+Bq^l
\]
for some fixed $\delta>0$, uniformly for shifts $0\le b\le CX^s$.
The approximation is constant on intersections of a
progression modulo $BDq^l$ and a high-cylinder interval in $n$.
There are $O(q^l)$ such intervals by eventual monotonicity of $P$,
including the fixed initial segment.

\subsection{Orbit points, cylinders and prime means}\label{b:orbit-points}

\begin{lemma}[Small representatives]\label{b:integer-conversion}
For every automatic sequence $a$ and every $H\ge1$, every
length-$H$ factor in its orbit closure already occurs at a position
$b\le C_a H$. The same holds for a tuple of sequences
in multiplicatively dependent integer bases.
\end{lemma}
\begin{proof}
Change to a padded most-significant-first presentation if necessary
by keeping transition maps while reversing the input. Group all
dependent bases as $q_i=u^{d_i}$ via their proportional prime
exponent vectors, choose $q=u^{\lcm_i d_i}$, and in each machine
simulate a digit of $q$ by the corresponding fixed-length block
in base $q_i$. Take the product. In its state sequence $s(n)$
the word on $[h q^W,(h+1)q^W)$ is determined by $s(h)$ and $W$,
by feeding every padded suffix of length $W$.
Choose $W\ge0$ minimal with $q^W\ge H$. A factor lies above two
adjacent states $s(h),s(h+1)$ at an offset $0\le r<q^W$.
Each occurring pair has a first occurrence, whose index is at
most some fixed $M$ since there are finitely many pairs. Substituting
that occurrence and the same $r$ gives an identical word at an
index below $(M+1)q^W\le (M+1)qH$. Every finite factor in a
closure occurs in the generating sequence by discreteness.
\end{proof}

\begin{lemma}[One transformation for a long cylinder]\label{b:z1-cylinder}
For an automatic $a$ in a fixed base $q$ and $1\le H\le q^{l/4}$,
there is a single fixed finite automatic output $A^\sharp(y)$
independent of $l,H$ such that, for all but
$O(q^{(1-\epsilon)l})$ residues $r\bmod q^l$, the block
$a(y),\ldots,a(y+H-1)$ for $y\equiv r\bmod q^l$ is a function
of $A^\sharp(y)$ alone, depending on $r,l,H$. Here
$\epsilon>0$ depends only on the automaton.
\end{lemma}
\begin{proof}
Use the low-first machine and let $A^\sharp(y)$ be the vector
of outputs obtained from all starting states. This is automatic
by the finite product construction and high padding preserves
every coordinate. Put $h=\lfloor l/2\rfloor$.
Discard residues with $r\bmod q^h>q^h-H$, costing a proportion
at most $H/q^h$. Discard also residues whose digits from $h$
to $l-1$ do not contain $z$, costing at most $\rho_{l-h}$.
On the rest the words $[r+j]_l$ for $0\le j<H$ have the same
upper segment and no carry into it. That segment contains $z$
and forces a common minimal image. Consequently for each $j$
there exists a state $s_j$ with
$\delta_{[r]_l}(s_j)=\delta_{[r+j]_l}(\iota)$. Reading the same
remaining high word gives $a(y+j)=A^\sharp(y)_{s_j}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:automatic-orbit} and Corollary~\ref{cor:automatic-rate}]
A cylinder function is written as a function of one automaton per base
class on most residue classes (Lemma~\ref{b:z1-cylinder}).
Proposition~\ref{b:z1-comparison} replaces the outputs by orbit means, and
the two-ends approximation turns these into step functions on
progressions, where the M\"obius sums are small.

For constant $P$ the statement is a bound for the sums of $\mu$ and
$\Liou$, so assume
$s\ge1$. Normalize $\|f\|_\infty\le1$. Group dependent bases
by Lemma~\ref{b:integer-conversion}, leaving $t'$ independent classes.
For cylinder observables we can work on the product of the
separate orbit closures, assigning value zero to any forbidden
joint word. For each class choose a shift $0\le b_a\ll X^s$
realizing the required prefix through $\max_{n\le X}P(n)+H$
by that lemma, for $H\le X$. The shifts need not agree.
All constants below are independent of their values.

Take $V\ge2$ and put $l_a=\lfloor\log_{q_a} V\rfloor$;
take $H\le\min_a q_a^{l_a/4}$. For each good tuple
$r_a\bmod q_a^{l_a}$ in Lemma~\ref{b:z1-cylinder}, the cylinder
is a bounded function of the tuple of $A^\sharp_a(P(n)+b_a)$.
Expand this function into point indicators on the product of
their fixed finite output sets, with coefficients bounded by
one. Thus the number of terms per residue tuple is bounded
independently even of $H$. On bad tuples put the value zero.
The exceptional inputs from bad residues are
$O(X V^{-\delta}+V)$ by Lemma~\ref{b:z1-pull}, decreasing
$\delta>0$ over the finite list.

The residue tuples partition the input classes modulo
$B\prod_a q_a^{l_a}$. Apply Proposition~\ref{b:z1-comparison}
to each product of indicators on each of these progressions,
with zero twist, $B_0=s+2$, and $h=\mu$ or $\Liou$.
The total cost is $O(V^{t'} X^{1-\eta_0})$, where $\eta_0>0$
is fixed. For the remaining products of orbit means use the
two-ends approximation for each indicator machine
and the same $l_a$. The error is
\[
 O\left(X V^{-\delta}+X(V/X)^{1/s}+V\right).
\]
No residue factor occurs here, because each $n$
belongs to exactly one input class. Refining modulo
$R=B\prod_a D_a q_a^{l_a}$ (take a common multiple for the
finitely many indicator machines) and cutting into high-cylinder
intervals yields at most $O(V^{2t'})$ progression intervals
of bounded coefficients. The inequality $2l_a\le W_a$ holds
for fixed large $V$ and $X$ sufficiently large, and also
for the power choice below.

For fixed $H$ and fixed sufficiently large $V$ the last sums
are $o_V(X)$ by fixed progressions, uniformly in the intervals
and shifts. Let $X\to\infty$ and then $V\to\infty$. This gives
the result for cylinders. Approximate $f$ by taking its value at
one representative of each allowed length-$H$ word, with error
at most $\osc_f(H)\to0$ by compactness. This proves
Theorem~\ref{thm:automatic-orbit}.

For the corollary use Lemma~\ref{a:grh-progression}.
Take $V=X^\theta$,
$\theta=\min(1/10,\eta_0/(4t'),\gamma/(8t'))$ and
$\kappa=\theta/8$. Then $R\le X^\gamma$ eventually,
$V^{2t'}X^{-\gamma}\le X^{-3\gamma/4}$ and
$H=\lfloor X^\kappa\rfloor$ meets the bound above.
For instance take
$\eta=\min(\delta\theta/2,(1-\theta)/(2s),\eta_0/2,\gamma/2)$
and enlarge the constant on bounded ranges. This gives the first bound of
Corollary~\ref{cor:automatic-rate}.

For the sums over $I\cap\mathcal P$ with the twist $\e(Q(n))$,
restrict every sum above to $\mathcal P$ and insert the twist.
Proposition~\ref{b:z1-comparison} allows both, and the exceptional
inputs are bounded trivially. The intersection of $\mathcal P$ with a
progression interval modulo $R$ is again a progression interval, so
the main terms are bounded by \eqref{eq:main-polynomial-twist},
uniformly in the modulus. For constant $P$ the assertion is
\eqref{eq:main-polynomial-twist} itself. Take $\theta$ and $\eta$ as
above with $\gamma$ replaced by $\epsilon_k\le\gamma$.
\end{proof}

\paragraph{Uniformity of the prime main term.}
Assume $|a|\le1$ for convenience and fix one machine with the
progression means of Theorem~\ref{thm:automatic-prime}.
If the low $l$-digit word in $r\bmod R$, $R=Dq^l$, contains $z$,
then
\[
 V_a(y)=b_{r,R}\qquad(y\equiv r\bmod R,\ y\ge0).
 \tag{P}\label{b:z1-exact}
\]
To see this, take the low minimal image and the frame point after
this low word. Every choice of the final minimal image $U'$ is
forced by a fixed high word whose full image is $U'$.
Use arbitrary total lengths $W\to\infty$ with a prescribed
$W-l\bmod D_0$ and this fixed high word, allowing high zeros.
The quotient rule and orbit transport make $V_a$ constant on
the resulting interval intersected with the given progression.
It has $\gg_{R,U'}q^W$ elements. The mean of $a$ there tends to
$b_{r,R}$ by subtracting two initial progression means.
By Corollary~\ref{b:aut-progressions} with $Q=q^W$ the sum of $a-V_a$ there is
$O(Q^{1-\rho})$ for some $\rho>0$. Hence each possible orbit
expectation equals $b_{r,R}$, including the one realized at any
particular $y$ after padding. This proves \eqref{b:z1-exact}.

We need a local version to compare different shifts representing
the same finite word. For every interval $J\subseteq\N_0$ of
$H$ consecutive integers and every progression $\mathcal P$,
\[
 \left|\sum_{y\in J\cap\mathcal P}(a(y)-V_a(y))\right|
       \ll H^{1-\rho_1}\qquad(\rho_1>0).
 \tag{U}\label{b:z1-local-ap}
\]
Choose $Q=q^W$ minimal with $Q\ge H$, so $Q<qH$.
The interval meets at most two blocks of length $Q$ with fixed high
suffix. On each block, \eqref{b:aut-centred-insertion} represents
$a-V_a$ by boundedly many centered low-window entries with a bounded
terminal row depending on that suffix; at a nonminimal exit use the
terminal difference row. Apply the proof of
Corollary~\ref{b:aut-progressions} on this grid, with zero offset,
cube dimension two and the given progression segment. Its Fourier
bound is uniform in the entering/exiting states and terminal rows,
so the suffix has no effect on the constant. The same coefficient
sum $O(1+\log Q)$ gives \eqref{b:z1-local-ap}, for example with
$\rho_1=\zeta/4$ if $\zeta$ is the window exponent.

\begin{proof}[Proof of Theorem~\ref{thm:automatic-prime} and Corollary~\ref{cor:automatic-prime-rate}]
For a shift $b\ge0$ define $f_l(y)=b_{y\bmod R,R}$ on good
low words and zero on bad ones, where good means containing $z$.
Define
\[
 c_l(b)=\frac1{\varphi(BR)}
   \sum_{u\bmod BR,\ (u,BR)=1} f_l(P(u)+b).
\]
By \eqref{b:z1-exact}, the values for a good word persist under all
longer low truncations. Reduction of units between these moduli
has uniform fibers, by prime-power reduction and the Chinese
remainder theorem. Lemma~\ref{b:z1-pull} bounds the bad fraction
on units by $O(q^{-\delta l})$, since $BR/\varphi(BR)$ is
bounded independently of $l$. Thus
$|c_{l'}(b)-c_l(b)|\ll q^{-\delta l}$ for $l'\ge l$
uniformly in $b$. Denote the limit by $c(b)$.

For $0\le b\ll X^s$ apply Proposition~\ref{b:z1-comparison}
to $a(P(n)+b)-V_a(P(n)+b)$ with $h=\Lambda$, a single position,
no twist and no congruence. By \eqref{b:z1-exact} the remaining
sum agrees with that of $f_l(P(n)+b)$ up to the $\Lambda$-mass
of the bad classes. The prime number theorem for the $BR$
progressions gives, uniformly over these shifts,
\[
 X^{-1}\sum_{n\le X}\Lambda(n)a(P(n)+b)
       = c(b)+O(q^{-\delta l}+X^{-\eta_0})+o_l(1).
\]
The bad classes are bounded by the same progression
estimate and their density among the units. For the corollary,
Lemma~\ref{a:grh-progression} replaces $o_l(1)$ by $O(BR X^{-\gamma})$
if $BR\le X^\gamma$.

It remains to identify a limit depending on $x$ regardless of
the representative. If two shifts $b,b'$ realize the same prefix
of length $H$, consider the residues $u$ in the definition of
$c_l$ for which both low words are good. Evaluate $a(b+j)$
and $a(b'+j)$ for $0\le j<H$, $j\equiv P(u)\bmod R$.
For $H\ge2R$ this sample has at least $H/(2R)$ terms. The
two samples are equal term by term, whereas by \eqref{b:z1-exact}
and \eqref{b:z1-local-ap} their means differ from the corresponding
two $f_l$ values by $O(R H^{-\rho_1})$. Discarding the two
exceptional sets of units gives
\[
 |c(b)-c(b')|\ll q^{-\delta l}+R H^{-\rho_1}.
\]
There is no size restriction on either shift in this inequality.
For $x\in X_a$ take representatives of successively longer
prefixes. The displayed estimate first at fixed $l$ and then
$l\to\infty$ makes their constants Cauchy, uniformly in $x$.
It also bounds their distances from the limit $c_x$ for every
length-$H$ representative. Choose $H=1+\max_{n\le X}P(n)
\asymp X^s$, and take $b\ll X^s$ from Lemma~\ref{b:integer-conversion}.
This proves the asserted uniform limit. For the quantitative
result take $l=\lfloor\min(\gamma/3,s\rho_1/3)\log_q X\rfloor$.
Then $BR\ll X^{\gamma/3}$, and all the errors have a power
saving.

For primitive $a$, Lemma~\ref{b:aut-primitive-means} gives the progression means for
every output row. Fix a length-$H$ output table $f$. Its cylinder sequence is
automatic by simultaneous low-first addition of the fixed
integers $0,\ldots,H-1$ (store the remaining addends as carries,
emit their next low digit after adding the input digit, divide
by $q$ and round down, finish the bounded carries in the output
row). For its progression means, use the state substitution
$\tau$, fixed point $v$ and output row $\varphi$ from that proof.
Lemma~\ref{c:primitive-means} applies with $\pi=\mathrm{id}$ and
$F(x)=f(\varphi(x_0),\ldots,\varphi(x_{H-1}))$, for fixed $H$
and every fixed progression modulus and class. The cylinder factor map
sends $X_a$ into the orbit closure of this cylinder sequence by
continuity and shift equivariance. This proves the two assertions
for fixed cylinders. Continuous observables follow by uniform
approximation using $\sum_{n\le X}\Lambda(n)=O(X)$, with constants
converging uniformly by the same estimate.

Finally remove prime powers at cost $O(\sqrt X\log^2(2X))$.
For the quantitative result subtract $c_x$ times the corresponding
weighted prime count, using Lemma~\ref{a:grh-progression} at $R=1$.
The resulting logarithmically weighted prefix errors are
$O(X^{1-\eta})$ uniformly in $x$ for some $0<\eta<1/2$.
Partial summation with $1/\log t$ gives the stated conclusion
(use $t\le\sqrt X$ trivially and bound the integral above
$\sqrt X$ by $O(X^{1-\eta}/\log^2 X)$).
\end{proof}

\subsection{Strongly multiplicative digit functions}\label{b:z1-scalar}

\begin{theorem}\label{b:z1-one-a}
Let $g$ be a bounded strongly $q$-multiplicative function, for example
$g(n)=\e(\beta s_q(n))$ with $\beta\in\R$, and let $X_g$ be its orbit
closure as in Theorem~\ref{b:aperiodic-orbit}. The conclusion of
Theorem~\ref{thm:automatic-orbit} holds on $X_g$.
For each fixed polynomial in finitely many coordinates and their
complex conjugates, the error is $O(X^{1-\eta})$ with some $\eta>0$
using Dirichlet GRH.
\end{theorem}
\begin{proof}
The value $g(n)$ is the
product of the weights of the digits of $n$. Repeating one digit shows
$|g(d)|\le1$. Constant observables and constant $P$ follow from
the bounds for the sums of $\mu$ and $\Liou$. By linearity consider a
nonconstant monomial
on positions $0\le j<H$ and let $P$ have degree $s\ge1$.
We first work with a shift $m\ge0$ of $g$ itself.

Suppose $|g(d)|<1$ for some digit $d$. Then
$\kappa=q^{-1}\sum_{d<q}|g(d)|<1$, and the mean of $|g|$ over
$0\le r<q^l$ is $\kappa^l$. Hence $|g(r)|\le\kappa^{l/2}$ for all but
$\kappa^{l/2}q^l$ of these $r$. Let $j$ be a position used by the
monomial. Apply Lemma~\ref{b:z1-pull} at shift $m+j$ with
$l=\lfloor(\log_q X)/4\rfloor$. The exceptional inputs have a power
saving. At all others the monomial has modulus at most
$\kappa^{l/2}$, also a power saving.

Now assume all weights are unimodular. Write the monomial as
$\prod_{j<H} g(m+P(n)+j)^{t_j}$ with $t_j\in\Z$, and set
$t=\sum t_j$. Unless $r=(m+P(n))\bmod q^l>q^l-H$, the monomial is
\[
 \left(\prod_{j<H}(g(r+j)/g(r))^{t_j}\right)
                  g(m+P(n))^t .
\]
The exceptions contribute $O(Xq^{-\delta l}+Bq^l)$ by
Lemma~\ref{b:z1-pull} for all large $l$ with $H\le q^{l/2}$.
The coefficient depends only on $n\bmod Bq^l$. If the digit
character $g^t$ is inactive, then $g(d)^t=\e(d\beta)$ and
$(q-1)\beta\in\Z$: the zero defect gives equal successive
ratios, including the final relation with $g(q)=g(1)$.
Thus $g(y)^t=\e(y\beta)$ and one can sum on at most
$B(q-1)q^l$ progressions using the arithmetic input.

In the active case choose $q^W$ minimal above $\max_{n\le X}P(n)$
and write $m=m_0+q^W m_1$ with $0\le m_0<q^W$.
On each interval where $v=\lfloor(P(n)+m_0)/q^W\rfloor$
is fixed (zero or one, on $O_P(1)$ intervals),
\[
 g(m+P(n))^t=g(m_1+v)^t g(P(n)+m_0-vq^W)^t .
\]
The second argument is nonnegative and the shift is
$O_P(X^s)$. Apply the last assertion of
Proposition~\ref{b:z1-comparison} at $B_0=s+2$ to each progression
on these intervals with zero twist. This costs
$O(q^l X^{1-\eta_0})$ for some fixed $\eta_0>0$.
For a power bound take $l=\lfloor\theta\log_q X\rfloor$ with
$\theta=\min(\gamma,\eta_0)/4$ (use $\eta_0=1$ for inactive
characters), invoking Lemma~\ref{a:grh-progression} only for the inactive
case. For the qualitative bound take $l$ fixed followed by
$l\to\infty$.

All estimates are uniform over $m$. For fixed $X$ and interval
the sum is continuous on $X_g$, so its supremum over the closure
equals that over the original orbit. The coordinate polynomials
with conjugates form a self-adjoint algebra containing constants
and separating points. Stone--Weierstrass and $|\mu|,|\Liou|
\le1$ give the assertion for all continuous functions.
\end{proof}

\subsection{Fixed-dilation correlations}\label{b:z1-fixed}
Theorem~\ref{b:aperiodic-orbit} is proved with K\'atai's criterion. It
needs correlations of two fixed prime dilations.
Let $q_a$ be pairwise multiplicatively independent and fix one
automatic output per base. Take one distinguished factor in
the form $C_{A_*}=A_*-V_{A_*}$ of \S\ref{b:automatic-structure};
the other factors may include finite-state outputs $V_A$. Write
\[
 \mathcal B(n)=C_{A_*}(P(n)+b_*)\prod_{a\ne *}A_a(P(n)+b_a),
\]
with value zero if an argument is negative. Alternatively let
$\mathcal B(n)=\chi_w(P(n)+b_*)$ with fixed active digit weights $w$ in one
base. As before $P$ is a fixed integer-valued polynomial of degree
$s\ge1$ with positive leading coefficient, and $B=s!$. The shifts
$b_a\in\Z$ have size at most $X^{B_0}$ with fixed $B_0>0$.

\begin{proposition}\label{b:fixed-dilation-correlation}
There is a fixed $p_0$ such that for fixed primes $p>p'>p_0$
and some $\eta_{p,p'}>0$ one has
\[
 \sup_{I\subseteq[1,X],\,\theta\in\R}
 \left|\sum_{n\in I}\mathcal B(pn)\overline{\mathcal B(p'n)}\e(\theta n)\right|
       \ll_{p,p'} X^{1-\eta_{p,p'}}
\]
uniformly over all allowed shifts and output rows.
\end{proposition}

\begin{proof}
The argument is that of \S\ref{b:comparison-reduction}, with the two
fixed multipliers $p,p'$ in place of a Type II pair. If $P$ has at least
two terms of positive degree, the derivatives of $P(pn)$ and $P(p'n)$ are
linearly independent and the four tests of Theorem~\ref{b:local-window}
hold with two groups. If
$P(n)=An^s+C$, both dilations read multiples of the same model, and
Lemma~\ref{b:two-slopes} is applied with the slopes $p^s$ and $(p')^s$.

Cut $[1,X]$ at all real roots
of the input arguments. This creates at most $O(1+st)$ intervals
where $t$ is the base count. Translate and average as in
\S\ref{b:comparison-reduction} with $m_i\in\{p,p'\}$ and
normalization $Y=X$. The cost divided
by $X$ is $O(L(Z+d_0T)/X)$ for an integer sampling multiplier
$L$ and step $d_0$ chosen below. The data consist of the origin
$n$ with mass $1/X$ and, where used, an independent uniform
integer. The linear phase is a twist of degree at most one.
The boundary-state expansion is the one in \S\ref{b:comparison-reduction},
with the centered entry at the selected height in the factor
with multiplier $p$. All entries in the other group are
ordinary, also for $C_{A_*}$, with a terminal difference row.
For $\chi_w$ all windows carry digit characters.

\paragraph{Two or more positive-degree terms.}
Here $s\ge2$. Use $g=2$, $m_1=p'$, $m_2=p$,
$L=1$ and the following local parameters. Choose a prime
$\ell_0\mid q_*$, put $\lambda=\xi_{*,\ell_0}$, and use
prime-proportion vectors $\xi_{a,\ell}$ from \eqref{b:mb-parameters}.
Set
\[
 \begin{gathered}
 \Lambda_0=\min\bigl(\{1\}\cup\{\|\xi_a-\xi_*\|_\infty:a\ne *\}\bigr),\quad
 \rho=\lambda/(10^4s),\quad\alpha=\lambda\rho/8,\\
 \upsilon=\min\{\alpha/100,\Lambda_0/1000,\rho/(10^5s2^s)\}.
 \end{gathered}
\]
Again $\Lambda_0>0$ by multiplicative independence. Put
\[
 \begin{gathered}\tau=1/(1000(t+1)),\quad N=X^\tau,\\
 h_{b,*}=1/10+\alpha,\quad h_{b,a}=2s\rho\ (a\ne *),
 \qquad L_*=10(B_0+s+3)/\tau .\end{gathered}
\]
Choose $\epsilon_0$ by the tree of \S\ref{b:window-tree} for these two groups, decreased
to at most $\lambda\upsilon/10^4$. Use
\[
 \begin{gathered}
 Q=q_*^{\lfloor\epsilon_0\log_{q_*}N\rfloor},\quad
 Q_a=q_a^{\lfloor\log_{q_a}Q\rfloor},\quad
 H_a=\lceil h_{b,a}\log_{Q_a}N\rceil,\\
 m_a'=\lceil L_*\log_{Q_a}N\rceil,\quad M_a=Q_a^{H_a},\\
 h_*=H_*-\lceil\alpha\log_Q N\rceil,\quad T_*=Q^{h_*},\\
 M_0=\lcm_a M_a,\quad R_0=\ell_0^{\lfloor\rho\log_{\ell_0}N\rfloor},\\
 Z=\lfloor N^2\rfloor,\quad T=Q^{300}.
 \end{gathered}
\]
Thus $Q_a\ge4$ eventually, $1\le h_*\le H_*$,
$R_0\le N^{0.76}$, $M_0\le N^t$ and the full ranges
$Q_a^{m_a'}$ dominate all inputs. Put $D'=M_0/R_0$.
The $\ell_0$-part of $M_*$ is at least $N^{\lambda/10}$,
whereas $M_a\le QN^{2s\rho}$ for $a\ne *$. Hence
$R_0\mid D'$, $\ell_0\nmid M_0/M_*$, $M_a\mid D'$ for $a\ne *$,
and $M_0\mid(D')^2$. Independently average $u_0\in\{1,\ldots,R_0\}$ and
use $d_0=B D'u_0\le B M_0$. The cost is $O(N^{t+3}/X)$.

The models are $P_{i,a}(z)=P(m_i(n+z))+b_a$ with
$C_i=A m_i^s$ and $A=\lc(P)>0$. Retain just $(2,*)$.
For (i) let $U'=Q_a^h$, $h>H_a$, $|k|\le N^\upsilon$,
$1\le|l|\le N^\upsilon$. We need
\[
 \left\|R_0^s A(k m_i^s/U'+l p^s/T_*)\right\|\ge N^{-1/2}.
\]
The argument is $o(1)$ by $U',T_*\ge N^{2s\rho}$
and fixed $p,p'$. Absorb the fixed powers into the integers
$k,l$, now of size at most $N^{2\upsilon}$. For the same base,
$U'/T_*\ge N^\alpha$ precludes cancellation. For a foreign base
zero would force
$(\log_N T_*)\Lambda_0\le4\upsilon$ by the prime-exponent
calculation of \eqref{b:mb-nonzero}, impossible as $\log_N T_*\ge0.099$.
If $U'>2N^{2\upsilon}T_*$ the target dominates; otherwise
the numerator has modulus at least one. Thus the unscaled
rational combination has modulus at least
$(2N^{2\upsilon}T_*^2)^{-1}$, proving the test.

For (ii) put $F_i(z)=BP(m_i(n+z))$. The exact expansion at
$z\equiv x\bmod R_0$ has slope $D'u_0 F_i'(x)$ modulo $M_0$
since $R_0\mid D'$ and $M_0\mid(D')^2$. The residual is zero
for all real arguments, and the congruence holds on all integer
arguments. Test (iv) is empty because the retained set is a
singleton.

For (iii) put $\Delta_*=M_*/T_*$ and
$\Delta_{a,h}=\ind_{a=*}M_*/Q^h$.
Up to the unit $M_0/M_*$ modulo $R_0$, the numerator of every
tested phase is $u_0$ times the integer polynomial
\[
             G(x)=k\Delta_{a,h}F_i'(x)+l\Delta_*F_2'(x).
\]
In the marginal case $a=*,i=2$, $|h-h_*|\le8$,
$1\le |k|\le Q^{30}$, $l=0$. In all other lower tests
$1\le |k|,|l|\le Q^8$. The polynomial has at least one nonzero
coefficient since the distinct positive-degree terms of $P$
make the two dilated derivatives linearly independent, and
for the same dilation the ratio of powers of $Q$ in a far pair
exceeds $Q^8$ in one direction. We bound the valuation of its
highest nonzero coefficient independently of the origin.

Indeed expand first in $n+x$. At a positive degree $j$ of $P$
the corresponding coefficient is
\[
 j B [x^j]P\,
       ( k\Delta_{a,h}m_i^j+l\Delta_*p^j).
\]
Translation does not change the highest nonzero one.
For a marginal or $h\ge h_*$, or for $a\ne *$, its
$\ell_0$-part is at most $O_{P,p,p'}(\Delta_* Q^{38})$
by size. For $a=*$ and $h<h_*$ in a mixed test, factor
$\Delta_*$ and consider $kQ^{h_*-h}m_i^j+l p^j$.
Take $p,p'$ greater than all prime factors of the bases. If
the $\ell_0$-part of this power of $Q$ exceeds $Q^8$, only
the valuation of $l$ remains. Otherwise the power is
$\le Q^{8/\lambda}$. Thus the highest nonzero coefficient has
$\ell_0$-part at most
$O_{P,p,p'}(\Delta_*Q^{40+8/\lambda})\le N^{\rho/5}$.

If $G$ is constant this immediately gives
$v_{\ell_0}(G)<(\rho/2)\log_{\ell_0}N$. Otherwise the
count in Lemma~\ref{b:prime-power-root-count} at level
$\lfloor(\rho/2)\log_{\ell_0} N\rfloor$
excludes a proportion at most $O_s(N^{-\rho/(4s)})$ of $x\in[Z]$
per test, uniformly in the origin. For every remaining $x$
the denominator of $G(x)/R_0$ is at least $N^{\rho/2}/\ell_0$.
Thus the independent uniform $u_0$ gives mass
$O(Q^{-40}+N^{-\rho/2})$ to the violation of the marginal
threshold $Q^{-40}$ or of the mixed threshold $Q^{-50}$.
The sum over $O(Q^{30})$ tests including the exceptional
$x$ is $O(Q^{-1})$. Lemma~\ref{b:z1-cells}, or
Theorem~\ref{b:local-window} for $\chi_w$, proves a power bound in this
case.

\paragraph{A pure power plus a constant.}
Here $P(n)=A n^s+C$ with $A,C\in\Z$ by integer values at
zero and one. Write $c=p^s,d=(p')^s$. We use one model
$U(z)=A(n+Lz)^s$ common to the two dilations.
At each window the two readouts have arguments
\[
        c\,U(z)/Q_a^h+(C+b_a)/Q_a^h,\qquad
        d\,U(z)/Q_a^h+(C+b_a)/Q_a^h.
\]
The reference at the
selected height is the $c$ factor. We verify first the tests
for the model and then give the changes to the proof of
Theorem~\ref{b:local-window} for these readouts.

For $s\ge2$ take the same displayed parameters as in the
preceding case with the tree of \S\ref{b:window-tree} for $g=1$, $L=1$ and $d_0=BD'$,
and a single label per base. Test (i) reduces to
$R_0^s A(k/U'+l/T_*)$, of modulus between $N^{-0.22}$
and $1/2$ by the noncancellation and size estimates above
with multipliers one. Test (ii) holds with slope
$D'(B U)'(x)$ and zero residual. For (iii) the multiplier
in $G$ now reduces to $k\Delta_{a,h}+l\Delta_*$
with the same ranges and the same valuation bound. Average over
$u_0$ as before, replacing $d_0$ and the slope
by $u_0$ times these quantities. The root and
residue counts prove (iii) with mass $O(Q^{-1})$.
There is one retained model and (iv) is empty.

For $s=1$ take the affine Type I grid of \S\ref{b:affine-models}, with
$m_1=1$, $\tau_{\rm I}=1/1000$, all
$h_{b,a}=10$, $h_*=\lceil5\log_Q N\rceil$, and
$0<\epsilon_0\le10^{-6}\Lambda_0$. Take $d_0=R_0=1$,
$M_0=\prod M_a$. The slope and leading coefficient both
equal $A L$ with zero residual, giving (ii).
Choose $L\in[X^{1/4},2X^{1/4})$ by the counting argument there:
the coefficients of $L$ for (i), with $|k|\le Q^{30}$,
$1\le|l|\le Q^{30}$, and the near tests in (iii), with
$1\le|k|\le Q^{30}$, have modulus between $N^{-6}$ and
$N^{-4}$. For the remaining lower tests, with
$1\le|k|,|l|\le Q^8$, they are between $N^{-16}$ and
$N^{-1/2}$ if $U'\ge N$, and otherwise have reduced denominator
in $[N^3,N^7]$. This follows by the same prime-proportion
inequality and integer numerator, with $a_0=A$ there.
Counting intervals or full periods at thresholds
$Q^{-100},Q^{-40},Q^{-50}$ respectively removes $O(Q^{-1})$
of the choices after summing the tests. Test (iv) is empty.
The translation costs $O(X^{1/4}(N^2+T)/X)$.

\paragraph{Changes to local elimination for two readouts.}
Use the tree for the single model, making all its
upper windows affine as in \S\ref{b:window-tree}. All its coefficient choices,
all moduli and the data weight refer to $U$.
The term $C+b_a$ only adds a constant at each argument.
For any discarded label combine the two readouts as a product,
expanding each nonunit entry into two unit entries before
differencing as in Proposition~\ref{b:thm-window-transfer}. Use just one
direction for their product, chosen by Lemma~\ref{b:sp-upperdraw} for the
model slope
$v$. For $e\in\{c,d\}$ the affine part of the readout has slope $ev$,
the perturbation is at most $eQ^{-10}$ in the upper argument
and the paired difference of slopes times steps has distance
at most $2em Q^{-2}$, where $m$ counts the monomials of the
model slope. Lemma~\ref{a:grid-stability} applies to each readout
with tolerance $\max(2em Q_a Q^{-2},Q_a^{-1})$.
In the higher-degree tree the perturbation bound from
\S\ref{b:window-tree} is $sN^{-\gamma_u/2}(3Y_1)^s\le Q^{-20}$ with the
tree parameters ($Y_1\le N^{\gamma_u/(10^5s^2)}$,
$\epsilon_0\le\gamma_u/(10^5s^2 E_1)$);
thus $e$ times it is $\le Q_a^{-10}$ for sufficiently large
$X$. In degree one it vanishes. Upper pairings therefore cost
$O_{c,d}(Q^{-1})$; the twist is killed by the same extra direction.
The laws of the upper draws have not changed. As in the proof of
Theorem~\ref{b:local-window}, the last nonzero
draw gives each copied displacement $r_j$ of
the retained model other than $r_0=0$ mass
$O(|I|+Q^{-3})$ on every arc $I$.

For lower elimination apply Lemma~\ref{b:sp-lowerdraw} to the model slope
$v$ and retained slope $v_0$, using the power relation
at near heights and the mixed tests at the others. The support
bound for $v$ at tolerance $\Delta=Q^{-1-\xi}$ implies
the bound $e\Delta$ for $ev$. Lemma~\ref{a:grid-stability} holds for the
readouts with $\max(eQ_a\Delta,Q_a^{-1})$ since the
residual vanishes. The paired error is $O_{c,d}(Q^{-\xi})$.
The retained model base point has discrepancy $O(Q^{-15})$
as in the local window proof, while each of its two readouts has $O_{c,d}(Q)$
jumps in that variable. Haar replacement thus costs
$O_{c,d}(Q^{-14})$ for the fixed product. Add independent
uniform noise in $[0,\Delta)$ to the model increments,
costing $O_{c,d}(Q\Delta)$, and bound their densities by
$O(Q^\xi)$, by the arc bound of Lemma~\ref{b:sp-lowerdraw}.

After translating the Haar base point to make the first
$c$-offset zero, the other $c$-offsets are $c r_j\bmod1$.
Their $Q$-cell masses are $O_c(Q^{-1})$ since each cell pulls
back to $c$ arcs under multiplication by $c$. The $d$-offsets
need no condition. Lemma~\ref{b:two-slopes} now applies, for automatic
entries and for digit characters, with
cube dimension one plus the number $J_0$ of discarded lower
copies. This number and the counts of offsets are bounded
independently of $p,p'$ because the model was fixed first.
Choose the prime threshold larger than the maximum required
by the lemma for these finitely many counts and selected
machines. After the primes have been fixed, take
$\xi=\min(1/10,\zeta/(2(J_0+1)))$ over the finitely many
positive exponents. The last integral after differencing is
$O_{c,d}(Q^{-\xi}+Q^{J_0\xi-\zeta})$ as in \eqref{b:sp-iteration}.
Taking the finitely many roots and including the translation
errors proves Proposition~\ref{b:fixed-dilation-correlation}.
\end{proof}

\subsection{Orbit points and aperiodic weights}

\begin{proof}[Proof of Theorem~\ref{b:aperiodic-orbit}]
For constant $P$ the statement is the zero mean on all
integers. Fix a nonconstant $P$, and first consider one
length-$H$ cylinder on the automatic tuple. Group dependent
bases and choose a realizing shift $b_a\ll_{P,H} X^s$ per
class as in Lemma~\ref{b:integer-conversion}, for the prefix through
$\max_{n\le X}P(n)+H$.
The cylinder is a finite linear combination of products of
one fixed automatic output per class: expand on the finite
set of length-$H$ words and read the fixed consecutive positions
by the simultaneous addition construction in the proof of
Theorem~\ref{thm:automatic-prime}.

Telescope each product about its orbit means. Every term with
one $C_{A_*}$ and other ordinary automatic outputs is of the
form of Proposition~\ref{b:fixed-dilation-correlation}. Multiply this term by
$\ind_I$ and normalize it by a fixed constant to have modulus
at most one. For a pair $p>p'$ the new interval restriction
in Lemma~\ref{a:katai} is the intersection of
$[1,X/p]$, $I/p$ and $I/p'$, an interval. Thus by
Proposition~\ref{b:fixed-dilation-correlation} at $\theta=0$, the sum of this
term against $u$ is $o(X)$ uniformly in the shifts, interval
and orbit point. This step works for every bounded multiplicative
function.

For the product of orbit means apply the two-ends approximation
from \S\ref{b:two-ends} with fixed $l$ in all bases.
The normalized error has upper limit $O(\|u\|_\infty e^{-\delta l})$
for some fixed $\delta>0$ by the two pullback estimates.
The approximate function is constant on boundedly many
progression intervals with fixed moduli depending on $l$,
independently of the shifts and scale. Each contributes $o_l(X)$
by aperiodicity: the uniform estimate on prefixes follows by
splitting at $\epsilon X$ and taking $\epsilon\downarrow0$,
and intervals by subtraction. Taking $X$ to infinity first,
then $l$ to infinity, proves the cylinder claim. Uniform
approximation proves the continuous result.

For a single strongly $q$-multiplicative function repeat the
monomial reduction of Theorem~\ref{b:z1-one-a}. If any digit
contracts, its unweighted absolute bound already suffices.
In the unimodular case fix the low cutoff $l$ first. Its
carry exceptions cost $O(\|u\|_\infty(Xq^{-\delta l}+Bq^l))$.
The inactive piece is a finite sum on progressions of fixed
modulus and is handled by aperiodicity. The active piece,
after cutting at the single high carry boundary on the
increasing tail, is a bounded constant times an active
digit character at a shift of size $O_P(X^s)$, restricted
to an interval and a fixed progression. In the two-dilation
correlation the two progression conditions intersect in an
empty set or a single progression, since each is a linear
congruence in the inner variable. Its indicator expands in
linear phases with coefficient mass one. Apply
Proposition~\ref{b:fixed-dilation-correlation}, then Lemma~\ref{a:katai}.
All estimates are uniform in the
shift of the word. First let $X$ tend to infinity, then $l$.
Continuity at each fixed $X$ and Stone--Weierstrass finish
the proof on the closed orbit.
\end{proof}

\subsection{Rational affine inputs with one position in each base}
\label{b:affine-extension}

\begin{corollary}[Rational affine inputs]
\label{b:rational-affine}
The two conclusions of Theorem~\ref{thm:integer-words} hold with
$\ell=1$ and $F(x)=\alpha x+\beta$, where $\alpha>0$ is any fixed
rational number and $\beta\in\R$ is fixed. No independence or
coprimality between the distinct bases is required. The proof
does not use Dirichlet GRH.
\end{corollary}
\begin{proof}
Write $\alpha=A/B$ in lowest terms. Combine dependent bases by
Lemma~\ref{b:mb-class}. Every nonzero Fourier array for the prescribed
residues gives active digit weights in some representative base.

Apply \S\ref{b:affine-models}
with $A_\alpha=A$, $B_\alpha=B$, one position per base,
$\beta_a=\beta$, and this representative as the selected base.
Choose the fixed upper-height exponent also larger than $2/\tau+20$,
so the periodic products contain every original nonnegative input.
The table there verifies all upper and lower tests, including their
frequency ranges and their $O(Q^{-1})$ total exceptional mass.
The lower congruence has zero residual with
$\Omega_{i,a}=\alpha m_iL$, and the retained set is a singleton.
The small-modulus case uses the exact rational denominator
$B U'u=A m\ind_{i=g}k+A m lU'/T_*$. Type I chooses $L$ separately for each
multiplier; Type II excludes $O(M^2Q^{-1})$ pairs before
choosing the origin. All constants may depend on the fixed
$A,B,\beta$ and bases.

Theorem~\ref{b:local-window} now gives a fixed positive saving
for every active array, and Lemma~\ref{a:l2-bilinear} and
Proposition~\ref{a:weight-transfer} supply all five weights.
Finite Fourier inversion, with zero mode $N\prod_i m_i^{-1}$
or $\pi(N)\prod_i m_i^{-1}$, proves the two counts.
Removing prime powers and partial summation give the stated
prime error after decreasing the fixed positive exponent.
\end{proof}

With two positions in one affine digit stream, the slopes at the same
height coincide, so the mixed test with coefficients $1,-1$ vanishes.
Their fixed offset divided by $T_*$ also violates \eqref{b:sp-base}.
Remark~\ref{b:thue-morse-affine} shows the resulting bias.

\section{Pisot representations, finite automata, and local laws}
\label{app:pisot}

This appendix proves Theorem~\ref{master:C} and the results of
Section~\ref{sec:pisot} that rest on it.  It treats three kinds of
expansion: greedy expansions in real powers of a Pisot number, ranks in
the ordered language of such expansions, and Ostrowski expansions.  The
arithmetic step is proved once; the reading maps and carry relations are
checked for each kind.  An integer recurrence with a Pisot dominant root
is not by itself a greedy real-base numeration; the rank systems of
Section~\ref{c:ranks} are the ones covered.

\paragraph{Map of the appendix.}
\begin{itemize}
\item Sections~\ref{c:geometry}--\ref{c:terminal} set up the geometry:
the solenoid coordinate and markers, finite changes and the contraction
on a cube (Theorem~\ref{c:cube}), the exact quotient of a finite-state
output (Lemma~\ref{c:frame-quotient}, Theorem~\ref{c:matrix-cube}), and
the terminal information read from one marker.
\item Section~\ref{c:upper-mechanism} removes the upper windows
(Lemma~\ref{c:upper-tree}); it is used for every kind of expansion.
\item Sections~\ref{c:pisot-lower} and~\ref{c:arithmetic} remove the
lower windows, verify the four arithmetic tests at polynomial inputs, and
prove the character bound for positive and preperiod digits
(Theorem~\ref{c:pisot-character}); Section~\ref{c:radix} gives their
residue laws.
\item Sections~\ref{c:ranks} and~\ref{c:ostrowski-geometry} do the same
for ranks (Theorems~\ref{c:rank-character}, \ref{c:rank-resonance}) and
Ostrowski digits (Theorems~\ref{c:ostrowski-character},
\ref{c:ostrowski-resonance}).
\item Section~\ref{c:finite-state} proves the finite-state parts of
Theorem~\ref{master:C} for positive digits, ranks and trace addresses
(Theorem~\ref{c:finite-state-orbit}) and their prime means
(Theorem~\ref{c:finite-state-primes}).
\item Section~\ref{c:quadratic-units} treats complete words of quadratic
units (Theorem~\ref{c:quadratic-character}), and
Section~\ref{c:full-finite-state} the finite-state outputs of complete
preperiod and quadratic words (Theorem~\ref{c:full-automata}).
\item Section~\ref{c:concrete-classes} proves the remaining cases:
Ostrowski automata, morphic words, Zeckendorf prime letters, and the
positive-norm quadratic resonance.
\end{itemize}
The trace-address conversion (Theorem~\ref{c:trace-address}) and the
primitive progression means (Lemma~\ref{c:primitive-means}) are proved
in Section~\ref{main:pisot-automata}.

\paragraph{Conventions.}
We use normalized Haar measure on compact groups.  An integer-valued
polynomial of degree $s$ satisfies $s!P\in\mathbb Z[X]$, by its binomial
expansion.  Polynomial inputs have positive leading coefficient, and the
finitely many negative inputs are treated as in Theorem~\ref{master:C}.
Constants may depend on the polynomial, the expansion, and every fixed
cylinder or output table.  An assertion uniform in a shift is uniform over
all nonnegative integer shifts, with no bound in terms of the sample size.

Two kinds of sampling occur.  A word at distinct polynomial inputs has
coordinates $P(n+j)+b_j$, with fixed distinct $j$ and independent shifts
$b_j$; in degree one it has a single position.  An orbit cylinder reads
$P(n)+b+j$ for consecutive fixed $j$; its proof uses finite carry
information and is not a case of the word theorem.  Quantitative
assertions concern fixed cylinders.  A continuous observable is
approximated only after the cylinder has been fixed.

\subsection{The geometric coordinate and the marker}
\label{c:geometry}

Let $\beta>1$ be a nonintegral Pisot number, of degree $d\ge2$, with minimal
polynomial $f\in\mathbb Z[X]$.  Put
\[
 \mathcal O=\mathbb Z[\beta],\qquad
 N_\beta=|f(0)|,\qquad D=|f(1)|,\qquad
 \rho=\max_{\gamma\ne\beta}|\gamma|<1.
\]
The other embeddings, with one complex coordinate for each conjugate pair,
form the real vector space $E$; a prime denotes these coordinates.  Multiplication
by $\beta$ is $A(x,y)=(\beta x,A_s y)$ on $\mathbb R\times E$.  Its lattice
$\mathcal L=\{(z,z'):z\in\mathcal O\}$ has full rank.  In the basis
$1,\beta,\ldots,\beta^{d-1}$, the quotient
$V=(\mathbb R\times E)/\mathcal L$ is $\mathbb T^d$, and $A$ is an integral
surjective endomorphism with determinant of absolute value $N_\beta$.

A greedy word is read from high to low places.  If the possible remaining
fraction belongs to $[0,c)$, the next digit satisfies $0\le j<\beta c$ and
the new cap is $c'=\min(1,\beta c-j)$.  The starting cap is $1$.  We use
half-open intervals at every cut.  A word is legal when it occurs in this
procedure; a two-sided string is legal when every finite subword is legal.
Let $\operatorname{Fin}(\beta)$ be the set of nonnegative real numbers having
a finite greedy expansion.

\begin{lemma}[Finite caps and a zero separator]\label{c:cap-reset}
The set of reachable caps is finite.  Its minimum $c_{\min}$ is positive,
and a fixed word $0^{g_0}$ takes every cap to $1$.  A legal word of length
$l$ has a completion interval of length between $c_{\min}\beta^{-l}$ and
$\beta^{-l}$.  Arbitrary legal words can therefore be separated by $g_0$
zeros.  Adding a sufficiently small element of $\operatorname{Fin}(\beta)$
to any fixed finite list of finite expansions preserves finiteness.
\end{lemma}
\begin{proof}
Apart from cap $1$, the successive caps are obtained by iterating
$c\mapsto\beta c-\lfloor\beta c\rfloor$, with the appropriate strict
endpoint convention, starting at $1$.  Each lies in $\mathcal O$ with
physical coordinate in $(0,1]$.  At another embedding its successive values
are bounded by $1+\lfloor\beta\rfloor/(1-|\gamma|)$, since digits are
bounded.  Discreteness of $\mathcal L$ leaves finitely many caps.  Choose
$g_0$ with $\beta^{g_0}c_{\min}>1$.  Reading these zeros successively
multiplies the cap by $\beta$ until it reaches $1$, where it remains.
The completion-interval formula follows by undoing the affine branches of
the greedy map.  For the last assertion place the new finite word far enough
below every last nonzero digit of the given list, leaving this zero separator.
\end{proof}

The one external geometric input used here is the weak finiteness theorem
for Pisot numbers: for $z\in\mathbb Z[1/\beta]_{\ge0}$ and $\varepsilon>0$
there is $t\in\operatorname{Fin}(\beta)\cap[0,\varepsilon)$ with
$z+t\in\operatorname{Fin}(\beta)$.  This is the weakly finitary conclusion
of \cite[Corollary~17]{Barge2018}.

\begin{lemma}[Simultaneous finite perturbations]
\label{c:simultaneous-finiteness}
For finitely many $z_i\in\mathbb Z[1/\beta]_{\ge0}$ and every
$\varepsilon>0$, there is $0<t<\varepsilon$ such that $t$ and every
$z_i+t$ have finite greedy expansions.
\end{lemma}
\begin{proof}
Start with $t=0$ and treat the numbers in order.  Apply weak finiteness to
$z_i+t$, choosing the added finite number smaller than
$\varepsilon/(2r+2)$ and smaller than each of the finitely many thresholds
in Lemma~\ref{c:cap-reset} for $t$ and the previously treated numbers.
They remain finite.  After the last step add a sufficiently small positive
power $\beta^{-a}$.  Notice that $\mathbb Z[1/\beta]=\mathcal O[\beta^{-1}]$:
divide $f(\beta)=0$ by $\beta^{d-1}$ to express $\beta$ as an integral
polynomial in $1/\beta$.
\end{proof}

Define the solenoid and its physical ray by
\[
 \mathcal S=\{(p_h)_{h\in\mathbb Z}:p_h\in V,\ Ap_{h+1}=p_h\},
 \qquad p_h(t)=(-\beta^{-h}t,0)\pmod {\mathcal L}.
\]
Its Haar probability projects to Haar probability on each $V$.  For an
integral character row $k$ of $V$, write $\xi(k)$ for the trace-dual element
determined by $\operatorname{Tr}(\xi(k)\beta^i)=k_i$, $0\le i<d$.
The nonsingular trace matrix shows that a fixed integer multiple of every
$\xi(k)$ belongs to $\mathcal O$.  Consequently
\begin{equation}\label{c:trace-dual}
 |k|^{1-d}\ll_\beta |\xi(k)^\sigma|\ll_\beta |k|
 \quad(k\ne0),\qquad
 \xi(kA^j)=\beta^j\xi(k)\quad(j\ge0).
\end{equation}
The lower bounds are the nonzero algebraic norm bound after clearing that
fixed denominator.  Complex pairs in the trace are interpreted as twice
the real part.

\begin{lemma}[Legal coding]\label{c:solenoid-code}
The continuous map from legal two-sided strings to $\mathcal S$ given by
\begin{equation}\label{c:code-formula}
 p_h=(-r_h,y_h)\pmod {\mathcal L},\qquad
 r_h=\sum_{i<h}e_i\beta^{i-h},\qquad
 y_h=\sum_{i\ge h}e_i A_s^{i-h}1'
\end{equation}
is onto.  Haar almost every point has exactly one coding.  In particular
these digits define bounded measurable functions on $\mathcal S$.  For a
finite real input $t\ge0$, its greedy expansion codes $p(t)$.  In a marker
chart, a shift of the physical input changes the coding by the corresponding
translation of the physical remainder; for two cuts $a,b$ the intervening
physical difference is $\beta^b r_b-\beta^a r_a$.
\end{lemma}
\begin{proof}
Both series converge uniformly.  Directly,
$(-r_h,y_h)=A(-r_{h+1},y_{h+1})+e_h(1,1')$, which proves compatibility.
For a real input, adding the lattice vector of its finite high part gives
the stated ray.  Every nonconstant character on $V$ has nonzero physical
frequency $\beta^{-h}\xi(k)$ by \eqref{c:trace-dual}.  Its mean along a
long positive ray interval tends to zero by the geometric integral.
Trigonometric approximation proves density at each level.  Finitely many
conditions on $\mathcal S$ are implied by one condition at their largest
level, so the positive ray is dense in $\mathcal S$.  Compactness of the
legal-string space proves surjectivity.  The uniqueness assertion follows
from the marker and separated-trial proof immediately below: markers above
each fixed cut occur almost surely, and away from their countably many
horizontal cutting hyperplanes they force every finite lower word.  The
remainder identity follows by separating the finite sum between the two
cuts in \eqref{c:code-formula}.  For the exceptional null set a Borel coding
may be selected by choosing the smallest extendible digit successively at
$0,1,-1,2,-2,\ldots$; images of finite prescriptions are compact.
\end{proof}

\begin{lemma}[Affine marker]\label{c:marker}
There are a fixed $J_0\ge1$, nonempty open boxes
$\overline{U_0}\subset U_1\subset V$, and an affine lift of $A^{J_0}$ on
$U_1$ such that $p_{l+J_0}\in U_1$ forces the same lift $(-r_l,y_l)$ for
\emph{every} coding of the point.  Moreover
$\delta<r_l<c_{\min}/2$ for a fixed $\delta>0$.
\end{lemma}
\begin{proof}
Near $p_0(t)$, $0<t<1/2$, the bounded lifts in
\eqref{c:code-formula} have $r_0=t+z$ and $y_0=-z'$ for a fixed finite
list of $z\in\mathcal O$.  Take $t$ below every positive $-z$ in the
list; only $0\le z<1$ can remain.  Lemma~\ref{c:simultaneous-finiteness}
allows $t$ in a still smaller range such that all remaining $t+z<1$ are
finite.  Choose $J_0$ beyond their last nonzero place, and replace $t$ by
$t+\beta^{-J_0}v$ for a sufficiently small $0<v<c_{\min}/4$.
Every possible remainder lies strictly inside the corresponding
$J_0$-digit cylinder and hence has $r_{-J_0}=v$.  Its possible lifts at
$-J_0$ differ by lattice vectors with zero physical coordinate and are
therefore identical.  A ball smaller than one quarter of the shortest
nonzero lattice vector isolates this lift.  Compactness of legal strings
shows that all nearby inputs have their possible lifts in that ball;
otherwise a convergent sequence would contradict the just proved uniqueness.
Shrink to nested boxes and retain strict horizontal margins.  Translating
the indices gives the assertion at every $l$.
\end{proof}

\begin{lemma}[Separated trials]\label{c:separated-trials}
Fix finitely many trigonometric polynomials on $V^m$.  Products of their
translated evaluations at levels separated by a sufficiently large fixed
gap have Haar integral equal to the product of their constant terms.
Let $W\to\infty$, $Q=\beta^W$, and suppose a probability measure has,
at level $R$, nonzero joint Fourier coefficients of size $O(Q^{-5})$
through $Q^\eta$.  The same identity has error $O(Q^{-4})$ for
$L\asymp W$ trials in $0\le R-h\le\eta W/2$, after increasing the
fixed gap.  One may use $0\le R-h\le2W$ when $\eta\ge3$.
Consequently a fixed open event of positive Haar measure occurs at a
positive proportion of those trials except on a set of mass $O(Q^{-c})$.
A fixed closed bad event of sufficiently small Haar measure occupies fewer
than any prescribed positive proportion except on such a set.
\end{lemma}
\begin{proof}
Move every frequency to level $R$.  A nonzero combined row is
$\sum k_h A^{R-h}$.  Applying $\xi$, the term at the smallest occupied
$h$ dominates the rest if the gap $G$ satisfies
\[
 \frac{\beta^{-G}}{1-\beta^{-G}}
   \max_{0<|k|\le B}|\xi(k)|
 <\frac12\min_{0<|k|\le B}|\xi(k)|,
\]
where $B$ bounds the original frequencies.  This proves exact Haar
factorization independently in each coordinate.  For the approximate law,
the expanded rows have norm $O(LQ^{\eta/2})\le Q^\eta$.  Increase $G$
so that the product of the absolute Fourier norms and $e^L$ are at most
$Q$; the total Fourier error is then $O(Q^{-4})$.

For a positive open event choose $0\le g\le1$ supported in it, positive
somewhere.  A trigonometric majorant of $e^{-g}$ can be chosen nonnegative
with integral at most $1-\delta$.  Exponential Markov then bounds the
probability of fewer than $\delta L/2$ hits by
$O(e^{-\delta L/2}+Q^{-3})$.  For a closed event of Haar mass at most
$a$, first enlarge it slightly and majorize $e^{\ind_{\rm bad}}$ by a
nonnegative trigonometric polynomial of integral at most $1+2a+\varepsilon$.
The probability of $\delta L$ bad trials is at most
$O(e^{-(\delta-2a-\varepsilon)L}+Q^{-3})$.  Fej\'er convolution gives
the stated majorants from continuous approximations.  These arguments
also apply to any fixed subcollection of the trial levels.  Applying the
first estimate to $U_0$ and then taking a countable union completes the
almost everywhere uniqueness used in Lemma~\ref{c:solenoid-code}.
\end{proof}

\begin{lemma}[A moving finite reading]\label{c:window-reading}
The word on $[h-W,h)$ can be read from a half-open grid of denominator
$\lceil Q^{10}\rceil$ at $p_{h+W}$.  Outside a union of grid cells of
Haar measure $O(Q^{-c})$, the answer is valid for every compatible coding.
In particular two points within $C\beta^{-10u}$ at level $j+2u$ have the
same digit at $j$, apart from a set of first points of Haar measure
$O_C(\beta^{-cu})$.
\end{lemma}
\begin{proof}
Try markers with $h\le l\le h+W-J_0$.  Failure has mass $O(Q^{-c_0})$
by Lemma~\ref{c:separated-trials}.  At a successful chart, the cuts for
reading down to $h-W$ number $O(\beta^{l-h+W})=O(Q^2)$.  Their
$Q^{-7}$-strips have total Haar measure $O(Q^{-5})$.  A displacement of
size $CQ^{-10}$ at the original level moves the chart and its lift by
$O_C(Q^{-9})$, because $\|A^i\|\ll\beta^i$.  An inner marker away from
those strips therefore keeps the same lower word.  Cells containing such
a point have an unambiguous reading.  All other cells have total measure
$O(Q^{-c_0}+WQ^{-5})$.  Take $h=j+u$, $W=u$ for the final assertion.
\end{proof}

\subsection{Finite changes and the contraction on a cube}
\label{c:finite-changes}

For $x\in\operatorname{Fin}(\beta)$ let $s_\beta(x)$ denote the sum of
\emph{all} digits of its finite expansion.  This temporary notation will
only be used on finite expansions.

\begin{lemma}[The exact carry ideal]\label{c:carry-ideal}
The integers
\[
 [s_\beta(y+\Delta)-s_\beta(y)]
       -[s_\beta(x+\Delta)-s_\beta(x)],
 \qquad \Delta>0,\quad x,x+\Delta,y,y+\Delta\in\operatorname{Fin}(\beta),
\]
generate the ideal $D\mathbb Z$.  A fixed finite list suffices.  For any
fixed $b\ge2$ and any $\eta>0$, the same ideal is generated by a finite
list of differences
\begin{equation}\label{c:colour-difference}
 m=\sum_{i=0}^b(-1)^i\binom bi R(y_0+iu),\qquad 0<b|u|<\eta,
\end{equation}
where $R$ is a locally constant digit increment for one of those
displacements, all displayed points lie in its open domain, and
$y_0,u\in\mathbb Z[1/\beta]$.
\end{lemma}
\begin{proof}
Evaluation $\beta\mapsto1$ maps $\mathbb Z[1/\beta]$ onto
$\mathbb Z/D\mathbb Z$.  Every finite expansion evaluates to its digit
sum, so the generated ideal $I$ is contained in $D\mathbb Z$.  Modulo $I$,
the increment of a fixed displacement is independent of its finite pair.
Lemma~\ref{c:simultaneous-finiteness}, applied to
$0,\Delta_1,\Delta_1+\Delta_2$, makes these increments additive.  Extend
by subtraction to the whole additive group.  Every $\beta^j$ maps to $1$,
so $f(\beta)=0$ implies $f(1)\in I$.  This proves equality and allows a
finite list by successive gcd reduction.

For each selected $\Delta$, take a connected interval containing the
starting values of its pairs, with room on both sides.  A certificate at
$y$ consists of finite $t,t+\Delta$, a lower cut $a$, and
$y=t+v$, $0<v<\beta^a$, with both finite supports above $a+g_0$.
The lower tails then coincide, and set
$R(y)=s_\beta(t+\Delta)-s_\beta(t)$.  This is constant on an open
interval.  Certificates give the same answer on overlaps, because moving
the lower cut adds identical digits.  Their union is dense: first choose
a point of the dense ring $\mathbb Z[1/\beta]$ in any proposed interval,
apply simultaneous finiteness to it and its translate, and then add the
small common tail.  Every selected original pair color occurs.

Let $I'$ be the ideal generated by \eqref{c:colour-difference}.  It is
contained in $I$.  Two colored neighborhoods less than $\eta$ apart can
be connected by a long equally spaced progression whose first $b$ points
are in the first neighborhood and whose last is in the second, with all
points colored.  Indeed choose its two endpoints in a small rectangle;
each intermediate coordinate is an open affine map, so its inverse image
of the dense color domain is open dense.  Their finite intersection is
nonempty.  The order-$b$ difference relation, whose last coefficient is
$\pm1$, propagates equality of the first $b$ colors modulo $I'$ to the
last one.  Chaining these short links shows that all original differences
belong to $I'$.  Dense ring choices can be made inside the same open
conditions.  Thus $I'=D\mathbb Z$, again with a finite generating list.
\end{proof}

Here is the form of the cube estimate needed by the local arithmetic
argument.  It assumes only \emph{individual} laws for the
offsets.  Such offsets are generally dependent after differencing.

\begin{theorem}[Interior digit cube]\label{c:cube}
Fix $r,J\ge1$ and $0<\eta_*\le1/100$.  Put
$R_*=K+\lfloor W/2\rfloor$, $Q=\beta^W$, and
$Z(x)=\sum_{K\le i<K+W}e_i(x)$.  A positive measure of bounded mass
carries offsets $c_0=0,c_1,\ldots,c_{r-1}\in\mathcal S$.  For each
$j>0$, suppose the marginal at $R_*$ is dominated on all Borel sets by
a fixed multiple of a probability whose nonzero Fourier coefficients
through $Q^{\eta_*}$ are $O(Q^{-5})$, plus $O(Q^{-1})$.  Mixtures are
allowed.  Conditional on the offsets take independent directions
$y_1,\ldots,y_J$ with the same Fourier bound at $R_*$ directly.
There is no condition on their higher lifts.  If
$F(x)=\prod_{j<r}\mathrm e(\theta_j Z(x+c_j))$, then
\begin{equation}\label{c:cube-bound}
 \mathbb E\left|\int_{\mathcal S}
   \prod_{\omega\in\{0,1\}^J}
       \mathcal C^{|\omega|}F(x+\omega\cdot y)\,dx\right|
       \ll Q^{-c\|D\theta_0\|^2}.
\end{equation}
Here $\mathcal C$ is conjugation.  The exponent and constant depend only
on the fixed data, uniformly in $K$ and in all frequencies.
\end{theorem}
\begin{proof}
Square the absolute integral and write its second Haar base as
$x+y_{J+1}$.  Thus the dimension is $b=J+1$ and there are two independent
Haar variables.  We construct commuting changes of the Haar base while
keeping \emph{all directions fixed}.

For a selected finite displacement $\Delta$ in Lemma~\ref{c:carry-ideal},
the translation $p(\beta^k\Delta)$ changes digits only near $k$ with
probability tending to one as the allowed width increases.  Here are the
two tails of this assertion.  For large positive $h$, $p_h(\Delta)$ has
norm $O_\Delta(\beta^{-h})$.  For sufficiently negative $h$ it also has
the representative $(0,(\beta^{-h}\Delta)')$, of norm
$O_\Delta(\rho^{-h})$.  Apply Lemma~\ref{c:window-reading} to digit
$j$ with $u=\lfloor c|j|\rfloor$,
$0<c<\min(1/30,\log_\beta(1/\rho)/30)$, and sum the exponentially
decreasing exceptional probabilities.  The strings agree outside
$[-U/2,U/2]$ except on mass tending to zero.  Their finite physical
difference is $\Delta$: at a cut above all changes, the difference between
the two physical formulas is a lattice vector with all stable coordinates
zero and must vanish.  This uses $d\ge2$.

There is an open box forcing $g_0$ consecutive zeros.  In a marker chart,
choose a whole greedy cylinder inside an open horizontal interval, append
$g_0$ zeros, and choose a strict interior subinterval.  Its preimage contains
an open box.  Separated trials give a common zero run in each outer band
$[U/2,U]$ and $[-U,-U/2]$ with probability tending to one.  Between these
runs the forward replacement is unique and injective by greedy uniqueness,
and is valid for every legal exterior.  Choose $U$ so that failure for
every displacement is below $1/(1000r)$.  By local constancy and regularity,
cover a compact subset of each successful event by finitely many open boxes
with closures inside it, at one common level $B$, leaving failure below
$1/(500r)$ and a common positive margin $\sigma$.

We next force the reference vertices without assuming uniqueness at any
individual finite ray.  Choose $M$ exceeding all selected interval endpoints
and their translates.  In a marker chart at a sufficiently high level $L$,
put an entire closed cylinder for $[H_0,L)$ inside a horizontal interval,
where $M<c_{\min}\beta^{H_0}$ and the first $g_0$ places below $H_0$
are zero.  At its left endpoint choose a solenoid lift $x_*$.  For
$0<t<M$, the point $x_*+p(t)$ has the same upper context and then the
greedy digits of $t$.  Choose $\eta$ in Lemma~\ref{c:carry-ideal} so
small that $|t|<\eta$ implies $\|p_B(t)\|<\sigma/4$.  For each of its
finitely many progressions, prescribe the variables near
$x_*+p(y_0),p(u),\ldots,p(u)$.  The vertex of weight $i$ is then near
$x_*+p(y_0+iu)$.  The certificates for its color provide strict interior
lower and upper guards for both the original and changed words.  Enlarging
the fixed width to $U'$ and the observation level to $B'$ makes all these
conditions open product boxes.  Each box has positive Haar volume, and
every vertex stays within $\sigma/2$ of the reference vertex at level $B$.

Take $\asymp W$ centers in
$[R_*-\eta_*W/2,R_*-\eta_*W/4]$, separated by more than $2U'+2$ and
by the trial gaps of Lemma~\ref{c:separated-trials}.  For an external
offset $c_j$, goodness means that the reference point plus $c_j$ belongs
to the successful external boxes.  Its closed failure set has Haar mass
at most $1/(500r)$.  The marginal domination and the bad-trial estimate
show, outside total data mass $O(Q^{-c_1})$, that at least half the centers
are good for every external offset.  Conditional on such data, the
independent directions and the Haar variables meet the reference product
boxes at a positive proportion of those centers, except on mass
$O(Q^{-c_2})$.  Only the individual offset laws have been used.

At a center define the forward domain by these finite reference prescriptions
and by a common admissible external word at every vertex of each external
offset.  Translation of the base by $p(\beta^k\Delta)$ maps it bijectively
onto the changed domain.  The domains are disjoint already at the first
reference vertex, since $\Delta>0$.  Interchange them and fix the complement.
This is a Haar-preserving involution.  Different centers have disjoint
windows, so their changes commute and preserve applicability.  Discard the
null sets of ambiguous codings for the finitely many sums of these
translations.  Every external digit increment is then the same at all its
vertices and cancels.  The reference alternating increment is exactly
$m\theta_0$ from \eqref{c:colour-difference}.  Averaging over all subsets
of the involutions bounds the absolute integral by the integral of
\[
 |\cos(\pi m\theta_0)|^{V_0}
       \le \exp(-2\|m\theta_0\|^2V_0),
\]
where $V_0\gg W$ outside mass $O(Q^{-c_3})$.  The finite list of $m$
generates $D\mathbb Z$, so a fixed integer combination gives $D$ and
$\max_m\|m\theta_0\|\gg\|D\theta_0\|$.  Choose the strongest of the
finitely many estimates and take the square root.  Bounded total data mass
is absorbed by Cauchy--Schwarz.  This proves \eqref{c:cube-bound}.
\end{proof}

\subsection{Finite-state outputs and their exact quotient}
\label{c:frames}

We allow a finite automaton in either reading direction and any bounded
complex output.  It can be represented low first with output invariant
under further high zeros.  To verify this, reverse each regular output
language by reversing arrows, exchanging initial and final states, and
using the subset construction.  In the resulting high-first presentation
add an initial state ignoring leading zeros.  A low-first machine stores
the transformation $L$ of that state set and updates $L\leftarrow L\circ
\delta_j$; evaluation at the added initial state gives its output.  Fixed
products of machines are treated by the product state set.

The type of a low-first word is the subset of caps from which its reversal
can be read.  Initially the type is the full cap set, denoted $a_0$.  The
next type is the inverse image under the partial digit transition.  Every
reachable nonempty type contains $1$: admissibility is an upper interval
in the cap and the cap transition is increasing.  Every such type returns
to $a_0$ after $g_0$ zeros, so this finite type graph is strongly connected.

For each type $a$ let $S_a$ be the states attainable there from arbitrary
initial states of the output machine.  Let $\mathcal U$ be the images of
minimum cardinality among all legal continuations $S_aw$.  All legal maps
between these minimal images are bijections.  Connecting a minimum-rank
path back to $a_0$, appending $g_0$ zeros and taking a power gives a return
word $z$ acting identically on $V_0=S_{a_0}z$.  The word $0^{g_0}z$
resets every reachable image to $V_0$.  For each type choose a path $c_a$
back to $a_0$, empty at $a_0$, and put
\[
 f_U=(\delta_{c_az}|_U)^{-1}:V_0\longrightarrow U,\qquad
 g(U,w)=f_{Uw}^{-1}\delta_w f_U.
\]
Then $f_{V_0}=1$, $g(U,c_az)=1$, and
$g(U,wv)=g(Uw,v)g(U,w)$.  These permutations generate a finite group $G$.
Every element of $G$ is realized by a loop at $V_0$: if $V_0y=U$, the
loops $ywc_bz$ and $yc_az$ realize the required quotient, and loop products
form a group because they form a finite monoid of permutations.

Call a word padded if its highest $g_0$ digits are zero.  Write
$\operatorname{val}_\beta(w)=\sum_iw_i\beta^i$ in increasing index order.
For equal-length padded words define
\[
 R_U(w^+,w^-)=g(U,w^+)g(U,w^-)^{-1}.
\]
Let $K\lhd G$ be the normal closure of the differences between two such
$R_U$ having the same length and the same physical increment.  A finite
list witnesses the subgroup because $G$ is finite.

\begin{lemma}[The quotient formula]\label{c:frame-quotient}
There exist $A_0\in G/K$ and an additive homomorphism, written
multiplicatively in its target,
$\Xi:\mathbb Z[\beta,\beta^{-1}]\longrightarrow G/K$ such that
\begin{equation}\label{c:quotient-formula}
 g(U,w)\pmod K=A_0^{|w|}\Xi(\operatorname{val}_\beta(w))
\end{equation}
for every padded word and every minimal input image of type $a_0$.
If $D_0=\operatorname{ord}(\Xi(1))$, the restriction of $\Xi$ to
$\mathcal O$ factors through $\mathcal O/D_0\mathcal O$.
\end{lemma}
\begin{proof}
Work modulo $K$.  Compare $wz$ and $zw$.  The quotient of their actions
at $U$ is $g(U,w)g(V_0,w)^{-1}$, whereas at $V_0$ it is the identity.
Thus the action of a padded word is independent of $U$.  Using the words
$0^{g_0}$ and $0^{g_0+1}$ and canceling the final zeros proves this also
for a single zero; denote its action by $A_0$.

For an isolated one at index $i$ in a padded word of length $l$, put
$h_i=A_0^{-l}g(V_0,[i])$.  High zero padding does not change $h_i$, and
a low zero gives $h_{i+1}=A_0^{-1}h_iA_0$.  This periodic sequence extends
to all integer indices.  Adding one unit at a digit, when both words are
legal and padded, changes the normalized action by left multiplication by
$h_i$, by comparison with the isolated-one change in the zero word.
Decreasing digits preserves legality.  Two isolated ones sufficiently far
apart can be inserted in either order; hence their $h_i$ commute.  Periodicity
then proves commutation for every pair of indices.  The normalized action
is therefore $\prod_i h_i^{w_i}$.

Use the same product for the finite expansion of any element of
$\operatorname{Fin}(\beta)$, allowing negative indices.  Equal finite
increments have equal quotients of these products: shift all indices up
by a sufficiently large multiple of $\operatorname{ord}(A_0)$ and pad
to a common length, where the defining relations of $K$ apply.  Simultaneous
finiteness makes this increment well defined on every nonnegative element
of $\mathbb Z[\beta,\beta^{-1}]$.  Applying it to
$0,\Delta_1,\Delta_1+\Delta_2$ proves additivity, and subtraction extends
the map to the group.  It satisfies $\Xi(\beta^i)=h_i$.  Every $h_i$
has order $D_0$, which proves the final factorization.  No inverse of
$\beta$ modulo $D_0$ has been used.
\end{proof}

A \emph{triple} $(a,U,u)$ consists of a type $a$, a set $U$ of states and
a state $u\in U$; a word moves it to the next type and the images of $U$
and $u$.  In an \emph{input} triple, $U$ contains the image of all states
under a legal low-first word of type $a$; in an \emph{exit} triple, $a$ is
nonempty.  For an input triple and an exit triple $(a',U',u')$, the
\emph{transition entry} of a word $w$ is $\ind_{a=a',\,U=U',\,u=u'}$,
where $(a,U,u)$ is the triple reached from the input triple by $w$.  If
$U'$ is minimal, the \emph{centered} entry is
\[
 \ind_{a=a',\,U=U'}\left(\ind_{u=u'}-
       |K|^{-1}\sum_{k\in K}\ind_{f_{U'}kf_{U'}^{-1}u=u'}\right);
\]
otherwise the centered entry is the transition entry.

\begin{lemma}[Orbit projection]\label{c:frame-projection}
Every centered entry has modulus at most one.  At a minimal image $U$,
averaging a state over the permutations $f_UKf_U^{-1}$ commutes with every
legal continuation.  Consequently, for a fixed input triple and every
later cut, the sum of the centered entries over the exit states $u'$ of a
minimal exit image $U'$ equals the difference between the point mass at
the reached state and its $K$-orbit average.  After the reset word
$0^{g_0}z$ the orbit average depends only on the image and on the class
modulo $K$ of the later word; in particular it is unchanged by further
high zero padding.
\end{lemma}
\begin{proof}
The bound is clear, since both terms lie in $[0,1]$.  For a continuation
$w$, the equality $\delta_w f_U=f_{Uw}g(U,w)$ and normality of $K$ identify
the two uniform orbits.  This proves the commutation and the sum formula.
After $0^{g_0}z$ the image is $V_0$, and the action of a later word on the
$K$-orbits is its class modulo $K$.  Padding until the zero map reaches its
cycles on the finite state set leaves no further rank drop; the original
output is invariant under zero padding, and the commutation gives the same
invariance for its orbit average.
\end{proof}

\begin{lemma}[Finite contact certificates]\label{c:contact-edges}
There is a finite set $\mathcal D$ of nonnegative elements of
$\mathbb Z[\beta,\beta^{-1}]$ with the following property. For every
$\eta>0$ there are at most $|\operatorname{Sym}(V_0)|$ certificates $e$,
each consisting of four words $Y_e(a,\tau)$, $a,\tau\in\{0,1\}$, of one
length $m_e$, legal from every reachable cap, such that
\[
 \operatorname{val}_\beta Y_e(a,\tau)=\operatorname{val}_\beta Y_e(0,0)
                 +aA_e+\tau\beta^{m_e}\delta_e
\]
with $0<\delta_e\in\mathcal D$, $A_e\in\mathbb Z[\beta]$ and
$0<A_e<\eta\beta^{m_e}$, and such that the elements
\begin{equation}\label{c:contact-generators}
 R_{V_0}(Y_e(1,1),Y_e(1,0))\,R_{V_0}(Y_e(0,1),Y_e(0,0))^{-1}
\end{equation}
generate a group containing $K$. Here
$R_U(w^+,w^-)=g(U,w^+)g(U,w^-)^{-1}$, as above.
\end{lemma}
\begin{proof}
\emph{Contact edges.} Fix one of the finitely many length--increment
pairs $(l,\Delta)$ whose differences generate $K$, and use the interval
$(0,\beta^{l-g_0})\cap(-\Delta,\beta^{l-g_0}-\Delta)$.
A certificate for $y,y+\Delta$ consists of their two words on $[n,l)$,
$n<0$, followed below by a common reset $0^{g_0}z$, with the two remainders
strictly inside the lower cylinder.  The words are padded and have physical
difference $\Delta$, so the two remainders below $n$ are equal.  Their left
frame quotient $R(y)\in G$ is the color of $y$.  Two certificates agree:
truncate below both resets, start any minimal image,
and cancel the common action up to either reset.  This gives a locally
constant coloring of an open dense subinterval.  Density follows by
simultaneous finite perturbation, insertion of a common reset far below,
and then a small positive common tail.  Every comparison value occurs:
to realize a comparison at an image $U$, insert below it a common path
from $V_0$ to $U$ preceded by the reset; the common path cancels in the
left quotient.

Join two colors when their closures meet inside the interval.  The finitely
many relative color closures cover the interval.  A disconnected
contact graph would partition it into two disjoint nonempty closed sets,
which is impossible.  Following paths expresses every difference of two
colors as products of consecutive left quotients.  Hence, if
$R_e^0,R_e^1$ are the two colors of an edge $e$ and $y_e$ is a common
point of their closures, the finitely many elements
$\sigma R_e^1(R_e^0)^{-1}\sigma^{-1}$, $\sigma\in G$, include every
defining normal generator of $K$ in the group they generate.  These
\emph{contact edges}, with data $(l_e,\Delta_e,y_e,R_e^0,R_e^1,\sigma)$,
are also used directly in the proofs of Theorem~\ref{c:matrix-cube} and
Lemma~\ref{d:pisot-trial}.

\emph{Certificates.} Fix an edge $e$, an element $\sigma\in G$ and a
padded loop $w_\sigma$ at $V_0$ realizing it. Exchanging the two colors
replaces $\sigma R_e^1(R_e^0)^{-1}\sigma^{-1}$ by its inverse, and
exchanging $y$ with $y+\Delta$ replaces it by a conjugate of its inverse
by an element of $G$; neither changes the group generated by all these
elements. Pairs with $\Delta=0$ have trivial colors and are omitted.
We may thus take $\Delta>0$ and choose, by the density
argument and Lemma~\ref{c:simultaneous-finiteness}, points
$y^0<y^1$ in the two color domains, with $y^1-y^0$ as small as we like,
such that $y^a$ and $y^a+\Delta$ have finite greedy expansions whose
words are certificates of their colors. Let $n$ be below all their
digits, and let $Y_e(a,\tau)$ be the word of $y^a+\tau\Delta$ on $[n,l)$,
followed by $zw_\sigma$. The four words have the common length
$m_e=l-n+|z|+|w_\sigma|$ and are padded, so they are legal from every
reachable cap. Their values are
$\beta^{-n}(y^a+\tau\Delta)+\beta^{l-n}\operatorname{val}_\beta(zw_\sigma)$,
so $A_e=\beta^{-n}(y^1-y^0)$ lies in $\mathbb Z[\beta]$ and
$\delta_e=\beta^{-l-|z|-|w_\sigma|}\Delta$ depends only on the edge and
$\sigma$; the finite set $\mathcal D$ consists of these values, and
$A_e<\eta\beta^{m_e}$ once $y^1-y^0<\eta\beta^{l+|z|+|w_\sigma|}$.
The padded words end with a zero run, so $z$ enters $V_0$ with trivial
frame action, and $w_\sigma$ then acts by $\sigma$. Hence the element
\eqref{c:contact-generators} is $\sigma R_e^1(R_e^0)^{-1}\sigma^{-1}$.
These elements generate a group containing $K$, and at most
$|G|\le|\operatorname{Sym}(V_0)|$ of them suffice. Keep one certificate
for each of these and index the certificates again by $e$.
\end{proof}

\begin{theorem}[Centered finite-state cube]\label{c:matrix-cube}
Use the laws and scales of Theorem~\ref{c:cube}.  At each offset let $E_j$
be a transition entry or a centered entry on the word $[K,K+W)$, for a
fixed input triple and a fixed exit triple, and let $E_0$ be centered.
For $F(x)=\prod_jE_j(x+c_j)$,
\[
 \mathbb E\left|\int_{\mathcal S}
       \prod_{\omega\in\{0,1\}^J}
          \mathcal C^{|\omega|}F(x+\omega\cdot y)\,dx\right|
          \ll Q^{-c}.
\]
The machines are fixed. The bound is uniform over the laws, the lifts,
$K$, and all such choices of entries.  Since there are finitely many
triples, it also holds when the entries depend on the data.
\end{theorem}
\begin{proof}
Square the modulus and introduce the second Haar base, so $b=J+1$
and every vertex is Haar conditional on offsets and directions.
An open box forces a fixed legal word: in a marker chart choose a
whole greedy cylinder inside a horizontal segment, append a zero
separator and that word, then take an interior box. Separated trials
therefore force the resets $0^{g_0}z$ in the first fifth at every
factor and vertex, outside integrated mass $O(Q^{-c_1})$. Paths
are then minimal; prescribed nonminimal exits give zero, as does
a centered reference entry on which $K$ acts trivially.

\emph{The local arrays.} For a contact edge $e$ from the proof of
Lemma~\ref{c:contact-edges}, let $l_e,\Delta_e$ be its length and
increment, $y_e$ its contact, and $w_\sigma$ a loop realizing
$\sigma$. Put
\[
 b_e=-l_e-|z|-|w_\sigma|,\quad
 q_e(t)=\beta^{b_e}t+
       \beta^{b_e+l_e}\operatorname{val}_\beta(zw_\sigma),\quad
 d_e=\beta^{b_e}\Delta_e.
\]
Thus $zw_\sigma$ ends just below zero. For every external machine
require $x+p(q_e(y_e))$ and $x+p(q_e(y_e)+d_e)$ to agree outside
$[-U/3,U/3)$, have common resets in the adjacent thirds, and a
lower marker in $[-U,-2U/3)$. The displacement-tail and reset
arguments of Theorem~\ref{c:cube} give joint failure below
$1/(4000r)$ for large fixed $U$.
At the lower marker, adding $p(t)$ to both points changes the common
remainder to $r_l+\beta^{-l}t$. Choose $\varepsilon_0>0$ with
$\beta^U\varepsilon_0<\min(\delta/2,c_{\min}/4)$. If
$|t|<\varepsilon_0$, the words above the marker, resets and left
quotient of the intervening actions remain fixed; the cap condition
makes the new lower tail legal. Almost everywhere uniqueness
identifies these readings for any fixed finite perturbation list.

Choose $u_1,\ldots,u_b\in\Z[1/\beta]$ with
$\sum|u_i|<\varepsilon_0/4$ such that every
$y_e-\beta^{-b_e}\sum_{i\in S}u_i$,
$\varnothing\ne S\subseteq\{1,\ldots,b\}$, lies in
an open color domain. These finitely many requirements are open
dense in a small box. Choose ring points $y_e^0,y_e^1$ in the
two contact colors, so close that the proper vertices retain their
common color and certificate, and
$|\beta^{b_e}(y_e^a-y_e)|<\varepsilon_0/4$.
Simultaneous finiteness supplies one small $t>0$ making all
\[
 \beta^{b_e}(y_e^a+\tau\Delta_e)
          -\sum_{i\notin I}u_i+t,\qquad
       a,\tau\in\{0,1\},\ I\subseteq\{1,\ldots,b\},
\]
finite with the same certificates. The initial direction choice
ensured positivity. Set
\begin{equation}\label{c:matrix-arrays}
 v_{e,a,\tau}=q_e(y_e^a)-\sum_{i=1}^b u_i+t+\tau d_e.
\end{equation}
At each vertex the certificate is followed by $zw_\sigma$.
Only the full vertex changes color between $a=0,1$, from
$R_e^0$ to $R_e^1$; differences of base choices are independent of $I$.

For fixed exit images choose one base $v_*$ and compare, for every
$I$ and $\alpha=(e,a,\tau)$, the points
$x+p(v_*+\sum_{i\in I}u_i)$ and
$x+p(v_\alpha+\sum_{i\in I}u_i)$. Their differences are in
$\Z[1/\beta]$. Increase $C>6U$ to contain all reference supports
and certificates in $[-C/3,0)$ and ensure agreement outside
$[-C/3,C/3)$, with common resets in the outer thirds, except on
Haar mass $1/(4000r)$. This is the same displacement-tail estimate.
The earlier external condition controls the $\tau$-quotients;
this one fixes exit types and minimal images under every base choice.

Take compact subsets of these finite word events and cover them by
finitely many open boxes at one level $B$, with positive margins and
failure below $1/(500r)$. Only finite word conditions are declared
open. Insert a tiny positive common remainder below $-C$ in a higher
marker cylinder. The reference-lift construction in
Theorem~\ref{c:cube} supplies $x_*$ making every
$x_*+p(v_\alpha+\sum_{i\in I}u_i)$ an interior reference point.
Small product boxes around $x_*+p(v_*),p(u_1),\ldots,p(u_b)$,
at one $B'\ge B$, preserve these prescriptions and the external
margins and have positive product Haar volume.

Use the center-selection argument of Theorem~\ref{c:cube} with
window $C$, these boxes, the same middle band and spacing greater
than $2C+2$ and the fixed trial gaps. Individual offset domination
makes at least half the centers externally good, off mass $O(Q^{-c_2})$.
Conditional independence of directions and the two Haar variables
then gives $\gg W$ reference successes, off mass $O(Q^{-c_3})$.
Lemma~\ref{c:separated-trials} keeps expanded rows below $Q^{\eta_*}$
and absolute Fourier mass below $Q$; higher lifts are never tested.

\emph{Class averaging.} Partition the finite word tuples on
$[-C,C)$ into singleton classes unless every word has separators
in both outer thirds. Otherwise require identical outer thirds,
a common physical displacement for all factors, and identical
exit type and minimal image for every compatible entrance.
These equalities define an equivalence relation. Every successful
class contains all tuples in \eqref{c:matrix-arrays}: $zw_\sigma$
fixes the reference images and the second external condition the
others. With offsets and directions fixed, cycling through a class
is piecewise translation of the Haar base by the common physical
displacement. Separators make it legal with every exterior, and
the reverse prescription gives its inverse. The maps preserve
Haar measure and commute at distinct centers. Remove null coding
sets for the countable translation group to make all identities
simultaneous.

Use the framed permutation representation on $\C^{V_0}$.
Normality makes the $K$-invariant projection commute with $G$;
a centered boundary vector lies in
$\mathcal H=((\C^{V_0})^K)^\perp$. In the tensor product keep
$\mathcal H$ at the full reference vertex, full spaces elsewhere,
and boundary norms at most one. For the selected tuple actions
$T_{e,a,\tau}$ put $L_{e,a}=T_{e,a,1}T_{e,a,0}^{-1}$.
The lower common path cancels; external actions of $L_{e,a}$
are independent of $a$. At reference vertices $z$ has frame
action one and the loop action $\sigma$. Thus
$L_{e,1}L_{e,0}^{-1}$ is the identity except at the full reference
vertex, where it is $\sigma R_e^1(R_e^0)^{-1}\sigma^{-1}$,
conjugated by the fixed upper-zero action. These generate a group
containing $K$.

Norm one for the average of class tensors would, by equality in
the Euclidean triangle inequality, produce a common unit image
fixed by all left quotients. Its $K$-average at the full reference
factor is zero on $\mathcal H$, a contradiction. Finitely many
classes and entrances therefore give one contraction
$1-\varepsilon<1$ on every successful class. Independently cycle
at all centers and average in low-to-high order. The resulting
product of class averages and intervening permutations has norm
at most $(1-\varepsilon)^{c_4W}$ when $c_4W$ centers succeed.
The initial reset band is untouched. Integrate the failures and
take the square root.
\end{proof}

\subsection{Terminal information and rational classes}
\label{c:terminal}

Fix $c\in\mathbb Q(\beta)$, $c>0$.  The input is $v/c$ with
$v\in\mathbb Z_{\ge0}$.  A fixed product machine may read the lower words
of $(v+j)/c$, $0\le j<h_0$, separately and then their common high word.
Let $D_0=\operatorname{ord}(\Xi(1))$ for that product machine, and put
\[
 \begin{gathered}
 A_3=1000(d+1)(s+1)2^s,\quad R=(A_3+1)w,\quad H=\beta^w,\\
 L=A_3w+\lfloor w/3\rfloor,\quad x_v=p_R(v/(cD_0)).
 \end{gathered}
\]
Require a marker $\ell\in[A_3w,A_3w+w/5]$, a reset $0^{g_0}z$ in
$[L,L+w/5)$ with end $j_0$, and a marker
$\ell'\in[A_3w+3w/4,A_3w+w-J_0]$, choosing the first occurrence in
each band.  Every marker is tested by
$D_0A^{R-l-J_0}x_v\in U_0$.  The upper marker reads all needed digits
below it by the half-open rule.  At the lower one,
$r_\ell+j\beta^{-\ell}/c<c_{\min}$ for the fixed $j$, when $w$ is large.
Hence their high words agree and their lower words are read exactly,
including inputs on greedy cuts.

\begin{lemma}[Lift of the high word]\label{c:quotient-lift}
Let $l$ be a marker detected by the test $D_0A^{R-l-J_0}x_v\in U_0$, so
that Lemma~\ref{c:marker} determines the lift $(-r_l,y_l)$ from $x_v$.
With $Y_l=\sum_{i\ge l}e_i(v/c)\beta^{i-l}$ and any lift $\widetilde x_v$
of $x_v$,
\begin{equation}\label{c:high-lift}
 (Y_l,Y_l')\equiv(-r_l,y_l)-D_0A^{R-l}\widetilde x_v
                            \pmod {D_0\mathcal L}.
\end{equation}
Thus $x_v$ recovers $Y_l\bmod D_0\mathcal O$ and $r_l$ whenever the marker
test succeeds.
\end{lemma}
\begin{proof}
Take $\widetilde x_v=(-\beta^{-R}v/(cD_0),0)$.  The formula is an equality
by the finite high part in \eqref{c:code-formula}.  Replacing this lift by
a lattice translate changes the right side by $D_0\mathcal L$, since
$R-l\ge0$ and $A$ is integral.
\end{proof}

\begin{lemma}[Finite tail information]\label{c:finite-tail}
On success, the orbit expectation of any terminal output is determined
by $x_v$, the terminal minimal image $U$, and
$W_1\bmod\operatorname{ord}(A_0)$, where $W_1$ is a common terminal cut
with sufficiently many high zeros.  The quotient action from the reset
end $j_0$ to $W_1$ is
\begin{equation}\label{c:finite-tail-formula}
 A_0^{W_1-j_0}\Xi\left(
   \sum_{j_0\le i<\ell'}e_i(v/c)\beta^{i-j_0}
                       +\beta^{\ell'-j_0}Y_{\ell'}\right).
\end{equation}
Only nonnegative powers of $\beta$ occur in this formula.
\end{lemma}
\begin{proof}
The reset puts the image at $V_0$ and makes its state $u$ known
from the lower readout.  The remaining word is padded.  Apply
Lemma~\ref{c:frame-quotient} and \eqref{c:high-lift}.  The factorization
of $\Xi|_{\mathcal O}$ modulo $D_0\mathcal O$ proves determination by
the stated data.  For any lift $g$ of the displayed coset the value is
$|K|^{-1}\sum_{k\in K}o(f_Ukgu)$, independently of the lift by normality.
Set the table to zero on failed markers or resets and use fixed defaults
on inconsistent hypothetical inputs.  This defines bounded Borel tables
$\mathcal T_{U,t,w}(x_v)$, $t=W_1\bmod\operatorname{ord}(A_0)$.
No inverse of $\beta$ modulo $D_0$ is used.
\end{proof}

\begin{lemma}[Marker failure and the upper image]\label{c:marker-failure}
For $v=P(n)+b$, $b\ge0$, the failure of the three low requirements has
cardinality $O(XH^{-c_0})$ on $n\le2X$, uniformly for large fixed $w$
and for $H\le X^{1/(100(A_3+1))}$.  At fixed $w$ its normalized
$\Lambda$-weighted upper limit is $O(H^{-c_0})$, uniformly in $b$.
On $X\le n<2X$, the terminal image $U$ is constant on $O(H)$ intervals,
apart from $O(XH^{-c_1}+H)$ inputs.  Both exponents are positive and fixed.
\end{lemma}
\begin{proof}
A nonzero row $|k|\le H^3$ of $p_R((P(n)+b)/c)$ has leading coefficient
$\lambda=-\operatorname{lc}(P)\beta^{-R}\xi(k)/c$.  By
\eqref{c:trace-dual},
\[
 H^{-A_3-1-3(d-1)}\ll |\lambda|\ll H^{-A_3+2}.
\]
Use $s-1$ differences of sizes at most $H^{100\cdot2^s}$.  Nonzero final
linear slopes remain below $1/2$ and have absolute value at least a fixed
multiple of the lower bound.  Geometric summation and repeated differencing
bound the original normalized mean, raised to $2^{s-1}$, by
\[
 O_s\left(H^{-100\cdot2^s}+H^{100\cdot2^s}/X
                       +H^{A_3+1+3(d-1)}/X\right).
\]
The stated range gives $O(H^{-10})$ after taking roots; degree one is a
geometric sum.  Separated trials at $R$ with Fourier range $H^3$, using
also the fixed box forcing the reset, prove the first bound.

At fixed $w$ the coefficient is irrational when $w$ is large.  Otherwise
its small physical value would equal a nonphysical conjugate of absolute
value at least a fixed multiple of $H^{-3(d-1)}$, which is impossible.
The algebraic norm gives $\|q\lambda\|\gg_w q^{1-d}$.  For
$q\le X^{1/(100d)}$ this excludes the leading-coefficient major arcs on
dyadic intervals above $X^{9/10}/2$.  Lemmas
\ref{a:classical-prime-minor-leading} and~\ref{a:linear-minor} give
vanishing normalized $\Lambda$-weighted Fourier means.  The same finite
trial majorants and the prime number theorem prove the fixed-$w$ assertion.
For growing $w$, the unweighted failure bound may always be multiplied by
$\log(2X)$.

For the upper image put $k=\lfloor s\log_\beta X\rfloor$.  Complete
high-word cylinders starting at $k$ have length at least
$c_{\min}\beta^k$ in $v/c$.  The variation of $P(n)+b$ is $O(X^s)$
independently of $b$, so only $O(1)$ such cylinders meet the sample.
Cutting at $k-w$ gives $O(H)$ intervals.  In each high cylinder the
proportion avoiding the reversed reset in $[k-w,k)$ is $O(H^{-c_1})$:
its first zeros permit it from every cap, and its conditional cylinder
mass is at least $c_{\min}\beta^{-(g_0+|z|)}$ in disjoint fixed-length
trials.  Convert length to sample count using $P'(n)\gg X^{s-1}$ and pay
one point per endpoint.  This gives $O(XH^{-c_1}+H)$.  An upper reset
makes the terminal image depend only on the remaining high word.
\end{proof}

\begin{lemma}[Rational classes and the common torus]\label{c:ray-tori}
There is a fixed $C_{\beta,c}\in\mathbb Z_{>0}$ such that, for
$M=C_{\beta,c}D_0N_\beta^R$ and $T=s!M$, one can write
\[
 \frac{A^{-R}\omega}{cD_0}=\frac{a+U\alpha}{M},\qquad
 \omega=(-1,0),\quad \alpha=(\beta,\ldots,\beta^{d-1})^{\mathsf t},
\]
with integral $a,U$ of norm $O(\beta^{2R})$.  If
$P(n+j)+b_j=P(j)+b_j+(s!)^{-1}\sum_{l=1}^s a_{jl}n^l$, then on
$n\equiv u\pmod T$ its coordinate equals
\begin{equation}\label{c:common-torus}
 x_{j,u}(t)=\frac{a(P(u+j)+b_j)}M
       +\frac{U\alpha(P(j)+b_j)}M+U\sum_{l=1}^s a_{jl}t_l,
 \quad t_l=\alpha n^l/T\pmod1.
\end{equation}
All positions thus use one common torus $(\mathbb T^{d-1})^s$.
For the input class $v\equiv r\pmod M$, the limiting law is
\begin{equation}\label{c:class-torus-law}
          \nu_{r,M}=\operatorname{law}(ar/M+Ut),
             \qquad t\text{ Haar on }\mathbb T^{d-1}.
\end{equation}
Terminal tables and finite readings pull back to functions constant off
at most $H^C$ affine hyperplanes for a fixed $C$.  Constant pullbacks use
their endpoint convention and introduce no boundary.
\end{lemma}
\begin{proof}
Clear the power-basis denominators of $\omega/c$ once.  Since
$N_\beta A^{-1}$ is integral, $N_\beta^R$ clears the remaining ones.
Conjugate estimates give $|a|+|U|\ll N_\beta^R\beta^R\le\beta^{2R}$.
The rational part is fixed modulo $M$ on classes modulo $s!M$, proving
\eqref{c:common-torus}.  For $v=r+Mm$, equidistribution of $\alpha m$
proves \eqref{c:class-torus-law}, since every nonzero integral combination
of $\alpha$ is irrational.

Reduce the constant terms in \eqref{c:common-torus} to the unit cube,
independently of the shifts.  Slopes are $H^{O(1)}$.  Reduction modulo one,
the finitely many translates of marker boxes, the greedy cuts down to zero,
and reset tests require $H^{O(1)}$ affine cuts.  The lattice correction
in \eqref{c:high-lift} is constant on each chart by integrality.  Composing
the finitely many alternatives and positions still gives at most $H^C$
hyperplanes.  A condition constant on the whole parameter cube, including
an equality on a face, is decided once by the half-open convention.
\end{proof}

\begin{lemma}[Evaluation of finite tables]\label{c:table-modes}
For each fixed complexity exponent $C$, there are $C'>100(s(d-1)+1)C$
and $\eta_0,\varepsilon>0$ such that the preceding tables, with
$H\le X^\varepsilon$, can be replaced in sums with the five standard
weights by their Haar averages on each class modulo $T$, with total error
\[
 O\!\left(X\log(2X)
       \bigl(H^{-6C}+H^{(s(d-1)+1)C'}X^{-\eta_0}\bigr)\right).
\]
For $H\asymp X^\varepsilon$ this is $O(X^{1-\eta})$ for some $\eta>0$
after decreasing $\varepsilon$.  Constant modes keep the weighted
progression counts.  At fixed $H$, the nonconstant-mode contribution
tends to zero after division by $X$, and the smoothing error is bounded
by the displayed negative power of $H$.
\end{lemma}
\begin{proof}
For a nonzero frequency $k=(k_l)$ through $H^{C'}$, expand the progression
into linear characters of coefficient mass one.  At its largest occupied
degree the coefficient is $\lambda=(k_l\cdot\alpha+\ind_{l=1}a)/T$.
The norm bound gives
\[
 \|q\lambda\|\ge T^{-1}\|qk_l\cdot\alpha\|
                         \gg T^{-1}(q|k_l|)^{1-d}.
\]
For $q\le X^{1/(1000d)}$, choose $\varepsilon$ so small that this exceeds
$qX^{1/(1000d)}Y^{-l}$ on $Y\ge X^{9/10}/2$.  The leading-coefficient
minor-arc lemmas give $O(X^{1-\eta_0})$ for each such mode, uniformly in
classes, shifts and endpoints.  The omitted initial range costs
$O(X^{9/10}\log(2X))$.

Take a product Fej\'er kernel of order $H^{C'}$, with
$C'>100(s(d-1)+1)C$, and thickness $\delta=H^{-10C}$.  Its mass outside
a cube of radius $\delta$ is $O((H^{C'}\delta)^{-1})$.  A
$2\delta$-neighborhood of a nonconstant hyperplane has volume $O(\delta)$,
by integration along its largest normal coordinate.  Convolution of the
larger-neighborhood indicator majorizes visits to the smaller one up to
the tail error.  Its constant term is $O(H^C\delta)$; all nonconstant
terms have the preceding bound.  There are at most
$T(2H^{C'}+1)^{s(d-1)}$ modes, each of modulus at most one.  Decrease
$\varepsilon$ to absorb their number.  This gives the displayed errors for the
replacements and all nonconstant modes.  Signed-weight errors use the
unweighted visit count; at a growing scale the other weights cost at most
an extra $\log(2X)$.  At fixed $H$, use $\Lambda$ itself in the positive
boundary majorant.  Its constant term has total weight $O(X)$ and its
finitely many nonconstant modes are $o_H(X)$, so its normalized upper
limit is $O(H^{-6C})$, without a logarithm.  The prime indicator is
bounded by one.  At a fixed scale one may also let the smoothing order
increase and its thickness decrease after the sample limit; the
fixed-mode argument then makes the replacement error arbitrarily small,
uniformly in face locations.  Constant modes are untouched.
\end{proof}

\subsection{One adaptive elimination argument for upper windows}
\label{c:upper-mechanism}

The next lemma contains the part of the proof that does not depend on a
carry relation.  Its hypotheses concern real interpolations of the reading
coordinates.  Equality only at integer inputs would not suffice, since
the auxiliary variables used in the proof are inserted before the final
integer averaging.  The lower windows and their contraction remain in the conclusion.

\begin{lemma}[Adaptive upper-window elimination]\label{c:upper-tree}

Fix integers $s\ge1,d_0\ge0$, a finite set $S$, a number of groups $g$, and
a coordinate dimension $d$.  Let $Q=N^\epsilon$ up to a bounded factor,
where $0<\epsilon<1/1000$ will be sufficiently small.  In each of a fixed number
of ordered families let $q_b:\R\longrightarrow\R^d$ be linear maps.
Let $L_*$ bound their total length in normalized logarithmic height.
For every $\gamma>0$ and within every band of width $\gamma/20$ of one
group and one family, suppose there is a largest coordinate
$b_0$ and integral matrices $A_{b,b_0}$ such that
\[
 q_b=A_{b,b_0}q_{b_0},\qquad
 \|A_{b,b_0}\|\ll Q^{C_0}N^{\gamma/20}.
\]
Here $C_0$ is fixed.  One may use a coordinate which is identically zero to enlarge the dimension.
There are $O(\epsilon^{-1})$ labels; enlarge $L_*$ so their number
is at most $4L_*/\epsilon+40$.  At each label take a complex function
of modulus at most one, constant on boxes of a grid with integral denominator
$R$ satisfying $c_{\rm grid}Q\le R\le2Q^{10}$, where
$c_{\rm grid}>0$ is fixed, or constant.

The data, in a measure of bounded mass, consist of polynomials $P_{ij}$ of
degree $s$, with common leading coefficient $C_i$ for $j\in S$, an integer
step $d_{\rm st}>0$, and a real polynomial twist of degree at most $d_0$.
Fix also an integer $1\le R_0\le N^{0.76}$, in every degree $s\ge1$.
The root step permits a prescribed congruence to be retained. The
single-system applications below use $R_0=1$ unless a different
step is explicitly specified.
Let $\alpha_*:\R\to\R^{d_*}$ be linear, $d_*\le d$.  For some fixed
$0<\upsilon\le1/10$, assume the root tests
\begin{equation}\label{c:upper-root}
 \|R_0^s(kq_b(C_i)+\ell\alpha_*C_g)\|\ge N^{-1/2}
 \quad\bigl(|k|\le N^\upsilon,\quad
          0<|\ell|\le N^\upsilon\bigr)
\end{equation}
at every label of group $i$.  All rows in this formula are integral; the
norm outside the scalar expression is distance to $\Z$.
Let $T$ be an integer with $1\le T\le Q^{F_0}$, where $F_0$ is fixed
and sufficiently large. The constants are uniform throughout this range.

Starting from independent uniform $x\in[\lfloor N^2\rfloor]$, $t\in[T]$,
one can apply a bounded number of shifted Cauchy--Schwarz inequalities
which remove every upper factor and the twist.  The remaining factors,
which may be any functions of the lower digits of modulus at most one,
have arguments
\[
 P_{ij}(z_\sigma+d_{\rm st}t),\qquad |z_\sigma|\le2N^2,\qquad
                    z_\sigma\equiv x\pmod{R_0}.
\]
The cost is $O(Q^{-c})$, followed by a fixed positive root, with constants
depending only on the fixed parameters.  The distinguished copy is
$(g,j_*,0)$.  For every other copy of the same original position with
$\sigma\ne0$, its offset
\[
 \alpha_*\bigl(P_{gj_*}(z_\sigma)-P_{gj_*}(z_0)\bigr)
\]
has, conditionally on the earlier history specified below, character means
$O(Q^{-20})$ through $Q^6$.  The same is true with any original position
in place of $j_*$.  For the copies with $\sigma=0$, a marginal hypothesis
on $\alpha_*(P_{gj}(x)-P_{gj_*}(x))$ passes to the final history with
additive error $O(Q^{-5})$ on arbitrary events.  No conditioning on a
later slope test is required or permitted in this assertion.

The construction also has the following conditional form. Let $D_e$
be its displacement step at leaf $e$, with $D_1=R_0$ in degree
one. Integrate first any later draws absent from the test, then fix
all independent uniform variables, the earlier history and the
independent companion draws. For one remaining draw $p$, its original
conditional law satisfies
\begin{equation}\label{c:upper-draw-character}
 \left|\E_p\e(H(p))\right|\ll Q^{-20}
 \quad\text{if}\quad
 [p^s]H(p)=a'\alpha_*C_gD_e^s,\qquad
       0<|a'|\le Q^6,\quad a'\in\Z^{d_*}.
\end{equation}
Here $H$ is a real polynomial of degree at most $s$, and its lower
coefficients are arbitrary. In particular this applies to a joint
character on vertices whose current bit is one: its leading row is
the sum of their signed frequency rows, provided that sum is nonzero
and within the displayed range. This is a joint character estimate,
not an assertion that those vertex offsets are independent.
\end{lemma}

\begin{proof}
For an upper grid value $0<|z|\le1$ write
\[
 u_\pm(z)=\frac z{|z|}\bigl(|z|\pm\mathrm i\sqrt{1-|z|^2}\bigr),
 \qquad u_+(0)=1,\quad u_-(0)=-1.
\]
Then $z=(u_+(z)+u_-(z))/2$. Cellwise, the $L$ upper factors are an
average of $2^L$ unit-modulus products. All choices below use only
coordinates, grids and earlier variables, so every branch has the same
history and lower factors. We recover their average by Jensen at the end.

\emph{The tree.} For $s\ge2$ put $\lambda=\upsilon/(100ds)$,
$\kappa=\lambda/2^s$. Use $R_{b,k}$ from
\eqref{a:polynomial-return}, with $b$ coordinates and degree $k$:
return tents of width $1/U$ have mean at least
$2^{-b-1}U^{-2R_{b,k}}$ when $J\ge2U^{R_{b,k}}$.
The root has order $s$, $\nu_o=1$; children have order one less,
and order-one nodes are leaves. Process internal nodes in creation
order, with a fixed order in each generation. At a node $u$ of order $k$,
let $\mathcal B_u$ contain processed nodes and $\mathcal W_u$ the
created, unprocessed nodes other than $u$, including leaves. Set
\[
 \begin{gathered}
 b_o=d,\qquad
 b_u=d|S|\binom{1+|\mathcal W_u|+s-k}{s-k}\quad(u\ne o),\\
 \gamma_u=\frac{\kappa\nu_u}{1000(R_{b_u,k}+1)},\qquad
 \nu_{u^+}=\frac{\gamma_u}{1000s^2}.
 \end{gathered}
\]
Give each group and family its own root interval. Children retain that
assignment; an interval of width $w$ has $\lceil20w/\gamma_u\rceil$
equal children of widths between $\gamma_u/21$ and $\gamma_u/20$.
This finite tree, of depth $s-1$, is fixed before $\epsilon$.
Number its leaves $1,\ldots,K'$ in creation order and choose backward
\[
 \begin{gathered}
 E_{K'+1}=F_0+1,\quad
 F_e=10^{10}(d+1)^2s^2 2^s(K'+s+5)^s(E_{e+1}+100),\quad E_e=10F_e,\\
 Y_e=\lfloor Q^{E_e}\rfloor,\quad B_e=\lfloor Q^{2F_e}\rfloor,
 \quad \nu_e=2F_e\log_NQ,\quad Y_{K'+1}=T,\\
 \epsilon<\min_u\frac{\gamma_u}{10^7ds^2E_1},\qquad
 \epsilon C_0<\min_u\gamma_u/100.
 \end{gathered}
\]
The rounded band maps have norm at most $N^{\gamma_u/10}$.

Take independent uniform $x_u\in[\lfloor N^{2\nu_u}\rfloor]$ at
internal nodes, with $x_o=x$, and $y_e\in[Y_e]$ at leaves.
Put $D_o=1$, $A_o=R_0$, and $A_u=D_u$ otherwise.
On $u\to v$ choose $D_v=A_ul_v$, $1\le l_v\le N^{\nu_u}$,
using only the data and $x_z$, $z\in\mathcal B_u$, so that
\begin{equation}\label{c:inherited-leading}
 \|a'\alpha_*C_gD_v^s\|\ge N^{-\nu_v/2}
 \quad(0<|a'|\le N^{\nu_v/(100d)}).
\end{equation}
Write $\Phi_{\iota,k}=P_\iota^{(k)}/k!$. At the largest coordinate
$b(v)$ in the child's band, list all coefficients $c_j$ in $t',X_w$ of
\[
 A_u^k\Phi_{\iota,k}\!
 \left(\sum_{z\in\mathcal B_u}D_zx_z+d_{\rm st}t'
                         +\sum_{w\in\mathcal W_u}D_wX_w\right).
\]
Include every monomial through degree $s-k$, including zeros; at the
root only $R_0^sC_i$ is needed. Require
\begin{equation}\label{c:adaptive-return}
 \|q_{b(v)}(c_jl_v^k)\|\le N^{-\gamma_u}\quad\hbox{for every }j .
\end{equation}

\emph{The conditional return.} Weight $l\in[J]$, $J=N^{\nu_u}$,
by the $b_u$ return tents with $U=N^{\gamma_u}$. Their mean is
$\gg J^{-\kappa/500}$. Test the target character at
$1\le|r|\le J^{\kappa/100}$. Truncate the root tents through
$J^{\kappa/20}$, at cost $O(UJ^{-\kappa/20})$ before normalization.
Differences through $J^\lambda$ give the root frequency
\[
 s!d_1\cdots d_{s-1}R_0^s
               \bigl(k'q_{b(v)}(C_i)+ra'\alpha_*C_g\bigr).
\]
Its rows lie in \eqref{c:upper-root}, since
$(s-1)\lambda+\kappa/20+\kappa/100+\gamma_u/10<\upsilon$.
Off the root the tent phase has degree $k<s$ and disappears; the
remaining row has norm at most $J^{1/(100d)}$, so the inherited
inequality at $u$ applies. In both cases the linear distance is at least
$J^{-1/2}$. The $2^{s-1}$-st power of the unweighted mean is
$O_s(J^{-\lambda}+J^{\lambda-1}+J^{-1/2})$ by \eqref{a:weyl}.
The absolute Fourier norm, normalization and tail give
$O(J^{-\kappa/25})$ for each normalized character mean.
Fej\'er approximation through $J^{\kappa/100}$ bounds the proportion
failing a child inequality by
\[
 O\!\left(N^{\nu_v/100}
       (N^{-\nu_v/2}+J^{-\kappa/200})\right)=o(1).
\]
Choose the first successful integer of positive return weight;
no future variable has been used.

\emph{Insertion and linearization.} Insert children in processing order
by translating $x_u$ by the sum of $l_v$ times their new variables,
multiplied by $R_0$ at the root. The chosen coefficients are independent
of the variable being translated. The relative endpoint costs are
\[
 O(N^{-\nu_u+2\gamma_u/(1000s^2)})\quad(u\ne o),\qquad
 O(R_0N^{-1+2\gamma_o/(1000s^2)})
   \ll N^{-.24+2\gamma_o/(1000s^2)}\ll Q^{-5}.
\]
At a leaf $Y_e\le N^{5\nu_e}$ and
$5\nu_e\le2\gamma_u/(1000s^2)$ at its parent. Thus replacement by
\[
 X'=\sum_{u\ {\rm internal}}D_ux_u+\sum_eD_ey_e
\]
and its reversal each cost $O(Q^{-5})$ for every bounded integrand.
In a nonroot subtree $T_v=x_v+\sum_wl_wT_w$ has
$|T_v|\le2N^{2\nu_v}$. At the root
$X'=x+R_0\sum_vl_vT_v$, with each added term
$O(N^{1.76+2\gamma_o/(1000s^2)})=o(N^2)$.
These bounds also allow omission of a child and $|y_e|\le2Y_e$.
Hence $|X'|\le2N^2$, $X'\equiv x\pmod{R_0}$, and every nonroot
$D_v$ is divisible by $R_0$.

Let $z(v)$ be $X'+d_{\rm st}t$ with subtree $v$ omitted.
Pending variables in the coefficient list have modulus at most
$N^{\gamma_u/(100s)}$; earlier $x_z$ are fixed coefficients.
Induction down a path gives, on an edge of parent order $k$,
\[
 \|q_b(D_v^i\Phi_{\iota,i}(z(v)))\|
        \le N^{-\gamma_u/2}\qquad(k\le i\le s).
\]
At the root use \eqref{c:adaptive-return}; elsewhere use
\[
 D_v^i\Phi_{\iota,i}(z(v))
 =l_v^i\sum_{j=i}^s\binom jiD_u^j\Phi_{\iota,j}(z(u))(t'_0)^{j-i},
               \qquad |t'_0|\le2N^{2\nu_u}.
\]
The new $j=k$ term costs
$O(b_uN^{-\gamma_u+\gamma_u/100+\gamma_u/10})$; inherited terms cost
$O_s(N^{-\gamma_{u'}/2+3s\nu_u})$. At a leaf, subtract nearest integer
coefficients to obtain
\begin{equation}\label{c:leaf-linearization}
 \begin{aligned}
 q_b(P_\iota(z(e)+D_ey))
 & =q_b(P_\iota(z(e)))+
       yq_b(D_e\Phi_{\iota,1}(z(e)))+E(y)\pmod{\Z^d},\\
 |E(y)|&\le Q^{-200}\qquad(|y|\le3Y_e).
 \end{aligned}
\end{equation}
The error is a real polynomial; the bound follows from
$sN^{-\gamma_u/2}(3Y_1)^s\le Q^{-200}$ on the whole real interval.

\emph{Leaf laws and stability.} At leaf $e$, fix internal variables,
earlier draws and earlier leaf values. Each current slope is a
polynomial in the future leaf variables and $t$, of degree at most
$s-1$, with at most $b'\le d(K'+s+5)^s$ coefficients $c_j$. On
$p\in[B_e]$ put
\[
 \prod_{j\le b'}(1-\|c_jp-\tau_j\|/\eta)_+,
             \qquad \eta=Q^{-24}Y_{e+1}^{-(s-1)}.
\]
Integration over centers supplies a choice of mean at least $\eta^{b'}$.
Normalize; its centers use only the fixed history. Independent $p,p'$
have slope displacement at most $2b'Q^{-24}$ at every future uniform
value. Fourier expansion gives, for $|H|\le1$,
\begin{equation}\label{c:tent-draw}
 |\E_pH(p)|\le
 \eta^{-b'}\sup_{\xi\in\R}
       \left|B_e^{-1}\sum_{p\in[B_e]}H(p)\e(\xi p)\right|.
\end{equation}
For a polynomial phase with degree-$s$ coefficient $a'\alpha_*C_gD_e^s$, $0<|a'|\le Q^6$,
Weyl differences through $Q^{F_e/(10^4ds)}$ have row norm at most
$s!Q^{6+(s-1)F_e/(10^4ds)}\le N^{\nu_e/(100d)}$ and distance at
least $Q^{-F_e}$. Including normalization, the resulting bound is
\[
 Q^{b'(24+(s-1)E_{e+1})-F_e/(10^4ds2^{s-1})}\le Q^{-20}.
\]
The extra linear phase has lower degree, proving
\eqref{c:upper-draw-character} uniformly in the lower coefficients.

For $s=1$, put $Y_1=\lfloor N^2\rfloor$, $X'=x$,
$B_1=\lfloor N\rfloor$, $D_1=R_0$; no base variable is inserted.
For an assigned factor use $d$ tents at $pR_0q_b(C_i)$ of radius
$\eta=Q^{-24}$, with centers of mass at least $\eta^d$.
Independent draws have displacement at most $2\eta$.
Truncation through $Q^{200d}$ gives frequencies
$R_0(kq_b(C_i)+a'\alpha_*C_g)$ in \eqref{c:upper-root} when
$\epsilon<\upsilon/(400d+20)$. Geometric summation and the tails give
\[
 O_d\bigl(Q^{24d}(N^{-1/2}+Q^{24-200d})\bigr)\ll Q^{-20}
\]
after decreasing $\epsilon$. The shifts are $R_0p,R_0p'$.

Use the grid denominator $c_{\rm grid}Q\le R\le2Q^{10}$
in Lemma~\ref{a:grid-stability}. For $s\ge2$ its hypotheses are
$Y_e\ge R^6B_e$, displacement $2b'Q^{-24}\le R^{-2}$ and real error
$Q^{-200}\le R^{-10}$ on the extended interval. For $s=1$ the affine
function is exact and
\[
 Y_1\ge R^6R_0B_1,\qquad
 R_0B_1/Y_1\ll N^{-.24}\ll Q^{-5},\qquad 2\eta\le R^{-2}.
\]
The changed proportion is therefore $O_s(Q^{-1})$ in both cases,
uniformly after other fixed shifts of total size at most $Y_e$
at that leaf, as ensured below.

\emph{Cancellation and marginal laws.} Move the modulus inside the
internal variables. At each leaf assign an independent direction to
every current copy of an upper factor; add $d_0$ directions at the first
leaf using its first law. With $m_*=\lceil4L_*/\epsilon\rceil+40$,
the fixed bounds
\[
 U_1=g|S|,\qquad A_e=m_*U_e+d_0,\qquad U_{e+1}=U_e2^{A_e}
\]
control directions and copies. Eventually $A_eB_e\le Y_e$, or
$A_1R_0B_1\le Y_1$ in degree one. Shifted Cauchy--Schwarz pairs each
assigned unit-modulus factor with its conjugate across its own bit;
grid stability cancels it. Shift $y_e$ by $p$ for $s\ge2$, and
$x$ by $R_0p$ for $s=1$. Endpoint costs are $O(B_e/Y_e)$, or
$O(R_0B_1/Y_1)$. The first stage also takes more than $d_0$ differences
and removes the twist. Moving each modulus inside the new draws and
that leaf value yields, with $a_e$ directions used,
\[
 \begin{gathered}
 |\text{original mean}|^{2^{\sum_ea_e}}
       \le\E_{\rm history}(\text{absolute lower mean})+O(Q^{-1}),\\
 z_\sigma=X'+\sum_eD_e\sum_{\nu\le a_e}
                \sigma_{e,\nu}(p_{e,\nu}-p'_{e,\nu}).
 \end{gathered}
\]
The shifted ranges retain $|z_\sigma|\le2N^2$ and
$z_\sigma\equiv x\pmod{R_0}$; in degree one the latter is the direct
identity $z_\sigma=x+R_0\sum_\nu\sigma_{1,\nu}(p_{1,\nu}-p'_{1,\nu})$.
For the original upper factors Jensen gives
$|2^{-L}\sum_\varepsilon M_\varepsilon|^{2^A}
\le2^{-L}\sum_\varepsilon|M_\varepsilon|^{2^A}$, $A=\sum_ea_e$.
Every branch has the same history and lower mean, so the bound survives
without dropping a variable factor $|f|^2$.

For nonzero $\sigma$, choose its last leaf with a one-bit. First integrate
later draws, absent from the offset, against their probability laws.
Fix uniform leaf values, earlier history and companion draws. One draw
at the last bit retains its original conditional law; the offset has
the leading coefficient in \eqref{c:upper-draw-character}. A joint
character on vertices whose current bit is one has leading row
$\sum_\sigma k_\sigma$, since their slopes in that draw are all $D_e$.
The other coefficients are covered uniformly by the same estimate.
For $\sigma=0$, integrate the draws and undo $X'$ at cost $O(Q^{-5})$
on every event. These are the required original marginal laws.
Later restriction to good slopes only decreases event masses; it does
not condition or replace those laws.
\end{proof}

\subsection{Separation and lower windows in a Pisot system}
\label{c:pisot-lower}
There are two cases in this subsection:
\[
 {\rm(P)}:\quad e_i(v/c),\ i\ge0,\quad c\in\mathbb Q(\beta),\ c>0;
 \qquad
 {\rm(B)}:\quad e_i(v),\ i\in\Z,\quad d\ge3\ \hbox{or }N_\beta>1 .
\]
In (B) only a finite band is presently read.  The convention for the
eventually periodic tail is supplied with the terminal ranges below.
Quadratic units require a separate reflection argument.

\begin{lemma}[Small coefficients in a sum of powers]
\label{c:small-coefficients}
Fix a number field, a finite set of places, a positive integer $r$, and
positive $c_0,C_0,\delta$.  There are $\eta>0,H_0$ such that, if $H\ge H_0$,
the $u_i$ are units outside these places and
\[
 h(u_i)\le C_0H,\quad h(u_i/u_j)\ge c_0H\ (i\ne j),\quad
 a_i\ne0,\quad h(a_i)\le\eta H,
\]
then at a prescribed archimedean embedding
\[
 \left|\sum_i a_iu_i\right|\ge e^{-\delta H}\max_i|a_iu_i|.
\]
Consequently, for each $\delta>0$ there is $\eta>0$ such that
\begin{equation}\label{c:negative-frequency}
 \left|\sum_{\sigma\ne1}\xi(k)^\sigma\beta_\sigma^j\right|
 \ge\rho^j e^{-\delta j}\quad(j\ge j_0,\quad0<|k|\le e^{\eta j}).
\end{equation}
The thresholds may be ineffective.
\end{lemma}
\begin{proof}
We use Schmidt's subspace theorem in the form stated in
\cite[Theorem~2.1]{GrieveWang2019}: a sum of local proximities exceeding $(n+\delta_0)$ times projective height in $n$
coordinates places the points in finitely many proper linear subspaces.
Here the forms are only coordinate forms and their sum.  We derive the small-coefficient
statement rather than assume a moving-target version.

For $r=1$ the assertion is immediate.  For $r\ge2$,
a failure for arbitrarily small $\eta$ gives $H\to\infty$ with
$h(a_i)=o(H)$.  Put $x_i=a_iu_i$.  Outside the fixed places,
$\sum_w|\log|x_i|_w|\le2h(a_i)=o(H)$.  Every subvector with at least two
coordinates has projective height comparable to $H$: its height is at
least each coordinate-ratio height and at most the sum of the
individual heights.
There cannot be a fixed nontrivial relation on an infinite subsequence.
Choose one of smallest support $k$ over all such subsequences and absorb
its fixed nonzero coefficients into the $a_i$, so it is
$x_1+\cdots+x_k=0$.  The ratio condition excludes $k=2$.
In $k-1$ coordinates use the coordinate forms and their sum; at each
place omit a form with largest absolute value.  The remaining forms are
independent.  The total proximity is
\[
 \begin{aligned}
 &\sum_w\left((k-1)\log|(x_1,\ldots,x_{k-1})|_w
       -\sum_{i=1}^k\log|x_i|_w+\log\max_i|x_i|_w\right)\\
 &\hspace{35mm}=k h([x_1:\cdots:x_{k-1}])+o(H).
 \end{aligned}
\]
The product formula and the outside-place estimate give the equality;
the last coordinate is bounded by a fixed multiple of the maximum of
the others.  The Subspace Theorem with slack $1/2$ gives a smaller
relation on an infinite subsequence, a contradiction.

With coordinate forms alone in $r$ coordinates, the proximity is
$r h([x])+o(H)$.  At the selected archimedean place replace a coordinate
of largest modulus by the sum.  Failure of the proposed lower bound adds
at least $\delta H/[K:\mathbb Q]$.  The sum cannot vanish infinitely often,
by the preceding paragraph.  A sufficiently small fixed slack in the
Subspace Theorem again produces a forbidden fixed relation.

For the consequence work in the splitting field.  No two distinct
conjugates of a Pisot number have a root of unity as their ratio: a
Galois automorphism sending one of them to $\beta$ would give another
conjugate of modulus $\beta$.  Their ratios therefore have positive
height.  An algebraic number of height zero is a root of unity, since
its powers have bounded integral minimal-polynomial coefficients.
Use $u_\sigma=\beta_\sigma^j$, including the finitely many nonunit places,
and \eqref{c:trace-dual}.  Choose $\eta$ sufficiently small so that the
coefficient heights satisfy the lemma and the coefficient at a conjugate
of modulus $\rho$ is at least $e^{-\delta j/2}$.
\end{proof}

Put $\nu=\log_\beta(1/\rho)$.  In lattice coordinates choose integral
$A'$, integral $d$ by $d-1$ matrix $B$, and $L_0>0$ with
\[
 \omega_c:=(-1/c,0)=(A'+B\alpha)/L_0,\qquad
 \alpha=(\beta,\ldots,\beta^{d-1})^{\mathsf t}.
\]
In (B) use $c=1$.  For a rational row $t$, $tB=0$ if and only if
$\xi(t)/c\in\mathbb Q$, and
$|(\xi(t)/c)^\sigma-\xi(t)/c|\ll|tB|$.
The matrix $B$ has rank $d-1$, and every column has nonzero physical
component.  These statements follow by comparing the coefficients in the
power basis in the trace identity.  Constants may depend on $c$.

Choose
\[
 \begin{gathered}
 \eta_*=\frac{\nu}{100d},\quad
 A_1=\left\lceil\frac{10^5(d+1)^2}{\nu}\right\rceil,\quad
 B_1=100(d+1)A_1,\\
 F_1=10^4(d+1)B_1,\quad F_2=10^4(d+1)F_1 .
 \end{gathered}
\]
For $W=\lfloor\epsilon\log_\beta N\rfloor$, $Q=\beta^W$, set
\[
 \begin{gathered}
 H=\lceil\log_QN\rceil,\quad
 H_-=\lceil\nu^{-1}\log_QN\rceil+3,\quad M_0=(H+2)W,\quad
 u_0=\lfloor W/10\rfloor,\\
 K=W\lceil(\log_QN)/5\rceil,\quad R=K+2W,\quad
 R_*=K+\lfloor W/2\rfloor,\quad b_0=(A_1+1)W,\\
 w_b=N_\beta^{M_0}A^{-b}B,\qquad
 w_{\rm c}=N_\beta^{M_0-b_0}I_{d-1}.
 \end{gathered}
\]
All these $w_b$ are integral for $-H_-W\le b\le M_0$.
The lower windows $[h-W,h)$ have $h=rW$, $A_1<r\le H$,
and in (B) also $h=-rW$, $A_1\le r<H_-$.  The central block is
$[0,A_1W)$ in (P) and $[-A_1W,A_1W)$ in (B).  The retained
window is $[K,K+W)$ in group $g$.  Notice
$N^{.19}\le\beta^K\le\beta^{R_*}\le N^{.21}$ for small fixed $\epsilon$.

\begin{lemma}[Nonzero rows for selecting directions]\label{c:pisot-separation}
For sufficiently small fixed $\epsilon$ and large $N$:
\begin{enumerate}
\item $kw_b\ne0$ for $b=R,R_*,h+u_0$ and $0<|k|\le Q^{200d}$.
\item If $h\ne K+W$, then $kw_{h+u_0}+\ell w_{R_*}\ne0$ whenever
$0<|\ell|\le Q^{\eta_*}$ and $k\ne0$ is integral with
$|\xi(k)|\le Q^{7/5}$ and
$|\xi(k)^\sigma|\le Q^{2\eta_*}$ at the other embeddings.
\item $kw_{\rm c}+\ell w_{R_*}\ne0$ for $|k|\le Q^{F_1}$,
$0<|\ell|\le Q^{\eta_*}$.
\end{enumerate}
All rows tested below have size at most $N^{10A_1}$.
\end{lemma}
\begin{proof}
Fixed rescaling by $c$ changes only fixed constants and not the exponents.
For a positive height at least $(A_1-1)W$, a nonphysical image of
$\xi(k)\beta^{-b}$ dominates its physical image, by the norm bound.
For a negative height at most $-(A_1-1)W$ the physical image dominates.
This proves part 1.  Also
$|\ell A^{-R_*}B|\gg N^{.19\nu}Q^{-(d-1)\eta_*}$, which cannot equal
$-kN_\beta^{-b_0}$; this proves part 3.

For a positive $b=h+u_0$, a zero row in part 2 would imply
$\xi(k)\beta^{-b}+\xi(\ell)\beta^{-R_*}\in c\mathbb Q$.
If the heights differ by at least $A_1W$, the larger height dominates
at a nonphysical embedding and also dominates both physical terms.
Otherwise let $h'=\max(b,R_*)$ and
$t=kA^{h'-b}+\ell A^{h'-R_*}$.  Its norm is $O(Q^{A_1+2})$.
If $t\ne0$, its nonphysical image after multiplication by $\beta^{-h'}$
again dominates, since
$\rho^{-h'}\gg N^{.19\nu}\gg Q^{2d(A_1+3)}$.
If $t=0$ and $b<R_*$, the excluded window gives
$R_*-b\ge.39W$.  Thus
$|\xi(k)|\ll Q^{\eta_*-.39}$ and the product of its conjugates is
$O(Q^{(2d-1)\eta_*-.39})=o(1)$, contrary to its nonzero integral norm
after a fixed denominator is cleared.  If $t=0$ and $b>R_*$, then
$b-R_*\ge1.59W$, forcing
$|\xi(k)|\gg Q^{1.59-(d-1)\eta_*}>Q^{7/5}$.

For $b=-j<0$ and $d\ge3$, two nonphysical images would give
\[
 \xi(\ell)^{\sigma_2}\beta_{\sigma_2}^{-R_*}
 -\xi(\ell)^{\sigma_3}\beta_{\sigma_3}^{-R_*}
 =\xi(k)^{\sigma_3}\beta_{\sigma_3}^{j}
  -\xi(k)^{\sigma_2}\beta_{\sigma_2}^{j}=O(Q^2).
\]
Each left term has modulus at least
$N^{.19\nu}Q^{-(d-1)\eta_*}$, and the ratio of their power parts has
height comparable to $\log N$.  Lemma~\ref{c:small-coefficients}, with
$\delta=\nu/20$ and then sufficiently small $\epsilon$, makes the left
side $\gg N^{.14\nu}Q^{-(d-1)\eta_*}\gg Q^3$.
For $d=2,N_\beta>1$, comparison of the physical and nonphysical images
instead gives
\[
 \xi(\ell)'\beta'^{-R_*}-\xi(k)\beta^j
     =\xi(\ell)\beta^{-R_*}-\xi(k)'\beta'^j=O(Q^2).
\]
The ratio of the two left powers has height at least
$(R_*+j)\log N_\beta/2$, by taking its norm, and the same lemma applies.
This is the precise point at which the quadratic-unit case is excluded.

Finally $N_\beta<\beta$, and every nonphysical conjugate has modulus at
least $1/\beta$, because their product has modulus $N_\beta/\beta$ and
all other factors have modulus below one.  Thus
$\|A^j\|\ll\beta^{|j|}$ for all integral $j$.  These facts and
$\epsilon<\nu/(10^5F_2)$ bound the stated rows by $N^{10A_1}$.
\end{proof}

The slope tests for velocities $v_i\in\T^{d-1}$ are distance at least
$Q^{-10dF_1}$ from the integers for the following integral forms:
all nonzero rows of $w_{\rm c}v_i$ through $Q^{F_1}$; all rows of
$w_{h+u_0}v_i,w_Rv_g,w_{R_*}v_g$ through $Q^{200d}$; the mixed rows
$kw_{h+u_0}v_i+\ell w_{R_*}v_g$ from part 2 for every discarded
window; and $kw_{\rm c}v_i+\ell w_{R_*}v_g$ from part 3, with $k\ne0$.
For $i\ne g$ the two nonzero rows are in separate groups, so there is no
additional cancellation question.  There are $O(Q^{2dF_1})$ tests.

\begin{lemma}[Discarding the lower windows]\label{c:pisot-lower-elimination}
Assume the slope tests and, for every copy of an argument $v(t)$,
\begin{equation}\label{c:pisot-affine}
 \|p_b(v(t)/c)-p_b(v(0)/c)-w_bv_it\|\le N^{-5}
 \quad(|t|\le3T,\ -H_-W\le b\le M_0),\qquad T=\lceil Q^{F_2}\rceil .
\end{equation}
In (P) only nonnegative coordinates are required.  The number of
copies is fixed.  Each discarded window may be an arbitrary function of
its word, bounded by one.  The central factor may also read the central
words of finitely many fixed translates.
The retained factors in group $g$ may either be digit characters, with
distinguished frequency $\theta_0$, or have one centered automaton entry
as in Theorem~\ref{c:matrix-cube}.  Suppose each non-distinguished offset
at $R_*$ is dominated on Borel events by a bounded multiple of a
probability whose nonconstant character means through $Q^{\eta_*}$ are
$O(Q^{-5})$, plus $O(Q^{-1})$.  Then the integrated absolute lower mean
is $O(Q^{-c_1\|D\theta_0\|^2})$ in the scalar case and $O(Q^{-c_1})$
in the centered finite-state case.
\end{lemma}
\begin{proof}
First apply the pointwise two-term unit-modulus decomposition from the
proof of Lemma~\ref{c:upper-tree} to every discarded function, including
the central function of words. Each branch
is a function of exactly the same complete readout; retained functions
are unchanged. There are a fixed number $L$ of original discarded
factors, so the integrand is an average of $2^L$ such branches.
All direction laws, stability events and copy counts below depend only
on the readouts and the stated tests, not on their values. Thus every
branch has the same retained-cube bound and the same exponent $2^J$.
Apply the argument below to each branch and then Jensen before taking
the final root. It therefore suffices to treat unit-modulus discarded
factors; equality of their complete readouts then gives exact cancellation.

Put $M=\lfloor Q^{F_2/2}\rfloor$.  The geometric sum and the slope tests
give character means $O(Q^{-100dF_1})$ for a uniform variable on $[M]$
or $[T]$.  Fej\'er enlargement of boxes therefore gives discrepancy
$O(Q^{-100d})$ on the ordinary $d$-tori and $O(Q^{-F_1/2})$ on the
central $(d-1)$-torus, uniformly after translation.

For a discarded ordinary window weight $p\in[M]$ by a smooth density,
periodized by the embedding lattice, supported in a box of physical
width $Q^{-5/4}$ and stable widths $Q^{-\eta_*}$.  Normalize it to
Haar mass one before evaluating it at $pw_{h+u_0}v_i$.
Its Fourier coefficient at $k$ is
$O_a((1+\max_\sigma u_\sigma|\xi(k)^\sigma|)^{-a})$.
A disjoint-ball count in the fixed dual lattice gives
$O(L^dQ^{5/4+(d-1)\eta_*})$ rows with the maximum at most $L$.
Its absolute Fourier sum is $O(Q^2)$, and, taking
$a=\lceil100(d+1)/\eta_*\rceil$, its tail outside the anisotropic
range in Lemma~\ref{c:pisot-separation}(2) is $O(Q^{-20})$.
For the central factor use instead coordinate widths $Q^{-B_1}$.
Its Fourier mass is $O(Q^{(d-1)B_1})$ and its tail beyond $Q^{F_1}$
is $O(Q^{-20})$.  The individual tests show that both evaluated weights
have mean $1+O(Q^{-20})$; the mixed tests give target-character means
$O(Q^{-20})$.  After normalization, independent $p,p'$ satisfy
\[
 \begin{array}{ll}
 (p-p')w_{h+u_0}v_i=(x,y)\pmod{\mathcal L},
       &|x|\le Q^{-5/4},\quad |y|\ll Q^{-\eta_*},\\
 \|(p-p')w_{\rm c}v_i\|\le Q^{-B_1}
       &\hbox{for a central factor},
 \end{array}
\]
and their images at $R_*$ have character means $O(Q^{-5})$
through $Q^{\eta_*}$.

In an ordinary window seek a marker with
$h\le l$, $l+J_0\le h+u_0$.  Lemma~\ref{c:separated-trials} and the
individual Fourier estimates give a missing-marker probability
$O(Q^{-c_2})$.  At a hit, the physical change between the paired points
is $O(Q^{-5/4+1/10}+N^{-5}Q^{1/10})$ and the stable change is
$O(Q^{-\eta_*}+N^{-5})$.  Both remain in the marker chart.
The digits through $h-W$ have $O(Q^{1.1})$ horizontal cutting planes
there.  Strips of width $Q^{-1.13}$ contain every possible change and
have total measure $O(Q^{-.03})$.  Pull them back to height $h+u_0$
and cover them by boxes of denominator $\lceil Q^5\rceil$.
The forward integral matrix enlarges physical distances by at most
$Q^{.1}$, the grid error is $O(Q^{-4.9})$, and the discrepancy cost is
$O(Q^{5d-100d})$.  Summing over $O(W)$ candidate markers still gives
$O(Q^{-c_3})$, uniformly in the chosen draws and in every other fixed
shift of $t$ within \eqref{c:pisot-affine}.
For the central word, use
$w_{b_0}=N_\beta^{b_0}A^{-b_0}B w_{\rm c}$.
Its prefactor has norm $O(Q^{2(A_1+1)})$.
The paired points at any marker between $A_1W$ and $b_0$ differ by
$O(Q^{2A_1+3-B_1})$.  Pulling a marker character through $Q^3$
back to the central torus gives a nonzero row of norm at most
$Q^{2A_1+5}<Q^{F_1}$, so missing all markers again costs a power.
There are at most $O(Q^{2A_1+1})$ horizontal cuts, including in (B).
Use strips of width $Q^{-B_1/2}$.  Parametrize by
$x=w_{\rm c}v_it\in[0,1)^{d-1}$.  At height $l$, a lift is a bounded
point plus $N_\beta^{b_0}A^{-l}Bx$.  Its norm is
$O(Q^{2(A_1+1)})$, and its first column has physical component at least
a constant times $Q^{-(A_1+1)}$.  There are
$O(Q^{2d(A_1+1)})$ possible lattice translates in the chart.
Slicing in the first variable bounds each preimage strip by
$O(Q^{A_1+1-B_1/2})$.  A central grid of denominator $\lceil Q^{B_1}\rceil$
enlarges it by less than its width and costs
$O(Q^{(d-1)B_1-F_1/2})$ per strip.  The product of these bounds with
all cuts, translates, and marker locations is $O(Q^{-1})$.

Every prescribed fixed translate uses the same argument with its own
marker and strips.  Thus an arbitrary bounded function of these central
words is stable.

Apply the shifted Cauchy--Schwarz inequality once per discarded factor
with its independent direction law.  Across its own bit that factor
cancels outside the exceptional set, uniformly in all other fixed draws.
The endpoint cost is $O_J(M/T)$ for $J$ directions.
What remains is the retained cube.  At height $R$, its linear base can
be replaced by Haar measure with a power error: use discrepancy on a
grid of denominator $\lceil Q^{15}\rceil$, and
Lemma~\ref{c:window-reading} on the coarser grid $\lceil Q^{10}\rceil$.
The exceptional cells have power-small measure; the finer boxes near
coarser grid faces cost $O(Q^{-5})$, including the $N^{-5}$ error.
This is uniform in all offsets and draws.

Lift the new Haar base to the solenoid.  Lift each direction measurably
using its compatible coordinates below $R$ and any successive preimages
above $R$; no inverse on a torus is used.  At $R_*$ it is exactly the
target direction already estimated.  All hypotheses of
Theorem~\ref{c:cube}, respectively Theorem~\ref{c:matrix-cube}, now hold:
the directions are independent given the data, their fixed marginal
character estimates hold, and the offset measures have the stated
unconditioned domination.  Those lemmas bound the integrated cube.
Taking the fixed $2^J$-th root and using H\"older over the bounded data
mass proves the assertion.
\end{proof}
Theorems~\ref{c:cube} and~\ref{c:matrix-cube} enter only in the last step of
this proof. Any other bound for the retained cube can be used there, and then
also in Theorem~\ref{c:pisot-local}.

\begin{theorem}[Four-test local theorem for Pisot words]\label{c:pisot-local}
Use case (P) or (B), a fixed degree $s$, a finite set $S$, and $g=1$ or $2$
groups of polynomials $P_{ij}$ with common leading coefficient $C_i$.
Let $L_*>2+\nu^{-1}$ and $m=\lceil L_*\log_QN\rceil$.
In addition to the lower factors above, allow arbitrary bounded grid
functions of denominator $\lceil Q^{10}\rceil$ at the upper coordinates
\[
 q_b(z)=\beta^{-b}z\omega_c,\quad b=(r+1)W,\ H<r\le m,
\]
and, only in (B),
\[
 q_b(z)=(0,zA_s^{-b}1'),\quad b=-(r-1)W,\ H_-\le r\le m .
\]
At integer inputs the latter coordinate equals $p_b(z)$ by adding the
lattice element $z\beta^{-b}$.  Set
$\alpha_*=\beta^{-R_*}\omega_c$.
Take a measure of bounded mass on these data and velocities $v_i$.
Require the following four tests.
\begin{enumerate}
\item Every upper label satisfies \eqref{c:upper-root}.
\item For every $|z|\le2N^2$, $|t|\le3T$, the arguments are nonnegative
integers and \eqref{c:pisot-affine} holds for
$v(t)=P_{ij}(z+d_{\rm st}t)$ with the same $v_i$ throughout group $i$.
\item All slope tests preceding Lemma~\ref{c:pisot-lower-elimination}
hold outside a data set of mass $O(Q^{-1})$.
\item For $j\ne j_*$, the law, including a uniform
$x\in[\lfloor N^2\rfloor]$, of
$\alpha_*(P_{gj}(x)-P_{gj_*}(x))$ has the domination required in
Lemma~\ref{c:pisot-lower-elimination}, on arbitrary Borel events.
\end{enumerate}
For sufficiently small fixed $\epsilon>0$, the integrated absolute
$(x,t)$-mean of the product, with any real polynomial twist of fixed
degree, is $O(Q^{-c_4\|D\theta_{j_*}\|^2})$ for scalar digit characters
and $O(Q^{-c_4})$ if a retained centered automaton entry is used.
\end{theorem}
\begin{proof}
On each upper list, $q_b=A^{b'-b}q_{b'}$ for $b'\ge b$, also on real
inputs.  On the negative list the largest torus index corresponds to
the smallest $r$.  This order gives integral forward maps, with the
band norm required in Lemma~\ref{c:upper-tree}; it uses no inverse on
torus points. The total normalized height of the two lists
is at most $2L_*+4$ for large $N$. Apply that lemma with this
enlarged fixed height bound, choosing its tree before $\epsilon$.
It removes the upper factors and the twist.
Its nonzero-copy marginals supply test 4 for those copies; the original
copies retain test 4 by undoing its insertion.  Its enlarged arguments
are all inside test 2.  Pay the mass $O(Q^{-1})$ of failed slope tests
without conditioning the offset laws, and apply
Lemma~\ref{c:pisot-lower-elimination}.  H\"older over the bounded data
mass and the fixed number of copies gives the assertion.
\end{proof}

\subsection{Polynomial sampling and the four arithmetic tests}
\label{c:arithmetic}

\begin{lemma}[The finite preperiod and its entry state]\label{c:preperiod-entry}
For an integer $v\ge0$, let $r_l(v)$ be its greedy remainder at height $l$.
There is a least $j(v)\ge0$ for which $r_{-j(v)}(v)$ is periodic under the
greedy map $T_\beta x=\beta x-\lfloor\beta x\rfloor$ with the fixed endpoint
convention.  The entry states $C(v)=r_{-j(v)}(v)$ belong to a fixed finite
set, independently of $v$.  At every nonphysical embedding,
\[
 |r_{-j}(v)^\sigma-v\beta_\sigma^j|
       \le \frac{\lfloor\beta\rfloor}{1-|\beta_\sigma|}.
\]
There is a fixed $C_\beta$ such that
$\rho^jv>2C_\beta$ implies $j<j(v)$.  For a fixed integer table
$\lambda$ on entry states define
\[
 z_\lambda(v)=\sum_{i\ge-j(v)}e_i(v)+\lambda(C(v)),
 \qquad z_+(v)=\sum_{i\ge0}e_i(v).
\]
The first score is finite even when the expansion is infinite.
\end{lemma}
\begin{proof}
Iteration gives the displayed conjugate estimate by summing a geometric
series.  The physical remainder lies in $[0,1)$ and all remainders lie
in $\mathcal O$.  Once $v\rho^j$ is bounded, all embeddings lie in a
fixed compact set.  The embedding lattice leaves only finitely many
states, so the deterministic greedy map eventually repeats.
For any periodic orbit the conjugate recurrence, iterated around its
period and then repeatedly, bounds every conjugate by the displayed
geometric constant.  Thus all periodic states form one fixed finite set.
At a conjugate of modulus $\rho$, the displayed estimate excludes such
a state while $\rho^jv>2C_\beta$, after enlarging $C_\beta$.
\end{proof}

We give a quantitative sampling statement usable with any of the
retained-cube estimates above.

\begin{proposition}[Arithmetic realization of the local tests]
\label{c:arithmetic-sampling}
Fix a degree-$s$ integer-valued polynomial $P$ with positive leading
coefficient, a finite set $S$ of distinct nonnegative integers, a
singleton if $s=1$, and arbitrary shifts $b_j\ge0$.  In case (P) or (B)
the products at $P(n+j)+b_j$ admit the local representation of
Theorem~\ref{c:pisot-local} in every Type I box and in Type II outside a
power-small proportion of multiplier pairs.  The original upper words
are replaced by their grid readings before any translation; their error
is power-small in Type I and power-small on average over Type II pairs.
The terminal words, including the entry state in (B), are constant under
all translations of size at most $Y^{3\tau}$ on the retained data.
All four tests hold for one positive measure of total mass at most two.
The proof gives the row-independence statement
\eqref{c:row-independence} and the weighted reserve law
\eqref{c:reserved-row-law}, uniformly in all shifts.
\end{proposition}

\begin{proof}
Write $A_0$ for the leading coefficient of $P$, and $B_0=s!$.
Choose, before all local parameters,
\[
 \begin{gathered}
 A_2=1000A_1(s+1),\quad K_0=10^8(d+1)^3A_2(s+1)^6\,4^s,\quad
 \tau=\frac1{100(s+1)},\quad \zeta_1=\tau K_0^{-12},\\
 b=\frac{\zeta_1}{10^4(s+1)},\quad \zeta_2=b\zeta_1,\quad
 \delta=b/10,\quad L_*=\frac{100A_1(s+2)}{b\zeta_2},\quad
 \upsilon=\frac1{10^7(d+1)(s+1)2^s}.
 \end{gathered}
\]
Put $d_*=\min(\delta,b\zeta_2/100)$.  In (B) choose the constant
$\eta'$ in \eqref{c:negative-frequency} for
$\delta'=\delta\log(1/\rho)/(10s)$.  Take
\[
 0<\chi<
 \min\left(\frac{d_*}{10^5(d+1)2^s},
            \frac{\eta'b\zeta_2}{100(1+\log(1/\rho))}\right).
\]
In (P) omit the second restriction.  Choose $\epsilon$ satisfying all
local requirements and $\epsilon<\chi/(10^5F_2)$.

In Type I use $g=1$, $m_1\le X^{2b}$ and $Y=X/m_1$.
In Type II use $g=2$, $m_1,m_2\in[M,2M)$,
$M,Y>X^b/2$, and $X/4<MY<2X$; both orientations are allowed.
Put $N=Y^{\zeta_g}$, $U=\lfloor Y^{2\tau}\rfloor$ and
\[
 R_{ij}(y)=P(m_iy+j)+b_j,\qquad C_i=A_0m_i^s .
\]
Then $Y^\tau,U\ge N^{K_0^{11}}$, also $M\ge N^{K_0^{11}}$
in Type II, and $m_1^s\le N^{1/1000}$ in Type I.
All constants are independent of the absolute size of the shifts.

\paragraph{Terminal words and the order of replacement.}
Set
\[
 J_+=\left\lfloor\frac{(s-\delta)\log X}{W\log\beta}\right\rfloor-2,
 \qquad
 J_-=\left\lfloor\frac{(s-\delta)\log X}{W\log(1/\rho)}\right\rfloor-2 .
\]
The positive upper words use $H<r\le J_+$ and
$p_{(r+1)W}$.  The negative ones in (B) use $H_-\le r<J_-$,
word $[-(r+1)W,-rW)$, and $p_{-(r-1)W}$.
The choices ensure these labels are among the local upper labels.

On $[Y/2,3Y]$ every $R_{ij}$ is eventually increasing, is at least a
constant times $X^s$, and has variation $O(X^s)$, uniformly in $b_j$.
The digits from $J_+W$ upward are constant on real intervals of length
at least $c_{\min}\beta^{J_+W}$.  There are therefore
$O(1+X^\delta Q^3)$ changes, even for an arbitrarily large shift.

In (B) let $h=-J_-W$.  Since $\rho^{-h}R_{ij}(y)\gg X^\delta$,
Lemma~\ref{c:preperiod-entry} places the first periodic state below $h$.
Read the remaining negative digits and entry label using the grid on
$p_{h+W}(v)$ together with the real index vector
$\lfloor Q^5vA_s^{-h}1'\rfloor$, componentwise.
Every component is monotone and changes at most
$O(1+X^\delta Q^8)$ times, independently of its absolute value.
To justify the reading, seek a marker between $h$ and $h+W$.
A grid representative with an intermediate marker gives all
points the same outer chart and lifts $(-r_l,y_l)$ to error $O(Q^{-9})$.
The extra vector recovers $vA_s^{-l}1'$ to error $O(Q^{-4})$.
Since $r_l'=vA_s^{-l}1'-y_l$, the nearest embedding-lattice point
recovers $r_l$ exactly.  Greedy iteration then recovers the digits down
to the first periodic state and its entry label.  Assign arbitrary
bounded values on failed readings.  A failed grid box is contained in
the set with no inner marker, of measure $O(Q^{-c_0})$ by
Lemma~\ref{c:separated-trials}; this exceptional set does not depend on
the extra index vector.

Before translating, the coordinate $p_{b'}(R_{1j}(y)/c)$ has box
discrepancy $O(X^{-2\chi})$ in Type I.  In Type II first establish this
on all integers $w\in[X/4,8X]$ for $P(w+j)+b_j$.
For a row $0<|k|\le X^{6\chi}$ its leading coefficient is
\[
 a=A_0m'^s
 \begin{cases}
 -\beta^{-b'}\xi(k)/c,&b'>0,\\
 \displaystyle\sum_{\sigma\ne1}\xi(k)^\sigma\beta_\sigma^{-b'},
      &b'<0,
 \end{cases}
\]
where $m'=m_1$ or $1$, respectively, and $c=1$ in the second line.
The norm bound in the first case and \eqref{c:negative-frequency} in the
second give, with $Y'=X/m'$,
\[
 |a|\ll m'^sX^{6\chi}/N,\qquad (Y')^s|a|\gg X^{\delta/2}.
\]
For the negative case,
$\log N/\log(1/\rho)\le-b'\le(s-\delta)\log X/\log(1/\rho)$,
so the frequency range and the loss $e^{-\delta'(-b')}\ge X^{-\delta/10}$
are within that lemma.  Also $X^{d_*/4}|a|=o(1)$.
A Dirichlet approximant with denominator at most
$(Y')^sX^{-d_*/3}$ must have reduced denominator $q>X^{d_*/4}$:
a smaller denominator forces numerator zero by the upper bound,
contradicting the lower bound.  Its error is at most $q^{-2}$.
The rational Weyl estimate gives mean $O(X^{-100d\chi})$, since
$q^{-1}+(Y')^{-1}+q(Y')^{-s}\ll X^{-d_*/4}$.
For $s=1$ the same conclusion follows from the geometric sum.
Fej\'er approximation through $X^{6\chi}$ proves the discrepancy claim.

Let $0<\delta_3<\min(1,c_0,c_1)$, where $c_1$ is the exponent in
Lemma~\ref{c:window-reading}.  The union of bad grid boxes therefore
has sample proportion
$O(Q^{-\delta_3}+Q^{10d}X^{-2\chi})=O(Q^{-\delta_3})$.
In Type II, the number of representations of $w=m_iy$ is $O_\xi(X^\xi)$
for every $\xi>0$.  This divisor bound follows by using
$e+1\le p^{e\xi}$ for $p\ge2^{1/\xi}$ and a fixed factor for each
of the finitely many smaller primes.  Take
$\xi=b\zeta_2\epsilon\delta_3/4$.
Since $Q\gg X^{b\zeta_2\epsilon/2}$, the affected pairs $(m_i,y)$
number $O(MYQ^{-\delta_3/2})$.  Summing over the other multiplier
gives the needed average over Type II pairs.  This argument bounds the
full-interval error count, so it remains valid after taking the supremum
over a subinterval for each pair.

For each terminal change delete the $y$ within $2Y^{3\tau}$ of it.
The proportion removed is
$O(X^\delta Q^8Y^{3\tau-1})=O(N^{-2})$.
On the retained set the positive terminal word and the negative real
index vector are constant under all ensuing translations.
The negative terminal grid remains an upper grid factor with that frozen
index.  Unused upper labels are assigned the constant value one.

\paragraph{Parameters shared by the row and weight calculation.}
The row-independence and positive-weight arguments below use only a vector
$\alpha\in\R^r$ with $\|k\cdot\alpha\|_{\T}\gg|k|^{-r}$,
the displayed row families, and the following bounds:
\[
 \begin{gathered}
 A\ge20,\quad B\ge1,\quad
 K\ge10^6(r+1)(A+B+s+1)(s+1)^3 4^s,\\
 Y,U\ge N^{K^{11}},\quad M\ge N^{K^{11}}\ \hbox{in Type II},\\
 1\le D\le N^2,\quad1\le T\le N,\quad
              N^K(N^2+DUT)/Y\ll N^{-2}.
 \end{gathered}
\]
In those two arguments interpret $d-1,A_2,20A_1,K_0,D_*$ as
$r,A,B,K,D$, respectively. The tent widths are $N^{-Aj_R}$ and the
reserved-character range is $N^B$. No other relation among these
parameters is used. Each scalar component of a vector row is a separate
row. Table~\ref{c:row-parameter-table} records all three applications;
the first is used here.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.17\linewidth}p{.77\linewidth}@{}}
\toprule
Application & Parameters in the common row and weight calculation\\
\midrule
Pisot (P)/(B) &
$r=d-1$, $\alpha=(\beta,\ldots,\beta^{d-1})$,
$A=A_2$, $B=20A_1$, $K=K_0$;
$D=B_0L_0N_\beta^{M_0}$, $T=\lceil Q^{F_2}\rceil$.\\
Ostrowski &
$r=1$, $\alpha$ replaced by $\alpha/s!$,
$A=100$, $B=4$, $K=10^8(s+1)^6 4^s$;
$D=1$, $T=\lceil Q^{10000}\rceil$.\\
Quadratic pairs &
$r=1$, $\alpha=\beta$,
$A=A_2$, $B=20A_1$, $K=K_0$ with $d=2$;
$D=B_0L_0$, $T=\lceil Q^{F_2}\rceil$.\\
\bottomrule
\end{tabular}
\caption{The constants $A_1,A_2,K_0,F_2$ and $N=Y^{\zeta_g}$ are
those fixed in the corresponding sampling proposition. In every row
$U=\lfloor Y^{2\tau}\rfloor$ and $\tau=1/(100(s+1))$.
The system-specific root, affine, slope and offset checks remain below
in the respective proofs.}
\label{c:row-parameter-table}
\end{table}

\paragraph{Independence of the finite polynomial rows.}
For a nonzero integral row $k$ of length $d-1$,
$\|k\alpha\|\gg|k|^{1-d}$ by the algebraic norm after subtracting a
nearest integer.  Consider the vector rows
\[
 \mathcal B_1=\{\alpha y^r:0\le r<s\},\qquad
 \mathcal B_2=\{\alpha m_i^ly^r:
                  i=1,2,\ 1\le l\le s,\ 0\le r<l\}.
\]
Their orders are $s-r$ and $l-r$, respectively.
Reserve the degree $s-1$ row of each group, denoted $R_i^*$.
Every scalar component of every other row is constrained.
For every Type I multiplier and for all except $O(N^{-2})$ of the
proportion of Type II pairs, simultaneously
\begin{equation}\label{c:row-independence}
 \left\|\sum_{R\in\mathcal B_g} f_RR(y)\right\|\ge N^{-K_0^4}
 \quad(0<\max_R|f_R|\le N^{K_0^2},\ f_R\in\Z)
\end{equation}
off $O(YN^{-10K_0})$ integers $y$.

Here are both stages of the verification.  For Type II first impose
\[
 \left\|\sum_{i,l} a_{il}\cdot\alpha\,m_i^l\right\|
       \ge N^{-K_0^6}
 \quad(0<\max|a_{il}|\le N^{K_0^4}),
\]
where the $a_{il}$ are integral rows.  Vary a multiplier with a nonzero
vector polynomial, keeping the other fixed.  At frequencies through
$N^{K_0^6}$ and differences through $N^{K_0^7}$, the norm bound makes
the leading distance at least $N^{-K_0^9}$, since
$(d-1)(K_0^4+K_0^6+sK_0^7+1)<K_0^9$.
The Weyl or geometric estimate on length $M\ge N^{K_0^{11}}$
gives means $O(N^{-4K_0^6})$ and arc discrepancy
$O(N^{-K_0^6/2})$.  This absorbs the union over at most
$(3N^{K_0^4})^{2s(d-1)}$ arrays.  The same discrepancy also imposes
the lower bound $N^{-K_0^4}$ for the smaller arrays through $N^{K_0^2}$;
these include the degree-zero rows in \eqref{c:row-independence}.
For a highest occupied degree $r>0$, test in $y$ at frequencies through
$N^{K_0^3}$ and differences through $N^{K_0^{7/2}}$.
The resulting arrays are within $N^{K_0^4}$, because
$K_0^2+K_0^3+sK_0^{7/2}+1<K_0^4$, so their leading distances are at least
$N^{-K_0^6}$.  In Type I the same bound follows directly from the norm.
The interval length $Y\ge N^{K_0^{11}}$ gives means
$O(N^{-4K_0^3})$ and discrepancy $O(N^{-K_0^3/2})$.
A union over $(3N^{K_0^2})^{2(d-1)(s+1)^2}$ arrays proves
\eqref{c:row-independence}.  Fixed rational denominators in the rows
are absorbed by the constants and by increasing $K_0$ once.

\paragraph{The root test and the original offsets.}
At an upper index $b'$ the expression in \eqref{c:upper-root} is
\[
 A_0m_i^s kq_{b'}(1)+A_0m_g^s\beta^{-R_*}\ell\omega_c .
\]
Before its multiplier the upper term is $O(N^{-1+\upsilon})$.
The target term is between a constant times
$N^{-.21-(d-1)\upsilon}$ and a constant times $N^{-.19+\upsilon}$.
In Type I the multiplier is at most $N^{1/1000}$; the sum is small in
absolute value and the target dominates, proving the root test.
In Type II vary $m_g$.  At frequencies through $N^{20d\upsilon}$
and differences through $N^{1/(100s)}$, the final leading coefficient
has absolute value between $N^{-.23}$ and $N^{-.16}$, even if $i=g$.
The factorial and the other multipliers have size at most $N^{.02}$.
Weyl differencing or a geometric sum gives means $O(N^{-100d\upsilon})$
and discrepancy $O(N^{-10d\upsilon})$.  The forbidden arc has length
$2N^{-1/2}$; the union over $O(N^{2d\upsilon})$ tests excludes at most
$O(N^{-5d\upsilon})$ of the pairs.

For $j\ne j_*$ we have $s\ge2$ and the leading coefficient of
$\ell\alpha_*(R_{gj}(y)-R_{gj_*}(y))$, of degree $s-1$, is
\[
 sA_0(j-j_*)m_g^{s-1}\beta^{-R_*}\ell\omega_c .
\]
Require its multiples by $1\le u\le N^\upsilon$ to have distance at least
$N^{-1/2}$ for every $0<|\ell|\le Q^{\eta_*}$.
In Type I its small absolute size and the norm bound prove this directly.
In Type II vary $m_g$ as above, now at degree $s-1$.
Even with the extra $u$, the final leading coefficient remains between
$N^{-.24}$ and $N^{-.15}$.  The discrepancy and the union cost another
$O(N^{-5d\upsilon})$ of the pairs.
Differencing in $y$ through $N^{\upsilon/(2s)}$ uses combined multipliers
at most $N^\upsilon$ and gives character means
$O(N^{-\upsilon/(2s2^{s-2})})=O(Q^{-10})$ on the whole $[Y,2Y)$.
For $s=2$ this is a geometric sum.  The shifts $b_j$ affect only the
constant term.  The resulting marginal law is therefore uniform in them.

\paragraph{A positive weight which preserves the reserved rows.}
Put
\[
 \begin{gathered}
 D_*=B_0L_0N_\beta^{M_0},\quad d_{\rm st}=D_*u,\quad
 \rho_R=N^{-A_2j_R},\\
 \mathcal W(y,u)=
 \prod_{R\ {\rm constrained}}\prod_{k=1}^{j_R}
       \rho_R^{-1}(1-\|R(y)u^k\|/\rho_R)_+ .
 \end{gathered}
\]
The product includes every scalar constrained row of order $j_R$.
Let $\mathcal W_2$ use doubled radii, also in its normalization.
Both weights have supremum at most $N^{K_0}$, and $D_*\le N^2$ eventually.
At every $y$ satisfying \eqref{c:row-independence}, for either weight and
all integral reserved-row arrays with $\max|a_i|\le N^{20A_1}$,
\begin{equation}\label{c:reserved-row-law}
 \E_{u\in[U]}\mathcal W(y,u)
        \e\left(u\sum_i a_iR_i^*(y)\right)
       =\ind_{\boldsymbol a=0}+O(N^{-20K_0}).
\end{equation}
Expand the normalized tents through $N^{100K_0}$.
Their total absolute Fourier mass is at most $N^{K_0}$ and the product
tail is $O_s(N^{K_0+A_2s-100K_0})$.
Unless all coefficients vanish, the highest occupied power of $u$ is a
nonzero integral combination of distinct rows.  Multiplication by a
factorial and at most $s-1$ differences through $N^{1000K_0 2^s}$ keeps
the array within $N^{K_0^2}$.  The leading distance from
\eqref{c:row-independence} and $U\ge N^{K_0^{11}}$ give means
$O(N^{-200K_0})$.  This proves \eqref{c:reserved-row-law}.

For $w=x+D_*ut$, $x\in[\lfloor N^2\rfloor]$, $t\in[T]$, one has
$|w|\le Y^{3\tau}$.  On the support of either $\mathcal W(y,u)$ or
$\mathcal W(y+w,u)$,
\[
 \|(R(y+w)-R(y))u^k\|\ll N^{-10}\rho_R
                 \quad(1\le k\le j_R).
\]
To see this from $y$, expand a divided derivative of order $l$.
It is an integer multiple of a constrained row of order $j_R+l$.
In $w^l$ a term with $x^{l-i}(D_*t)^i$ uses $u^{k+i}$, where
$k+i\le j_R+l$, and has bound
$O_s(N^{3l}\rho_RN^{-A_2l})$.  From $y+w$ use $-x,-t$.
Thus every unnormalized doubled tent at $y$ is at least $1/3$
whenever either original product is nonzero.  Lipschitz continuity
and telescoping give
\[
 |\mathcal W(y+w,u)-\mathcal W(y,u)|
          \ll N^{-10}\mathcal W_2(y,u).
\]
For any $|F|\le1$ defined on the enlarged interval and any
$J\subset[Y,2Y)$, it follows that
\begin{equation}\label{c:weighted-translation}
 \frac1Y\sum_{y\in J}F(y)
  =\frac1Y\sum_{y\in J}^{*}\E_{u\in[U]}\mathcal W(y,u)
       \E_{x,t}F(y+x+D_*ut)+O(N^{-2}).
\end{equation}
Indeed first insert the mean weight by \eqref{c:reserved-row-law};
translate the entire weighted product, not just $F$; pay endpoint cost
$O(N^{K_0}Y^{3\tau-1})$; and use the preceding difference bound and the
mean of $\mathcal W_2$.  For fixed $u,x,t$, each of the sets where $y$ or $y+x+D_*ut$
is a bad row has $O(YN^{-10K_0})$ points, so each costs
$O(N^{K_0}N^{-10K_0})$.  The star also removes terminal changes;
their cost is $O(N^{-2})$ because the mean weight is bounded at each
retained $y$.  The resulting positive measure on $(y,u)$,
of mass $\mathcal W(y,u)/(YU)$, has total mass at most two.
For the local theorem omit $u=0$ if $[U]$ includes it:
its mass is at most $N^{K_0}/U=O(N^{-20K_0})$, so
$d_{\rm st}=D_*u>0$ exactly. In degree one the constrained product
is empty and $\mathcal W=1$. The translation bounds used here are
$D_*\le N^2$, $T\le N$ and
$N^{K_0}(N^2+D_*UT)/Y\ll N^{K_0}Y^{3\tau-1}\ll N^{-2}$.

\paragraph{The affine and slope tests for this same measure.}
For the local theorem put $P_{ij}(z)=R_{ij}(y+z)$ and
\[
 v_i=sB_0A_0m_i^s\alpha y^{s-1}u\pmod1 .
\]
Expand $B_0P(x+j)=\sum_l A_{jl}x^l$ with integral coefficients,
$A_{js}=B_0A_0$.  In the difference at height $b'$ the rational part
of $\omega_c=(A'+B\alpha)/L_0$ vanishes modulo one, since
$N_\beta^{M_0}A^{-b'}$ is integral.  The other terms, up to fixed
integer factors, are
\[
 w_{b'}D_*^{k-1}\alpha m_i^ly^ru^kz^{l-r-k}t^k
       \quad(1\le k\le l-r,\quad0\le r<l\le s).
\]
The term $r=s-1$ is exactly $w_{b'}v_it$.
Every other term is a constrained row of order $l-r$ in Type II and
$s-r$ in Type I.  In Type I the extra multiplier $m_1^l$ is at most
$N^{1/1000}$.  Thus, on the full rectangle
$|z|\le2N^2$, $|t|\le3T$, each error is at most
\[
 O(N^{10A_1+1+4(l-r)-A_2(l-r)})\le N^{-6}.
\]
This proves \eqref{c:pisot-affine}, including all negative heights.
All integer inputs there are nonnegative for large $Y$, since the
translation of $y$ is $o(Y)$.  The root test depends only on the already
checked leading coefficients, hence remains valid on these data.

Each slope test is $u\sum_i a_iR_i^*(y)$ for a nonzero integral array,
by Lemma~\ref{c:pisot-separation}.  The extra factor is $sB_0A_0$ in
Type II and $sB_0A_0m_1^s$ in Type I.
Even after frequencies through $Q^{30dF_1}$, the arrays have norm at most
$N^{20A_1}$.  Equation~\eqref{c:reserved-row-law} gives means
$O(N^{-20K_0})$ and discrepancy
$O(Q^{-15dF_1}+Q^{30dF_1}N^{-20K_0})$.
The forbidden arcs have length $2Q^{-10dF_1}$ and there are
$O(Q^{2dF_1})$ tests.  Their union has mass $O(Q^{-1})$.

For an original offset and a fixed $x$, \eqref{c:reserved-row-law}
dominates the measure of every event by twice its unweighted measure
over the full $y$ interval, up to $O(N^{-20K_0})$.
Translating that interval by $x$ changes this bound by $O(N^2/Y)$,
independently of the event.  The original-offset calculation above
supplies the Fourier-good probability required by test 4, also after
averaging in $x$.  We have not conditioned on passing any slope test.
When $s=1$, the set $S$ is a singleton and this fourth test is empty.
This completes the proof of every asserted local hypothesis.
\end{proof}

\begin{theorem}[Uniform Pisot digit characters]\label{c:pisot-character}
In case (P) use $z(v)=z_+(v/c)$, where $z_+(t)$ denotes the sum of its
nonnegative greedy digits.  In case (B) use either $z_+(v)$ or
$z_\lambda(v)$ from Lemma~\ref{c:preperiod-entry}.
For a fixed integer-valued polynomial $P$ of degree $s\ge1$ with positive
leading coefficient and a fixed nonempty $S\subset\Z_{\ge0}$, assume
$|S|=1$ if $s=1$.  There is $c_2>0$ such that, for
$h\in\{1,\mu,\Liou,\Lambda,\ind_{\rm prime}\}$,
\begin{equation}\label{c:pisot-character-bound}
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
 h(n)\e\left(Q_0(n)+\sum_{j\in S}\theta_jz(P(n+j)+b_j)\right)\right|
 \ll X\log^6(2X)\,X^{-c_2\max_{j\in S}\|D\theta_j\|^2}.
\end{equation}
This holds uniformly for intervals $I\subset[1,X]$, one arithmetic
progression $\mathcal P$, independent integer shifts $b_j\ge0$, real
$\theta_j$, and real polynomials $Q_0$ of any fixed maximum degree.
The exponent is independent of the entry table $\lambda$; its values
only affect terminal factors of modulus one.  In case (B) the threshold
may be ineffective.
\end{theorem}
\begin{proof}
Work first on a dyadic interval and enlarge the twist degree bound to
at least one.  Put
$f(n)=\e(Q_0(n)+\sum_j\theta_jz(P(n+j)+b_j))$.
Apply \eqref{c:weighted-translation} to the grid version of
$F(y)=\prod_i\mathcal C^{i-1}f(m_iy)$.
Choose $j_*$ maximizing $\|D\theta_j\|$ before drawing any data.
The terminal factors are constant under the translations; their bounded
values may be taken outside the local absolute mean.  Every lower
factor is the digit word, and every upper factor is the specified
grid reading, including the negative terminal grid.  The twist becomes
$\sum_i(-1)^{i-1}Q_0(m_i(y+z))$.
Proposition~\ref{c:arithmetic-sampling} checks all four tests, including
the unused upper heights, for this same positive measure.
Theorem~\ref{c:pisot-local} therefore supplies the local saving.

Writing $\Theta=\max_j\|D\theta_j\|^2$, and taking the minimum of the
fixed exponents for both group counts, we obtain some $\sigma>0$ with
\[
 \begin{split}
 \sup_{J\subset[Y,2Y)}
       \left|\sum_{y\in J}f(m_1y)\right|&\ll YN^{-\sigma\Theta},\\
 \sum_{m_1,m_2\in[M,2M)}
       \sup_{J\subset[Y,2Y)}
       \left|\sum_{y\in J}f(m_1y)\overline{f(m_2y)}\right|
       &\ll M^2YN^{-\sigma\Theta}.
 \end{split}
\]
The second supremum is legitimate because every replacement error was
bounded by its full-interval count before translation.
Take $U_{\rm ar}=X^b$ and
$E=X^{-b\zeta_2\sigma\Theta/8}$.
Then $1\le U_{\rm ar}\le X^{1/4}$, $X^{-1/4}\le E\le1$,
and $N\ge X^{b\zeta_2/2}$ makes the displayed estimates the Type I
bound with $E$ and the squared Type II bound with $E^2$.
Lemmas~\ref{a:l2-bilinear} and \ref{a:weight-transfer} give
$O(XE\log^6(2X))$ for each listed weight.
An arithmetic progression is inserted by its finite linear Fourier
expansion, whose absolute coefficient sum is one.
Summing the dyadic intervals, reducing the exponent below $1/4$ first,
proves \eqref{c:pisot-character-bound}.
\end{proof}

\begin{corollary}[The exact residual obstruction]\label{c:preperiod-residue}
Put $g_0=(m,D)$.  For integer or prime starts, any fixed word of residues
of the scores in Theorem~\ref{c:pisot-character} has count
\[
 \left(\frac{g_0}{m}\right)^{|S|}
 \#\{n:\ z(P(n+j)+b_j)\equiv a_j\pmod{g_0}\ \ (j\in S)\}
       +O_m(X^{1-c_m}).
\]
The same formula holds with $\Lambda$ weights and with a fixed interval
or progression.  In case (B), if
$\operatorname{ev}:\mathcal O\to\Z/D\Z$ sends $\beta$ to $1$, then
\[
 z_\lambda(v)\equiv v+\lambda(C(v))-\operatorname{ev}(C(v))\pmod D .
\]
\end{corollary}
\begin{proof}
Finite Fourier inversion leaves only frequencies $k/m$ for which
$m\mid Dk$; all other terms have a fixed power saving in
\eqref{c:pisot-character-bound}.  These surviving frequencies are exactly
the Fourier expansion of the smaller residue indicator, with prefactor
$(g_0/m)^{|S|}$.  Finally
$C(v)=\beta^{j(v)}v-\sum_{i\ge-j(v)}e_i(v)\beta^{i+j(v)}$.
Evaluation at $\beta=1$ is well defined modulo $f(1)$ and gives the
displayed formula.  The state term cannot in general be omitted.
\end{proof}

\subsection{The radix-point residue and its common-torus law}
\label{c:radix}

\begin{proposition}[Explicit positive-digit resonance]\label{c:pisot-resonance}
For $z_+(v)$ with integer $v$, the residual probabilities in
Corollary~\ref{c:preperiod-residue} have the following finite formula.
Choose $A_3=1000(d+1)(s+1)2^s$, $R=(A_3+1)w$, $H=\beta^w$,
and use $D_0=D,c=1$ in Lemma~\ref{c:ray-tori}.
At $x=p_R(v/D)$ seek the first marker between $A_3w$ and $R$.
On success put
\[
 Z_w(x)=\sum_{0\le i<l}e_i(v)+
   \operatorname{ev}\bigl((-r_l,y_l)-DA^{R-l}\widetilde x\bigr)
                  \pmod D ,
\]
where the lattice vector in parentheses is identified with $\mathcal O$;
put $Z_w=0$ on failure.  This is a finite piecewise-constant reading of
$x$ and agrees with $z_+(v)\pmod D$ on success.

Let $B=s!$, $M=C_{\beta,1}DN_\beta^R$, $T=BM$, and let $x_{j,u}(t)$
be \eqref{c:common-torus}.  For $g_0\mid D$ and a target word $a_j$ define
\[
 H_{w,u}(\boldsymbol a)=
 \Pr_{t\in(\T^{d-1})^s}
       \{Z_w(x_{j,u}(t))\equiv a_j\pmod{g_0}\quad(j\in S)\}.
\]
For $w=\lfloor\epsilon\log_\beta X\rfloor$ with sufficiently small
fixed $\epsilon>0$, on either the integer or prime sample,
\begin{equation}\label{c:pisot-resonance-formula}
 \Pr_X\{z_+(P(n+j)+b_j)\equiv a_j\pmod{g_0}\ (j\in S)\}
  =\sum_{u\bmod T}\Pr_X(n\equiv u\bmod T)H_{w,u}(\boldsymbol a)
      +O(X^{-c_3}).
\end{equation}
All coefficients are volumes of finite unions and intersections of
polyhedra.  They use one common torus, not independent coordinates for
the positions.  Replacing the class probabilities by $1/T$ for integers
or by $\ind_{(u,T)=1}/\varphi(T)$ for primes defines quantities converging
uniformly in all $b_j$ as $w\to\infty$, with error $O(H^{-c_4})$.
The laws at polynomial inputs converge to those limits with a power error for integers
and, using Dirichlet GRH, a power error for primes.  For $P(n)=n$ the one-position integer limit is
uniform modulo every fixed modulus.
\end{proposition}
\begin{proof}
Lemma~\ref{c:quotient-lift} with $D_0=D$ gives the high word modulo
$D\mathcal O$.  Evaluation at $\beta=1$ counts its digits modulo $D$,
so the displayed reading is exact.  A different real lift changes it by
an element of $D\mathcal O$.  The lower digits are read by greedy iteration
of the affine remainder with the specified half-open convention.
If a fixed finite set of translates $v+j$ is also requested, then
$r_l+j\beta^{-l}<c_{\min}$ for large $w$; they have the same high word.
Their integer digit-sum differences are therefore read by the same
coordinate.  This argument does not exclude inputs on greedy cuts.

The proof of Lemma~\ref{c:marker-failure}, with just the first marker
test, bounds integer failures by $O(XH^{-c_4})$, uniformly for
$H\le X^{1/(100(A_3+1))}$ and also for fixed sufficiently large $w$.
For primes at growing $w$ multiply this bound by $O(\log X)$ after
normalization.  At fixed $w$ the prime upper limit has the same
$O(H^{-c_4})$ bound by its fixed-scale Fourier proof.
Lemma~\ref{c:ray-tori} gives at most $H^C$ hyperplanes for the readings,
and Lemma~\ref{c:table-modes} evaluates them.  This proves
\eqref{c:pisot-resonance-formula}; the same argument at fixed $w$
has normalized upper-limit error $O(H^{-c_4})$.

At fixed $w$, the elementary class count and the prime number theorem
on fixed progressions replace the class weights by the stated ones.
Comparing two values $w,w'$ with the same sample and then taking an
upper limit gives
\[
 |H_w(\boldsymbol a)-H_{w'}(\boldsymbol a)|
       \ll \beta^{-c_4w}+\beta^{-c_4w'}
\]
uniformly in the shifts.  This proves the claimed uniform limits.
For integers at growing $w$ the class-count error is $O(T/X)$.
For primes, using Dirichlet GRH, take $H\asymp X^\epsilon$ and
decrease $\epsilon$ so that
$T\le X^{1/40000}$ and use Lemma~\ref{a:grh-progression}.
Prime powers cost $O(\sqrt X\log^2(2X))$; partial summation, omitting
prefixes below $\sqrt X$, transfers the estimate to unweighted primes.
The sum over $T$ classes still saves a power.

For the last assertion the one-position integer model is Haar on the
closure of $\{p_R(n/D):n\in\Z\}$.  Its surviving character rows have
$\beta^{-R}\xi(k)/D\in\Z$, hence $\xi(k)=Da\beta^R$ and
$k_0=\operatorname{Tr}(\xi(k))\in D\Z$.
It is therefore invariant under translation by $(1,1')/D$ modulo
$\mathcal L$.  This preserves the marker tests and lower digits, while
the lifted high word changes its evaluation by $-1$ modulo $D$.
Successful mass is consequently uniform modulo every divisor of $D$.
Failure mass tends to zero; Corollary~\ref{c:preperiod-residue} supplies
uniformity for the original modulus and the power error.
\end{proof}

\subsection{Integer ranks in the legal language}
\label{c:ranks}

At each reachable cap $a$ fix a positive integer multiplicity $m(a)$.
Order legal words of length $i$ lexicographically, then order their copies
$0\le b<m(a)$ at the terminal cap.  Let $G_i$ count these objects from
initial cap one.  Leading zeros preserve ranks, and
$\beta^i\le G_i\le(\max m)\beta^i/c_{\min}$.
Every nonnegative integer $v$ therefore has a unique rank object up to
leading zeros.  Write its digits $d_i(v)$, terminal cap $a(v)$ and copy
$b(v)$.  Its exact rank is
\begin{equation}\label{c:rank-value}
 v=b(v)+\sum_{i\ge0}d_i(v)G_i.
\end{equation}
At a first differing position $i$, every smaller digit returns to cap one
and accounts for exactly $G_i$ completions.  This proves the formula,
also for the relative rank of continuations from an arbitrary cap.
With one copy per cap the contribution below position $i$ is less than
$G_i$, so it is the ordinary greedy expansion in these integer place values.

The hypothesis in the following results is
\begin{equation}\label{c:rank-trace}
 G_i=\operatorname{Tr}(c\beta^i)\quad(i\ge i_0),\qquad
          c\in\mathbb Q(\beta),\quad c>0 .
\end{equation}
It is equivalent to rationality of $\sum_iG_iz^i$ with reduced denominator
$z^df(1/z)$, normalized at zero.  Distinct roots give simple partial
fractions with conjugate coefficients, and a polynomial part accounts
for finitely many initial terms; the growth bounds force $c>0$.
Conversely all conjugate coefficients of a nonzero $c$ are nonzero,
so none of these poles cancels.  This criterion is part of the hypothesis,
not a consequence of merely having a Pisot dominant root.

For a fixed integer terminal table $b_*(a,b)$ put
$z_G(v)=b_*(a(v),b(v))+\sum_i d_i(v)$.
The standard convention is $m(a)=1,b_*=0$.

\begin{lemma}[Exact rank reading from one marker]\label{c:rank-reading}
Fix $M_1\ge1$ and a finite set of integer translates $j$, all with
$v+j\ge0$.  For $R=(A_3+1)w$ seek a marker $l$ between $A_3w$ and $R$ in
$x=p_R(v/(cM_1))$, testing $M_1x$ as above.  If the test succeeds, then
for all sufficiently large $w$, independently of $v$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every translate $j$, the rank object of $v+j$ has the same high
word at $i\ge l$ as the real expansion of $v/c$; if $Y_l$ is its value,
\eqref{c:high-lift} gives $Y_l\bmod M_1\mathcal O$;
\item the number
\[
 u_l=c\beta^lr_l-\operatorname{Tr}_s(c'A_s^ly_l)
       =v-\operatorname{Tr}(c\beta^lY_l)
\]
is an integer, $0\le u_l+j<G_l$, and the rest of the object at $v+j$ is
the length-$l$ object of rank $u_l+j$ from cap one, with its terminal cap
and copy;
\item for $M_1=D$, the point $x$ determines $z_G(v)\bmod D$ and the
integers $z_G(v+j)-z_G(v)$ and $z_G(v+j)-z_+(v/c)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $Y(t)=\sum_i d_i(t)\beta^i$.  Equation~\eqref{c:rank-value} and
\eqref{c:rank-trace} give
\begin{equation}\label{c:rank-displacement}
 |Y(t)-t/c|\le C .
\end{equation}
The initial defects and copy number are bounded, and the remaining stable
contribution is at most
$\lfloor\beta\rfloor\sum_{\sigma\ne1}|c^\sigma|/(1-|\beta_\sigma|)$.
The zero-padded word is the greedy word of $Y(t)$.

At height $l+J_0$, the points for $Y(v+j)$ and $v/c$ differ only physically,
by $O(\beta^{-l-J_0})$.  They use the same marker chart for large $w$.
Its lift at $l$ changes only physically; its stable component is identical.
This is the stable image of each finite high-word value.  A nonphysical
field embedding is injective, so these algebraic high-word values agree.
Greedy uniqueness then gives equality of the high words themselves.
The high-lift identity \eqref{c:high-lift} gives their class modulo
$M_1\mathcal O$.

For $l\ge i_0$, the high contribution to the rank is
$\operatorname{Tr}(c\beta^lY_l)$, which proves the expression for $u_l$.
The lower physical endpoint of every relevant word is
$r_l+\beta^{-l}(Y(v+j)-v/c)<c_{\min}/2$.
A length-$l$ greedy cylinder from cap one has length at most $\beta^{-l}$.
Thus the cylinder of that lower word and every preceding cylinder are
wholly inside $[0,a)$ for every reachable cap $a$, when $w$ is large.
Their terminal caps are the same, since the terminal cap equals
$\beta^l$ times the cylinder length, and their multiplicities are the
same.  The relative-rank formula proves that the remaining rank is
$u_l+j$ also from cap one.  This proves its range and exact unranking.

The lifted high class evaluated at $\beta=1$ gives its digit sum modulo
$D$.  The common high sum cancels in both stated differences.
The lower real digits are obtained by greedy iteration from $r_l$.
These operations prove all the readouts, including endpoint cases.
\end{proof}

All these readings on the common torus have $H^{O(1)}$ affine cuts.
In addition to the cuts in Lemma~\ref{c:ray-tori}, use the nearest integer
to the affine value $u_l$, with the upper integer at a tie, and default
outputs outside the rank range.  Its size on each marker chart is
$O(\beta^l)$, so only $O(\beta^l)$ half-integer cuts are added.
On success with an invalid hypothetical rank, keep the lifted high class
and set the low contribution to zero.  This preserves the translation
action on residues and agrees with every valid rank.
The marker failure estimate of Lemma~\ref{c:marker-failure} applies after
the fixed rescaling $c$: its leading frequency is
$-A_0\beta^{-R}\xi(k)/c$, with exactly the same exponent bounds.
It is uniform in all shifts.

\begin{theorem}[Rank characters]\label{c:rank-character}
Under \eqref{c:rank-trace}, the bound
\eqref{c:pisot-character-bound} holds with $z_G$ in place of $z$,
with the same obstruction $D=|f(1)|$ and the same quantifiers.
In particular its residue-word law is the formula of
Corollary~\ref{c:preperiod-residue}.
\end{theorem}
\begin{proof}
Write $\Theta=\max_j\|D\theta_j\|^2$ and use the case-(P) bound for
$z_+((P(n+j)+b_j)/c)$.  Take
$w=\lfloor\epsilon\Theta\log_\beta X\rfloor$.
If $w$ is below the fixed reading threshold, $X^\Theta$ is bounded
and the trivial estimate suffices.  Otherwise, the difference between
the rank sum and the real sum is a finite reading for this $w$, by
Lemma~\ref{c:rank-reading}.  Its exponential with arbitrary $\theta_j$
is bounded by one; its magnitude as an integer need not be uniform in
$w$.  Smooth this correction on each common-torus class, using zero on
failure.  The failure and smoothing errors are
\[
 \ll X\log(2X)
       \left(H^{-c_5}+H^{-6C}+H^{(s(d-1)+1)C'}X^{-\eta_0}\right).
\]
Every remaining Fourier mode appends a real polynomial twist of degree
at most $s$ and a progression to the case-(P) character bound.
There are at most $H^{(s(d-1)+1)C'}$ modes including class multiplicities,
each with coefficient at most one.  Choose $\epsilon$ less than
$c_2/[4(s(d-1)+1)C']$, also within all reading restrictions.
Their total is bounded by a fixed smaller power
$X^{1-c_6\Theta}\log^6(2X)$, and the errors satisfy that bound too.
Finite Fourier inversion proves the residue assertion.
\end{proof}

\begin{proposition}[Rank resonance, including its arithmetic criterion]
\label{c:rank-resonance}
Use $M_1=D$ in Lemma~\ref{c:rank-reading}, and denote its extended
rank-residue reading by $Z^G_w(x)$.  In
\eqref{c:pisot-resonance-formula} replace $Z_w$ by $Z^G_w$ and take
$c$ from \eqref{c:rank-trace} in \eqref{c:common-torus}.
This gives the exact finite residual-law formula with a power error,
and the same convergence assertions as
Proposition~\ref{c:pisot-resonance}.  At $v=n+b$ the integer law is
uniform modulo every fixed modulus.

In the standard convention, if \eqref{c:rank-trace} holds from $i_0=0$,
put
\[
 H_0=\gcd_{i\ge0}(G_i-1)
     =\gcd(D,G_1-1,\ldots,G_{d-1}-1).
\]
If $(\gcd(m,D),N_\beta)=1$, and $g_1=(m,H_0)$, then at one polynomial
input $v=P(n)+b$, on integers or primes,
\begin{equation}\label{c:rank-congruence}
 \Pr_X(z_G(v)\equiv a\pmod m)
     =\frac{g_1}{m}\Pr_X(v\equiv a\pmod{g_1})+O_m(X^{-c_m}).
\end{equation}
The modulus condition is automatic for units.
\end{proposition}
\begin{proof}
The rank readout has the same hyperplane complexity and the same marker
failure estimates just proved.  Applying Lemma~\ref{c:table-modes} to
its indicator leaves its Haar volume as the constant coefficient in
each class and a power error at $H\asymp X^\epsilon$.
At fixed $H$, its normalized upper-limit error is $O(H^{-c})$.
The Cauchy comparison of two fixed scales used in
Proposition~\ref{c:pisot-resonance} proves the limits, uniformly in the
shifts; its progression estimates give the stated rates.

Translation of the cover coordinate by $(a,a')/D$, $a\in\mathcal O$,
preserves every marker and lower unranking, and subtracts
$\operatorname{ev}(a)$ from $Z^G_w$.  This also holds with the default
lower contribution, because the high class was retained.
For a linear integer input the surviving Fourier rows satisfy
$\xi(k)=jcD\beta^R$, $j\in\Z$.  Their first coordinates are
$jD G_R$ for large $R$, and so translation with $a=1$ preserves the model
law.  Uniformity on successful points, followed by the vanishing failure
mass and the rank character theorem, proves the first assertion.

For the criterion, the recurrence from $f$ shows both that every common
divisor of all $G_i-1$ divides $f(1)$ and that a divisor of $D$ and the
first $d$ differences divides every difference.  This proves the gcd
identity.  Formula~\eqref{c:rank-value} gives $z_G(v)\equiv v\pmod{H_0}$.

On one fixed class in the common-torus formula, a surviving row $k$
satisfies $kU=0$, since the leading coefficient of $P$ is nonzero.
Thus $\xi(k)/(c\beta^R)=q\in\mathbb Q$ and
$k_i=qG_{R+i}$ for $0\le i<d$.  The reduced denominator of $q$ is supported
on primes dividing $N_\beta$: it divides $\gcd_{0\le i<d}G_{R+i}$,
and the companion recurrence is invertible modulo every other prime,
where simultaneous divisibility would contradict $G_0=1$.

Let $D_*$ be the largest divisor of $D$ coprime to $N_\beta$.
For any $a_0\in\mathcal O$ with $\operatorname{Tr}(ca_0)=0$, choose
$a\in\mathcal O$ by
\[
 \beta^Ra\equiv a_0\pmod{D_*\mathcal O},\qquad
 a\equiv0\pmod{(D/D_*)\mathcal O}.
\]
The Chinese remainder theorem applies, and $\beta$ is invertible
modulo $D_*$.  The trace of $cx$ is integral for $x\in\mathcal O$.
Consequently
$k\cdot(a,a')=q\operatorname{Tr}(c\beta^Ra)$ is divisible by $D_*$
(the denominator of $q$ is coprime to it), and also by $D/D_*$ from
the coordinates of $a$.  Translation by $(a,a')/D$ thus preserves this
conditional model law.  Modulo $g=(m,D)$ it changes $Z^G_w$ by
$-\operatorname{ev}(a_0)$.

Take $a_0=\beta^i-G_i$, $1\le i<d$.  These have zero trace after
multiplication by $c$, since $G_0=1$.
Their shifts $G_i-1$ generate precisely the multiples of $g_1$ modulo
$g$.  Successful mass at $a\bmod g$ is therefore $g_1/g$ times the
successful mass at $a\bmod g_1$, on every class.
Average with the sample class weights.  Failure has a power
bound.  Apply the two finite formulas, the rank residue reduction from
$m$ to $g$, and the exact congruence modulo $H_0$.  This proves
\eqref{c:rank-congruence} with the progression counts of the sample.
\end{proof}

\subsection{Ostrowski coordinates and their exact cells}
\label{c:ostrowski-geometry}

Let $\alpha=[0;a_1,a_2,\ldots]$ with $1\le a_i\le A$.
Use convergents $p_{-1}=1,p_0=0,q_{-1}=0,q_0=1$ and
$u_{j+1}=a_{j+1}u_j+u_{j-1}$ for both sequences.
An integer $v\ge0$ has the unique expansion
\[
 v=\sum_{j\ge0}d_j(v)q_j,\quad 0\le d_0<a_1,\quad
 0\le d_j\le a_{j+1},\quad
 d_j=a_{j+1}\Longrightarrow d_{j-1}=0\quad(j\ge1).
\]
Write $z_\alpha(v)=\sum_jd_j(v)$.
Let $d_\alpha$ be the gcd of the partial quotient values occurring
infinitely often.  For the quantitative digit-sum theorem assume
\begin{equation}\label{c:ostrowski-density}
 \gcd\{a:\ a_i=a\hbox{ with positive lower density}\}=d_\alpha .
\end{equation}
This holds for every eventually periodic continued fraction.

\begin{lemma}[Circle and two-torus detection]\label{c:ostrowski-detection}
Put $e_j=q_j\alpha-p_j=(-1)^jt_j$, $t_j>0$, and $e_{-1}=-1$.
Then
\[
 t_{j-1}=a_{j+1}t_j+t_{j+1},\quad
 q_jt_{j-1}+q_{j-1}t_j=1,\quad
 q_{j+2}\ge2q_j,\quad q_{j+1}\le(A+1)q_j,
\]
and $\|l\alpha\|\ge[4(A+1)|l|]^{-1}$ for $l\in\Z\setminus\{0\}$.
The words on $[0,h)$ enumerate the integers in $[0,q_h)$.
For a prefix of value $u$, put $c=\ind_{d_{h-1}\ne0}$.  Its circle
cell is $\alpha u+J_{h,c}$, where
\begin{equation}\label{c:ostrowski-arcs}
 J_{h,c}=(-1)^h[-t_h,t_{h-1}-ct_h],
\end{equation}
with half-open endpoints after reflection.  These cells partition and
refine the circle, and $\alpha v$ reads the digits of every integer $v$.
Their lengths are comparable to $q_h^{-1}$.
The digits under Haar probability form an inhomogeneous Markov chain
whose state is whether the preceding digit is zero.  Each allowed
transition has probability at least $p_*=(A+2)^{-6}$, and both states
have probability at least $p_*^2$ after index three.  Also
\begin{equation}\label{c:ostrowski-floor}
 \sum_i d_i(v)p_i=\lfloor\alpha(v+1)\rfloor .
\end{equation}

Set $l_h=(q_{h-1},q_h)$, $b_h=(e_{h-1},e_h)$,
$L_hx=l_hx\bmod1$ and $P_h(v)=b_hv\bmod1$.
For integers $v$, $P_h(v)=L_h(\alpha v)$.
A word on $[a,h)$, $1\le a<h$, with value $M$ and lower-completion
count $R=q_a$ (or $q_{a-1}$ when its bottom digit is maximal) is read by
the parallelogram
\begin{equation}\label{c:ostrowski-cell}
 b_hv+l_hu,\qquad M-\tfrac12\le v<M+R-\tfrac12,\quad u\in J_{h,c}.
\end{equation}
These cells tile $\T^2$, have uniformly bounded perimeter and diameter,
and there are $O(q_h/q_a)$ of them.  Their thickened boundary has area
$O((q_h/q_a)\delta)$ at thickness $\delta$.
For Haar $x\in\T$, a translated square of side $\delta$ has
$L_hx$-probability $\delta^2+O(\delta/q_h)$.
For $h'\ge h$ there is an integral matrix $A_{h,h'}$ with
\[
 P_h(v)=A_{h,h'}P_{h'}(v)\quad(v\in\R),\qquad
 \|A_{h,h'}\|\ll q_{h'}/q_h .
\]
For $0<|k|<q_h$, $k\in\Z^2$,
\begin{equation}\label{c:ostrowski-dual}
 k\cdot l_h\ne0,\qquad
 |k\cdot b_h|\gg(q_h|k|)^{-1},\qquad
 |k\cdot l_h|\gg q_h/|k|.
\end{equation}
Two circle points whose digits agree on $[k-B,k+B)$ have images under
$L_{k+U}$ at distance at most $C_A2^{-(B-U)/2}$ for $B>U$.
\end{lemma}
\begin{proof}
The determinant relation for convergents follows by induction.
Writing $\alpha=(p_ju+p_{j-1})/(q_ju+q_{j-1})$ with
$u=[a_{j+1};a_{j+2},\ldots]$ gives the signs and
$(q_{j+1}+q_j)^{-1}<t_j<q_{j+1}^{-1}$, and then the first identities.
For $l\ne0$ take the least $j$ with $q_j\ge2|l|$.
For any integer $u$, $lp_j-uq_j\ne0$, and
$q_j|l\alpha-u|\ge1-|l|t_j>1/2$.
The bound $q_j\le2(A+1)|l|$ proves the Diophantine inequality.

For $h\ge2$, each leading digit below $a_h$ has $q_{h-1}$ lower
completions; the leading digit $a_h$ has $q_{h-2}$, since the next digit
must be zero.  These consecutive intervals abut and cover $[0,q_h)$;
the initial cases follow directly.  This proves existence and uniqueness.
The possible tails $\sum_{i\ge h}d_ie_i$ fill
\eqref{c:ostrowski-arcs}.  In orientation $(-1)^h$, digit zero gives
$[-t_h,t_{h+1}]$, and digit $l>0$ gives
$[(l-1)t_h+t_{h+1},lt_h+t_{h+1}]$, up to $l=a_{h+1}-c$.
These intervals concatenate; iterative subdivision proves both inclusion
and surjectivity because their diameters tend to zero.
At $h=0$ they fill $[-\alpha,1-\alpha]$.
Finite tails lie in the interior, since zero is interior to every
$J_{h,c}$.  The equality
$\alpha v-\sum_i d_i(v)p_i=\sum_i d_i(v)e_i\in[-\alpha,1-\alpha)$
proves \eqref{c:ostrowski-floor}.
The bounds on the cell lengths give the stated transition lower bound
by ratios of lengths.  A zero followed by zero or one gives the two
state masses.

The linear form
$H_h(x,y)=(-1)^{h-1}(q_hx-q_{h-1}y)$ is one on $b_h$ and zero on $l_h$.
It maps $\Z^2$ onto $\Z$ and its lattice kernel is $\Z l_h$.
At $H_h\bmod1=t\in[-1/2,1/2)$, write $v=w+t$ for
$w=M,\ldots,M+R-1$.  Subtracting $tb_h$ gives the prefix arcs since
$wb_h\equiv l_h(\alpha w)$.  This proves the tiling and detection,
including all boundary values by their prescribed cells.
Because $|b_h|\ll q_h^{-1}$, $R\le q_h$, $|l_h|=q_h$, and
$|J_{h,c}|\ll q_h^{-1}$, perimeters and diameters are bounded.
Counting lower completions gives $O(q_h/q_a)$ cells.
The boundary-area estimate follows by covering their segments.
For the square estimate condition on the second coordinate of $L_hx$.
Its $q_h$ inverse images give a translated equally spaced grid in the
first coordinate by coprimality, yielding $\delta^2+O(\delta/q_h)$.

Both $l_h$ and $b_h$ advance by
$\left(\begin{smallmatrix}0&1\\1&a_{h+1}\end{smallmatrix}\right)$.
The forward product is nonnegative, sends $l_h$ to $l_{h'}$, and has
norm $O(q_{h'}/q_h)$ because both entries of $l_h$ are comparable.
Its inverse is integral and has the same norm bound by the adjugate
formula, proving the real identity for $P_h$.
Coprimality gives $k\cdot l_h\ne0$ in the stated range.
The Diophantine inequality applied to $(k\cdot l_h)\alpha$ and the
upper bound $|k\cdot b_h|\ll|k|/q_h$ give both inequalities in
\eqref{c:ostrowski-dual}.
Finally $\|P_h(q_i)\|\ll2^{-|i-h|/2}$, using $q_ib_h$ for $i<h$
and $e_il_h$ for $i\ge h$.  The circle expansion follows from its nested
cells.  Summing its two tails outside the common block proves the final
estimate.
\end{proof}

\begin{lemma}[Marked Ostrowski cube]\label{c:ostrowski-cube}
Assume \eqref{c:ostrowski-density}.  Let $h$ be the first index with
$q_h\ge Q$, and put $Z_h(x)=\sum_{i<h}d_i(x)$ for the circle digits.
For $a\ge2$, $r\ge1$, offsets $c_0=0,c_1,\ldots,c_{r-1}\in\T$ and real
$\theta_j$, define
\[
 B_c(y)=\prod_{j<r}\e(\theta_jZ_h(y+c_j)),\qquad
 \mathcal A(c)=\int_{\T^{a-1}}
       \left|\int_\T\prod_{\xi\in\{0,1\}^{a-1}}
          \mathcal C^{|\xi|}B_c(y+\xi\cdot z)\,dy\right|dz .
\]
For a measure of bounded mass on offsets, suppose each $c_j$, $j>0$,
has arc bounds $O(|I|+Q^{-3})$.  Then
$\E\mathcal A(c)\ll Q^{-c(a,r)\|d_\alpha\theta_0\|^2}$.
\end{lemma}
\begin{proof}
Choose finitely many positive-lower-density partial quotients
$\mathcal H$ and integers $b_A$ with
$\sum_{A\in\mathcal H}b_AA=d_\alpha$. Choose $a_*\in\mathcal H$
maximizing $\|a_*\theta_0\|$, so
$\|a_*\theta_0\|\ge\|d_\alpha\theta_0\|/\sum|b_A|$.
Use only centers with $a_{k+1}=a_*$.
Squaring by Cauchy--Schwarz introduces independent Haar
$y_0,\ldots,y_a$ and vertices
$Y_{j,\xi}=y_0+\sum_{l=1}^a\xi_ly_l+c_j$.
The resulting nonnegative real cube integral has phase
$\sum_{j,\xi}(-1)^{|\xi|}\theta_jZ_h(Y_{j,\xi})$.
Remove endpoints and their finitely many relevant translates.

An admissible change on $[k-U,k+U)$ adds $q_k$ to the integer
word value, preserves both end digits and remains legal. Unique
finite representation makes it injective, and the adjacency rule
preserves legality with every exterior. It is translation by
$\alpha q_k$ on the circle: longer prefixes gain $q_k$ with
unchanged high-end state, so their arcs in
\eqref{c:ostrowski-arcs} translate exactly.
At each proper reference vertex change $(0,a_*-1,0)$ on
$[k-1,k+2)$ to $(0,a_*,0)$. At the full vertex change
$(0,1,a_*-1,0,0)$ on $[k-2,k+3)$ to $(0,0,0,1,0)$.
Both gain $q_k$, since $q_{k+1}=a_*q_k+q_{k-1}$, with digit-sum
increments $1$ and $1-a_*$. At an external stream use one common
admissible word and change at every vertex. Translating $y_0$ by
$\alpha q_k$ performs them all. The domains are disjoint by the
full vertex's digit at $k-1$, so swapping them gives a
Haar-preserving involution. Disjoint windows commute and preserve
all tests. Their alternating increment is $(-1)^{a+1}a_*\theta_0$.
The subset-averaging calculation of Theorem~\ref{c:cube} bounds
$\mathcal A(c)^2$ by
$\E_y\exp(-2\|a_*\theta_0\|^2L)$, where $L$ counts applicable centers.

\emph{External and reference blocks.} Under Haar measure the
failure to admit a change preserving the end digits costs
$O(2^{-(U-2)/2})$. The low exterior can change only within total
length $O(q_{k-U+1}t_k)$ of prefix endpoints. For the high exterior,
sample $n\alpha$, $0\le n<X$: constant-high-digit runs from
$k+U-1$ have length at least $q_{k+U-2}$, so translation by $q_k$
affects at most $q_k(1+X/q_{k+U-2})$ indices. Equidistribution
and the finite arc description transfer this count to Haar measure;
the two convergent ratios give the claimed bound.

Set $\tau_0=p_*^2/(10^4r)$ and choose $U$ making that bound
at most $\tau_0$. Choose $\eta>0$ so the $5\eta$-neighborhood
of the height-$k+U$ cell boundaries has $L_{k+U}x$-probability
at most $\tau_0$ when $q_{k+U}^{-1}\le\eta$. The square estimate
and total perimeter $O((A+1)^{2U})$ allow this uniformly in $k$.
Put $n_*=q_{k+1}-q_k$. Call an offset block on $[k-B,k+B)$
good when every completion places
$L_{k+U}(c_j+\alpha n_*)$ in an admissible cell at distance
$>3\eta$ from its boundary. If
$C_A2^{-(B-U)/2}<\eta$, Lemma~\ref{c:ostrowski-detection}
gives Haar failure at most $2\tau_0$.

Choose $D_0>U+6$ with
\[
 (a+1)q_{k-D_0}<q_{k-U-1}/4,\qquad
 (a+1)q_{k-D_0}|b_{k+U}|<\eta/2.
\]
For $f=q_{k-D_0}$, $f'=q_{k-D_0-2}$ take model inputs
$n_0=n_*-af+f'$, $n_l=f$ for $l\ge1$.
Their vertices are $n_*-(a-|\xi|)f+f'$.
Proper vertices have form $(a_*-1)q_k+u$, $0\le u<q_{k-1}$,
forcing the ordinary word; the full one is
$(a_*-1)q_k+q_{k-1}+f'$, forcing the special word.
The two adjacent completion intervals have lengths at least
$q_{k-U-1}$; centring by $1/2$ puts each model at distance
at least $f'/2$ from their ends. The cell-coordinate functionals
for $v,u$ have norms at most $2q_{k+U},2/q_{k+U}$, and the ends
of $J_{k+U,c}$ are at least $t_{k+U+1}$ from zero. The resulting
boundary margin is at least
$\eta_0=[20(A+2)^{D_0+U+4}]^{-1}$.
Increase $B>D_0+6$ until
$(a+1)C_A2^{-(B-U)/2}<\min(\eta,\eta_0)/2$.
Forcing each $y_l$ to match $\alpha n_l$ on that block now fixes
all reference words. Every external vertex lies within $\eta$
of $L_{k+U}(c_j+\alpha n_*)$, so good external blocks suffice.

\emph{Counting successes.} Select eligible centers greedily with
spacing $2B+3$, blocks inside $[3,h)$ and $q_{k+U}^{-1}\le\eta$.
Positive lower density and $h\ge\log Q/\log(A+1)$ give
$M\ge c_*\log Q$. Conditioning on earlier blocks increases a
later event's probability by at most $p_*^{-2}$, since both
starting-state masses are at least $p_*^2$. Thus the number $V_j$
of bad Haar-offset blocks satisfies
$\E e^{V_j}\le\exp(M/(100r))$.
Depth-$h$ arcs have length comparable to $Q^{-1}$, so the assumed
arc law dominates Haar on every union of them. Consequently the original offset mass of
$V_j>M/(2r)$ is $O(e^{-M/(3r)})$, without joint independence. Outside these exceptional
sets at least $M/2$ centers are good for all offsets.

At each such center, conditional on preceding input blocks,
the independent Haar variables realize the reference blocks with
probability at least $\rho_0=p_*^{(2B+1)(a+1)}$; first force a
free zero when necessary. Iterating the preceding exponential
bound yields
\[
 \mathcal A(c)^2
 \le(1-\rho_0(1-e^{-2\|a_*\theta_0\|^2}))^{M/2}
 \le e^{-\rho_0M\|a_*\theta_0\|^2/2}
\]
outside exceptional offset mass. Take square roots and use the
fixed B\'ezout bound.
\end{proof}

\begin{lemma}[Ostrowski lower directions]\label{c:ostrowski-directions}
Let $Q=N^\epsilon$, $H=\lceil\log_QN\rceil$, and let $h_r$ be the first
index with $q_{h_r}\ge Q^r$.
Use $T=\lceil Q^{10000}\rceil$, and velocities $v_i\in\T$, $v=v_g$.
Assume
\[
 \begin{aligned}
 \|kv_i\|&\ge Q^{-3000}&&(0<|k|\le Q^{600}),\\
 \|kv_i+lv\|&\ge Q^{-3000}
       &&(i\ne g,\ 0<|k|,|l|\le Q^{600}),\\
 \|(k\cdot l_{h_r})v_i+lv\|&\ge Q^{-3000}
       &&(100\le r\le H,\ 0<|k|\le Q^{30},\ |l|\le Q^{30}).
 \end{aligned}
\]
For $Q^{-1/10}\le\sigma\le1$, $\Delta=\sigma/Q$, every discarded slope
$w=v_i$ ($i\ne g$) or $w=L_{h_r}v_i$ ($2\le r\le H$) has a probability
on $p\in[\lceil Q^{7000}\rceil]$ such that independent $p,p'$ satisfy
\[
 \|(p-p')w\|\le\Delta,\qquad
 \Pr((p-p')v\in I)\ll\sigma^{-2}\Delta
 \quad\hbox{for every arc }|I|=\Delta .
\]
Uniform $t\in[T]$ gives discrepancy $O(Q^{-300})$ for $tv_i$, and mass
$O(\Delta^2)$ on every translated square of side between $\Delta$ and
$10\Delta$ for $tL_{h_r}v_i$, $2\le r\le H$.
\end{lemma}
\begin{proof}
Every tested geometric sum over either sampling interval is
$O(Q^{-4000})$.  Fej\'er approximation gives discrepancy $O(Q^{-300})$
for $pv_i$ and for $(pv_i,pv)$ when $i\ne g$, using cutoff $Q^{600}$.
For $r\ge100$, cutoff $Q^{30}$ gives discrepancy $O(Q^{-15})$ for
$(pL_{h_r}v_i,pv)$, including $i=g$.

For $2\le r<100$, compare $pL_hv_i$ with $L_hx$ for Haar $x$ by a
circle grid of denominator $\lceil Q^{122}\rceil$.
The image diameter is $O(Q^{-22})$, since $q_h\ll Q^{100}$.
The inner and outer approximations to a box differ in Haar mass by
$O(Q^{-22})$, as each marginal is uniform, and the total discrepancy
cost is $O(Q^{122}Q^{-300})$.
The same comparison works with an arc condition on $x$, or on an
independent coordinate representing $pv$ if $i\ne g$.
The square formula of Lemma~\ref{c:ostrowski-detection} gives mass
$u^2+O(uQ^{-2})$ for side $u\asymp\Delta$.
This proves the assertions for $t$ and gives mass
$\gg\Delta^{\dim w}$ for a centered box of side $\Delta$ under $pw$.

Condition uniform $p$ on this box.  The independent and large-height
cases give conditional target-arc mass $O(\Delta)$.
For $i=g$, $2\le r<100$, let $x$ lie in an arc of length $\Delta$ and
let $L_hx$ lie in the centered square.
The integers $n$ with $|q_hx-n|\le\Delta$ lie in an interval of length
at most $2q_h\Delta$ and must satisfy
$\|nq_{h-1}/q_h\|\le2\Delta$.
For $0<|m|\le2q_h\Delta$,
\[
 \|mq_{h-1}/q_h\|\gg1/|m|.
\]
Indeed apply the second bound in \eqref{c:ostrowski-dual} to
$(m,-z)$, with $z$ the nearest integer to $mq_{h-1}/q_h$.
Spacing therefore leaves $O(1+q_h\Delta^2)$ candidates.
Each inverse interval has length at most $2\Delta/q_h$.
After the discrepancy comparison, conditional mass is at most
\[
 O\left(\frac{\Delta/q_h+\Delta^3+Q^{-20}}{\Delta^2}\right)
       =O(\sigma^{-2}\Delta),
\]
since $q_h\ge Q^2$.  Fixing $p'$ and translating the arc proves the
difference assertion.  Its support follows from the two points in the box.
\end{proof}

\begin{theorem}[Four-test Ostrowski local estimate]\label{c:ostrowski-local}
Assume \eqref{c:ostrowski-density}.  Fix $s,S,d_0,g,j_*$ and $L_*>2$.
Put $m=\lceil L_*\log_QN\rceil$.
Let the data of bounded mass consist of degree-$s$ polynomials $R_{ij}$
with common leading coefficient $C_i$, an integer step $u_0>0$, velocities
$v_i$, and a real polynomial twist of degree at most $d_0$.
Require:
\begin{enumerate}
\item $\|C_i(k\cdot b_{h_r})+l\alpha C_g\|\ge N^{-1/2}$ for
$H<r\le m$, $|k|,|l|\le N^\upsilon$, $l\ne0$.
\item $\|\alpha(R_{ij}(z+u_0t)-R_{ij}(z))-tv_i\|\le N^{-4}$
for every integer $|z|\le2N^2$, $|t|\le3T$.
\item The tests of Lemma~\ref{c:ostrowski-directions} hold outside mass
$O(Q^{-1})$.
\item The original offsets
$\alpha(R_{gj}(x)-R_{gj_*}(x))$, with uniform $x\in[\lfloor N^2\rfloor]$,
have mass $O(|I|+Q^{-3})$ on each arc $I$, for every $j\ne j_*$.
\end{enumerate}
Retain the first-prefix characters
$\e((-1)^{i-1}\theta_jZ_{h_1}(\alpha v))$.
Allow arbitrary bounded functions of the lower words
$[h_{r-1},h_r)$ for $2\le r\le H$, and arbitrary bounded grid functions
of denominator $\lceil Q^5\rceil$ at $P_{h_r}(v)$ for $H<r\le m$.
For sufficiently small fixed $\epsilon>0$, the integrated absolute
$(x,t)$-mean of their product with the twist is
$O(Q^{-c\|d_\alpha\theta_{j_*}\|^2})$.

More generally, without \eqref{c:ostrowski-density}, if a retained
first-window cube has bound $\mathcal A(c)$, the last lower elimination
has, for a fixed number $J$ of directions, the estimate
\begin{equation}\label{c:ostrowski-lower-bound}
 \mathcal L^{2^J}\ll \sigma+\sigma^{-2J}\mathcal A(c),
       \qquad Q^{-1/10}\le\sigma\le1,
\end{equation}
before the fixed roots from upper elimination and an additive power error.
\end{theorem}
\begin{proof}
Use the discarded-readout reduction at the start of the proof of
Lemma~\ref{c:pisot-lower-elimination} for the first and intermediate
windows being removed. It preserves their words, direction laws and
the retained cube, so Jensen recovers the original bounded factors
from the unit-modulus branches after the following argument.
First work on good slopes.  Use one direction from
Lemma~\ref{c:ostrowski-directions} for each discarded first window
in a group $i\ne g$ and each intermediate window.
Across that direction the assigned word is unchanged outside a proportion
$O(\sigma)$ of uniform $t$.
For a first window, cover its $O(Q)$ endpoints by arcs of length
$O(\Delta)$.  For an intermediate window use squares along
\eqref{c:ostrowski-cell}; their area is
$O((q_{h_r}/q_{h_{r-1}})\Delta)=O(\sigma)$, and each has mass
$O(\Delta^2)$ by the preceding lemma.
The affine errors after $L_{h_r}$ are at most
$O(NQ\,N^{-4})=o(\Delta)$, and are absorbed into those strips.
These estimates hold after every other fixed translation with
$|t|\le3T$.

Apply shifted Cauchy--Schwarz once per factor with independent draws.
The total endpoint cost is $O_J(Q^{7000}/T)$ and all shifts sum to at
most $T$ eventually.  Each assigned factor cancels across its own bit,
with total loss $O_J(\sigma)$.
Replace the remaining common base $y+tv$ by Haar using a grid of mesh
between $\Delta$ and $2\Delta$.
Its discrepancy costs $O(Q^{-300}/\Delta)$, and boxes meeting a retained
prefix endpoint cost $O(Q\Delta)$.
Independently perturb each increment by a uniform point of $[0,\Delta)$.
The Haar base bounds the new boundary error by the same $O(Q\Delta)$.
The increment laws now have densities $O(\sigma^{-2})$.
Taking absolute values after integration over the base gives
\eqref{c:ostrowski-lower-bound} with cube dimension $J+1$.
This proves the general retained-cube bound.

For upper factors apply Lemma~\ref{c:upper-tree} with torus dimension two,
target $\alpha_*=\alpha$, and $q_b=P_h$.
The integral transition matrices are those of
Lemma~\ref{c:ostrowski-detection}; on a rounded band their norms are at
most $C_AQ^{2(s+6)}N^{\gamma/20}$, allowed in that lemma.
Test 1 is its root test.  The original offsets are test 4, and its
nonzero-copy Fourier estimates through $Q^6$ give arc errors $O(Q^{-3})$
by Fej\'er approximation.
All lower arguments remain in test 2's rectangle.
Pay the bad slope mass without conditioning these offset marginals.
Lemma~\ref{c:ostrowski-cube} and
\eqref{c:ostrowski-lower-bound}, with
$\sigma=Q^{-\min(1/10,c(J+1,r)\|d_\alpha\theta_{j_*}\|^2/(2J+1))}$,
give the claimed saving after the finitely many H\"older roots.
\end{proof}

\begin{proposition}[Arithmetic realization for Ostrowski words]
\label{c:ostrowski-sampling}
For the polynomial inputs, shifts and weights of
Proposition~\ref{c:arithmetic-sampling}, all four tests of
Theorem~\ref{c:ostrowski-local} hold with the following explicit parameters.
No density assumption is needed for this realization.
Let
\[
 \begin{gathered}
 K=10^8(s+1)^6\,4^s,\quad \tau=\frac1{100(s+1)},\quad
 \zeta_1=\tau K^{-12},\\
 b=\frac{\zeta_1}{10^4(s+1)},\quad
 \zeta_2=b\zeta_1,\quad\delta=b/10 .
 \end{gathered}
\]
Use the Type I and Type II boxes as before,
$N=Y^{\zeta_g}$, $U=\lfloor Y^{2\tau}\rfloor$, $Q=N^\epsilon$,
$T=\lceil Q^{10000}\rceil$, and
\[
 L_*=\frac{100(s+2)}{b\zeta_2},\qquad
 \upsilon=\frac1{10^6(s+1)2^s},\qquad
 \chi=\frac{\min(\delta,b\zeta_2/100)}{10^4\,2^s}.
\]
Take $\epsilon$ within the local requirements and
$\epsilon<\min(10^{-9},\chi/10^4)$.
The original grid-word error is $O(Q^{-4})$ in Type I and
$O(Q^{-3})$ on average over Type II pairs.
The high word stays fixed for every translation of size at most
$Y^{3\tau}$ outside mass $O(N^{-2})$.
The row lower bounds (M) and (R) in the proof hold off a proportion
$O(N^{-7\upsilon})$ of multiplier pairs, with (R) failing at most
$O(YN^{-10K})$ times on each remaining pair.
\end{proposition}
\begin{proof}
Put $F_{ij}(y)=P(m_iy+j)+b_j$, $B=s!$ and $J_0=\lfloor\log_QX^{s-\delta}\rfloor$.
The scale inequalities are
$Y^\tau,U\ge N^{K^{11}}$, $M\ge N^{K^{11}}$ in Type II, and
$m_1^s\le N^{1/1000}$ in Type I.

For $H<r\le J_0$ replace the original word on $[h_{r-1},h_r)$ by a
selected word in its square of denominator $\lceil Q^5\rceil$.
The total area of squares meeting its cell boundaries is $O(Q^{-4})$,
by \eqref{c:ostrowski-cell} and $q_{h_r}/q_{h_{r-1}}\ll Q$.
The discrepancy of $P_{h_r}(F_{1j}(y))$ is $O(X^{-2\chi})$ in Type I.
For Type II first prove this on all integers $w\in[X/4,8X]$ for
$P(w+j)+b_j$.  A Fourier row $0<|k|\le X^{6\chi}$ has leading coefficient
$\eta=A_0m'^s(k\cdot b_h)$ with $m'=m_1$ or $1$.
Since $N\le q_h\ll X^{s-\delta}$ and $|k|<q_h$,
\eqref{c:ostrowski-dual} gives
\[
 |\eta|\ll m'^sX^{6\chi}/N,\qquad
 (X/m')^s|\eta|\gg X^{\delta-12\chi}.
\]
A Dirichlet approximant up to
$(X/m')^sX^{-\delta_*/3}$, $\delta_*=\min(\delta,b\zeta_2/100)$,
has denominator greater than $X^{\delta_*/4}$: otherwise its numerator
is forced to zero by the first inequality and excluded by the second.
Lemma~\ref{a:classical-weyl-log}, or the geometric sum in degree one,
gives means $O(X^{-100\chi})$.  Fej\'er approximation through $X^{6\chi}$
gives the claimed rectangular discrepancy.
Thus the Type I replacement loss is
$O(Q^{-4}+Q^{10}X^{-2\chi})=O(Q^{-4})$.
The divisor bound, with exponent $b\zeta_2\epsilon/4$, converts the
full-integer estimate into $O(MYQ^{-3})$ affected pairs $(m,y)$ in
Type II, hence the stated average over pairs of multipliers.

A high word starting at $L=h_{J_0}$ occupies an interval of integers of
length $q_L$ or $q_{L-1}$, by lower completion.
Its change count over each $F_{ij}([Y/2,3Y])$ is
$O(1+X^s/q_L)=O(X^\delta Q)$, uniformly in the shift.
Deleting the $2Y^{3\tau}$-neighborhood of each change costs
$O(X^\delta QY^{3\tau-1})=O(N^{-2})$.
These replacements and exclusions are made before adaptive translations.

For rows set $\alpha'=\alpha/B$ and use
\[
 \mathcal B_1=\{\alpha'y^r:0\le r<s\},\qquad
 \mathcal B_2=\{\alpha'm_i^ly^r:
                  i=1,2,\ 1\le l\le s,\ 0\le r<l\}.
\]
Their orders are $s-r$ and $l-r$; reserve only the top-degree row of each
group, including the other order-one rows among the constraints.
The bound $\|k\alpha'\|\gg|k|^{-1}$ gives the following two stages:
\[
 {\rm(M)}\quad
 \left\|\sum_{i,l}a_{il}\alpha'm_i^l\right\|\ge N^{-K^6}
       \quad(0<\max|a_{il}|\le N^{K^4}),
\]
\[
 {\rm(R)}\quad
 \left\|\sum_{R\in\mathcal B_g}f_RR(y)\right\|\ge N^{-K^4}
       \quad(0<\max|f_R|\le N^{K^2}).
\]
Apply the row argument of
Proposition~\ref{c:arithmetic-sampling} with the Ostrowski parameters
of Table~\ref{c:row-parameter-table}. Its threshold is satisfied because
$50(s+1)^3/(s+105)>1$ for $s\ge1$.
The rows, their orders and the reserved highest-degree rows are exactly
those listed there; $\alpha'$ has the required Diophantine bound.
The displayed scale inequalities give (M), its smaller-array bound
for constant rows, and (R) with the stated $O(YN^{-10K})$ exception
on the full enlarged interval. The root test is checked separately.

For the root test, the upper term is $A_0m_i^s(k\cdot b_h)$ and the
target term is $A_0m_g^s l\alpha$.
In Type I these have respectively modulus $O(N^{-.94})$ and distance
$\gg N^{-.06}$ from the integers, so the target cannot be canceled.
In Type II vary $m_g$.
At frequencies through $N^{20\upsilon}$ and differences through
$N^{1/(100s)}$, the nonzero multiplier of the leading coefficient has
size at most $N^{.02}$.  Its $A_0l\alpha$ part has distance
$\gg N^{-.07}$, while the possible upper perturbation for $i=g$ has
size $O(N^{-.93})$.
Weyl differencing gives means $O(N^{-100\upsilon})$ and discrepancy
$O(N^{-10\upsilon})$.
There are $O(N^{3\upsilon})$ root tests (two coordinates of $k$ and
one of $l$, with a fixed number of heights), so their exclusion costs
$O(N^{-7\upsilon})$.
For each original offset the leading coefficient is
$sA_0(j-j_*)m_g^{s-1}\alpha$ of degree $s-1$.
At frequencies through $N^{K^3}$ the tests (M), or the direct
Diophantine bound in Type I with the extra factor $m_1^{s-1}$, give
the same $y$-Weyl estimate as for (R).  Hence every such offset has
arc discrepancy $O(N^{-5})$ on the entire $[Y,2Y)$.
There are no such offsets when $s=1$.

Use the same normalized tent product as in
\eqref{c:reserved-row-law}, with $\rho_R=N^{-100j_R}$ and the
reserved range $N^4$, as specified in Table~\ref{c:row-parameter-table}.
There are at most $4(s+1)^3$ factors, so the supremum is at most $N^K$.
The common calculation gives reserved-character error $O(N^{-20K})$,
also with doubled radii. Its translation clause applies with $D=1$:
\[
 N^K(N^2+UT)/Y\ll N^KY^{3\tau-1}\ll N^{-2},\qquad T\le N.
\]
The derivative of order $l$ raises row order by $l$, and every term
costs $O_s(N^{2l}\rho_RN^{-100l})$ on the two weight supports.
Consequently \eqref{c:weighted-translation} holds with $D_*=1$,
with the same positive measure of mass at most two, after deleting the
previously fixed high-prefix exceptions. Remove $u=0$, if present,
at cost $N^K/U=O(N^{-20K})$. For $s=1$ the weight is one.

Use $R_{ij}(z)=F_{ij}(y+z)$ and
$v_i=sA_0m_i^s\alpha y^{s-1}u$.
Writing $BP(x+j)=\sum_l A_{jl}x^l$, the terms in the affine difference,
up to fixed integer factors, are
$\alpha'm_i^ly^rz^{l-r-k}u^kt^k$, with
$1\le k\le l-r$, $0\le r<l\le s$.
The term $r=s-1$ is $v_it$; every other one is constrained.
Their errors on $|z|\le2N^2$, $|t|\le3T$ are at most
$O(N^{1/1000+2(l-r)-100(l-r)})$, proving test 2 with $N^{-4}$.

Each slope expression is $u\sum_i a_iR_i^*(y)$ for a nonzero array of
norm at most $N^3$.
For the third family, \eqref{c:ostrowski-dual} gives
$|k\cdot l_{h_r}|\gg Q^{100}Q^{-30}=Q^{70}$, so addition of
$|l|\le Q^{30}$ cannot cancel it even in the same group.
For the other families nonvanishing is immediate from separate groups.
After frequencies through $Q^{6000}$ the array is still below $N^4$.
The reserve law gives discrepancy
$O(Q^{-3000}+Q^{6000}N^{-20K})$.
There are $O(Q^{2400})$ tests with forbidden arcs of length
$2Q^{-3000}$, so their union has mass $O(Q^{-600})$.

Finally the weighted law of an original-offset event, for fixed $x$,
is at most twice its unweighted full-interval measure by the reserve
law, plus its small error.  Undoing the shift by $x$ costs $O(N^2/Y)$
on every event.  The offset discrepancy above therefore gives
$O(|I|+N^{-5}+N^2/Y)=O(|I|+Q^{-3})$.
This verifies test 4 for the original measure without conditioning on
the good slopes, and completes all four checks.
\end{proof}

\begin{theorem}[Uniform Ostrowski characters]\label{c:ostrowski-character}
Assume \eqref{c:ostrowski-density}.  For the polynomial, position, shift,
weight, interval, progression and twist quantifiers in
Theorem~\ref{c:pisot-character},
\[
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
 h(n)\e\left(Q_0(n)+\sum_{j\in S}\theta_jz_\alpha(P(n+j)+b_j)\right)\right|
 \ll X\log^6(2X)\,
              X^{-c\max_j\|d_\alpha\theta_j\|^2}.
\]
\end{theorem}
\begin{proof}
Use the original word replacement from
Proposition~\ref{c:ostrowski-sampling}, then its positive translation.
The high word is constant on the retained data.  The lower words are
read exactly by the circle, the upper words by its square grids, and
all four tests hold for that same measure.
Theorem~\ref{c:ostrowski-local}, with $j_*$ selected before averaging,
gives the Type I bound $YN^{-\rho\Theta}$ and the averaged maximal
Type II bound $M^2YN^{-\rho\Theta}$, where
$\rho=\min(1,5\upsilon,\epsilon c,\epsilon)>0$ and
$\Theta=\max_j\|d_\alpha\theta_j\|^2$.
The grid errors are bounded by full-interval counts, so the Type II
supremum is again legitimate.
With $U_{\rm ar}=X^b$ and $E=X^{-b\zeta_2\rho\Theta/8}$ the two
hypotheses of Lemma~\ref{a:l2-bilinear} hold with $E,E^2$ in either
orientation.  Proposition~\ref{a:weight-transfer}, linear Fourier
expansion of the progression, and dyadic summation give the assertion.
\end{proof}

\begin{proposition}[The exact Ostrowski resonance]\label{c:ostrowski-resonance}
Choose $j_0$ so that $a_{j+1}\equiv0\pmod{d_\alpha}$ for
$j\ge j_0+1$.  Choose $r_*,s_*\pmod{d_\alpha}$ satisfying
$r_*q_j+s_*p_j\equiv1$ for $j=j_0,j_0+1$, and put
\[
 C(x)=\sum_{j<j_0}(1-r_*q_j-s_*p_j)d_j(x),\qquad
 G_c(x)=r_*c+s_*\lfloor d_\alpha\{x\}+\alpha\rfloor
                          +C(d_\alpha x)\pmod{d_\alpha}.
\]
These are finite arc readings, and exactly
\begin{equation}\label{c:ostrowski-residue-identity}
 z_\alpha(v)\equiv G_v(\alpha v/d_\alpha)\pmod{d_\alpha}.
\end{equation}
Write
$V_j(n)=P(n+j)+b_j=a_{j0}+B^{-1}\sum_{l=1}^s a_{jl}n^l$,
$B=s!$, and put $g_0=(m,d_\alpha)$.
For $c\bmod Bd_\alpha$ define
\[
 W_c(\boldsymbol w)=
 \left(\frac{g_0}{m}\right)^{|S|}
 \Pr_{x\in\T^s}\!
 \left\{G_{V_j(c)}\!
     \left(\alpha a_{j0}/d_\alpha+\sum_{l=1}^s a_{jl}x_l\right)
          \equiv w_j\pmod{g_0}\quad(j\in S)\right\}.
\]
Under \eqref{c:ostrowski-density}, for all five standard weights,
\begin{equation}\label{c:ostrowski-resonance-formula}
 \sum_{n\in I}h(n)\prod_{j\in S}
       \ind_{z_\alpha(V_j(n))\equiv w_j\ (m)}
  =\sum_{c\bmod Bd_\alpha}W_c(\boldsymbol w)
       \sum_{\substack{n\in I\\ n\equiv c\ (Bd_\alpha)}}h(n)
            +O_m(X^{1-c_m}).
\end{equation}
The formula also permits an additional fixed progression.
It is uniform in all shifts.  If $g_0=1$, the word law is uniform.
If $|S|\le s$ and $(s_*,d_\alpha)=1$, it is uniform for every $m$.
In particular the latter applies when every partial quotient is divisible
by $d_\alpha$, including purely periodic expansions.
\end{proposition}
\begin{proof}
The determinant of the two consecutive convergents is a unit, so $r_*,s_*$
exist.  The recurrence propagates their congruence to every $j\ge j_0$.
Multiply the digit expansion by these coefficients and use
\eqref{c:ostrowski-floor}; the result is
\[
 z_\alpha(v)\equiv r_*v+s_*\lfloor\alpha(v+1)\rfloor+C(\alpha v)
                  \pmod{d_\alpha}.
\]
Writing $\alpha v=d_\alpha t+d_\alpha\{\alpha v/d_\alpha\}$ proves
\eqref{c:ostrowski-residue-identity}.

Fourier inversion modulo $m$ and Theorem~\ref{c:ostrowski-character}
discard every frequency for which $m\nmid d_\alpha k_j$, with a power
error.  The remaining terms are $(g_0/m)^{|S|}$ times the smaller
residue indicator.  On $n\equiv c\pmod{Bd_\alpha}$ one has
$V_j(n)\equiv V_j(c)\pmod{d_\alpha}$.
Its exact circle variables are $x_l(n)=\alpha n^l/(Bd_\alpha)$.

For completeness, the required common-variable estimate has a power
error even for the prime weights.
For $0<|k|\le X^{1/100}$, after expanding a class into linear phases,
the leading coefficient $\eta$ at the largest occupied degree $l$
satisfies
\[
 \|v\eta\|\ge (Bd_\alpha)^{-1}\|vk_l\alpha\|
                    \gg(v|k|)^{-1}.
\]
For $v\le X^{1/100}$ this is larger than
$vX^{1/100}Y^{-l}$ on $Y\ge X^{9/10}$.
Lemmas~\ref{a:classical-prime-minor-leading} and \ref{a:linear-minor}
therefore give $O(X^{1-c_1})$ for each such mode, for some
$c_1\le1/100$, with an initial loss $O(X^{9/10}\log(2X))$.

The discontinuities of the indicator defining $W_c$ have
$\delta$-neighborhood volume $O(\delta)$, uniformly in the shifts.
Each relevant affine map to the circle has fixed bounded slopes and is
onto, since $a_{js}\ne0$.
Convolve the indicator with product Fej\'er kernels of order
$K=\lfloor X^{c_1/(4s)}\rfloor$ and take $\delta=K^{-1/2}$.
The kernel tail is $O(\delta)$.
A smoothed majorant of the larger boundary neighborhood bounds visits
to the smaller one by $O(X\delta+K^sX^{1-c_1})$.
The nonconstant modes of the smoothed indicator have the same bound;
the constant modes are precisely the main term in
\eqref{c:ostrowski-resonance-formula}.
The extra factor $\log(2X)$ covers all five weights.
There are only fixed many classes.  An additional fixed progression
is inserted before this argument by its linear Fourier expansion.

Finally $G_c(x+1/d_\alpha)=G_c(x)+s_*\pmod{d_\alpha}$.
If $(s_*,d_\alpha)=1$, each output is Haar uniform.
For $|S|\le s$, the rows $(a_{jl})_{l=1}^s$ are independent: the last
$|S|$ columns in descending order are evaluations at distinct $j$ of
polynomials of consecutive degrees $0,\ldots,|S|-1$ with nonzero
leading coefficients.  Their integer torus map is onto, and its
pushforward is product Haar.  This proves joint uniformity.
If all partial quotients are divisible by $d_\alpha$, take
$j_0=0$, $r_*=s_*=1$.
\end{proof}

\begin{remark}[A preperiod can change the prime law]
For $\alpha=[0;1,2,2,\ldots]$, all $q_i$ are odd:
$q_0=q_1=1$ and the recurrence preserves oddness.
Thus $z_\alpha(v)\equiv v\pmod2$ and $z_\alpha(p)$ is odd at every
odd prime.  Hence the preperiod in
\eqref{c:ostrowski-residue-identity} cannot be dropped.
\end{remark}

\begin{theorem}[Fixed residue cylinders on the orbit closure]
\label{c:residue-orbits}
Take the sequence modulo a fixed $m\ge2$ of either $z_+(v)$ in any
nonintegral Pisot base, a rank sum satisfying \eqref{c:rank-trace}, or
$z_\alpha(v)$ satisfying \eqref{c:ostrowski-density}.
Let $X_a$ be its one-sided shift orbit closure, with shift $T$.
For every fixed cylinder function $F$ and integer-valued polynomial
$P$ nonnegative on positive integers, there is $\eta>0$ such that,
using Dirichlet GRH,
\[
 \sup_{\substack{x\in X_a,\ I\subset[1,X]\\ \mathcal P,\ \deg Q_0\le k}}
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
        u(n)\e(Q_0(n))F(T^{P(n)}x)\right|\ll_F X^{1-\eta},
       \qquad u\in\{\mu,\Liou\}.
\]
The real polynomial coefficients of $Q_0$ and the progression
$\mathcal P$ are arbitrary.  For every continuous $F$, the corresponding
untwisted normalized sums tend uniformly to zero, without a rate.
\end{theorem}
\begin{proof}
For a constant $P$ use Theorem~\ref{a:polynomial-twist} directly.
Otherwise a cylinder of width $r$ is a finite linear combination of
$\e(\sum_{j<r}\theta_jz(v+j))$, $\theta_j\in m^{-1}\Z$,
where $v=P(n)+b$.  Set $\theta=\sum_j\theta_j$ and factor this as
\[
 \e(\theta z(v))\,
       \e\left(\sum_{j<r}\theta_j(z(v+j)-z(v))\right).
\]
These are consecutive inputs after evaluation of $P$.

For positive Pisot digits and ranks, the second factor is exactly the
finite reading supplied by Proposition~\ref{c:pisot-resonance} or
Lemma~\ref{c:rank-reading}, outside their marker failures.
Take $H\asymp X^\epsilon$ and smooth its common-torus reading.
If $D\theta\notin\Z$, the first factor has
$\|D\theta\|\ge1/m$; every smoothed mode is covered by the appropriate
one-position character theorem, with its added polynomial twist and
intersected progression.
If $D\theta\in\Z$, the entire character is read on the same success set:
its base residue is among the readouts.
Every smoothed mode, including the constant one, is covered by
Theorem~\ref{a:polynomial-twist}.
Choose $\epsilon$ small enough to absorb the fixed polynomial number of
modes into the smaller of these power savings.  The failure and boundary
counts were unweighted counts on the whole interval, so they bound the
errors also on an arbitrary progression and with an arbitrary twist.

For Ostrowski digits choose $L$ minimal with $q_L\ge X^\epsilon$.
The highest digit of a prefix of length $L$ is constant on at most
$A+1$ intervals of prefix ranks.  If its lower rank $a$ and $a+r-1$
lie in the same interval, all higher digits of $v,\ldots,v+r-1$ agree,
by the adjacency rule.  At most $(A+1)r$ prefix ranks fail this condition.
Their circle measure is $O(q_L^{-1})$ by
\eqref{c:ostrowski-arcs}; polynomial discrepancy of $\alpha P(n)$,
proved from its Diophantine bound as in
Proposition~\ref{c:ostrowski-resonance}, bounds their sample proportion
by $O(q_L^{-1}+X^{-c})$, uniformly in $b$.
Off this set, the correction factor is a function of the prefix,
constant on at most $q_L$ arcs.
Smooth it with Fej\'er order $q_L^{C}$ and boundary thickness
$q_L^{-C/4}$, for a fixed sufficiently large $C$.
The same discrepancy through this frequency range, after decreasing
$\epsilon$, bounds its mean approximation error by a power.
If $d_\alpha\theta\notin\Z$, apply
Theorem~\ref{c:ostrowski-character} to each mode.
Otherwise \eqref{c:ostrowski-residue-identity} reads the base residue
as a finite function of $\alpha v/d_\alpha$ and $v\bmod d_\alpha$.
Include this reading in the correction and split into classes
$n\bmod s!d_\alpha$; all smoothed modes are then covered by
Theorem~\ref{a:polynomial-twist}.
Again the absolute number of modes is a small power absorbed by that
lemma's fixed exponent.  This verifies the Ostrowski cylinder bound.

The estimates are uniform over all shifts $b\ge0$.  For fixed $X,I$ and
a cylinder, the finite sum is continuous on the orbit closure, so the
same bound passes from shifts to every point by density.
A continuous function has a uniform cylinder approximation by compactness.
Its error in a normalized signed sum is at most that uniform error.
First let $X\to\infty$ for the fixed cylinder and then let the approximation
error tend to zero.
\end{proof}

\subsection{Finite-state comparison and polynomial orbit sums}
\label{c:finite-state}

Fix a low-to-high machine in the form of Section~\ref{c:frames}.
At a cut $L$ an arbitrary bounded lower rule may choose its starting state
and an optional scalar of modulus at most one, using finitely many
lower words of $(v+j)/c$.
Run the machine on the greedy word of $v/c$ from $L$ upward, with the
fixed high-zero convention.  Denote its output by $F_L(v)$ and its
terminal $K$-orbit expectation by $\overline F_L^{\,\rm orb}(v)$.
A fixed finite lower label may also choose an output table by splitting
into its finitely many values.

\begin{proposition}[Centered finite-state comparison]\label{c:finite-state-comparison}
There are $\zeta,\eta>0$ such that, uniformly for
$0\le L\le\zeta\log_\beta X$, $b\ge0$, bounded lower rules as above,
intervals $I\subset[X,2X)$, arithmetic progressions $\mathcal P$, and
real twists $Q_0$ of a fixed maximum degree,
\[
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
 h(n)\e(Q_0(n))
       \bigl(F_L(P(n)+b)-\overline F_L^{\,\rm orb}(P(n)+b)\bigr)\right|
       \ll X^{1-\eta}
\]
for the five standard weights.
If $L=o(\log X)$ uniformly, the corresponding $o(X)$ estimate holds
for every bounded multiplicative weight, uniformly under a fixed bound
on its modulus.
\end{proposition}
\begin{proof}
Divide the difference by two. Use case (P) of
Proposition~\ref{c:arithmetic-sampling}, with one polynomial per
group and rescaling $c$. Choose $\zeta\le\epsilon b\zeta_2/4$.
Then $L\le A_1W$ in both types of boxes, so the whole lower rule lies
in the stable central readout of Lemma~\ref{c:pisot-lower-elimination}.

Expand paths over triples at the window cuts. The central factor
selects the initial state and reads through $A_1W$; lower words
and upper grids give transition entries, and the frozen high word
a terminal row. There are fixed many terms, all coefficients of
modulus at most one. For discarded entries use the pointwise
unit-phase decomposition from the proof of Lemma~\ref{c:upper-tree},
with its fixed finite branching.

At the retained window of group $g$, a minimal exit uses the centered
entry of Lemma~\ref{c:frame-projection} and half the ordinary terminal
output. Summing exit states subtracts exactly the orbit expectation,
since the projection commutes with continuations. A nonminimal exit
uses the ordinary entry and the terminal half-difference, precisely
the convention for nonminimal exits; this includes paths first becoming
minimal above the retained window. The other group uses ordinary
entries and its terminal half-difference. Illegal paths vanish on
both sides.

The arithmetic proposition checks all four tests on these data:
unchanged root coefficient, the full affine rectangle and central
integer stability, nonzero slope rows, and an empty original-offset
test at the singleton position. Lemma~\ref{c:upper-tree} supplies
nonzero-copy marginals. The centered local theorem gives Type I
$YN^{-\sigma}$ and averaged maximal Type II $M^2YN^{-\sigma}$,
for fixed $\sigma>0$. Grid errors were counted on full intervals;
bad pairs are paid trivially. Apply the transfer in the proof of
Theorem~\ref{c:pisot-character} with $\Theta=1$, this $\sigma$,
$E=X^{-b\zeta_2\sigma/8}$ and $U_{\rm ar}=X^b$.
It checks the $E,E^2$ hypotheses of Lemma~\ref{a:l2-bilinear}
and the weight transfer, including coefficient-uniform twists and
arbitrary progressions via Fourier expansion of absolute mass one.
This proves the power estimate.

For bounded multiplicative weights let $b$ range over fixed positive
values below its allowed upper bound. For each, $L=o(\log X)$
eventually implies $L\le\epsilon b\zeta_2\log_\beta X/4$.
The normalized Type II average over all integer multiplier pairs
is then $O(X^{-b\zeta_2\sigma/2})=o_b((\log X)^{-2})$.
Lemma~\ref{ccost:pair-transfer}, first at fixed $b$ and then as
$b\downarrow0$, gives $o(X)$. The local bounds are uniform in added
polynomial phases, and progression Fourier coefficients again have
absolute mass one.
\end{proof}

\begin{theorem}[Finite-state polynomial orbit orthogonality]
\label{c:finite-state-orbit}
Let $a(v)$ be a finite-valued output of any fixed deterministic automaton,
read in either direction, on one of the following representations:
\begin{enumerate}
\item the nonnegative greedy digits of $v/c$ for a nonintegral
Pisot $\beta$ and fixed positive $c\in\mathbb Q(\beta)$;
\item a rank object satisfying \eqref{c:rank-trace}, with its terminal cap
and copy available to the automaton;
\item any regular trace-address system satisfying
Theorem~\ref{c:trace-address}, with a nonintegral Pisot base.
\end{enumerate}
A prescribed value at zero and deletion of leading zeros are allowed.
For its one-sided orbit closure $X_a$, every fixed cylinder $F$,
every integer-valued polynomial $P$ nonnegative on positive integers,
every fixed $k\ge1$, and
$u\in\{\mu,\Liou\}$, using Dirichlet GRH one has
\[
 \sup_{\substack{x\in X_a,\ I\subset[1,X]\\ \mathcal P,\ \deg Q_0\le k}}
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
        u(n)\e(Q_0(n))F(T^{P(n)}x)\right|\ll_F X^{1-\eta_F}.
\]
The real twist coefficients and the progression are arbitrary.
For every fixed bounded multiplicative $u$ having mean zero on every
fixed progression and every continuous $F$, the untwisted normalized
sums tend uniformly to zero over $x$ and intervals.
\end{theorem}
\begin{proof}
A constant $P$ is immediate from Theorem~\ref{a:polynomial-twist} for
the quantitative assertion, and from mean zero on progressions for
the qualitative one.  Otherwise $P$ has positive leading coefficient.
A rank object is a trace-address system: by \eqref{c:rank-value} the
value of $v$ is $b(v)+\sum_id_i(v)G_i$, a digit $d$ at place $i$ costs
$dG_i=\operatorname{Tr}(dc\beta^i)$ for $i\ge i_0$ by \eqref{c:rank-trace},
the copy is the terminal choice, and the rank object of $v$ is unique up
to leading zeros.  Theorem~\ref{c:trace-address} therefore reduces cases
2 and 3 to case 1 with $c=1/m$.
A reversed reading and all zero conventions were converted to low-to-high
finite states in Section~\ref{c:frames}.
Fix a cylinder of width $h_0$, normalize its modulus to at most one,
and form the product machine of its component readings.

Use the lower words of $(v+j)/c$ separately up to the
cut $L=A_3w+\lfloor w/3\rfloor$, followed by the common high word of
$v/c$.  On the first marker of Section~\ref{c:terminal}, the remainder
plus $j\beta^{-l}/c$ remains below $c_{\min}$, so this is exactly the
cylinder.  Proposition~\ref{c:finite-state-comparison} replaces its output
by the orbit expectation.
On lower success, Lemma~\ref{c:finite-tail} makes this expectation the
finite table $\mathcal T_{U,t,w}(x_v)$.
Lemma~\ref{c:marker-failure} makes $U$ constant on $O(H)$ high intervals,
apart from $O(XH^{-c}+H)$ inputs, uniformly in the unrestricted shift.
There is no multiplication of this failure count by the number of
intervals.  Use the appropriate table on each successful interval.
It has at most $H^C$ hyperplanes on each common-torus class by
Lemma~\ref{c:ray-tori}.
For $\mu,\Liou$, smooth the table at $H\asymp X^\epsilon$.
Each mode, including constants, is a real polynomial twist on an
interval and a progression, so Theorem~\ref{a:polynomial-twist} gives
a power saving.  Choose $\epsilon$ small enough to absorb the
$O(H^{1+(s(d-1)+1)C'})$ modes and intervals, to ensure
$L\le\zeta\log_\beta X$, and to make every failure and smoothing error
a power saving.  This proves the asserted quantitative bound.

For an ordinary aperiodic multiplicative $u$, instead fix $w$.
The centered comparison is $o_w(X)$ by the preceding proposition.
The finite tables can be approximated in mean by fixed trigonometric
polynomials, uniformly in the shifts: their number of faces and
boundary-neighborhood volumes are independent of face locations.
Every fixed nonconstant or constant polynomial mode on a fixed
progression has mean $o(X)$ by Lemma~\ref{ccost:aperiodic-phase};
its nonconstant coefficients do not depend on the shifts.
The normalized upper limit is therefore $O(H^{-c})$.
Let $w\to\infty$ after the sample limit.

The concluding density and cylinder-approximation argument
of Theorem~\ref{c:residue-orbits} applies uniformly in shifts, also for
bounded $u$: take the sample limit before the approximation limit.
\end{proof}

\begin{theorem}[Prime limits of finite-state cylinders]
\label{c:finite-state-primes}
Let $a$ be any sequence in Theorem~\ref{c:finite-state-orbit}, and let
$F$ be a fixed cylinder with $\|F\|_\infty\le1$.
Write $a_0(v)=F(T^va)$ and suppose that the ordinary progression means
\[
 b_{r,M}=\lim_{Y\to\infty}
 \frac{\sum_{0\le v<Y,\ v\equiv r\ (M)}a_0(v)}
      {\#\{0\le v<Y:v\equiv r\pmod M\}}
\]
exist for every fixed $M,r$.
Let $P$ be integer-valued of degree $s\ge1$ and nonnegative on
positive integers.
In cases 2 and 3 of Theorem~\ref{c:finite-state-orbit}, let $c=1/m$ and
the machine on the digits of $mv$ be those of Theorem~\ref{c:trace-address}.
For the product machine reading $F$, take $D_0$ as in
Section~\ref{c:terminal}, and put
\[
 M_R=C_{\beta,c}D_0N_\beta^R,\qquad T_R=s!M_R,\qquad
 C_R(b)=\frac1{\varphi(T_R)}
       \sum_{\substack{u\bmod T_R\\(u,T_R)=1}}
                   b_{P(u)+b\bmod M_R,M_R}.
\]
The functions $C_R(b)$ converge uniformly in $b\ge0$ to a limit $C(b)$.
Using Dirichlet GRH, for some $\eta>0$,
\[
 \sup_{b\ge0,\ I\subset[1,X]}
 \left|\sum_{n\in I}\Lambda(n)a_0(P(n)+b)-|I|C(b)\right|
                       \ll_F X^{1-\eta}.
\]
The normalized prime averages converge at a power rate, uniformly in
$b$, to $C(b)$.  They extend to a continuous limit function on $X_a$,
uniformly on the entire orbit closure.  Every continuous observable has
a uniform prime limit if the progression means exist for every cylinder.
In a unit base $M_R$ is constant, so the displayed finite reduced-class
average already equals $C(b)$.
The progression-mean assumption holds when $a$ is the infinite
output of a fixed word morphism, possibly erasing letters, applied to
a point in a primitive substitution subshift.
\end{theorem}
\begin{proof}
By the reduction at the start of the preceding proof it suffices to
treat case 1.  Use the terminal objects of Section~\ref{c:terminal}.
Initially let
$R=(A_3+1)w$, $M=M_R$, and let $\delta_{r,M}$ be the
$\nu_{r,M}$-mass of lower failure. We first establish, for every
reachable image $U$, terminal residue $t$ and input class $r$,
\begin{equation}\label{c:terminal-calibration}
 \left|\int\mathcal T_{U,t,w}\,d\nu_{r,M}-b_{r,M}\right|
                          \le3\delta_{r,M}.
\end{equation}
Choose a legal path $y$ with $V_0y0^{g_1}=U$ and prescribe the
high word $0^{g_0}zy0^{g_1}$, low to high, ending at cuts
$W_1\to\infty$ in residue $t$. Reset returns to the initial type;
final padding permits the orbit expectation. The cap-length
formula gives an integer interval of length $\gg\beta^{W_1}$
in $[a_1\beta^{W_1},a_2\beta^{W_1}]$, with fixed $0<a_1<a_2$;
for an all-zero word take an interior interval away from zero.
Its class-$r$ mean of $a_0$ tends to $b_{r,M}$ by subtraction of
prefixes at comparable scales. Its table and failure means tend
to the $\nu_{r,M}$ integrals by geometric sums and the finite
hyperplanes of Lemma~\ref{c:ray-tori}. Apply
Proposition~\ref{c:finite-state-comparison} with $P(n)=n$,
weight one, zero twist, this class and fixed $L$ on the boundedly
many dyadic pieces. The normalized error tends to zero. On lower
success the cylinder equals its central output, whose orbit
expectation is the table; on failure the replacements cost at
most two and one. This proves \eqref{c:terminal-calibration}.

At fixed $R$, apply the finite-table law with weight one to the
failure indicator along $P(n)+b$, then let the sample length
tend to infinity. Lemma~\ref{c:marker-failure} gives its all-class
average $O(H^{-c_0})$. Restriction to reduced classes costs at
most $T_R/\varphi(T_R)$, uniformly bounded since its prime factors
divide the fixed integer $s!C_{\beta,c}D_0N_\beta$. Hence
\begin{equation}\label{c:averaged-calibration}
 \frac1{\varphi(T_R)}\sum_{\substack{u\bmod T_R\\(u,T_R)=1}}
       \delta_{P(u)+b\bmod M_R,M_R}\ll H^{-c_0},
\end{equation}
uniformly in $b$.

For fixed $R$ and $J\subset[X,2X)$, use centered comparison and
the table on the $O(H)$ successful high intervals $J'$.
Nonconstant modes are $o_R(X)$ uniformly in endpoints and shifts;
increase the fixed Fourier cutoff after the sample limit to make
boundary smoothing $o_R(X)$ as well. In its positive majorant
retain $\Lambda$ itself: the constant term has total mass $O(X)$.
Lemma~\ref{a:grh-progression} evaluates a class mode by
\[
        |J'|\frac{\ind_{(u,T_R)=1}}{\varphi(T_R)}+o_R(X).
\]
Averaging \eqref{c:terminal-calibration} over reduced classes
and using \eqref{c:averaged-calibration} replaces the result by
$|J'|C_R(b)$ at cost $O(|J'|H^{-c_0})$, independently of terminal
image and residue. These costs sum with interval lengths.
The low and high failures give, for fixed $c_2>0$,
\begin{equation}\label{c:prime-terminal-limsup}
 \limsup_{X\to\infty}\ \sup_{J,b}
 \left|X^{-1}\sum_{n\in J}\Lambda(n)a_0(P(n)+b)
                    -\frac{|J|}{X}C_R(b)\right|\ll H^{-c_2}.
\end{equation}
At fixed scale the weighted failure bound follows from the same
positive majorants and the prime number theorem, as in
Lemma~\ref{c:marker-failure}.

Comparing two $R$ against the full dyadic sample shows that
$C_R$ is uniformly Cauchy, with
$\sup_b|C_R(b)-C(b)|\ll H^{-c_2}$. For arbitrary
$R=(A_3+1)w+r$, $0\le r<A_3+1$, move all cuts by $r$.
Band lengths persist, marker matrices gain one of finitely many
integral factors, the lift uses nonnegative powers, and the torus
denominator is $M_R$. Every estimate changes by a bounded factor,
so comparison with the same sample gives the same limit for all
remainders. If $N_\beta=1$, the defining average is independent of $R$.

For a rate take $H\asymp X^\epsilon$. Choose $\epsilon>0$ within
the comparison range for $L$ and the table bounds, with
$T_R\le X^{1/20000}$ and, for some $\eta>0$,
\[
 HT_RX^{-1/20000}\le X^{-\eta},\qquad
 H^{1+(s(d-1)+1)C'}X^{-\eta_0}\le X^{-\eta}.
\]
Every exponent of $H$ is fixed, so this is possible.
Lemma~\ref{a:grh-progression} then saves a power after all classes
and high intervals; comparison, failure, smoothing and $C_R-C$
do so too, including the $\log(2X)$ in the growing-scale failure
bound. Calibration was proved at each fixed $R$ with constants
independent of $R$, so it remains valid at this growing scale
without a rate for the ordinary means. Dyadic summation yields
the interval estimate.

Higher prime powers cost $O(\sqrt X\log^2(2X))$. Partial summation
with $1/\log t$ and the modulus-one prime number theorem give
the normalized prime estimate, with possibly smaller exponent.
Finite prime averages are continuous in the orbit point. The
power bound makes them uniformly Cauchy on all shifts $T^ba$;
their supremum distances are unchanged on the closure, giving a
continuous uniform limit there. Uniform cylinder approximation
extends the qualitative claim since normalized positive prime
mass is bounded. Lemma~\ref{c:primitive-means} supplies the ordinary
class means under the stated primitive word-output hypothesis.
\end{proof}

\subsection{Quadratic units: finite words and reflection}
\label{c:quadratic-units}

Write
\[
 \beta^2-a\beta+\sigma=0,\qquad \gamma=\sigma/\beta,\qquad
 \sigma\in\{-1,1\},\qquad
 a\ge1\ (\sigma=-1),\quad a\ge3\ (\sigma=1),
\]
and put $A=\lfloor\beta\rfloor$, $c=\beta-A$ and
$D=a-1-\sigma$.  These are all nonintegral quadratic Pisot units:
the trace and norm are integers, and $|\gamma|<1$ gives the indicated
ranges.  In this subsection $\mathcal O=\mathbb Z[\beta]$ and
$\Gamma=\{(x,x'):x\in\mathcal O\}$ has covolume $\beta-\gamma$.

\begin{lemma}[Quadratic finiteness and rectangle models]
\label{c:quadratic-finiteness}
For $\sigma=-1$, every nonnegative $t\in\mathcal O$ has a finite
greedy expansion.  In particular, if $t,t'\ge0$, both conjugate
elements have finite greedy expansions.
For $\sigma=1$, every $t\in\mathcal O$ with $t,t'\ge0$ has a finite
greedy expansion.  Thus every nonnegative integer has a finite
two-sided greedy word in either norm.

A finite word, padded by zeros, is legal exactly when
\[
 \begin{array}{ll}
 \sigma=-1:& A\text{ is followed by }0,\\
 \sigma=1:& \text{there is no factor }A(A-1)^jA,\quad j\ge0,
 \end{array}
\]
when read from high to low.  The two cap lengths are $1,c$.
On $\mathbb R^2/\Gamma$ the coding rectangles, written in coordinates
$(r,y)$ and then reflected by $(r,y)\mapsto(-r,y)$, are
\[
 \begin{array}{c|c|c}
 &0\le r\le1&0\le r\le c\\ \hline
 \sigma=-1&-1\le y\le\beta-1&\beta-1\le y\le\beta\\
 \sigma=1&0\le y\le\beta-1&\beta-1\le y\le\beta .
 \end{array}
\]
Their lattice translates tile up to boundaries.  Away from the
countable union of greedy cuts and edges at all heights the coding
is unique.  Every fixed finite digit refinement has boundary a finite
union of line segments; its $\delta$-neighborhood has area $O(\delta)$.
Its stable projections are the displayed intervals, with finitely
many endpoints after any fixed refinement.
\end{lemma}
\begin{proof}
A free normalized remainder lies in $[0,1)$, and choosing its largest
digit $A$ leaves a remainder in $[0,c)$.
For $\sigma=-1$, $\beta c=1$ resets that restricted cap after a zero.
For $\sigma=1$, $c=1-\beta^{-1}$ and
$\beta c=(A-1)+c$: the digit $A-1$ keeps the restricted cap,
whereas any smaller digit resets it.  Each allowed digit map fills
its half-open subinterval.  Conversely, reading a finite permitted
continuation backward from zero gives strict membership in its
required interval.  These identities prove the legality rules and
the two cap lengths.

Normalize $t$ by a power of the unit so that
$x=u+v\beta\in[0,1)$, with $u,v\in\mathbb Z$.
A greedy step sends $x$ to $\beta x-\lfloor\beta x\rfloor$,
whose coefficient of $\beta$ is
\[
                         v_{\rm new}=u+av=x+\gamma v.
\]
If $\sigma=-1$ and $v>0$, this integer lies in $(-v,1)$.
If $v<0$, it lies in $(0,|v|+1)$.
Thus its absolute value strictly decreases in at most two steps
unless $v=0$; then $x\in[0,1)\cap\mathbb Z$ forces $x=0$.
This proves finiteness for every nonnegative element.
Apply it separately to $t'$ when that element is also nonnegative.

For $\sigma=1$ the initial normalization preserves $x'\ge0$.
Then $v=(x-x')/(\beta-\gamma)<1$, so $v\le0$.
If $v<0$, the next integer lies in $(v,1)$, hence in
$\{v+1,\ldots,0\}$; its nonpositivity also preserves
$x'_{\rm new}=x_{\rm new}-(\beta-\gamma)v_{\rm new}\ge0$.
Again the process terminates at zero.  Multiplication back by a
power of $\beta$ preserves the greedy word, proving the assertion.

For a two-sided legal string put
\[
 r_l=\sum_{i<l}e_i\beta^{i-l},\qquad
 y_l=\sum_{i\ge l}e_i\gamma^{i-l},\qquad
 p_l=(-r_l,y_l)\pmod\Gamma .
\]
With $M=\operatorname{diag}(\beta,\gamma)$ in embedding coordinates,
one has $p_l=M^{-l}p_0$.  In lattice coordinates
$M=\left(\begin{smallmatrix}0&-\sigma\\1&a\end{smallmatrix}\right)$
is integral and invertible over $\mathbb Z$.
For a real input $t\ge0$, addition of its finite high part gives
$p_l(t)=(-\beta^{-l}t,0)\pmod\Gamma$.
This ray is dense: the physical coefficient of a nonzero integral
row $k$ is $(k_2-\gamma k_1)/(\beta-\gamma)\ne0$.
Compactness of the closed legal language therefore proves surjectivity
of the coding map.

For negative norm, the even and odd geometric series bound $y_l$
between $-1$ and $\beta$.  If $e_l<A$, the upper bound improves by
one.  If $e_l=A$, then $e_{l+1}\le A-1$, and the lower bound improves
from $A-1$ by $1/\beta$ to $\beta-1$.
For positive norm the forbidden words are palindromes, so the reversed
string is legal and $0\le y_l\le\beta$.  Compare its leading digits
$e_l,e_{l+1},\ldots$ with the constant $A-1$ string, of value
$(A-1)/(1-\beta^{-1})=\beta-1$.
The first strict difference decides the weak ordering, since the
remaining normalized tail ranges over $[0,1]$.
If that difference is the digit $A$, the cut is in the restricted cap.
If there is no difference, it is the common endpoint.
This proves inclusion in the two displayed rectangles.

Their total area is $\beta-\gamma$ in both cases.
By surjectivity their reflected lattice translates cover the torus;
integrating multiplicity shows that interiors are disjoint.
An edge of one translate cannot meet the interior of another, since
a half-neighborhood on one side would then have multiplicity two.
Consequently every interior lift is unique.
Removing all its forward and backward greedy cuts determines the
entire digit string uniquely.
The stable intervals are exactly the stated projections: their
interiors are attained by surjectivity, and then one takes closures.
A finite refinement applies finitely many affine maps $M^{\pm1}$
and finitely many bounded lattice-chart changes, hence adds only
finitely many segments and interval endpoints.
The asserted boundary-volume estimates follow.
\end{proof}

\begin{lemma}[Quadratic reflection and terminal depth]
\label{c:quadratic-reflection}
Let $v\ge0$ be an integer, let $e_i(v)$ be its finite greedy digits, and
put
\[
 Z(v)=\sum_{i\ge0}e_i(v),\qquad S(v)=\sum_{i\in\mathbb Z}e_i(v).
\]
With $R(x,y)=(y,x)$, one has
\[
             p_{-l}(v)=-\sigma^lR p_l(v)\pmod\Gamma .
\]
In both norms $S(v)\equiv v\pmod D$.  For positive norm, moreover,
\[
 e_{-i}(v)=e_i(v),\qquad S(v)=2Z(v)-e_0(v),
\]
and if $v>0$ has highest nonzero index $h$, then its lowest nonzero index
is $-h$.  For negative norm the two terminal depths can differ, as
$2=\beta+\beta^{-2}$ shows for $a=1$.
\end{lemma}
\begin{proof}
The lattice point $(\beta^lv,\gamma^lv)$ gives
\[
 p_{-l}(v)=(-\beta^lv,0)=(0,\gamma^lv)
                         =-\sigma^lR p_l(v)\pmod\Gamma .
\]
For positive norm, conjugating a finite expansion reverses its indices
and preserves its value $v$.  The forbidden words are palindromes,
so the reversed padded word is legal.  Uniqueness of the finite greedy
expansion gives $e_{-i}(v)=e_i(v)$, including the zero digit and both
terminal indices.  Summing proves the displayed identity.
Finally evaluation $\beta\mapsto1$ is a ring homomorphism
$\mathcal O\to\mathbb Z/D\mathbb Z$, since
$1-a+\sigma=-D$.  It also sends $\beta^{-1}$ to one, because $\beta$
is a unit.  Apply it to the finite expansion of $v$.
\end{proof}

\begin{lemma}[A quantitative paired quadratic cube]
\label{c:quadratic-cube}
Suppose $\sigma=-1$, and write $\mathcal R=-R$ on
$V=\mathbb R^2/\Gamma$.
For almost every $y\in V$ let $\epsilon_i(y)$ be its coded digits and put
\[
 B_i(y)=\epsilon_i(y)+\epsilon_{-i}(\mathcal R y),\qquad
 H(y)=\prod_{j<r}\e\left(\theta_j
                    \sum_{K\le i<K+W} B_i(y+c_j)\right),\quad c_0=0.
\]
Let $Q=\beta^W$, $R_*=K+\lfloor W/2\rfloor$ and $\delta_0=1/1000$.
Assume the data measure has bounded mass; every nonreference
$M^{-R_*}c_j$ has a law dominated by a bounded multiple of a probability
whose nonzero character means through $Q^{\delta_0}$ are $O(Q^{-5})$,
with an additive exceptional mass $O(Q^{-1})$.
Given the data, let $y_1,\ldots,y_l$ be independent directions whose
laws at $R_*$ have the same character bounds.
Then, for fixed $r,l$,
\[
 \mathbb E\left|\int_V
       \prod_{\omega\in\{0,1\}^l}
        \mathcal C^{|\omega|}H(y+\omega\cdot\boldsymbol y)\,dy\right|
                 \ll Q^{-c\|a\theta_0\|^2}
\]
with a fixed $c>0$, uniformly in the real frequencies.
\end{lemma}
\begin{proof}
Use even centers
$R_*-\delta_0W/2\le k\le R_*-\delta_0W/4$.
Translation by $u_k=(-\beta^k,0)$ changes the second reading by
$\mathcal Ru_k=(0,\beta^k)=(-\beta^{-k},0)\pmod\Gamma$.
In center coordinates $z=M^{-k}y$, both readings $z,\mathcal Rz$
therefore receive the displacement $u=(-1,0)\pmod\Gamma$.
Their carries remain coupled.

A local change replaces a legal word on $[-U,U]$ by one of value
one greater, preserving the outer thirds and a common zero in each.
Zero resets the restriction even for $a=1$, so every exterior remains
legal. Greedy uniqueness makes the replacement injective, with torus
displacement $u$ (subtract the high terms as lattice points).
The reverse has displacement $-u$.
These paired changes hold on an open set $\mathcal G$ of full Haar
measure. Indeed a digit at $i$ is $\lfloor\beta r_{i+1}\rfloor$;
the displacement at that level has a representative of size
$O(\beta^{-|i|})$. The segment-boundary estimate of
Lemma~\ref{c:quadratic-finiteness}, summed over $|i|\ge U/3-1$,
leaves exterior digits unchanged except on $O(\beta^{-U/3})$.
Above all finite changes, the value discrepancy is a lattice point
with second coordinate zero and hence zero. A fixed interior box
forces a zero. Lemma~\ref{c:separated-trials} on Haar measure
puts zeros in both outer thirds of both readings except on
$O(e^{-cU})$. Taking successful interiors over all $U$, and removing
the null finite-test boundaries, proves the assertion about $\mathcal G$.

The joint digit-sum increment $C(z)$ is integral and locally constant
there, independently of the successful radius. Two interior witnesses
have costs differing by $a$. For $a\ge2$ take $t=1$ and $t=a+\beta$,
whose two rays at $z=(-t,0)$ are $t,t'>0$. The first has cost two.
For the second, with $b=\beta^{-1}$,
\[
 \begin{array}{ll}
 t=\beta+a,&t+1=2\beta+(a-1)b+b^2,\\
 t'=(a-1)+(a-1)b+b^2,&t'+1=\beta+(a-2)b+b^2 .
 \end{array}
\]
These legal expansions follow from $ab+b^2=1$ and have increments
$1,1-a$. For $a=1$ use $t=3$ and $t=2+\beta$:
$3=\beta^2+\beta^{-2}$ gains one central digit in each reading,
whereas
\[
 t=\beta^2+1,\quad t+1=\beta^3+\beta^{-2},\quad
 t'=1+\beta^{-2},\quad t'+1=\beta+\beta^{-1}+\beta^{-4}
\]
have increments zero and one. Put all supports in the middle third
of one fixed large radius and perturb $(-t,0)$ by
$(-\varepsilon_1,\varepsilon_2)$, with small positive components.
The reflected perturbation is $(-\varepsilon_2,\varepsilon_1)$.
Zero lies inside the free stable interval; small positive physical
remainders preserve all displayed words and guards. Both costs thus
occur on nonempty open sets, also when the finite model has endpoint
digits.

\emph{The trial laws.} Apply Lemma~\ref{c:separated-trials} with
$\eta=\delta_0$, level $R_*$, and the even centers above.
Its gap may be enlarged to be even. In the quadratic lattice its
dominant row is the physical coefficient $\xi(k)$; moved rows have
size $O_B(WQ^{\delta_0/2})\le Q^{\delta_0}$ for each fixed input
cutoff $B$. Enlarge the gap until total Fourier mass and the
exponential Markov factors are at most $Q$. The approximate-law
error is then $O(Q^{-4})$. Hence a fixed positive open event has
$\gg W$ hits, and a closed event of Haar mass $<1/(1000r)$ has
fewer than $L/(2r)$ hits, outside $O(e^{-cL}+Q^{-3})$ for
$L\gg W$ trials. Offset domination applies to each entire exceptional
event, adding $O(Q^{-1})$. For product events the two Haar variables
and conditionally independent directions have the required joint
Fourier law: any nonzero Haar row gives zero, and otherwise a
nonzero direction row gives $O(Q^{-5})$. These estimates precede
all restrictions on the offsets.

Square the absolute integral and add the second Haar base, giving
$b=l+1$ directions. Cover all but $1/(2000r)$ of $V$ by finitely
many boxes strictly inside successful paired-change events, with
word-preserving margin $\omega>0$. Between lifts of the two witness
sets choose an arithmetic progression $z_0,\ldots,z_N$, $N>b$,
all in $\mathcal G$, whose first $b$ costs agree and whose $b$
consecutive steps total less than $\omega/4$. To see existence,
vary both endpoints inside their open sets: each intermediate point
has an absolutely continuous law, so finitely many requirements of
membership in the full-measure open $\mathcal G$ can be imposed.
A sufficiently fine progression also gives the first-$b$ and margin
requirements. With $C_i=C(z_i)$ set
\[
 L_j=\sum_{i=0}^b(-1)^i\binom bi C_{j+i}\quad(0\le j\le N-b).
\]
Modulo the integer span of the $L_j$, their recurrence and the first
$b$ equal costs force every cost to agree. The endpoint difference
$a$ therefore belongs to that span. Fix integers $n_j$ with
$\sum_jn_jL_j=a$ and choose one of the finitely many $j$ for which
$\|L_j\theta_0\|\ge\|a\theta_0\|/\sum_i|n_i|$.

Require $z_j+M^{-k}c_v$ to lie in the good box union for every
external offset. The marginal trial bounds make at least half the
centers good, off mass $O(Q^{-c_1})$. Place the base near $z_j$
and every direction near the progression step. Reference vertices
of weight $i$ have cost $C_{j+i}$, while every external stream has
one common word and change, by the margin. Fixed product boxes
force this finite list. With gap exceeding twice all their radii,
the product trial law gives $\gg W$ applicable centers, off
probability $O(Q^{-c_2})$.

For fixed directions, swap the old and new tuples by base translation
$u_k$ or $-u_k$ and fix the complement. Their different values make
the domains disjoint; the reverse rule gives a Haar-preserving
involution. Disjoint windows preserve every other test, so the
involutions commute. Remove their finitely many translated null
coding sets. External increments cancel and the reference increment
is $L_j\theta_0$. The subset-averaging calculation in
Theorem~\ref{c:cube} therefore gives
\[
 |\cos(\pi L_j\theta_0)|^{c_3W}
       \le\exp(-2c_3W\|L_j\theta_0\|^2)
\]
outside the exceptional mass. Integrate and take the square root;
$\|a\theta_0\|^2\le1/4$ permits absorbing all power errors.
\end{proof}

\begin{proposition}[Paired quadratic local data]
\label{c:quadratic-local}
Let $\beta^2=a\beta+1$. Use case (P) of Section~\ref{c:pisot-lower}
with its parameter $c$ equal to $1$, so $d=2$, $\nu=1$ and
$\eta_*=1/200$, with the constants of that section, and suppose that the
data satisfy the four tests of Theorem~\ref{c:pisot-local}. In place of
the lower factors of that theorem take: for each pair of windows
\[
 [h-W,h)\ \hbox{and}\ [1-h,1-h+W),\qquad h=rW,\ A_1<r\le H,
\]
an arbitrary function, bounded by one, of the two words; a central
factor, bounded by one, of the digits $|i|<A_1W$; and the digit
characters of $\sum_{K\le i<K+W}(e_i+e_{-i})$, which read the retained
words $[K,K+W)$ and $[1-K-W,1-K)$.
Then, for sufficiently small fixed $\epsilon>0$, the integrated absolute
$(x,t)$-mean of the product, with arbitrary bounded upper grid functions
of denominator $\lceil Q^{10}\rceil$ at the coordinates $q_b$,
$b=(r+1)W$, $H<r\le m$, and with any real polynomial twist of fixed
degree, is $O(Q^{-c_4\|a\theta_{j_*}\|^2})$.
\end{proposition}
\begin{proof}
The proof of Theorem~\ref{c:pisot-local} applies.  Lemma~\ref{c:upper-tree}
removes the upper factors and the twist as there; it does not depend on
the lower values, which are bounded functions of their readouts.  It
remains to prove Lemma~\ref{c:pisot-lower-elimination} for the paired
factors, with the same direction laws: shifted Cauchy--Schwarz once for
each discarded pair and each central factor, with the weighted draws of
that proof, and Lemma~\ref{c:quadratic-cube} for the retained pair.  The
slope tests are those of case (P); their arrays are nonzero by
Lemma~\ref{c:pisot-separation}, whose positive heights are all that case
(P) uses.  Only the stability of the new readouts needs comment.

\emph{Mirror words.} Put $n_0=2u_0+W+1$ and
$\Phi_h=-\sigma^{h+u_0}M^{-n_0}R$, with $\sigma=-1$ and $R$ as in
Lemma~\ref{c:quadratic-reflection}.  By that lemma
$\Phi_hp_{h+u_0}(v)=p_{1-h+W+u_0}(v)$, so the mirror word of $[h-W,h)$ is
read, after $u_0$ places, from a coding of depth $u_0+W$ of the point
$\Phi_hp_{h+u_0}(v)$.  The map $\Phi_h$ is an integral automorphism of
$V$ and swaps the two components: for $z=(z_1,z_2)$ the physical
coordinate of $\Phi_hz$ is $\pm\beta^{-n_0}z_2$, and the conjugate
coordinate of $M^j\Phi_hz$ is $\pm\beta^{n_0-j}z_1$ for $0\le j\le n_0$.
The paired draws differ at height $h+u_0$ by $O(Q^{-5/4})$ physically and
by $O(Q^{-\eta_*})$ in the conjugate coordinate.  Their images under
$\Phi_h$ differ by $O(Q^{-6/5})$ physically and by $O(Q^{-1/20})$ in the
conjugate coordinate.  After $j\le u_0+W$ further places the physical
difference is still $O(Q^{-1/10})$, and the conjugate difference stays
$O(Q^{-1/20})$.  Thus they stay in the marker chart, and strips of width
$Q^{-1.13}$ around the $O(Q^{1.1})$ cutting lines contain every change of
the mirror word.
Along the affine arguments $\Phi_hp_{h+u_0}(v(t))$ moves on the
reflected linear flow.  Its resonances are the rows $k\Phi_hw_{h+u_0}v_i$
with $\|k\Phi_h\|\ll Q^{6/5}\|k\|$, so the individual slope tests through
$Q^{200d}$ cover the rows through $Q^{190d}$.  This gives the grid and
discrepancy bounds of the strip argument for the mirror word as well.

\emph{Central word.} The digits $|i|<A_1W$ are the word of
$v\beta^{A_1W-1}$ on $[0,2A_1W-1)$.  They are read from a coding of depth
$b_0+A_1W-1$ of the same point $p_{b_0}(v)$ as the central factor of case
(P).  The strip margins become $O(Q^{3(A_1+1)-B_1})$ instead of
$O(Q^{2A_1+3-B_1})$, still a negative power of $Q$ because
$B_1=100(d+1)A_1$, and the central argument is otherwise unchanged.

\emph{Retained pair.} The words on $[K,K+W)$ and $[1-K-W,1-K)$ form the
paired digit sum of Lemma~\ref{c:quadratic-cube} at the retained point.
The mirror map expands by $O(Q^3)$, so their joint reading is a grid
function of denominator $\lceil Q^{14}\rceil$ at the height $K+2W$ of
Section~\ref{c:pisot-lower}, outside the
translates of the exceptional sets of Lemma~\ref{c:window-reading} and
of their images under the mirror map.  The individual slope tests at
$K+2W$ give the Haar replacement on this grid.  The offset and direction laws at
$R_*$ are those of case (P); their Fourier bounds through
$Q^{\eta_*}$ include those through $Q^{\delta_0}$, since
$\delta_0=1/1000<\eta_*$.  Lemma~\ref{c:quadratic-cube}, with
$\|D\theta\|=\|a\theta\|$ for $\sigma=-1$, and the fixed number of
Cauchy--Schwarz roots prove the proposition.
\end{proof}

\begin{proposition}[Arithmetic realization for paired quadratic words]
\label{c:quadratic-sampling}
The four tests of Theorem~\ref{c:pisot-local} in case (P) with $c=1$,
used in Proposition~\ref{c:quadratic-local}, hold for the
products at $P(n+j)+b_j$, in every Type I box and outside a power-small
proportion of Type II pairs, with the same polynomial and position
conventions as Proposition~\ref{c:arithmetic-sampling}.
The shifts $b_j$ are arbitrary nonnegative integers.
Both terminal pieces are valid throughout the subsequent translations.
\end{proposition}
\begin{proof}
Use the arithmetic constants in the proof of
Proposition~\ref{c:arithmetic-sampling}, with $d=2$, but without the
negative-frequency restriction on $\chi$.
The notation is that of case (P) of Section~\ref{c:pisot-lower} with
$d=2$ and $c=1$: $\alpha=\beta$, $\omega=\omega_1=(A'+B\beta)/L_0$, the
rows $w_h$ of that section, and $D_*=B_0L_0$, since $N_\beta=1$.
Thus $N=Y^{\zeta_g}$, $U=\lfloor Y^{2\tau}\rfloor$,
$m_1^s\le N^{1/1000}$ in Type I, and
$Y^\tau,U,M\ge N^{K_0^{11}}$ where applicable.
Take $\epsilon$ subject also to $\epsilon<\chi/(10^5F_2)$.
The original inputs are $R_{ij}(y)=P(m_iy+j)+b_j$.

Set $J_+=\lfloor(s-\delta)\log X/(W\log\beta)\rfloor-2$.
The positive terminal word changes
$O(1+X^\delta Q^3)$ times on $[Y/2,3Y]$.
For its paired negative tail put $l=1-J_+W$ and retain the extra
real index $\lfloor Q^5\gamma^{-l}v\rfloor$.
It changes $O(1+X^\delta Q^8)$ times, independently of the size of $b_j$.
The grid of $p_{(J_++1)W}(v)$, followed by reflection and the fixed
one-step map, determines $p_l(v)$ within $O(Q^{-9})$.
Off rectangle-edge strips of that width it supplies the lift
$(-r_l,y_l)$, and
\[
                        r_l'=\gamma^{-l}v-y_l .
\]
The extra index gives both embeddings of $r_l\in\mathcal O$
to accuracy $O(Q^{-5})$, hence recovers it exactly by lattice
discreteness.  Its finite greedy word is the entire negative tail.
The exceptional grid cells have area $O(Q^{-9})$.
Multiply this terminal table into the last upper grid factor.
This remains an arbitrary bounded table for every value of the
frozen index, however long that tail is.

For all ordinary and terminal grids the physical coefficient of a
nonzero row through $X^{6\chi}$ is
$A_0m'^s\beta^{-b'}\xi(k)$, with $m'=m_1$ in Type I and $m'=1$
when counting all integer products in Type II.
The quadratic norm and the height range give
\[
 |A_0m'^s\beta^{-b'}\xi(k)|\ll m'^sX^{6\chi}/N,\qquad
 (X/m')^s|A_0m'^s\beta^{-b'}\xi(k)|
                                  \gg X^{\delta-6\chi}.
\]
The Dirichlet-denominator argument in
Proposition~\ref{c:arithmetic-sampling} now gives means
$O(X^{-100\chi})$ and discrepancy $O(X^{-2\chi})$.
There are $O(Q^{20})$ grid squares, so the Type I word loss is
$O(Q^{-7}+Q^{20}X^{-2\chi})=O(Q^{-1})$.
The divisor bound there, applied before translation to all integer
products, makes the averaged Type II loss $O(Q^{-1/2})$.
Delete the points within $2Y^{3\tau}$ of a terminal change.
Their relative weighted mass is
$O(X^\delta Q^8Y^{3\tau-1})=O(N^{-2})$.
All retained terminal indices and positive words are thus frozen.

The upper root expression is
\[
 A_0\bigl(m_i^sk\omega\beta^{-b'}
                 +m_g^s\ell\omega\beta^{-R_*}\bigr).
\]
Before the multiplier powers, its first term is $O(N^{-1+\upsilon})$
and the target term has modulus between fixed multiples of
$N^{-.21-\upsilon}$ and $N^{-.19+\upsilon}$.
Type I has no cancellation or wrap by $m_1^s\le N^{1/1000}$.
For Type II vary $m_g$ with the other multiplier fixed.
At frequencies through $N^{20\upsilon}$, differences through
$N^{1/(100s)}$ give final linear coefficients between
$N^{-.23}$ and $N^{-.16}$.
The Weyl inequality on a multiplier interval of length
$M\ge N^{K_0^{11}}$ gives means $O(N^{-100\upsilon})$ and
discrepancy $O(N^{-10\upsilon})$.
The $O(N^{4\upsilon})$ root tests therefore fail on
$O(N^{-5\upsilon})$ of the pairs.
For an original offset $j\ne j_*$ the degree is $s-1$ and its leading
coefficient is
$sA_0(j-j_*)m_g^{s-1}\beta^{-R_*}\ell\omega$.
Testing all multiples through $N^\upsilon$ gives the same conclusion
by the identical size bounds, now between $N^{-.24}$ and $N^{-.15}$
after differences.  At the retained multipliers, differencing in $y$
through $N^{\upsilon/(2s)}$ gives means $O(Q^{-10})$ on the whole
interval.  This verifies the root and original-offset arithmetic
before any weighted conditioning.

Use the quadratic row of
Table~\ref{c:row-parameter-table}. The norm bound
$\|k\beta\|\gg|k|^{-1}$ supplies its Diophantine hypothesis.
The constants and length bounds at the start of this proof verify the
row threshold; $D=B_0L_0\le N^2$, $T\le N$ and
$N^{K_0}(N^2+DUT)/Y\ll N^{K_0}Y^{3\tau-1}\ll N^{-2}$ verify translation.
Hence \eqref{c:row-independence}--\eqref{c:weighted-translation}
hold for the scalar row families, with widths $N^{-A_2j_R}$ and
reserved range $N^{20A_1}$. The terminal exceptions were fixed before
$u,x,t$. Removing $u=0$, if needed, costs $O(N^{-20K_0})$ and gives
$d_{\rm st}=B_0L_0u>0$; in degree one the weight is one.

Take
$v_i=sB_0A_0m_i^s\alpha y^{s-1}u\pmod1$.
The rational part of $\omega$ disappears across $D_*ut$, since
$N_\beta=1$ and the companion matrix of $\beta$ is invertible over
$\mathbb Z$.  The remaining Taylor terms, apart from the
reserved linear term $w_hv_it$, are fixed integral multiples of
\[
 w_hD_*^{k-1}\alpha m_i^\ell y^r u^k z^{\ell-r-k}t^k,
                  \qquad 1\le k\le\ell-r,\quad r<\ell\le s.
\]
Their constrained tent bounds, $|w_h|\ll N^{10A_1}$ and $T\le N$,
give total error
\[
 O_s(N^{10A_1+1+4(\ell-r)-A_2(\ell-r)})=O(N^{-5}).
\]
This is the affine test on every enlarged argument.

Every slope test is $u\sum_i a_iR_i^*(y)$ with a nonzero
integral coefficient array, by Lemma~\ref{c:pisot-separation}.  After
multiplication by frequencies through $Q^{30dF_1}$ the coefficients are
still below $N^{20A_1}$.
The reserve law therefore gives discrepancy
$O(Q^{-15dF_1}+Q^{30dF_1}N^{-20K_0})$.
A union over $O(Q^{2dF_1})$ forbidden arcs of length $2Q^{-10dF_1}$
costs $O(Q^{-1})$.  This verifies the third test on the original
positive measure.
At frequency zero the same reserve law bounds the mass of any
offset event for fixed $x$ by twice the full uniform $y$ average.
Removing its $x$ shift costs $O(N^2/Y)$ at the endpoints.
The original-offset estimate above is therefore the dominating law
required in the fourth test.
All four tests and both end ranges are now verified.
\end{proof}

\begin{theorem}[Full scalar sums in quadratic units]
\label{c:quadratic-character}
Let $F=Z$ or $S$ in Lemma~\ref{c:quadratic-reflection}.
Put $D_F=D=a-1-\sigma$, except that $D_S=2D$ for positive norm.
For every fixed integer-valued $P$ of degree $s\ge1$ and positive
leading coefficient, every fixed finite set $J$ of distinct
nonnegative positions, a singleton when $s=1$, and arbitrary
$b_j\ge0$, one has
\[
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
  h(n)\e\left(Q_0(n)+\sum_{j\in J}\theta_jF(P(n+j)+b_j)\right)\right|
 \ll X\log^6(2X)\,
          X^{-c\max_j\|D_F\theta_j\|^2}.
\]
This holds for the five standard weights, arbitrary intervals and
progressions, arbitrary fixed-degree real twists, and all real
frequencies, with a fixed $c>0$.
For negative norm and $F=S$ put $g=(m,a)$.  Since $S(v)\equiv v\pmod a$
by Lemma~\ref{c:quadratic-reflection}, the word law of $S$ modulo $m$ is
$(g/m)^{|J|}$ times the simultaneous law of the inputs $P(n+j)+b_j$
modulo $g$, up to a power error.  For either norm uniformity follows
whenever $(m,D_F)=1$.
\end{theorem}
\begin{proof}
For $Z$ use Theorem~\ref{c:pisot-character}(P).
For negative-norm $S$, the paired ordinary factors and central factor
partition every digit once, and the terminal reconstruction in
Proposition~\ref{c:quadratic-sampling} supplies the remaining negative
tail.  Apply Proposition~\ref{c:quadratic-local} with $j_*$ maximizing
$\Theta=\|a\theta_j\|^2$.
The grid errors and exceptional pairs give Type I
$O(YN^{-\eta\Theta})$ and averaged maximal Type II
$O(M^2YN^{-\eta\Theta})$ for some fixed $\eta>0$.
Use the transfer calculation in the proof of
Theorem~\ref{c:pisot-character} with $\sigma=\eta$, this $\Theta$,
$U_{\rm ar}=X^b$ and $E=X^{-b\zeta_2\eta\Theta/8}$.
Its $E\ge X^{-1/4}$ and squared Type II $E^2$ bounds apply since
$N\ge X^{b\zeta_2/2}$. It gives the five weights, progressions of
Fourier mass one, and dyadic summation. The local construction
retained the twist, so its coefficients remain unrestricted.

For positive norm, $S=2Z-e_0$.
The digit $e_0(v)$ is a fixed piecewise constant function of
$p_1(v)$, with finitely many segment cuts by
Lemma~\ref{c:quadratic-finiteness}.
Write $\omega=(B'+\alpha B_*)/L_0$ with
$\alpha=\sqrt{a^2-4}$.
On classes modulo $s!L_0$, all the finitely many inputs have
a common-torus reading of dimension $s$, with fixed slopes and a
fixed number of affine cuts, independent of the offsets.
For $\Theta=\max_j\|2D\theta_j\|^2$ with $\Theta\log X$ bounded,
the desired estimate follows trivially after changing its constant.
Otherwise smooth the factor
$\e(-\sum_j\theta_je_0(P(n+j)+b_j))$
by product Fej\'er kernels of order
$K=\lfloor X^{\epsilon_1\Theta}\rfloor$ and boundary thickness
$K^{-1/2}$.
Its coefficients are at most one independently of the frequencies.
The norm estimate for $\alpha$, followed by differencing as in
Lemma~\ref{c:table-modes}, gives discrepancy $O(X^{-c_1})$
for all nonconstant modes through this cutoff after a fixed decrease
of $\epsilon_1$.  Constant pullbacks use their exact endpoint rule.
The boundary majorant and kernel tail therefore have mean
$O(K^{-1/2}+K^sX^{-c_1})$.
Each of the $O(K^s)$ remaining modes is a polynomial twist of the
positive character with frequencies $2\theta_j$.
Choose $\epsilon_1<c/(4s)$ in that character theorem.
The mode count, smoothing error, and optional weight $\log(2X)$
are absorbed into a fixed smaller exponent times $\Theta$.
This proves the positive-norm assertion.

Finally finite Fourier inversion leaves only the modes factoring
through reduction modulo $g=(m,D_F)$.
In negative norm the identity $S(v)\equiv v\pmod a$ identifies these
modes with the input congruences, which gives the asserted main term.
\end{proof}

\subsection{Finite automata on the complete preperiod}
\label{c:full-finite-state}

\begin{lemma}[A centered window on the negative side]
\label{c:negative-window}
In case {\rm(B)}, the centered finite-state conclusion of
Theorem~\ref{c:pisot-local} and its arithmetic realization remain valid
when the retained window is
\[
 [K_-,K_-+W),\qquad
 K_-=-W\left\lceil\frac{\log_QN}{5\nu}\right\rceil,\qquad
 R_{*, -}=K_-+\lfloor W/2\rfloor,\quad R_-=K_-+2W .
\]
All other ordinary windows on both sides are discarded.
The upper lists, the central factor, the exact positive data measure,
and both terminal reconstructions are unchanged.
There is one original polynomial per group; hence the original-offset
test is empty.  The cube estimate is that of Theorem~\ref{c:matrix-cube}
at this signed height.
\end{lemma}
\begin{proof}
Apply \eqref{c:negative-frequency} with
$\delta_f=\nu\log\beta/1000$ and row threshold $\eta_f$.
Decrease the arithmetic $\upsilon$ until
$\upsilon<\eta_f/(100\nu\log\beta)$; choose the return tree
with that value, then $\epsilon$ below all its restrictions and
those below. For $0<|\ell|\le N^{2\upsilon}$,
\[
 N^{-.23}\ll\left|\sum_{\sigma\ne1}\xi(\ell)^\sigma
                    \beta_\sigma^{-R_{*,-}}\right|\ll N^{-.17}.
\]
Indeed $\rho^{-R_{*,-}}=N^{-.2+O(\epsilon\nu)}$, and coefficient
heights and loss lie in the chosen lemma's range. Keep real-linear
target lifts until reduction; at integer arguments the physical
and stable lifts differ by an integral lattice vector.

\emph{Nonzero lower rows.} At $R_{*,-}$ and $R_-$ the physical
embedding of $\xi(k)\beta^{-R_{*,-}}$ dominates, giving nonzero
individual rows. In a central mixed row, after canceling the
common norm factor,
$|\ell A^{-R_{*,-}}B|\gg\beta^{-R_{*,-}}Q^{-d\eta_*}>2Q^{F_1}$
for small $\epsilon$.
For same-group ordinary rows at heights separated by at least
$A_1W$ on the same side, the extreme height dominates physically
on the negative side and nonphysically on the positive side.
At nearer heights put
\[
 b=\max(h+u_0,R_{*,-}),\qquad
 t=kA^{b-h-u_0}+\ell A^{b-R_{*,-}}.
\]
If $t\ne0$, its norm is $O(Q^{A_1+2})$ and the large common
negative height makes the physical image of $tA^{-b}B$ dominate.
If $t=0$, the height-gap calculation in
Lemma~\ref{c:pisot-separation} gives the same conjugate-norm
contradiction below the target, and $|\xi(k)|>Q^{7/5}$ above it;
only differences of heights enter that calculation.

For opposite sides write $b>0$, $j=-R_{*,-}>0$.
Vanishing would imply
$\xi(k)\beta^{-b}+\xi(\ell)\beta^j\in\Q$.
For $d\ge3$, if $b<j/2$ its physical image is at least
$\beta^jQ^{-2d}$ whereas every other image is $O(Q^2\beta^b)$.
If $b\ge j/2$, subtract two nonphysical images. Their $k$-terms
have moduli at least $\rho^{-b}Q^{-2d}$, power ratio of height
comparable to $\log N$, and coefficient heights $O(\epsilon\log N)$.
Lemma~\ref{c:small-coefficients}, first with a fixed small loss
and then small $\epsilon$, makes their difference a positive
power of $N$. The $\ell$-terms total $O(Q^2)$, a contradiction.
For $d=2,N_\beta>1$, subtracting the two embeddings gives
\[
 \xi(k)'\beta'^{-b}-\xi(\ell)\beta^j
       =\xi(k)\beta^{-b}-\xi(\ell)'\beta'^j=O(Q^2).
\]
The ratio of the left-hand powers has height at least
$(b+j)\log N_\beta/2$, so the same lemma contradicts this equality.
All mixed arrays are nonzero, with the original row counts and
size bound $N^{10A_1}$.

\emph{Lower elimination.} The affine test
\eqref{c:pisot-affine} already includes these negative heights.
Use the periodized densities of
Lemma~\ref{c:pisot-lower-elimination}: their Fourier masses,
tails and target-character bounds require precisely the nonzero
arrays just checked. Marker reading, strips and Haar replacement
are invariant under a common signed-height shift on the solenoid.
That proof therefore applies with $R_-,R_{*,-}$ and its unchanged
independence and marginal-domination hypotheses.

\emph{Arithmetic root and slope tests.} Use the physical lift
$\alpha_*=\beta^{-R_{*,-}}\omega$. Multiply a near-integer relation
by $B_0=s!$ before replacing a negative-height lift by its stable
representative; the added coefficient is integral. An upper row
has size $O(N^{-1+\upsilon})$ in that representative, while the
target lies between $N^{-.23}$ and $N^{-.17}$.
In Type I, $m_1^s\le N^{1/1000}$ preserves domination without
wrap. In Type II vary the target multiplier, using frequencies
through $N^{20d\upsilon}$ and differences through $N^{1/(100s)}$.
For smaller $\upsilon$ the final linear coefficients lie between
$N^{-.26}$ and $N^{-.13}$. Geometric sums and Weyl's inequality
on $M\ge N^{K_0^{11}}$ give discrepancy $O(N^{-10d\upsilon})$.
Distance $N^{-.49}$ after multiplication by $B_0$ implies
$N^{-1/2}$ beforehand. The $O(N^{2d\upsilon})$ tests exclude a
power-small proportion of pairs.

The polynomial rows, constrained widths and reserved rows in
\eqref{c:row-independence}--\eqref{c:weighted-translation} are
unchanged. The new direction arrays have coefficients below
$N^{20A_1}$; their forbidden arcs cost $O(Q^{-1})$ by the same
reserve-law calculation. Thus tests 1--3 hold on the original
positive measure and test 4 is empty. Lemma~\ref{c:upper-tree}
provides the new-target nonzero-copy marginals without conditioning
on later slope success; its root, inherited and rounding tests
use the same two lists. Apply Theorem~\ref{c:matrix-cube} at the
signed height. The original grid counts and terminal freezing
never use the target height, so the resulting Type I and averaged
maximal Type II savings have the asserted form.
\end{proof}

\begin{lemma}[Finite-state closure under fixed input shifts]
\label{c:full-shift-coding}
For every Pisot base,
\[
 M(v)=\log_\beta v+O(1),\qquad
 j(v)=\nu^{-1}\log_\beta v+O(1)\qquad(v\to\infty),
\]
where $M(v)$ is one plus the highest nonzero index.
A fixed finite tuple of automaton outputs on the complete preperiodic
words of $v+j$, for fixed nonnegative integers $j$, is a finite-state
output on the complete word of $v$, allowing the sign of the index and
the finite entry state as labels.  Reading in either direction is allowed.
\end{lemma}
\begin{proof}
The top bound is immediate. By Lemma~\ref{c:preperiod-entry},
after $\nu^{-1}\log_\beta(v+1)+O(1)$ every remainder lies in a
fixed finite set, hence repeats within its cardinality. A conjugate
of modulus $\rho$ excludes entry before
$\nu^{-1}\log_\beta v-O(1)$. Thus fixed input shifts alter both
ends by bounded amounts.

Pad by that many high zeros and true periodic digits below entry,
the latter determined by its state. Guess the finite deficits and
output entry states. Require a nonzero prescribed top, zeros above,
and the prescribed bottom cycle. For positive entry depth, the
predecessor $(e_{-j(v+j)}+C(v+j))/\beta$ must be nonperiodic;
a finite table imposes this. At depth zero require only that $r_0$
is the specified periodic state, with no condition above the radix.

For exact backward legality partition $[0,1)$ at the forward greedy
orbits of $0,1$ and the entry states, retaining equality labels.
These orbits are finite by the bounded-denominator lattice argument
of Lemma~\ref{c:preperiod-entry}. The cell of $(d+r)/\beta$ is
determined by the digit and the cell of $r$: every comparison cuts
at an included forward image of an endpoint. This tests each greedy
step exactly.

To impose $y=v+j$, descend from above the top with carry zero and
update
\[
 z\longleftarrow\beta z+e_i(v)-e_i(y)+j\ind_{i=0},
 \qquad z_{\rm bottom}=r_{\rm bottom}(y)-r_{\rm bottom}(v).
\]
Expanding the recurrence gives exactly that identity. On a correct
pair the physical carry is bounded by $2+j$ using the two
remainders, and the other embeddings by
$2\lfloor\beta\rfloor/(1-\rho)+j$ using the recurrence.
The fixed embedding lattice therefore leaves finitely many carries;
keep them and a failure state. The sign change identifies index zero.

The paired relation, including the top and first entry, is
regular and has unique output by greedy uniqueness. Guess that output,
apply its prescribed finite-state test, and determinize the projected
state set. Insert the bounded padding through finite initial and
terminal transitions. Products and reversal preserve finite-state
readability. A finite list of exceptional words assigns the small
inputs excluded by the length estimates.
\end{proof}

\begin{theorem}[The complete preperiod: fixed finite automata]
\label{c:full-automata}
Let $\beta$ be any nonintegral Pisot number.
On the greedy word from its highest digit through the first
periodic entry, read a fixed deterministic finite automaton, in either
direction.  The digit alphabet may include the sign of the index,
a radix marker, and the entry state $C(v)$.
A fixed output value at zero is allowed.
For its finite-valued sequence $a(v)$ and one-sided orbit closure $X_a$,
every fixed cylinder $F$, integer-valued polynomial $P$ nonnegative on
positive integers, and fixed twist-degree bound admit $\eta>0$ such that,
using Dirichlet GRH,
\[
 \sup_{\substack{x\in X_a,\ I\subset[1,X]\\
                 \mathcal P,\ \deg Q_0\le k}}
 \left|\sum_{\substack{n\in I\\n\in\mathcal P}}
 u(n)\e(Q_0(n))F(T^{P(n)}x)\right|\ll_F X^{1-\eta},
                  \qquad u\in\{\mu,\Liou\}.
\]
For continuous $F$ the normalized untwisted sums tend uniformly to zero.
No growing-width estimate or general ordinary-aperiodic negative-word
assertion is included.
\end{theorem}
\begin{proof}
For constant $P$ use Theorem~\ref{a:polynomial-twist}. Otherwise
Lemma~\ref{c:full-shift-coding} combines the cylinder's adjacent outputs
into one machine on the complete word of $v=P(n)+b$. Storing finite
state transformations reverses readings; the entry state selects a
finite output table. First suppose $d\ge3$ or $N_\beta>1$.

Split the negative and nonnegative letters into machines with frames
and normal subgroups $K_-,K_+$. Include cap and radix states in their
joining data. In low-to-high order write
\[
 a(v)=\sum_q o\,T_+(v)e_q\,e_q^{\mathsf t}T_-(v)e_{\rm in},\qquad
 T_+T_- -\overline T_+\overline T_-
 =(T_+-\overline T_+)T_-+
       \overline T_+(T_--\overline T_-),
\]
where $T_-$ reads from first entry to just below zero, $T_+$ from
zero to the top, and $\overline T_\pm$ are the terminal orbit
projections with the convention of Lemma~\ref{c:frame-projection}.
The entry-state table belongs to the lower terminal data.
Expand at every ordinary cut of both lists in case (B) and at the
central band. The top row and complete negative terminal word are
exactly the terminal factors of Proposition~\ref{c:arithmetic-sampling};
replace their grids and freeze the index on the original sample,
before translation. Center the positive retained entry in the first
term and the negative retained entry of
Lemma~\ref{c:negative-window} in the second. The orbit projections
commute with compatible continuations, so the sums of centered entries
are exactly the two differences; nonminimal paths use the ordinary
entry convention. All other entries and endpoint coefficients are
bounded, hence convex averages of unit phases when needed. The numbers
of cuts and summation indices are fixed.

The two cases use the four tests of
Proposition~\ref{c:arithmetic-sampling} and
Lemma~\ref{c:negative-window}, respectively. There is one polynomial
per group, hence no original offset test. Nonzero-copy offsets retain
the positive-measure marginals of Lemma~\ref{c:upper-tree}; subsequent
restrictions only decrease event masses. Theorem~\ref{c:matrix-cube}
and weight transfer give, uniformly in shifts, intervals, progressions
and twists,
\begin{equation}\label{c:full-centred}
 \sum_n u(n)\e(Q_0(n))
  \bigl(a(P(n)+b)-\overline a(P(n)+b)\bigr)=O(X^{1-\eta_1}),
 \qquad \overline a=o\,\overline T_+\overline T_-e_{\rm in},
\end{equation}
for a fixed $\eta_1>0$, also termwise in the finite radix expansion.

\paragraph{Finite data for the projected output.}
Let $\sigma_0$ be the exponent of Theorem~\ref{a:polynomial-twist}
at degree $\max(s,k)$. Fix $0<\delta<\sigma_0/100$, set
$w=\lfloor\epsilon_2\log_\beta X\rfloor$, $H=\beta^w$, and choose
$\epsilon_2$ only after all complexity exponents. For a large fixed
$A_4$ put $R_0=(A_4+3)w$. In
$[-(A_4+1)w,(A_4+1)w]$ require a negative reset near $-A_4w$,
a positive reset near $A_4w$, and a marker above the positive part.
Their total missing mass is $O(XH^{-c_0})$.

Here are the sampling tests, including the negative one. Apply
\eqref{c:negative-frequency} with loss $\nu\log\beta/100$; choose
$A_4$ so rows through $H^3$ at depths $(A_4\pm1)w$ lie in its
coefficient range and $\nu A_4>100(s+1)$. Their coefficient moduli
then lie between $H^{-2\nu A_4}$ and $H^{-\nu A_4/2}$.
After $s-1$ differences of sizes at most $H^{\nu A_4/(10s)}$,
nonzero linear slopes lie between $H^{-2\nu A_4}$ and $1/2$.
If $\epsilon_2<1/(100s\nu A_4)$, the normalized geometric sums
save a fixed power of $H$. Weyl's inequality and fixed-gap Fourier
trials give the negative reset bound; for $s=1$ use the geometric
sum directly. The positive reset and marker use the physical
coefficient test of Lemma~\ref{c:marker-failure}. All counts are
on the full sample, uniformly in $b$.

Put $D_0=\operatorname{lcm}(\operatorname{ord}\Xi_+(1),
\operatorname{ord}\Xi_-(1))$. The central cover
$x_0=p_{R_0}(v/D_0)$ reads the finite band and
$r_0(v)\bmod D_0\mathcal O$ on marker success: the high value
comes from \eqref{c:high-lift}, the intervening digits give
$Y_0=\sum_{i\ge0}e_i(v)\beta^i$, and $r_0=v-Y_0$.
Only forward integral powers of $A$ occur. Extend the proof of
Lemma~\ref{c:ray-tori} through the finite negative band. It gives
at most $H^{C_0}$ affine hyperplanes in the classwise common-torus
reading: each marker chart has $O(\beta^{2(A_4+3)w})$ greedy cuts,
and the chart and marker counts are fixed powers of $H$.
The remote preperiod length does not enter $C_0$.

Take the outer cuts
\[
 J_+=\left\lfloor\frac{(s-\delta)\log_\beta X}{w}\right\rfloor-2,
 \qquad J_-=\left\lfloor\frac{(s-\delta)\log_\beta X}{\nu w}\right\rfloor-2,
 \qquad h=-J_-w .
\]
The upper word from $J_+w$ is constant on
$O(1+X^\delta H^3)$ intervals. At the negative end use the grid
of $p_{h+2w}(v)$ of denominator $\lceil H^{10}\rceil$ and the
index $\lfloor H^5vA_s^{-h}1'\rfloor$. This vector changes on
$O(1+X^\delta H^{C_1})$ intervals, irrespective of its absolute
size. The reconstruction in Proposition~\ref{c:arithmetic-sampling},
with two terminal windows, recovers the exact marker remainder,
all lower digits and first-entry data. Also require a negative
reset in $[h,h+w)$, below that marker, and an upper reset in
$[J_+w,J_+w+w)$. At these terminal heights, rows through every
fixed required $H^B$ satisfy
\[
 |\lambda|\ll X^{-s+\delta}H^B,
 \qquad X^s|\lambda|\gg X^{.99\delta}
\]
for small enough $\epsilon_2$. For the negative rows first choose
loss $\delta\nu\log\beta/(100s)$ in \eqref{c:negative-frequency}.
The Dirichlet-denominator and Weyl calculation of
Proposition~\ref{c:arithmetic-sampling} saves a fixed power of $X$;
fixed-gap trials and boundary majorants give power-small failures
on the original sample, independently of the frozen index.

Let $l<0$ end the successful negative terminal reset. Its grid
and frozen index determine the incoming frame and state, exact
$r_l$, and all entry labels. The intervening word has value
\begin{equation}\label{c:negative-quotient-value}
 \sum_{l\le i<0}e_i(v)\beta^{i-l}
                   =\beta^{-l}r_0(v)-r_l(v).
\end{equation}
Its residue modulo $D_0\mathcal O$ follows from the central cover,
$r_l$, and the positive integer power $\beta^{-l}$. Its final
minimal image follows from the central negative reset and the word
up to the radix. For its exit type $a_-$ append the fixed closing
path $u_-=c_{a_-}z_-$. This ends in the zero padding of $z_-$,
and $g(U,u_-)=1$ for the known exit image $U$, so its framed action
is unchanged. The appended padded path starts at $a_0$, has length
$-l+|u_-|$ and value
$\beta^{-l}r_0-r_l+\beta^{-l}\operatorname{val}_\beta(u_-)$. Thus
Lemma~\ref{c:frame-quotient} evaluates the projected transition by
\[
 A_{0,-}^{-l+|u_-|}
 \Xi_-\!\left(\beta^{-l}r_0-r_l
                   +\beta^{-l}\operatorname{val}_\beta(u_-)\right).
\]
The extra data form a fixed list indexed by $a_-$; no inverse of
$\beta$ modulo $D_0$ occurs. The first-entry depth affects only
a finite table entry already recovered from the grid.

For the positive half the central reset determines its incoming
frame and state for each radix state. The upper word gives its final
minimal image and length modulo $\operatorname{ord}(A_{0,+})$;
the central cover gives its high value modulo $D_0\mathcal O$.
Equations \eqref{c:high-lift}, \eqref{c:finite-tail-formula} and
\eqref{c:quotient-formula} evaluate the projected transition.
Both matrices are therefore bounded finite tables of the central
cover, negative terminal grid, class modulo $D_0$, frozen index
and frozen upper word. The central resets determine their terminal
images jointly.

\paragraph{Quantitative evaluation of the tables.}
The common frozen partition has $O(1+X^\delta H^{C_2})$ intervals.
On each interval and class modulo
$T_0=s!C_{\beta,1}D_0N_\beta^{R_0}$, the projected output is a
bounded function of the central common parameters of
Lemma~\ref{c:ray-tori} and the negative terminal coordinate in $V$.
Their face counts are fixed powers of $H$, uniformly in the frozen
index and $b$.

Approximate the central partition by a fine grid in its parameter
torus, then convolve the joint step function by product Fej\'er
kernels in those variables and the negative coordinate. Off their
face neighborhoods the function is constant on product cells;
only the kernel tail contributes. Bound visits to central faces
by Lemma~\ref{c:table-modes} and to negative grid faces by the
terminal Fourier estimate above. A union bound requires no joint
Haar or conditional distribution. Choosing the fixed powers below
gives total boundary and tail error
\[
                  O(XH^{-c_3}+X^{1-c_4}H^{C_3}).
\]
These are full-sample counts: the faces and failed-grid set are
common to every frozen index, so no interval-count factor is paid.

Explicitly enlarge $C_0$ to $100(s+1)(d+1)(A_4+4)$, set
$r=s(d-1)$, and fix
\[
 \begin{gathered}
 C_1=20(d+1),\qquad C_2=C_1+1,\qquad
 B=100(r+d+1)(C_0+A_4+C_2+10),\\
 C_3=100B(r+d+1),\qquad
 C_4=C_2+A_4+4+(4B+1)(r+d).
 \end{gathered}
\]
Use central grid denominator $\lceil H^B\rceil$, face thickness
$H^{-3B}$, and product kernels of order $\lceil H^{4B}\rceil$.
Cells meeting original hyperplanes have volume $O(H^{C_0-B})$;
the kernel tail is $O(H^{-B})$. These choices give $c_3>0$.
The norm and terminal Weyl calculations, after their fixed
restrictions on $\epsilon_2$, allow
$c_4=\delta/(10^6(d+1)(s+1)2^s)$.
There are at most $H^{A_4+4}$ classes for large $H$ and
$O(H^{(4B+1)(r+d)})$ modes, each with coefficient at most one.
After all terminal intervals the coefficient mass is
$O(X^\delta H^{C_4})$.
Every mode, including constants and exact inter-coordinate
resonances, is a real polynomial in $n$ of degree at most $s$.
Add $Q_0$ and apply the coefficient-uniform form of
Theorem~\ref{a:polynomial-twist} on its interval and the intersection
with the original progression. This uniformity permits heights
and frozen tables to vary with the sample.

Choose $\epsilon_2$ after $A_4,C_i,c_i$, below all Fourier and
marker restrictions and with
\[
 \epsilon_2C_3<c_4/2,\qquad
 \delta+\epsilon_2C_4<\sigma_0/2.
\]
The mode sum is $O(X^{1-\sigma_0/2})$ and every replacement error
saves a power. Together with \eqref{c:full-centred} this gives the
dyadic estimate in case (B), uniformly for arbitrarily large $b$.

\paragraph{Quadratic units.}
For positive norm, Lemma~\ref{c:quadratic-reflection} gives the
negative word by reversing positive digits and omitting the central
digit. For negative norm use the proved transition
\eqref{ccost:fold-transition} as follows. Pad the positive word to
even length $H'$ and read $i=H'-1,\ldots,0$. At an odd index
$i=2k-1$, remember $u_k=e_{2k}(v)$, initially zero, and read
$v_{k-1}=e_{2k-1}(v)$. Starting with $h_{H'/2}=0$, the transition
computes $(h_{k-1},U_k,V_{k-1})$. Emit $U_k=e_{-2k}(v)$ now,
and retain $V_{k-1}$ for the next even step, when the new even input
digit is remembered. The emitted pair at every index is thus
$(e_i(v),e_{-i-1}(v))$. For positive norm its second component is
the preceding positive digit, initially the padded zero.

Store the first list's finite-state transformation by appending
and the reversed second list's transformation by prepending.
Finally insert the radix transition and compose. A finite flag
ignores initial negative-bottom zeros until the first nonzero
emission; the leading-zero flag ignores high padding. The entry
state is zero by Lemma~\ref{c:quadratic-finiteness}. This fixed
automaton on nonnegative digits gives the full-word output,
including sign labels. Theorem~\ref{c:finite-state-orbit} applies,
including its stronger qualitative assertion for ordinary
aperiodic weights; its prime theorem applies when ordinary
progression means exist.

Sum the dyadic bounds geometrically, decreasing the exponent
if needed. Apply the concluding argument of
Theorem~\ref{c:residue-orbits}: uniformity in $b\ge0$ gives all orbit
points, then take the sample limit before cylinder approximation.
\end{proof}

\subsection{Concrete rank and morphic classes}
\label{c:concrete-classes}

The complete multinacci verification, including the
trace identity and the one-input prime residue law, is
Corollary~\ref{c:multinacci} in Section~\ref{sec:pisot}.

\begin{corollary}[Eventually periodic Ostrowski automata]
\label{c:ostrowski-automata}
Let $\alpha=[0;a_1,a_2,\ldots]$ have eventually periodic partial
quotients.  Every fixed finite-state output on its canonical
Ostrowski words, in either reading direction, is covered by
Theorem~\ref{c:finite-state-orbit}.
Its prime-cylinder limits are given by
Theorem~\ref{c:finite-state-primes} when the ordinary progression means
exist, in particular under the primitive coding hypothesis.
The digit-sum theorem under \eqref{c:ostrowski-density}
does not require this periodicity.
\end{corollary}
\begin{proof}
Delete the finite preperiod for the moment and group a period of length
$p$ into one letter.
The convergent transfer matrix over a period is a product of
$\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$.
After taking a fixed positive power if necessary it has a Perron root
$\beta>1$, determinant $\pm1$, and second root $\gamma$ with
$|\gamma|=\beta^{-1}<1$.
Its characteristic polynomial is irreducible over $\mathbb Q$:
a rational root would be an integer unit, whereas $\beta>1$ and
$0<|\gamma|<1$.
Thus $\beta$ is a nonintegral quadratic Pisot unit.

For each residue index $r$ within the grouped period, the sequence
$q_{pi+r+i_0}$ satisfies this quadratic recurrence.
The trace pairing on $\mathbb Q(\beta)$ is nonsingular, so its first
two rational values determine $c_r\in\mathbb Q(\beta)$ with
\[
                       q_{pi+r+i_0}
                              =\operatorname{Tr}(c_r\beta^i)
                                  \quad(i\ge0).
\]
The recurrence proves equality at every later index.
The Ostrowski maximal-digit restriction is periodic after $i_0$,
hence is a finite regular constraint on consecutive block letters.
A block $e=(d_r)$ has value
$\sum_r d_rq_{pi+r+i_0}=\operatorname{Tr}(c_e\beta^i)$,
where $c_e=\sum_rd_rc_r$.
The finite lower prefix is a terminal choice.
Canonical uniqueness gives exactly one integer label for every
accepted address, including the zero and top conventions.
Theorem~\ref{c:trace-address} converts the finite automaton on these
addresses to one on nonnegative $\beta$-digits.
This proves the asserted orbit and prime conclusions with every
trace-address hypothesis checked.
\end{proof}

\begin{corollary}[A decidable Pisot-morphic class]
\label{c:pisot-morphic}
Let $\tau$ be a substitution, $\pi$ an output morphism, possibly erasing,
and suppose the nested prefixes defining $\pi\tau^\infty(a_*)$ have
unbounded output length.
Let $M$ be the row incidence matrix on reachable letters and
$u_a=|\pi(a)|$.
If, for the minimal polynomial $f$ of one nonintegral Pisot number,
\[
                         M^{i_0}f(M)u=0
\]
for some $i_0$, the resulting word satisfies the fixed-cylinder
polynomial orbit estimate of Theorem~\ref{c:finite-state-orbit},
including its coefficient-uniform real twists and arbitrary progressions.
The finite test need only try $i_0$ up to the number of reachable letters.
If $\tau$ is primitive, including for the possibly erasing word
morphism $\pi$ above, it also has the prime limits in
Theorem~\ref{c:finite-state-primes}.

In particular this applies if $\tau$ is primitive, its Perron root
is $\beta>1$, and every other nonzero eigenvalue is a conjugate of
$\beta$ of modulus below one, with characteristic polynomial
$f(x)x^e$.
It applies to every irreducible Pisot substitution on at least two
letters and every fixed word
morphism of its fixed point with infinite output, including erasure.
For a primitive substitution with Pisot Perron root that is not
irreducible, the trace hypothesis has to be checked separately.
\end{corollary}
\begin{proof}
The trace criterion, its finite cutoff, the address graph, and its
conversion with all terminal data are proved in
Theorem~\ref{c:trace-address}.
This yields a positive-digit automaton with fixed scaling,
so Theorem~\ref{c:finite-state-orbit} applies without a further local
test.  Lemma~\ref{c:primitive-means} supplies the ordinary class means
when $\tau$ is primitive, for the given word output $\pi$, including
erasure. No conversion to a new substitution is needed.

For the stated spectral sufficient condition, Cayley--Hamilton gives
$M^ef(M)=0$.  More generally, if a primitive incidence matrix has one
simple Pisot Perron root and every other eigenvalue has modulus less
than one, its characteristic polynomial has this form.
Indeed $f$ occurs once because the Perron root is simple.
Every irreducible factor of the remaining monic integer polynomial
has all roots strictly inside the unit disk; a nonzero constant term
would have modulus less than one, impossible for an integer.
Hence only powers of $x$ remain.
This verifies the exact criterion rather than inferring it solely from
the dominant root.
An irreducible Pisot substitution has characteristic polynomial $f$,
so $f(M)=0$, and it is primitive: a block-triangular form of $M$ would
factor $f$, and for an irreducible $M$ of period $p>1$ the number
$\e(1/p)\beta$ would be another root of $f$ of modulus $\beta$.
\end{proof}

\begin{corollary}[Prime letters in primitive Zeckendorf-automatic words]
\label{c:zeckendorf-prime-letters}
Let $a$ be a Zeckendorf-automatic finite-alphabet sequence which is a
coding of a point in a primitive substitution subshift.
For every letter $A$ the limit
\[
        \lim_{X\to\infty}
        \frac{\#\{p\le X:\ p\text{ prime},\ a(p)=A\}}{\pi(X)}
\]
exists.  Its value is the finite reduced-class average in
Theorem~\ref{c:finite-state-primes}, with the quotient of its
letter-reading machine; it need not equal its ordinary letter frequency.
The same theorem gives fixed-cylinder polynomial prime limits
uniformly on the orbit closure, and a power rate for each fixed
cylinder using Dirichlet GRH.
\end{corollary}
\begin{proof}
The case $k=2$ of Corollary~\ref{c:multinacci} is the canonical
Zeckendorf rank system, with $G_i=F_{i+2}$.
Its finite-state conversion and all local tests are therefore covered.
The primitive assumption supplies every ordinary progression mean
for each cylinder by Lemma~\ref{c:primitive-means}.
Apply Theorem~\ref{c:finite-state-primes} first with $P(n)=n$
and the letter indicator, and then with a general fixed cylinder
and polynomial.  The unit norm makes its modulus independent of the
approximation depth, so the main term is already a finite class average.
\end{proof}

\begin{corollary}[The positive-norm quadratic resonance]
\label{c:quadratic-resonance}
For $\beta^2-a\beta+1=0$, $a\ge3$, the residual law of the full
finite sum $S$ modulo $2(a-2)$ is the common-torus law of the finite
reading
\[
                        W_w(x)=2Z_w(x)-e_0(x)
                                      \pmod{2(a-2)}.
\]
Here $Z_w$ reads the positive digit sum modulo $a-2$ as in
Proposition~\ref{c:pisot-resonance}, and the same marker reads the
central digit.  One may use the cover with $D_0=2(a-2)$ for both.
Replacing $Z_w$ by $W_w$ and $D$ by $2(a-2)$ in that proposition's
probability formula gives the exact residual word law and its
uniformly convergent limit.  It has a power error for integers and,
using Dirichlet GRH, a power error for primes.
Some resonant classes may have mass zero.
\end{corollary}
\begin{proof}
The identity $S=2Z-e_0$ in Lemma~\ref{c:quadratic-reflection}
shows that $Z\bmod(a-2)$ and $e_0$ determine
$S\bmod2(a-2)$.
The high lift on the larger cover determines the needed high value
modulo $a-2$, and the marker's lower continuation reads $e_0$
with the same half-open convention.
There are still only $H^{O(1)}$ affine cuts and the same marker
failure count.  Lemma~\ref{c:table-modes} and the fixed-scale Cauchy
comparison in Proposition~\ref{c:pisot-resonance} therefore apply
to this specified reading without another arithmetic local test.
The progression evaluation and its GRH prime version are exactly
those already proved there.
\end{proof}

\section{Local limit laws in Pisot and Fibonacci numeration}
\label{cllt:appendix}

This appendix proves the local limit laws stated in
Sections~\ref{main:pisot-local-laws} and~\ref{main:pisot-block-mixed},
in the following order.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Pisot bases and ranks, Theorem~\ref{cllt:pllt} and
Corollary~\ref{cllt:multinacci} (Sections~\ref{cllt:pisot-rank-laws}
to~\ref{cllt:pisot-inner} and the common local inversion).
\item Ostrowski expansions, Theorem~\ref{cllt:o-llt}
(Section~\ref{cllt:ostrowski-laws}).
\item Zeckendorf block scores, Theorem~\ref{cllt:blockresult}
(Sections~\ref{cllt:block-statement} to~\ref{cllt:block-markov} and
the completion after them), after the Fibonacci facts of
Section~\ref{cllt:fibonacci-geometry}.
\item Zeckendorf and base-$q$ digit sums jointly,
Theorems~\ref{cllt:jointLLT} and~\ref{cllt:jointlarge} and
Corollary~\ref{cllt:jointwords} (Sections~\ref{cllt:mixed-results}
to~\ref{cllt:mixed-inversion}).
\item The complete golden-ratio expansion, Theorem~\ref{cllt:bg}
(Sections~\ref{cllt:bergman-statement} to~\ref{cllt:bgcentral}).
\end{enumerate}
Every proof has the same three parts, given by the tools of
Section~\ref{a:local-tools}. A large-frequency bound comes from
Appendix~\ref{app:pisot}: Theorems~\ref{c:pisot-character},
\ref{c:rank-character}, \ref{c:ostrowski-character}
and~\ref{c:quadratic-character}, or the Ostrowski transfer
(Proposition~\ref{c:ostrowski-sampling}, Lemma~\ref{c:upper-tree},
Theorem~\ref{c:ostrowski-local}) combined with a cube bound proved here.
A finite Markov model gives the mean, the variance and the moments
(Lemma~\ref{a:markov-moments}), and moments of the digits of a central
range of the input are compared with it
(Lemma~\ref{a:central-comparison}); the resonance tables of
Propositions~\ref{c:pisot-resonance} and~\ref{c:rank-resonance} enter
here. Lemma~\ref{a:lattice-inversion} then gives the point
probabilities.

All errors below are absolute errors in point probabilities, uniformly
in the target integer. The integer and prime samples are normalized by
$\lfloor X\rfloor$ and $\pi(X)$. At the boundedly many initially negative
inputs every digit and score has the value zero; omitting these inputs
instead changes the normalized sums by $O(\log(2X)/X)$. None of the
local limit laws uses Dirichlet GRH; it enters only in an optional
replacement in Theorem~\ref{cllt:pllt}. In the local laws the shift
satisfies $0\le b\le C_0X^s$, whereas the character bounds of
Appendix~\ref{app:pisot} allow arbitrary shifts.

\newcommand{\clT}{\mathbb T}
\newcommand{\clR}{\mathbb R}
\newcommand{\clZ}{\mathbb Z}
\newcommand{\clN}{\mathbb N}
\newcommand{\clE}{\mathbb E}
\newcommand{\clind}{\mathbf1}
\newcommand{\clCc}{\mathcal C}
\newcommand{\clp}{\varphi}
\newcommand{\cle}{\mathrm e}
\newcommand{\cldd}{\mathrm d}
\newcommand{\cldist}{\operatorname{dist}}
\newcommand{\clval}{\operatorname{val}}
\newcommand{\clcH}{\mathcal H}
\newcommand{\clOO}{\mathcal O}
\newcommand{\clTr}{\operatorname{Tr}}
\newcommand{\clpsig}{\sigma_+}
\newcommand{\clev}{\operatorname{ev}}
\newcommand{\clz}{z_+}
\newcommand{\clcI}{\mathcal I}
\newcommand{\clzg}{z_G}
\newcommand{\clcw}{\mathfrak w}
\newcommand{\clcB}{\mathcal B}
\newcommand{\clDz}{D_{\rm z}}
\newcommand{\clDq}{D_{\rm q}}
\newcommand{\clWw}{\mathcal W}
\newcommand{\clcW}{\mathcal W}
\newcommand{\clLz}{L_{\rm z}}
\newcommand{\clLq}{L_{\rm q}}
\newcommand{\clmz}{\mu_{\rm z}}
\newcommand{\clmq}{\mu_{\rm q}}
\newcommand{\clvz}{v_{\rm z}}
\newcommand{\clvq}{v_{\rm q}}
\newcommand{\clRng}{\mathcal O}
\newcommand{\clsq}{\sqrt5}
\newcommand{\clbS}{S_\varphi}
\newcommand{\clang}[1]{\left\|#1\right\|_{\mathbb T}}
\newcommand{\clabs}[1]{\left|#1\right|}
\newcommand{\clnorm}[1]{\left\|#1\right\|_{\mathbb T}}
\newcommand{\clfloor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\clceil}[1]{\left\lceil#1\right\rceil}

\subsection{Pisot and rank laws with their exact resonance factor}
\label{cllt:pisot-rank-laws}
Let $\beta>1$ be a nonintegral Pisot number with minimal polynomial $f$,
$d=\deg f$ and $D=|f(1)|$. Let $z_+(v)$ count the digits at nonnegative
powers in the greedy $\beta$-expansion of $v$; its fractional part may
be infinite. Alternatively, let $z_G(v)$ be the sum of
rank digits and a fixed integral terminal table in the system of
Section~\ref{c:ranks}, under the exact eventual trace hypothesis
\eqref{c:rank-trace}. This permits arbitrary fixed positive terminal
multiplicities. Let $P$ be integer valued with degree $s\ge1$ and positive
leading coefficient, and fix $C_0>0$.

\begin{theorem}[Pisot and rank local laws]\label{cllt:pllt}\label{cllt:gllt}
For either $z=z_+$ or $z=z_G$, uniformly for integer
$0\le b\le C_0X^s$ and $k\in\mathbb Z$, on either sample,
\begin{equation}\label{cllt:plltformula}
 \begin{aligned}
 &\Pr_X(z(P(n)+b)=k)\\
 &\quad=D\Pr_X(z(P(n)+b)\equiv k\pmod D)
 \frac{\exp(-(k-\mu_+L)^2/(2\sigma_+^2L))}
      {\sqrt{2\pi\sigma_+^2L}}\\
 &\qquad\quad+O\!\left(\frac{(\log L)^{12}}{L}\right),
 \qquad L=s\log_\beta X.
 \end{aligned}
\end{equation}
The constants $\mu_+>0$ and $\sigma_+^2>0$ are the same in both
systems and are given by \eqref{cllt:pvariance} below. The residue
probability may be replaced by its finite common-torus formula in
Proposition~\ref{c:pisot-resonance} or Proposition~\ref{c:rank-resonance},
within the displayed error. The limiting value may also be used; on the
prime sample this quantitative replacement uses Dirichlet GRH.
For each fixed $b$, every sufficiently large integer in a class of
positive limiting prime probability occurs as $z(P(p)+b)$ at a prime $p$.
\end{theorem}

The Fourier estimates used away from the resonances are
Theorems~\ref{c:pisot-character} and~\ref{c:rank-character}. The
resonance factor in \eqref{cllt:plltformula} is the exact residue
probability of the input, not that of a model with independent digits.

\begin{corollary}[Multinacci ranks, including Tribonacci]\label{cllt:multinacci}
Let $r\ge2$, let $\beta$ be the positive root of
$f_r(t)=t^r-t^{r-1}-\cdots-t-1$, and let $z_G$ be the standard
digit sum in the increasing rank enumeration of binary words with no
$r$ consecutive ones. For every fixed modulus $m$, every residue has
probability $1/m+O_m(X^{-c_m})$ at $P(n)+b$, on the integer and prime
samples. Consequently the resonance multiplier in
\eqref{cllt:plltformula} is one, within its displayed error. For each fixed
$b\ge0$, every sufficiently large integer occurs as $z_G(P(p)+b)$
at a prime $p$. In particular this gives the point-probability and
prime-attainment assertions for Tribonacci in \cite[Problem 8]{DMS}.
\end{corollary}
\begin{proof}
Corollary~\ref{c:multinacci} proves the Pisot property, irreducibility,
the unit norm and the exact trace identity for these legal-word ranks.
Here $D=r-1$, while $G_0=1$ and $G_1=2$ give $H_0=1$ in
Proposition~\ref{c:rank-resonance}. The unit hypothesis makes its
modulus condition automatic, so \eqref{c:rank-congruence} proves the
asserted uniform one-input residues. Substitute the case $m=D$ in
\eqref{cllt:plltformula}; for $D=1$ the factor is one.
For a target $k$ choose $X=\beta^{k/(s\mu_+)}$.
The positive Gaussian main term is of order $k^{-1/2}$, whereas
the error is $O((\log k)^{12}/k)$, so the prime count is positive for
all sufficiently large $k$. Joint laws of several digit words still
need the common-torus residual law.
\end{proof}

\subsection{The word model and its variance}\label{cllt:pmarkov}
Let $h=\lceil L\rceil$, $U$ uniform on the real
interval $[0,\beta^h)$, and $a_*=\lfloor\beta\rfloor$.
The first $h$ digits from the high end down to zero
are generated by the cap chain of Lemma~\ref{c:cap-reset}, starting at 1. On the finite set of reachable caps, an edge from
$c$ with digit $j$, $0\le j<\beta c$, goes to
$c'=\min(1,\beta c-j)$ with probability
\[
                         p(c,j)=c'/(\beta c).
\]
This is the exact ratio of interval lengths.
The chain is primitive. Indeed $g_0$ zeros from any
state return to 1, and there is a zero loop at 1,
so one can pad the path via 1 to any target state
to obtain a common length. Let $M$ be the stochastic
matrix and $\pi$ its stationary probability. Set
\[
 a(c)=\sum_j p(c,j)j,\qquad
 \mu_+=\sum_c\pi_c a(c),\qquad
 (1-M)b=a-\mu_+\mathbf1,\quad \pi b=0 ,
\]
\begin{equation}\label{cllt:pvariance}
       \clpsig^2=\sum_c\pi_c\sum_j p(c,j)
                (j-\mu_++b(c')-b(c))^2 .
\end{equation}
All states have positive stationary mass. The system
for the auxiliary column $b$ has a unique solution
by primitivity and $\pi(a-\mu_+\mathbf1)=0$.
Since a digit one is possible at state 1, $\mu_+>0$.
If $\clpsig^2=0$, every edge increment in \eqref{cllt:pvariance}
vanishes; the zero loop at 1 then gives $\mu_+=0$, a contradiction.

Apply Lemma~\ref{a:markov-moments} to this cap graph,
with edge reward $j$, initial state $1$, and $n=h$.
Its Poisson equation and variance are exactly those above.
For the Perron eigenvalue $\lambda(z)$ of
$M(z)_{cc'}=\sum_{j:c\to c'}p(c,j)\exp(zj)$, put
$F(z)=\log\lambda(z)$. The lemma gives
\begin{equation}\label{cllt:pmgf}
 \clE\exp(z\clz(U))=\exp(hF(z))(1+O(|z|)),\qquad
 F(z)=\mu_+z+\tfrac12\clpsig^2 z^2+O(|z|^3).
\end{equation}
The decaying term in \eqref{a:markov-mgf} is absorbed in the
analytic factor $1+O(|z|)$, uniformly in $h$, because the other
eigenvalues have modulus strictly below $|\lambda(z)|$ on a smaller
disc. The same lemma supplies all even moments, uniformly in the
initial cap; this uniformity will be used for inner segments.

\subsection{Comparison on a growing number of inner digits}\label{cllt:pisot-inner}
Use the single polynomial input $v=P(n)+b$ of
Theorem~\ref{cllt:pllt} and the same real interval model $U$ for both
systems. Write $a_i(v)=e_i(v)$ and $c=1$ for the greedy digits,
and $a_i(v)=d_i(v)$ with the positive trace coefficient $c$ of
\eqref{c:rank-trace} for the rank digits. The full score is denoted
by $z(v)$ in either case; a fixed rank terminal table is included.
Write
\[
  t=\log L,\qquad u=\lceil t^5\rceil,\qquad
  w=\lceil t^9\rceil,\qquad J=2\lceil t^2\rceil,
  \qquad \clcI=[w,h-w)\cap\clZ .
\]
Apply Proposition~\ref{c:pisot-resonance}, respectively
Proposition~\ref{c:rank-resonance}, together with
Lemmas~\ref{c:ray-tori} and~\ref{c:table-modes}, at auxiliary parameter
$u$: $H=\beta^u$, $R=(A_3+1)u$, and class modulus
$T_1=B C_{\beta,c}D N_\beta^R=H^{O(1)}$, where $B=s!$.
The common coordinate is
\begin{equation}\label{cllt:inner-tori}
 t(n)=(\boldsymbol\alpha n^l/T_1)_{1\le l\le s}\pmod1,
 \qquad \boldsymbol\alpha=(\beta,\ldots,\beta^{d-1}),
 \qquad d_1=s(d-1).
\end{equation}
Its smoothed tables have frequencies at most $H^{C'}$ for a fixed
$C'$, total coefficient mass at most
$T_1(2H^{C'}+1)^{d_1}$, and mean absolute error $O(H^{-c_{\rm sm}})$ for some fixed $c_{\rm sm}>0$.
The unweighted marker error times $O(\log X)$ is absorbed in this
bound, since $u\gg\log\log X$.
Put $\chi(v)=\cle(lz(v)/D)$, $0\le l<D$.
We show that for every $0\le j\le J$ and
$i_1,\ldots,i_j\in\clcI$ with repetitions allowed,
\begin{equation}\label{cllt:pselected}
 \clE_X\left(\chi(v)\prod_{\nu\le j}a_{i_\nu}(v)\right)
 =
 \clE_X\chi(v)\ \clE\prod_{\nu\le j}e_{i_\nu}(U)
           +O(\exp(-c_{11} t^5)).
\end{equation}
The estimate is uniform over all such choices.
The selected-digit method has a precedent in
\cite[Theorem 3 and Lemma 8]{SteinerParry}; here the number of digits
grows with $L$, and the resonant mean is kept.

\paragraph{The rank displacement.}\label{cllt:rank-comparison}
For greedy digits Lemma~\ref{c:window-reading} gives the required
grid at height $\ell_i=i+2u$, with denominator $\lceil H^{10}\rceil$.
For ranks put $Y(v)=\sum_i d_i(v)\beta^i$.
The word of $Y(v)$ is greedy, and
\eqref{c:rank-displacement} gives $|Y(v)-v/c|\le C$.
Consequently
\[
 \operatorname{dist}\bigl(p_{\ell_i}(Y(v)),p_{\ell_i}(v/c)\bigr)
       \ll\beta^{-w-2u}=o(H^{-10}) .
\]
The proof of Lemma~\ref{c:window-reading} permits any fixed multiple
of $H^{-10}$ in the displacement, using the same cutting strips of
width $H^{-7}$. Thus its reading at $p_{\ell_i}(v/c)$ equals $d_i(v)$
outside the exceptional grid cells of Haar mass $O(H^{-c_0})$.
This is the only change in the inner reading. The rank resonance
table already includes the exact terminal cap and copy by
Lemma~\ref{c:rank-reading}; no uniform terminal multiplicity is assumed.
At the model input use the unshifted point $p_{\ell_i}(U)$ in both cases.

\paragraph{Nonzero modes.}
We now use these grids for every $a_i(v)$, with readouts bounded
by $a_*=\lfloor\beta\rfloor$. To distinguish a height from a digit
write $\ell_i=i+2u$.
Consider frequencies $|k_\nu|\le K_0'=\lceil H^{100(d+1)}\rceil$
on these individual tori. A product of such modes gives
the ordinary frequency
\[
       \lambda=-\sum_{\nu\le j}
                    \xi(k_\nu)\beta^{-\ell_{i_\nu}} .
\]
Whenever $\lambda\ne0$ one has
\begin{equation}\label{cllt:pinner}
 \beta^{-h+w-2u}(J K_0')^{1-d}\ll_\beta|\lambda|
       \ll_\beta J K_0'\beta^{-w}.
\end{equation}
For the lower bound multiply $\lambda$ by
$\beta^{\ell_{\max}}$, where $\ell_{\max}$ is the largest
of the indicated heights. A fixed integer multiple
is in $\clOO$ by \eqref{c:trace-dual}. All conjugates
are $O_\beta(J K_0')$ since only nonnegative powers
of the contracting conjugates now occur. The nonzero
norm and $\ell_{\max}<h-w+2u$ give the bound, including
when $\beta$ is a non-unit. In particular
\[
       |\clE\cle(\lambda U)|
                    \ll (\beta^h|\lambda|)^{-1}
                    \ll \exp(-c_{12}w)
                       \qquad(\lambda\ne0)
\]
for large $L$.

Uniformly for $\lambda\ne0$, for any additional Fourier
mode $k\cdot t(n)$ in \eqref{cllt:inner-tori} with $|k|\le H^{C'}$
(including zero), and with or without any class
$n\equiv v_0\bmod T_1$, we have
\begin{equation}\label{cllt:pinnerphase}
 \left|\clE_X \clind_{n\equiv v_0\bmod T_1}
           \cle(\lambda v/c+k\cdot t(n))\right|
                  \ll\exp(-c_{13}w).
\end{equation}
Expand the class into rational linear phases of total
absolute coefficient one. With $A_0=\operatorname{lc}(P)$, the leading
coefficient at degree $s$ is
\[
     A_0\lambda/c+\frac{k_s\cdot\boldsymbol\alpha}{T_1}
                       +\clind_{s=1}\frac{q}{T_1}.
\]
Take $R'=\beta^{w/(1000d(s+1))}$ and
$Y\ge X/(2R')$. If $k_s\ne0$, the latter two terms
together have distance to any rational of denominator
$\le R'$ at least
\[
            \gg\big(T_1 (R')^d H^{(d-1)C'}\big)^{-1}
\]
by the algebraic norm: a nonzero integral combination of $1,\beta,\ldots,\beta^{d-1}$ has the product of its conjugate absolute values at least one, up to the fixed cleared denominator.
This dominates both $|A_0\lambda/c|$ and $R'Y^{-s}$ since
$\log H=O(t^5)=o(w)$. If $k_s=0$, two distinct rationals
have distance at least $1/(T_1 R')$, which again suffices.
At the identical rational we need
$Y^s|A_0\lambda/c|>R'$, and this follows from
\eqref{cllt:pinner}, since
\[
 Y^s|\lambda/c|\gg
      (2R')^{-s}\beta^{w-2u}(JK_0')^{1-d}
                      \gg \beta^{w/2}.
\]
Thus the leading coefficient is nonzero. Lemma~\ref{a:classical-prime-minor-leading} for $s\ge2$ and Lemma~\ref{a:linear-minor} for $s=1$ apply with $1\le R'\le Y^{1/4}$ on
these dyadic intervals for the two required weights.
After summing lengths, the smaller segment costs
$O(\log(2X)/R')$ in normalized expectations. All fixed
powers of $\log(2X)$ are absorbed into the exponential
saving. This proves \eqref{cllt:pinnerphase}, with no condition on
the lower coefficients of $P$ or on $b$.

\paragraph{Grids and products.}
For each single digit, every nonzero frequency gives $\lambda\ne0$
by \eqref{c:trace-dual}. Equations \eqref{cllt:pinner} and
\eqref{cllt:pinnerphase} bound its nonconstant marginal modes on
both samples and on $U$ by $\exp(-c_{14}w)$.
Apply \eqref{cllt:readout-error} after division by $a_*$, with
$K=K_0'=\lceil H^{100(d+1)}\rceil$, dimension $d$ and
$B=O(H^{10})$, the total number of grid hyperplanes.
Apply it also to the failed-cell indicator, of Haar mass
$O(H^{-c_0})$. Since
$H^{10}K^{-1/8}=O(H^{-c})$ and $K^d\exp(-c_{14}w)=O(H^{-c})$,
the mean absolute digit replacement error is $O(H^{-c_{16}})$
in all three measures, including the rank displacement above.

Approximate $\chi(v)$ separately by its resonant readout and smoothing
at parameter $u$ in the corresponding resonance proposition and Lemma~\ref{c:table-modes}, with
$O(H^{-c_{17}})$ mean absolute error on each sample.
Here $u\gg(\log\log X)^2$ and $H=X^{o(1)}$, so the marker and smoothing estimates apply within their stated ranges.

All approximations preserve the modulus bounds, so
accumulated replacement errors in products of $j\le J$
digits and the resonance are
$O((J+1)(1+a_*)^J H^{-c_{18}})$ for some $c_{18}>0$.
Expand the smoothed digit product in modes first.
When $\lambda=0$ its contribution on the sample
factors exactly as its constant value times the
sample mean of the smoothed resonance. It has the
same digit value on $U$, including all exact frequency
relations. For $\lambda\ne0$ expand the smoothed
resonance too and apply \eqref{cllt:pinnerphase} on the
sample and the integral estimate on $U$. The total
absolute coefficient sum including residues is at most
\[
   T_1(2H^{C'}+1)^{d_1}
                  \big((2K_0'+1)^d a_*\big)^J
                     \le\exp(O_{\beta,c,s}(t^7)).
\]
This is absorbed by the saving in $w$. Reversing the
approximations proves \eqref{cllt:pselected}.

\subsection{The common local inversion}
Set
\[
 Y_1(v)=\sum_{i\in\clcI}a_i(v)-\mu_+L,\qquad
 Y_2(U)=\sum_{i\in\clcI}e_i(U)-\mu_+L .
\]
The greedy input has zero digits above $h+O_{P,C_0}(1)$.
The rank input has the same length bound because its positive
eventual trace weights satisfy $G_i\asymp\beta^i$; its terminal
table is fixed and bounded. Hence in both cases
\[
 z(v)=Y_1(v)+\mu_+L+O(w),\qquad
 \clz(U)=Y_2(U)+\mu_+L+O(w).
\]
Expanding a centered power of order $j\le J$ in
\eqref{cllt:pselected} costs coefficient mass at most
$(h+\mu_+L)^j=\exp(O(t^3))$. Therefore
\begin{equation}\label{cllt:pmom}
 \clE_X(\chi(v)Y_1(v)^j)
  =\clE_X\chi(v)\ \clE Y_2(U)^j+O(\exp(-c_{19}t^5)).
\end{equation}
The following data check the common central comparison.
The inner model is a segment of the cap chain of length $L+O(w)$,
with its own initial row. Lemma~\ref{a:markov-moments}, including
the change of center by $O(w)$, gives
$\clE|Y_2|^{2r}\le4(CL)^r r!$ for $r=\lceil C_1\log L\rceil$;
here $w=o(\sqrt L)$ and $C_1$ is any fixed constant.
In Lemma~\ref{a:central-comparison} use
\[
 (X,Y,\chi,a)=(Y_1,Y_2,\cle(lz(v)/D),\clE_X\chi),\quad
 \Delta_0=0,\quad \Delta_j=O(\exp(-c_{19}t^5)).
\]
The unweighted even comparison is \eqref{cllt:pmom} with $l=0$;
$2r\le J$ for large $L$. Thus the first error regime of that lemma
applies, with $M=10$ and
$T=A_2\sqrt{t/L}$. Restore the omitted digits at cost $O(w|x|)$
and use \eqref{cllt:pmgf}. Since $h=L+O(1)$,
$L|x|^3\le A_2^2t|x|=O(w|x|)$ for $|x|\le T$, giving
\begin{align*}
 \clE_X\cle((l/D+x)z(v))
 ={}&\clE_X\chi(v)\,\cle(\mu_+Lx)
                    \exp(-2\pi^2\clpsig^2Lx^2)\\
    &+O(w|x|).
\end{align*}
Throughout, $\chi(v)$ is the character of the full score, including the
terminal contribution for ranks.

For Lemma~\ref{a:lattice-inversion} take dimension one,
lattice $D=|f(1)|$, center $m=\mu_+L$, variance
$\Sigma=\clpsig^2L$, boundary parameter $w=\lceil t^9\rceil$,
and $\delta=0$, $M=10$. Finite Fourier expansion of
$\mathbf1_{z(v)\equiv k\ (D)}$ in the preceding formula gives its
central hypothesis with the exact mass
$\rho_{[k]}=\Pr_X(z(v)\equiv k\pmod D)$.
For both samples the corresponding one-input character theorem,
\ref{c:pisot-character} or \ref{c:rank-character}, gives the full-torus
bound $O(L^7\exp(-cL\|Dx\|^2))$, since
$L=s\log_\beta X$. This checks the off-center hypothesis after
residue selection by the final observation in Section~\ref{a:local-tools}.
Choose $A_2$ as the lemma requires. Its error is
$O(wT^2+L^{-10})=O(t^{10}/L)$, which is within
\eqref{cllt:plltformula}. Its main-term multiplier is exactly
$D\rho_{[k]}$.
Propositions~\ref{c:pisot-resonance} and~\ref{c:rank-resonance}
give the respective finite or limiting replacements; on primes the
quantitative limiting-value replacement uses Dirichlet GRH.
For positive limiting prime probability at fixed $b$, take
$X=\beta^{k/(s\mu_+)}$. The main term is $\gg k^{-1/2}$ and the
error is $o(k^{-1/2})$, proving prime attainment.
This completes Theorem~\ref{cllt:pllt} in both of its cases.

\paragraph{Small frequencies.}
Take $l=0$ in the central formula above, with $A_2$ large. For
$T\le|x|\le1/(2D)$ the full-torus bound and the Gaussian are both
$O(L^{-1})=O(|x|L^{-1/2})$. Hence, on either sample and uniformly for
$|x|\le1/(2D)$ and $0\le b\le C_0X^s$,
\[
 \clE_X\cle(xz(P(n)+b))
 =\cle(\mu_+Lx)\exp(-2\pi^2\clpsig^2Lx^2)+O\big(|x|(\log L)^9\big).
\]
This is the analogue of \cite[(1.8)]{DMS}, in particular for the
multinacci ranks of Corollary~\ref{cllt:multinacci}.

\subsection{Ostrowski local laws and the preperiod correction}
\label{cllt:ostrowski-laws}
Let $\alpha=[0;a_1,a_2,\ldots]$ satisfy $1\le a_j\le A_*$.
Write $(p_{-1},p_0)=(1,0)$, $(q_{-1},q_0)=(0,1)$, with the
usual recurrence $u_{j+1}=a_{j+1}u_j+u_{j-1}$. In the canonical
expansion $v=\sum_{j\ge0}d_j(v)q_j$, one has $d_0<a_1$,
$0\le d_j\le a_{j+1}$ and $d_j=a_{j+1}$ forces $d_{j-1}=0$.
Put $z(v)=\sum_jd_j(v)$. Let $d$ be the gcd of the partial quotient
values occurring infinitely often, and assume
\begin{equation}\label{cllt:o-density}
 \gcd\{a:\ a\text{ occurs with positive lower density}\}=d.
\end{equation}
Choose $j_0$ beyond the last value not divisible by $d$, and let
$r_*,s_*\pmod d$ solve $r_*q_j+s_*p_j\equiv1$ for
$j=j_0,j_0+1$. The recursion propagates this equality to all $j\ge j_0$.
Using the circle prefix digits of Lemma~\ref{c:ostrowski-detection}, put
\[
 C(x)=\sum_{j<j_0}(1-r_*q_j-s_*p_j)d_j(x),\qquad
 G_c(x)=r_*c+s_*\lfloor d\{x\}+\alpha\rfloor+C(dx)\pmod d.
\]
Proposition~\ref{c:ostrowski-resonance} proves the exact identity
\begin{equation}\label{cllt:o-identity}
 z(v)\equiv G_v(\alpha v/d)\pmod d.
\end{equation}
Each $G_c$ is a finite arc function, depending only on $c\pmod d$.
When $(s_*,d)=1$ it is Haar-uniform modulo $d$, since
$G_c(x+1/d)=G_c(x)+s_*$. Purely periodic continued fractions with
all partial quotients divisible by $d$ allow $j_0=0$ and
$r_*=s_*=1$. A preperiod can change this conclusion: for
$[0;1,2,2,\ldots]$ every $q_j$ is odd, so $z(v)\equiv v\pmod2$.

We recall the quantitative coordinates needed in the proof. Set
$e_j=q_j\alpha-p_j=(-1)^jt_j$, $b_h=(e_{h-1},e_h)$,
$l_h=(q_{h-1},q_h)$ and $P_h(v)=b_hv\pmod1=L_h(\alpha v)$ for
integral $v$, where $L_hx=l_hx\pmod1$. The detection cells in
Lemma~\ref{c:ostrowski-detection} have a uniformly bounded number of
bounded edges; their radius-$u$ boundary neighborhoods have area $O(u)$.
Moreover $q_{j+2}\ge2q_j$, $q_{j+1}\le(A_*+1)q_j$ and
\begin{equation}\label{cllt:o-bad}
 \|l\alpha\|\ge\frac{1}{4(A_*+1)|l|}\quad(l\in\mathbb Z\setminus\{0\}).
\end{equation}
Indeed take the first $q_j\ge2|l|$. Then $q_j\le2(A_*+1)|l|$,
$l p_j-uq_j\ne0$ for every integer $u$, and
$q_j|l\alpha-u|\ge1-|l|t_j>1/2$.
The only integral relation between the two coordinates of $b_h$ is
trivial; for the circle row $l_h$, the shortest nonzero integral
relation is a multiple of $(q_h,-q_{h-1})$. These facts explain the
injectivity at the truncated Fourier frequencies used below.
Put $B=s!$ and $A_0=\operatorname{lc}(P)$.

\paragraph{The exact local formula.}\label{cllt:o-limit}
Assume \eqref{cllt:o-density}. Fix $C_0>0$, take $X$ large and
any integer $0\le b\le C_0X^s$. Write $V=P(n)+b$, and sample
$n$ uniformly up to $X$ among the positive integers or among
the primes, using the zero completion at negative inputs. Let $L$ be the first
index with $q_L\ge X^s$. Thus $q_L\asymp X^s$, $L\asymp\log X$.
Take $U$ uniform on $[q_L]$ and set
$M_L=\clE z(U)$, $V_L=\operatorname{Var}(z(U))$.
Define a probability measure on $\clZ/d\clZ$ by
\[
 \rho_X(k)=\sum_{c\in[Bd]}\Pr(n\equiv c\bmod Bd)
       \Pr_x(G_{P(c)+b}(x)=k\bmod d),\qquad x\text{ Haar on }\clT.
\]
Let $\widehat\rho_X(j)=\sum_{k\in[d]}\rho_X(k)\cle(jk/d)$.

\begin{theorem}\label{cllt:o-llt}
We have $M_L,V_L\asymp L$ and, uniformly for integers $k$,
\begin{equation}\label{cllt:o-gauss}
 \Pr(z(V)=k)=
 \frac{d\rho_X(k)}{\sqrt{2\pi V_L}}
       \exp\left(-\frac{(k-M_L)^2}{2V_L}\right)
   + O\left(\frac{(\log L)^9}{L}\right).
\end{equation}
The constants are uniform in the allowed shifts $b$. More precisely,
with $\phi_X(t)=\clE\cle(tz(V))$ one has uniformly for real $t$
\begin{equation}\label{cllt:o-phibound}
 |\phi_X(t)|\ll L^7 X^{-c\|dt\|^2},
\end{equation}
and for $j\in[d]$, $|t|\le1/(2d)$,
\begin{align}
 \phi_X(j/d+t)
  &=\widehat\rho_X(j)\cle(M_Lt)\exp(-2\pi^2 V_L t^2)\notag\\*
  &\quad+O\big(|t|(\log L)^8+
             \clind_{j\ne0}\exp(-c'(\log L)^2)\big).
                                            \label{cllt:o-small}
\end{align}
For $(s_*,d)=1$ we have $d\rho_X(k)=1$. In this case for
every fixed $b\ge0$ and all sufficiently large integers $k$
there is a prime $p$ with $z(P(p)+b)=k$.
\end{theorem}

\begin{lemma}[Uniform word moments]\label{cllt:o-mgf}
On a complex disc about zero of fixed radius, for $L\ge2$,
\[
 \log\clE\exp(tz(U))=M_L t+V_L t^2/2+O(L|t|^3).
\]
The branch vanishes at zero. Both coefficients $M_L,V_L$ are
of order $L$ for large $L$ and their successive differences are
bounded.
\end{lemma}
\begin{proof}
Write $S_a(t)=\sum_{j=0}^{a-1}\exp(jt)$ and
$A_l(t)=\sum_{0\le v<q_l}\exp(t z(v))$. Enumeration by the high
digit gives $A_0(t)=1$, $A_1(t)=S_{a_1}(t)$, and
\[
 A_l(t)=S_{a_l}(t)A_{l-1}(t)+\exp(a_l t)A_{l-2}(t)\quad(l\ge2).
\]
Here $A_0(t)$ is unrelated to the leading coefficient of $P$.
The ratios $r_l=A_l/A_{l-1}$ at zero lie in $[1,A_*+1]$.
For $l\ge2$ they lie in
$[1+1/(A_*+1),A_*+1]$. On a sufficiently small fixed disc
all $r_l$ are analytic and uniformly close to their value at zero.
Indeed choose $0<\delta<1/(4(A_*+1))$ and $\tau>0$ so small
that the maps
$F_a(t,r)=S_a(t)+\exp(a t)/r$, $1\le a\le A_*$, have Lipschitz
constant $\lambda<1$ in $r$ for $|t|\le\tau$ and
$\Re r\ge1+1/(A_*+1)-\delta$. Use
$\exp(A_*\tau)/(1+1/(A_*+1)-\delta)^2$ for that constant.
Decrease $\tau$ further so their changes in $t$ from zero
on the real interval of $r_l(0)$, $l\ge2$, are
$\le(1-\lambda)\delta$, and both $r_1,r_2$ have change
$\le\delta$ with no poles. These initial choices involve finitely
many possible first digits. Induction using $r_l=F_{a_l}(t,r_{l-1})$
proves the assertion.

Thus $\log(A_L(t)/q_L)=\sum_{l=1}^L\log(r_l(t)/r_l(0))$
is a sum of analytic terms uniformly bounded on a fixed disc.
Cauchy's estimates on a smaller disc prove the expansion and
bounded differences, since the first two derivatives of the
logarithm of a moment generating function at zero are the mean
and variance. For lower bounds condition a uniform legal word of
length $L$ on all digits except the centers $2,5,8,\ldots$
at most $L-2$. Given the other digits the centers are independent
and uniform on their allowed sets because no digit constraint
joins two centers. If both neighbors are zero the center has
all values from $0$ to $a_{j+1}$, giving conditional mean
at least $1/2$ and variance at least $1/4$. Both neighbors
are zero with probability at least $(A_*+1)^{-3}$ because one
may replace the entire triple by zeros without violating any
rule, with at most $(A_*+1)^3$ preimages. Nonnegativity for the
mean and the law of total variance now give the lower bounds.
\end{proof}

\paragraph{Period constants.}
For an eventually periodic tail of period $p$ define the product
$M(t)$, in chronological order with the earliest factor on the
right, of the $p$ matrices
\[
 \begin{pmatrix} S_{a_l}(t)&\exp(a_l t)\\1&0\end{pmatrix}
\]
over any full period starting at $l\ge2$ in that tail.
Let $\lambda(t)$ be the root of its characteristic polynomial
which is largest and positive at zero. For $p\ge2$ the product
at zero is positive, and for $p=1$ its square is positive.
In either case the two eigenvalues are distinct, the other of
strictly smaller modulus, by the quadratic formula and the
positive off-diagonal entries and trace. Both are analytic near
zero. For $L$ increasing by whole periods the vector
$(A_L(t),A_{L-1}(t))$ is a fixed remainder product times a
power of $M(t)$ times a fixed initial vector. At zero the
dominant projection has a positive first coordinate after the
remainder, since both left and right dominant eigenvectors can
be taken strictly positive and the initial vector is positive.
Diagonalizing analytically on a small disc gives
$\log A_L(t)=(L/p)\log\lambda(t)+O(1)$ there, with bounded
analytic remainder. Indeed factor out the dominant power and
bound the other by a fixed geometric ratio, treating the
finitely many remainders separately. As $\log q_L=s\log X+O(1)$,
\begin{equation}\label{cllt:o-linear}
 M_L=(\log\lambda)'(0)\frac{s\log X}{\log\lambda(0)}+O(1),
 \qquad
 V_L=(\log\lambda)''(0)\frac{s\log X}{\log\lambda(0)}+O(1).
\end{equation}
In particular these constants are positive by Lemma~\ref{cllt:o-mgf}.
Either linear expression may replace its coefficient in
\eqref{cllt:o-gauss}. Indeed the Gaussian density has derivatives
$O(1/L)$ and $O(L^{-3/2})$ in the location and variance,
respectively, uniformly in $k$ by boundedness of Gaussian times
fixed powers. The change in \eqref{cllt:o-small} is $O(|t|)$ by
the same parameter differentiation of the characteristic function.

\paragraph{Selected positions.}
Put
\[
 w=\lceil(\log L)^8\rceil,\quad D=2\lceil(\log L)^2\rceil,
 \quad K=\lceil\exp((\log L)^4)\rceil,
 \qquad \mathcal I=[w,L-w)\cap\clZ .
\]
For $0\le r\le D$, $i_1,\ldots,i_r\in\mathcal I$ with repetitions
allowed, and $j\in[d]$, we claim
\begin{equation}\label{cllt:o-compare}
 \clE\left[\cle(j z(V)/d)\prod_{l=1}^r d_{i_l}(V)\right]
 =\widehat\rho_X(j)\clE\prod_{l=1}^r d_{i_l}(U)
       +O(\exp(-c_2(\log L)^4)).
\end{equation}
The digit at $i$ is an exact bounded readout of $P_{i+1}$ using Lemma~\ref{c:ostrowski-detection} on $[i,i+1)$, with uniform boundary neighborhood
area $O(u)$ at radius $u$. For $V$ use \eqref{cllt:o-identity} at
each residue $n\equiv c\bmod Bd$ and hence a fixed arc function
$\cle(jG_{P(c)+b}(x)/d)$ at $x=\alpha V/d$.
The number of its endpoints is uniformly bounded since only
$f\bmod d$ matters for $G_f$.

Consider first the digit frequencies, taking $|k_l|\le K$ in
$\clZ^2$. Put
\[
 \lambda=\sum_{l=1}^r k_l\cdot b_{i_l+1}=m\alpha-u,
 \quad m=\sum_{l=1}^r k_l\cdot l_{i_l+1}\in\clZ,\quad u\in\clZ .
\]
Here $|m|\ll DKq_L 2^{-w/2}$ by growth of the denominators, and
$|\lambda|\ll DK 2^{-w/2}=o(1)$ by decay of $t_i$.
If $\lambda\ne0$ then $m\ne0$, and \eqref{cllt:o-bad} yields
\begin{equation}\label{cllt:o-gap}
 |\lambda|\gg 2^{w/2}/(DKq_L).
\end{equation}
In particular $|\clE\cle(\lambda U)|\ll DK2^{-w/2}$ by the geometric sum.
For one nonzero individual frequency $k_l$ the scalar
$k_l\cdot b_{i_l+1}$ is nonzero by irrationality and coprimality because
$q_{i_l+1}\gg 2^{w/2}>K$.

Let $|k|\le K$ be an integer frequency at $\alpha V/d$.
If $(k,\lambda)\ne(0,0)$ we have, for every $a\in[Bd]$,
\begin{equation}\label{cllt:o-momphase}
 \left|\clE\cle\left((\lambda+k\alpha/d)V+a n/(Bd)\right)\right|
       \ll\exp(-c_3w).
\end{equation}
To verify this put $R=2^{w/(100s)}$ and consider dyadic intervals
$[Y,2Y)$ with $Y\ge X/R$. The omitted indices have probability
$O(R^{-1}\log(2X))$ by $\pi(X)\gg X/\log(2X)$
(Lemma~\ref{a:glob-prime-bounds}) and the bounded number of
negative inputs. Let $\eta$ denote the coefficient of degree $s$
in the phase. For $1\le v\le R$,
\[
 Bd\|v\eta\|\ge
    \|vB A_0(d\lambda+k\alpha)\|.
\]
If $k\ne0$, the term involving $k$ has distance
$\gg (RK)^{-1}$ by \eqref{cllt:o-bad}, and the perturbation
$O(RDK2^{-w/2})$ is negligible. If $k=0$ the right side equals
$vB A_0 d|\lambda|$ since the latter tends uniformly to zero.
It is $\gg v2^{w/2}/(DK X^s)$ by \eqref{cllt:o-gap}. In both
cases $\|v\eta\|>vR Y^{-s}$ for large $X$. This also handles
the rational linear term when $s=1$ and shows that $\eta\ne0$.
Lemma~\ref{a:classical-prime-minor-leading} for $s\ge2$, or Lemma~\ref{a:linear-minor} for $s=1$, applies since
$R\le Y^{1/4}$. Summing dyads and absorbing the powers of
$\log(2X)$ and normalization for the prime sample proves
\eqref{cllt:o-momphase}.

Normalize the digits by $A_*$. Apply Lemma~\ref{a:readout-smoothing}
to the two-dimensional digit readouts and the one-dimensional arc
readout, with cutoff $K$, $B=O(1)$ and marginal error
$e=\exp(-c_3w)$ from \eqref{cllt:o-momphase} and the preceding
model bound. Telescoping and restoring normalization cost
\[
 O\big(A_*^D(D+1)(K^{-1/8}+K^2\exp(-c_3w))\big).
\]
All errors are bounded before residue restriction.

There are at most $(3K)^{2D+1}$ terms per residue after smoothing,
of modulus at most $A_*^D$. On the $V$ side use the finite Fourier
expansion of the residue indicator and apply
\eqref{cllt:o-momphase} unless $k=0,\lambda=0$. For these exact
zeros the indicator contributes its probability and the
arc coefficient its Haar integral. The sum over $c$ therefore
contributes $\widehat\rho_X(j)$. The digit terms with
$\lambda=0$ coincide exactly with those on the $U$ side, including
all nontrivial cancellations. All other $U$ terms use the geometric
bound. Finally $D\log K=O((\log L)^6)=o(w)$ and
$D\log A_*=o(\log K)$. These estimates prove \eqref{cllt:o-compare}.

\paragraph{Completion of the local law.}
Put $Y(v)=\sum_{i\in\mathcal I}d_i(v)-M_L$.
Both samples have digits zero from $L+O_{P,C_0}(1)$ on, so this
drops $O(w)$ from the full sum. For $r=\lceil C_1\log L\rceil$,
Lemma~\ref{cllt:o-mgf} at both real parameters
$\pm\sqrt{2r/L}$ and
$x^{2r}\le(2r)!\exp(ux)u^{-2r}$ give
$\clE|z(U)-M_L|^{2r}\le4(CL)^r r!$ after increasing $C$.
The same holds for $Y(U)$ because $w=o(\sqrt L)$.
For $0\le l\le D$ the coefficient mass of $Y^l$ is at most
$(CL)^D$. Thus \eqref{cllt:o-compare} gives
\[
 \clE\left[\cle(jz(V)/d)Y(V)^l\right]
    =\widehat\rho_X(j)\clE Y(U)^l+O(\exp(-c_4(\log L)^4)).
\]
Use Lemma~\ref{a:central-comparison} with
\[
 (X,Y,\chi,a)=(Y(V),Y(U),\cle(jz(V)/d),\widehat\rho_X(j)),
 \quad \Delta_l=O(\exp(-c_4(\log L)^4)).
\]
Its unweighted even comparison is the same formula at $j=0$;
$2r\le D$ for large $L$. At order zero the error is zero when
$j=0$, and otherwise has the displayed bound. The first error
regime therefore applies, for any fixed central width
$A\sqrt{\log L/L}$ and $M=6$. Restore the dropped digits in
$\cle(tz)$ while keeping the full resonance character unchanged:
\[
 \phi_X(j/d+t)=\widehat\rho_X(j)\clE\cle(tz(U))+
       O_A(|t|w+\clind_{j\ne0}\exp(-c_5(\log L)^2)).
\]
Apply Lemma~\ref{cllt:o-mgf} at $2\pi i t$, with exponent error
$O(L|t|^3)=O_A(|t|\log L)=o(1)$. This gives
\eqref{cllt:o-small} on the small arcs.

By Theorem~\ref{c:ostrowski-character} at one position, zero twist, full interval
and progression and the chosen sample weight, we have
\eqref{cllt:o-phibound} using the prime lower bound again.
Choose $A$ so large that for
$A\sqrt{\log L/L}\le |t|\le1/(2d)$ both the bound
$L^7 X^{-c d^2 t^2}$ and the Gaussian
$\exp(-2\pi^2 V_L t^2)$ are $O(L^{-5})$.
Such a choice follows from $V_L,\log X\gg L$ and extends
\eqref{cllt:o-small} as stated.
Apply Lemma~\ref{a:lattice-inversion} with dimension one,
lattice $d$, center $M_L$, variance $V_L\asymp L$,
$w=\lceil(\log L)^8\rceil$, $\delta=\exp(-c'(\log L)^2)$,
and $M=5$. The full-torus bound \eqref{cllt:o-phibound} supplies
the off-center hypothesis. Fourier expansion of the fixed residue
indicator in \eqref{cllt:o-small} gives the central hypothesis.
At $t=0$ it also says that the residue mass differs from
$\rho_X(k)$ by $O(\delta)$; replacing that mass in the central
formula or the Gaussian main term has the same allowed error.
The inversion error is $O(w\log L/L)$, proving
\eqref{cllt:o-gauss} with its full preperiod factor.

When $(s_*,d)=1$, uniformity of $G_c$ gives $d\rho_X(k)=1$.
For each large integer $k$ take the first $L$ with $M_L\ge k$,
which exists and satisfies $M_L=k+O(1)$ by the word lemma.
Set $X=q_L^{1/s}$, so the cutoff index is exactly $L$ for
large $k$. For fixed $b$ the main term is positive of order
$L^{-1/2}$ and dominates the error. This proves
Theorem~\ref{cllt:o-llt}. \hfill$\square$

\paragraph{Comparison with Problem 5.}\label{cllt:problem-five}
For a purely periodic example with gcd one take
$\alpha=[0;\overline{2,3}]$. More generally let the continued
fraction be eventually periodic with $d=1$. Take $P(n)=n,b=0$.
The large-prime existence assertion, local law with error
$O_\varepsilon((\log X)^{-1+\varepsilon})$ in probability and
all fixed residue laws have now been proved.
The first bound of the exponential-sum assertion follows from
Theorem~\ref{c:ostrowski-character}, interpolating its right side with $O(X)$
by the geometric mean to get $O(X^{1-c\|t\|^2/2}\log^3(2X))$.
For the small arc take $j=0$ in \eqref{cllt:o-small} and use
\eqref{cllt:o-linear}. The error $O(|t|(\log L)^8)$ is
$O_\nu(|t|(\log X)^\nu)$ for every $\nu>0$, in particular on
the range of (1.8) of \cite{DMS}. Thus all four analogues hold
on this class. For pure periods with $d>1$ the local law and
the residue assertion still hold at one position. Our uniform
large-arc estimate there has $\|dt\|$ in the exponent.

\subsection{Fibonacci cells, localized changes, and finite block averaging}
\label{cllt:fibonacci-geometry}
This section collects the facts about Fibonacci circle digits used for
block scores and for the mixed laws, with the endpoint conventions needed
when an offset measure has atoms.
Put $\varphi=(1+\sqrt5)/2$, $\psi=-\varphi^{-1}$,
$F_0=0,F_1=1,F_{h+2}=F_{h+1}+F_h$, and
\[
 p_h(v)=(\varphi^{-h}v,\varphi^{-h-1}v)\pmod1,\qquad
 L_h(x)=((-1)^{h+1}F_hx,(-1)^hF_{h+1}x)\pmod1.
\]
For integral $v$, $p_h(v)=L_h(\varphi v)$.

\begin{lemma}[Exact Fibonacci geometry]\label{cllt:fibonacci-cells}
Let $h\ge2$. The legal word in $[2,h)$ of integer value $u$ is read by the circle arc
\begin{equation}\label{cllt:fibonacci-arcs}
 u\varphi+(-1)^h(-\varphi^{1-h},\varphi^{-h})
 \quad\hbox{or}\quad
 u\varphi+(-1)^h(-\varphi^{-1-h},\varphi^{-h}),
\end{equation}
according as its last digit is zero or one; for $h=2$ the word is empty
and its last digit is the digit zero at index one. After multiplication
by $(-1)^h$ each arc is an open interval $(\ell,r)$ with $\ell<r$; we add
its left endpoint, so the arc is $[\ell,r)$ and the reading is right
continuous. These half-open partitions refine.
For a word $w$ in $[a,h)$, $2\le a<h$, let
$M=\sum_{j=a}^{h-1}w_jF_j$, $R=F_{a-w_a}$, and let
$b=-\varphi$ or $-\varphi^{-1}$ according as $w_{h-1}=0$ or $1$.
Its cell for $p_h(v)$ is the projection of
\begin{equation}\label{cllt:fibonacci-polygon}
 M\le F_{h+1}x+F_hy<M+R,\qquad b\le y-x/\varphi<1.
\end{equation}
There are $O(\varphi^{h-a})$ cells, each with a bounded number of bounded
edges. The reading on $L_h(x)$ agrees with the circle reading in cell
interiors, including at a circle endpoint if the point is in the interior.
Under Haar measure the digits, starting with digit zero at index one,
form the Markov chain
\begin{equation}\label{cllt:fibonacci-chain}
 P_{00}=\varphi^{-1},\quad P_{01}=\varphi^{-2},\quad P_{10}=1.
\end{equation}
\end{lemma}
\begin{proof}
Legal words in $[2,h)$ enumerate $[F_h]$ by induction: those with a
high one form $F_{h-1}+[F_{h-2}]$. The possible remaining circle tail
is $-\sum_{i\ge h}\psi^i\delta_i$. Its extrema are the two geometric
series obtained by choosing alternate places, with the first place
forbidden when the last prefix digit is one. This gives
\eqref{cllt:fibonacci-arcs}. Subdividing by the next digit gives abutting
arcs; their diameters tend to zero. A finite tail is an interior point,
and right continuity gives the stated half-open convention.

For the polygons put $d_h=(\varphi^{-h},\varphi^{-h-1})$ and
$e_h=(F_h,-F_{h+1})$. Their lifts are
$[M,M+R)d_h+(-1,-b]\varphi^{-h}e_h$, since
$F_{h+1}+F_h/\varphi=\varphi^h$. At $a=2$ the first-coordinate strips
have unit width. The integer lattice maps onto the integers in that
coordinate, and its kernel is generated by the primitive vector $e_h$.
Also $d_h\equiv(-1)^{h+1}\varphi e_h\pmod{\mathbb Z^2}$.
Reducing each strip to the circle along $e_h$ gives exactly the preceding
arcs. For larger $a$, the consecutive prefix values
$M,\ldots,M+R-1$ have the same high word, proving the formula and the
tiling. Each lift lies in a fixed bounded square, and each edge has
bounded length. Agreement on the integral points follows directly;
density of $\varphi\mathbb Z\pmod1$ and right continuity give the
circle assertion in interiors. Finally the ratios of the child-arc
lengths to their parent lengths are exactly \eqref{cllt:fibonacci-chain}.
\end{proof}

\begin{lemma}[Localization]\label{cllt:fibonacci-localization}
For $u=a+b\varphi\in\mathbb Z[\varphi]$ define
\begin{equation}\label{cllt:fibonacci-B}
 B_k(u)=aF_k+bF_{k+1}
       =\frac{\varphi^ku-\psi^ku'}{\sqrt5},\qquad
 \varphi B_k(u)\equiv-\psi^ku'\pmod1.
\end{equation}
For large $k$, translation of a Haar circle point by $\varphi B_k(u)$
changes no digit outside $[k-R,k+R)$ except on a set of measure
\begin{equation}\label{cllt:fibonacci-shift}
 100(1+|u|+|u'|)\varphi^{-R}.
\end{equation}
Off this set the integer value of the word on $[k-R,k+R)$ increases by
exactly $B_k(u)$. For any fixed legal separator $0z$, the probability
of no occurrence in an interval of $m$ digits is at most
\begin{equation}\label{cllt:fibonacci-marker}
 E_z(m)=(1-\varphi^{-2(|z|+1)})^{\lfloor m/(|z|+1)\rfloor}.
\end{equation}
\end{lemma}
\begin{proof}
The identities \eqref{cllt:fibonacci-B} follow from the Fibonacci
recurrence and Binet's formula, also for fixed negative powers of
$\varphi$ when $k$ is large. Crossing a prefix endpoint below $k-R$
has probability at most $F_{k-R}\|\varphi B_k(u)\|$.
For the high digits use first $x=\varphi n$. Every high continuation
from index $k+R$ occupies a consecutive run of at least $F_{k+R-1}$
integers, so the upper density of changes under $n\mapsto n+B_k(u)$
is at most $|B_k(u)|/F_{k+R-1}$ in either direction. Irrational-rotation
averaging proves this for each finite range of high digits under Haar;
increasing union gives the full high tail. Binet's formula bounds the
sum by \eqref{cllt:fibonacci-shift}. On exterior agreement the middle
integer word values differ by exactly $B_k(u)$: subtracting the
convergent circle expansions gives equality of the corresponding
multiples of $\varphi$ modulo one, and irrationality identifies the
integer coefficients. Finally, each disjoint trial for $0z$ has
conditional probability at least $\varphi^{-2(|z|+1)}$ under
\eqref{cllt:fibonacci-chain}; multiplying the failure bounds proves
\eqref{cllt:fibonacci-marker}.
\end{proof}

\begin{lemma}[Finite expansions]\label{cllt:fibonacci-colors}
Every nonnegative $x\in\mathbb Z[\varphi]$ has exactly one finite
expansion $x=\sum_{i\in\mathbb Z}w_i\varphi^i$ with binary digits and no
two adjacent ones. It is the greedy expansion of $x$.
\end{lemma}
\begin{proof}
Existence is the case $a=1$, $\sigma=-1$ of
Lemma~\ref{c:quadratic-finiteness}, whose legality rule for this case
says that a one is followed by a zero; see also
\cite{FrougnySolomyak1992}. A finite word without adjacent ones is
greedy, since its part below any place $i$ is strictly less than
$\varphi^i$. Hence two such expansions of $x$ coincide.
\end{proof}

\paragraph{Admissible changes.}
For a legal word $w$ on an index interval $[a,b)$, $2\le a<b$, write
$\clval_F(w)=\sum_{a\le i<b}w_iF_i$. The word $w$ \emph{admits the change
by} an integer $n$ if some legal word $w'$ on $[a,b)$ has the same first
and last digits as $w$ and $\clval_F(w')=\clval_F(w)+n$. Then $w'$ is
unique, by uniqueness of Zeckendorf representations. If the circle digits
of $x$ on $[a,b)$ form $w$, then
\begin{equation}\label{cllt:fibonacci-move}
 \text{the circle digits of $x+\varphi n$ are those of $w'$ on $[a,b)$
 and those of $x$ elsewhere.}
\end{equation}
Indeed, for $h\ge b$ let $N$ be the value of the digits of $x$ on
$[2,h)$. Replacing $w$ by $w'$ gives a legal word of value $N+n$, because
the two end digits are unchanged, and its digit at $h-1$ is that of $N$.
By \eqref{cllt:fibonacci-arcs} its arc is the arc of $N$ translated by
$n\varphi$, with the same half-open convention. Hence it contains
$x+\varphi n$. Letting $h$ grow proves \eqref{cllt:fibonacci-move}.

\begin{lemma}[Block classes and successful centers]
\label{cllt:fibonacci-block-averaging}
Let $x=(x_0,\ldots,x_d)\in\clT^{d+1}$ have Haar law, and write
$x+\varphi a=(x_0+\varphi a_0,\ldots,x_d+\varphi a_d)$ for
$a\in\mathbb Z^{d+1}$. Let $K$ be a finite set of centers $k$ with blocks
$[k-B,k+B)\subset[2,W)$ and mutual distances at least $2B+1$. Let $\eta$
be a measure of mass at most $M_0$ on offset data
$c=(c_1,\ldots,c_{r-1})\in\clT^{r-1}$, with $\eta(c_j\in I)\le
C_1(|I|+Q^{-3})$ for every arc $I$ and $j\ge1$, where $Q=\varphi^W$.
A \emph{system of block classes} assigns to each $k\in K$, datum $c$ and
point $x$ a finite set $\mathcal K_k(x)=\mathcal K_{k,c}(x)\subset\mathbb
Z^{d+1}$ containing $0$, measurable and $\mathbb Z^{d+1}$-periodic in $x$,
such that for $a\in\mathcal K_k(x)$
\[
 \mathcal K_k(x+\varphi a)=\mathcal K_k(x)-a,\qquad
 \mathcal K_{k'}(x+\varphi a)=\mathcal K_{k'}(x)\quad(k'\ne k).
\]
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every bounded measurable $\mathbb Z^{d+1}$-periodic $G$,
\[
 \int G\,dx=\int\prod_{k\in K}|\mathcal K_k(x)|^{-1}
 \sum_{(a_k)}G\Big(x+\varphi\sum_{k\in K}a_k\Big)\,dx,
\]
the sum being over all choices $a_k\in\mathcal K_k(x)$.
\item Let $G_c$ be such functions, measurable in $(c,x)$ and bounded by
one, with
$G_c(x+\varphi\sum_ka_k)=E_c(x)\prod_k\beta_{k,c}(x,a_k)$ whenever
$a_k\in\mathcal K_k(x)$, where $|E_c|,|\beta_{k,c}|\le1$. For each $k$
and $j\ge1$ let a set of \emph{good} words on $[k-B,k+B)$ be given, whose
complement has Haar probability at most $1/(10^4r)$, and let
$f_{k,0},\ldots,f_{k,d}$ be legal words on $[k-B,k+B)$. Suppose that
whenever every $c_j$, $j\ge1$, has a good word at $k$ and every $x_i$ has
the word $f_{k,i}$ on $[k-B,k+B)$, the class average of
$\beta_{k,c}(x,\cdot)$ over $\mathcal K_k(x)$ has modulus at most
$1-\gamma$. Then
\begin{equation}\label{cllt:fibonacci-centers}
 \int\Big|\int G_c\,dx\Big|\,d\eta(c)
 \le K_0\big(e^{-\kappa_1|K|}+e^{-\kappa_2\gamma|K|}\big),
\end{equation}
where $\kappa_1,\kappa_2>0$ depend only on $d$, $r$, $B$, and $K_0$
depends also on $M_0$ and $C_1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (i) take first one center $k$. Fix a finite set $s\subset\mathbb
Z^{d+1}$ and $a\in s$. Translation by $\varphi a$ maps
$\{\mathcal K_k=s\}$ onto $\{\mathcal K_k=s-a\}$, with inverse the
translation by $-\varphi a$, and preserves Haar measure. The map
$(s,a)\mapsto(s-a,-a)$ is a bijection of the pairs with $a\in s$, and
$|s-a|=|s|$. Hence
\[
 \int\frac1{|\mathcal K_k(x)|}\sum_{a\in\mathcal K_k(x)}G(x+\varphi a)\,dx
 =\sum_{s}\sum_{a\in s}\frac1{|s|}\int_{\{\mathcal K_k=s-a\}}G
 =\int G.
\]
The second property of the classes lets us apply this successively at
all centers, which proves (i).

For (ii), every arc of length-$W$ circle words has length at least
$Q^{-1}$, so for each $j\ge1$ the $\eta$-mass of $c_j$ in a union of such
arcs is at most $2C_1$ times its Haar probability. Under the Haar digit
chain the state at any index $i\ge2$ has probability at least
$\varphi^{-3}$, so a word on a later block has conditional probability at
most $\varphi^3<5$ times its probability. Let $V_j$ count the centers at
which $c_j$ has a word that is not good. By successive conditioning
$\clE_{\rm Haar}e^{V_j}\le e^{|K|/(100r)}$, hence
$\Pr_{\rm Haar}(V_j>|K|/(2r))\le e^{-|K|/(3r)}$. Outside offset mass
$2C_1re^{-|K|/(3r)}$ at least $|K|/2$ centers are therefore good for all
offsets. For such $c$ write $K_c$ for the good centers. By (i) and the
factorization,
\[
 \Big|\int G_c\,dx\Big|
 \le\int\prod_{k\in K_c}\Big|\frac1{|\mathcal K_k(x)|}
 \sum_{a\in\mathcal K_k(x)}\beta_{k,c}(x,a)\Big|\,dx .
\]
A prescribed legal word on a block, separated from the lower digits by at
least one digit, has conditional probability at least
$\varphi^{-(4B+1)}$ given those digits: the separating digit can be zero
with probability at least $\varphi^{-1}$, and every transition probability
in \eqref{cllt:fibonacci-chain} that occurs in a legal word is at least
$\varphi^{-2}$. For the $d+1$ independent inputs the words $f_{k,i}$
therefore occur with conditional probability at least
$\rho=\varphi^{-(4B+1)(d+1)}$. Conditioning on the digits below each block,
from the highest center down, bounds the last integral by
$(1-\rho\gamma)^{|K|/2}$. This proves \eqref{cllt:fibonacci-centers} with
$\kappa_1=1/(3r)$, $\kappa_2=\rho/2$ and $K_0=\max(2C_1r,M_0)$.
\end{proof}

\paragraph{Compatibility with the arithmetic transfer.}
\label{cllt:fibonacci-interface}
At $\alpha=1/\varphi=[0;1,1,\ldots]$, the Ostrowski denominators are
$q_j=F_{j+1}$ and $e_j=(-1)^j\varphi^{-j-1}$. The pair
$(e_{h-1}v,e_hv)$ differs from $p_h(v)$ only by signs of its
coordinates, and the digits are related by $d_j=\delta_{j+1}$ with
$d_0=0$. Thus the polygon grid errors and four arithmetic tests of
Proposition~\ref{c:ostrowski-sampling} apply to these coordinates,
after this index shift and these reflections.
For the equal-length Fibonacci cuts used below, the two
integer coordinates are $F_{rW},F_{rW+1}\asymp Q^r$, where
$Q=\varphi^W$. The proof of Lemma~\ref{c:ostrowski-directions}
uses this comparison rather than the exact first-crossing choice of
$h_r$: for $2\le r<100$ the coordinates are $O(Q^{100})$,
and for $r\ge100$ their scale is at least a fixed multiple of
$Q^{100}$. Its grid comparison, quadratic-norm spacing and
large-height separation therefore apply to these cuts with the same
powers of $Q$. In every invocation we use its full frequency list:
$Q^{-3000}$ through $Q^{600}$ in the first two families and through
$Q^{30}$ in the third family, which starts at height $100W$.
The generic upper elimination in Lemma~\ref{c:upper-tree} uses the
integral level maps
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)^{h'-h}$
for $p_h$. Its lower selection requires only the stated individual
arc laws, the slope tests, the $O(Q)$ number of jumps in a first-window
readout, and a cube bound for the factor kept to the end. For block
scores this cube bound is Lemma~\ref{cllt:blockcube}.

\subsection{Zeckendorf block scores and the span condition}\label{cllt:block-statement}
Put $\clp=(1+\sqrt5)/2$, $F_0=0$, $F_1=1$,
$F_{i+2}=F_{i+1}+F_i$.
Write $y=\sum_{i\ge2}\delta_i(y)F_i$ in its legal representation
(no adjacent ones) for $y\ge0$, and $\ell(y)$ for the largest
occupied index, $\ell(0)=1$. Fix $m\ge1$ and a function
$F$ on legal binary words of length $m$ with integer values.
Set $\beta=F(0^m)$ and define
\begin{equation}\label{cllt:blockdef}
 f(y)=\sum_{i=2}^{\ell(y)-m+1}
       F(\delta_i(y),\ldots,\delta_{i+m-1}(y)).
\end{equation}
An empty sum is zero. For each finite legal word $w$ put it
between infinite zero strings and write $S(w)$ for the
sum of $F-\beta$ on all length-$m$ subwords. Only finitely
many terms can be nonzero. Our hypothesis is
\begin{equation}\label{cllt:blockspan}
              \gcd\{S(w):w\text{ finite and legal}\}=1 .
\end{equation}
It is sufficient for the lattice formula without a congruence factor.
For example, $F$ counting $101$ satisfies it because the word
$101$ itself has isolated score one. For $F$ counting ones
it is automatic. For twice the number of ones it fails,
as does uniform distribution modulo two.

For an effective test take the graph of length-$m$ words,
with directed edges corresponding to legal one-place shifts,
and score $F-\beta$ on the initial vertex of an edge.
The graph is strongly connected by inserting zeros. Complete
walks from $0^m$ back to $0^m$ have exactly the possible
isolated scores, by reading their letters and by putting at
least $m$ zeros on both sides of a word. Thus one may take
the gcd of weights of simple directed cycles. Indeed every
closed walk splits into simple cycles, and each cycle weight
is the difference of two return-walk weights, by adjoining
fixed paths to and from its base point.

The digit transition probabilities are
\[
                 P_{00}=\clp^{-1},\quad P_{01}=\clp^{-2},\quad
                 P_{10}=1,\quad P_{11}=0 .
\]
Let $M$ be the transition matrix on length-$m$ words in
the preceding graph, where the probability of appending
the new digit is determined by the last old digit. Its stationary
distribution $\pi$ is unique, and $\mu=\pi F$.
With $h-Mh=F-\mu$, $\pi h=0$, set
\begin{equation}\label{cllt:blockvariance}
       v=\sum_{i,j}\pi_i M_{ij}\big(h(j)-(Mh)(i)\big)^2 .
\end{equation}
We establish existence and $v>0$ below.
For a fixed integer-valued polynomial $P$ of degree $s\ge1$
with positive leading coefficient put $L=s\log_\clp X$.
The letter $P$ without indices will now denote that polynomial.
At boundedly many negative inputs set $f(P(n))=0$.

\begin{theorem}[Block scores]\label{cllt:blockresult}
Assume \eqref{cllt:blockspan}. Take $n$ over primes up to $X$
or over all positive integers up to $X$, with sample size
$B(X)=\pi(X)$ or $\lfloor X\rfloor$, respectively.
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For some $c>0$ and all real $\theta$,
\[
  \left|\sum_n\cle(\theta f(P(n)))\right|
      \ll X\log^4(2X)\exp(-c\|\theta\|^2\log X).
\]
For any fixed $0<\nu<1/6$ and $0<\eta<\nu/2$ one also has,
uniformly on $|\theta|\le L^{\eta-1/2}$,
\[
 B(X)^{-1}\sum_n\cle(\theta f(P(n)))=
 \cle(\theta\mu L)
 \left(\exp(-2\pi^2 v\theta^2 L)
      (1+O(\theta^2+L|\theta|^3))+O(|\theta|L^\nu)\right).
\]
\item For each fixed $q\ge2$ and every $a\bmod q$ the count
with $f(P(n))\equiv a\bmod q$ equals
$B(X)/q+O_q(X^{1-c_q})$ for some $c_q>0$.
\item Uniformly for all integers $k$,
\[
 \frac{\#\{n:f(P(n))=k\}}{B(X)}
   =\frac{\exp(-(k-\mu L)^2/(2vL))}{\sqrt{2\pi vL}}
             +O\left(\frac{(\log L)^6}{L}\right).
\]
\item If $\mu>0$, in particular for nonnegative scores under
\eqref{cllt:blockspan}, every sufficiently large integer is a
value $f(P(p))$ for a prime $p$.
\end{enumerate}
\end{theorem}
For $P(n)=n$ the four assertions answer
\cite[Problem 9]{DMS} under the stated hypothesis.
The one-digit case $F(0)=0,F(1)=1$ for this input is already
\cite[Theorems 1.1--1.4]{DMS}. The proof below uses the span condition
only in Lemma~\ref{cllt:blockcube} and for $v>0$, and it treats the
unpadded high end of the word directly.
The integer-valued hypothesis includes polynomials with
rational coefficients taking integer values on the positive
integers.

\subsection{A frequency-uniform local interchange}\label{cllt:blockinter}
For a finite word $w$ write $F_\circ(w)$ for the sum of $F$ over the
complete length-$m$ windows in $w$. We first prove a cube bound for the
circle digits on $[2,W)$, with $Q=\clp^W$. Let $d\ge2$ be the cube
dimension, and let the offsets $c_0=0,c_1,\ldots,c_{r-1}$ have a law of
mass at most $M_0$ under which each $c_j$, $j>0$, has mass at most
$C_1(|I|+Q^{-3})$ on every arc $I$. On the circle put
\[
 H_j(x)=\cle(\theta_j F_\circ(w(x))) b_j(w(x)),\qquad
             w(x)=(\delta_i(x))_{2\le i<W},
\]
where $b_j$ are bounded by one and depend only on the first
and last $m$ letters. Real $\theta_j$ are arbitrary. Write
$B_c(x)=\prod_j H_j(x+c_j)$ and
\[
 \mathcal A(c)=\int_{\clT^{d-1}}\left|\int_{\clT}
  \prod_{\omega\in\{0,1\}^{d-1}}
        \clCc^{|\omega|} B_c(x+\omega\cdot z)\,\cldd x\right|\cldd z,
\]
where $\clT=\clR/\clZ$ has probability Haar measure and $\clCc$ is
complex conjugation.

\begin{lemma}\label{cllt:blockcube}
Assume \eqref{cllt:blockspan}. There is $\kappa>0$, depending only on $m$,
$F$, $d$ and $r$, such that $\clE\mathcal A(c)\ll Q^{-\kappa\|\theta_0\|^2}$.
The implied constant depends also on $M_0$ and $C_1$, but not on the
frequencies or on the functions $b_j$.
\end{lemma}

\begin{proof}
There are five steps: a reduction to $d=2$, one application of
Cauchy--Schwarz, the construction of integer defects from
\eqref{cllt:blockspan}, block averaging with
Lemma~\ref{cllt:fibonacci-block-averaging} for one defect, and B\'ezout's
identity for finitely many defects.

\paragraph{Reduction to $d=2$.}
Let $d>2$, and write $z=(z_1,y)$ with $y\in\clT^{d-2}$ and
$\omega=(\omega_1,\xi)$. Then
\[
 \prod_{\omega}\clCc^{|\omega|}B_c(x+\omega\cdot z)
 =B'(x)\,\clCc B'(x+z_1),\qquad
 B'(x)=\prod_{j<r}\prod_{\xi\in\{0,1\}^{d-2}}
       \clCc^{|\xi|}H_j(x+c_j+\xi\cdot y).
\]
Here $\clCc^{|\xi|}H_j$ has frequency $(-1)^{|\xi|}\theta_j$ and end
function $\clCc^{|\xi|}b_j$. Thus $\mathcal A(c)$ is the integral over $y$
of the same quantity for $d=2$, with the $r2^{d-2}$ streams $(j,\xi)$ and
offsets $c_j+\xi\cdot y$. The stream $(0,0)$ has offset $0$ and frequency
$\theta_0$. Under the product of the offset measure with Haar measure in
$y$, the offsets with $\xi\ne0$ are Haar distributed, and those with
$\xi=0$ keep their arc bounds. It therefore suffices to treat $d=2$ for
every $r$.

\paragraph{Squaring.}
For $d=2$ we have $\mathcal A(c)=\int_{\clT}|I_c(z)|\,dz$ with
$I_c(z)=\int_{\clT}B_c(x)\,\clCc B_c(x+z)\,dx$, and
\[
 \int_{\clT}|I_c(z)|^2\,dz=\int_{\clT^3}G_c(u)\,du,\qquad
 G_c(u)=B_c(u_1)\,\clCc B_c(u_1+u_0)\,\clCc B_c(u_2)\,B_c(u_2+u_0).
\]
By Cauchy--Schwarz in $z$ and then for the offset measure,
$\clE\mathcal A(c)\le(M_0\,\clE\int G_c)^{1/2}$. For every integer $\Delta$ constructed in the next step we show
$\clE\int G_c\ll\exp(-\lambda\|\theta_0\Delta\|^2W)$ with some
$\lambda=\lambda(\Delta)>0$.

\paragraph{Integer defects.}
For $x\in\clZ[\clp]$, $x\ge0$, let $w(x)$ be its finite expansion from
Lemma~\ref{cllt:fibonacci-colors}, a legal word indexed by $\clZ$, and put
$R(x)=S(w(x+1))-S(w(x))$; the isolated score $S$ of
Section~\ref{cllt:block-statement} is invariant under shifts of the index.
We claim that for every integer $D\ne\pm1$ there are $x_1,x_2\ge0$ in
$\clZ[\clp]$ with $R(x_1)\not\equiv R(x_2)\pmod D$. Let $s_1$ be the
isolated score of a single one. Then $R(0)=s_1$, and $R(\clp^{-1})=0$
because $\clp^{-1}+1=\clp$. If $D\nmid s_1$ this proves the claim.
Otherwise choose by \eqref{cllt:blockspan} a finite legal word whose
score is not divisible by $D$ and insert its ones one at a time into the
empty word. Some insertion of a one at a place $i$ into a word $v$
changes the score by an amount not divisible by $D$. Shift $v$ so that
$i=0$ and let $x_1$ be its value. Then $w(x_1+1)$ is $v$ with a one
added at $0$, so $R(x_1)$ is that change, whereas $R(0)=s_1\equiv0$.

Next, for every $L_0$ there are $L\ge L_0$ and $y\in\clZ[\clp]$, $y\ge0$,
with $R(y+\clp^{-L})\not\equiv R(y)\pmod D$. Indeed let $x_1<x_2$ and
$u=x_2-x_1$. Since $u\clp^{L+1}=B_{L+1}(u)\clp+B_L(u)$ and both
coefficients tend to $+\infty$ by \eqref{cllt:fibonacci-B}, for large $L$
one can walk from $x_1$ to $x_2$ by steps $\clp^{-L}$ and $\clp^{-L-1}$.
The residue of $R$ changes at some step, which gives $y$ with $L$ or
$L+1$ in place of $L$.

For such $y$ and $L$ put
\[
 e_0=w(y),\quad e_1=w(y+\clp^{-L}),\quad e_2=w(y+1),\quad
 e_3=w(y+\clp^{-L}+1),
\]
\[
 \Delta=\big(S(e_3)-S(e_1)\big)-\big(S(e_2)-S(e_0)\big)
       =R(y+\clp^{-L})-R(y)\not\equiv0\pmod D .
\]
Taking first $D=0$, and then each prime dividing the resulting nonzero
$\Delta$, gives finitely many such defects with greatest common divisor
one. Each may be taken at any depth $L\ge L_0$.

\paragraph{One defect.}
Choose $U'$ large in terms of $r$, put $U=U'+m+1$, and take a defect
$\Delta$ at a depth $L$ that is large in terms of $U$. Let all four
words be supported in $[-E,E)$ with $E>L$, put $E_1=E+m+2$, and take $B$
large in terms of $E_1$ and $U$; the three choices are made precise
below. For a word $e$ on $\clZ$ let $e^{(k)}$ be the word with digit
$e(i-k)$ at index $i$. Since $B_k(\clp^t)=F_{k+t}$, its value is
$\clval_F(e^{(k)})=B_k(\clval(e))$ with $\clval(e)=\sum_ie(i)\clp^i$, so
\begin{equation}\label{cllt:blockpatterns}
 \begin{gathered}
 \clval_F(e_1^{(k)})=\clval_F(e_0^{(k)})+F_{k-L},\\
 \clval_F(e_2^{(k)})=\clval_F(e_0^{(k)})+F_k,\qquad
 \clval_F(e_3^{(k)})=\clval_F(e_1^{(k)})+F_k .
 \end{gathered}
\end{equation}
Use the centers $k=k_0+j(2B+1)$, $j\ge0$, with $k_0=B+m+2$ and $k+B+m\le
W$; there are at least $W/(2B+1)-2$ of them. Write $u=(u_0,u_1,u_2)$ and
$\varepsilon=(0,0,1)$. At a center $k$ the vertices that move are
$u_2+c_s$ and $u_2+u_0+c_s$, $s<r$, where $c_0=0$.

Let $\mathrm{Fw}_k$ be the set of $u$ such that the digits of $u_2$ and of
$u_2+u_0$ on $[k-E_1,k+E_1)$ are those of $e_0^{(k)}$ and $e_1^{(k)}$, and
such that for every $s\ne0$ the two vertices $u_2+c_s$ and $u_2+u_0+c_s$
have the same digits on $[k-U,k+U)$ and their common word on
$[k-U',k+U')$ admits the change by $F_k$. Let $\mathrm{Bw}_k$ be defined
in the same way with $e_2^{(k)},e_3^{(k)}$ and the change by $-F_k$. The
two sets are disjoint because $e_0\ne e_2$. Put
$\mathcal K_k(u)=\{0,F_k\varepsilon\}$ on $\mathrm{Fw}_k$,
$\mathcal K_k(u)=\{0,-F_k\varepsilon\}$ on $\mathrm{Bw}_k$, and
$\mathcal K_k(u)=\{0\}$ elsewhere.

These are block classes. By \eqref{cllt:blockpatterns}, and since the
placed words vanish near the ends of $[k-E_1,k+E_1)$, the words
$e_0^{(k)}$ and $e_1^{(k)}$ admit the change by $F_k$ there, with results
$e_2^{(k)}$ and $e_3^{(k)}$. By \eqref{cllt:fibonacci-move}, translating
$u_2$ by $\clp F_k$ maps $\mathrm{Fw}_k$ into $\mathrm{Bw}_k$: it makes
these two changes at the reference vertices and the same change of the
common word at every external stream, after which that word admits the
change by $-F_k$. Translation by $-\clp F_k$ maps $\mathrm{Bw}_k$ into
$\mathrm{Fw}_k$ in the same way. This gives $\mathcal K_k(u+\clp
a)=\mathcal K_k(u)-a$. A move at $k$ changes digits only inside
$[k-B,k+B)$, because $E_1$ and $U'$ are smaller than $B$, whereas
$\mathcal K_{k'}$ depends only on digits inside $[k'-B,k'+B)$; this gives
the second condition.

A move at $k$ changes digits only in $[k-E_1,k+E_1)$. These windows are
at mutual distance more than $2m$ and at distance more than $m$ from the
ends of $[2,W)$. A joint move therefore leaves all end functions
unchanged, and it changes $F_\circ$ by the sum of the changes at the
single centers.
Hence $G_c(u+\clp\sum_ka_k)=G_c(u)\prod_k\beta_k(u,a_k)$ with
$\beta_k(u,a)=\prod_s\cle(\theta_s(\sigma_{s,1}-\sigma_{s,0}))$, where
$\sigma_{s,0}$ and $\sigma_{s,1}$ are the changes of $F_\circ$ at
$u_2+c_s$ and at $u_2+u_0+c_s$ under the move $a$ at $k$. On
$\mathrm{Fw}_k$ with $a=F_k\varepsilon$ we have $\sigma_{s,0}=\sigma_{s,1}$
for $s\ne0$, since every length-$m$ window meeting $[k-U',k+U')$ lies in
$[k-U,k+U)$, where the two words agree. For $s=0$ every window meeting
the supports of the placed words lies in $[k-E_1,k+E_1)$, so
$\sigma_{0,0}=S(e_2)-S(e_0)$ and $\sigma_{0,1}=S(e_3)-S(e_1)$. The class
average is therefore $\frac12(1+\cle(\theta_0\Delta))$, of modulus
$|\cos\pi\theta_0\Delta|\le1-4\|\theta_0\Delta\|^2$.

\paragraph{Good offsets and forcing.}
By \eqref{cllt:fibonacci-arcs}, every point of the arc of an integer $N$
at a level $h$ differs from $\clp N$ by at most $\clp^{1-h}$, and the
arc contains every $\clp N+\tau$ with $|\tau|<\clp^{-1-h}$ when
$0\le N<F_h$. Put $M=\clval_F(e_0^{(k)})$. For $T\ge1$ and $\delta>0$ call
$y\in\clT$ \emph{$(T,\delta)$-regular} at $k$ if the value $n$ of its
digits on $[2,k-U)$ satisfies $T\le n<F_{k-U-1}-T$, if $y$ has distance
at least $\delta$ from the ends of its arc at level $h=k+U$, and if its
word on $[k-U',k+U')$ admits the change by $F_k$. Let $y$ be
$(T,\delta)$-regular, $g$ an integer with $|g|<T$, and $|\tau|<\delta$.
The digit of $y$ at $k-U-1$ is zero, and $n+g$ is the value of a legal
word on $[2,k-U-1)$. If $N$ is the value of the digits of $y$ on $[2,h)$,
then $N+g$ is the value of the word of $y$ with only its digits below
$k-U-1$ changed, and its arc is the arc of $N$ translated by $g\clp$.
Hence $y+\clp g+\tau$ has the digits of $y$ on $[k-U,k+U)$, and it is
$(T-|g|,\delta-|\tau|)$-regular.

Let $T_k=F_{k-L}+2F_{k-B}$ and $\delta_k=3\clp^{1-k-B}$. Call a word on
$[k-B,k+B)$ good if every point with this word, translated by $\clp M$,
is $(T_k,\delta_k)$-regular. Two points with the same word differ by
$\clp g+\tau$ with $|g|<F_{k-B}$ and $|\tau|<\clp^{2-k-B}$, since their
arcs at level $k+B$ have the same last digit. A word is therefore good if
one of its points $x$ makes $x+\clp M$ regular with the enlarged
parameters $T_k+F_{k-B}$ and $\delta_k+\clp^{2-k-B}$. We bound the Haar
probability that a point $y$ is not regular with these parameters. Every
value $n$ has probability at most $\clp^{2-k+U}$, so the first condition
fails with probability $O(\clp^{U-L})$. There are $F_h$ arcs at level
$h$, so the second fails with probability $O(\clp^{U-B})$. By
\eqref{cllt:fibonacci-shift} with $u=1$ and $R=U'-1$, and the statement
following it, the third fails with probability at most $300\clp^{1-U'}$.
With $U'$, then $L$, then $B$ large, a word fails to be good with Haar
probability at most $1/(10^4r)$.

Prescribe the words $e_0^{(k)}$ for $u_2$, a single one at $k-L$ for
$u_0$, and zeros for $u_1$ on $[k-B,k+B)$. Then $u_2=\clp(M+g_2)+\tau_2$
and $u_0=\clp(F_{k-L}+g_0)+\tau_0$ with $0\le g_2,g_0<F_{k-B}$ and
$|\tau_2|,|\tau_0|\le\clp^{1-k-B}$. By \eqref{cllt:blockpatterns},
$u_2+u_0=\clp N+\tau$ with $N=\clval_F(e_1^{(k)})+g_2+g_0$ and
$|\tau|\le2\clp^{1-k-B}$. Since $g_2+g_0<F_{k-B+2}$, the word of $N$ is
$e_1^{(k)}$ together with a word on $[2,k-B+2)$. For $B\ge E_1+4$ the
point $\clp N+\tau$ lies in the arc of $N$ at level $k+E_1$, so $u_2+u_0$
has the digits of $e_1^{(k)}$ on $[k-E_1,k+E_1)$. If moreover every
offset has a good word, then $u_2+c_s$ and $u_2+u_0+c_s$ differ from the
regular point $c_s+\clp M$ by $\clp g+\tau$ with $|g|<T_k$ and
$|\tau|<\delta_k$, so they share its word on $[k-U,k+U)$. Thus
$u\in\mathrm{Fw}_k$, and the class average has modulus at most
$1-\gamma$ with $\gamma=4\|\theta_0\Delta\|^2$.

Lemma~\ref{cllt:fibonacci-block-averaging}, with three inputs and $r$
streams, now gives
\[
 \clE\int G_c\ll e^{-\kappa_1W/(2B+1)}
                +e^{-4\kappa_2\|\theta_0\Delta\|^2W/(2B+1)}
 \ll\exp(-\lambda\|\theta_0\Delta\|^2W),
\]
because $\|\theta_0\Delta\|\le1/2$.

\paragraph{B\'ezout.}
Let $\Delta_1,\ldots,\Delta_n$ be the defects with greatest common divisor
one, and $\sum_ia_i\Delta_i=1$. Then
$\|\theta_0\|\le A\max_i\|\theta_0\Delta_i\|$ with $A=\sum_i|a_i|$. Using
for each $\theta_0$ the defect that attains the maximum, the squaring
step gives $\clE\mathcal A(c)\ll\exp(-\lambda\|\theta_0\|^2W/(2A^2))$ with
the smallest $\lambda$. Since $Q=\clp^W$, this is the lemma.
\end{proof}

\subsection{Transfer with the unpadded end of the word}\label{cllt:block-transfer}
We apply Section~\ref{cllt:fibonacci-interface}, with Lemma~\ref{cllt:blockcube} as the cube bound. Use one position $S=\{0\}$ and the parameters of Proposition~\ref{c:ostrowski-sampling} for both groups $g=1,2$. In particular $X$ in this section
is a dyadic left endpoint,
\[
 \begin{gathered}
 K=10^8(s+1)^6 4^s,\quad \tau=1/(100(s+1)),\quad
 \zeta_1=\tau K^{-12},\quad b=\zeta_1/(10^4(s+1)),\\
 \zeta_2=b\zeta_1,\quad \delta=b/10,\quad
 N=Y^{\zeta_g},\quad \upsilon=1/(10^6(s+1)2^s),\quad
 L_*=100(s+2)/(b\zeta_2).
 \end{gathered}
\]
Take the sufficiently small exponent $\epsilon$ of Lemma~\ref{c:upper-tree} for these parameters, also
$\epsilon<\min(10^{-9},\min(\delta,b\zeta_2/100)/(10^8 2^s))$.
Write $W=\lfloor\epsilon\log_\clp N\rfloor$, $Q=\clp^W$,
$H=\lceil\log_Q N\rceil$, $J_0=\lfloor\log_Q X^{s-\delta}\rfloor$.
Here the letter $m$ for the score length is unrelated to
the total number of local windows. Type I has $m_1\le X^{2b}$
and $Y=X/m_1$. Type II has $m_i\in[M,2M)$,
$M,Y>X^b/2$ and $X/4<MY<2X$. In both cases $Y\ge X^{b/2}$.
All model arguments $P(m_i y)$ on the enlarged range in Proposition~\ref{c:ostrowski-sampling}
are $\asymp_P X^s$ and thus have highest occupied index at
least $J_0 W+2m$ for large $X$.

Divide each digit word into $[2,W)$, the subsequent
length-$W$ pieces through $J_0 W$ and the high word from that
index to the last one. This last word is not padded.
Every score in \eqref{cllt:blockdef} lies inside one piece
or straddles precisely one cut, as all pieces have length
at least $m$. Prescribe the first and last $m$ letters
of each piece and expand in their indicators. The number
of prescriptions is bounded independently of $X$ since
$J_0\ll_s 1/(b\zeta_2\epsilon)$ with the parameters fixed.
Each summand is a product of internal phase factors times
endpoint indicators and a constant phase from the crossing
blocks. Use this in the correlation of
$\cle(\theta f(P(m_i y)))$ with signs $(-1)^{i-1}$.

The replacement by square-grid words at heights
$H<r\le J_0$ is made before translation. The count in
Proposition~\ref{c:ostrowski-sampling} bounds its error proportion by $O(Q^{-4})$
in Type I and $O(Q^{-3})$ averaged over the Type II pairs.
This is a word error, hence controls every internal score
and endpoint indicator. Even after replacement the expression
defines a bounded function by using the concatenated
length and assigning arbitrary values on illegal crossing
patterns, or by treating each prescription separately.
Apply the positive translation identity in Proposition~\ref{c:ostrowski-sampling} to each such bounded product. The prefix
exclusion there includes all changes of the last
word on shifts of absolute size $\le Y^{3\tau}$, so the
high-word phase and its endpoint tests are constant in
the two local variables, including when $\beta\ne0$.
The original data measure and the exceptional-set costs
are unchanged.

More explicitly, the four tests of Theorem~\ref{c:ostrowski-local} are verified as
follows. The data in Proposition~\ref{c:ostrowski-sampling} are $y,u$ with mass
$\mathcal W(y,u)/(Y\lfloor Y^{2\tau}\rfloor)$ on the
retained set, total mass at most two. Use
\[
 P_{i,0}(z)=P(m_i(y+z)),\qquad C_i=\operatorname{lc}(P)m_i^s,
 \qquad v_i=s C_i\clp\, y^{s-1}u,\quad d_{\rm step}=u .
\]
The twist is zero, or one of the linear twists in Proposition~\ref{c:ostrowski-sampling}.
\begin{enumerate}[label=(\roman*)]
\item The root test in Proposition~\ref{c:ostrowski-sampling} applies to
$C_i\clp^{-h}(k+k'/\clp)+l\clp C_g$, at all
$|k|,|k'|\le N^\upsilon$, $1\le|l|\le N^\upsilon$,
including the unused upper heights. This is precisely
the leading coefficient of our unchanged models and gives
distance $\ge N^{-1/2}$ after the stated exclusions.
\item The affine test in that proposition applies with $j=0$, shift zero.
Its monomials other than the leading derivative use the
constrained rows of orders $l-r$ or $s-r$. It gives
$\|\clp(P_{i,0}(z+ut)-P_{i,0}(z))-v_i t\|\le N^{-4}$
for all $|z|\le2N^2$, $|t|\le3\lceil Q^{10000}\rceil$.
\item Its full slope tests give the three
lower bounds $Q^{-3000}$ outside mass $O(Q^{-600})$.
The one- and two-group frequencies in the first two tests
are nonzero through $Q^{600}$. For the third, the pair
$k,k'$ has positive maximum at most $Q^{30}$,
$|l|\le Q^{30}$ and $h\ge100W$. The quadratic norm gives
$|k+k'\varphi|\gg Q^{-30}$; hence Binet's formula gives
$|kF_h+k'F_{h+1}|\gg Q^{70}$, excluding cancellation by
$l$. All multipliers belong to the reserved rows in \eqref{c:reserved-row-law}
and the discrepancy proof there uses no readout values.
\item The original position set is a singleton, so the last
test has no instances.
\end{enumerate}
At heights $2\le r\le H$ the internal phases and indicator
functions are exact functions of the digits of the circle
variable $\clp P_{i,0}$ by \eqref{cllt:fibonacci-arcs}. The upper readouts are
functions on the squares of denominator $\lceil Q^5\rceil$
as required and are one above $J_0$. At the first window
of group $g$ we have the function in
Lemma~\ref{cllt:blockcube} with signed frequency $\pm\theta$.
In the proof of Theorem~\ref{c:ostrowski-local}, keep the retained
factor through the upper elimination and lower pairings. Only its
modulus bound and $O(Q)$ endpoints are used until the final cube.
Every other bounded complex value $z$ is the average of
$\exp(i\arg z+i\arccos|z|)$ and
$\exp(i\arg z-i\arccos|z|)$, with any argument when $z=0$;
thus the phase-only eliminations apply by linearity and the triangle
inequality. The lower selection and last active draw in that theorem,
with Lemma~\ref{cllt:blockcube} at the final step, give
a local bound $O(Q^{-\kappa\|\theta\|^2})$ with fixed
$\kappa>0$: use the constant from Lemma~\ref{cllt:blockcube}
for each of the finitely many direction counts and take
the minimum after the finitely many Cauchy--Schwarz roots in Theorem~\ref{c:ostrowski-local}.

The propagation through Proposition~\ref{a:weight-transfer} is uniform in $\theta$. Take
$\rho=\min(1,7\upsilon,\epsilon\kappa\|\theta\|^2,\epsilon)$
with the smaller $\kappa$ for the two group counts.
For $f_*(n)=\cle(\theta f(P(n)))$ the Type I interval sum
is $O(YN^{-\rho})$; the sum over Type II pairs of the
maximum interval correlation modulus is $O(M^2 Y N^{-\rho})$.
The boundary and translation errors are absorbed since
$\rho\le\epsilon$, and the pair exclusions since
$\rho\le7\upsilon$. Both implied constants are independent
of $\theta$; $Q\ge N^\epsilon/\clp$ costs a bounded factor.
Consequently Lemma~\ref{a:l2-bilinear} and Proposition~\ref{a:weight-transfer} apply in either orientation
with $U_{\rm ar}=X^b$, $E=X^{-b\zeta_2\rho/8}$.
The pair estimate supplies the required $E^2$ because
$N\ge X^{b\zeta_2/2}$, and the Type I multiplier extends
to $U_{\rm ar}^2$. On each dyadic interval the result is
\[
 \ll X\log^6(2X)\exp(-c_0\|\theta\|^2\log X)
\]
for a fixed $c_0>0$, also for weight $1$. Take $c_0\le1$
for a uniform sum over dyadic intervals, including a
bounded initial piece. The geometric mean of this bound
and the trivial $O(X)$ yields the first estimate in
Theorem~\ref{cllt:blockresult}(i), even with $\log^3$.
Part (ii) follows by finite Fourier inversion, using
$\|a/q\|\ge1/q$ for the nonzero modes and absorbing the
fixed logarithm by reducing the exponent.

\subsection{A few middle digits at a time}\label{cllt:blockmodes}
We return to $X$ as the upper endpoint. Put
\[
 L=s\log_\clp X,\qquad w=\lceil(\log L)^5\rceil,\qquad
 J=\{i\in\clZ:w\le i\le L-w\}.
\]
Use $\clE_X$ for the uniform probability on the specified
integer or prime sample. Let $\clE_0$ refer to the circle
digit chain with initial digit at index $1$ set to zero,
the law of Haar circle digits by \eqref{cllt:fibonacci-chain}. All positions
in $J$ are at least 2 for large $X$. Lemmas~\ref{cllt:blockselected}
and~\ref{cllt:blockcentral} below hold for every table $F$; condition
\eqref{cllt:blockspan} is used only for $v>0$ and in
Lemma~\ref{cllt:blockcube}.

\begin{lemma}[Quadratic polynomial modes]
\label{cllt:blockmodeslemma}\label{cllt:quadratic-modes}
Fix an integer $D_0\ge1$ and let $\log\log X=o(w)$, $w=o(\log X)$.
For $\omega=(a+b\clp)/D_0$, uniformly in integers $a,b$ with
$1\le|b|\le X^s\clp^{-w/2}$, both samples satisfy
\[
             |\clE_X\cle(\omega P(n))|\ll\exp(-c w)
\]
for a fixed $c=c(P,D_0)>0$.
The case $D_0=1$, $a=0$, $b=u$ gives the modes $u\clp$.
\end{lemma}
\begin{proof}
Write $\operatorname{lc}(P)=a_0/b_0>0$ in fixed positive integers.
For $\zeta=a_0\omega/b_0-u/v$, $v\ge1$, $u\in\clZ$,
the element $D_0b_0v\zeta\in\clZ[\clp]$ is nonzero because its
coefficient on $\clp$ is $a_0bv\ne0$.
If $|\zeta|\le1$, its other embedding satisfies
\[
 |\zeta'|
 =|\zeta+a_0b(\psi-\clp)/(D_0b_0)|
 \ll_{P,D_0}|b|,\qquad \psi=-\clp^{-1}.
\]
The nonzero integer norm gives
$|\zeta|\gg_{P,D_0}(|b|v^2)^{-1}$; this also holds trivially
when $|\zeta|>1$, uniformly in $a$.

Set $R=\clp^{w/16}$ and take dyadic $Y\ge X\clp^{-w/(16s)}$.
For every $v\le R$ the resulting rational distance is
\[
 \gg X^{-s}\clp^{3w/8}>R Y^{-s},
       \qquad RY^{-s}\le X^{-s}\clp^{w/8}.
\]
Also $R\le Y^{1/4}$ eventually. Apply
Lemma~\ref{a:classical-prime-minor-leading} for $s\ge2$ or
Lemma~\ref{a:linear-minor} for $s=1$, to $\omega P$.
Sum the dyads and divide by $B(X)\gg X/\log X$.
The omitted range costs
$O(\log(2X)\clp^{-w/(16s)})$.
All logarithmic losses are absorbed since $\log\log X=o(w)$.
The finite zero completion costs $O_P(B(X)^{-1})$ and is also absorbed.
\end{proof}

\begin{lemma}[Joint comparison for selected blocks]\label{cllt:blockselected}
Let $i_1,\ldots,i_t\in J$ with $1\le t\le(\log L)^2$,
allowing repetitions and overlaps. The probability that the
digits of $P(n)$ at each $[i_j,i_j+m)$ equal a prescribed
binary word differs from the probability in the chain
$\clE_0$ by $O(\exp(-c(\log L)^3))$. Any digits may be
assigned at the finitely many negative inputs.
\end{lemma}

\begin{proof}
Changing boundedly many inputs costs $O(1/B(X))$. If one of the words
is not legal, the chain probability vanishes, and so does the sample
probability apart from the negative inputs. We may therefore assume that
all words are legal.
Use the two-dimensional cell \eqref{cllt:fibonacci-polygon}, with $a=i_j$,
$h=i_j+m$; each digit condition is the membership of
$p_h(P(n))=L_h(\clp P(n))$ in this cell. Under $\clE_0$ replace
$\clp P(n)$ by a common Haar variable $x$ and use $L_h(x)$.
The equality on cell interiors and the treatment of boundary
points are justified by Lemma~\ref{cllt:fibonacci-cells}. The boundary estimates
below allow any convention in either model, including an
exact word assigned along the line to a point on an edge.

Take $D_1=\lfloor\exp(\kappa(\log L)^3)\rfloor$, where
$0<\kappa\le\min(1,c/10)$ and $c$ is the exponent in
Lemma~\ref{cllt:blockmodeslemma}. In a product of
trigonometric polynomials, one per cell, with frequencies
of both coordinates bounded by $D_1$, the resulting
arithmetic phase is $\cle(u\clp P(n))$ with
\[
        u=\sum_{j=1}^t(-1)^{h_j+1}
                         (a_j F_{h_j}-b_j F_{h_j+1}),
 \qquad h_j=i_j+m,\quad |a_j|,|b_j|\le D_1.
\]
This uses integrality of $P(n)$ and the exact map $L_h$.
Here $|u|\ll_m tD_1 X^s\clp^{-w}\le X^s\clp^{-w/2}$.
In the chain the corresponding phase is $\cle(ux)$.
When $u=0$ the two means are exactly equal. Every other
mode has chain mean zero and is covered by
Lemma~\ref{cllt:blockmodeslemma} with $D_0=1$, $a=0$ and $b=u$. This
covers relations between nearby heights; the selected blocks need not be
independent.

At one height no nonzero row through $D_1$ is a relation:
coprimality makes its least possible size at least $F_h>D_1$.
The sample marginal error is therefore $e=\exp(-cw)$, and the
Haar-circle model has zero such modes. The cell edges have
uniformly bounded total length. Apply Lemma~\ref{a:readout-smoothing} with
$d=2$, $B=O_m(1)$ and $K=D_1$; it permits arbitrary boundary
conventions in both readings. Replacing $t$ cell indicators costs
$O_m(tD_1^{-1/8}+tD_1^2\exp(-cw))$.
Each smoothed factor has absolute coefficient mass at most
$(2D_1+1)^2$. The exact zero modes already identified agree,
and the others cost
$O((2D_1+1)^{2t}\exp(-cw))$.
Since $2t\log(2D_1+1)\le cw/2$ and
$tD_1^{-1/8}\ll\exp(-c'(\log L)^3)$, these errors have the
required size.
\end{proof}

\subsection{The Markov model and the central arc}\label{cllt:block-markov}
A path of $m$ zeros followed by any given legal $m$-word has
positive transition probability from every state; hence $M^{2m}$
is positive. Lemma~\ref{a:markov-moments} applies with
edge reward $F(i)$ on $i\to j$. Its Poisson solution is the $h$
in \eqref{cllt:blockvariance}, and its edge increment is
$F(i)-\mu+h(j)-h(i)=h(j)-(Mh)(i)$.

For a chain of successive $m$-words $Y_i$ define
$g=F-\mu$ and $Z_t^*=\sum_{i=1}^t g(Y_i)$.
Then
\begin{equation}\label{cllt:blockmart}
 Z_t^*=h(Y_1)-h(Y_{t+1})
              +\sum_{i=1}^t (h(Y_{i+1})-(Mh)(Y_i)).
\end{equation}
These last summands are bounded martingale differences.
If $v=0$, each is identically zero on every permitted
transition since $\pi_i>0$. Then $F(i)-\mu=h(i)-h(j)$
on every edge, and the zero loop gives $\mu=\beta$.
All cycle weights of $F-\beta$ vanish, contradicting
\eqref{cllt:blockspan}. Hence $v>0$.

The two estimates from that lemma, uniformly in the initial law,
are, for a constant $C_h\ge1$,
\begin{equation}\label{cllt:blockmom}
            \clE|Z_t^*|^{2r}\le 4(C_h t)^r r!
                        \qquad(t,r\ge1).
\end{equation}
and, for $|\theta|$ small,
\begin{equation}\label{cllt:blockcf}
 \clE \cle(\theta Z_t^*)
  =(1+O(|\theta|))\exp(-2\pi^2v t\theta^2+O(t|\theta|^3))
                                      +O(|\theta|\lambda^t)
\end{equation}
for some $\lambda<1$. In particular the variance is exactly
$\sum_{i,j}\pi_iM_{ij}(h(j)-(Mh)(i))^2
=\pi(h^2-(Mh)^2)$ as in \eqref{cllt:blockvariance}.

\begin{lemma}\label{cllt:blockcentral}
For any fixed $A_0>0$, uniformly for
$|\theta|\le T_0=A_0\sqrt{\log L/L}$,
\[
 \clE_X\cle(\theta f(P(n)))=
 \cle(\theta\mu L)\exp(-2\pi^2v L\theta^2)
                                  +O_{A_0}(|\theta|w).
\]
\end{lemma}
\begin{proof}
Write $t=|J|=L-2w+O(1)$ and
$Z=\sum_{i\in J}(F((\delta_j(P(n)))_{i\le j<i+m})-\mu)$,
using zero extension where necessary. For
$n\ge X\clp^{-w/(2s)}$ the polynomial is positive and its
highest occupied index lies between $L-w/2-O_P(1)$ and
$L+O_P(1)$ by $P(n)\asymp_P n^s$ and the Fibonacci
growth bounds. Thus $f(P(n))=Z+\mu t+O_F(w)$ with a
constant also allowing $P$. For smaller $n$ the difference
is $O_{F,P}(L)$ and their mass is
$O(L\clp^{-w/(2s)})$. Therefore replacing the score by
$Z+\mu t$ costs $O(|\theta|w)$ in the characteristic
function. This accounts in particular for a nonzero
$\beta$ at omitted upper zeros.

By expanding powers into at most $t^j$ terms and summing
over the finitely many possible word values at each place,
Lemma~\ref{cllt:blockselected} gives
\[
 |\clE_X Z^j-\clE_0 (Z_t^*)^j|
  \ll (C_F L)^j\exp(-c(\log L)^3)
                   \qquad(1\le j\le(\log L)^2).
\]
Here the model starts at the first index of $J$ with its circle law;
the overlapping words need not be independent.

Apply Lemma~\ref{a:central-comparison} with
$(X,Y,\chi,a)=(Z,Z_t^*,1,1)$, $\Delta_0=0$,
$\Delta_j\ll(C_FL)^j\exp(-c(\log L)^3)$, model moment
\eqref{cllt:blockmom}, and $M=6$. The even comparison is included
in the preceding estimate, and $2\lceil C_1\log L\rceil\le
(\log L)^2$ for every fixed $C_1$ and large $L$.
Its first error regime therefore gives a characteristic-function
difference $O(|\theta|L^{-6})$ throughout the required central arc.

Now apply \eqref{cllt:blockcf}. In this range $t|\theta|^3=o(1)$
and $L|\theta|^3\ll|\theta|\log L$. Replacing $t$ by $L$
in the mean and variance terms costs
$O((|\theta|+\theta^2)w)$. Restoring the omitted terms proves
the lemma.
\end{proof}

\subsection{Completion of the four assertions}
The first part of (i) and $B(X)\gg X/\log X$ give
\[
 |\clE_X\cle(\theta f(P(n)))|
       \ll L^5\exp(-c'\|\theta\|^2 L)
\]
for some $c'>0$. Take $A_0$ so large that
$c'A_0^2>10$ and $2\pi^2 v A_0^2>10$.
On $T_0\le|\theta|\le1/2$ the right side and the
Gaussian model are $O(L^{-4})$. Since
$w\ll_\nu L^\nu$ and $L^{-4}\ll|\theta|L^\nu$ when
$|\theta|\ge T_0$, the second estimate in (i) follows
from Lemma~\ref{cllt:blockcentral} with the optional
multiplicative error set to zero.

For (iii), apply Lemma~\ref{a:lattice-inversion} with
dimension and lattice both one, $m=\mu L$, $\Sigma=vL$,
$w=\lceil(\log L)^5\rceil$, $\delta=0$, $M=4$.
The preceding full-torus bound and Lemma~\ref{cllt:blockcentral}
are its two hypotheses; $v>0$ was proved above.
The error is $O(wT_0^2+L^{-4})=O((\log L)^6/L)$,
uniformly in $k$, proving (iii). For (iv) take
$X=\clp^{k/(s\mu)}$ so that $k=\mu L$. The main term is
positive of order $L^{-1/2}$, whereas the error is
$o(L^{-1/2})$. If all scores are nonnegative then $\mu>0$
by full support of $\pi$ and \eqref{cllt:blockspan}.
This concludes the proof. \hfill$\square$

\subsection{Mixed Zeckendorf and ordinary-base laws}\label{cllt:mixed-results}
Fix a polynomial $P$ of degree $s\ge1$ with positive leading
coefficient $A$ and integer values at positive integers. Then
$B_0P\in\clZ[x]$ for $B_0=s!$ by interpolation using forward
differences, and $P$ takes integer values at all integers.
Write $\clp=(1+\sqrt5)/2$ and $z(y)$ for the sum of the binary
digits of $y$ at Fibonacci places $F_i$, $i\ge2$, with
$F_1=F_2=1$ and no adjacent ones. Write $s_q(y)$ for the
ordinary digit sum in integral base $q\ge2$. Complete the boundedly
many initially negative inputs by giving both digit sums the value zero.
In joint word tests, the boundedly many indices with a negative required
argument may instead be omitted, at the same negligible error.

For the sample of all positive integers or of all primes
up to $X$, let $B(X)=\lfloor X\rfloor$ or $\pi(X)$,
respectively. Use probability with this denominator and let
\[
 \begin{gathered} L=s\log X,\quad \clLz=L/\log\clp,\quad \clLq=L/\log q,\quad
 d_q=q-1,\\
 R_b(X)=\frac{\#\{n\text{ in sample}:P(n)\equiv b\bmod d_q\}}{B(X)} .\end{gathered}
\]
All inputs are included in $R_b(X)$. For $q=2$ it is identically one.
For general $q$ the limiting value is the proportion of
residues $n\bmod B_0 d_q$ with the indicated property, among
all residues or among reduced residues, by periodicity and
the prime number theorem in fixed progressions. Define
\[
 \begin{gathered}\clmz=\frac1{\clp^2+1},\qquad \clvz=\frac{\clp^3}{(\clp^2+1)^3},
 \qquad \clmq=\frac{q-1}2,\qquad \clvq=\frac{q^2-1}{12},
 \\ G(k;m,V)=\frac{e^{-(k-m)^2/(2V)}}{\sqrt{2\pi V}} .\end{gathered}
\]

\begin{theorem}[Joint local limit]\label{cllt:jointLLT}
In either sample, for every $\eta>0$, uniformly in integers $a,b$,
\[
\begin{split}
 &\Pr(z(P(n))=a,\ s_q(P(n))=b)\\
 &\quad=d_q R_b(X)\,
   G(a;\clmz\clLz,\clvz\clLz)\,G(b;\clmq\clLq,\clvq\clLq)
   + O_{\eta,P,q}(L^{-3/2+\eta}).
\end{split}
\]
\end{theorem}
The weak joint central limit for polynomial sequences with
integral coefficients, including prime samples, follows from
Drmota--Steiner \cite[Theorem 4(ii)]{DrmotaSteiner}. The point probabilities
are the subject of \cite[Problem 4]{DMS} for $P(n)=n$.
The congruence factor $d_qR_b(X)$ comes from the congruence $s_q(y)\equiv y\bmod d_q$ at every nonnegative input; the bounded
completion exception is absorbed by the error. For $P(n)=n$ and integer starts
it is $1+O_q(1/X)$, and at prime starts it tends to
$d_q/\varphi_{\rm E}(d_q)$ when $\gcd(b,d_q)=1$ and to zero otherwise,
where $\varphi_{\rm E}$ denotes Euler's totient.

Write $[a]=\{0,\ldots,a-1\}$ for an integer $a>0$.
Let
$\clcH=\{1,\Lambda,\clind_{\rm prime},\mu,\lambda_{\rm L}\}$
be the five weights treated by Proposition~\ref{a:weight-transfer}, with $\lambda_{\rm L}$ denoting Liouville's function.
Let $q_1,\ldots,q_r$ be fixed distinct ordinary bases.
For fixed finite nonempty sets $S_{\rm z},S_1,\ldots,S_r$
of nonnegative integers consider
\[
 f(n)=\cle\left(D(n)+\sum_{j\in S_{\rm z}}\theta_j z(P(n+j))
        +\sum_{a=1}^r\sum_{j\in S_a}
                               \alpha_{aj}s_{q_a}(P(n+j))\right)
\]
with arbitrary real frequencies and real polynomial $D$ of bounded
degree. Set $f=0$ at an omitted input and put
$\clDz=\max_j\|\theta_j\|$,
$\clDq=\max_{a,j}\|(q_a-1)\alpha_{aj}\|$.

\begin{theorem}[Mixed character bounds]\label{cllt:jointlarge}
Allow $s\ge2$, or $s=1$ with $|S_{\rm z}|=1$.
There is $c>0$ such that uniformly in the frequencies, coefficients
of $D$, interval $I\subset[1,X]$, arithmetic progression $\mathcal P$
and $h\in\clcH$,
\begin{equation}\label{cllt:jointbound}
 \left|\sum_{n\in I\cap\mathcal P}h(n)f(n)\right|
      \ll X\log^6(2X)\exp(-c\clDz^2\log X).
\end{equation}
If $r=1$ and $S_{\rm z}=S_1=\{0\}$, one can replace $\clDz$
by $\max(\clDz,\clDq)$.
\end{theorem}

\begin{corollary}[Joint words]\label{cllt:jointwords}
Let $s\ge2$ and choose fixed moduli $m_{\rm z},m_a\ge2$ with
$\gcd(m_a,q_a-1)=1$. At integer or prime starts impose one
arbitrary residue of $z(P(n+j))\bmod m_{\rm z}$ for each $j\in S_{\rm z}$
and of $s_{q_a}(P(n+j))\bmod m_a$ for each $a,j\in S_a$.
The count is
\[
 B(X)m_{\rm z}^{-|S_{\rm z}|}\prod_{a=1}^r m_a^{-|S_a|}
                      +O(X^{1-c'})
\]
for some $c'>0$. This also holds for $s=1$ and
$r=1$, $S_{\rm z}=S_1=\{0\}$.
\end{corollary}
\begin{proof}
Use finite Fourier inversion. Every term with $\clDz>0$ is covered
by Theorem~\ref{cllt:jointlarge} with a fixed positive minimum for
$\clDz$. When $\clDz=0$ but an ordinary frequency is nontrivial,
$\clDq>0$ by the coprimality assumption. Use the second assertion
in the one-position case. For $s\ge2$ in general use Theorem~\ref{b:digital-estimate},
on the fixed polynomial $P$ with positive leading coefficient,
the given distinct bases, fixed position sets, zero twist,
the full interval and progression and the specified weight. The
floor in that theorem equals the polynomial at the required inputs.
The omitted indices are bounded in number. The zero term gives
the displayed main term and one can decrease the power to absorb
the logarithms.
\end{proof}

The proof of Theorem~\ref{cllt:jointlarge} combines Lemma~\ref{c:upper-tree} with the integer-base lower selection. We give the mixed construction in full, including the different initial step on the ordinary-base side.
Theorem~\ref{cllt:jointLLT} will use it only with $r=1$ and one
position in each system.

\subsection{Two choices for the translation}\label{cllt:mixed-translation}
In case Z we prove the estimate with $\clDz$, using arbitrary fixed
ordinary bases and positions as in the theorem. In case Q we take
just $q=q_1$ and $S_{\rm z}=S_1=\{0\}$ and prove the estimate with
$\clDq$. Work first with $X$ the left endpoint of a dyadic interval.
Choose
\[
\begin{gathered}
 K=10^8(s+r+1)^6 4^s,\qquad \tau=1/(100(s+1)),\qquad
 \zeta_1=\tau K^{-12},\\ b=\zeta_1/(10^4(s+1)),\quad
 \zeta_2=b\zeta_1,\quad\delta=b/10,\\
 \upsilon=1/(10^6(s+1)2^s),\qquad
 L_*=100(s+r+2)/(b\zeta_2),\qquad
 \chi=\min(\delta,b\zeta_2/100)/(10^4\,2^s).
\end{gathered}
\]
These enlarge the constants in Proposition~\ref{c:ostrowski-sampling}; its proof requires only the indicated lower bounds on $K,L_*$.
In Type I take $g=1$, $1\le m_1\le X^{2b}$ and $Y=X/m_1$.
In Type II take $g=2$, $M\le m_i<2M$, $M,Y>X^b/2$,
$X/4<MY<2X$. In both cases put
\[
 N=Y^{\zeta_g},\quad U=\lfloor Y^{2\tau}\rfloor,\quad
 Z=\lfloor N^2\rfloor,\quad
 R_{ij}(y)=P(m_i y+j),\qquad C_i=A m_i^s .
\]
Thus $M$ in Type II and $U,Y^\tau$ in both cases are at least
$N^{K^{11}}$ and in Type I $m_1^s\le N^{1/1000}$.
We estimate interval sums in $y\in[Y,2Y)$ of
$\prod_{i=1}^g\clCc^{i-1} f(m_i y)$ where $\clCc$ denotes conjugation.

Choose $\epsilon>0$ fixed subject to the finite upper tree
of Section~\ref{cllt:jointtree} below and
\[
 \epsilon\le\min(10^{-10},\upsilon/10^6,\chi/10^5).
\]
Let $Q$ be $\clp^{\lfloor\epsilon\log_\clp N\rfloor}$ in case Z and
$q^{\lfloor\epsilon\log_q N\rfloor}$ in case Q. Put $Q_{\rm z}=\clp^W$,
$Q_a=q_a^{W_a}$ with $W,W_a$ the respective floors of
$\log_\clp Q,\log_{q_a}Q$. Use the exact exponent of $Q$ on the
active side. Write $T_*^{\rm time}=\lceil Q^{10000}\rceil$.
All block lengths here tend to infinity. In the Zeckendorf system
the first window is $[2,W)$, followed by $[(u-1)W,uW)$
for $u\ge2$. In the ordinary bases use windows
$[(u-1)W_a,uW_a)$ for $u\ge1$, starting at digit zero.
A window's endpoint scale is respectively $Q_{\rm z}^u$ or
$Q_a^u$. Lower windows in each system run through index $H$
defined separately for that system. All windows thereafter up to
$\lceil L_*\log_{Q_{\rm z}}N\rceil$ or
$\lceil L_*\log_{Q_a}N\rceil$ are upper windows.

\paragraph{Case Z.}
Take $H_{\rm z}=\lceil\log_Q N\rceil$ and
$H_a=\lceil\log_{Q_a} N\rceil$. Put
\[
  D_0=\prod_a Q_a^{H_a},\quad R_0=1,\quad \xi=\clp .
\]
The reference is $(g,j_*)$ in the first Zeckendorf window
with $\|\theta_{j_*}\|=\clDz$. All other lower Zeckendorf
windows use the exact reading \eqref{cllt:fibonacci-polygon}.

\paragraph{Case Q.}
Take $H_{\rm z}=\lceil (s+3)\log_{Q_{\rm z}}N\rceil$.
For $Q=q^{W_1}$ let $[a]^+=Q^{\lceil a\log_Q N\rceil}$,
$R=[1/4]^+$ and $R_1=[3/4]^+$. Use
\[
 \begin{array}{c|cc}
       &s=1&s\ge2\\ \hline
 R_0 & 1&R_1\\
 D_0 & 1&R_0^s[1/5]^+/R
 \end{array}
 \qquad
 M_b=D_0 R_1,\qquad T_*=D_0 R,\qquad
 \xi=1/T_* .
\]
The reference is group $g$ at $h_*=\log_Q T_*$,
and $H_1=\log_Q M_b$. In particular $R_0\le N^{0.76}$.
For $s\ge2$, $R_1\mid D_0$ since
$s\lceil(3/4)\log_Q N\rceil+\lceil(1/5)\log_Q N\rceil
-\lceil(1/4)\log_Q N\rceil\ge\lceil(3/4)\log_Q N\rceil$.
The reference is separated from the lowest upper window by
$M_b/T_*=R_1/R\ge N^{0.49}$. On the logarithmic scale
$\log_N$ the lower endpoint in the upper tree is $s+3$ for
Zeckendorf, $3/4$ for ordinary digits in degree one and
$3s/4+7/10$ for ordinary digits in higher degrees, with rounding
by at most $s+5$ windows. In case Z all lower endpoints are one
on that scale.

\paragraph{Replacements before translation.}
For the ordinary systems all inputs on $[Y/2,3Y]$ lie between
zero and $X^{s+1}$ for large $X$. Thus the windows cover every
nonzero digit, since $N^{L_*}>X^{s+2}$.
The exact readout at endpoint $Q_a^u$ is
$\cle(\alpha_{aj}s_{q_a}(\lfloor Q_a\{v/Q_a^u\}\rfloor))$
for input $v$, with the group conjugation.
For Zeckendorf stop at $J_0=\lfloor\log_{Q_{\rm z}}X^{s-\delta}\rfloor$
and set higher readouts equal to one, retaining the high part
starting at $J_0W$ as a separate factor. Here
$H_{\rm z}<J_0< L_*\log_{Q_{\rm z}}N$. On all upper windows
through $J_0$, replace the word by one on a square grid of
denominator $\lceil Q^5\rceil$ on
\[
        p_h(v)=(v\clp^{-h},v\clp^{-h-1})\pmod1,\qquad h=uW .
\]
The word error bounds in Proposition~\ref{c:ostrowski-sampling} apply.
Indeed $N\le\clp^h\le X^{s-\delta}$, the number of polygon
edges is $O(Q_{\rm z})=O(Q)$, and the scale bounds used there
are $N\ge X^{b\zeta_2/2}$ and $m_1^s\le N^{1/1000}$ in Type I.
The edge squares have area $O(Q^{-4})$ and their count
$O(Q^6)$ times the rectangular discrepancy $O(X^{-2\chi})$
is $O(Q^{-4})$. The cost is $O(Q^{-4})$ in Type I and
$O(Q^{-3})$ averaged over the multiplier pairs in Type II
by the multiplier-counting argument in that proposition, with $\epsilon$ as here.
The high-prefix argument in that proposition also removes $y$ where the high part
can change on shifts of size at most $Y^{3\tau}$, at cost
$O(X^\delta Q Y^{3\tau-1})=O(N^{-2})$ per multiplier tuple.
We use this last removal after inserting the translation weight.

In case Q only, combine all Zeckendorf lower windows of each
group into one function of the circle coordinate $\clp v$ by \eqref{cllt:fibonacci-arcs}.
Put $A_*=10(s+5)$. Replace this function by its convolution
with the normalized interval of radius $N^{-A_*}$.
The result has modulus at most one and Lipschitz constant
$\le 2N^{A_*}$. It differs only near
$O(\clp^{H_{\rm z}W})=O(N^{s+4})$ endpoints.
For the original $y$ we claim arc discrepancy $O(N^{-2A_*})$
for $\clp R_{i0}(y)$, after the exceptional multiplier exclusions
in Proposition~\ref{c:ostrowski-sampling}. Indeed at nonzero frequencies through
$N^{5A_*}$ and after at most $s-1$ differences of sizes
$\le N^{K^3}$, the leading coefficient is a nonzero integer
multiple of $\clp/B_0$ in Type I, with multiplier
$\le N^{K^4}$, or the same times $m_i^s$ in Type II,
with multiplier apart from $m_i^s$ also $\le N^{K^4}$.
Include the factorial in this count. The lower bounds from
bad approximability and the multiplier condition in Proposition~\ref{c:ostrowski-sampling} are at least
$N^{-K^6}$, giving Fourier means $O(N^{-20A_*})$ by the estimate~\eqref{a:weyl}, or a geometric sum, followed by
the Fej\'er estimate~\eqref{a:fejer}. Hence this replacement costs $O(N^{-2})$.
Its advantage is a uniform error estimate on every later
adaptive choice of the inner variables.

\paragraph{The mixed weight and its mean}
Use the rows in \eqref{c:row-independence}
\[
 \clcB_1=\{(\clp/B_0)y^v:0\le v<s\},\qquad
 \clcB_2=\{(\clp/B_0)m_i^l y^v:i=1,2,\ 1\le l\le s,\ 0\le v<l\}.
\]
For a row $R'$ its order $j_{R'}$ is $s-v$ in Type I and $l-v$
in Type II. In case Z reserve rows of degree $s-1$ and constrain
all others. In case Q constrain \emph{all} rows.
Take $d=B_0D_0u$ for $1\le u\le U$ and define
\[
 \begin{gathered}\rho_{R'}=N^{-100(s+5)j_{R'}},\qquad K_\rho(t)=(1-\|t\|/\rho)_+,\\
 \clWw(y,u)=\prod_{R'\ {\rm constrained}}\prod_{k=1}^{j_{R'}}
  \rho_{R'}^{-1}K_{\rho_{R'}}(R'(y)d^k).\end{gathered}
\]
Use $\clWw_2$ for doubled radii. Both weights are at most $N^K$,
since at most $2(s+1)^3$ coordinates occur.
Use \eqref{c:row-independence}, namely distance at least $N^{-K^4}$
for every nonzero integral combination of all rows of maximum
coefficient at most $N^{K^2}$. Proposition~\ref{c:ostrowski-sampling} gives exceptions
$O(YN^{-10K})$ in $y$ outside $O(N^{-7\upsilon})$ of Type II
pairs, including condition (M) and the offset estimates there.
Its proof uses lower bounds for $K$ only, respected by our choice.

At every good $y$, write $R_i^*$ for any reserved rows and let
$\beta$ be rational with denominator dividing $M_b$ in case Q,
or zero in case Z. For $|a_i|\le N^{4+2r}$ integral, we have
\begin{equation}\label{cllt:jointweight}
 \clE_u\clWw(y,u)\cle\left(u(\beta+\sum_i a_iR_i^*(y))\right)
    =\clind_{\beta\in\clZ,\ a=0}+O(N^{-20K}).
\end{equation}
The same holds for $\clWw_2$. To verify it, expand all tents
through frequencies $\lfloor N^{100K}\rfloor$; the tent coefficients have absolute sum bounded by the reciprocal radius.
Their absolute Fourier sums multiply to at most $N^K$,
and the omitted tail costs $O_s(N^{K+100s(s+5)-100K})$.
At the highest nonempty degree $k$ in $u$ containing row terms,
the nonzero integer vector has coefficients bounded by
$2N^{100K}(B_0D_0)^s+2N^{4+2r}$.
Here $D_0\le N^{2r+s+2}$.
For $k\ge2$, after multiplying by $k!$ and up to $s-1$
differences of size at most $N^{1000K2^s}$, condition (R)
still applies since the maximum is $\le N^{K^2}$.
For $k=1$ we may first multiply by $M_b\le N^{s+2}$ in case Q,
so the leading distance is at least $N^{-K^4-s-2}$.
If only $\beta$ occurs and it is nonintegral the distance is
at least $1/M_b$. The estimate~\eqref{a:weyl}, or the geometric sum
bounds each nonconstant mean by $O(N^{-200K})$ because
$U\ge N^{K^{11}}$. This proves \eqref{cllt:jointweight}.

\paragraph{Translation.}
Take $x\in[Z]$, $t\in[T_*^{\rm time}]$ uniformly and set $w=x+dt$.
We have $|w|\le Y^{3\tau}$. On the support of either
$\clWw(y,u)$ or $\clWw(y+w,u)$, every constrained coordinate satisfies
\[
 \|(R'(y+w)-R'(y))d^k\|\ll_s N^{-10}\rho_{R'} .
\]
In fact the divided derivative of positive order $l$ is zero
or a binomial multiple of a constrained row of order $j_{R'}+l$.
Expansion of $w^l$ gives $x^{l-i}t^i$ times $d^{k+i}$,
$k+i\le j_{R'}+l$. The terms thus cost
$O_s(N^{2l-100(s+5)l}\rho_{R'})$. The reverse estimate uses
$-w$. Consequently the change of the product weight is
$O_s(N^{-10}\clWw_2(y,u))$ by telescoping the product of the tent factors,
since all unnormalized doubled tents at $y$ are at least $1/3$
when one original product is nonzero.
For a bounded function $G_1$ of modulus at most one on the
enlarged range and interval $J\subset[Y,2Y)$ this yields
\begin{equation}\label{cllt:jointtrans}
 \frac1Y\sum_{y\in J}G_1(y)=
 \frac1Y\sum_{\substack{y\in J\\{\rm(R)}}}
 \clE_u\clWw(y,u)\clE_{x,t}G_1(y+x+dt)+O(N^{-2}).
\end{equation}
Insert the weight by \eqref{cllt:jointweight} and translate the
entire weighted product at cost $O(N^K Y^{3\tau-1})$ for the
endpoints. Change the weight back by the doubled mean and bound
the exceptional $y$ by $O(N^{-9K})$, using the row exceptions and the bound $\clWw\le N^K$.
We apply this to the product after the stated replacements.
Delete the high-prefix exceptional $y$ of the preceding section,
at cost $O(N^{-2})$ by \eqref{cllt:jointweight}. Henceforth data
are these retained $y,u$ with mass $\clWw(y,u)/(YU)$, of total
mass at most two.

\subsection{Verification of the mixed tests}\label{cllt:mixed-tests}
At a data point the model is $P_{ij}(z)=R_{ij}(y+z)$ with
leading coefficient $C_i$, and the twist is
$\sum_i(-1)^{i-1}D(m_i(y+z))$ at $z=x+dt$.
Use the same models in the different digit systems.
The tests below serve the combined construction of
Section~\ref{cllt:jointtree}. All frequency indices are integral.

\paragraph{Root tests at all upper windows}
Let $\lambda_i$ denote either $k/Q_a^h$ at an upper ordinary
window of index $h$, or $\clp^{-h}(k+k'/\clp)$ at a Zeckendorf
upper endpoint $h=uW$. Require
\begin{equation}\label{cllt:jointroot}
 \|R_0^s(C_i\lambda_i+l\xi C_g)\|\ge N^{-1/2}
 \quad(|k|,|k'|\le N^\upsilon,\quad 1\le|l|\le N^\upsilon).
\end{equation}
This includes degree one. In case Z, $R_0=1$, $\xi=\clp$,
$|\lambda_i|\le2N^{-1+\upsilon}$, so the last argument of
Proposition~\ref{c:ostrowski-sampling} applies. In Type I the first
term has size $O(N^{-0.94})$ and the second has distance
$\gg N^{-0.06}$ by the quadratic norm bound and
$m_1^s\le N^{1/1000}$. In Type II fix $m_1$ and vary $m_2$.
At frequencies through $N^{20\upsilon}$ and differences of
size at most $N^{1/(100s)}$, the resulting multiplier of
the leading coefficient $A(l\clp+\clind_{i=g}\lambda_i)$
has modulus at most $N^{0.02}$, including $s!$. The unperturbed
distance is $\gg N^{-0.07}$ and the perturbation is
$O(N^{-0.93})$. The estimate~\eqref{a:weyl}, or a geometric sum gives
means $O(N^{-100\upsilon})$.

In case Q,
\[
 R_0^s/T_*=
 \begin{cases}1/R&s=1,\\1/[1/5]^+&s\ge2,\end{cases}
 \qquad
          R_0^s|\lambda_i|\ll N^{-0.65}.
\]
Indeed the ordinary scale is at least $M_b$ and
$M_b/T_*=R_1/R\ge N^{0.49}$, while the other system has
$\clp^h\ge N^{s+3}$. Thus in Type I the expression has
absolute value between $N^{-0.27}$ and $N^{-0.18}$ for large
$N$. In Type II the leading coefficient in $m_g$ is now
$A R_0^s(l/T_*+\clind_{i=g}\lambda_i)$. Its absolute value
after the same nonzero multipliers is between $N^{-0.27}$
and $N^{-0.16}$. The Fourier means obey the same estimate.
In each case the arc discrepancy in $m_g$ is $O(N^{-10\upsilon})$
by the Fej\'er estimate~\eqref{a:fejer}. The forbidden arc has length $2N^{-1/2}$.
The number of tests is $O(N^{3\upsilon})$ because the number
of windows is bounded independently of $X$. The pair exclusions
thus cost $O(N^{-7\upsilon})$ in total.

\paragraph{Affine relations and inactive lower windows}
The following are required for integral $|z|\le2N^2$,
$|t|\le3T_*^{\rm time}$. Expand $B_0P(t+j)$ into powers of $t$
and then expand $\clp(P_{ij}(z+dt)-P_{ij}(z))$.
Apart from fixed integer factors the terms are
\[
      (\clp/B_0)m_i^l y^v z^{l-v-k}d^k t^k,
          \qquad 1\le k\le l-v,\quad 0\le v<l\le s.
\]
A constrained row makes this term of norm
$\ll N^{1/1000+2(l-v)-100(s+5)(l-v)}$, since Type I
requires the extra multiplier $m_1^l$.
In case Z the reserved terms give $v_i t$ with
$v_i=s C_i\clp y^{s-1}d$. Thus the affine test of Theorem~\ref{c:ostrowski-local} holds with
error $\le N^{-4}$ for every label. At each ordinary base
$q_a$ all lower windows are independent of $t$, since
$Q_a^{H_a}$ divides $D_0$ and
$B_0(P_{ij}(z+dt)-P_{ij}(z))$ is an integer multiple of $d$.
In case Q there are no reserved terms, hence
\[
   \|\clp(P_{i0}(z+dt)-P_{i0}(z))\|\le N^{-2A_*}.
\]
By the prior smoothing, replacing a lower Zeckendorf factor
by its value at $t=0$ costs $O(N^{-A_*})$ uniformly even for
adaptive $z$. This gives a factor of modulus at most one
constant in $t$.

In case Q the ordinary lower input satisfies the exact relation
\begin{equation}\label{cllt:jointlow}
 P_{i0}(z+dt)\equiv P_{i0}(z)+\Omega_i(x)t \pmod{M_b},
 \qquad
 \Omega_i(x)=dP_{i0}'(x),\qquad z\equiv x\bmod R_0 .
\end{equation}
For $s=1$ this is an equality. Otherwise all terms of order
at least two in $dt$ are multiples of $D_0^2$, since
$B_0P_{i0}\in\clZ[x]$. This suffices as $M_b\mid D_0^2$.
The change from $z$ to $x$ in the derivative costs a multiple
of $D_0R_0=M_b$. Thus the affine test of Theorem~\ref{b:local-window} at base $q$ has residual
polynomial zero on the full real interval, with common modulus
$M_b$ divisible by all lower scales.

\paragraph{Slope and original-offset tests in case Z}
For $i\ne g$ impose $\|k v_i+l v_g\|\ge Q^{-3000}$ at
$1\le|k|,|l|\le Q^{600}$. For all groups impose
$\|k v_i\|\ge Q^{-3000}$ at $1\le |k|\le Q^{600}$ and
\[
   \|(kF_h+k'F_{h+1})v_i+l v_g\|\ge Q^{-3000}
\]
when $h=uW$, $100\le u\le H_{\rm z}$,
$0<\max(|k|,|k'|)\le Q^{30}$, $|l|\le Q^{30}$.
These are the full slope tests of Theorem~\ref{c:ostrowski-local}
under Section~\ref{cllt:fibonacci-interface}. Each expression is
$u_{\rm step}\sum_i a_i R_i^*(y)$, where $u_{\rm step}$ denotes
$u$ in $d=B_0D_0u$. The vector is nonzero. In the last test,
\[
 |kF_h+k'F_{h+1}|
   \ge F_h |k+k'\varphi|-|k'|\varphi^{-h}
   \gg Q^{70},
\]
because $|k+k'\varphi|\gg Q^{-30}$ by the quadratic norm.
Thus addition of $|l|\le Q^{30}$ cannot cancel it, even for $i=g$.
After multiplying a test by any frequency through $Q^{6000}$,
the reserve-row coefficients are bounded by
\[
 C D_0 N^{1/1000}(NQ)Q^{6600}<N^{4+2r}
\]
for large $N$. Here $F_{H_{\rm z}W+1}\ll NQ$,
$D_0\le(NQ)^r$, and the extra $N^{1/1000}$ is needed only
in Type I; $\epsilon\le10^{-10}$ is more than sufficient.
Use \eqref{cllt:jointweight} at every retained $y$, normalizing
by its mean $1+O(N^{-20K})$. Fej\'er approximation through
$Q^{6000}$ gives discrepancy
$O(Q^{-3000}+Q^{6000}N^{-20K})$ for each tested scalar.
There are at most $O(Q^{2400})$ tests, with forbidden arcs
of length $2Q^{-3000}$. Their total mass is
\[
 O(Q^{-600}+Q^{8400}N^{-20K})=O(Q^{-600}).
\]
The final equality uses the same fixed $\epsilon$ and $K$.

For $j\ne j_*$ in $S_{\rm z}$ the required mass on an arc
$I$ of the original offset
$\clp(P_{gj}(x)-P_{g j_*}(x))$ is $O(|I|+Q^{-3})$.
Indeed for fixed $x$ use \eqref{cllt:jointweight} with zero
frequencies, bound the restricted count by twice the
unrestricted one in $y$, and translate $y$ by $x$ at cost
$O(N^2/Y)$. Proposition~\ref{c:ostrowski-sampling} gives discrepancy $O(N^{-5})$
for the difference of positions, using $s\ge2$ in this
instance. Average over $x$. In degree one there is no
such test by the hypothesis on $S_{\rm z}$.

\paragraph{Slope and original-offset tests in case Q}
Write $T'=Q^h$, $1\le h\le H_1$,
$v_{i,h}=\Omega_i(x)/T'$ and $v_0=\Omega_g(x)/T_*$.
The tests of Lemma~\ref{b:sp-lowerdraw} on the lower ordinary windows are
\begin{align*}
 \|k v_{i,h}\|&\ge Q^{-40}
    &&(i=g,\ |h-h_*|\le8,\ 1\le |k|\le Q^{30}),\\
 \|k v_{i,h}+l v_0\|&\ge Q^{-50}
    &&(\text{all other pairs }(i,h),\ 1\le |k|,|l|\le Q^8).
\end{align*}
The reference is the only retained original position,
so the original-offset test has no instances.
We prove the exclusions on average over the Type II multiplier
box and uniformly per Type I multiplier. In taking the average
we can use the whole $y$ interval by positivity.

Here is a congruence estimate. If some coefficient of a
rational polynomial of degree at most $s$ has reduced
denominator $\ge N^\lambda$, then on an interval of length
$\ge N^2$, $0<\lambda\le1$, its proportion of integral values
is $O_s(N^{-\lambda/(2s(s+1))})$.
Indeed $s+1$ such values at distinct integers in an interval
of length $\lfloor N^{\lambda/(2s(s+1))}\rfloor$ would, by
Vandermonde interpolation, force every denominator to divide
a positive integer at most $N^{\lambda/4}$.
Partition into intervals of that length and a remainder.
For a polynomial in two variables of degree at most $s$ in
each, apply this first to a coefficient in the second variable
viewed as a polynomial in the first. If that polynomial has
a coefficient of denominator $\ge N^\lambda$, the proportion
of first variables where its value has denominator
$\le N^{\lambda/(20s(s+1))}$ is
$O_s(N^{-\lambda/(10s(s+1))})$.
Indeed multiply by each possible positive integer denominator,
leaving a coefficient of denominator at least $N^{\lambda/2}$,
then use the preceding bound and the union bound.
For every other first variable apply the univariate bound
in the second variable. For $\lambda=1/20$ we obtain
$O_s(N^{-1/(10^4(s+1)^4)})$ in both dimensions.
We impose $\epsilon<1/(10^8(s+1)^4)$ additionally.

Write $l=0$ for the first test and take an extra nonzero
multiplier $a$ with $|a|\le Q^{120}$. The multiplied phase is
$u\beta$ with $y'=y+x$ and
\[
 \beta=a B_0\left(
       k\frac{D_0}{T'}m_iP'(m_i y')
       +\frac{l}{R} m_g P'(m_g y')\right).
\]
The denominator divides $R_1$ and hence $M_b$.
In Type II fix $m_1,x$ and vary $(m_g,y')$, in Type I
fix $m_1,x$ and vary $y'$.
For $i\ne g$ the coefficient of $m_g^s(y')^{s-1}$ is
$a s B_0 A l/R$, nonzero and of modulus $\le N^{-1/20}$.
Thus it has denominator $\ge N^{1/20}$.
For $i=g$ the corresponding coefficient is
\[
 a s B_0 A c_m(k D_0/T'+l/R),
 \qquad c_m=
 \begin{cases}
 m_1^s&g=1,\\
 1&g=2 .
 \end{cases}
\]
For $g=1$ this is the coefficient of $(y')^{s-1}$.
If $T'/D_0\ge N^{1/10}$ it is again nonzero and of modulus
$\le N^{-1/20}$. In the second test $|h-h_*|\ge9$ prevents
$k T_*/T'=-l$ at the stated frequencies.
If $T'/D_0<N^{1/10}$, then $l\ne0$, because in the first
test $T'/D_0\ge R/Q^8$. Multiply the polynomial by
$\max(1,T'/D_0)$, an integer killing the $k$ contribution
modulo one in this coefficient. The remaining contribution
is nonzero of absolute value $\le N^{-1/20}$.
The multiplied coefficient has denominator $\ge N^{1/20}$,
and so does the original. These upper bounds use
$m_1^s\le N^{1/1000}$ in Type I.

By the congruence estimate, since $Y$ and each varied $M$
are at least $N^{K^{11}}$, the exceptional proportion with
$\beta\in\clZ$ for some test and multiplier is
$O_s(Q^{151}N^{-1/(10^4(s+1)^4)})=O(Q^{-100})$.
On all other tuples \eqref{cllt:jointweight} for normalized
weights gives discrepancy $O(Q^{-60}+Q^{120}N^{-20K})$
in the testing phase as $u$ varies. Summing over
$O(Q^{30})$ tests and using \eqref{cllt:jointweight}
also on the exceptions gives total failure mass
$O(Q^{-10})$ on average. Thus one can discard $O(Q^{-2})$
of the Type II pairs so that every remaining tuple of
multipliers has failure mass $O(Q^{-1})$ over data and $x$.

\subsection{Combined upper elimination and transfer}\label{cllt:jointtree}
Use upper coordinates
\[
 \mathcal P_{\rm z,h}(v)=(v\clp^{-h},v\clp^{-h-1})\bmod1
 \quad(h=uW),\qquad
 \mathcal P_{a,h}(v)=(v/Q_a^h,0)\bmod1 .
\]
\paragraph{Application of the common upper-window lemma.}
The following checks apply Lemma~\ref{c:upper-tree}
under the original positive data measure of \eqref{cllt:jointtrans}.
They include the different root step on the ordinary-base side.
\label{cllt:upper-parameter-table}
\begin{longtable}{@{}p{.24\textwidth}p{.72\textwidth}@{}}
\toprule
Hypothesis & Data and verification \\
\midrule
Coordinates & Dimension $2$, target $\alpha_*(v)=\xi v$.
Within a band the exact real transition is the Fibonacci matrix
$\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)^{h'-h}$
or $Q_a^{h'-h}{\rm Id}$. Row sums are at most twice the endpoint
scale ratio. \\
Bands and grids & Rounding costs at most $s+6$ windows per endpoint:
$\|A\|\le2Q^{2(s+6)}N^{\gamma/20}$, so $C_0=2(s+6)$.
Grid denominators are $\lceil Q^5\rceil$ or $Q_a\in(Q/q_a,Q]$;
the latter reading is constant in coordinate two. Thus
$c_qQ\le R\le2Q^{10}$ with fixed $c_q>0$. \\
Position and height sets & Use the union of the position sets,
with factor $1$ at absent positions, and total height bound
$g(r+1)(L_*+s+10)$. Lower endpoints are those fixed in cases Z/Q. \\
Polynomial and time data & Leading coefficient $C_i=Am_i^s$
within group $i$, step $d$ and bounded-mass positive measure from
\eqref{cllt:jointtrans}, original fixed twist degree, and
$T=\lceil Q^{10000}\rceil$. \\
Root congruence & Case Z: $R_0=1$. Case Q: $R_0=1$ for $s=1$,
otherwise $R_0=R_1\le N^{0.76}$.
The root tests are precisely \eqref{cllt:jointroot}.
The lemma therefore uses return rows $R_0^sC_i$ and root-child
steps $R_0l$, with its unchanged later recursion. \\
Small parameter and costs & Choose $\epsilon$ after that finite
recursion, below its bounds and those of
Section~\ref{cllt:mixed-translation}. Its root insertion bound is
$O(N^{-.24+2\gamma_o/(1000s^2)})=O(Q^{-5})$;
the least grid denominator gives stability cost $O(Q^{-1})$. \\
Enlarged arguments & They are $P_{ij}(z_\sigma+dt)$ with
$|z_\sigma|\le2N^2$, $z_\sigma\equiv x\pmod{R_0}$.
Section~\ref{cllt:mixed-tests} proves every lower test on this
whole rectangle. The congruence makes inactive lower factors
constant in $t$ in case Q; \eqref{cllt:jointlow} removes them
inside the absolute mean at cost $O(N^{-A_*})$. \\
\bottomrule
\end{longtable}
The lemma removes the upper factors and twist at cost $O(Q^{-c})$
followed by a fixed positive root. Let $J_*$ be its fixed bound
for the remaining copies and lower factors. Neither later parameters
nor the data measure are changed by sampled values or slope tests.

\paragraph{Offsets and lower averages.}
In case Z retain the first Zeckendorf window in group $g$
at every position and copy. In case Q retain the ordinary
height $h_*$ in group $g$ at its sole position and every copy.
The reference is the zero copy at $j_*$, with $j_*=0$ in case Q.
Its offsets are
$\xi(P_{gj}(z_\sigma)-P_{g j_*}(z_0))\bmod1$.
For every $\sigma\ne0$, Lemma~\ref{c:upper-tree} supplies
character means $O(Q^{-20})$ through $Q^6$ under the original
last-draw marginal. Replacing the same-position zero copy by the
chosen reference adds a term independent of that untouched draw,
with all other variables fixed as in the lemma's proof.
Thus the character bound is unchanged. Fej\'er approximation gives mass
$O(|I|+Q^{-3})$ on any arc $I$.
For $\sigma=0$ at another active position, the original-offset
test in Section~\ref{cllt:mixed-tests} passes through the common
substitution with error $O(Q^{-5})$ on arbitrary events.
There are no such positions in case Q.
These are upper bounds for the original measure, so restricting to
good slopes preserves them without conditioning any draw.

For case Z apply the lower selection in Theorem~\ref{c:ostrowski-local}, using Lemma~\ref{cllt:blockcube} with $m=1$ for the final digit-sum cube, to the remaining $t$ average. The affine errors are $\le N^{-4}$, all three
slope bounds hold off mass $O(Q^{-1})$, and the preceding
paragraph verifies each individual offset bound. When
$J\ge1$ lower factors are discarded and $r'$ retained,
the integral of the $2^J$ power of this modulus is
$O(Q^{-c_1\clDz^2})$ with
$c_1=\min(1/10,\kappa(J+1,r')/(2J+1))$, where $\kappa(J+1,r')$ is the
constant $\kappa$ of Lemma~\ref{cllt:blockcube} for $d=J+1$ and $r'$ streams. In case Q use the integer-base lower selection proved with Lemma~\ref{b:sp-lowerdraw}. The conditions for Lemma~\ref{b:sp-lowerdraw} hold
with $A=50$, length $Q^{100}$ and $T_*^{\rm time}\ge Q^{300}$.
The nearby discarded heights differ by one to eight and
their slopes are related by the corresponding power of $Q$.
All other pairs satisfy the mixed test. For
$\sigma'=Q^{-\xi'}$, $0\le\xi'\le1/10$, the differences
move the discarded coordinates by at most $\sigma'/Q$.
Equation \eqref{cllt:jointlow} and Lemma~\ref{a:grid-stability},
with $B=Q^{100}$, $L=T_*^{\rm time}$, zero residual, allow
their removal in $J$ directions at cost $O(\sigma')$.
The retained base point has discrepancy $O(Q^{-15})$.
After replacing it by Haar measure at cost $O(Q^{-14})$,
independently smoothing the increments on $[0,\sigma'/Q)$
costs $O(\sigma')$ and produces densities $O(1/\sigma')$
by the lower-draw arc bound. Lemma~\ref{b:lem-randomoffsets}
applies on the circle with $a=J+1$, $r'$ offsets
including the reference, signed digit weights and the
individual offset bounds already proved. Thus the integral
of the $2^J$ power is
\[
 \ll Q^{-1}+\sigma'+(\sigma')^{-J}Q^{-c_2\clDq^2},
\]
with $c_2>0$ since the carry defect is at least $4\clDq^2$.
Take $\xi'=\min(1/10,c_2\clDq^2/(J+1))$.
In both cases $1\le J,r'\le J_*$. Jensen with
the bounded data mass, the preceding roots and the finite
minimum over counts give the local bound
$O(Q^{-\kappa_0 D_*^2})$ where $D_*=\clDz$ or $\clDq$
respectively, with fixed $\kappa_0>0$ uniform in all frequencies.

\paragraph{Arithmetic transfer.}
Use the smaller $\kappa_0$ over $g=1,2$ and put
$\rho=\min(1,\epsilon,7\upsilon,\epsilon\kappa_0 D_*^2)$.
By \eqref{cllt:jointtrans} and the bounds above the interval
Type I sum is $O(YN^{-\rho})$ and the sum over Type II
pairs of the maximum interval correlation modulus is
$O(M^2YN^{-\rho})$. Indeed each exceptional cost above
including square-grid errors is bounded by these scales
after averaging over pairs, and $Q\gg N^\epsilon$.
Lemma~\ref{a:l2-bilinear} and Proposition~\ref{a:weight-transfer}
apply in either orientation with $U_{\rm ar}=X^b$ and
$E=X^{-b\zeta_2\rho/8}$. The pair bound gives $E^2$
since $N\ge X^{b\zeta_2/2}$, Type I goes to $U_{\rm ar}^2$,
and $X^{-1/4}\le E\le1$. Hence the dyadic bound is
$O(X\log^6(2X)\exp(-cD_*^2\log X))$ for fixed $c>0$.
One may take $c\le1$ since $D_*\le1/2$. This permits
uniform geometric summation to the full interval, with a
bounded initial piece. Expand the progression by finite
Fourier inversion, with absolute coefficient sum one,
using the arbitrary twist with degree bound enlarged to at
least one. In the single-position case take the stronger
of the two estimates. This proves Theorem~\ref{cllt:jointlarge}.
\hfill$\square$

\subsection{Central frequencies and a sparse sum estimate}\label{cllt:jointcentral}
In this section $L$ is a large real parameter. In the application
$L=s\log X$, where $X$ is the upper bound for the full sample.
Fix $0<\eta<1/4$, and put $\delta_0=\eta/3$, $w=L^{\delta_0}$ and
$D_1=\lfloor\exp((\log L)^3)\rfloor$.
The Zeckendorf digit $\delta_{h-1}$ of weight $F_{h-1}$ has
height $H=h\log\clp$, and the ordinary digit of weight $q^{j-1}$ has
height $H=j\log q$. We keep heights in $[w,L-w]$.
The frequencies of one retained digit after smoothing are
\begin{equation}\label{cllt:jointmodes}
  \lambda=\clp^{-h}(a+b/\clp)
       \quad\text{or}\quad \lambda=q^{-j}c ,
 \qquad
 0<\max(|a|,|b|)\le D_1,\quad 1\le |c|\le D_1 .
\end{equation}
Only the corresponding indices in each case are required.
At each height attach arbitrary nonnegative weights to its
modes, of total mass at most $(\log L)^{10}$. Throughout
this section $t$ is the number of modes, with
$1\le t\le C_0\log L$ for \emph{any fixed} $C_0>0$.
Repeated heights and modes are allowed. The weight of a list
is the product of the individual weights.

\begin{lemma}[Near cancellation]\label{cllt:sparse}
For ordered lists of $t$ modes let $S$ be their sum.
The total weight of all lists with
\[
                  0<|S|<\exp(-L+w/2)
\]
is at most
\[
      L^{t/2}\exp\left(-c\frac{(\log L)^2}{\log\log L}\right)
\]
for some $c>0$ depending on $\eta$ and $q$, for all $L$ larger than a
bound depending on $\eta$, $q$ and $C_0$.
\end{lemma}

\begin{proof}
Reorder each list by nondecreasing heights $H_1,\ldots,H_t$,
paying a factor at most $t!$. Put $D=D_1$. By the quadratic
norm bound, for large $X$ every mode satisfies
\begin{equation}\label{cllt:jointheight}
        D^{-2}e^{-H_i}\le|\lambda_i|\le D^2e^{-H_i}.
\end{equation}

\paragraph{A bound for a nonzero partial sum.}
Let $\kappa\ge1$ be the fixed exponent in the lower bound for linear
forms in logarithms recalled below. For a contiguous segment of width
$B'=H_{\max}-H_{\min}$, its sum $V$, if nonzero, satisfies
\begin{equation}\label{cllt:jointbaker}
 |V|\ge e^{-H_{\min}}
          \exp\big(-C(B'+\log D)(\log L)^\kappa\big).
\end{equation}
Indeed write
\[
 V=\clp^{-h_0}A'+q^{-j_0}B'',\qquad
       A'\in\clZ[\clp],\quad B''\in\clZ ,
\]
using the largest index of each type present, omitting a
missing type. Since $\clp^{-1}=\clp-1$, each summand in $A'$
has coefficients on $1,\clp$ bounded by $O(De^{B'})$,
by the Fibonacci formula for powers of $\clp$.
The same bound holds for the integer terms of $B''$.
Hence the two embeddings of $A'$ and the absolute value
of $B''$ are bounded by $M=C_q tD e^{B'}$.
If nonzero their absolute values are at least $M^{-1}$
by the norm. This proves the bound for a single nonzero
term or equal signs. With both terms nonzero and of opposite
signs put
\[
 \Lambda=-h_0\log\clp+j_0\log q+\log|A'/B''| ,
\]
which is nonzero since $V\ne0$. The numbers $\clp$, $q$ and $|A'/B''|$
are positive elements of $\mathbb Q(\clp)$, the first two fixed, and the
coefficients are $O_q(L)$. The logarithmic height of $|A'/B''|$ is
$O(\log M)$: its conjugates are between $M^{-2}$ and $M^2$ in modulus,
and a defining quadratic integral polynomial has leading coefficient
$(B'')^2$, by taking the norm of $B''x\mp A'$; if it is rational, use
the reduced fraction. We need only a lower bound
\[
 |\Lambda|\ge\exp\big(-C_q(\log M)(\log L)^\kappa\big)
\]
with a fixed $\kappa\ge1$. Matveev's theorem
\cite[Corollary 2.3, p.~1219]{Matveev}, applied in the real field
$\mathbb Q(\clp)$ with the third height parameter largest, gives it with
$\kappa=1$. It requires only $\Lambda\ne0$, so dependence among the three
logarithms is allowed. A bound of this shape with a larger fixed
$\kappa$, in the line of Cijsouw and Waldschmidt
\cite{CijsouwWaldschmidt}, is proved in the formalization
(Appendix~\ref{app:formalization}). Since $|e^\Lambda-1|\ge
\min(|\Lambda|,1)/2$, the same lower bound holds for the product
$\clp^{-h_0}q^{j_0}|A'/B''|$ minus one. Multiplying by $q^{-j_0}|B''|$
proves \eqref{cllt:jointbaker}, because $\log M\ll B'+\log D$ for
$t\le C_0\log L$.

\paragraph{A compulsory cluster.}
In a list under consideration take the longest prefix of
sum zero, possibly empty, and let $i$ be the first index of
the remaining suffix. All of its initial partial sums
are nonzero. Put
\[
              t_0=\left\lfloor
               \frac{\delta_0\log L}{100(\kappa+1)\log\log L}
                          \right\rfloor .
\]
We show that the suffix has at least $t_0$ terms and that
its first $t_0$ heights lie in
$[H_i,H_i+L^{\delta_0/4}]$.
Write $B_n=H_{i+n-1}-H_i$, so $B_1=0$.
By \eqref{cllt:jointbaker} the sum through these $n$ terms
has modulus at least
$e^{-H_i-C(B_n+\log D)(\log L)^\kappa}$. As long as
$C(B_n+\log D)(\log L)^\kappa\le w/4$, this exceeds
$2\exp(-L+w/2)$ since $H_i\le L-w$.
There is a next term, and the remaining sum has absolute
value at least half of that lower bound. By
\eqref{cllt:jointheight} it is at most $tD^2e^{-H_i-B_{n+1}}$.
Consequently
\[
           B_{n+1}+\log D\le C'(\log L)^\kappa(B_n+\log D).
\]
Inductively $B_n+\log D\le(C'(\log L)^\kappa)^{n-1}\log D$ up
to $n=t_0$. Indeed $(C'(\log L)^\kappa)^{t_0}\le L^{\delta_0/100}$ for
large $L$ by the choice of $t_0$, so even the latter bound at $t_0$ times
$2C(\log L)^\kappa$ is $\le L^{\delta_0/4}<w/4$. This proves the claim.

\paragraph{Cost of the remaining heights.}
For a sorted sequence of $a$ further terms, with any fixed
initial real residual $R$, suppose the final residual has
modulus $\le\exp(-L+w/2)$. We claim a uniform upper bound
\begin{equation}\label{cllt:jointcount}
                (C(\log L)^{15})^a L^{\lfloor a/2\rfloor}
\end{equation}
on its total weight, also if the final residual must equal zero.
Start with the next height $H$. If
$D^{-3}e^{-H}\le|R|\le D^3e^{-H}$, there are at most
$O_q(\log D)$ possible heights since the interval has length
$6\log D$ and we use two fixed arithmetic grids. Each costs
at most $(\log L)^{10}$ in modes. Proceed with the updated
residual. If $|R|>D^3e^{-H}$, no completion is possible by
\eqref{cllt:jointheight}, $tD^2<D^3/2$ and $H\le L-w$.
Otherwise $|R|<D^{-3}e^{-H}$. The next term leaves
modulus at least $\tfrac12D^{-2}e^{-H}$, larger than twice
the terminal tolerance. Hence at least one more term is
required, with height at most $H+\log(4tD^4)$ by the same
tail bound. In this case use $O_q(L)$ choices for the
first height and $O_q(\log D)$ for its mandatory successor,
and continue with the next residual. The recursion costs
at most $C(\log L)^{13}$ for a single step or
$CL(\log L)^{23}$ for two. Induction starting at $a=0$
gives \eqref{cllt:jointcount} after increasing $C$.

For each choice of $i$ use \eqref{cllt:jointcount} on the
prefix of length $i-1$ and on the tail after the compulsory
cluster, in the latter case with its incoming residual.
For the $t_0$ cluster positions the total number of height
choices is at most $C^{t_0}L^{1+(\delta_0/4)(t_0-1)}$.
Each costs at most $(\log L)^{10}$ in modes.
Including the sorting factor the resulting bound is
\[
 t\,t!\,(C(\log L)^{15})^t\,
       L^{(t-t_0)/2+1+(\delta_0/4)(t_0-1)} .
\]
If $t<t_0$ the set is empty. Otherwise the exponent of $L$
is at most $t/2-t_0/3$ for sufficiently large $L$. The logarithm
of the prefactor is $O_{C_0}((\log L)\log\log L)$, and
$t_0\log L\gg_\kappa(\log L)^2/\log\log L$. This proves the lemma.
\end{proof}

\subsection{Comparison of mixed moments}
For any prescribed $b\bmod d_q$ denote the event
$P(n)\equiv b\bmod d_q$ by $E_b$. Write $\clE_X$ for the
sample average with denominator $B(X)$. Assign zero digits
at the boundedly many negative inputs. The central moment and
characteristic-function comparison uses this completed sample throughout;
negative inputs are omitted only at the final lattice inversion, at cost
$O(1/B(X))$. The comparison
model has Zeckendorf digits from one common Haar circle variable
as in \eqref{cllt:fibonacci-chain}, and independent ordinary digits, each uniform on $[q]$,
also independent of that circle. Write $\clE_0$ for its expectation.

\begin{lemma}[Arithmetic modes]\label{cllt:jointminor}
If $e^{-L+w/2}\le|\alpha|\le e^{-w/2}$ then
\[
       |\clE_X\clind_{E_b}\cle(\alpha P(n))|\ll\exp(-c w).
\]
This also holds with the indicator omitted.
\end{lemma}
\begin{proof}
The indicator is periodic of fixed period $B_0d_q$ and
has a finite expansion in phases $\cle(\gamma n)$ at rational
$\gamma$ of denominator dividing this period. On a dyadic
interval of left endpoint $Y\ge X\exp(-w/(16s))$ use
$R=\exp(w/16)$. The leading coefficient of
$\alpha P(n)+\gamma n$ equals $A\alpha$ for $s\ge2$
and $A\alpha+\gamma$ for $s=1$. It differs from the
fixed rational $0$ or $\gamma$ by $|A\alpha|$, which is
$>R Y^{-s}$ and $<1/(2 B_0d_q R)$ for large $X$.
All other rationals of denominator at most $R$ are at
distance at least $1/(2B_0d_q R)$ from the coefficient.
Thus the hypotheses of Lemma~\ref{a:classical-prime-minor-leading} hold for $s\ge2$.
For degree one, apply Lemma~\ref{a:linear-minor} with scale $Y$,
parameter $R$ and slope $A\alpha+\gamma$. The exclusion just proved
includes every denominator at most $R$, and the constant term of the
phase has modulus one. Its error is
$O(Y\log^8(2Y)R^{-1/32})$ for both required weights.
The omitted initial range has length $O(Xe^{-w/(16s)})$.
Divide by $B(X)\gg X/\log X$ and absorb fixed powers of
$\log X$ by reducing $c>0$.
\end{proof}

\paragraph{Smoothed digits and absolute Fourier sums.}
For a retained Zeckendorf digit let $f_h$ be the indicator of
the cell \eqref{cllt:fibonacci-polygon} for digit one on $\clT^2$ at endpoint $h$
using $a=h-1$. For an ordinary digit take $g(x)=\lfloor q\{x\}\rfloor$
on $\clT$. Their integrals are
\[
       m_h=F_{h-2}\clp^{1-h}=\clmz+O(\clp^{-2h}),
       \qquad \int g=\clmq .
\]
Indeed the lift in \eqref{cllt:fibonacci-polygon} is a parallelogram of side vectors
$F_{h-2}(\clp^{-h},\clp^{-h-1})$ and
$\clp^{1-h}(F_h,-F_{h+1})$, with determinant of modulus
$F_{h-2}\clp^{1-h}$ by the two-direction identity in the proof of Lemma~\ref{cllt:fibonacci-cells}.
Its projection has multiplicity one almost everywhere by
the tiling there. Binet's formula gives the estimate.

Subtract these means from the respective functions and
convolve with the product Fej\'er kernel of order $D_1$,
one coordinate in the ordinary case. The smoothed functions
are bounded by $q$ and have zero constant term.
The ordinary Fourier coefficients have absolute sum
$O_q(1+\log D_1)$ by integrating the step function on
each interval. For the other cell, denote the side vectors
by $u,v$. The coefficient at $\ell\in\clZ^2$ is bounded by
\[
              \frac{C}{(1+|\ell\cdot u|)(1+|\ell\cdot v|)}
\]
by integrating on the lifted parallelogram in its two
parameters. Convolution multiplies coefficients by factors
of modulus at most one. The vectors have bounded length
and determinant bounded away from zero for all retained $h$.
Thus the image of the integer lattice under
$\ell\mapsto(\ell\cdot u,\ell\cdot v)$ has $O(1)$ points per
unit square, since the inverse map has bounded norm.
Summing over $\|\ell\|_\infty\le D_1$ gives absolute sum
$O((1+\log D_1)^2)$. Both bounds fit the mass assumption
of Lemma~\ref{cllt:sparse} for large $X$.

Evaluate the arithmetic digits at $p_h(P(n))$ or
$P(n)/q^j\bmod1$. The model uses $L_h(x)$ of
Lemma~\ref{cllt:fibonacci-cells} for Haar $x$, and $V/q^j\bmod1$
for an independent uniform integer $V\in[q^{j_{\max}}]$,
where $j_{\max}$ is the highest retained ordinary index.
This gives exactly the independent ordinary digits with these indices.

For one arithmetic height, every nonzero mode through $D_1$ lies
in the range of Lemma~\ref{cllt:jointminor} by
\eqref{cllt:jointheight}; its marginal error is $e=\exp(-cw)$.
The model modes are zero: $q^j>D_1$ on the ordinary side,
and coprimality with $F_h>D_1$ on the circle side.
Put $\Delta=D_1^{-1/8}$. Normalize the centered readouts by $q$ and apply Lemma~\ref{a:readout-smoothing}
with dimension $1$ or $2$, $B=O_q(1)$ and $K=D_1$.
It gives mean absolute replacement error
$O_q(D_1^{-1/8})=O_q(\Delta)$, including boundary points and
also after a sample indicator by positivity.
Negative inputs cost $O_q(1/B(X))$ and are absorbed.
The sharper coefficient masses established above are retained
for the sparse-sum estimate.

\paragraph{Combined modes.}
For a product of smoothed digits let $S_{\rm z}$ and $S_{\rm q}$
temporarily denote the sums of the respective modes, and
$S=S_{\rm z}+S_{\rm q}$. The arithmetic phase is
$\cle(S P(n))$. In the model the mean factors. On the circle
it is the integral of $\cle(u x)$ where
\[
     u=\sum_{\text{Zeckendorf modes}}
                     (-1)^{h+1}(a F_h-b F_{h+1})\in\clZ,
             \qquad S_{\rm z}\equiv u\clp\bmod1 .
\]
On the ordinary side it is the mean of $\cle(S_{\rm q} V)$,
zero unless $S_{\rm q}\in\clZ$.
For $t\le C_0\log L$, the two sums have modulus at most
$tD_1^2e^{-w}<1/4$ by \eqref{cllt:jointheight}.
Therefore the model mean is one exactly when
$S_{\rm z}=S_{\rm q}=0$ and zero otherwise. In fact
$S_{\rm z}\in\clZ[\clp]$ and $S_{\rm q}\in\mathbb Q$.
Their sum can vanish only when both vanish since
$\clZ[\clp]\cap\mathbb Q=\clZ$. Hence the model mean equals
$\clind_{S=0}$. This includes all relations among nearby
digits of the same system.

\begin{lemma}[Growing mixed moments]\label{cllt:jointmom}
Let $a_1,a_2\in[-1,1]$ and put
\[
 Z=a_1\sum_{w\le h\log\clp\le L-w}(\delta_{h-1}-\clmz)
       +a_2\sum_{w\le j\log q\le L-w}(d_{j-1}-\clmq),
\]
with $d_{j-1}$ the ordinary digit, in either model.
For any fixed $C_0>0$ and $1\le t\le C_0\log L$,
\[
 \left|\clE_X\clind_{E_b}(Z/\sqrt L)^t
        -R_b(X)\clE_0(Z/\sqrt L)^t\right|
    \ll\exp\left(-c\frac{(\log L)^2}{\log\log L}\right).
\]
\end{lemma}
\begin{proof}
Replacing $\clmz$ by $m_h$ and using smoothed digits costs
at most $(C_q\sqrt L)^t t(\Delta+O(e^{-2w}))$
in the normalized moment, by expansion into at most
$(C_qL)^t$ tuples and telescoping in each.
For the smoothed products the zero modes agree exactly
when the model is multiplied by $R_b(X)$. The modes with
$|S|\ge e^{-L+w/2}$ satisfy $|S|\le e^{-w/2}$, hence
their total normalized contribution is
$O((C_q\sqrt L(\log L)^{10})^t e^{-c'w})$
by Lemma~\ref{cllt:jointminor} and the absolute sums.
For all other nonzero modes bound the arithmetic mean by
one and use Lemma~\ref{cllt:sparse}, with the absolute
Fourier weights multiplied by $|a_1|$ or $|a_2|$.
This last bound dominates the preceding errors for
large $L$ and proves the lemma.
\end{proof}

\subsection{Mixed local inversion}\label{cllt:mixed-inversion}
Let $\theta,\alpha$ be real and let
$T_0=C_*\sqrt{\log L/L}$ with $C_*>0$ fixed for now.
We first show, uniformly for $|\theta|,|\alpha|\le T_0$,
\begin{align}
 &\clE_X\clind_{E_b}\cle(\theta z(P(n))+\alpha s_q(P(n)))\nonumber\\
 &\quad=R_b(X)\cle(\theta\clmz\clLz+\alpha\clmq\clLq)
       \exp\big(-2\pi^2(\clvz\clLz\theta^2+\clvq\clLq\alpha^2)\big)
                 +O_{C_*}(T_0 w+L^{-5}).\label{cllt:jointgauss}
\end{align}
Put $u_*=\max(|\theta|,|\alpha|)$.
For $n\ge X e^{-w/(2s)}$ the two top indices have logarithmic
heights between $L-w/2-O_{P,q}(1)$ and $L+O_{P,q}(1)$
by $P(n)\asymp_P n^s$, the Fibonacci bounds and the
ordinary positional expansion. Therefore replacing both
sums by the retained digits costs $O_{P,q}(u_*w)$ in
the characteristic function. Smaller $n$ and any omitted
negative inputs have mass $O(L e^{-w/(2s)})$. Missing
the deterministic means at the removed positions likewise
costs $O(u_* w)$ since the two retained counts are
$\clLz+O(w)$ and $\clLq+O(w)$.

For $u_*>0$ take
$a_1=\theta/u_*$ and $a_2=\alpha/u_*$ in
Lemma~\ref{cllt:jointmom}. In the model
\[
           \clE_0|Z|^{2r}\le 8(C L)^r r!
                              \qquad(r\ge1)
\]
for fixed $C$. Indeed the Haar digits form the chain \eqref{cllt:fibonacci-chain}, which is the block model with $m=1$, $F(0)=0,F(1)=1$ and arbitrary
initial distribution at the start of the retained interval.
Use \eqref{cllt:blockmom} for this centered sum and the same bounded
martingale estimate for the independent ordinary digits.
Combine by $|x+y|^{2r}\le 2^{2r-1}(|x|^{2r}+|y|^{2r})$,
absorbing the length constants in $C$.
Apply the directional version of
Lemma~\ref{a:central-comparison} with the arithmetic and model
variables $Z$, selector $\chi=\clind_{E_b}$, and $a=R_b(X)$.
The zeroth comparison is exact. Lemma~\ref{cllt:jointmom} supplies
its second error regime, after multiplying its normalized $j$th
moment error by $L^{j/2}$. Summing that lemma over the fixed
$d_q$ residue classes supplies the required \emph{unweighted}
even comparison: these classes partition the sample and
$\sum_bR_b(X)=1$. The preceding model bound fits
$4(C'L)^r r!$ after increasing $C'$. Choose the fixed
$C_1$ required for $M=6$, then use the moment lemma with
$C_0=3C_1$. All hypotheses are uniform in $|a_1|,|a_2|\le1$.
We obtain an error $O(u_*L^{-6})$ for the central characteristic
function. At $u_*=0$ equality is exact.

The stationary Markov mean and variance of Section~\ref{cllt:block-markov}
here are $\clmz,\clvz$. The transition matrix is
$\left(\begin{smallmatrix}\clp^{-1}&\clp^{-2}\\1&0\end{smallmatrix}\right)$,
with probability $\clmz$ on state one. In its Poisson
equation the difference $h(1)-h(0)$ equals $1-\clmz$ by
the second row. Thus its variance expression is
$(1-\clmz)^3\clp^{-3}=\clvz$. The ordinary uniform mean and variance
are $\clmq,\clvq$ by summation. Use \eqref{cllt:blockcf} for the first
centered model sum, and for the second the product of
independent characteristic functions
$1-2\pi^2\clvq\alpha^2+O_q(|\alpha|^3)$.
Their product equals the centered Gaussian factor in
\eqref{cllt:jointgauss} up to
$O(u_*+Lu_*^3+w u_*^2)=O(u_* w)$.
This uses $LT_0^3=o(1)$ and restores the lengths $\clLz,\clLq$.
The means and omitted ranges give \eqref{cllt:jointgauss}, in fact
with central error $O(u_*w+L^{-5})$.

Use Lemma~\ref{a:lattice-inversion} with the following
fully specified data:
\[
 \begin{gathered}
 d=2,\quad \text{moduli }(1,d_q),\quad
 m=(\clmz\clLz,\clmq\clLq),\\
 \Sigma=\operatorname{diag}(\clvz\clLz,\clvq\clLq),\qquad
 w=L^{\eta/3},\quad 0<\eta<1/4,\quad
 \delta=L^{-5},\quad M=6.
 \end{gathered}
\]
The eigenvalues of $\Sigma$ are fixed positive multiples of $L$.
Apply the lemma to the subprobability sample obtained by omitting
negative inputs; their total mass is $O(1/B(X))$ and can be restored
at every point within the asserted error. On that sample
$s_q(P(n))\equiv P(n)\pmod{d_q}$, so its selected mass is
$R_b(X)+O(1/B(X))$. The strengthened central estimate just proved
checks the local hypothesis with this mass. On the fixed
progressions making up $E_b$, Theorem~\ref{cllt:jointlarge} gives
\[
 O_{P,q}\big(L^7\exp(-c'L\max(\|\theta\|^2,
                                      \|d_q\alpha\|^2))\big).
\]
This is the off-center hypothesis on the fundamental rectangle;
all class probabilities remain in the original sample normalization.
Choose $C_*$ as the inversion lemma requires. Its error is
$O(wT_0^3+L^{-5}T_0^2+L^{-6})
=O_\eta(L^{-3/2+\eta})$, because
$L^{\eta/3}(\log L)^{3/2}=O_\eta(L^\eta)$.
The determinant and quadratic form of the displayed diagonal
matrix give the two Gaussian factors in Theorem~\ref{cllt:jointLLT},
with multiplier $d_qR_b(X)$, uniformly in both target integers.
\hfill$\square$

\subsection{The complete golden-ratio digit sum}\label{cllt:bergman-statement}
Write $\clp=(1+\sqrt5)/2$ and $\psi=-1/\clp$. By
Lemma~\ref{cllt:fibonacci-colors} every $n\in\clZ_{\ge0}$ has a unique
finite expansion
\[
 n=d_0+\sum_{i\ge1}(p_i\clp^i+r_i\clp^{-i})
\]
with binary digits and no two adjacent ones. This is the complete
golden-ratio expansion, introduced by Bergman \cite{Bergman1957}. Let
$\clbS(n)$ be its number of ones, with $\clbS(0)=0$; it is the score $S$
of Lemma~\ref{c:quadratic-reflection} for $\beta=\clp$. This is the
example in \cite[Chapter 9, Problem 6]{DMS}. It differs from the
Zeckendorf sum already at $2=\clp+\clp^{-2}=F_3$.

\begin{theorem}\label{cllt:bg}
Fix an integer-valued polynomial $P$ of positive degree $s$
and positive leading coefficient, and put $\clbS(v)=0$ at the finitely
many negative arguments. With $L_0=s\log_\clp X$, let $B_X$ be the sample
size $\lfloor X\rfloor$ or $\pi(X)$, and sum over positive integers
or primes $n\le X$, respectively. There are constants $\mu_*>0$,
$v_*>0$ independent of $P$, defined in Section~\ref{cllt:bgmodel},
with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Uniformly in $\theta\in\clR$,
\[
 \left|\sum_n \cle(\theta\clbS(P(n)))\right|
 \ll_P X\log^6(2X)\exp(-c_P \clnorm{\theta}^2\log X)
\]
for some $c_P>0$. Uniformly for
$|\theta|\le L_0^{-1/2+\eta}$ with $0<2\eta<\nu<1/6$,
the normalized sum is
\[
 \cle(\theta\mu_* L_0)\left(
 \exp(-2\pi^2 v_* L_0\theta^2)
       (1+O(\theta^2+L_0|\theta|^3))+O(|\theta|L_0^\nu)\right).
\]
\item For every fixed $m\ge2$ the count in every residue class
modulo $m$ is $B_X/m+O_{P,m}(X^{1-c_{P,m}})$ with $c_{P,m}>0$.
\item Uniformly in integer $j$, the proportion with $\clbS(P(n))=j$
equals
\[
 \frac{\exp(-(j-\mu_* L_0)^2/(2v_*L_0))}{\sqrt{2\pi v_*L_0}}
               +O_P\left(\frac{(\log L_0)^8}{L_0}\right).
\]
\item Every sufficiently large integer occurs as $\clbS(P(p))$
at a prime $p$.
\end{enumerate}
For integer-valued polynomial times nonnegative on the positive
integers, the sequence $\clbS\bmod m$ satisfies both conclusions of
Theorem~\ref{c:finite-state-orbit}: using Dirichlet GRH, the power
bounds for M\"obius and Liouville on fixed cylinders, uniformly over
intervals, progressions and real polynomial twists of fixed degree; and
the untwisted qualitative orthogonality of continuous observables to
every bounded multiplicative function with mean zero on every fixed
progression. Both hold uniformly
over all points of the one-sided and the two-sided orbit closures, and
for every finite-state reading of the two finite halves of the
expansion with high zero padding suppressed.
\end{theorem}

Dekking \cite{DekkingPhi} proves that the parity sequence of $\clbS$ is
morphic. Shallit \cite[Sections 2--3]{ShallitPhi} constructs an
automaton for the relation between the two halves of the expansion and
obtains a finite automaton for the parity. The first bound in (i) and
assertion (ii) are the case $\beta=\clp$ of
Theorem~\ref{c:quadratic-character}; see
Section~\ref{cllt:bgtransfer}. For the local law and for the
finite-state readings we use a transducer from the Zeckendorf digits of
$n$ to the complete expansion, constructed in
Section~\ref{cllt:bgtrans}; its words are read from high to low index.

\subsection{A transducer with two carries}\label{cllt:bgtrans}

Use $F_{-1}=1$, $F_0=0$, $F_1=1$, $F_{i+2}=F_{i+1}+F_i$,
$\clRng=\clZ[\clp]$, and primes on elements of $\clRng$ for conjugation.
We use the uniqueness in Lemma~\ref{cllt:fibonacci-colors} and the strict
tail bound in its proof.

Take the input $n=\sum_{i\ge2} z_i F_i$ with no adjacent ones.
Set $z_1=0$. Read triples $(z_i,p_i,r_i)$ at indices
$H,H-1,\ldots,1$, $H$ even, and finish with the central digit
$d_0$. An extra bounded number of high zeros on the input suffices.
In fact for a highest input one at $j$ we have $n<F_{j+1}\le\clp^j$.
The largest nonnegative exponent is at most $j$. If $R\ge1$
is the largest occupied negative index in absolute value, then
\[
 n=d_0+\sum_{i\ge1}p_i\psi^i+
                   \sum_{i\ge1}r_i(-\clp)^i .
\]
The final sum in absolute value is at least
$\clp^R-\sum_{t\ge0}\clp^{R-3-2t}
=(1-\clp^{-2})\clp^R$, since the opposite parity term at $R-1$
is absent. Thus $R\le j+6$ using $1+\sum|\psi|^i=1+\clp$.
Zero is handled by the empty expansion.

The states are $(t,i_0,j_0,k_0,a,b,c,d)$ with $t$ the parity of
the next position, the previous triple and
$X=a+b\clp$, $Y=c+d\clp$. All start at zero. Disallow consecutive
ones on each track. With $e=(-1)^t r$ at the current triple
$(z,p,r)$ replace
\[
 (X,Y)\mapsto(\clp X+\clsq\,p-z,\ \clp Y+\clsq\,e-z)
\]
and update the previous triple and parity. At the end require
$t=i_0=0$ and a digit $d_0$ compatible with $j_0,k_0$ for which
\begin{equation}\label{cllt:terminal}
                       \clp X-(\clp Y)'+\clsq\,d_0=0 .
\end{equation}
Indeed the left side is $\clsq$ times the difference of the two
represented numbers by Binet's formula. The digit is unique if
it exists. The edge cost is $p+r$ and the terminal cost is $d_0$.

Here are finite bounds on all accepting paths. Conjugates throughout
have absolute value at most $(1+\clsq)\clp^2<9$. At the end
$\clp X=-\clsq(d_0+\sum r_i\clp^{-i})-\sum z_i\psi^i$,
and the conjugate expression for the represented integer
gives $\clp Y=-\clsq(d_0+\sum p_i\psi^i)-\sum z_i\psi^i$.
Both terminal absolute values of $X,Y$ are below five.
Solving the updates backward shows both have absolute value
below $5+(1+\clsq)\clp<11$ at all preceding cuts.
Consequently for each pair $(a,b)$ and $(c,d)$ retain only
\[
 |a|\le22,\quad |b|\le10,\qquad
 |20a+32b|\le240,\qquad |20a-12b|\le200 .
\]
These follow from $|b|\le20/\clsq$ and
$|\clp-1.6|,|\psi+0.6|<0.02$. Use the same bounds for $(c,d)$.
Trim to states reachable from zero and admitting a path to
a terminal state. Any two fixed states have at most one path
with a given input word. Otherwise reach the first state from
zero and extend the last to acceptance. This would give two
distinct finite legal representations of the same integer.
In particular a fixed entry of a word matrix, weighted by
$\cle(\theta)$ to the path cost, has modulus at most one.

Any finite-state test on the pair of padded halves may now be
included in the graph, by storing its states or transition maps,
including the effects of deleting initial zeros separately.
This handles for instance a reading of the positive half followed
by the central digit and the negative half in reverse order,
by storing a transition map on the latter half. Project to the
input by taking subsets of possible states and append $z_1=0$
at the end. At the start use six or seven extra high zeros to
achieve even length, running both possible machines in parallel
and selecting by the eventual input length. A valid unpadded
input then has exactly one output. With a counter modulo $m$
this proves the automaticity used in Theorem~\ref{cllt:bg}.
Theorem~\ref{c:finite-state-orbit} applies to the resulting finite Zeckendorf machine and the stated $P$, with no primitivity assumption.
To include the two-sided language system, fix a cylinder with coordinate
support $[-a,b]$ and a finite sample with $0\le P(n)\le M$.
The finite block of a two-sided point on $[-a,M+b]$ occurs in the
original one-sided sequence. Its occurrence realizes the entire sample
exactly as a forward cylinder of width $a+b+1$ on a one-sided shift.
The uniform bound for that forward cylinder therefore gives the same
bound for this sample at the two-sided point. The shift may depend on
the point and the sample because the bound is uniform over all shifts.
Uniform approximation by cylinders then gives the stated qualitative
conclusion for continuous observables on either compact system.

\subsection{A synchronizing word modulo five}\label{cllt:bgmark}

Define the ring map $\clev:\clRng\to\mathbb F_5$ by $\clp\mapsto3$.
It sends $\clsq$ to zero. The sheet at a cut is $\clev X$ in the
state there. Reading $z$ sends $s$ to $3s-z$ independently of
the other tracks. A \emph{marked cut} before an even index $k$
requires $z_{k+4}\cdots z_k=01000$. The digit $z_k$ has not yet
been read.

\begin{lemma}\label{cllt:bgsync}
The state at a marked cut on any path is uniquely determined by
its sheet. Between two such cuts every legal input segment
compatible with the two marks has a unique path between marked
states, given the initial sheet. The final sheet is the result of
the above recurrence.
\end{lemma}
\begin{proof}
We include the small enumeration and a reproducible definition of
all its entries. Start the set $R$ with the zero state and repeatedly
adjoin all successors passing the bounds in Section~\ref{cllt:bgtrans}
until unchanged. Start $D$ with the elements of $R$ passing
\eqref{cllt:terminal}, and repeatedly adjoin all their predecessors
in $R$ until unchanged. This gives $|R|=4053$, $|D|=46$ with $69$
edges inside $D$. Number $D$ lexicographically from zero. Starting
with all even states, take forward images under the corresponding
input digits, then restrict to those allowing a zero edge:
\[
\begin{array}{cc}
\text{input already read}&\text{indices}\\\hline
\emptyset&0,\ldots,19\\
0&20,\ldots,34\\
01&12,\ldots,19\\
010&22,24,25,26,28,30,31,33,34\\
0100&0,1,3,5,6,9\\
0100\ \text{and zero possible}&1,9,0,3,5\quad
                      (\text{in order of sheets }0,\ldots,4).
\end{array}
\]
In coordinates the successor of $(a,b,c,d)$ is
$(b-p-z,a+b+2p,d-e-z,c+d+2e)$, and the terminal equalities are
$b-c-2d-d_0=a+b+c+d+2d_0=0$, so the table uses only integer operations.
The script \texttt{golden\_ratio\_transducer.py} performs these closures
and checks every displayed entry. Its output, with all 46 state tuples,
69 labeled edges, terminal digits and marked-word tables, is in
\texttt{golden\_ratio\_transducer.json}.

For existence, embed the segment and its two marks in a whole
legal input by choosing zeros below and enough high zeros above,
moving both cuts by an even number of places if necessary.
An optional isolated one at one of four consecutive positions
strictly above and separated from the marks permits any given
initial sheet since $3$ generates $\mathbb F_5^\times$.
Take at least seven more high zeros and an even top index.
There is an accepting path by Section~\ref{cllt:bgtrans}.
The two states are determined by the table, and uniqueness
follows by the fixed-endpoint property.
\end{proof}

\subsection{Large frequencies and residue classes}\label{cllt:bgtransfer}
The golden ratio is the quadratic unit of Section~\ref{c:quadratic-units}
with $a=1$ and $\sigma=-1$, so $D=1$ and $D_S=1$, and $\clbS$ is the
score $S$ there. Theorem~\ref{c:quadratic-character} with $F=S$ therefore
gives, for every fixed finite set $J$ of distinct nonnegative positions,
a singleton when $s=1$, every $b'\ge0$, every interval $I\subset[1,X]$
and $h\in\{1,\mu,\lambda_{\rm L},\Lambda,\mathbf1_{\rm prime}\}$,
\begin{equation}\label{cllt:bgdyad}
 \left|\sum_{n\in I}h(n)\cle\left(\sum_{j\in J}
              \theta_j\clbS(P(n+j)+b')\right)\right|
 \ll X\log^6(2X)\exp(-c\log X\max_j\clnorm{\theta_j}^2).
\end{equation}
The boundedly many negative arguments change these sums by $O(1)$. For
$J=\{0\}$ and $b'=0$ this is the first bound in
Theorem~\ref{cllt:bg}(i). Finite Fourier inversion modulo $m$, with
$\clnorm{l/m}\ge1/m$ for $l\not\equiv0$, gives (ii). For $s\ge2$ it also
gives joint uniform distribution of the values $\clbS(P(n+j))$, $j\in J$,
modulo any fixed integer.

\subsection{A stationary model with a residue coordinate}\label{cllt:bgmodel}
We write $L=L_0$ for the remainder of the proof, with $X$
again the upper endpoint. A position now means an input index
$i$ with cost $p_i+r_i$. Group indices in pairs $(i,i-1)$,
$i$ even, in descending order.

\paragraph{A primitive finite graph.}
On the even states $S=\{0,\ldots,19\}\setminus\{2\}$ of
Section~\ref{cllt:bgmark} form the matrix $T(t)$ with one term
$t^{p+r+\tilde p+\tilde r}$ for each path of length two with
the given endpoints. Tildes denote the second edge. Direct
integer polynomial calculation gives $46$ such edges counting
multiplicities, $T(1)^5$ strictly positive, and
\[
\begin{split}
 \det(xI-T(t))&=x^8(x^2-t^2)^4\,f(x,t),\\
 f(x,t)&=x^3-(1+t)^2x^2+2(t^3+t)x-t^4.
\end{split}
\]
In addition to the state recursion, the following gives a
short way to reproduce this identity. For every even $u\in S$
and every two successive triples allowed by the recursion
with intermediate state in $D$ and last state $v\in S$,
increment $T_{uv}$ by the indicated monomial. Starting at
$c_0=1$, compute $j c_j=-\sum_{i=1}^j
c_{j-i}\operatorname{tr}(T^i)$ for $1\le j\le19$,
so the determinant is $\sum c_j x^{19-j}$.
\paragraph{Exact finite certificate.}\label{cllt:bergman-certificate}
The following table specifies every nonzero entry of $T(t)$; all omitted
entries are zero. The middle column gives the seven coordinates after
parity, which is zero. In the last column $v:w$ denotes the entry
$T_{uv}=w$. The table and the integer recurrence above suffice to
reproduce the determinant.
\[
\begin{array}{r|rrrrrrr|l}
u&i_0&j_0&k_0&a&b&c&d& v:T_{uv}\\\hline
0&0&0&0&0&-1&0&-1&3:t^2,\ 13:t^2\\
1&0&0&0&0&0&0&0&0:1,\ 1:1,\ 11:t^2,\ 12:1\\
3&0&0&0&1&-1&1&-1&0:1,\ 4:t^2,\ 10:t^2,\ 11:t^2,\ 19:t^2\\
4&0&0&0&2&-1&2&-1&3:1,\ 14:1\\
5&0&0&1&-1&0&2&-1&3:t,\ 9:t,\ 14:t\\
6&0&0&1&-1&1&2&0&8:t\\
7&0&0&1&0&-1&3&-2&3:t,\ 13:t\\
8&0&0&1&0&0&3&-1&7:t,\ 8:t,\ 11:t,\ 17:t\\
9&0&1&0&-2&1&1&0&5:t,\ 9:t,\ 15:t,\ 18:t\\
10&0&1&0&-1&0&2&-1&9:t\\
11&0&1&0&-1&1&2&0&8:t\\
12&1&0&0&-1&0&-1&0&9:t^2,\ 14:t^2\\
13&1&0&0&0&-1&0&-1&3:t^2,\ 13:t^2\\
14&1&0&0&0&0&0&0&1:1,\ 12:1\\
15&1&0&1&-2&0&1&-1&0:t\\
16&1&0&1&-2&1&1&0&5:t,\ 15:t,\ 18:t\\
17&1&0&1&-1&0&2&-1&9:t,\ 14:t\\
18&1&1&0&-3&2&0&1&6:t,\ 16:t\\
19&1&1&0&-2&1&1&0&5:t,\ 15:t,\ 18:t\\
\end{array}
\]
All entries of $T(1)^5$ are positive and their minimum is one.
The excluded even state 2 has pair transition only to itself, of weight
$t^2$; it cannot occur between two complete marks. The full trimmed graph
has 46 states and 69 edges, whereas the displayed primitive pair graph
has 19 vertices and 46 edges. The script
\texttt{golden\_ratio\_transducer.py} checks the two finite closures, the
marker table, the positive fifth power, the characteristic-polynomial
identity and the derivatives below in exact integer and algebraic
arithmetic.

At $t=1$ the cubic factors as $(x-1)(x^2-3x+1)$.
Let $\lambda=\clp^2$ be the Perron eigenvalue. For the
analytic root $\lambda(z)$ through $\lambda$ of
$f(x,\exp z)=0$, define
\[
 \mu_*=\tfrac12(\log\lambda)'(0)=1-\tfrac{\clsq}5,\qquad
 v_*=\tfrac12(\log\lambda)''(0)=\tfrac12-\tfrac{7\clsq}{50}.
\]
Here the derivatives refer to the analytic root.
These formulas follow by first taking $u=-f_t/f_x$
and then $v=-(f_{tt}+f_t+2uf_{xt}+u^2f_{xx})/f_x$
at $(\clp^2,1)$ and substituting
$u/(2\lambda)$, $(v/\lambda-u^2/\lambda^2)/2$.
In particular both are positive.

For a positive right Perron vector $b$ of $T(1)$ choose
each edge $u\to v$ of the pair graph with probability
$b_v/(\lambda b_u)$ and take the stationary chain.
Perron--Frobenius applies by positivity of the fifth power.
The probability of any specified path of $j$ pairs is
$O(\clp^{-2j})$ by telescoping.
Apply Lemma~\ref{a:markov-moments} directly to the vertex
chain with its pair-edge costs. Parallel edges keep their own costs.
The weighted matrix is similar to $T(\exp z)/\lambda$, so the
mean and variance in that lemma are the computed derivatives
$2\mu_*$ and $2v_*$ per pair. Its two estimates for the centered
sum $Z_m^*$ over $m$ pairs are
\begin{align}
 \clE|Z_m^*|^{2r}&\le 4(Cm)^r r!,\label{cllt:bgmom}\\
 \clE\cle(\theta Z_m^*)&=(1+O(|\theta|))
      \exp(-4\pi^2 v_* m\theta^2+O(m|\theta|^3))
                         +O(|\theta|\xi^m)\label{cllt:bgcf}
\end{align}
for $r\ge1$, sufficiently small $|\theta|$ and some
$\xi<1$. No cycle gcd condition is needed for these two estimates.

\paragraph{Projection of the chain.}
We claim that the digit and sheet process of this stationary
chain has the following law. Use the stationary binary chain
in descending order with
\[
        P_{00}=1/\clp,\quad P_{01}=1/\clp^2,\quad
        P_{10}=1,\quad P_{11}=0
\]
and a uniform initial sheet independent of all digits, updated
by $s\mapsto3s-z$. In particular the sheet is uniform
conditional on any full finite input word, at any cut in it.

To prove the claim consider cylinders specifying the preceding
digit, sheet at a pair boundary and a legal word of $2j$ digits.
The proposed probability of any compatible cylinder is
$\gg\clp^{-2j}$. Indeed the transition probabilities telescope
using the positive right vector $(\clp,1)$ of the golden
adjacency matrix and eigenvalue $\clp$. Compatibility includes
the sheet recurrence. The projected path law is bounded by
a constant times this probability, since each initial and
terminal state permits at most one path with this word.
This domination extends by disjoint union to every finite event.
The proposed chain on (preceding digit, sheet) is stationary
and mixing under shifts by two. For example a long even word
with leading zeros, prescribed last digit and an optional
isolated one in four consecutive interior positions realizes
every terminal sheet from every initial one. Thus some power
of the pair transition matrix has positive entries, and the
primitive finite-chain spectral estimate used in
Lemma~\ref{a:markov-moments} gives exponential mixing.
For any fixed cylinder the average of its indicator over the
first $J$ shifts by pairs has variance $O(1/J)$ in the
proposed law, by summing the resulting geometric covariance
bound after the fixed overlap range. Domination gives the
same mean-square bound about the proposed mean for the
projected law. Its invariance under pair shifts makes its
expectation equal to the probability of the original cylinder.
Let $J\to\infty$ to prove the claim. This argument uses only the
displayed primitive subgraph; accepted paths may leave it near their
ends.

\paragraph{The lifted detection rule.}
Use $p_h$ and \eqref{cllt:fibonacci-polygon} at $\widetilde x_h=p_h(n/5)$.
Multiply by five and represent the result by the unique
point $(x,y)$ of the polygon of the given word in $[a,h)$.
If $\widetilde x_h$ is represented in $[0,1)^2$, put
$(u,v)=5\widetilde x_h-(x,y)$, an integer pair.
Then the sheet before reading index $h-1$ is
\begin{equation}\label{cllt:bgsheet}
                         -(v+3u)\pmod5 .
\end{equation}
For integer $n\ge0$, subtract from the unreduced
$(n\clp^{-h},n\clp^{-h-1})$ the lattice vector
\[
               \sum_{i\ge h}z_i(F_{i-h},F_{i-h-1}).
\]
The first form $F_{h+1}x+F_h y$ becomes the lower prefix
$\sum_{i<h} z_i F_i$ by Fibonacci addition. The second form
$y-x/\clp$ equals $-\sum_{i\ge h}z_i\psi^{i-h}$.
Its value belongs to the required interval in \eqref{cllt:fibonacci-polygon} by
geometric summation, since $z_{h-1}=1$ forces $z_h=0$.
The two vertical extremes cannot be attained by a finite tail.
The integer vector thus agrees with $(u,v)$ modulo five,
also for the half-open convention on the first form.
Since $F_{i-h-1}+\clp F_{i-h}=\clp^{i-h}$, evaluating
the high word gives exactly \eqref{cllt:bgsheet}.
We use $h$ below the even padded top so the previous sheet
has arisen from the initial zero. All rules just
given for $n$ concern Zeckendorf digits of the input.

Draw $\widetilde x_{h_0}$ by Haar measure on $\clT^2$ at the
largest height needed. At every lower height use
$\widetilde x_h=A^{h_0-h}\widetilde x_{h_0}$ with
$A=\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)$,
as holds exactly for the integer points. At the top, conditional
on the base polygon point, $(u,v)$ modulo five is uniform on
the $25$ lifts. Thus \eqref{cllt:bgsheet} is uniform independent
of the lower digits. The full prefix cells at $a=2$ have
area $(1-b)\clp^{-h_0}$ with $b=-\clp$ or $-\clp^{-1}$ as
in \eqref{cllt:fibonacci-polygon}, exactly the arc lengths of \eqref{cllt:fibonacci-arcs}. Hence the digits from $2$ upward follow \eqref{cllt:fibonacci-chain}
starting at a zero at $1$.

For consistency one step lower, the new polygon representative
is $A(x,y)-z_{h-1}(0,1)$, off null boundaries. Its first
form is the old one minus $z_{h-1}F_{h-1}$ and so has
the required integer part and unchanged fractional part.
Its second form becomes $\psi(y-x/\clp)-z_{h-1}$. When
$z_{h-1}=0$ it is in $(-\clp^{-1},1)$, allowed for either
new highest digit. When $z_{h-1}=1$ it is in $(-\clp,0)$,
and $z_{h-2}=0$. The new residue vector is
$A(u,v)+z_{h-1}(0,1)$ modulo five. Thus the new sheet is
$3s-z_{h-1}$, as required. This also proves joint consistency
for the Haar model, without a density assertion for the integer
points in the two-dimensional torus.

On any index interval starting at $a$ in low-to-high order,
the law of its digits differs from that of the stationary
chain by $O(\xi_1^a)$ in total variation for some $\xi_1<1$,
uniformly in interval length. Indeed the two starting laws
mix geometrically and may then use the same transitions.
The stationary binary chain is reversible by the single
detailed-balance equation on $0,1$. Conditional uniformity
of the sheet and its invertible updates therefore identify
the joint stationary law just used with the projection proved
above, including all cuts in that interval.

\subsection{Comparison on the central arc}\label{cllt:bgcentral}
Write $\clE_X$ for sample average. Put
\[
 w=\lceil(\log L)^7\rceil,\qquad R=\lceil(\log L)^3\rceil,\qquad
 D=\lceil\exp((\log L)^4)\rceil .
\]
Use all consecutive pairs $(i,i-1)$ with both indices between
$w$ and $L-w$, denoting their number by $m$. Thus
$2m=L-2w+O(1)$. Each cost is read on the padded
accepting path for the sample. For negative inputs take the
zero input when reading costs.

\begin{lemma}\label{cllt:bgcompare}
Let $Z$ be the sum of these $m$ pair costs centered by
$2\mu_*m$. For integers $1\le j\le(\log L)^2$,
\[
        |\clE_X Z^j-\clE(Z_m^*)^j|
        \ll (C L)^j\exp(-c(\log L)^3)
\]
for constants $c,C>0$ independent of $j,X$.
\end{lemma}
\begin{proof}
For a pair with first index $i$ use the word
$[i-R,i+R)$ at height $h=i+R$ and the sheet at the top
of this word. When complete aligned marks occur strictly
above and below the pair, the sheet at the upper cut is
obtained by recurrence and the whole intervening path by
Lemma~\ref{cllt:bgsync}. Thus the cost is a function of this
lifted cell. Set this cost to zero in case of failure.
The failure indicator is also a function of the cell.
The same rule recovers the cost on every successful stationary
path. The Haar probability of failure is $O(\exp(-c_1R))$. Indeed,
on each side of the pair leave six digits free and split the rest of
the window into disjoint blocks of six digits starting at even indices.
As in the proof of \eqref{cllt:fibonacci-marker}, each block carries a
mark in its five lowest digits with conditional probability at least
$\clp^{-5}$ given the digits below it: the word $01000$ needs one
transition from zero to one, of probability $\clp^{-2}$, and at most
three from zero to zero, each of probability $\clp^{-1}$, in
\eqref{cllt:fibonacci-chain}. The same bound holds for the stationary
chain of Section~\ref{cllt:bgmodel}, given the digits above the block.

We compare products of up to $j$ such functions, normalized to
modulus at most one, including repeated or overlapping
windows. A function at height $h$ has possible discontinuities
on $O(\clp^{2R})$ line segments of bounded length on $\clT^2$.
This follows from \eqref{cllt:fibonacci-polygon} on scaling the cells by $1/5$ and
taking $25$ copies. Its values at the input points use the
half-open rule, also at boundary points.

Here is the mode estimate for comparison with the lifted
Haar law. For frequency pairs $k_\nu=(k_{\nu,1},k_{\nu,2})$
of norm at most $D$ at the chosen heights $h_\nu$, put
\[
 \alpha=\sum_\nu(k_{\nu,1}\clp^{-h_\nu}
                  +k_{\nu,2}\clp^{-h_\nu-1})/5
        =(a+b\clp)/5 .
\]
Here $a,b\in\clZ$, $|\alpha|\ll jD\clp^{-w+R}$, and for large $X$
\begin{equation}\label{cllt:bgmodes-range}
           |b|\ll jD\clp^{L-w+R+2}\le X^s\clp^{-w/2}.
\end{equation}
If $\alpha=0$, the corresponding frequency at the greatest
height $h_0$, namely $\sum_\nu(A^{h_0-h_\nu})^T k_\nu$,
is zero, and conversely. Indeed its scalar product with
$(\clp^{-h_0},\clp^{-h_0-1})$ is $5\alpha$, and the two
coordinates are rationally independent. Thus the constant
modes coincide exactly. If $\alpha\ne0$ then $b\ne0$ by
the small upper bound on $|\alpha|$.
Apply Lemma~\ref{cllt:quadratic-modes} with $D_0=5$:
\eqref{cllt:bgmodes-range} is its coefficient bound, and
$w=\lceil(\log L)^7\rceil$ satisfies both scale conditions.
For every nonzero mode it gives
\begin{equation}\label{cllt:bgmodes}
                  |\clE_X\cle(\alpha P(n))|\ll\exp(-c_2w).
\end{equation}
The zero modes identified above have the same value in both models.

Apply Lemma~\ref{a:readout-smoothing} with $d=2$, $K=D$,
$B=O(\clp^{2R})$ and $e=\exp(-c_2w)$ from
\eqref{cllt:bgmodes}; the Haar marginal has $e=0$.
The normalized cell functions and their failure indicators use
the same segment boundaries. Hence the mean absolute smoothing
error per factor is
\[
 O(\clp^{2R}D^{-1/8}+D^2\exp(-c_2w))
                  =O(\exp(-c_4(\log L)^4)),
\]
with exact boundary hits included. Comparing the failure indicator's
mean with Haar gives sample failure $O(\exp(-c_3R))$.
For $j$ factors, telescoping costs $j$ times this error.
Their total absolute coefficient mass is at most $(2D+1)^{2j}$.
The exact zero modes above agree; all others are bounded by
\eqref{cllt:bgmodes}, giving Fourier error $O(\exp(-c_5w))$
since $j\log D=O((\log L)^6)$.

For the Haar product one may now
replace the joint digit and sheet law by the stationary
projected law at cost $O(\xi_1^{w-R-2})$, by
Section~\ref{cllt:bgmodel}, even when the selected windows
are far apart.

Restoring the costs on failed windows on either side
costs $O(j\exp(-c_6 R))$ for normalized products by a
union bound. We have thus compared all products of the
centered pair costs divided by a fixed bound for their
absolute values. Expanding the powers over at most $m^j$
choices and allowing a smaller $c$ proves the lemma.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{cllt:bg}]
The total cost $\clbS(P(n))$ differs from $Z+2m\mu_*$ by $O_P(w)$
uniformly. This uses only zero padding above a common even
top $L+O_P(1)$ and that all omitted edge costs are at most
two, with one terminal digit. Let
$T_0=A_0\sqrt{\log L/L}$ for a large fixed $A_0$.
Apply Lemma~\ref{a:central-comparison} with
$(X,Y,\chi,a)=(Z,Z_m^*,1,1)$, $\Delta_0=0$,
$\Delta_j\ll(CL)^j\exp(-c(\log L)^3)$ from
Lemma~\ref{cllt:bgcompare}, and the even model bound
\eqref{cllt:bgmom}. The same comparison includes the unweighted
even moment. Its first error regime applies with $M=6$, since
$2\lceil C_1\log L\rceil\le(\log L)^2$ for every fixed $C_1$
and large $L$, and $m\asymp L$. Consequently
\[
 \clE_X\cle(\theta Z)=\clE\cle(\theta Z_m^*)+O(|\theta|L^{-6})
                           \qquad (|\theta|\le T_0).
\]
By \eqref{cllt:bgcf}, $L|\theta|^3\ll|\theta|\log L$ and
$|L-2m|\ll w$, so
\[
 \clE_X\cle(\theta\clbS(P(n)))=
   \cle(\theta\mu_*L)\exp(-2\pi^2 v_* L\theta^2)
                     +O_{A_0}(|\theta|w)\quad (|\theta|\le T_0).
\]
After normalization the large-frequency bound is
$O(L^7\exp(-c'L\clnorm{\theta}^2))$. Choose $A_0$ with
$\min(c',2\pi^2v_*)A_0^2>13$. On $T_0\le|\theta|\le1/2$
the normalized bound and Gaussian are $O(L^{-5})$.
This gives the small-frequency assertion since
$w\ll_\nu L^\nu$ and the optional multiplicative error can
be taken zero.
For the local law use Lemma~\ref{a:lattice-inversion}
with dimension and lattice one, $m=\mu_*L$, $\Sigma=v_*L$,
$w=\lceil(\log L)^7\rceil$, $\delta=0$, $M=5$.
Its two analytic hypotheses are the central and full-torus
bounds just displayed, and $v_*>0$ follows from the exact
finite model in Section~\ref{cllt:bgmodel}.
The error is $O(wT_0^2+L^{-5})=O((\log L)^8/L)$,
uniformly in the target $j$; its main term is the stated density.
Finally at $X=\clp^{j/(s\mu_*)}$ the main term for primes
is a positive constant times $L^{-1/2}$, larger than the
error for large $j$. The orbit conclusions were proved in
Section~\ref{cllt:bgtrans}.
\end{proof}

\section{Arbitrary morphic systems at linear times}\label{app:morphic}

This appendix proves the results of Section~\ref{sec:morphic} that are not
proved there. The presentation may be nonprimitive and erasing, and its
lengths may grow polynomially. All averages are Ces\`aro averages, and Haar
measure on $\mathbb T=\mathbb R/\mathbb Z$ has mass one. Spectral measures are
defined before Lemma~\ref{d:spectral-transport}. The subscripts ${\rm ac}$,
${\rm s}$ and ${\rm pp}$ denote the orthogonal projections onto the absolutely
continuous, singular and pure point spectral subspaces, for the transformation
and the probability measure specified in each case.

\subsection{Removing erasures and locating the invariant measures}
\label{d:components}

Let $(\sigma,\pi)$ be the nonerasing presentation of $w$ given by
Lemma~\ref{d:erasure}, and let $M$ be the row incidence matrix of $\sigma$.

Replace the output of $a$ by the distinct slots
$(a,0),\ldots,(a,u_a-1)$, where $u_a=|\pi(a)|\ge1$.
The letter map from slots to the original output recovers $w$.
Let $X$ be the two-sided language subshift of the decorated word.
Every one-sided point of $X_w$ lifts to the one-sided decorated
closure by compactness along the same shifts. Put
\[
 U_m(a)=\pi\sigma^m(a),\qquad L_m=M^mu,\qquad
 B_m=\max_a L_m(a).
\]
An $m$-tile is an occurrence of a word $U_m(a)$; we do not assume that these
occurrences are recognizable. A component is a predecessor of another
when it can reach it by a directed path. A strict predecessor is
a different component.

\begin{lemma}[A component carrying positive mass]\label{d:dominant-component}
Let $\nu$ be an ergodic invariant probability on $X$. Choose a
component $\mathcal C$ of positive slot mass with no strict predecessor
of positive mass. It is recurrent. Its Perron value $\Lambda$ is
strictly larger than the Perron values of all recurrent strict
descendants. If $\Lambda=1$, the component consists of a single
letter mapping to itself.
\end{lemma}
\begin{proof}
A typical point contains no slot of a strict predecessor at any
coordinate. Fix $m$ and embed a long typical segment $[0,H)$ in an
arbitrarily high output prefix. Let $d_0=|\mathcal A|$ and inherit
its tiles of levels $m$ and $m+d_0$. An occurrence of a
$\mathcal C$-slot farther than $B_{m+d_0}$ from the ends belongs
to a complete $(m+d_0)$-tile. Its containing $m$-tile is of type
$\mathcal C$ or of a predecessor. In the latter case the path
down these $d_0$ levels stays in strict predecessors, repeats a
vertex, and therefore passes through a recurrent predecessor.
Following its loop for the remaining levels supplies a slot of
that predecessor in the complete tile, a contradiction. The same
argument excludes a transient $\mathcal C$. We have shown that,
for each fixed $m$, all but at most $2B_{m+d_0}+2$
$\mathcal C$-slots of the segment lie in complete $\mathcal C$
$m$-tiles.

Let $C$ be its positive diagonal block. A tile $U_m(a)$ with
$a\in\mathcal C$ contains $(C^mu_{\mathcal C})_a\asymp\Lambda^m$
slots of $\mathcal C$. A descendant of Perron value
$\Lambda'>\Lambda$ supplies $\gg(\Lambda')^m$ slots, by a fixed
connecting path. If a strict descendant has value $\Lambda$, fix
a path from $\mathcal C$ leaving it on the first step and ending
in that descendant. Waiting $j$ steps in $\mathcal C$ before this
exit, then staying in the descendant, supplies $\gg\Lambda^m$
paths for each $j$ away from the two fixed endpoints. They are
disjoint by their first exit time, so $L_m(a)\gg m\Lambda^m$.
In both cases the complete-tile observation gives
\[
 \nu\{x_0\hbox{ is a }\mathcal C\hbox{-slot}\}
 \le\max_{a\in\mathcal C}
          \frac{(C^mu_{\mathcal C})_a}{L_m(a)}\longrightarrow0,
\]
first taking $H\to\infty$ at fixed $m$, a contradiction.
Every strict descendant of a nonerasing substitution reaches a
recurrent component of rate at least one. Thus none exists if
$\Lambda=1$, and the positive integer matrix $C$ must be $(1)$.
\end{proof}

\begin{lemma}[The bounded-letter measures]\label{d:bounded-components}
Every ergodic probability giving positive mass to a growing letter
has a component as in Lemma~\ref{d:dominant-component} with
$\Lambda>1$. The other ergodic probabilities belong to a fixed
finite list of periodic orbit measures.
\end{lemma}
\begin{proof}
Call a letter bounded when the lengths of its iterates before output
are bounded. These lengths are nondecreasing; unbounded ones tend
to infinity. The bounded letters form a descendant-closed set
$\mathcal B$, and every predecessor of a growing letter is growing.
Choosing a maximal positive-mass predecessor of a positive-mass
growing letter in Lemma~\ref{d:dominant-component} therefore gives
$\Lambda>1$.

The words $\sigma^n(b)$, $b\in\mathcal B$,
range over a finite set of tuples. Iteration is deterministic, so
after another power the tuple is constant from a fixed level on.
Every growing letter has a growing child. Write
$\sigma(a)=v_a b_a w_a$ with $b_a$ its first growing child and
$v_a$ bounded. The leading bounded run of $\sigma^n(a)$ is
\[
 \sigma^{n-1}(v_a)\sigma^{n-2}(v_{b_a})\cdots
                                      v_{b^{n-1}(a)}.
\]
The finite orbit of $b:a\mapsto b_a$ is eventually periodic.
Except for boundedly many initial and final factors, this is a
periodic list of fixed words. It is therefore a concatenation of
boundedly many bounded words and powers from a fixed finite list.
The same holds for trailing runs, using last growing children.
For a bounded-letter factor of an arbitrary iterate, descend to a
child containing it as long as possible. At its first split there
are two partial runs and only boundedly many complete intermediate
children. A complete growing child is impossible because its
iterate contains a growing letter. Thus the same description holds
for every bounded-letter factor, allowing subwords of powers.
It survives the output and cuts inside output images.

A typical point of zero growing-slot mass contains only bounded
slots. Its long prefixes are concatenations of boundedly many
pieces from the finite periodic list, up to bounded errors.
For every fixed cylinder, boundary windows and incomplete periods
contribute $o(1)$ to its mean. Take a subsequence on which the
piece proportions converge. Its measure is a convex combination
of that finite list of periodic measures on every cylinder.
Ergodicity makes it one of them.
\end{proof}

Fix now a component from Lemma~\ref{d:dominant-component} with
$\Lambda>1$, and restrict $M$ to it and its descendants. Call its
letters active and its strict descendants passive. Then
\[
 M=\begin{pmatrix}C&E\\0&B\end{pmatrix},\qquad
 \Lambda^{-m}L_m\longrightarrow r,\qquad Mr=\Lambda r,
\]
where $r_a>0$ exactly on active letters. Choose
$\max(1,\operatorname{spr}B)<\eta<\Lambda$. Jordan expansion gives
\begin{equation}\label{d:tile-growth}
 c_-\Lambda^m\le L_m(a)\le c_+\Lambda^m\quad(a\hbox{ active}),
 \qquad L_m(b)=O(\eta^m)\quad(b\hbox{ passive}).
\end{equation}
Let $\ell$ be the positive left Perron row of $C$, normalized by
$\ell r_{\mathcal C}=1$; then
$\Lambda^{-m}C^m\to r_{\mathcal C}\ell$.

\begin{proposition}[Frequencies and a positive comparison]
\label{d:tile-frequencies}\label{d:positive-tile}
The internal sum of every fixed cylinder $F$ in $U_m(a)$,
divided by $L_m(a)$, tends to $\int F\,d\nu$, uniformly in active
$a$. There are finitely many ergodic invariant probabilities on $X$.
Moreover, for every $m$, active $a$, and nonnegative cylinder $F$
on the full slot shift,
\begin{equation}\label{d:positive-eq}
 \int F\,d\nu\ge\ell_a\Lambda^{-m}S(F,U_m(a)),
\end{equation}
where $S$ sums only windows wholly internal to the tile. The
inequality has no dependence on the radius or values of $F$.
\end{proposition}
\begin{proof}
For a cylinder of radius $w$ and modulus at most one, let $S_m(a)$
be its internal sum in an active tile. Concatenation gives
$S_{m+1}=CS_m+e_m$ with
$\|e_m\|_\infty=O(\eta^m+w+1)$: passive tiles cost their total
length, and crossing windows cost at most $2w$ per cut. Hence
\[
 \Lambda^{-m}S_m\longrightarrow r_{\mathcal C}
 \left(\ell S_0+\sum_{j\ge0}\Lambda^{-j-1}\ell e_j\right),
\]
by the absolutely summable majorant and Perron convergence.
The normalized tile means therefore have a common limit.
Let $A_l$ be the event of no active slot in $[-l,l]$.
Ergodicity and positive active mass give $\nu(A_l)\to0$.
In a long typical interval, outside the selected complete active
$m$-tiles, a position is either within $l$ of a tile boundary,
within $B_{m+d_0}+l+2$ of an interval endpoint, or in a translate
of $A_l$. There are at most $H/(c_-\Lambda^m)$ tiles.
The uncovered upper density is thus at most
$\nu(A_l)+2(l+1)/(c_-\Lambda^m)$; internal cylinder windows cost
another $2w/(c_-\Lambda^m)$. Take $H\to\infty$, then $m\to\infty$,
then $l\to\infty$. The common limit is $\int F\,d\nu$.
It determines at most one measure for each eligible component;
Lemma~\ref{d:bounded-components} supplies the finite remaining list.

In $U_n(b)$, $n>m$, exactly $(C^{n-m})_{ba}$ selected
$m$-tiles have type $a$. Keep their internal windows and discard
all other terms by positivity. Divide by $L_n(b)$ and let
$n\to\infty$ at fixed $m,F$. The ratio of their number to the
length tends to $\ell_a\Lambda^{-m}$, proving
\eqref{d:positive-eq}, including when $F$ is chosen anew at each $m$.
\end{proof}

\begin{lemma}[Interior occurrences and rational primes]
\label{d:tile-centres}\label{d:rational-primes}
Let $E_{m,\gamma}$ be the event that the origin lies in an occurrence
of a complete active $m$-tile with at least
$\lfloor\gamma\Lambda^m\rfloor$ slots on either side. Then
\begin{equation}\label{d:centre-bound}
 \limsup_m\nu(X\setminus E_{m,\gamma})\le2\gamma/c_-.
\end{equation}
For each ergodic invariant probability on $X$, only finitely many
primes divide the orders of its root-of-unity eigenvalues.
\end{lemma}
\begin{proof}
The covering argument just given loses at most
$2\lfloor\gamma\Lambda^m\rfloor$ extra positions per tile,
which proves \eqref{d:centre-bound}. The event is a finite union
of cylinder events and asks only for an occurrence of a tile.

The eigenvalue claim is immediate for periodic measures. Otherwise
choose two occurrences of the same active $a$ in $\sigma^k(j)$
with $j$ active; primitivity and $\Lambda>1$ provide them.
Let $V$ count the letters from the first start to the second,
and put $d_m=VL_m>0$. For every cylinder $G$ of radius $w$,
the event $G=G\circ T^{d_m}$ has measure at least
\[
       \ell_j\Lambda^{-(m+k)}(L_m(a)-2w),
\]
by \eqref{d:positive-eq} on the first copy and its identical
second copy. At large $m$ this exceeds a constant $c>0$
independent of $w$. For an eigenfunction $F$ of modulus one
and eigenvalue $\xi$, approximate by $G$ in $L^1(\nu)$.
Integration on that event gives
$c|\xi^{d_m}-1|\le2\|F-G\|_1$, whence $\xi^{d_m}\to1$.
If $\xi$ has finite order, that order divides every sufficiently
late $d_m$. Write $\det(XI-M)=X^e f(X)$ with $f(0)\ne0$.
Cayley--Hamilton gives a recurrence from $d_e$ on whose constant
coefficient is $f(0)$. Running it backward modulo a prime not
dividing $f(0)$ shows that every prime dividing such an order
divides $f(0)d_e$, a fixed nonzero integer.
\end{proof}

We use Lemma~\ref{d:spectral-transport} from
Section~\ref{sec:morphic} in the following form. If $\tau\ll\nu$
is a probability invariant under $T^{Dh}$, and no prime divisor
of $h$ belongs to the finite set just obtained, then
\begin{equation}\label{d:density-power}
                    T^D_*\tau=\tau,\qquad \tau\le D\nu.
\end{equation}
Indeed truncate its invariant density. The finite Fourier transform
of its first $Dh$ translates splits each truncation into eigenvectors
of orders dividing $Dh$. Such orders divide $D$. Thus the density
is already $T^D$-invariant. Lemma~\ref{d:spectral-transport},
with $a=D$, gives the bound; without the prime restriction use
$a=Dh$ instead.

\subsection{Return lengths and the geometric alternatives}\label{d:returns}

\begin{theorem}[Two speeds on the same component]\label{d:same-component}
For every ergodic invariant probability $\nu$ of the decorated
morphic system and fixed $D\ge1$, there is $p_0$ such that, for
distinct primes $p,q>p_0$, every
$T^{Dp}\times T^{Dq}$-invariant probability $\tau$ with both
marginals absolutely continuous with respect to $\nu$ satisfies
\begin{equation}\label{d:same-component-eq}
          \int F_{\rm ac}(x)\overline{G(y)}\,d\tau=0
                 \qquad(F,G\in L^2(\nu)).
\end{equation}
The threshold is independent of the observables and of $\tau$.
\end{theorem}

The periodic case is immediate. Lemma~\ref{d:spectral-transport}
with $a=Dp,Dq$ bounds the two marginal probabilities by
$Dp\nu,Dq\nu$ and preserves their spectral types on lifting.
It suffices to annihilate the absolutely continuous part in the
slower coordinate: its remaining singular part is orthogonal
to the faster absolutely continuous part. This covers either
ordering of $p,q$.
For an active component as above,
call a word legal if it occurs in some $\sigma^n(a)$ with $a$
active, before output. Let $\mathcal R$ be the real span of all
rows counting a segment from an active letter to a subsequent
occurrence of the same letter, including the first and excluding
the second. It has a rational basis.

\begin{lemma}\label{d:return-space}
The space $\mathcal R$ is stable under right multiplication by $M$.
For fixed active endpoints $a,b$, any two legal segment rows from
$a$ to $b$ agree modulo $\mathcal R$. Thus differences of prefixes
ending at active occurrences lie in finitely many classes modulo
$\mathcal R$.
\end{lemma}
\begin{proof}
Let $\chi(a)$ be the first active child of $\sigma(a)$ and $Q_a$
its preceding passive prefix row. Inflating a return row $V$ gives
the return between the selected $\chi(a)$'s with row
$VM-Q_a+Q_a=VM$. Any two legal segments with given endpoints
can be embedded successively and disjointly in one sufficiently
deep active word: each occurs in an active image, primitivity puts
both in every sufficiently deep active image, and one further
large level supplies two disjoint copies. Their difference is the
difference of a return at $a$ and a return at $b$. There are only
finitely many endpoint pairs, also allowing reversed segments.
\end{proof}

On $\mathcal R^*$ consider $U\varphi(V)=\varphi(VM)$ and the
cyclic space generated by $u|_{\mathcal R}$. Its minimal polynomial,
the \emph{return-length recurrence}, is rational and divides
$\det(XI-M)$. It contains the simple Perron root $\Lambda$, since
some return has $Vr>0$. All its other roots have modulus less
than $\Lambda$.

Suppose the largest modulus $\rho$ of these other roots is at
least one, and take their largest occurring Jordan degree $h$.
For the roots $\alpha_i=\rho\zeta_i$ of modulus $\rho$ that have a Jordan
block of size $h$, let
$\varphi_i=\alpha_i^{-h}(U-\alpha_i I)^hu_i/h!$, where $u_i$
is the generalized eigenprojection. Extend these functionals by
one fixed real linear extension to columns $v_i$ on all letters.
On $Z=\overline{\{(\zeta_i^m)_i:m\in\mathbb Z\}}$ put
$S z=(\zeta_i z_i)_i$ and $g(z)=\sum_i z_i v_i$. Conjugate
pairs make $g$ real. On $\mathcal R$,
\begin{align}
 VL_m&=\Lambda^mVr+m^h\rho^m\{Vg(S^m1)+o(1)\},\label{d:return-asymptotic}\\
 VMg(S^{-1}z)&=\rho Vg(z).\label{d:return-eigen}
\end{align}
The functional $g(z)|_{\mathcal R}$ never vanishes, by independence
of distinct eigenspaces. Arbitrarily large powers $S^{-k}$ approach
the identity uniformly on $Z$, by gaps in a convergent subsequence
of its orbit. Preliminary powering ensures that $\zeta_i/\zeta_j$
is never a root of unity for $i\ne j$. By
Lemma~\ref{d:return-space}, for every active-prefix difference $V$,
\begin{equation}\label{d:prefix-error}
 |V(Mg(S^{-1}z)-\rho g(z))|\le C_0,
\end{equation}
and the difference of this quantity at $z,z'$ is at most
$C_0\|z-z'\|_\infty$.

\subsubsection{Configurations in Perron subdivisions}

Subdivide $[0,r_a)$ into the depth-$k$ cells
$\Lambda^{-k}(Pr+[0,r_b))$, where $P$ is the full prefix row
before an occurrence of $b$ in $\sigma^k(a)$. The cells of passive letters
are empty, and the cells are disjoint and cover $[0,r_a)$. Put $r_- =\min_{a\in\mathcal C}r_a$ and
$r_+=\max_{a\in\mathcal C}r_a$.
Fix $1\le p<q$, active $A,B$, and an open interval $J$ on which
\[
       X_1(t)=Dp\,t+b_1\in(0,r_A),\qquad
       X_2(t)=Dq\,t+b_2\in(0,r_B).
\]
Let $P_i(t)$ be the depth-$k$ prefix rows, and set
$W(t)=qP_1(t)-pP_2(t)$ and
$X_i^{(k)}(t)=\Lambda^kX_i(t)-P_i(t)r$.

\begin{proposition}\label{d:translation-configurations}
Let $\rho\ge1$. There is $\delta>0$, depending only on the component,
$D$, $p$ and $q$, with the following property for all active $A,B$ and
intervals $J$ as above. Every sequence $m\to\infty$ has a subsequence
such that, given $K\ge2$, $\epsilon>0$, and $R>0$, there are
a fixed depth $k$ and $K$ points $t_j\in J$ with the following
properties. Their intervals of radius $2\delta\Lambda^{-k}$
lie in $J$ and inside a cell in each coordinate; the two terminal
active letters are the same for all $j$; each of the two local
coordinates varies by at most $\epsilon$; and, eventually,
\begin{equation}\label{d:translation-separation}
        |(W(t_j)-W(t_i))L_{m-k}|>R\quad(i\ne j).
\end{equation}
\end{proposition}

We prove the proposition with $\delta=r_-/(24Dq)$.
Pass first to a subsequence $S^m1\to z$. Once endpoint letters
agree, $V=W(t_j)-W(t_i)$ belongs to $\mathcal R$.
It is enough to arrange
\begin{equation}\label{d:secondary-separation}
                         |Vg(S^{-k}z)|>R+1:
\end{equation}
if $Vr\ne0$ the Perron term diverges, while otherwise
\eqref{d:return-asymptotic} gives the assertion after division by
$(m-k)^h\rho^{m-k}\ge1$. To obtain endpoint and local-coordinate
agreement, first construct $KB_0$ separated points with margins,
where $B_0=|\mathcal C|^2(1+\lceil r_+/\epsilon\rceil)^2$,
then pigeonhole the two letters and bins. Before this last step
the extended columns $g$ may be evaluated on arbitrary rows.

\begin{lemma}[Prefix graphs with jumps]\label{d:prefix-graphs}
If $\rho>1$, let $P_k(x)$ be the prefix row of the depth-$k$ cell containing
$x$, and $Q_a^{[k]}$ the prefix before the first active occurrence in
$\sigma^k(a)$. For $0\le x<r_a$ the limits
\[
 F_{z,a}(x)=\lim_{k\to\infty}\rho^{-k}
                      (P_k(x)-Q_a^{[k]})g(S^{-k}z)
\]
exist, are uniformly bounded, and have uniform error $O(\rho^{-k})$.
They are continuous on the complement of the set of cuts, the countable set
of all cell endpoints, in its relative topology. Inside one depth-$l$ cell of type $b$,
\begin{equation}\label{d:graph-self}
 F_{z,a}(x)-F_{z,a}(x')=\rho^{-l}
       \{F_{S^{-l}z,b}(y)-F_{S^{-l}z,b}(y')\}.
\end{equation}
At equal local coordinates in two occurrences of the same type,
their difference is $\rho^{-l}Vg(S^{-l}z)$, where $V$ is the
difference of the two prefix rows.
\end{lemma}
\begin{proof}
Writing $V_k=P_k-Q_a^{[k]}$, one has
$V_{k+1}=V_kM+Q-Q'$ for two one-step prefix rows. The passive
prefix cannot produce an active descendant. Equation
\eqref{d:prefix-error} therefore bounds consecutive normalized
differences by $O(\rho^{-k-1})$. Summation proves uniform
convergence and continuity off the cuts. Common leading rows
cancel inside one cell, giving \eqref{d:graph-self}. For two
equal-type cells the deeper difference is $VM^{k-l}$ with
$V\in\mathcal R$; iterate \eqref{d:return-eigen}.
\end{proof}

\begin{lemma}[The local integral modulus]\label{d:local-modulus}
Put $\theta=\log\rho/\log\Lambda\in(0,1)$ and
\[
 H_{z,a}(t;J')=t^{-\theta}
       \int_{x,x+t\in J'}|F_{z,a}(x+t)-F_{z,a}(x)|\,dx.
\]
For every $z$ there is $A(z)>0$ such that, for every open
subinterval $J'\subseteq(0,r_a)$ and for the full interval,
\begin{equation}\label{d:local-modulus-eq}
                  \limsup_{t\downarrow0}H_{z,a}(t;J')=|J'|A(z).
\end{equation}
\end{lemma}
\begin{proof}
Choose $\Lambda^{-k-1}<t\le\Lambda^{-k}$. Pairs remaining in
one depth-$k$ cell have increment $O(\rho^{-k})$. Pairs first
separated at depth $j\le k$ occupy length $O(t\Lambda^j)$,
and have increment $O(\rho^{1-j})$. Thus their integral is
\[
 O\left(\rho^{-k}+t\sum_{j\le k}(\Lambda/\rho)^j\right)
                                             =O(t^\theta).
\]
For the column $H_z(t)$ of full-interval values, splitting at a
fixed depth $l$ and using \eqref{d:graph-self} gives
\begin{equation}\label{d:modulus-recursion}
 H_z(t)=\Lambda^{-l}C^lH_{S^{-l}z}(\Lambda^lt)
                                           +O_l(t^{1-\theta}).
\end{equation}
The discarded crossing terms are nonnegative. Applying
$I-r\ell$, first letting $t\downarrow0$ and then $l\to\infty$,
shows $H_z(t)-r\ell H_z(t)\to0$, uniformly in $z$.
Therefore $A(z)=\limsup_{t\downarrow0}\ell H_z(t)$ gives the
full-domain assertion, and \eqref{d:modulus-recursion} gives
$A(S^{-l}z)=A(z)$.

Choose a return $V$ with $Vg(z)\ne0$. At an arbitrarily large
level $s$ with $S^{-s}z$ close to $z$, its defining pair occurs
in an active image, by primitivity. At displacement
$u=\Lambda^{-s}Vr>0$, Lemma~\ref{d:prefix-graphs} makes
$H_{z',a}(u)$ bounded below for $z'$ in a neighborhood of $z$,
by integrating over the first of these equal-type cells.
Along $l\to\infty$ with $S^{-l}z\to z$, positivity in
\eqref{d:modulus-recursion} yields
$\ell H_z(\Lambda^{-l}u)\ge\ell H_{S^{-l}z}(u)\gg1$.
Thus $A(z)>0$.

Approximate $J'$ from inside and outside by its depth-$l$ cells.
Their lengths differ by at most $2r_+\Lambda^{-l}$. At fixed $l$,
all cell integrals have the same scalar
$\ell H_{S^{-l}z}(\Lambda^lt)$ times their lengths, up to $o(1)$,
by the vector convergence above; hence this argument does not add
unrelated upper limits. Positivity and $l\to\infty$ give
\eqref{d:local-modulus-eq}.
\end{proof}

\begin{proof}[Proposition~\ref{d:translation-configurations} when $\rho>1$]
On every compactly contained open subinterval of $J$, the function
$\Phi(t)=qF_{z,A}(X_1(t))-pF_{z,B}(X_2(t))$ cannot be constant
almost everywhere. Otherwise its two absolute increments agree;
Lemma~\ref{d:local-modulus}, after affine changes of variable, gives
equal quantities $q(Dp)^\theta|J'|A(z)$ and
$p(Dq)^\theta|J'|A(z)$, contrary to $p<q$ and $\theta<1$.
It assumes arbitrarily many values off the cuts: a finite range,
with relative continuity there, would make it constant off the
cuts in some nonempty interval. Choose $KB_0$ points with distinct
values. At depth $k$ replace each by the midpoint of the longest
cut-free piece in the interval of length $24\delta\Lambda^{-k}$
centered there. Each stream has consecutive cuts separated by
at least that length, so there are at most two interior cuts in
the combined streams, and the new point has the required margins.
At every fixed shallower level it eventually lies in the same
cell as the old point; the graph tail is $O(\rho^{-l})$.
Thus its normalized prefix value tends to the chosen value of
$\Phi$. Reference rows cancel in differences, so multiplying by
$\rho^k$ proves \eqref{d:secondary-separation} for large fixed $k$.
Apply the pigeonhole step stated above.
\end{proof}

\begin{lemma}[Neutral prefix diameters]\label{d:neutral-diameters}
If $\rho=1$, let
\[
 D_k(z)=\max_{a\in\mathcal C}\max_{P,P'\in\operatorname{Pref}_k(a)}
                     |(P-P')g(S^{-k}z)|.
\]
There are $c>0,C_1<\infty$ such that, uniformly in $z$,
\begin{align}
 ck\le D_k(z)&\le C_1k\quad(k\hbox{ sufficiently large}),\label{d:neutral-size}\\
 |D_k(z)-D_k(z')|&\le C_1k\|z-z'\|_\infty,\label{d:neutral-lip}\\
 D_k(z)&\le D_{k-L}(z)+C_1L\quad(1\le L\le k).\label{d:neutral-level}
\end{align}
\end{lemma}
\begin{proof}
A depth-$k$ prefix difference is $VM+Q-Q'$ with $V$ a
depth-$(k-1)$ difference and $Q,Q'$ from a fixed finite set.
Equation~\eqref{d:prefix-error}, including its Lipschitz version,
proves the upper, Lipschitz, and level bounds by iteration.
Choose a return row $V$ on which one of the functionals $\varphi_i$ is nonzero.
Its pair of occurrences of an active $a$ can be placed in
$\sigma^s(a)$ for fixed $s$. Descending through
$\lfloor k/s\rfloor$ groups, choose either occurrence independently,
then a fixed terminal path. The range of the resulting real values
is $\sum_{t\le k/s}|Vg(S^{-ts}z)|$. Distinct
$\zeta_i^{-s}$ have bounded mixed geometric sums, so
\[
 \sum_{t=1}^J|Vg(S^{-ts}z)|^2
                       =J\sum_i|Vv_i|^2+O(1)
\]
uniformly in $z$. Its coefficient is positive; divide by the fixed
bound $\sum_i|Vv_i|$ to get the required linear lower bound.
\end{proof}

\begin{lemma}[Many depths in the neutral case]\label{d:neutral-multidepth}
For $\Psi_k(t)=W(t)g(S^{-k}z)$ there are constants
$c_1,c_2>0$ and $h_0,l_0\ge1$ such that, whenever
$h_0\le h\le k-l_0$, there are two points $t,t'\in J$ with the
required depth-$k$ margins and
\[
                       c_1h\le|\Psi_k(t)-\Psi_k(t')|\le c_2h.
\]
\end{lemma}
\begin{proof}
Set $l=k-h$. For sufficiently large fixed $l_0$, $J$ contains
an interval of length $24\delta\Lambda^{-l}$. Removing at most
two cuts leaves a joint cell interval of length at least
$8\delta\Lambda^{-l}$. Its first-stream length in letter units
is at least $8Dp\delta$. Choose a fixed $L$ so large that every
such interval contains complete depth-$L$ cells of all active
types, by the mesh bound and primitivity, and also
\[
             qC_1\|S^{-L}z-z\|_\infty<(q-p)c/2.
\]
Arbitrarily large recurrent powers permit both requirements.
Inside the joint cell write $z'=S^{-l}z$. In the first stream a
complete depth-$L$ cell of the maximizing type has oscillation
$D_{h-L}(S^{-L}z')$. Choose endpoints in its depth-$k$ cells with
joint margins; these exist by the same two-cut argument and do
not alter the first prefix. The second-stream oscillation is at
most $D_h(z')$. Lemma~\ref{d:neutral-diameters} therefore gives a
difference at least
$(q-p)c(h-L)/2-pC_1L$, and at most $(p+q)C_1h$.
Increase $h_0$ to absorb the fixed losses.
\end{proof}

\begin{proof}[Proposition~\ref{d:translation-configurations} when $\rho=1$]
Let $M_*=KB_0$. Choose $M_*^2$ increasing integers $h_i\ge h_0$
with $c_1h_{i+1}>c_2h_i+4(R+1)$, and fix
$k=l_0+h_{M_*^2}$. Lemma~\ref{d:neutral-multidepth} gives that many absolute
differences at this same level, pairwise separated by more than
$4(R+1)$. Choose a maximal set of their endpoint values with
pairwise distances $>R+1$. Every endpoint is within $R+1$ of
this set, so every absolute difference is within $2(R+1)$ of
the modulus of a difference of two selected values. Distinct
differences need distinct pairs. Hence at least $M_*$ endpoint
values were selected. Their points have the margins and
\eqref{d:secondary-separation}. Pigeonhole as before.
\end{proof}

\subsubsection{From configurations to invariant pairings}

For $\rho\ge1$ we prove, for all cylinders $F,G$ and with $\delta$ as in
Proposition~\ref{d:translation-configurations},
\begin{equation}\label{d:geometric-pair-bound}
 \left|\int F(x)\overline{G(y)}\,d\tau\right|
             \le(\delta\ell_-)^{-1}\|F_{\rm s}\|_2\|G\|_2,
 \qquad \ell_- =\min_{a\in\mathcal C}\ell_a.
\end{equation}
The proof is by contradiction. A pair of typical points that violates the bound
lies deep inside complete tiles at infinitely many levels.
Proposition~\ref{d:translation-configurations} gives $K$ places at which both
orbits see identical child words, with separated relative shifts. The positive
comparison \eqref{d:positive-eq} and the Cauchy--Schwarz inequality then bound
the pairing by the singular part of $F$, up to errors that vanish as $R$ and
$K$ tend to infinity.

The marginal bounds are $Dp\nu,Dq\nu$, by
Lemma~\ref{d:spectral-transport} with $a=Dp,Dq$.
Under $\tau$, the ergodic theorem makes
$a_n=F(T^{Dpn}x)\overline{G(T^{Dqn}y)}$ have a limiting mean
$Z(x,y)$. If a positive-measure set violates the bound in
\eqref{d:geometric-pair-bound} pointwise for $|Z|$, choose $\gamma$
so small that $2\gamma(Dp+Dq)/c_-$ is smaller than its measure.
Lemma~\ref{d:tile-centres} then supplies one violating pair
belonging to $E_{m,\gamma}^2$ at infinitely many levels.
For this pair every interval $I_m\subset[0,\Lambda^m)$ of
length at least a fixed positive multiple of $\Lambda^m$ has
mean tending to $Z$, by subtraction of prefix sums.

Pass to fixed parent types $A,B$ and convergent parent origins
divided by $\Lambda^m$, with negatives $b_1,b_2$ in their
$\gamma$-interiors. Use Proposition~\ref{d:translation-configurations}
on $J=(0,\gamma/(2Dq))$. At its fixed depth $k$ let $l=m-k$,
let $I$ be the integers within $\delta\Lambda^l/2$ of
$\Lambda^mt_1$, and choose $\Delta_j$ nearest to
$\Lambda^m(t_j-t_1)$. Then $H=|I|=\delta\Lambda^l+O(1)$.
The child starts are $P_i(t_j)L_l$, including passive lengths.
Their normalized limits are the Perron cell starts, so all
windows used below are internal at large $m$. Put
\[
 r_j=Dp\Delta_j-(P_1(t_j)-P_1(t_1))L_l,
 \qquad s_j=Dq\Delta_j-(P_2(t_j)-P_2(t_1))L_l.
\]
The local-coordinate condition gives
$|r_j|,|s_j|\le2\epsilon\Lambda^l$, and separation gives
$|q(r_j-r_i)-p(s_j-s_i)|>R$. Identical child words give exactly
\[
 a_{n+\Delta_j}
       =F(T^{Dpn+r_j}x)\overline{G(T^{Dqn+s_j}y)}\quad(n\in I).
\]
Write $s_j=Dqh_j+b'_j$, $0\le b'_j<Dq$, and
$t'_j=r_j-Dph_j$. Then $|h_j|+|t'_j|\le C_2\epsilon\Lambda^l$.
With the standard basis of $\mathbb C^{Dq}$, set
\[
 F_m(v)=K^{-1}\sum_j e_{b'_j}F(T^{v+t'_j}x),\qquad
 G_m(n)=(G(T^{Dqn+b}y))_{0\le b<Dq}.
\]
Reindex by $h_j$; the lost endpoints cost $O(\epsilon)$.
The long-interval means just established yield
\begin{equation}\label{d:reindexed-pair}
 H^{-1}\sum_{n\in I}\langle F_m(Dpn),G_m(n)\rangle
                                      =Z+O(\epsilon)+o(1).
\end{equation}
Take $\epsilon<\delta/(4(C_2+1))$ and put
$\Phi_m=K^{-1}\sum_j e_{b'_j}F\circ T^{t'_j}$.
The windows of $G_m$ are internal to the second reference subtile,
with each position used at most once; those of $\Phi_m$ are internal to
the first. Apply \eqref{d:positive-eq} to their squared norms.
Its independence of the cylinder radius permits the shifts $t'_j$
to depend on $l$. With $c_m=\Lambda^l/(H\ell_-)$, this gives
simultaneously
\[
 \frac1H\sum_{n\in I}\|G_m(n)\|^2\le c_m\|G\|_2^2,
 \qquad
 \frac1H\sum_{n\in I}\|F_m(Dpn)\|^2\le c_m\|\Phi_m\|_2^2.
\]
Different residues have no cross terms; equal residues satisfy
$q|t'_j-t'_i|>R$. Splitting into spectral types bounds $\|\Phi_m\|_2^2$ by
\[
 \|F\|_2^2/K+\|F_{\rm s}\|_2^2+
 \sup_{|d|>R/q}|\langle F_{\rm ac}\circ T^d,F_{\rm ac}\rangle|.
\]
The last term tends to zero by the Riemann--Lebesgue lemma.
Apply Cauchy--Schwarz in \eqref{d:reindexed-pair}, take
$m\to\infty$ with the geometry fixed, then $\epsilon\downarrow0$,
$R\to\infty$, and $K\to\infty$. This contradicts the choice
of the pair and proves \eqref{d:geometric-pair-bound}.
Marginal domination makes the pairing continuous in $L^2(\nu)$.
Approximate by cylinders and insert $F_{\rm ac}$; this proves
Theorem~\ref{d:same-component} when $\rho\ge1$, in fact for
all positive integers $p<q$ in that case.

\subsubsection{The residual Pisot case and return-word recoding}

Suppose all non-Perron roots of the return-length recurrence
have modulus less than one. Its rational monic polynomial divides
an integral monic characteristic polynomial, so its irreducible
factors are integral by Gauss's lemma. The factor of $\Lambda$
shows that $\Lambda$ is Pisot, integers included. Every other
factor can only be $X$: a nonzero algebraic integer cannot have
all conjugates strictly inside the unit disk, by its nonzero
integer norm. Hence for some $i_0$,
\begin{equation}\label{d:return-trace}
 VL_m=\operatorname{Tr}_{\mathbb Q(\Lambda)/\mathbb Q}
                 (\Lambda^mVr)
       \quad(m\ge i_0,\ V\in\mathcal R\cap\mathbb Q^{|\mathcal A|}).
\end{equation}
Indeed the Perron projection is defined over $\mathbb Q(\Lambda)$;
rationality supplies its conjugate coefficients, and the zero-mode
part vanishes after $i_0$. In particular
$d=L_{i_0}-\operatorname{Tr}(\Lambda^{i_0}r)$ annihilates
$\mathcal R$, since that space is spanned by integer rows.

\begin{lemma}\label{d:active-gaps}
The distance between consecutive active occurrences in a legal
word is bounded by a fixed constant.
\end{lemma}
\begin{proof}
Their segment row $V$ has $Vr=r_a$, where $a$ is the first
active letter. By Lemma~\ref{d:return-space}, $Vd$ belongs to
a finite set. Thus
$VL_{i_0}=\operatorname{Tr}(\Lambda^{i_0}r_a)+Vd$ is bounded.
Every entry of $L_{i_0}$ is at least one, so the segment length
is bounded as well.
\end{proof}

\begin{proposition}[A primitive realization of the measure]
\label{d:return-recoding}
There are a primitive substitution $\tau_0$ with a nonerasing output $\pi'$
and an integer $e\ge1$ with the following properties. The substitution
$\tau_0^e$ is prolongable at a letter; the output system of $(\tau_0,\pi')$ is
uniquely ergodic with invariant probability $\nu$; and the incidence matrix
$M'$ of $\tau_0^e$ and the output-length column $u'$ satisfy
\begin{equation}\label{d:recoded-length}
                         (M')^{i_0}f_{\Lambda^e}(M')u'=0,
\end{equation}
where $f_{\Lambda^e}$ is the minimal polynomial of $\Lambda^e$.
\end{proposition}
\begin{proof}
Choose active $a$ with $\chi(a)=a$, possible by idempotence.
List all legal words between successive occurrences of $a$,
including the first and excluding the second. The list is finite:
deleting passive letters gives a primitive active substitution;
at a fixed depth every active image contains $a$, bounding the
number of active letters between successive $a$'s, and
Lemma~\ref{d:active-gaps} bounds their full gaps. Growth makes
the list nonempty. Give its words distinct names and let $\iota$
expand the names. Let $Q$ be the passive prefix before the first
$a$ in $\sigma(a)$. For a name $b$, delete the initial $Q$ from
$\sigma(\iota(b))Q$ and split at its $a$'s. The resulting pieces
are legal return words, because this is the segment between the
corresponding selected $a$'s in $\sigma(\iota(b)a)$.
This defines $\tau_0$ and, with $Q_m$ the initial passive prefix
of $\sigma^m(a)$, gives by induction
\begin{equation}\label{d:return-conjugacy}
 \sigma^m(\iota(b))Q_m=Q_m\iota(\tau_0^m(b)),\qquad
 Q_{m+1}=\sigma(Q_m)Q.
\end{equation}
Splitting is unique because a return word contains just its
initial $a$. Every fixed $\iota(b')a$ occurs in all sufficiently
deep $\sigma^m(a)$, by the active primitivity and legality.
It occurs in the part $Q_m\iota(\tau_0^m(b))$ of \eqref{d:return-conjugacy}
that follows $Q_m$,
so every sufficiently high $\tau_0^m(b)$ contains $b'$.
Thus $\tau_0$ is primitive, and its image lengths tend to infinity.

Take $\pi'=\pi\iota$, and let $M_0'$ be the incidence matrix of $\tau_0$.
Equal end prefixes in \eqref{d:return-conjugacy} give
$((M_0')^mu')_b=P(\iota(b))L_m$; the row is a return row.
Equation~\eqref{d:return-trace} gives $(M_0')^{i_0}f_\Lambda(M_0')u'=0$
with a positive Perron coefficient, so the Perron root of $M_0'$
is $\Lambda$. Choose $e$ such that $\tau_0^e$ is prolongable at a letter. Since
$f_\Lambda(X)$ divides $f_{\Lambda^e}(X^e)$, we obtain \eqref{d:recoded-length}
for $M'=(M_0')^e$. Moreover $|\pi(Q_m)|=O(\eta^m)$ by its recursion.
Each output name image differs at its two ends by $O(\eta^m)$
from a fixed concatenation of original $m$-tiles. Passive tiles
also total $O(\eta^m)$, whereas active ones have length
$\asymp\Lambda^m$ and the cylinder means of
Proposition~\ref{d:tile-frequencies}. Therefore the new name-image
means tend to $\nu$ on every cylinder. A primitive nonerasing
output system is uniquely ergodic: the same summable boundary
recursion used in Proposition~\ref{d:tile-frequencies}, with
no passive block, gives common tile limits, and long factors are
covered by fixed-level tiles with two end errors, proving uniform
convergence. Hence its invariant measure is exactly $\nu$.
\end{proof}

The two prime-speed lemmas in the next subsection finish this case,
applied to $\tau_0^e$ and $\pi'$. If $\Lambda$ is an integer, use
Lemma~\ref{d:integral-pair}; otherwise use Theorem~\ref{d:pisot-pair} with
$\beta=\Lambda^e$, which is not an integer, since the other conjugates of a
nonintegral Pisot number have modulus less than one. The marginals
of the original joining are carried by the recoded primitive
system because they are absolutely continuous with respect to
$\nu$. The resulting pair estimates, extended by marginal
domination in $L^2$, kill $F_{\rm ac}$ and complete
Theorem~\ref{d:same-component}.

\subsection{The primitive pair estimates}\label{d:primitive-pairs}

These estimates use the finite-machine constructions of Appendices
\ref{app:integer} and \ref{app:pisot}; the particular statements
are cited where they are used. They concern two independently translated
words, as invariant joinings require.

\subsubsection{Integral length recurrences}

\begin{lemma}\label{d:integral-pair}
Let $M$ be the primitive incidence matrix of a substitution
$\sigma$, let $\pi$ be a nonerasing output with output-length column $u$, and
suppose $M^{i_0}(M-kI)u=0$ for an integer $k\ge2$. On its
two-sided output system with invariant probability $\nu$, there
is a threshold $p_0$, independent of $D,F,G$, such that, for
primes $p_0<p<q$ and continuous $F,G$,
\begin{equation}\label{d:integral-pair-eq}
 \limsup_{N\to\infty}\sup_{x,y}
 \left|\frac1N\sum_{n<N}F(T^{Dpn}x)\overline{G(T^{Dqn}y)}\right|
             \le D\sqrt{pq}\,\|F_{\rm s}\|_2\|G\|_2.
\end{equation}
\end{lemma}
\begin{proof}
The positive vector $M^{i_0}u$ is a $k$-eigenvector.
Pairing with the positive left Perron vector shows that $k$ is
the Perron root. A power is prolongable and has the same language,
by primitivity. Its exact eventual length ratio gives, by the
address conversion of Theorem~\ref{c:trace-address} in degree one
and Lemma~\ref{b:integer-conversion}, a fixed padded high-first
machine for its output word $w$, in a base $K=k^b$.
Converting to low-first reading stores the composed transition
map; the output is any bounded row evaluated at the high-first
initial state. Thus a single graph serves every future cylinder.
For a row $A$ write $V_A$ for its orbit average and
$C_A=A-V_A$, as in \S\ref{b:automatic-structure}.

We first record its centered comparison. For this fixed graph,
fixed $D,p,q,C'$ and an integer interval $J$ of length at most
$L$, with both arguments in $[0,C'L]$,
\begin{equation}\label{d:integral-centering}
 \sum_{m\in J}C_A(Dqm+r)\overline{A'(Dpm+r')}
                                           =O(L^{1-\gamma})
\end{equation}
for some $\gamma>0$, uniformly in both shifts and bounded rows.
To verify it, let $Q=K^W$ be the least power greater than
$(C'+D+1)L$. Expand the two readouts into the finite matrix
entries of the fixed low-first graph. At minimal exits the
complement of the orbit projection gives the centered entry;
at nonminimal exits use the terminal difference row. Normality
makes this true with all prescribed zero padding. Apply
Lemma~\ref{b:two-slopes} in cube dimension two with one factor
of slope $q$, centered, and one of slope $p$. Translation of
the circle puts the sole centered offset at zero; the other
offset is unrestricted. Primes above the graph threshold and
the prime factors of $K$ satisfy all its coprimality hypotheses.
For the resulting step function
$B(t)=F_1(qt+r/Q)\overline{F_2(pt+r'/Q)}$ it gives
\[
 \int_{\mathbb T}\left|\int_{\mathbb T}B(t)\overline{B(t+h)}\,dt
                         \right|dh\ll Q^{-\zeta}.
\]
Every Fourier coefficient of $B$ is $O(Q^{-\zeta/2})$.
It is constant on $R=pqQ$ cells; for centered frequencies
$|k|\le R/2$ the continuous-to-discrete factor has modulus
at least $2/\pi$. Apply the completion argument in the proof of
Corollary~\ref{b:aut-progressions} with $v=Dpq$ and
$H=|J|<Q/D\le R/\gcd(v,R)$, incorporating the start of $J$
into the progression origin. It bounds the sum by
$O(Q^{1-\zeta/2}(1+\log Q))$, since $p,q,D$ are fixed.
This proves \eqref{d:integral-centering} with a smaller exponent;
the threshold precedes either row and its cylinder width.

We also need the following spectral observation, which uses only
unique ergodicity. Partition $[0,N)$ into at most $B_1$ intervals,
then into residues modulo $B_2$, with $B_1,B_2$ fixed. If $E_N$
is conditional expectation onto this partition, then
\begin{equation}\label{d:progression-projection}
 \limsup_N\sup_{x,\,\mathcal P_N}
 \|E_N(F(T^{an}x))\|_{L^2([0,N))}\le\sqrt a\,\|F_{\rm s}\|_2.
\end{equation}
Without $E_N$ the corresponding bound is $\sqrt a\|F\|_2$.
Indeed pass to limits of interval proportions; negligible intervals
cost zero. On each other interval the class limits $\xi_r$ are
$T^{aB_2}$-invariant. Their equal mixture $\xi$ is
$T^a$-invariant. Lemma~\ref{d:spectral-transport} with powers
$a$ and $aB_2$ gives $\xi\le a\nu$, $\xi_r\le aB_2\nu$.
Each density $d\xi_r/d\nu$ is fixed by $T^{aB_2}$, hence has
spectral support on its roots of unity and pairs only with
$F_{\rm s}$. Cauchy--Schwarz gives
$B_2^{-1}\sum_r|\int F\,d\xi_r|^2\le a\|F_{\rm s}\|_2^2$.
Multiply by the interval proportions and sum. This proves
\eqref{d:progression-projection} and the assertion without $E_N$.

Take forward cylinders $F,G$ of width $H$ and modulus at most one,
and put $a=Dp$, $a'=Dq$. Their sampled segments occur in $w$
with separate shifts $r_x,r_y=O_w(a'N+H)$, by the linear
occurrence bound in Lemma~\ref{b:integer-conversion}.
Fix $l$ with $L_0=K^l\ge H$ and split $n=L_0m+j$.
If either low residue is above $L_0-H$, discard that class.
The upper density discarded is at most $(a+a')H/L_0$.
Otherwise the cylinder is a bounded row at the high-first state
after reading the high argument
$am+\lfloor(aj+r_x)/L_0\rfloor$, or its counterpart for $G$.
Write these readouts, zero on omitted classes, as $F',G'$, and
let $V$ be the orbit average of the row in $G'$.
Equation~\eqref{d:integral-centering} gives
$\langle F',G'-V\rangle=o(1)$ uniformly, for fixed $l$.

For fixed $t$, use the two-ends construction of
\S\ref{b:two-ends} on the high argument of
$G'$, with a common input length $W$ chosen by $K^W\asymp N$.
Except when its first or last $t$ digits lack the fixed reset,
$V$ is determined by the high argument modulo $D_1K^t$, its
top $t$ digits, and $W-t\bmod D_2$, for graph constants $D_1,D_2$.
Set its approximation $V'$ to zero on those exceptions. If the
reset has length $d$, their $L^2$ cost is at most
$C_{l,a,a',w}\sqrt{\rho_t}$ in the upper limit, where
$\rho_t=(1-K^{-d})^{\lfloor t/d\rfloor}$. At the low end this
follows by counting residues; at the top end, the bad cylinders
total $O(K^W\rho_t)$ integers. The constants do not depend on $t$.
The function $V'$ is constant on a partition of the type in
\eqref{d:progression-projection}, with at most $2+2L_0K^t$
intervals and modulus $L_0D_1K^t$.

For this partition, $E_N(G'-V)\to0$ in $L^2$. On a part its
sum is a finite sum of progression sums of $A-V_A$, bounded
by $O(N^{1-\eta_1})$ in Corollary~\ref{b:aut-progressions}.
For a part of size $H'$ its contribution to the normalized
squared norm is at most twice its sum's modulus divided by $N$,
since the summand is bounded by two. This includes parts of
vanishing relative size. Consequently
$\limsup\|E_NG'-V\|_2\le2C_{l,a,a',w}\sqrt{\rho_t}$.
Let $\Delta_l=((a+a')H/L_0)^{1/2}$. The changes from $F,G$
to $F',G'$ have upper $L^2$ cost at most $\Delta_l$. Orthogonal
projection and \eqref{d:progression-projection} give
\[
 \limsup_N\sup_{x,y}|\langle F(T^{an}x),G(T^{a'n}y)\rangle|
 \le 2\Delta_l+2C_{l,a,a',w}\sqrt{\rho_t}
       +(\sqrt a\|F_{\rm s}\|_2+\Delta_l)
        (\sqrt{a'}\|G\|_2+\Delta_l).
\]
Take $t\to\infty$ at fixed $l$, then $l\to\infty$.
Shift cylinder origins, scale their norms, and approximate continuous
functions uniformly. This proves \eqref{d:integral-pair-eq}.
\end{proof}

\subsubsection{Nonintegral Pisot length recurrences}

\begin{theorem}\label{d:pisot-pair}
Let $M$ be primitive with nonintegral Pisot Perron root $\beta$,
and let $u$ be the output-length column of a nonerasing output with
$M^{i_0}f_\beta(M)u=0$. On its two-sided output system
$(X,T,\nu)$ there is $p_0$, independent of $D$, such that
every $T^{Dp}\times T^{Dq}$-invariant probability $\tau$, for
distinct primes $p,q>p_0$, satisfies
\begin{equation}\label{d:pisot-joining}
 \int F(x)\overline{G(y)}\,d\tau
        =\int F_{\rm pp}(x)\overline{G_{\rm pp}(y)}\,d\tau
                    \quad(F,G\in L^2(\nu)).
\end{equation}
In particular,
\begin{equation}\label{d:pisot-pair-bound}
 \limsup_N\sup_{x,y}\left|\frac1N\sum_{n<N}
              F(T^{Dpn}x)\overline{G(T^{Dqn}y)}\right|
      \le D\sqrt{pq}\|F_{\rm pp}\|_2\|G_{\rm pp}\|_2
\end{equation}
for continuous $F,G$.
\end{theorem}

Use the solenoid $\mathcal S$ and coding of Lemma~\ref{c:solenoid-code},
with $d=\deg\beta$, $\mathcal O=\mathbb Z[\beta]$,
$\mathcal O_\infty=\mathcal O[\beta^{-1}]$, and
$\rho_0=\max_{i\ge2}|\beta_i|<1$.
Write $\mathfrak p(t)_j=(-\beta^{-j}t,0)\bmod\mathcal L$.
Every point has a legal code, unique Haar-almost everywhere;
real inputs use their greedy code. The cut lift $(-r_j,y_j)$ satisfies
\begin{equation}\label{d:coding-difference}
          \sum_{a\le i<b}e_i\beta^i=\beta^br_b-\beta^ar_a.
\end{equation}

Use the cap minimum $c_{\min}$ and a common zero separator
$0^g$ from Lemma~\ref{c:cap-reset}, with the minimal-image frames
of Section~\ref{c:frames}. Their common reset $0^gz$ enters $V_0$
at the full type, with $z$ a padded identity return.
Write $\mathcal G$ for the frame group, $w_\sigma$ for a padded
loop representing $\sigma$, and $\mathcal K$ for its normal
subgroup in Lemma~\ref{c:frame-quotient}. By
Lemma~\ref{c:frame-projection}, at a minimal exit the centered
terminal output is a matrix coefficient on
\[
              \mathcal H=((\mathbb C^{V_0})^{\mathcal K})^\perp
\]
from every earlier minimal cut, since the projection commutes
with the frame group.

For each contact edge from the proof of Lemma~\ref{c:contact-edges}, use
its data $(l,\Delta,y_e,R_e^0,R_e^1,\sigma)$, where
$\Delta\in\mathcal O$ and
$y_e\in(0,\beta^{l-g})\cap(-\Delta,\beta^{l-g}-\Delta)$.
The two color intervals approach $y_e$. Their padded certificates
prescribe the words of $t,t+\Delta$ down to a common negative cut
with a common lower reset; their left frame quotient is the color.
The elements
\begin{equation}\label{d:contact-generators}
                   \sigma R_e^1(R_e^0)^{-1}\sigma^{-1}
\end{equation}
generate a group containing $\mathcal K$.

A protected cut for the second coordinate is an open box at height
$j+B_0$ fixing $r_j$ in a compact subinterval of $(0,c_{\min})$
and forcing a fixed reset immediately below $j$. Under a small
displacement its reset persists and the change in $r_j$ is minus
the physical displacement times $\beta^{B_0}$. To obtain it from
Lemma~\ref{c:marker}, take an interior whole cylinder in its
horizontal remainder range, descend to its end, append $g$ zeros,
then require the remainder to lie in a small cylinder within
$(0,c_{\min})$ whose initial digits force the reversed reset.
All continuations are finite and interior. Choose two nested boxes,
the larger having this property and the smaller separated from
its boundary by $\varepsilon_0>0$. A stable displacement alone
therefore leaves $r_j$ unchanged. We call entrance into the smaller
box a hit.

\begin{lemma}[A successful finite class]\label{d:pisot-trial}
For the fixed machine, used in both coordinates, and $p>p_0$, with $p$ prime,
$1\le q<p$, $(p,q)=1$, there are a band size $C_0$, a coordinate
$B\ge0$, a gap $\epsilon_1>0$, and finitely many open boxes of one
positive radius in the torus $V$ with the following property. For every
real $z$ and every center $k\ge C_0$, one of these boxes forces the
following property of the pair of greedy words of $px$ and $qx+z$ on
$[k-C_0,k+C_0)$, for every real $x\ge0$ with $qx+z\ge0$ whose point
$\mathfrak p(x)_{k+B}$ lies in the box.

Partition the pairs of words of length $2C_0$ into classes by:
agreement on both outer thirds, each containing a run of $g$ zeros;
value changes $p\delta,q\delta$ with common
$\delta\in\mathcal O_\infty$; and equal exit image and type from
every compatible minimal entrance. Ineligible pairs are singletons.
In its class the mean of
\begin{equation}\label{d:trial-unitaries}
 \e(\theta\operatorname{Tr}(\beta^j\delta))
           g(U_1,w_1)|_{\mathcal H}\otimes g(U_2,w_2)
\end{equation}
has norm at most $1-\epsilon_1$, for every real $\theta$, every
integer $j\ge0$, and all minimal entrances $U_1,U_2$. The change is measured from any
fixed member of the class. The prime threshold depends only on
the machine and $\beta$.
\end{lemma}
\begin{proof}
The assertion is trivial if $\mathcal H=0$. First fix a finite
spaced list of protected-cut tests whose failure set has Haar
volume less than $\eta$, by Lemma~\ref{c:separated-trials}.
Its boundary is null. On every translated mesh
$p^{-1}\mathbb Z^d/\mathbb Z^d$ its failure proportion is at
most $2\eta$ for large $p$, uniformly in the translate: the mesh
cells meeting the boundary have total volume tending to zero.
If $p\nmid|\operatorname{Norm}\beta|$, multiplication by $p$
on $\mathcal S$ has $p^d$ points in every fiber. Surjectivity
follows on finite coordinate intervals and then by compactness;
its kernel projects bijectively to this mesh because $A$ is
invertible modulo $p$. Multiplication by $q$ permutes it.
Thus in any such fiber each translated test list fails on at
most $2\eta$ of the points.

\emph{Residue controls.} For $i=0,1$ the loops
$(i0^gz)^{|\mathcal G|}$ have identity action and common length
$r$. Their value difference is the nonzero element
$D_* =\sum_{j<|\mathcal G|}\beta^{j(1+g+|z|)}$.
The $d$ columns $D_*\beta^{ri}$, $0\le i<d$, are independent
over $\mathbb Q$. Indeed $\beta^r$ has degree $d$: if two
conjugates had a root-of-unity ratio, a Galois conjugation taking
one to the unique conjugate outside the unit disk would force
the other to be that same conjugate. Exclude the finitely many
prime factors of this column determinant and of
$\operatorname{Norm}\beta$. The columns then span
$\mathcal O/p\mathcal O=\mathcal O_\infty/p\mathcal O_\infty$.
Let $o$ be the order of $\beta^r$ modulo $p$. In a string of
$(p-1)o$ such loops, independently switching the loops at
$i+jo$, $0\le i<d$, $0\le j<p-1$, realizes every residue
without changing length or permutation. Denote the fixed control
length by $B_1$.

\emph{Four reference words at each contact.} Put
$b_e=-l-|z|-|w_\sigma|$ and
\[
 u_e(t)=\beta^{b_e}t+\beta^{b_e+l}\operatorname{val}(zw_\sigma),
 \qquad d_e=\beta^{b_e}\Delta.
\]
Choose $t_e^0,t_e^1$ in the two color intervals, as close to
$y_e$ as needed, with finite expansions for them and their
$\Delta$-translates and with $t_e^1-t_e^0\in p\mathcal O_\infty$.
To do this first choose both points in the dense set
$p\mathcal O_\infty$ and apply the simultaneous-finiteness
Lemma~\ref{c:simultaneous-finiteness}; its sufficiently small
common positive addition preserves certificates and the congruence.
At index zero append identity controls $H_{e,\tau}$, of length
$B_1$, so that
\[
 v_{e,a,\tau}=u_e(t_e^a)+\tau d_e+\operatorname{val}(H_{e,\tau})
                                  \in p\mathcal O_\infty
                 \quad(a,\tau\in\{0,1\}).
\]
The control is independent of $a$. The change in $\tau$ is
$d'_e=d_e+\operatorname{val}(H_{e,1})-\operatorname{val}(H_{e,0})$,
independent of $a$. Its nonphysical conjugates have a bound
independent of $p,q$, by a geometric series for nonnegative
digit positions. Moreover $\beta^{-b_e}d'_e$ is integral and
belongs to $p\mathcal O_\infty$. Since $\beta$ is a unit
modulo $p\mathcal O$, this implies
$\beta^{-b_e}d'_e/p\in\mathcal O$.

\emph{Protecting the other input.} Write
$s_{e,a,\tau}=(q/p)v_{e,a,\tau}\in\mathcal O_\infty$.
Choose $\eta<1/(100(2+\#\{e\}))$ in the fixed mesh test.
This fixes $p_0$, before the lengths of any controls. For each
$e$, take a sufficiently negative list of cuts $-2U\le j\le-U$
so that $\mathfrak p((q/p)d'_e)$ at $j+B_0$ has zero physical
lift and stable norm below $\varepsilon_0/4$. The integrality
just proved supplies this lift, whose stable size is
$O(\rho_0^{-j-B_0})$, uniformly since $q/p<1$.
Now choose the two color points close enough that their difference
has physical lift below $\varepsilon_0/4$ at every cut of that
list; this does not change $U$. A hit for
$x_2+\mathfrak p(s_{e,0,0})$ protects all four choices. Changing
$\tau$ leaves $r_j$ unchanged; changing $a$ changes it by the
same physical amount for either $\tau$. The reset below $j$
is common to all four words.

Choose two further lists at cuts near $-C_0/2,C_0/2$, after all
reference words are fixed and $C_0$ is large. The first gives
zero physical change in the lower remainder under every $s_\alpha$;
the second gives physical change $\beta^{-j_+}s_\alpha$.
Equation~\eqref{d:coding-difference} therefore gives exactly
$s_\alpha-s_{\alpha'}$ as the value change between these cuts.
Outside them the words agree: below the first cut their remainders
are equal, and above the second the unchanged high word and the
new remainder are compatible by the cap rule. These assertions
hold on the full Haar set of unique codings; discard the finitely
many translated endpoint null sets. At the inner cut, the same
reasoning shows that changing $a$ leaves the upper word unchanged
and changing $\tau$ leaves the lower word unchanged. Two additional
hit lists near $\pm5C_0/6$ force common zero runs in the outer
thirds. All reference supports and inner resets lie in the middle
third; the outer resets lie strictly between it and the outer
thirds. There are $\#\{e\}+4$ lists, within the union bound.

\emph{Making the words occur together.} There is an open condition
on $x_1$ forcing $x_1+\mathfrak p(v_\alpha)$ to have all the
prescribed reference words on $[-C_0,C_0)$. Indeed, increase $C_0$ so $v_\alpha+1<c_{\min}\beta^{C_0}$.
In an open marker at height $L>C_0$, take an interior whole
cylinder of depth $L-C_0$ with left endpoint $a$ and width at
least $c_{\min}\beta^{C_0-L}$. Use remainder
$a+\beta^{-L}\varepsilon$, with a fixed sufficiently small
positive $\varepsilon$ below the lowest prescribed digit.
Adding $\beta^{-L}v_\alpha$ stays in that cylinder and produces
remainder $\beta^{-C_0}(\varepsilon+v_\alpha)$ at $C_0$.
The finite digits down to $-C_0$ are the prescribed ones; all
conditions are interior. For any $z$, choose $x$ in the fiber
$px=x_1$. By the mesh estimate and the union bound a member
satisfies every test on $x_2=qx+z$. The conditions remain open.
Inside them choose a point at which all finitely many translated
codings are unique and locally force the specified finite words.
These finite conditions persist also for nearby $z$.
Compactness in $z$ gives a finite list of neighborhoods; each
contains a box at a single sufficiently high coordinate, by
pulling finite intersections to their highest coordinate.
Use a common height $B$ and subboxes.

The inputs based at $x+\mathfrak p(v_\alpha/p)$ now lie in one
class: their value changes have ratio $p:q$, their outer words
agree, and their exits agree from every compatible minimal
entrance. In the first word the post-certificate reset, loop
$w_\sigma$, identity control, and common high suffix give the
last assertion; in the second its upper protected reset and
common suffix do so.

\emph{Strict contraction.} Denote their unitaries in
\eqref{d:trial-unitaries} by $T_{e,a,\tau}$ and put
$L_{e,a}=T_{e,a,1}T_{e,a,0}^{-1}$.
The second tensor factor is independent of $a$: its lower
prefix cancels, its reset fixes the entrance, and its upper
words are individually independent of $a$. Its scalar phase
is likewise independent of $a$, since the change is $d'_e/p$.
Thus $L_{e,1}L_{e,0}^{-1}$ acts on the first factor alone by
\eqref{d:contact-generators}, conjugated by the same common
suffix permutation for every $e$. These actions generate a
group containing $\mathcal K$, by normality. If the class
average had norm one, equality in the triangle inequality for
unitary images would force a common unit image fixed by all
these quotients, impossible on $\mathcal H$. There are finitely
many classes and entrances; allow all scalar phases subject
only to the equal ratios just used. This is a compact set and
the norm is continuously strictly below one on it. Its maximum
gives $1-\epsilon_1$, uniformly in $\theta,j$.

\emph{Real points.} The construction above gives the assertion on
$\mathcal S$: for every $z\in\mathcal S$ one of the boxes, tested at
coordinate $B$ of $x\in\mathcal S$, forces the property for the words
of $px$ and $qx+z$ on $[-C_0,C_0)$, for every compatible coding. Shrink
the boxes to a common radius about their centers. For real $x\ge0$ and
a center $k$, apply this to the images of $\beta^{-k}x$ and
$\beta^{-k}z$ in $\mathcal S$. By Lemma~\ref{c:solenoid-code} the
greedy expansion of a real input $t\ge0$ codes $\mathfrak p(t)$, and that of
$\beta^{-k}t$ is the expansion of $t$ moved down by $k$ places. Thus the
words at cut zero are the greedy words of $px$ and $qx+z$ on
$[k-C_0,k+C_0)$, and coordinate $B$ of the image of $\beta^{-k}x$ is
$\mathfrak p(x)_{k+B}$.
\end{proof}

We next transfer these algebraic changes to integers. Fix a low
cut $L$, two bounded terminal tables, and finitely many fixed
nonnegative increments, including zero, whose lower words may
select these tables. Run the fixed machine above $L$ from the
full type and the prescribed initial states, with a common padded
terminal height. Let $F_L,G_L$ be the resulting outputs and $V_L$
the reference orbit output. For $u_1(n)=pn+b_1$,
$u_2(n)=qn+b_2$, the shifts $b_1,b_2\ge0$ are unrestricted.

\begin{lemma}[A vanishing lower-boundary proportion]\label{d:low-boundary}
For a fixed positive integer $a$ and finite set of cuts
$\mathcal D\subset[0,1]$,
\[
 \lim_{\epsilon\downarrow0}\limsup_{N\to\infty}\sup_{b\ge0}
 \frac1N\#\{n<N:\operatorname{dist}(r_0(an+b),\mathcal D)<\epsilon\}
                                                      =0.
\]
\end{lemma}
\begin{proof}
At a fixed large size $w$, the positive low marker of
Lemma~\ref{c:marker-failure} misses on proportion
$O(\beta^{-cw})+o(1)$ uniformly in $b$. At its highest coordinate
$R$, Lemma~\ref{c:ray-tori} writes the ray direction in lattice
coordinates as $(c+U(\beta,\ldots,\beta^{d-1})^t)/M_0$ with
integral data. The matrix $U$ has a nonzero column: a rational
lattice vector with zero nonphysical embeddings would represent
the zero field element, whereas this ray direction is nonzero.
Each nonzero integral column has nonzero physical projection.
On each class modulo $M_0$, the parameters
$(\beta,\ldots,\beta^{d-1})^tn/M_0\bmod1$ are equidistributed,
by geometric sums and the power basis, uniformly under translation.
Every candidate marker and its finite greedy continuation to cut
zero makes $r_0$ affine on finitely many pieces, with nonzero
slope in that column. The inverse images of $\epsilon$-strips
therefore have volume $O_{R,a,\mathcal D}(\epsilon)$ uniformly
in their translates. Cover by a fixed fine grid; take the discrepancy
limit first, then its mesh to zero. Finally let $\epsilon\downarrow0$
and $w\to\infty$.
\end{proof}

We also use the common-upper-word event. For
$L=A_3w+\lfloor w/3\rfloor$, with $A_3$ as in
Lemma~\ref{c:marker-failure} for linear sampling, all the fixed
increments have the same digits as the base input above $L$,
except on proportion $O(\beta^{-cw})+o(1)$. Require a low marker
at $\ell\in[A_3w,A_3w+w/5]$: its compact remainder margin
absorbs each fixed increment times $\beta^{-\ell}$ and preserves
the upper word. The failure estimate holds for each fixed slope
and the whole finite list. This does not change the machine.

\begin{proposition}[Exact changes in the integer sample]
\label{d:pisot-integer-change}
For fixed $L,p,q$ as in Lemma~\ref{d:pisot-trial}, and any fixed
increment lists and terminal tables,
\begin{equation}\label{d:pisot-centered}
 \limsup_N\sup_{b_1,b_2\ge0,\,\theta\in\mathbb R}
 \left|\frac1N\sum_{n<N}(F_L(u_1(n))-V_L(u_1(n)))
                      \overline{G_L(u_2(n))}\e(\theta n)\right|=0.
\end{equation}
The prime threshold is independent of the lists, cut, and tables.
\end{proposition}
\begin{proof}
The proof has three steps. For most $n$, many centers of a fixed band pass
the test of Lemma~\ref{d:pisot-trial}. Changes of the words at these centers
define injective maps $n\mapsto n'$ of the integers. Averaging over these
changes contracts the centered part by Lemma~\ref{d:pisot-trial}.

Fix $m$ and choose $m$ centers $k$ in
$[\frac13\log_\beta N,\frac12\log_\beta N]$ with all mutual
gaps tending to infinity. At each center apply
Lemma~\ref{d:pisot-trial} with $x=n+b_1/p$ and $z=b_2-qb_1/p$, so
that $px=u_1(n)$ and $qx+z=u_2(n)$.
The selected box depends only on the shifts and center, and its
volume is bounded below by a fixed $c_0>0$. These tests have
individual and pairwise Haar limits uniformly in the shifts.
Indeed a nonzero fixed character at coordinate $k+B$ has
frequency $-\xi\beta^{-k-B}$ with $\xi\ne0$; its modulus tends
to zero and its product with $N$ tends to infinity. In a pair
of distinct centers the lower-height frequency dominates, by
their diverging separation. Geometric sums vanish uniformly in
the additive constants. Approximate boxes by the finite Fourier
bounds in Lemma~\ref{c:separated-trials}, first at fixed resolution.
The success count has mean at least $c_0m-o_m(1)$ and variance
at most $m+o_m(1)$. Outside proportion $O(1/(c_0^2m))+o_m(1)$
there are at least $c_0m/2$ successes. In the lower band
$[\frac16\log_\beta N,\frac14\log_\beta N]$, use $m$ additional
reset trials on each input. The identical argument gives
proportion $O(1/m)+o_m(1)$ failing to reach a minimal image
before all center bands.

Give every finite class a cyclic order. Choose a power of its
cycle independently at every center. If $\delta_k$ is the
change from the old pair, put
\begin{equation}\label{d:integer-trace-change}
                       n'=n+\sum_k\operatorname{Tr}(\beta^k\delta_k).
\end{equation}
Measured on the words of length $2C_0$ of Lemma~\ref{d:pisot-trial},
indexed from zero, the change at center $k$ is $\beta^{C_0}\delta_k$, so the
phase of \eqref{d:trial-unitaries} occurs with $j=k-C_0\ge0$.
The $\delta_k$ belong to a fixed finite subset of
$\mathcal O_\infty$, so at large $N$ these traces are integers,
$|n'-n|=O_m(N^{1/2})$, and their discrepancy from the physical
change $\sum_k\beta^k\delta_k$ is $O_m(\rho_0^{k_{\min}})$.
Discard the corresponding endpoint margin. Fix a further large
auxiliary $w'$ and its common-upper-word cut $L'>L$ below every
center band. Require the common-upper-word event there for all
increments, and require every lower remainder at cut zero to
stay $\epsilon$ away from zero, one, and every cap.
Lemma~\ref{d:low-boundary} makes the latter cost tend to zero
with $\epsilon$. The proposed band substitutions are now legal
with the old exterior by their outer zero runs, and they fit
in each increment word by its common upper word. Their physical
increments are $p\sum\beta^k\delta_k$ and
$q\sum\beta^k\delta_k$. The remaining error tending to zero is
absorbed into the lower remainder at zero, preserving its cap.
They are therefore exactly the greedy words at the integer
arguments $u_i(n')$ and their prescribed increments. All low
tables and all intervening words remain unchanged.

Let $\mathcal G_N$ be the set satisfying these guards and the
two prior resets; do not impose a success-count condition on it.
For any fixed vector of cycle powers the map $n\mapsto n'$ is
injective on $\mathcal G_N$: the new greedy words determine
their classes, the inverse cycles recover the old words and
all $\delta_k$, and subtracting the traces recovers $n$.
Thus for a summand bounded by two, its full sum differs from
its sum at these image points by at most $2(N-|\mathcal G_N|)$.
Average independently over uniform cycle powers, using a common
multiple of all class sizes. At a fixed $n$, entrance and exit
images and types are unchanged across choices, so the resulting
matrix coefficient on $\mathcal H\otimes\mathbb C^{V_2}$ is
a product of independent class averages, with fixed intermediate
permutations. The phase at $n'$ supplies precisely the scalars
in \eqref{d:trial-unitaries}, by \eqref{d:integer-trace-change}.
On $c_0m/2$ successes its norm is
$O((1-\epsilon_1)^{c_0m/2})$; the remaining inputs have the
proportion bounded above. Take $N\to\infty$, then
$\epsilon\downarrow0$ and $m\to\infty$, and finally $w'\to\infty$
to remove its $O(\beta^{-cw'})$ failure cost. This proves
\eqref{d:pisot-centered}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{d:pisot-pair}]
Pass to a prolongable power, preserving the language and length
test. The output lengths have exact eventual traces
$|\pi\sigma^j(a)|=\operatorname{Tr}(c_a\beta^j)$, by the
simple conjugate roots and nilpotence at zero. The powered
$\beta$ remains nonintegral of the same degree. Theorem~\ref{c:trace-address}
gives one padded high-first machine reading the nonnegative
digits of $mv$, for a fixed integer $m>0$, whose output is $w(v)$.
Its initial state ignores high zero padding. Use the low-first
machine storing the composed transition map, with output state
its evaluation at the high-first initial state.

For a future cylinder on $H$ letters, record below a cut $L$
the words of $mv+mj$, $0\le j<H$. From the common upper state
run these lower words separately, then apply the cylinder. This
is a bounded terminal table on the same machine. The machine,
contacts, and prime threshold therefore precede both $H$ and $D$.
Assume first $p>q$ and $|F|,|G|\le1$. Sample
$v_1(n)=m(Dpn+b_1)$, $v_2(n)=m(Dqn+b_2)$, with arbitrary
nonnegative shifts. At $L=A_3w+\lfloor w/3\rfloor$, the
common-upper-word estimate replaces the cylinder readouts
$f(n),g(n)$ by $F_L(v_1),G_L(v_2)$ at cost
$O(\beta^{-cw})+o_w(1)$ in mean absolute value, uniformly in
the shifts. Proposition~\ref{d:pisot-integer-change} implies
\begin{align}
 \mathbb E_{n<N}(F_L(v_1)-V_L(v_1))\overline{G_L(v_2)}&=o_w(1),
                                                        \label{d:pisot-cross}\\
 \mathbb E_{n<N}\mathbf1_I(n)(F_L(v_1)-V_L(v_1))
                                        \e(\theta n)&=o_w(1).
                                                        \label{d:pisot-one}
\end{align}
To include the common factor $mD$, use the new index $n'=mDn$
and expand $mD\mathbf1_{mD\mid n'}$ in its finite Fourier series.
The proposition allows its resulting linear phases. In
\eqref{d:pisot-one} use the constant second output; intervals
follow by subtracting prefixes, treating prefixes of length
$o(N)$ by boundedness. Thus the residue controls never have to
invert the integer $D$.

We now approximate $V(n)=V_L(v_1(n))$. For fixed $w$, it has, up to mean absolute
error $O(\beta^{-cw})+o_w(1)$, an approximation $Z(n)$ of modulus
at most one that is on $O_w(1)$ intervals a trigonometric
polynomial with frequencies in one fixed finite set $\Theta_w$
and coefficients $O_w(1)$, uniformly in $b_1$. Let
$D_0=\operatorname{ord}\Xi(1)$ be the quotient modulus in
Lemma~\ref{c:frame-quotient}; it is not inverted modulo
$\beta$. At $R=(A_3+1)w$ use the point
$x_v=\mathfrak p(v/D_0)_R$. The two low markers and intervening
reset of Lemma~\ref{c:marker-failure} determine the lower words
for all increments, the state at the reset, and the upper word
value modulo $D_0\mathcal O$ by Lemma~\ref{c:quotient-lift}.
Lemma~\ref{c:finite-tail} then gives the quotient action, with
the common terminal height in one fixed residue class. All
failures cost $O(\beta^{-cw})+o_w(1)$ at the fixed slope.

At $k=\lfloor\log_\beta N\rfloor$ require a terminal reset
between $k-w$ and $k$. The high words are constant on
$O(\beta^w)$ intervals of $n$: the input range has length
$O(N)$ and every whole cylinder at $k-w$ has length at least
$c_{\min}\beta^{k-w}$. On each of the $O(1)$ cylinders at
$k$ meeting that range, the absence of a reset has relative
length $O(\beta^{-cw})$, since each next fixed block permits
its reversed reset with uniformly positive conditional length.
Counting integer preimages adds $O(\beta^w)$ endpoints. This
works for arbitrarily large translated input ranges.

On each resulting interval the candidate orbit table is a bounded
function of $x_v$. Lemma~\ref{c:ray-tori} expresses it, on
finitely many fixed residue classes, as a translated function of
$t=(\beta,\ldots,\beta^{d-1})^tn/M\bmod1$ on
$\mathbb T^{d-1}$. Its boundaries lie in $O_w(1)$ hyperplanes
whose normals belong to a fixed finite list: there are finitely
many lattice corrections, affine marker lifts, and greedy
comparisons at this fixed level. A comparison constant on the
parameter cube, including equality, is decided there and removed.
Neighborhoods of the remaining hyperplanes have volume
$O_w(\delta)$ uniformly in their translations and the same upper
sample density, by the fixed-grid discrepancy argument of
Lemma~\ref{d:low-boundary}. Choose $\delta$ so their total cost
is at most $\beta^{-cw}$, then convolve with product Fej\'er
kernels of a fixed sufficiently large degree. The result remains
bounded by one and differs by at most $2\beta^{-cw}$ away from
these neighborhoods. Expanding it and the residue indicators
gives the fixed frequencies $(h\cdot(\beta,\ldots,\beta^{d-1})+a)/M$.
We have proved the asserted approximation $Z$.

Every sampled finite segment of an arbitrary $x_N,y_N\in X$
occurs in $w$, so choose $b_1,b_2$ realizing both cylinder samples.
Equations~\eqref{d:pisot-one} on the finite frequency list and
the approximation give
\begin{equation}\label{d:orbit-table-norm}
 \mathbb E|V|^2=\mathbb E f\overline Z+O(\beta^{-cw})+o_w(1),
 \qquad
 \mathbb E|Z|^2=\mathbb E|V|^2+O(\beta^{-cw})+o_w(1).
\end{equation}
Extend $Z$ by zero outside the sample and take a joint empirical
limit of $(T^{Dpn}x_N,S^nZ)$ along which $\mathbb E|V|^2$
tends to its upper limit $a_w$. Lemma~\ref{d:spectral-transport}
with $a=Dp$ bounds its first marginal by $Dp\nu$.
In this joint system the coordinate $z_0$ satisfies
\[
                      \prod_{\theta\in\Theta_w}(U-\e(\theta))z_0=0.
\]
The finite recurrence fails at only $O_w(1)$ boundary sites
before passage to the limit. Hence $z_0$ has pure point spectrum.
The same lemma preserves the continuous type of
$F-F_{\rm pp}$ and the pure point type of $F_{\rm pp}$ under
this power and pullback. Hence $F-F_{\rm pp}\perp z_0$, and
\eqref{d:orbit-table-norm} gives
\[
 a_w\le\sqrt{Dp}\|F_{\rm pp}\|_2
                   \sqrt{a_w+O(\beta^{-cw})}+O(\beta^{-cw}).
\]
Thus $\limsup_w a_w\le Dp\|F_{\rm pp}\|_2^2$.
Equation~\eqref{d:pisot-cross} and Cauchy--Schwarz now bound the
original pairing by $\sqrt{a_w}\sqrt{Dq}\|G\|_2+
O(\beta^{-cw})$ in the upper limit. Let $w\to\infty$.
Scaling, shifting origins, and uniform cylinder approximation
give this bound for all continuous functions, uniformly in $x,y$.

Integrate under an invariant joining. The marginal bounds
$Dp\nu,Dq\nu$ from Lemma~\ref{d:spectral-transport} extend the
estimate in $L^2$ and kill the first continuous part. The same
lemma, with $a=Dp,Dq$, makes $F_{\rm pp}(x)$ orthogonal to
$(G-G_{\rm pp})(y)$.
This proves \eqref{d:pisot-joining}; interchange the coordinates
for $q>p$. Every empirical limit of the original pair averages
is invariant, and the two marginal bounds then give
\eqref{d:pisot-pair-bound}.
\end{proof}

\subsection{Empirical mixtures, multiplicative arrays, and blocks}
\label{d:transfer-section}

For $|b_N|\le C$, extend $b_N$ by zero to nonpositive integers,
let $S$ be the two-sided shift on the compact disk shift, and
write $B(y)=y_0$. Suppose $x_{N,n}\in X_w$, $1\le n\le N$,
satisfy
\begin{equation}\label{d:resets}
             x_{N,n+1}=T^Dx_{N,n}
                 \quad\hbox{outside }o(N)\hbox{ indices}.
\end{equation}
For intervals $I_N\subseteq[1,N]$ of positive lower relative
length, every subsequential limit
\begin{equation}\label{d:joint-limit}
 \xi=\lim_N\frac1{|I_N|}\sum_{n\in I_N}
                         \delta_{(x_{N,n},S^nb_N)}
\end{equation}
is $T^D\times S$-invariant, by telescoping between the exceptions.
On a one-sided system spectral measures are defined in its
invertible extension; their nonnegative autocorrelations already
determine them uniquely.

\begin{theorem}[The absolutely continuous part]\label{d:ac-transfer}
For arbitrary uniformly bounded multiplicative arrays $b_N$,
every limit \eqref{d:joint-limit} satisfies
\begin{equation}\label{d:ac-transfer-eq}
                   \int F(x)\overline{B(y)}\,d\xi=0
\end{equation}
whenever $F\in L^2(\xi_X)$ has absolutely continuous spectral
measure for $T^D$. The conclusion holds on continuous factors
and with an additional finite tag kept constant between resets.
\end{theorem}

We first prove this on the full two-sided slot shift, assuming
every full empirical limit is carried by $X$. Pass to a subsequence
with $|I_N|/N\to c>0$ and
\[
 \rho=\lim_NN^{-1}\sum_{n\le N}\delta_{x_{N,n}},
 \qquad \nu=D^{-1}\sum_{r=0}^{D-1}T^r_*\rho.
\]
The first is $T^D$-invariant and the second $T$-invariant; positivity
gives
\begin{equation}\label{d:empirical-domination}
                          \xi_X\le c^{-1}\rho\le(D/c)\nu.
\end{equation}
Write $\nu=\sum_i a_i\nu_i$ for the finite ergodic list. Choose
disjoint invariant Borel sets $X_i$ of generic points for a
countable dense family of continuous functions, so
$\nu_i(X_i)=1$.

\begin{lemma}\label{d:multiples-marginal}
There is a finite set $E$ of primes such that, if no prime divisor of $h$
belongs to $E$, then
\begin{equation}\label{d:multiples-eq}
                  \frac hN\sum_{m\le N/h}\delta_{x_{N,hm}}
                                  \longrightarrow\rho.
\end{equation}
\end{lemma}
\begin{proof}
A limit $\rho_h$ is at most $h\rho\le hD\nu$, and is
$T^{Dh}$-invariant: at most $o(N)$ fixed-length progression
segments contain a reset. Its first $h$ translates under $T^D$
average to $\rho$, by partitioning the indices into consecutive
blocks of length $h$ and dropping blocks containing a reset.
Let $E$ be the union of the finite sets of Lemma~\ref{d:rational-primes} for
the measures $\nu_i$. On $X_i$ the density of $\rho_h$ is $T^{Dh}$-invariant.
Truncate it and use the finite Fourier decomposition and the prime restriction
as in \eqref{d:density-power}. Each density is already
$T^D$-invariant. Thus its translate average equals itself,
and $\rho_h=\rho$.
\end{proof}

\begin{proof}[The transfer on an invertible model]
We first treat $F\in L^2(\nu)$ with absolutely continuous spectrum for $T$,
and then general $F$. In the first case the pairs of primes from a finite set
$\mathcal P$ are compared by Theorem~\ref{d:same-component}, the variance
inequality of Lemma~\ref{a:prime-transfer} bounds the pairing, and at the end
$\mathcal P$ grows.

The spectral measure of $F$ is the positive weighted sum of
its measures on the $X_i$, so it suffices to take $F$ supported
on one $X_i$ with $a_i>0$. Choose continuous functions $F_j$
on the full shift tending to $F$ in $L^2(\nu)$.
Fix a finite set $\mathcal P$ of primes above all thresholds
in Theorem~\ref{d:same-component} and outside the set $E$ of
Lemma~\ref{d:multiples-marginal}. Put $V=\sum_{p\in\mathcal P}p^{-1}$.
Along a further subsequence the finitely many measures
\begin{equation}\label{d:pair-limit}
 \tau_{p,q}=\lim_N\frac1N
       \sum_{\substack{m\ge1\\pm,qm\in I_N}}
                     \delta_{(x_{N,pm},x_{N,qm})}\qquad(p<q)
\end{equation}
exist. They are invariant under $T^{Dp}\times T^{Dq}$ by
telescoping on the interval of eligible $m$, and their marginals
are at most $\rho/p,\rho/q$, by \eqref{d:multiples-eq}.
Restrict to $X_i\times X_i$ and normalize if the mass is positive.
Theorem~\ref{d:same-component} gives zero pairing there. Since
$F$ vanishes off $X_i$, marginal domination and Cauchy--Schwarz
therefore give
\begin{equation}\label{d:pair-approximation}
       \lim_j\int F_j(x)\overline{F_j(y)}\,d\tau_{p,q}=0.
\end{equation}

Apply Lemma~\ref{a:prime-transfer} to
$w_n=\mathbf1_{I_N}(n)F_j(x_{N,n})$ on $[1,N]$, zero elsewhere,
and $b(n)=\overline{b_N(n)}$, enlarging $C$ to at least one.
Put $A_j=\|F_j\|_{L^2(\rho)}$.
Its four quantities satisfy
\[
 \limsup_N A_N\le A_j,\qquad
 \limsup_N R_N\le A_j\sum_{p\in\mathcal P}p^{-2},\qquad
 \limsup_N D_N\le VA_j^2,
\]
by full empirical convergence and Lemma~\ref{d:multiples-marginal}
for $p^2$ and $p$. Positivity discards the interval restriction
only in these three bounds. In the off-diagonal quantity,
\[
 E_N\longrightarrow\sum_{p<q\in\mathcal P}
       \left|\int F_j(x)\overline{F_j(y)}\,d\tau_{p,q}\right|,
\]
with the cutoff of \eqref{d:pair-limit}. Consequently
\begin{align}
 cV\left|\int F_j\overline B\,d\xi\right|
 &\le CA_j\sqrt V+(C+C^2)A_j\sum_{p\in\mathcal P}p^{-2}\notag\\*
 &\quad+C^2\left(VA_j^2+2\sum_{p<q\in\mathcal P}
       \left|\int F_j(x)\overline{F_j(y)}\,d\tau_{p,q}\right|
                  \right)^{1/2}.\label{d:prime-variance}
\end{align}
First let $j\to\infty$,
using \eqref{d:empirical-domination} and
\eqref{d:pair-approximation}. This gives
\[
 cV\left|\int F\overline B\,d\xi\right|
       \le(C+C^2)\|F\|_{L^2(\rho)}
                         \left(\sqrt V+\sum_{p\in\mathcal P}p^{-2}\right).
\]
Passing to subsequences did not change $\xi$ and $\rho$. Now enlarge
$\mathcal P$, using $\sum_p1/p=\infty$ and
$\sum_p1/p^2<\infty$, to obtain zero.

For the stated $F\in L^2(\xi_X)$, apply
Lemma~\ref{d:spectral-transport} with $a=D$, $K=D/c$ from
\eqref{d:empirical-domination}, and $r=d\xi_X/d\nu$.
Each $F\mathbf1_{r\ge1/m}$ belongs to $L^2(\nu)$ and has
absolutely continuous $T$-spectrum. Apply the result just proved
and let $m\to\infty$ in $L^2(\xi_X)$. This proves
\eqref{d:ac-transfer-eq}.
\end{proof}

\paragraph{One-sided points, factors, and tags.}
At the start of each piece between resets, lift the one-sided
point to the decorated one-sided closure and fill its negative
coordinates arbitrarily. On that piece take consecutive $T^D$
iterates of the lift. The exact projection to nonnegative
coordinates recovers the array. For each fixed radius $l$, a
forbidden central word can occur only during the first
$1+\lceil l/D\rceil$ sites of a piece; their total is $o(N)$.
Thus every full limit is carried by the two-sided language space,
as required above. For two-sided points take occurrences of their
growing central words in $w$, retain the slot decorations, and
pass to a diagonal limit; this gives a two-sided lift. For a
continuous factor lift the initial point of each piece through
the factor map first. All pushforwards are on compact domains
and preserve correlations of lifted functions.

The spectral projections themselves remain functions on a one-sided
factor. To see this in an invertible extension, let $H$ be its
closed lifted $L^2$ space and $U$ its unitary shift; $UH\subseteq H$.
The subspaces $U^j(H\ominus UH)$, $j\ge0$, are mutually
orthogonal, and each of their vectors has constant spectral
density. Their closed sum is absolutely continuous. Its complement
in $H$ is $\bigcap_{j\ge0}U^jH$, a reducing subspace for $U$,
so all spectral projections remain in it. The absolutely
continuous projection of every vector in $H$ is therefore still
in $H$. This proves the claimed projection convention and
Theorem~\ref{d:ac-transfer} for the one-sided factor as well.
Finally, adding a finite tag with identity action replaces every
ergodic measure by one with a single fixed tag. The same-component
pair theorem still compares that identical tag in both marginals.
All preceding arguments are unchanged.

\subsection{The spectrum of a bounded multiplicative coordinate}
\label{d:weight-section}

\begin{theorem}\label{d:weight-spectrum}
Let $N_j\to\infty$ and let $u_j$ be multiplicative with
$\sup_{j,n}|u_j(n)|\le C$. In every ordinary empirical limit of
the shifts $S^nu_j$, averaged over $1\le n\le N_j$, the
coordinate spectral measure is the sum of an absolutely
continuous measure and a measure supported on $\mathbb Q/\mathbb Z$.
The assertion also holds on intervals $I_j\subseteq[1,N_j]$
with $\liminf|I_j|/N_j>0$, normalized by their lengths.
\end{theorem}

The results from the literature used in this subsection are listed in
Section~\ref{intro:external}.

\subsubsection{A common model and removal of a moving twist}

Begin with $C=1$, and discard a subsequence of identically zero
functions if necessary, so $u_j(1)=1$. Take pointwise limits at
every positive integer. Write
\[
 \mathbb D_X(f,\chi n^{\mathrm it})^2
   =\sum_{p\le X}\frac{1-\Re(f(p)\overline{\chi(p)}p^{-\mathrm it})}{p}.
\]
After a subsequence, either there are a fixed character $\chi$,
a fixed $C_1$, and $|t_j|\le C_1N_j$ for which
$\mathbb D_{N_j}(u_j,\chi n^{\mathrm it_j})$ stays bounded, or
the corresponding infimum tends to infinity for every fixed
$\chi,C_1$; in the latter case set $t_j=0$. Arrange
$t_j/N_j\to\tau$, and put $a_j(n)=u_j(n)n^{-\mathrm it_j}$.
Take its pointwise limit $a(n)$ as well.

For every fixed $c,C_2>0$ and every fixed one-bounded multiplicative
$b$ agreeing outside finitely many primes with a Dirichlet
character, one has
\begin{equation}\label{d:unique-twist}
 \inf_{1\le|t|\le C_2N_j}\mathbb D_{cN_j}(a_jb,n^{\mathrm it})
                                                      \longrightarrow\infty.
\end{equation}
In the nonpretending case this is the defining alternative, since
finite prime changes cost a bounded amount. In the other case,
a bounded second distance and the squared triangle inequality
would give a bounded distance between $1$ and a fixed character
times $n^{\mathrm it}$. Here for $|z|\le1$, $|v|=1$,
$|z-v|^2\le2(1-\Re(z\bar v))$; apply this to the two unit
targets at each prime. This contradicts
\cite[Lemma~C.1]{MRT}, applied to the real function $1$ at height
$\max(1,c,C_2)N_j$. Changing a cutoff by a fixed factor costs
$o(1)$ in the squared distance, by Mertens' estimate, and fixed
character-modulus primes cost only a constant.

For every $c>0$ take simultaneous limits of normalized samples
$1\le n\le cN_j$, recording height $x=n/N_j$, all residues of
$n$, and all two-sided affine-array coordinates
$a_j(dn+r),u_j(dn+r),z_j(dn+r)$, where
$z_j(n)=n^{\mathrm it_j}$, $d\ge1$, $r\in\mathbb Z$.
Use zero at nonpositive arguments. Compactness on each bounded
height range and diagonal selection first give these limits
$\eta_c$ for rational $c$. Height is uniform on $[0,c]$, and
$\eta_{c'}$ is the normalized restriction of $\eta_c$ to
$x\le c'$. Approximation therefore gives every real $c>0$.
The shift $S$ increments the affine argument by $d$ and residues
by one, leaving height fixed. It is invertible and preserves
$\eta_c$; before the limit height changes by $1/N_j$ and only
endpoints are lost. Residue coordinates have their usual uniform
distribution on every height interval, by elementary counting.
Let $A,Z$ be the coordinates of $a_j(n),z_j(n)$.

Write $\mathcal R_c$ for projection onto all rational
eigenspaces of this entire model. It is the strong limit of
the projections onto $\operatorname{Fix}(S^{l!})$; each such
projection is the strong limit of its Ces\`aro powers.
Thus $\mathcal R_c$ contracts the essential supremum, commutes
with height restriction, complex conjugation, and multiplication
by every fixed periodic function. Put $A^\circ=(1-\mathcal R)A$,
so $|A^\circ|\le2$.
Evaluation on multiples defines a pullback $J_d$ from the model
at $c$ to that at $c/d$, and counting gives
\[
 \mathbb E_{c/d}J_dF=d\,\mathbb E_c(\mathbf1_{d\mid n}F),
 \qquad J_dS^d=SJ_d,\qquad \|J_d\|_{2\to2}\le\sqrt d.
\]
These identities extend from continuous to bounded measurable
functions by equality of measures. In the projection limits
one may use $dl!$ on the domain and $l!$ on the target, so
$J_d\mathcal R_c=\mathcal R_{c/d}J_d$. Multiplicativity before
the limit, and commutation with the coprimality indicator, imply
\begin{equation}\label{d:projected-multiplicativity}
                    J_dA^\circ=a(d)A^\circ\quad\hbox{on }(n,d)=1.
\end{equation}
The function $A^\circ$ itself need not be multiplicative.

\subsubsection{Short averages and small arc masses}

In this subsection
\[
 b(n)=G(n)\,\e(\vartheta\,\omega_{\mathcal P}(n)),
\]
where $G$ is periodic with period $Q$ and $|G|\le1$, $\mathcal P$ is a finite
set of primes, $\omega_{\mathcal P}(n)$ is the number of primes in $\mathcal P$
that divide $n$, and $\vartheta\in\mathbb R$. We call $b$
\emph{character-like} if $G$ is multiplicative and agrees with a Dirichlet
character at all but finitely many primes; then $b$ is multiplicative. The
implied constants below do not depend on $G$, $Q$, $\mathcal P$, $\vartheta$,
the height $c$ or the frequency $\alpha$. Set
$L_{H,\alpha}=H^{-1}\sum_{h=1}^H\e(h\alpha)S^h$.

\begin{lemma}\label{d:short-projected}
Uniformly in $\alpha\in\mathbb T$,
\begin{equation}\label{d:short-projected-eq}
       \|L_{H,\alpha}(bA^\circ)\|_{L^2(\eta_c)}^2
                                      \ll Q^2(\log H)^{-1/100}.
\end{equation}
If $b$ is character-like, then $L_{H,0}(bA)$ has distance
$O((\log H)^{-1/4})$ in $L^2(\eta_c)$ from the space of functions of the
height alone.
\end{lemma}
\begin{proof}
The proof has four steps: the second assertion, a reduction of the first to
$G=1$, frequencies near rationals with small denominators, and the remaining
frequencies. In the first step \cite[Theorem~1.7]{MR} enters only through the
resulting mean-square bound on each band.

\emph{Frequency zero.} Let $b$ be character-like. On every band $[X,2X)$ with
$X=c'N_j$, apply \cite[Theorem~1.7]{MR} to $f_j=a_jb$,
$\rho=1/20$, $h=H$, and $\delta=(\log H)^{-1/4}$.
For sufficiently large fixed $H$, $\delta<1/1000$, and for
large $j$, $H\le\sqrt X$. If $t=t_{f_j,X}$ minimizes the
distance on $|t|\le X$ as in \cite[Definition~1.6]{MR}, its
approximant to the short average is
\[
 \left(H^{-1}\int_n^{n+H}v^{\mathrm it}\,dv\right)
       X^{-1}\sum_{X<m\le2X}f_j(m)m^{-\mathrm it}.
\]
Outside proportion
$O(H^{-\delta/15}+X^{-\delta^4/10^{16}})$ the error is at most
$\delta+C'\log\log H/\log H+(\log X)^{-\rho/36}$.
Both expressions are bounded, so the limiting mean square error
is $O((\log H)^{-1/2})$.

If $|t|\ge1$, the second factor tends to zero. Otherwise a
nonvanishing twisted mean up to either $X$ or $2X$, by the
Hal\'asz theorem \cite[p.~2, (1.2)]{Halasz}, gives bounded
distance of $f_j$ to $n^{\mathrm i(t+v)}$ for some
$|v|\le\log(2X)$. Equation~\eqref{d:unique-twist} forces
$|t+v|<1$. This is an admissible candidate for the minimizing
distance at $X$, contradicting the same equation at the
minimizer $|t|\ge1$. On a subsequence with $|t|<1$, the first
factor is $n^{\mathrm it}+O(H/X)$. Pass to limits of $t$ and
of the second factor times $N_j^{\mathrm it}$; the approximant
is then a fixed continuous function of $x$ on this closed band.
Cover $(0,c]$ by disjoint dyadic bands and sum their normalized
errors. The limiting distance to functions of height is therefore
$O((\log H)^{-1/4})$. Rational projection fixes those functions
and commutes with $b$ and $S$, giving the bound $O((\log H)^{-1/4})$ for the
norm of $L_{H,0}(bA^\circ)$.

\emph{Reduction to $G=1$.} Write $G(n)=\sum_{k<Q}\widehat G(k)\e(kn/Q)$ with
$|\widehat G(k)|\le1$. The function $\e(kn/Q)$ of the residue coordinate
satisfies $L_{H,\alpha}(\e(kn/Q)F)=\e(kn/Q)L_{H,\alpha+k/Q}(F)$. Hence
\eqref{d:short-projected-eq} follows, with the factor $Q^2$, from the case
$G=1$ at the frequencies $\alpha+k/Q$. From now on $G=1$, so $b$ is
character-like.

\emph{Major arcs.} Put $W=(\log H)^{1/10}$.
For $q\le W$, expand $\e(an/q)$ over its $q$ residue
classes. For a class $r$, put $d=(r,q)$; the character expansion
in \cite[Lemmas~18.2--18.3]{OAI}, with modulus $q/d$ and
dilation $d$, has absolute coefficient mass at most
$2^{\omega(d)}\le q$. Its normalized multiplicative summands
are one-bounded and agree with a character outside the primes
of $q$. They are periodic modulo $q^2$: at a prime of $d$,
the displayed local factors in \cite[(18.3)--(18.5)]{OAI}
only impose zero, exact, or lower-bounded valuations, with the
remaining character, on each of the finitely many valuation
classes, evaluated after removal of a fixed divisor of $d$.
Thus the total coefficient mass is at most $q^2$, and every summand times $b$
is character-like. Use the bound at frequency zero with
$H'=\lfloor H/W^2\rfloor$; since $q^2\le W^2=(\log H)^{1/5}$, it gives the
norm bound $O((\log H)^{-1/20})$ at the frequency $a/q$.
For $|\alpha-a/q|\le W/H$ the replacement of $a/q$ by $\alpha$
costs $O(WH'/H)$ in norm. Split the length-$H$ mean into
length-$H'$ blocks and a remainder. Invariance makes block
norms equal, and the remainder costs $O(H'/H)$. This proves
\eqref{d:short-projected-eq} on those arcs.

\emph{Minor arcs.} On the complement we use the following estimate. For every
one-bounded multiplicative $f$, even
varying with $Y$,
\begin{equation}\label{d:minor-short}
 \limsup_{Y\to\infty}\frac1Y\sum_{x\le Y}
 \left|H^{-1}\sum_{h=1}^Hf(x+h)\e(\alpha(x+h))\right|
                                                   \ll W^{-1/6}
\end{equation}
if $\|\alpha-a/q\|>W/H$ for all $q\le W$.
Dualize the absolute values. Up to $O(H/Y)$ the expression is
$Y^{-1}\sum_{n\le Y}f(n)\e(\alpha n)\theta(n)$ with
$|\theta|\le1$ and $|\theta(n+1)-\theta(n)|\le2/H$.
Take primes in dyadic bands $P<p\le2P$ between
$\exp(\sqrt{\log H})$ and $H^{1/4}$. Integers with no such
prime divisor have limiting density $O((\log H)^{-1/2})$ by
the Chinese remainder theorem and Mertens' estimate. Otherwise
insert the identity $\sum_{p\mid n}1/\omega(n)=1$, where
$\omega$ counts these distinct primes. Replace the term at
$n=pm$ by $f(p)f(m)/(1+\omega(m))$, at cost
$2\sum_p p^{-2}$. In one dyadic band, Cauchy--Schwarz in
$m\le Y/P$, followed by summation by parts using variation
$O(Y/H)$, bounds the squared contribution by
\begin{equation}\label{d:minor-pair-sum}
 O\left(P^{-2}\sum_{P<p,p'\le2P}
       \min\left(1,\frac{P}{H\|(p-p')\alpha\|_{\mathbb T}}\right)
                                                  \right)+o_Y(1).
\end{equation}
Use a reduced Dirichlet approximation
$\alpha=a/q+\beta_0$, $q\le\lfloor\sqrt H\rfloor$,
$|\beta_0|\le1/(q\lfloor\sqrt H\rfloor)$.
For $q\nmid(p-p')$, the distance is at least $1/(2q)$, giving
$O(H^{-1/4}/\log^2P)$ in \eqref{d:minor-pair-sum}.
If $q>W$ and $q\le\sqrt P$, the Brun--Titchmarsh interval
bound \cite[Lemma~14]{RV}, with interval length $P$ and modulus
$q$, gives $O(P/(\varphi(q)\log P))$ congruent partners per
prime; use $\varphi(q)\gg\sqrt q$. If $q>\sqrt P$, the
trivial bound $1+P/q$ is still smaller than
$O(PW^{-1/2}/\log P)$ in this range. These cases cost
$O(W^{-1/2}/\log^2P)$.
If $q\le W$, then $|\beta_0|>W/H$. For multiples of $q$
with $|p-p'|\ge P/\sqrt W$, the distance is exactly
$|(p-p')\beta_0|$ and the minimum is at most $W^{-1/2}$.
There are $O(P/(\sqrt W\log P))$ closer partners per prime,
by the same interval prime bound at modulus one on an interval
of length $2P/\sqrt W$. Its left endpoint exceeds its length
for large $W$, as required by that form of the bound. Thus the
same estimate holds. Take square roots and sum $1/\log P$
over the dyadic bands, costing $O(\log\log H)$; this proves
\eqref{d:minor-short}. Apply it to $a_jb$, $Y=cN_j$.
The squared mean is at most the absolute mean, and projection
onto the rational complement can only reduce its norm. Since
$W^{-1/6}=(\log H)^{-1/60}$, it implies
\eqref{d:short-projected-eq} on the remaining arcs.
\end{proof}

\begin{corollary}\label{d:short-arcs}
Let $V=\sum_ic_ib_iA^\circ$ be a finite combination, where the $b_i$ are as
above with periods $Q_i$, or the complex conjugate of such a combination. For
every arc $I$ of length $1/M$, $M\ge3$,
\begin{equation}\label{d:arc-mass}
 \sigma_V(I)\ll\Bigl(\sum_i|c_i|Q_i\Bigr)^2(\log M)^{-1/100}.
\end{equation}
\end{corollary}
\begin{proof}
For $3\le M<8$, use $\sigma_V(\mathbb T)\le4(\sum_i|c_i|)^2$. For $M\ge8$, let
$m$ be the midpoint of $I$ and $H=\lfloor M/4\rfloor$. For $t\in I$ every term
of $H^{-1}\sum_{h\le H}\e(h(t-m))$ has real part at least $\cos(\pi/4)$, so
$\sigma_F(I)\le2\|L_{H,-m}F\|^2$ for every $F$. Apply this to $F=b_iA^\circ$,
use Lemma~\ref{d:short-projected}, and combine the terms by the triangle
inequality for the spectral projection of $I$. Conjugation reflects the
spectral measure.
\end{proof}

\subsubsection{The divisor graph on the projected coordinate}

\begin{proposition}\label{d:projected-flatness}
For every $c>0$ and every fixed $h\ge1$,
\begin{equation}\label{d:flat-eq}
                    \mathbb E_c(\overline{A^\circ}S^hA^\circ)=0.
\end{equation}
\end{proposition}
\begin{proof}
The proof has four steps. We reduce to convergent prime defects, state the
divisor graph estimate \eqref{d:graph-input} of \cite{OAI}, bound the
uncentered graph sum from below in \eqref{d:raw-lower}, and show with
Corollary~\ref{d:short-arcs} that the centering terms are smaller.

If $\sum_p(1-|a(p)|)/p=\infty$, then $A=0$ almost surely.
For a finite prime set, multiplicativity bounds $|a_j(n)|$
by the product of $|a_j(p)|$ over its primes dividing $n$
exactly once. Its limiting mean is at most
$\prod_p(1-(1-|a(p)|)(1-1/p)/p)$ on that set. Increasing the
set makes this zero. We may therefore assume that the defect
sum converges.

Fix $h$, $1<\xi<2$ and $T_0>0$. For a graph scale $B_0\to\infty$ we use the
parameters of \cite[(10.1)--(10.6)]{OAI}:
\[
 \varepsilon=10^{-4},\quad\eta=\varepsilon/100,\quad
 \kappa=400/\eta,\quad A_0=\exp(2\kappa),\quad
 c_* =\varepsilon/100,\quad\vartheta=1/4,
\]
\[
 \mathcal C=\{p:B_0^{1-\eta}<\log p\le B_0\},\quad
 \mathcal Z=\{p:B_0^{1-\varepsilon}<\log p\le B_0^{1-\eta}\},
 \quad P_0=\exp(B_0^{1-\varepsilon}).
\]
Put $v=\sum_{p\in\mathcal C}1/p$ and
$L_0=\prod_{p\in\mathcal C}(1+A_0/p)
       \prod_{p\in\mathcal Z}(1+1/p)$.
An admissible family $\mathcal D$ consists of squarefree products
of primes in $\mathcal C\cup\mathcal Z$ with
\begin{equation}\label{d:admissible-divisors}
 d>1,\quad H<d\le\xi H,\quad1\le H\le e^{C_0B_0},\quad
                         \omega(d)\le J=\lceil C_0\log B_0\rceil.
\end{equation}
The ceiling here is the one in \cite[(10.3)]{OAI}.
For a smooth $0\le\phi\le1$ supported in $[-T_0,T_0]$ and
equal to one on $[-T_0/2,T_0/2]$, define
\[
 k_d(n)=\sum_{p\in\mathcal C,\,p\nmid d}\mathbf1_{p\mid n},\quad
 w_d(n)=\phi((k_d(n)-v)/\sqrt v),\quad
 \Gamma_d(n)=\mathbf1_{d_{\mathcal C}\mid n}
       \prod_{p\mid d,\,p\in\mathcal Z}(\mathbf1_{p\mid n}-\vartheta/p).
\]
The cutoff has the residue dependence and the lower support
condition of \cite[(10.4)]{OAI}. Proposition~10.1 of \cite{OAI} says that, for
arbitrary one-bounded sequences $F,G$ and coefficients
$|a_d|\le1$, with every graph parameter fixed before the long
average, the centered sum is $O(L_0B_0^{-1-c_*/2})$.
Consequently, on our limit model, for bounded $|F|,|G|\le2$,
\begin{equation}\label{d:graph-input}
 \left|\sum_{d\in\mathcal D}A_0^{\omega_{\mathcal C}(d)}
   \mathbb E_{c'}[\Gamma_dw_dF\,S^{hd}(w_dG)]\right|
                                      \ll L_0B_0^{-1-c_*/2}.
\end{equation}
Divide $F,G$ by two to match its stated bounds. The proposition is stated
for fixed sequences; for tests that vary with $j$, pass to cutoffs $X_j=\lfloor c'N_j\rfloor$ with
$X_{j-1}/X_j\to0$ and splice the $j$-th pair of tests into
two fixed sequences on $(X_{j-1},X_j]$. At cutoff $X_j$, the
earlier part and the final $h\max\mathcal D$ sites cost $o(1)$.
Thus the estimate for fixed sequences implies the estimate for varying
continuous tests. Approximate bounded measurable tests
in $L^2$ with the same bound; invariance and the finite divisor
sum then prove \eqref{d:graph-input} as stated.

Suppose the left side of \eqref{d:flat-eq} has modulus
$\gamma>0$. Choose $\xi$ close enough to one that
$8(\xi-1)<\gamma/8$, then $T_0$ with
$128/T_0^2<\gamma/8$. Apply \cite[Lemma~11.2]{OAI} to the
pointwise limits $\bar a,a$. They are one-bounded,
multiplicative, equal one at $1$, and have convergent prime
defects. It supplies fixed $C_0,c_0>0$ and, for all large
$B_0$, an admissible family with
\begin{equation}\label{d:divisor-mass}
 |a(d)|^2\ge1/2,\qquad
 \sum_{d\in\mathcal D}A_0^{\omega_{\mathcal C}(d)}/d
                                                   \ge c_0L_0/B_0.
\end{equation}
Use $c'=Hc$, $F=\overline{A^\circ}$, $G=A^\circ$ in
\eqref{d:graph-input}. Let $\mathcal U$ be its sum with
$\Gamma_d$ replaced by $\mathbf1_{d\mid n}$.
On multiples of $d$ its summand, before the divisor weight,
is
\[
 d^{-1}\mathbb E_{Hc/d}
       [(J_dw_d)\overline{J_dA^\circ}\,
                           S^h((J_dw_d)J_dA^\circ)].
\]
Here $J_dw_d=w_d$. Equation~\eqref{d:projected-multiplicativity}
replaces $J_dA^\circ$ by $a(d)A^\circ$ except on
$(n(n+h),d)>1$, costing at most $16J/P_0$ inside the expectation.
Residue counting gives mean $v+O(J/P_0)$ and variance at most
$v$ for $k_d$. Since $v\to\infty$, Chebyshev bounds each
failure of $w_d=1$ by $16/T_0^2$. Removing both cutoffs costs
at most $128|a(d)|^2/T_0^2$. Finally the correlation at height
$Hc/d\in[c/\xi,c]$ differs from that at $c$ by at most
$8(\xi-1)$, by normalized restriction. Rotate by the conjugate
direction of the correlation. For large $B_0$ each resulting
real part before $1/d$ is at least $\gamma/4$. Thus
\begin{equation}\label{d:raw-lower}
                              |\mathcal U|\ge(\gamma c_0/4)L_0/B_0.
\end{equation}

Expand the centering product and remove its leading term. Each
remaining term has $d=uw$, $w>1$ a product of a nonempty
subset of its $\mathcal Z$-primes, coefficient
$(-\vartheta)^{\omega(w)}/w$, and divisibility condition
$u\mid n$. Its cutoff is $w_d=w_u$. Restrict to multiples of
$u$ and use \eqref{d:projected-multiplicativity}, with total
replacement error $O(L_0J/P_0)$. For fixed $u$ put $M=H/u$;
the remaining expression is bounded by the modulus of
\begin{equation}\label{d:centering-inner}
     \sum_{M<w\le\xi M}\frac{c_w}{w}
          \langle S^{hw}V,V\rangle,
      \qquad V=w_uA^\circ\hbox{ in }\eta_{Hc/u},
\end{equation}
where $|c_w|\le1$ and only $P_0$-rough integers occur.
Any nonempty inner sum has
$P_0/\xi\le M\le e^{C_0B_0}$; also $\sum_w1/w=O(1)$ and
$\sum_uA_0^{\omega_{\mathcal C}(u)}/u\le L_0$.
Fourier inversion of $\phi$ writes
\[
 w_u(n)=\int_{\mathbb R}\widehat\phi(s)\,\e(-s\sqrt v)\,
               \e\bigl(s\,k_u(n)/\sqrt v\bigr)\,ds .
\]
The integrand is a function $b$ as in Lemma~\ref{d:short-projected} with
$Q=1$, since $k_u=\omega_{\mathcal P}$ for the primes $\mathcal P$ of
$\mathcal C$ that do not divide $u$. The proof of Corollary~\ref{d:short-arcs},
with the triangle inequality for this integral, gives \eqref{d:arc-mass} for
$V$ with the factor $\|\widehat\phi\|_1^2$, uniformly in $B_0$ and $u$.

For $Q_M(\alpha)=\sum(c_w/w)\e(hw\alpha)$,
\cite[Lemma~12.3, (12.10)]{OAI} gives
\[
                   \int_{\mathbb T}|Q_M|^4
                 \ll M^{-1}B_0^{-4+4\varepsilon}(\log B_0)^6.
\]
To transfer this integral to $\sigma_V$, convolve $|Q_M|^4$
with $2F_{2L}-F_L$, where $F_L$ is the Fej\'er kernel and
$L=\lceil10hM\rceil$. Its Fourier coefficients are one on
the support of this polynomial, and its modulus is
$O_h(M(1+M\|t\|)^{-2})$. Partition into arcs of length
$1/M$ and use \eqref{d:arc-mass} to get
\[
 \int|Q_M|^4\,d\sigma_V
           \ll M(\log M)^{-1/100}\int_{\mathbb T}|Q_M|^4.
\]
The spectral theorem and H\"older, with $\sigma_V$ of mass at
most four, bound \eqref{d:centering-inner} by
\[
 B_0^{-1+\varepsilon-(1-\varepsilon)/400}
                         (\log B_0)^{3/2}=o(B_0^{-1}).
\]
The exponent is negative beyond $-1$ because
$(1-10^{-4})/400>10^{-4}$. Summing the $u$ weights gives
$o(L_0/B_0)$ for all centering terms. Together with
\eqref{d:graph-input} this contradicts \eqref{d:raw-lower} and
proves \eqref{d:flat-eq}.
\end{proof}

\subsubsection{Restoring the twist and allowing general bounds}

In the common model at $c=1$,
\begin{equation}\label{d:phase-coordinate}
                         SZ=\exp(\mathrm i\tau/x)Z,
                         \qquad |Z|=1.
\end{equation}
For $n\ge\delta N_j$, this follows from
$t_j\log(1+1/n)=t_j/n+O_\delta(N_j^{-1})$; let $\delta\downarrow0$.
The original coordinate is $ZA$. The conditional expectation
of $\overline{A^\circ}S^hA^\circ$ given $x$ is zero, because
its integrals over every initial height interval vanish by
Proposition~\ref{d:projected-flatness}. Multiplying by
$\exp(\mathrm ih\tau/x)$ proves that $ZA^\circ$ has zero
nonzero Fourier coefficients and thus constant spectral density.
Write $\mathcal RA=\sum_{\alpha\in\mathbb Q/\mathbb Z}A_\alpha$
orthogonally. The spectral measure of $ZA_\alpha$ is the image
of $|A_\alpha|^2d\eta_1$ by
\[
                         (x,\ldots)\mapsto\alpha+\tau/(2\pi x)\pmod1.
\]
If $\tau=0$ it is an atom at $\alpha$. If $\tau\ne0$ it is
absolutely continuous: the weighted height marginal is absolutely
continuous, and on $[\delta,1]$ the map before reduction has a
Lipschitz inverse; null sets remain null after countably many
integer translates and $\delta\downarrow0$. Let $\kappa$ be Haar measure plus a finite measure with an atom at every
rational point. The vectors whose spectral measures are absolutely continuous
with respect to $\kappa$ form a closed subspace: it is the intersection of the
kernels of the spectral projections of $\kappa$-null sets. It contains $ZA^\circ$ and every $ZA_\alpha$,
hence $ZA$. This proves Theorem~\ref{d:weight-spectrum} for
one-bounded weights on initial intervals.

For a general bound $C\ge1$, define
$c_{j,p}=\max(1,\sup_{l\ge1}|u_j(p^l)|)$ and the multiplicative
one-bounded $u'_j$ by $u'_j(p^l)=u_j(p^l)/c_{j,p}$ for $l\ge1$.
Products of the $c_{j,p}$ over finite prime sets are at most
$C$, by choosing one prime power at each and using
multiplicativity; hence $\sum_p(c_{j,p}-1)\le C-1$.
Take pointwise limits $c_{j,p}\to c_p$. In
\[
                 u_j(n)=u'_j(n)\prod_{p\mid n}c_{j,p},
\]
truncating to $p\le R$ has mean error at most
$C\sum_{p>R}(c_{j,p}-1)/p\le C(C-1)/R$, by telescoping and
counting multiples. Its pointwise bound $2C$ gives a vanishing
mean-square error too. Thus in a common model the original
coordinate is the $L^2$ limit of the reduced coordinate times
$\prod_{p\le R,\,p\mid n}c_p$. These are bounded periodic
multipliers; their finite Fourier series translate spectra by
rational points and preserve the closed subspace just described.
This proves the assertion for bounded multiplicative weights
without dividing a multiplicative function by a global constant.

For intervals of limiting relative length $c>0$, positivity
bounds their probability by $c^{-1}$ times a full initial-interval
limit. Lemma~\ref{d:spectral-transport} with transformation $S$,
$a=1$, and $K=1/c$ gives the same spectral domination, proving
the last clause of Theorem~\ref{d:weight-spectrum}.

\begin{lemma}[The height and residue projection]\label{d:height-projection}
In the model at $c=1$ let $\mathcal H_0$ be the closed subspace of functions
of the height alone, and $\mathcal H$ that of functions of the height and the
residues. Then $\mathcal RA\in\mathcal H$. Suppose now that $u_j=g$ for all
$j$, where $g$ is a fixed bounded multiplicative function, and let $B$ be the
coordinate of $g$. Then
\[
 \mathcal RB=0\quad(\tau\ne0),\qquad
                         \mathcal RB\in Z\mathcal H\quad(\tau=0).
\]
The same holds in every stationary extension of the model and after
restriction to a height interval of positive length.
\end{lemma}
\begin{proof}
The second assertion of Lemma~\ref{d:short-projected} says that
the distance of the unprojected mean $L_{H,0}(bA)$ to
$\mathcal H_0$ tends to zero. The same holds for
$b(n)=\e(-an/q)$ by its finite multiplicative
decomposition, at each fixed $q$. The mean ergodic theorem
therefore puts the invariant projection of
$\e(-an/q)A$ in $\mathcal H_0$. Multiplication by
$\e(an/q)$ maps the invariant space unitarily onto
the $\e(a/q)$ eigenspace. Hence every rational
eigenprojection of $A$ belongs to $\mathcal H$, and so does
their orthogonal sum. The twist restoration above shows that
$ZA^\circ$ and, if $\tau\ne0$, also $Z\mathcal RA$ are
absolutely continuous. If $\tau=0$, $Z$ is invariant and
$\mathcal R(ZA)=Z\mathcal RA$. The periodic multipliers in
the bounded reduction commute with $\mathcal R$ and preserve
$\mathcal H$; $Z\mathcal H$ is closed because $|Z|=1$.
Finally the strong-limit description of $\mathcal R$ commutes
with pullback to an extension and with restriction to an
invariant subset of positive measure. Moving endpoints cause
no additional issue because height has a continuous marginal.
\end{proof}

\subsection{Slow logarithmic phases on arbitrary morphic factors}
\label{d:logarithmic-section}

\begin{theorem}\label{d:logphase}
For every morphic word, every fixed $D\ge1$, fixed periodic
sequence $b$, and fixed $F\in C(X_w)$, if $|t|\to\infty$
and $|t|/N\to0$, then
\begin{equation}\label{d:logphase-eq}
 \sup_{y\in X_w,\ I\subseteq[1,N]}
       \left|\sum_{n\in I}n^{\mathrm it}b(n)F(T^{Dn}y)\right|=o(N).
\end{equation}
This also holds on continuous factors and with arbitrary
admissible shifts of the initial point.
\end{theorem}

Apply the fixed recodings of Lemmas~\ref{d:erasure} and
\ref{d:cylinder-recoding}, proved in Section~\ref{sec:morphic}.
Translate an arbitrary two-sided cylinder first, and use
uniform approximation for continuous functions.
Take $q=D$ times a period of $b$. An occurrence of the sampled
factor uses positions $r=Dn+h$ with arbitrary $h$. Encode the
condition $D\mid r-h$ and the multiplier $b((r-h)/D)$ in the
numerical letters, using the finitely many $h\bmod q$.
On these positions the phase is $D^{-\mathrm it}(r-h)^{\mathrm it}$.
Thus it suffices to prove the following claim, after increasing
the scale by the fixed factor $D$ and discarding an initial
interval of relative length $\delta$.

\begin{proposition}\label{d:log-factors}
Let $0<\delta<1$ be fixed, $s=N/|t|\to\infty$, and $s/N\to0$.
Give the output letters fixed complex values of modulus at most
one. For every factor of length $H$, placed consecutively at
real positions $A,A+1,\ldots,A+H-1$ in $[\delta N,N]$,
\begin{equation}\label{d:factor-phase}
                  \sum_{r<H}v_r(A+r)^{\mathrm it}=o(N)
\end{equation}
uniformly over factors and placements.
\end{proposition}

Call such a placement admissible. We use repeatedly
\begin{equation}\label{d:phase-derivative}
 |(x^{\mathrm it})'|\le(\delta s)^{-1},\qquad
 \left|\sum_{r<H}(A+r)^{\mathrm it}\right|
                                     \ll_\delta s+H/s.
\end{equation}
The second bound follows by comparison with the integral, with
error $O_\delta(H/s)$, and its primitive
$x^{1+\mathrm it}/(1+\mathrm it)$. A uniform little-oh assertion
can be checked along arbitrary sequences of placements, passing
to further subsequences whenever necessary.

\subsubsection{Growth types and limiting profiles of complete words}

Take a power making all recurrent diagonal blocks positive.
For $U_j(a)=\pi\sigma^j(a)$, the length and letter-sum columns
are $M^ju$ and $M^jv$, where $u>0$ and $|v_a|\le u_a$.
For every source letter there are $\lambda_a\ge1$, $d_a\ge0$,
$c_a>0$, and $m_a\in\mathbb C$ such that
\begin{equation}\label{d:word-growth-type}
 L_j(a)\sim c_aj^{d_a}\lambda_a^j,
 \qquad (M^jv)_a/L_j(a)\longrightarrow m_a.
\end{equation}
To see this restrict to reachable components. The maximal Perron
value is the only eigenvalue of that modulus after powering;
a connecting path gives a positive lower bound of its
exponential order. Jordan expansion supplies the leading
polynomial and its positive coefficient. Domination by $M^ju$
bounds the degree of the letter-sum polynomial and proves the
second limit. The same holds for any fixed nonempty word,
using the largest type $(\lambda,d)$ in lexicographic order.

Call a letter polynomial if $\lambda_a=1$, exponential otherwise.
A polynomial letter has only polynomial descendants. Every
reachable recurrent block in that case is $(1)$, since a positive
integer matrix of larger size has Perron value at least two.
All remaining eigenvalues are zero, so its lengths and sums are
eventually exact polynomials. Degree-zero words stabilize after
another power, since their source tuples range over a finite set.
A recurrent polynomial letter of positive degree satisfies
\begin{equation}\label{d:polynomial-word-shape}
 \sigma(a)=v_a a w_a,\qquad
 U_j(a)=U_{j-1}(v_a)\cdots U_0(v_a)\pi(a)
                              U_0(w_a)\cdots U_{j-1}(w_a),
\end{equation}
where both side words consist of strict descendants. The difference
$L_{j+1}(a)-L_j(a)=L_j(v_a)+L_j(w_a)$ shows that their
degrees are at most $d_a-1$, with equality for at least one
nonempty side.
A transient polynomial letter reduces to a fixed finite list
$U_{j-e}(b)$ of recurrent polynomial letters: follow each branch
until its first recurrent letter, in at most $|\mathcal A|$
steps, since a transient vertex cannot recur.

For a fixed growing word $v$, with length $l_j=L_j(v)$,
define its profile measure
\[
               \rho_{j,v}=l_j^{-1}\sum_{r<l_j}U_j(v)[r]\,
                                                        \delta_{r/l_j}.
\]
These converge weakly to a measure with bounded density.
For a recurrent polynomial letter of degree $d>0$, each side
in \eqref{d:polynomial-word-shape} has at most two partial
pieces in any subinterval. Its longest constituent is
$O(j^{d-1})$. Replace complete constituents by their limiting
means from \eqref{d:word-growth-type}; discard a fixed finite
set of small indices and use a uniform bound on the remaining
mean errors. This gives error $o(j^d)$ uniformly over subintervals.
The side proportions have limits by polynomial summation, so
the profile is constant on each of at most two limiting intervals.
Transient letters and fixed concatenations follow by their
limiting length proportions.
For an exponential letter, decompose into words of level $j-r$
with fixed $r$. Every piece's relative length and relative sum has a limit.
Only pieces of the same growth type can have nonzero limiting
proportion, and their maximum is at most $C_a\lambda_a^{-r}$,
with $C_a$ independent of $r$. Replacing a continuous test by
its left-endpoint value on each piece costs its modulus of
continuity at $2C_a\lambda_a^{-r}$ in the upper limit.
Let $r\to\infty$ to obtain a Cauchy limit. Finally
$|\int f\,d\rho|\le\int|f|$ follows from the unit-spaced
Riemann sums, proving a density bounded by one.
Profile convergence is uniform on the family
$\exp(\mathrm iyx)$ for $y$ in a fixed compact interval, by a
finite net and the uniform total-variation bound.

\subsubsection{Ordered lists of polynomial words}

\begin{lemma}\label{d:ordered-lists}
Let $v$ be a fixed polynomial word of degree $d$, with
$l_i=L_i(v)\sim ci^d$. Suppose that every fixed complete word
of degree at most $d$ has phase sum $o(L_i)$ whenever
$L_i/s\to\infty$, uniformly in admissible placements.
Let $V$ concatenate $U_i(v)$ for successive indices from $a$
to $b$ or from $b$ to $a$, and let $H=|V|$.
Its phase sum is $o(H)$ if either $a=0$ and $H/s\to\infty$,
or $H\ge\epsilon N$ for a fixed $\epsilon>0$.
\end{lemma}
\begin{proof}
For $d=0$, all but a fixed initial list are repetitions of the
same bounded word. On each residue modulo its length use
\eqref{d:phase-derivative}, after scaling by that length, to
get $O(1+s+H/s)=o(H)$. Suppose $d>0$. Necessarily $b\to\infty$.
If $K=b-a+1$ is bounded, pass to a fixed $K$; each piece has
length comparable to $H\gg s$, and the hypothesis applies.
Otherwise take $K\to\infty$ and limits
$a/b\to\alpha\in[0,1]$, $b^d/s\to L\in[0,\infty]$.
Uniformly $H\asymp Kb^d$, since at least half the indices
are at least $b/2$, or all are.

If $L=0$, all pieces have length $o(s)$. Replacing their letters
by their piece means costs at most
$2\sum_i l_i^2/(\delta s)=o(H)$, by the zero sum of the
differences and the derivative bound. Replace these means by
their common limit, discarding finitely many small indices;
then apply \eqref{d:phase-derivative} to the whole interval.
If $L=\infty$, indices $i\ge\xi b$ have $l_i/s\to\infty$
uniformly for fixed $\xi>0$. The hypothesis applies there.
The lower indices total $O(\xi^{d+1}b^{d+1}+1)$; if present,
$K\ge b/2$, so their relative cost is $O(\xi^{d+1})+o(1)$.
Let $\xi\downarrow0$.

For $0<L<\infty$, number pieces in their concatenation order by
$k<K$, write their indices $i_k$ and starts $A_k$, and take
$A_0/N\to X\in[\delta,1]$, $H/N\to Y$. For $u\in[0,1]$ set
\[
 z(u)=\alpha+(1-\alpha)u\quad\hbox{or}\quad1-(1-\alpha)u,
 \quad B(u)=cLz(u)^d,
 \quad E(u)=X+Y\frac{\int_0^uB}{\int_0^1B}.
\]
The eventual polynomial formula and uniform partial Riemann
sums give $l_{i_k}/s=B(k/K)+o(1)$ and
$A_k/N=E(k/K)+o(1)$ uniformly, with
$H/(Ks)\to\int_0^1B$. Fix the sign $\varepsilon$ of $t$.
For $\Theta_k=t\log A_k$, Taylor's formula gives
\[
       \Theta_{k+1}-\Theta_k
                =\varepsilon B(k/K)/E(k/K)+o(1)=:\omega(k/K)+o(1).
\]
The Taylor remainder is $O_\delta(s/N)$. On a piece the relative phase at
offset $r$ is $\exp(\mathrm i\omega(k/K)r/l_{i_k})+o(1)$.
Using the limiting profile $\rho$ of $v$, the full sum divided
by $Ks$ is
\begin{equation}\label{d:ordered-phase-average}
 K^{-1}\sum_{k<K}\exp(\mathrm i\Theta_k)F(k/K)+o(1),
 \qquad F(u)=B(u)\int_0^1\exp(\mathrm i\omega(u)x)\,d\rho(x).
\end{equation}
The convergence is uniform on the compact frequency range;
the finitely many small-index pieces have vanishing relative
weight, and $F$ is continuous.

The resonance equation $\omega(u)\in2\pi\mathbb Z$ holds on
only a finite set. If $\alpha<1$, $B$ has positive degree $d$;
$E$ has degree $d+1$ when $Y>0$ and is a positive constant
when $Y=0$, so $B/E$ is nonconstant. If $\alpha=1$, the
alternative $a=0$ is impossible, hence $Y\ge\epsilon$;
$B$ is a positive constant and $E$ is nonconstant linear.
Since $\omega$ is bounded, only finitely many integers can
occur, and each level equation is a nonzero polynomial equation.
Average \eqref{d:ordered-phase-average} over its first $J$
translates. Endpoints cost $O(J/K)$; the increment formula and
uniform continuity give upper limit at most
\[
 \int_0^1|F(u)|\left|J^{-1}\sum_{j=0}^{J-1}
                                      e^{\mathrm ij\omega(u)}\right|du.
\]
Take $J\to\infty$ and use dominated convergence away from the
finite resonance set. This proves the lemma.
\end{proof}

\begin{proposition}\label{d:polynomial-phase}
For every polynomial word $v$, its complete $U_i(v)$ has phase
sum $o(L_i(v))$ when $L_i(v)/s\to\infty$. Every contiguous
factor of these words has phase sum $o(N)$ uniformly in its
level, factor, and admissible placement.
\end{proposition}
\begin{proof}
Induct on degree. Bounded words are immediate. For a recurrent
letter of degree $d>0$, each side of full order $i^d$ in
\eqref{d:polynomial-word-shape} is an initial ordered list
of lower-degree words. Lemma~\ref{d:ordered-lists}, by induction,
gives $o(i^d)$ if $i^d/s\to\infty$; smaller sides and the
central word cost $o(i^d)$. Transient letters and fixed words
are finite concatenations and follow by retaining their
maximal-order pieces.
For a factor in a recurrent letter there are at most two
partial side lists and a bounded middle. Each partial list
contains consecutive full pieces and at most two cut pieces.
The cut pieces are factors of lower-degree words and are
covered by induction. Pass to a limit of the total length of
the full list divided by $N$. At zero use the trivial bound;
at a positive limit use the second clause of
Lemma~\ref{d:ordered-lists}, by induction. Transient letters
and fixed words need only finitely many such estimates.
\end{proof}

\subsubsection{Exponential words and arbitrarily high boundary paths}

\begin{lemma}\label{d:exponential-phase}
For each exponential letter $a$, if $L_j(a)/s\to\infty$,
its complete word has phase sum $o(L_j(a))$, uniformly in
admissible placements.
\end{lemma}
\begin{proof}
Choose $K>1$ so that for every edge of equal exponential type
$a\to b$, $L_k(a)/L_{k-1}(b)<K$ at all large $k$.
Fix $R>1$. Split each exponential tile longer than $KRs$;
keep exponential children of length in $[Rs,KRs]$, split
larger ones, and discard all others, including polynomial
children of any length. At large $s$ this stops above level zero.
The discarded relative length tends to zero at fixed $R$.
At level $k$ the number of parents of type $a$ is at most the
original length divided by $L_k(a)$, by disjointness. An edge
to a smaller exponential rate or a polynomial child therefore
costs a tail of the convergent series
\[
                  \sum_{k:L_k(a)>KRs}L_{k-1}(b)/L_k(a)=o(1).
\]
Equal-type children cannot be discarded by the choice of $K$.
For equal exponential rate but lower polynomial degree, discard
only when $L_k(a)>KRs$ and $L_{k-1}(b)<Rs$. These conditions
give $k=\log_\lambda s+O_R(\log\log s)$, with upper error
$O_R(1)$, and the length ratio is $O(1/k)$. Their total is
$O_R(\log\log s/\log s)$. There are finitely many edges.

A kept tile of length $l$ and start $A$ has
\[
 (A+r)^{\mathrm it}=A^{\mathrm it}
         \exp(\mathrm i(tl/A)r/l)+O_{R,K,\delta}(s/N).
\]
Its frequency has modulus between $R$ and $KR/\delta$, and
all kept levels tend to infinity uniformly. The profile
convergence therefore bounds the upper normalized sum by
\[
 \max_{b\ {\rm exponential}}\sup_{|y|\ge R}
                           \left|\int_0^1e^{\mathrm iyx}\,d\rho_b(x)\right|.
\]
This tends to zero with $R$ by the Riemann--Lebesgue lemma,
since the profiles have bounded densities and form a finite list.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{d:log-factors}]
Take one more power so the maps to first and last exponential
children are idempotent. Every exponential letter has such a
child; polynomial letters have none, so the maps for a power
are their powers. Finite self-maps have a common idempotent power.
Embed the factor in an arbitrarily high substituted word and
descend while a single child contains it. A polynomial child
is handled by Proposition~\ref{d:polynomial-phase}, and level
zero is bounded. At the first split there are boundedly many
complete children and at most a prefix and suffix. Complete
polynomial children are already handled; complete exponential
ones of positive relative length use
Lemma~\ref{d:exponential-phase}, and those of vanishing relative
length use the trivial bound.

For a prefix, descend along the child containing its last
position, keeping all preceding siblings in full. For a suffix
use the first position and later siblings. Stop at a polynomial
path child and use Proposition~\ref{d:polynomial-phase}, or
at level zero. Choose $k_0=\lceil C\log N\rceil$ so that
every exponential tile of level at least $k_0$ has length
greater than $N$. At these high levels no complete exponential
sibling can be kept. The exponential path therefore follows
the first exponential child for a prefix, and the last for a
suffix. After at most one step its letter is fixed by
idempotence. Apart from one initial and one possible final
step, the full siblings shed along this arbitrarily long path
are $U_i(v)$ for consecutive levels $i$, with one fixed
polynomial word $v$, in their increasing or decreasing order.
If this list has positive limiting proportion of $N$, use
Lemma~\ref{d:ordered-lists} and
Proposition~\ref{d:polynomial-phase}; otherwise its cost is
trivial. The finitely many exceptional polynomial siblings
are covered by the same proposition.

Below level $k_0$, the total length of all complete polynomial
siblings is $O((1+\log N)^{d+1})=o(N)$ for the maximal
polynomial degree. For each exponential type, successive
length ratios tend to a number greater than one. Thus all
complete exponential siblings of length at most $\epsilon N$
total $O(\epsilon N+1)$, by a geometric sum, with bounded
multiplicity per level. The others number at most $1/\epsilon$
per path, since they are disjoint, and each gives $o(N)$
uniformly at fixed $\epsilon$ by
Lemma~\ref{d:exponential-phase}. Let $\epsilon\downarrow0$.
This proves the proposition for both boundary paths and hence
the factor. The reduction before the proposition, followed by
$\delta\downarrow0$, proves Theorem~\ref{d:logphase}.
\end{proof}

\subsection{The rational pairing and completion of the fixed-weight theorem}
\label{d:completion}

\begin{proposition}\label{d:rational-pairing}
Let $g$ be fixed, bounded, multiplicative, and satisfy
\eqref{eq:main-aperiodicity}. For joint empirical limits on intervals
$I_j\subseteq[1,N_j]$ of positive lower relative length of
\[
                         (T^{Dn}y_j,S^n\bar g),\qquad y_j\in X_w,
\]
the rational spectral projection $\mathcal RB$ of the weight
coordinate is orthogonal to every $L^2$ function of the system
variable.
\end{proposition}
\begin{proof}
Pass to limiting interval endpoints divided by $N_j$ and to
a common extension of the joint model and the model of
Lemma~\ref{d:height-projection}. The given limit is a factor
of its restriction to the resulting height interval.
If $\tau\ne0$, Lemma~\ref{d:height-projection} gives
$\mathcal RB=0$. Otherwise pass to a further subsequence with
either $|t_j|\to\infty$ or $t_j\to t\in\mathbb R$.

In the first case $|t_j|/N_j\to0$. The span of
$Z\mathbf1_{x\in J}\mathbf1_{n\equiv a\pmod q}$ is dense in
$Z\mathcal H$. For a cylinder $F$ of the system variable,
its pairing with this vector is the limit of
\[
 |I_j|^{-1}\sum_{\substack{n\in I_j,\ n/N_j\in J\\n\equiv a\pmod q}}
                         n^{-\mathrm it_j}F(T^{Dn}y_j).
\]
It vanishes by Theorem~\ref{d:logphase}. The height indicators have null
boundaries and residue tests are clopen. Uniform approximation
then gives the result for continuous $F$, and density in its
marginal $L^2$ gives all functions. Since
$\mathcal RB\in Z\mathcal H$, this proves the required pairing.

In the other case take also $N_j^{\mathrm it_j}\to z$.
Uniformly away from height zero, $Z=zx^{\mathrm it}$ in the
limit, so $\mathcal RB\in\mathcal H$. But $B$ is orthogonal
to every $\mathbf1_{x\in J}\mathbf1_{n\equiv a\pmod q}$,
by \eqref{eq:main-aperiodicity} and subtraction of prefixes; prefixes
of length $o(N_j)$ are harmless by boundedness.
Thus $B\perp\mathcal H$. Since
$\mathcal H\subseteq\operatorname{ran}\mathcal R$, its
rational projection is also orthogonal to $\mathcal H$ and
lies in it, hence is zero. This proves the proposition.
\end{proof}

The scope of the two conclusions is recorded in
Remark~\ref{d:scope}.

\section{Proofs for substitution spectra}
\label{e:appendix}

This appendix proves Theorem~\ref{master:E}. Section~\ref{e:analytic} proves
the periodic test for a strict moment, and Section~\ref{e:pisot-periods} finds
a point that passes it for every irreducible Pisot matrix.
Section~\ref{e:quantitative} derives estimates for all levels from the strict
moment at one level, and Section~\ref{e:factor} applies them to words.
Section~\ref{e:binary-proof} treats the remaining substitutions on two
letters, and Section~\ref{e:algorithm} describes the algorithm.

\subsection{Conventions and statements}
\label{e:conventions}

We use the notation of Section~\ref{sec:spectral} with
$\mathcal A=\{1,\ldots,d\}$. In \cite{BS,S} the incidence matrix has count
columns, so it is $M^{\mathsf t}$, and the exponentials have the opposite sign.
The Fourier matrix there is $B(-z)$, with the same order of the products. The
substitution $z\mapsto-z$ does not change Haar integrals. If $\chi$ is the
top Lyapunov exponent of $B_n$, that of the normalized product
$\theta^{-n/2}B_n$ is $\chi-\tfrac12\log\theta$.

Let $\pi$ be a nontrivial word output with length column
$u=(|\pi(i)|)_i$. If $M^b$ is positive, then $\pi\sigma^b$ has the positive
length column $M^bu$. It defines the same system $X_\pi$, because by
primitivity every word of an earlier iterate occurs in every sufficiently late
one. Whenever positive output lengths are needed, we replace $\pi$ by
$\pi\sigma^b$.

\begin{theorem}[Irreducible Pisot substitutions]\label{e:pisot}
Let $\sigma$ be an irreducible Pisot substitution. Then
\eqref{eq:main-torus-moment} holds, and for every nontrivial word output $\pi$ the
assertions \textup{(i)--(iii)} of Theorem~\ref{master:E} hold. In particular,
every invariant probability on $X_\pi$ has purely singular spectrum.
\end{theorem}

\begin{theorem}[Every primitive binary substitution]\label{e:binary}
For every primitive substitution on two letters, including those with
reducible incidence polynomial, all conclusions of Theorem~\ref{e:pisot} hold.
Moreover, \eqref{eq:main-binary-line} holds for every positive integral
column $u$. Consequently
\[
 \limsup_{n\to\infty}\frac1n\log\|B_n(z)\|
       \le\tfrac12\log\theta-\epsilon_T
       \quad\text{for Haar-almost every }z,
\]
and the same bound with $\epsilon_u$ holds on each fixed positive integral line
$z=tu$, for almost every $t$.
\end{theorem}

If the characteristic polynomial of a binary substitution is reducible, the
map $z\mapsto Mz$ on $\mathbb T^2$ can be nonergodic or noninvertible. The upper
exponent in Theorem~\ref{e:binary} is then a function of $z$.

\subsection{A test at one periodic point}
\label{e:analytic}

Throughout this subsection the characteristic polynomial of $M$ is irreducible
over $\mathbb Q$ and has no root of modulus one. Write its roots as
$\alpha_1=\theta,\alpha_2,\ldots,\alpha_d$, and put
\[
 S=\{i:|\alpha_i|<1\},\qquad U=\{i:|\alpha_i|>1\}.
\]
The roots are distinct and nonzero. None is a root of unity.
Nor can a quotient of distinct roots be a root of unity: an
automorphism taking its denominator to $\theta$ would produce a
second root of modulus $\theta$, contrary to strict Perron
dominance. Every nonzero rational column or row is cyclic for
$M$, because the field $\mathbb Q[M]$ acts irreducibly in
dimension $d$.

\begin{theorem}[Finite periodic test]\label{e:period-test}
Suppose $M^qz_*=z_*$ on $\mathbb T^d$, where $q\ge1$, and
\begin{equation}
 |\nu|\prod_{i\in S}|\alpha_i|^{qa_i}
       \prod_{i\in U}|\alpha_i|^{-qb_i}\ne\theta^{q/2}
 \quad
 \left(
 \begin{array}{c}
 a\in\mathbb N_0^S,\ b\in\mathbb N_0^U,\\[-2pt]
 \nu\in\operatorname{spec}B_q(z_*)
 \end{array}\right).
 \label{e:test}
\end{equation}
Then for some integer $h\ge1$,
\begin{equation}
             \theta^{-h/2}\int_{\mathbb T^d}
                       \|B_h(z)\|_{\rm F}\,dz<1.
 \label{e:finite-gap}
\end{equation}
\end{theorem}

The test consists of finitely many comparisons. Set
\[
 \rho=\max\bigl(\{|\alpha_i|:i\in S\}
                     \cup\{|\alpha_i|^{-1}:i\in U\}\bigr)<1.
\]
The expression on the left of \eqref{e:test}, at total degree $k$,
is at most $\theta^q\rho^{qk}$.
Here $|\nu|\le\theta^q$, because $|B_q|\le M^q$ entrywise; use the maximum norm
weighted by a positive right Perron vector. For all sufficiently large $k$ the
expression is smaller than $\theta^{q/2}$.

We prove the theorem by contradiction. Suppose that \eqref{e:finite-gap} fails
for every $h$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Averages of the matrices $B_nB_n^*$ and $B_n^*B_n$ have limit densities
$H$ and $K$ with an invariance property, and the overlap
$\tr(K(M^nz)B_n(z)H(z)B_n(z)^*)$ equals $c\theta^n$ with a constant $c>0$
(Lemma~\ref{e:overlap-lemma}).
\item $H$ and $K$ are Gram matrices of functions that are entire along the
unstable and the stable directions (Lemma~\ref{e:gram}).
\item Taylor expansion at $z_*$ turns the overlap into the norms
$\|OL^nI\|_{\rm HS}$ for one bounded operator $L$. By \eqref{e:test} no
diagonal entry of $L$ has modulus one, and then these norms cannot be constant
(Lemma~\ref{e:operator}).
\end{enumerate}

\paragraph{Limits of the Gram matrices.}
Let $P$ be the average over the fibers of $M$:
\[
 PF(z)=|\det M|^{-1}\sum_{Mw=z}F(w).
\]
It preserves Haar integrals. On the character with integral row
frequency $k$, it returns the character with frequency $kM^{-1}$
if this row is integral, and returns zero otherwise.
Every frequency in $B_n$ has the form
\begin{equation}
                k=\sum_{j=0}^{n-1}p_jM^j,
 \label{e:prefix}
\end{equation}
where $p_j$ belongs to one fixed finite set of prefix count rows.
Different prefixes of the same word $\sigma^n(i)$ have different frequencies,
because they have different lengths. Parseval therefore gives
\begin{equation}
 \theta^{-n}\int_{\mathbb T^d}\|B_n\|_{\rm F}^2
 =\theta^{-n}\sum_i|\sigma^n(i)|\le C_0.
 \label{e:parseval}
\end{equation}
Define the positive matrix functions
\[
 H_n=\theta^{-n}P^n(B_nB_n^*),\qquad
 K_n=\theta^{-n}B_n^*B_n.
\]
They have uniformly bounded trace integrals, and
\[
 H_{n+1}=\theta^{-1}P(BH_nB^*),\qquad
 K_{n+1}=\theta^{-1}B^*(K_n\circ M)B.
\]
Choose one common weakly convergent subsequence of their Ces\`aro
mean measures. Let $H,K$ be the densities of the absolutely
continuous parts of the two limits.
The two transformations are weakly continuous on matrix measures, so the limits
are fixed points. The transformations also preserve absolute continuity and
singularity, because images and preimages of null sets under the finite
covering $z\mapsto Mz$ are null sets and multiplication by a continuous matrix
function preserves both properties. Taking absolutely continuous parts
gives
\begin{equation}
           \theta H=P(BHB^*),\qquad
           \theta K=B^*(K\circ M)B
           \quad\text{almost everywhere}.
 \label{e:invariant}
\end{equation}

\begin{lemma}[Nonzero overlap]\label{e:overlap-lemma}
If \eqref{e:finite-gap} fails at every length, there is $c>0$ such
that, outside one null set, for every $n\ge1$,
\begin{equation}
 \tr\!\left(K(M^nz)B_n(z)H(z)B_n(z)^*\right)=c\theta^n .
 \label{e:overlap}
\end{equation}
\end{lemma}

\begin{proof}
Concavity of the square root on the fibers and
$B_{n+j}(w)=B_j(M^nw)B_n(w)$ give
\[
 \int\sqrt{\tr(H_nK_j)}
 \ge \theta^{-(n+j)/2}\int\|B_{n+j}\|_{\rm F}\ge1.
\]
To pass to the limit in $n$ and $j$ we use the following fact. If nonnegative
densities $g_m$ converge as measures to
$\mu$, whose absolutely continuous density is $g$, then
\begin{equation}
                  \limsup_m\int\sqrt{g_m}\le\int\sqrt g .
 \label{e:hellinger}
\end{equation}
Choose translated dyadic partitions with $\mu$-null boundaries.
At a fixed mesh, Cauchy--Schwarz bounds the upper limit by
$\sum_Q\sqrt{|Q|\mu(Q)}$.
The absolutely continuous contribution tends to $\int\sqrt g$:
cube averages converge in $L^1$, and
$|\sqrt x-\sqrt y|\le\sqrt{|x-y|}$.
For the singular part choose a compact null set carrying all but
mass $\eta$. Cubes meeting that compact set have total volume
tending to zero, while the remaining mass contributes at most
$\sqrt\eta$. Let the mesh and then $\eta$ tend to zero.

For fixed $j$, average in $n$, use concavity, and apply
\eqref{e:hellinger} to the scalar measures obtained by pairing
with the continuous function $K_j$. This gives
$\int\sqrt{\tr(HK_j)}\ge1$.
Average next in $j$. To pass this second limit, approximate $H$
in $L^1$ by a continuous positive matrix function $H'$, for example its
Fej\'er convolution. For every positive integrable $D$,
the error is bounded by
\[
 \int\sqrt{\|H-H'\|\,\tr D}
 \le\left(\int\|H-H'\|\int\tr D\right)^{1/2}.
\]
The second factor is bounded uniformly for the Ces\`aro means of
$K_j$ and for $K$. Apply \eqref{e:hellinger} with $H'$, and
then let $H'\to H$. Hence
$\int\sqrt{\tr(HK)}\ge1$.

Put $g=\tr(HK)$. Cycling traces in \eqref{e:invariant} gives
$Pg=g$. Although $g$ need not initially be integrable,
$\sqrt g$ is integrable by Cauchy--Schwarz on the two traces.
Jensen gives $P\sqrt g\le\sqrt g$; their integrals are equal.
Equality on almost every fiber implies
$g\circ M=g$.
The torus map is ergodic: if $f\circ M=f$ and $f\in L^2$,
then $\widehat f(kM^j)=\widehat f(k)$.
For $k\ne0$ these rows are distinct, since no eigenvalue of
$M$ is a root of unity. Bessel's inequality makes their
common coefficient zero. Apply this to $g/(1+g)$.
Thus $g=c>0$ almost everywhere.
Iteration of the second identity in \eqref{e:invariant} proves
\eqref{e:overlap}; a countable union of null sets handles all $n$.
\end{proof}

\paragraph{Gram factors.}
Use the real splitting $\mathbb R^d=E_s\oplus E_u$, complexified
when taking Taylor series. By \eqref{e:prefix}, the stable
restrictions of all frequencies of $B_n$, and their unstable
restrictions composed with $M_u^{-n}$, are bounded uniformly in
$n$. This follows from the two convergent geometric series.

\begin{lemma}[Complementary Gram factors]\label{e:gram}
In a bounded product chart $z_*+s+x$, with $s\in E_s$ and
$x\in E_u$, there are a separable Hilbert space $\mathcal V$
and measurable families of entire functions
\[
 A_s(x):\mathcal V\longrightarrow\mathbb C^d,\qquad
 D_u(y):\mathbb C^d\longrightarrow\mathcal V
\]
such that, for almost every pair of real coordinates,
\[
 H(z_*+s+x)=A_s(x)A_s(x)^*,\qquad
 K(z_*+y+u)=D_u(y)^*D_u(y).
\]
Their Taylor series converge absolutely in Hilbert--Schmidt norm
on every bounded complex polydisk.
\end{lemma}

\begin{proof}
Expand
\[
 B_n(v+M_u^{-n}x)=\sum_bX_{n,b}(v)x^b,\qquad
 B_n(v+y)=\sum_aY_{n,a}(v)y^a .
\]
Choose $R\ge1$ bounding $2\pi$ times each coordinate of the
two restricted frequency families. Taylor's formula and Parseval
give
\[
 \theta^{-n}\int\|X_{n,b}\|_{\rm F}^2
 \le C_0R^{2|b|}/(b!)^2,\qquad
 \theta^{-n}\int\|Y_{n,a}\|_{\rm F}^2
 \le C_0R^{2|a|}/(a!)^2 .
\]
Form the positive block measures with densities
\[
 \theta^{-n}P^n(X_{n,b}X_{n,b'}^*),\qquad
 \theta^{-n}Y_{n,a}^*Y_{n,a'}.
\]
Their diagonal masses have the displayed bounds; the total
variation of an off-diagonal entry is bounded by the geometric
mean of the corresponding diagonal masses.
Refine the preceding Ces\`aro subsequence diagonally so that all
entries converge weakly. Positivity on every finite principal
block survives. The zero-index blocks are the measures defining
$H,K$.

For real $x$, the first block series with coefficients
$x^b x^{b'}$ equals $H_n(z+x)$: translation of an inverse
point by $M_u^{-n}x$ identifies the two fibers.
The second series equals $K_n(z+y)$.
The factorial bounds give absolute summability in total variation
uniformly on bounded argument sets. Consequently these identities
pass to the weak limits and to their absolutely continuous
densities. The singular terms are supported on the countable
union of the null supports of their coefficient measures.
Denote the density blocks by $h_{bb'}(z),k_{aa'}(z)$.

A positive semidefinite matrix with countably many rows has a Gram
factorization in $\ell^2(\mathbb N)$ that depends measurably on the matrix:
enumerate the indices and perform successive Cholesky steps. Divide a residual column by the positive square
root of its diagonal; when that diagonal is zero, every entry
in the residual column is zero by the two-by-two principal
minors. Each fixed row uses finitely many steps, its squared
norm is its diagonal, and every operation is measurable.
Apply this construction to the combined coefficient and matrix
indices. It gives
\[
 h_{bb'}=A_bA_{b'}^*,\qquad k_{aa'}=D_a^*D_{a'} .
\]
The $L^1$ norms of $\|A_b\|_{\rm HS}$ and
$\|D_a\|_{\rm HS}$ are at most
$\sqrt{C_0}R^{|b|}/b!$ and
$\sqrt{C_0}R^{|a|}/a!$, respectively.
Tonelli's theorem at each positive integral radius gives
absolute entire convergence almost everywhere.

For each fixed real translation, the resulting Gram products
equal $H(z+x)$ and $K(z+y)$ almost everywhere in $z$.
Fubini gives these identities for almost every point--translation
pair. Write $z=z_*+s+x_0$ and make the nonsingular change of
variables from $(s,x_0,x)$ to $(z,x-x_0)$.
One may fix a single $x_0$ valid for almost every $(s,x)$ and
set
\[
 A_s(x)=\sum_b A_b(z_*+s+x_0)(x-x_0)^b .
\]
The analogous choice in the stable variable gives $D_u$.
Translation preserves entire convergence on bounded polydisks.
\end{proof}

\begin{lemma}[A finite expanding part and a contracting complement]
\label{e:operator}
Let $\mathcal H=\mathcal X\oplus\mathcal Y$ be an orthogonal
Hilbert sum, $\dim\mathcal X<\infty$, and
$L=\left(\begin{smallmatrix}A&B\\ C&D\end{smallmatrix}\right)$.
Suppose $0<\kappa<1/6$ and
\[
 \|Ax\|\ge(1+3\kappa)\|x\|,\qquad
 \|D\|\le1-3\kappa,\qquad
 \|B\|,\|C\|\le\kappa .
\]
If $I:\mathcal V\to\mathcal H$ is a Hilbert--Schmidt map and
$O:\mathcal H\to\mathcal V$ is bounded, then
$\|OL^nI\|_{\rm HS}$ cannot be one fixed positive constant
for every $n\ge1$.
\end{lemma}

\begin{proof}
The two graph transforms
\[
 \Phi(P)=(C+DP)(A+BP)^{-1},\qquad
 \Psi(Q)=(A-QC)^{-1}(QD-B)
\]
map the respective closed unit balls into the ball of radius
$r_0=(1-2\kappa)/(1+2\kappa)<1$.
Their differences factor as
\[
 (D-\Phi(P_2)B)(P_1-P_2)(A+BP_1)^{-1}
\]
and
\[
 (A-Q_1C)^{-1}(Q_1-Q_2)(D+C\Psi(Q_2)).
\]
Both transforms are therefore contractions with constant at most
$r_0$. Their fixed points give an invertible coordinate map
$(x,y)\mapsto(x+Qy,Px+y)$, whose difference from the identity
has norm at most $r_0$. In these coordinates
\[
              L=F\oplus G,\qquad
 \|Fx\|\ge(1+2\kappa)\|x\|,\qquad
 \|G\|\le1-2\kappa .
\]
The contribution through $G^n$ tends to zero in
Hilbert--Schmidt norm, because $\|OG^nI\|_{\rm HS}\le\|O\|\|G\|^n\|I\|_{\rm HS}$.
If the total norms stay bounded, the same is true of
$O_+F^nI_+$. Every scalar input--output coefficient of this
finite-dimensional contribution is an exponential polynomial
whose bases have modulus greater than one.
A bounded such sequence is identically zero: divide by the
largest modulus to the power $n$ and the largest polynomial
power of $n$, multiply by the inverse phase of one of the
remaining bases, and take Ces\`aro means. Distinct unit phases
average to zero. Repeat to remove every coefficient.
Thus $O_+F^nI_+=0$ for every $n$, and the total norms tend to
zero. The case $\mathcal X=\{0\}$ uses only the contracting
argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e:period-test}]
Assume that \eqref{e:finite-gap} fails at every length.
Use eigenvector coordinates for the complexified base spaces,
respecting their real forms, and write
\[
 S_0=M_s^q,\quad U_0=M_u^q,\quad
 s_a=\prod_{i\in S}\alpha_i^{qa_i},\quad
 u_b=\prod_{i\in U}\alpha_i^{-qb_i}.
\]
For an invertible matrix $J$, expand
\[
 \theta^{-q/2}J^{-1}B_q(z_*+rt+rx)J
                  =\sum_{a,b}B^{[r]}_{ab}t^ax^b.
\]
For fixed $J$, the sum of the norms of the positive-degree
coefficients is $O(r)$, since $B_q$ is a finite sum of
exponentials. On
$\mathcal H=\ell^2(\mathbb N_0^S\times\mathbb N_0^U;\mathbb C^d)$
define
\begin{equation}
 (Lg)_{a,b}
 =s_au_b\sum_{\substack{c\in\mathbb N_0^S\\ e\le b}}
                     B^{[r]}_{ce}g_{a+c,b-e}.
 \label{e:transfer}
\end{equation}
Every shift in this sum has norm at most one, so $L$ is bounded.
Its diagonal comparison has entries
$s_au_b\theta^{-q/2}\nu_i$.
By \eqref{e:test} none has modulus one, and their moduli tend
uniformly to zero with $|a|+|b|$.
Choose $\kappa>0$, with $\kappa<1/6$, so that each modulus
is at most $1-4\kappa$ or at least $1+4\kappa$, with only
finitely many in the latter class.
Scale the Jordan chains to choose $J$ making the constant
matrix within $\kappa/2$ of its diagonal comparison, and then
choose $r>0$ making the remaining coefficient sum at most
$\kappa/2$.
The finitely many large coordinates and their complement
satisfy Lemma~\ref{e:operator}.

Choose real $t_0\in E_s,x_0\in E_u$, with coordinate maximum
norm below $1/2$, and expand the factors from
Lemma~\ref{e:gram}:
\[
 J^{-1}A_{rt_0}(rx)=\sum_bA_bx^b,\qquad
 D_{rx_0}(rt)J=\sum_aD_at^a.
\]
Define
\[
 (Iv)_{a,b}=t_0^aA_bv,\qquad
 Og=\sum_{a,b}D_ax_0^bg_{a,b}.
\]
These maps are Hilbert--Schmidt by entire Taylor convergence
and the geometric sums in $t_0,x_0$.
For an array $g_{a,b}=t^ah_b$, \eqref{e:transfer} gives
$(S_0t)^a\widehat h_b$, where
\[
 \widehat h(x)=
 \theta^{-q/2}J^{-1}B_q(z_*+rt+rU_0^{-1}x)J
                      h(U_0^{-1}x).
\]
Induction consequently gives the exact identity
\[
 OL^nI=\theta^{-qn/2}D_{rx_0}(rS_0^nt_0)
 B_{qn}(z_*+rt_0+rU_0^{-n}x_0)
 A_{rt_0}(rU_0^{-n}x_0).
\]
For every $n$, both endpoint maps of $(t_0,x_0)$ are
nonsingular real affine maps. We may choose one pair for which
both Gram identities and \eqref{e:overlap} hold simultaneously
for all $n$, by deleting a countable union of null sets.
Squaring the Hilbert--Schmidt norm and cycling the finite
trace now gives
$\|OL^nI\|_{\rm HS}^2=c>0$ for every $n$.
This contradicts Lemma~\ref{e:operator}.
\end{proof}

\subsection{A point that passes the test}
\label{e:pisot-periods}

For $|\det M|\ge2$ the point $z_*=0$ passes the test by
Lemma~\ref{e:nonunit-zero-test}. For Pisot units we look for $z_*$ among the
points of large prime order. The matrix $M$ permutes these points, so an
average over all of them controls the eigenvalues at one of them.

\begin{lemma}[Spectral radii at torsion points]
\label{e:radius}\label{e:orbits}
Suppose that $|\det M|=1$. Let $j\ge1$, put $S_j=\sum_i|\sigma^j(i)|$, and let
$\ell$ be a prime that is larger than every $|\sigma^j(i)|$. There are a point
$z_*\ne0$ in $\mathbb T^d$ with $\ell z_*=0$ and an integer $Q\ge1$ such that
$M^{jQ}z_*=z_*$ and
\[
        |\nu|^2\le(1+2S_j)^Q
        \qquad(\nu\in\operatorname{spec}B_{jQ}(z_*)).
\]
\end{lemma}
\begin{proof}
Let $Z$ be the set of all $z\ne0$ with $\ell z=0$. It has $\ell^d-1$ elements.
Since $M$ is invertible modulo $\ell$, it permutes $Z$. Let $Q$ be the order
of the permutation $z\mapsto M^jz$ of $Z$.

An entry of $B_j$ is a sum of characters $\e(kz)$ over the count rows $k$ of
certain prefixes of one word $\sigma^j(i)$. The difference of two such rows is
the count row of a nonempty word of length less than $\ell$, so it is not
divisible by $\ell$. Orthogonality of characters on the group
$Z\cup\{0\}$ therefore gives
\[
 \sum_{z\in Z}\|B_j(z)\|_{\rm F}^2
 \le\sum_{z\in Z\cup\{0\}}\|B_j(z)\|_{\rm F}^2=\ell^dS_j\le2|Z|S_j.
\]
For $z\in Z$ put $f(z)=\prod_{0\le i<Q}\|B_j(M^{ij}z)\|_{\rm F}^2$. Each
$M^{ij}$ permutes $Z$. By the inequality between the geometric and the
arithmetic mean,
\[
 \prod_{z\in Z}f(z)=\prod_{z\in Z}\|B_j(z)\|_{\rm F}^{2Q}
 \le\left(\frac1{|Z|}\sum_{z\in Z}\|B_j(z)\|_{\rm F}^2\right)^{Q|Z|}
 \le(2S_j)^{Q|Z|}.
\]
Hence $f(z_*)\le(2S_j)^Q$ for some $z_*\in Z$. Every eigenvalue of
$B_{jQ}(z_*)=B_j(M^{(Q-1)j}z_*)\cdots B_j(z_*)$ is at most
$f(z_*)^{1/2}$ in modulus.
\end{proof}

\begin{proposition}[A periodic witness for every irreducible Pisot matrix]
\label{e:pisot-witness}
Every irreducible Pisot substitution satisfies \eqref{e:finite-gap}.
\end{proposition}

\begin{proof}
No root of the characteristic polynomial has modulus one. If $\theta$ is not a
unit, irreducibility gives $|\det M|\ge2$, and Lemma~\ref{e:nonunit-zero-test}
and Theorem~\ref{e:period-test} give the assertion.

Let $\theta$ be a unit. We choose $j$ and $\ell$ in Lemma~\ref{e:radius} such
that the point $z_*$ passes the test with $q=jQ$. With $C_0$ from
\eqref{e:parseval} and $\rho<1$ from the remark after
Theorem~\ref{e:period-test}, choose $j$ with $(1+2C_0)\rho^{2j}<1$. Then
$1+2S_j\le(1+2C_0)\theta^j$, so every eigenvalue $\nu$ of $B_q(z_*)$ satisfies
\[
        \rho^{q}|\nu|\le\bigl((1+2C_0)\rho^{2j}\theta^j\bigr)^{Q/2}
        <\theta^{q/2}.
\]
A product in \eqref{e:test} with $(a,b)\ne(0,0)$ is at most $\rho^q|\nu|$.
Hence the test can fail only if $|\nu|=\theta^{q/2}$ for an eigenvalue $\nu$.

Let $F$ be the splitting field of the minimal polynomial of $\theta$. Choose
the prime $\ell$ so large that
$F\cap\mathbb Q(\zeta_\ell)=\mathbb Q$. This excludes only finitely many
primes: $F$ has finitely many subfields, and
$\mathbb Q(\zeta_\ell)\cap\mathbb Q(\zeta_{\ell'})=\mathbb Q$ for
$\ell\ne\ell'$. Put $K=\mathbb Q(\zeta_\ell)$. Both fields are normal over
$\mathbb Q$, so they are linearly disjoint and $[K(\theta):K]=d$.

The entries of $B_q(z_*)$ lie in $K$. By \eqref{eq:main-telescoping-column} the
column $R(z_*)$, which is nonzero, is an eigenvector of $B_q(z_*)$ with
eigenvalue one. The other eigenvalues are roots of a polynomial of degree
$d-1$ over $K$. An eigenvalue with $|\nu|=\theta^{q/2}$ is different from one
and satisfies $\nu\overline\nu=\theta^q$, so it has degree at least $d$ over
$K$ by Proposition~\ref{e:degree}. This is a contradiction. Thus $z_*$ passes
the test, and Theorem~\ref{e:period-test} gives \eqref{e:finite-gap}.
\end{proof}

\begin{remark}[The point zero]\label{e:small-tests}
For the Fibonacci substitution the roots are $\theta$ and $-\theta^{-1}$, so
every product in the test at $z_*=0$ is an integral power of $\theta$, and the
test is passed. For the Tribonacci substitution $a\mapsto ab$, $b\mapsto ac$,
$c\mapsto a$ the test fails at $z_*=0$, because the other two roots have
modulus $\theta^{-1/2}$ and $\theta\cdot\theta^{-1/2}=\theta^{1/2}$. The fixed
point $z_*=(1,0,1)^{\mathsf t}/2$ passes: by Table~\ref{e:finite-check-table}
all eigenvalues of $B(z_*)$ have modulus one, below $\theta^{1/2}$.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Exact finite diagnostics. In the last three rows
$v=(1,2)^{\mathsf t}$, $w=(1,-1)^{\mathsf t}$,
$u=(1,1)^{\mathsf t}$ and $3u=2v+w$.}
\label{e:finite-check-table}
\begin{tabular}{@{}p{.18\textwidth}p{.34\textwidth}p{.41\textwidth}@{}}
\toprule
Case & Data & Exact identity\\
\midrule
Fibonacci & $a\mapsto ab,\ b\mapsto a$ & $\det(XI-M)=X^2-X-1$\\
Tribonacci & $a\mapsto ab,\ b\mapsto ac,\ c\mapsto a$ &
$z_*=(1,0,1)^{\mathsf t}/2$ is fixed;
$\det(XI-B(z_*))=(X-1)(X^2+1)$\\
Neutral $+1$ & $M=\left(\begin{smallmatrix}2&1\\2&3\end{smallmatrix}\right)$ &
$Mv=4v$, $Mw=w$\\
Neutral $-1$ & $M=\left(\begin{smallmatrix}0&1\\2&1\end{smallmatrix}\right)$ &
$Mv=2v$, $Mw=-w$\\
Rank one & $M=\left(\begin{smallmatrix}1&1\\2&2\end{smallmatrix}\right)$ &
$Mv=3v$, $Mw=0$, $Mu=2v$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{e:finite-check-table} is computed by the script
\texttt{spectral\_tables.py}. Its last three rows give examples for the cases
of Section~\ref{e:binary-proof} in which the second eigenvalue is $1$, $-1$
or $0$.

\subsection{From one strict moment to all levels}
\label{e:quantitative}

In this subsection the characteristic polynomial of $M$ is irreducible, and
\eqref{e:finite-gap} holds for the integer $h$. Choose a real trigonometric
polynomial $G$ such that
\begin{equation}
 G(z)\ge\theta^{-h/2}\|B_h(z)\|_{\rm F},\qquad
            0<a:=\int G\le a_0<1 .
 \label{e:majorant}
\end{equation}
Such a $G$ exists, because every continuous function is a uniform limit of
trigonometric polynomials. Let $\Gamma$ be the set of frequencies of $G$. All
savings below are explicit in terms of $h$, $\Gamma$ and $a_0$.

\begin{proposition}[Amplification on the full torus]
\label{e:torus-amplification}
Let $v$ be a positive right Perron column. If $\Gamma\ne\{0\}$,
put
\[
 c=\min_{k\in\Gamma\setminus\{0\}}|kv|>0,\qquad
 C=\max_{k\in\Gamma}|kv|,
\]
and choose $g_T\ge1$ with
$\theta^{hg_T}>1+C/c$. If $G$ is constant, set $g_T=1$.
Then
\begin{equation}
 \int\|B_n\|_{\rm F}\le
 C_2\theta^{n/2}e^{-\epsilon_T n},\qquad
 \epsilon_T=\frac{-\log a_0}{h(2g_T-1)} .
 \label{e:explicit-torus}
\end{equation}
\end{proposition}

\begin{proof}
No nonzero rational row $k$ satisfies $kv=0$, since otherwise all rows $kM^j$
would annihilate $v$, whereas they span the row space.
In a sum $\sum_jk_jM^{hg_Tj}$, $k_j\in\Gamma$, evaluation
on $v$ makes the last nonzero term dominate the sum of all
earlier terms, since
\[
       c>\frac C{\theta^{hg_T}-1}.
\]
Thus the sum vanishes only when every $k_j=0$.
Right multiplication by a fixed nonsingular $M^{hb}$ does
not change this property. Character orthogonality gives
\[
        \int\prod_{j<m}G(M^{h(b+g_Tj)}z)\,dz=a^m .
\]
Set $R_n=\theta^{-n/2}\|B_n\|_{\rm F}$.
The cocycle identity and submultiplicativity give
$R_{hJ}\le\prod_{j<J}G(M^{hj}z)$.
H\"older across the $g_T$ residue classes yields
$\int R_{hJ}^{1/g_T}\le a^{J/g_T}$.
For $p=1/g_T$, interpolation with \eqref{e:parseval} gives
\[
 \int R\le
 \left(\int R^p\right)^{1/(2-p)}
 \left(\int R^2\right)^{(1-p)/(2-p)} .
\]
Consequently $\int R_{hJ}\le C_1a^{J/(2g_T-1)}$.
At most $h-1$ remaining matrix factors have a fixed
uniform norm bound; this proves \eqref{e:explicit-torus}.
\end{proof}

By Markov's inequality the set where
$\|B_n\|_{\rm F}>\theta^{n/2}e^{-\eta n}$ has measure
$O(e^{-(\epsilon_T-\eta)n})$ for each $\eta<\epsilon_T$. The Borel--Cantelli
lemma, applied to a sequence $\eta\uparrow\epsilon_T$, gives
\[
 \limsup_n n^{-1}\log\|B_n(z)\|_{\rm F}
 \le\tfrac12\log\theta-\epsilon_T
 \quad\text{for Haar-almost every }z .
\]
This says nothing about an individual line, which is a null set. Word outputs
need the following separate estimate.

\begin{proposition}[Estimates on a positive integral line]
\label{e:line}
Let $u$ be a positive integral column. There is an
integer $g\ge1$ such that, with $p=1/g$,
\begin{equation}
 \int_{\mathbb T}
 \left(\theta^{-(j-i)/2}
        \|B_{j-i}(tM^iu)\|\right)^p\,dt
 \le C_3\exp\left(-\frac{-\log a_0}{hg}(j-i)\right)
 \quad(0\le i\le j).
 \label{e:line-pmoment}
\end{equation}
In particular \eqref{eq:main-binary-line} holds for $u$.
Define
\[
 \gamma=\min\left(\frac{-\log a_0}{2h},
                         \frac{\log\theta}{4}\right),\qquad
 \tau=\frac{\gamma}{8},\qquad
 \delta_0=\frac{\tau}{2g}.
\]
For every $K\ge1$, outside a Borel set of measure at most
$C e^{-\delta_0K}$,
\begin{equation}
 \|B_{j-i}(tM^iu)\|
 \le e^{\tau K}
       e^{(\frac12\log\theta-\gamma)(j-i)}
       \qquad(0\le i\le j\le K).
 \label{e:subproducts}
\end{equation}
The constants do not depend on $i,j,K$.
\end{proposition}

\begin{proof}
Perron--Frobenius and irreducibility give, for every
$k\in\Gamma\setminus\{0\}$,
\[
 kM^{hj}u=A_u(kv)\theta^{hj}
               +O_{k,u}(\theta_2^{hj}),\qquad
 A_u>0,\quad\theta_2<\theta .
\]
For the finite set of frequencies, choose $j_0,c_-,c_+>0$
such that
\begin{equation}
 c_-\theta^{hj}\le|kM^{hj}u|\le c_+\theta^{hj}
                  \qquad(j\ge j_0).
 \label{e:line-growth}
\end{equation}
Choose $g$ with $\theta^{hg}>1+c_+/c_-$.
Let $J$ be a finite set of levels $j\ge j_0$ in one class modulo $g$. In a sum
of frequencies from these levels the last nonzero term is larger than the sum
of the others. Expansion into characters therefore gives
\begin{equation}
              \int_{\mathbb T}\prod_{j\in J}
                      G(tM^{hj}u)\,dt=a^{|J|}.
 \label{e:line-product}
\end{equation}
Divide a level interval $[i,j)$ into blocks of length $h$ that begin at
multiples of $h$. At most $2h$ factors at the ends and at most $j_0$ early
blocks are left over; their norms are bounded.
H\"older's inequality for the $g$ classes and
\eqref{e:line-product} give \eqref{e:line-pmoment}.
If $G$ is constant the same argument uses $g=1,j_0=0$.

The frequencies $p(V)u$ of the prefixes $V$ of a word are strictly increasing,
because $u$ is positive. Thus the bound \eqref{e:parseval} also holds for
integration over $t$. Interpolation as in the preceding proof with \eqref{e:line-pmoment}, and
$\|A\|_{\rm F}\le\sqrt d\,\|A\|$, give a first
moment with saving $(-\log a_0)/(h(2g-1))$.

Finally apply Markov to \eqref{e:line-pmoment} at the threshold
in \eqref{e:subproducts}.
For a fixed $[i,j)$ the failure probability is at most
$C_3e^{-\tau K/g}$, since
$\gamma\le(-\log a_0)/(2h)$.
There are at most $(K+1)^2$ level intervals, and the factor $2$ in the
definition of $\delta_0$ absorbs this number.
\end{proof}

After increasing $j_0$ one may take $c_-=A_uc/2$ and $c_+=3A_uC/2$, with $c,C$
from Proposition~\ref{e:torus-amplification}. Then every $g$ with
$\theta^{hg}>1+3C/c$ works, for all columns $u$; only $j_0$ and the constants
depend on $u$.

\subsection{Words and maximal moments}
\label{e:factor}\label{e:maximal-moments}

By \eqref{e:subproducts}, the hypothesis of Proposition~\ref{e:word-transfer}
holds with $c=\delta_0$, $a=\tau=\gamma/8$ and
$\omega=\tfrac12\log\theta-\gamma\ge\tfrac14\log\theta$. Since
$a+\omega=\tfrac12\log\theta-\tfrac78\gamma$, we may choose
\begin{equation}
 \epsilon_\pi=\frac{\gamma}{2\log\theta},\qquad
 \delta_\pi=
 \min\left(\frac12,\frac{\delta_0}{2\log\theta}\right).
 \label{e:pisot-savings}
\end{equation}

\begin{theorem}[Moments below order two]
\label{e:maximal-strict}
Suppose that \eqref{eq:main-word-exception} holds with positive $\epsilon_\pi,\delta_\pi$ for
a word output $\pi$ of a primitive substitution. Then \eqref{eq:main-word-moment}
holds for every $0<s<2$.
\end{theorem}

\begin{proof}
The integral over $\mathbb T\setminus E_H$ is at most
$C_{\pi,l}^sH^{s/2-s\epsilon_\pi}$. On $E_H$, H\"older's inequality and
Corollary~\ref{e:maximal-second-sharp} give
\[
 \int_{E_H}A_{H,l}^s
 \le |E_H|^{1-s/2}\left(\int_{\mathbb T} A_{H,l}^2\right)^{s/2}
 \ll_{\pi,l,s}H^{s/2-(1-s/2)\delta_\pi}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{e:pisot}]
Proposition~\ref{e:pisot-witness} gives \eqref{e:finite-gap}. The torus moment
is Proposition~\ref{e:torus-amplification}. Propositions~\ref{e:line}
and~\ref{e:word-transfer} give (i), with the exponents
\eqref{e:pisot-savings}, Theorem~\ref{e:maximal-strict} gives (ii), and
Proposition~\ref{e:carrier} gives (iii). Since $D_\pi$ has dimension less than
one, it is a null set, so all spectral measures are singular.
\end{proof}

\subsection{The remaining substitutions on two letters}
\label{e:binary-proof}

In this subsection $\sigma$ is a primitive substitution on the alphabet
$\{a,b\}$. Its incidence matrix has two different real eigenvalues, and the
second one is smaller in modulus than the Perron root. The proof of
Theorem~\ref{e:binary} has three steps.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The mean of $\log|\det B|$ is smaller than one half of the logarithm of
the Perron root, on the torus or on the circles parallel to the Perron
direction. The margin is uniform over these circles.
\item Outside a small set, this bounds all products of consecutive values of
$\det B$ along the cocycle.
\item The invariant column $R$ makes the cocycle triangular, so the bounds
pass from the determinant to the matrices.
\end{enumerate}

\begin{lemma}[Strict inequality for the logarithmic mean]
\label{e:scalar}
Let $A$ be an expanding integral matrix, and let $D,h_0$
be trigonometric polynomials with $h_0\ge0$ and
$h_0\not\equiv0$.
Suppose that $\lambda>1$ and
\[
 \int h_0(z)\prod_{j<n}|D(A^jz)|^2\,dz\le C\lambda^n
                         \qquad(n\ge1).
\]
Suppose also that every vertex coefficient of $D$, that is, every coefficient
at a vertex of the convex hull of its frequencies, has modulus at most
$\kappa$, where $\kappa^2<\lambda$. Then
\[
                    \int\log|D|<\tfrac12\log\lambda ,
\]
where the left side may be $-\infty$.
\end{lemma}

\begin{proof}
We may assume that $D\not\equiv0$. The logarithm of the modulus of a nonzero
trigonometric polynomial is integrable; this follows from Jensen's formula by
integrating one variable at a time.

\emph{A fixed point.} Let $P$ be the average over the fibers of $z\mapsto Az$,
and define
\[
 \mathcal Lh=\lambda^{-1}P(|D|^2h),\qquad
 h_n=\mathcal L^nh_0
    =\lambda^{-n}P^n\left(h_0\prod_{j<n}|D\circ A^j|^2\right).
\]
The last equality follows from $P((g\circ A)h)=gPh$. By assumption the
nonnegative functions $h_n$ have bounded integrals. The frequencies of $h_n$
are integral rows of the form
\[
             kA^{-n}+\sum_{j<n}k_jA^{j-n}
\]
with $k,k_j$ in fixed finite sets. They are bounded, because
$\sum_{j\ge1}\|A^{-j}\|<\infty$. Hence all $h_n$ lie in one finite-dimensional
space of trigonometric polynomials, and their coefficients are bounded by
their integrals. A subsequence of the Ces\`aro means of $(h_n)$ converges
uniformly to a trigonometric polynomial $h\ge0$ with $\mathcal Lh=h$.

\emph{The case of equality.} Suppose that the assertion fails. Then Jensen's
inequality gives
\[
 \int h_n\ge
 \exp\left(\int\log h_0+
             n\left(2\int\log|D|-\log\lambda\right)\right)
 \ge \exp\int\log h_0>0 ,
\]
so $h\not\equiv0$. From $\lambda h=P(|D|^2h)$ and Jensen's inequality on the
fibers we get
\[
 \log h\ge P(2\log|D|+\log h-\log\lambda).
\]
The integral of the right side is at least that of the left side, and both
are finite, so equality holds almost everywhere. Since the logarithm is
strictly concave, $|D|^2h$ is constant on almost every fiber. By continuity
\begin{equation}
                       |D(z)|^2h(z)=\lambda h(Az)
                       \quad\text{for all }z.
 \label{e:scalar-equality}
\end{equation}

\emph{Contradiction.} Let $\kappa_h>0$ be the largest modulus of a vertex
coefficient of $h$. The map $k\mapsto kA$ carries the corresponding vertex to a
vertex of the right side of \eqref{e:scalar-equality}, with a coefficient of
modulus $\lambda\kappa_h$. Choose a linear functional whose maximum over the
frequencies of $h(Az)$ is attained only at this vertex. After a small
perturbation its maximum is also attained at a single frequency of each of
$D$, $\overline D$ and $h$. The coefficient of the left side at the same
vertex is then a product of three vertex coefficients. Its modulus is at most
$\kappa^2\kappa_h<\lambda\kappa_h$, a contradiction.
\end{proof}

\begin{lemma}[A uniform margin on families of circles]
\label{e:uniform-fibres}
Let $\lambda>1$ and $m\ge1$, let $Y$ be a compact space, and fix a
finite set $\Gamma\subset\mathbb Z^m$. For $y\in Y$ let
\[
 D_y(x)=\sum_{k\in\Gamma}c_k(y)\e(kx)
                       \qquad(x\in\mathbb T^m)
\]
with continuous functions $c_k\colon Y\to\mathbb C$. If
$\int_{\mathbb T^m}\log|D_y|<\tfrac12\log\lambda$ for every
$y\in Y$, then there are $J\ge1$ and $\gamma>0$ such that
\[
 \int_{\mathbb T^m}\log\max(|D_y|,e^{-J})
          \le\tfrac12\log\lambda-3\gamma
                         \quad\text{for every }y\in Y .
\]
\end{lemma}

\begin{proof}
Since $\Gamma$ is finite, $(x,y)\mapsto D_y(x)$ is continuous on
$\mathbb T^m\times Y$. For fixed $J$ the integral on the left is therefore a
continuous function of $y$. As $J\to\infty$ it decreases to
$\int\log|D_y|<\tfrac12\log\lambda$. The open sets on which it is smaller than
$\tfrac12\log\lambda$ increase with $J$ and cover $Y$, so one of them is $Y$.
For this $J$ the maximum over $Y$ is smaller than $\tfrac12\log\lambda$.
\end{proof}

\paragraph{Step 1: the mean of the logarithm.}
We replace $\sigma$ by a power $\sigma^{n_0}$ whose Perron root
$\lambda=\theta^{n_0}$ is larger than $4$, with $n_0$ even if the second
eigenvalue is $-1$. Until the proof of Theorem~\ref{e:binary} below,
$\sigma,M,B$ belong to this power. Let $D=\det B$, and let $\beta$ be the
second eigenvalue of $M$, so $\beta\ne-1$. To obtain
\eqref{eq:main-binary-determinant}, take the determinant of the matrix with the
columns $B_n(z)(1,0)^{\mathsf t}$ and $B_n(z)R(z)=R(M^nz)$, and use
$P_{UV,a}(z)=P_{U,a}(z)+\e(p(U)z)P_{V,a}(z)$.

\emph{The torus for $|\beta|>1$.} We apply Lemma~\ref{e:scalar} on
$\mathbb T^2$ with $A=M$ and $h_0=|1-\e(z_b)|^2$. The frequencies in each
$P_{V,a}$ are distinct, so \eqref{eq:main-binary-determinant} and Parseval's identity bound
the integral in the lemma by $C\lambda^n$. For $n=1$ the coefficients on the
right of \eqref{eq:main-binary-determinant} are $0$, $1$ or $-1$. Given a vertex of the
frequencies of $D$, choose a linear functional that is maximal only there and
does not vanish at the frequency $(0,1)$ of $\e(z_b)$. The corresponding extreme
coefficient on the left of \eqref{eq:main-binary-determinant} is the vertex coefficient of
$D$, up to sign. Hence $\kappa=1$ is admissible, and
\begin{equation}
                     \int_{\mathbb T^2}\log|D|
                            <\tfrac12\log\lambda .
 \label{e:binary-full-gap}
\end{equation}

\emph{Circles in the Perron direction.} Suppose that $Mv=\lambda v$ for a
positive integral column $v$ and that $Mw=w$ for an integral column $w$, which
may be zero. On the circle $\{vx+wy:x\in\mathbb T\}$ with fixed
$y\in\mathbb T$ the map $z\mapsto Mz$ is $x\mapsto\lambda x$. We apply
Lemma~\ref{e:scalar} to $D_y(x)=D(vx+wy)$ and
$h_0(x)=|1-\e(v_bx+w_by)|^2\not\equiv0$. The frequencies $p(V)v$ of the prefixes
$V$ of a word are strictly increasing, so Parseval's identity again bounds the
integral by $C\lambda^n$, uniformly in $y$. For $n=1$ each of the two words
contributes at most one term to a frequency on the right of
\eqref{eq:main-binary-determinant}, so the coefficients have modulus at most two. The two
extreme coefficients of the left side are those of $D_y$, up to factors of
modulus one. Hence $\kappa=2$ is admissible, since $\lambda>4$. The frequencies
of $D_y$ lie in a fixed finite set, and its coefficients are trigonometric
polynomials in $y$. Lemma~\ref{e:uniform-fibres} with $Y=\mathbb T$ gives one
margin for all $y$.

\emph{The torus in the other cases.} If the characteristic polynomial of $M$ is
irreducible, then $\beta\notin\{0,1\}$, and $\sigma$ is irreducible Pisot if
$|\beta|<1$. This case is covered by Theorem~\ref{e:pisot}. If the polynomial is
reducible, then $\beta$ is an integer. So the cases $\beta=1$ and $\beta=0$
remain.
\begin{itemize}
\item If $\beta=1$, choose integral eigenvectors $v>0$ and $w$. The map
$(x,y)\mapsto vx+wy$ is a finite covering of $\mathbb T^2$ and maps Haar
measure to Haar measure. Uniform bounds on the circles give bounds on the
torus.
\item If $\beta=0$, write $M=vr$ with a positive integral column $v$ with
coprime entries and an integral row $r$. The image of Haar measure under $M$ is
Haar measure on the circle $\{vx\}$. We use this circle, with $w=0$, after one
step of the cocycle, whose matrix factor is bounded.
\end{itemize}

\emph{Lines.} Let $u$ be a positive integral column.
\begin{itemize}
\item If $|\beta|>1$ and $u$ is not a multiple of a Perron vector, we use
\eqref{e:binary-full-gap}. No nonzero integral row $k$ satisfies $kM^ju=0$ for
all large $j$: if $\lambda$ is irrational, then the coordinates of the Perron
vector $v$ have an irrational ratio and $kv\ne0$, and if both eigenvalues are
integers, then $k$ does not annihilate both eigenvectors.
\item If $|\beta|>1$ and $u$ is a multiple of a Perron vector, we use the
circle $\{vx\}$, with $w=0$.
\item If $\beta=1$, there are $d',L\in\mathbb N$ and an integral column $w'$
with
\begin{equation}
 d'u=Lv+w',\qquad Mw'=w',
 \qquad
 tM^ju=vL\lambda^jt'+w't'\quad(t=d't').
 \label{e:neutral-line}
\end{equation}
Here $L>0$, because $u$ and the left Perron vector are positive. We use the
circles for $w'$.
\item If $\beta=0$, then $Mu=Lv$ with $L\in\mathbb N$, and we use the circle
$\{vx\}$ after one step.
\end{itemize}

\paragraph{Step 2: products of determinants.}
Put $z_j=M^jz$ on the torus and $z_j=tM^ju$ on a line. We claim that there is
$0<\gamma<\tfrac14\log\lambda$ such that for every $\eta>0$ there are constants
$C_\eta,c_\eta>0$ with the following property. For every $K\ge1$, outside a set
of measure at most $C_\eta e^{-c_\eta K}$,
\begin{equation}
 \prod_{j=i}^{k-1}|D(z_j)|
 \le C_\eta e^{\eta K}
             e^{(\frac12\log\lambda-\gamma)(k-i)}
           \qquad(0\le i\le k\le K).
 \label{e:binary-scalar-products}
\end{equation}

\emph{A majorant.} Where Step 1 uses the torus, there is a real trigonometric
polynomial $Q\ge\log|D|$ with $\int Q\le\tfrac12\log\lambda-2\gamma$. Where it
uses circles, there is a real trigonometric polynomial $Q$ on $\mathbb T^2$ with
\[
 Q(x,y)\ge\log|D(vx+wy)|,\qquad
 \int_{\mathbb T}Q(x,y)\,dx
            \le\tfrac12\log\lambda-2\gamma
                      \quad\text{for every }y .
\]
To see this, truncate the logarithm at $-J$ by Lemma~\ref{e:uniform-fibres}, with
a one-point space $Y$ in the case of the torus. The truncated function is
continuous. Approximate it uniformly within $\gamma/2$ by a real trigonometric
polynomial, and add $\gamma/2$.

\emph{Lacunary sums.} Write $Q$ as the sum of its mean, in the variable $x$ in
the case of circles, and of finitely many pairs of conjugate terms. At level
$j$ a pair contributes $X_j=2\operatorname{Re}(c\,\e(n_j\,\cdot\,))$ with the
following frequencies $n_j$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Base & Function & Frequency\\
\midrule
torus, $|\beta|>1$ & $\e(kM^jz)$ & $kM^j$, $k\ne0$\\
line, $|\beta|>1$ & $\e(kM^ju\,t)$ & $kM^ju$, $k\ne0$\\
circles, $y$ fixed & $\e(k_1\lambda^jx+k_2y)$ & $k_1\lambda^j$, $k_1\ne0$\\
line \eqref{e:neutral-line} & $\e((k_1L\lambda^j+k_2)t')$ &
$k_1L\lambda^j+k_2$, $k_1\ne0$\\
\bottomrule
\end{tabular}
\end{center}
In all cases there are $j_0,g$, independent of $K$, with
\[
                  \|n_{j+g}\|\ge3\|n_j\|>0
                  \qquad(j\ge j_0).
\]
For the first two lines, expand $k$ and $u$ in eigenvectors of $M$; the
largest eigenvalue that occurs has modulus larger than one.

Let $J$ be a set of levels in $[j_0,K]$ in one residue class modulo $g$. The
largest frequency in a nonempty signed sum of the $n_j$, $j\in J$, has a larger
norm than the sum of the others. Hence every nonconstant term in a product
$\prod_{j\in J}(1+\alpha_j+\beta_jX_j)$ with constants $\alpha_j,\beta_j$ has
integral zero. Let $R\ge1$ be at least the number of pairs, and let
$U\ge\max(1,2|c|)$ for all coefficients $c$. Given $\eta>0$, put
\[
 \nu=\frac{\eta}{Rg},\qquad
 s=\min\left(U^{-1},\frac{\nu}{eU^2}\right)>0 .
\]
Since $e^x\le1+x+\tfrac e2x^2$ for $|x|\le1$, we get
\[
 \int\exp\left(s\sum_{j\in J}X_j\right)
 \le\int\prod_{j\in J}
              \left(1+sX_j+\tfrac e2 s^2U^2\right)
 \le \exp(s\nu K/2).
\]
Thus the set where the sum of the $X_j$ exceeds $\nu K$ has measure
at most $e^{-s\nu K/2}$. There are at most $Rg(K+1)^2$ choices of a pair, a
residue class and an interval of levels, and the levels below $j_0$ cost a
constant factor. This proves \eqref{e:binary-scalar-products} with
$c_\eta=s\nu/4$. On circles the bound is uniform in $y$. On the line
\eqref{e:neutral-line} it holds first for $t'$; the map $t'\mapsto d't'$
preserves Haar measure, so it also holds for $t$.

\paragraph{Step 3: products of matrices.}
Remove also the sets
\[
            |1-\e((z_j)_a)|<e^{-\eta K}
                         \qquad(0\le j\le K).
\]
Their measures add up to $O((K+1)e^{-\eta K})$, because $(z_j)_a$ is uniformly
distributed: on a line and on the circles its frequency is a nonzero integer,
and on the torus with $\beta\ne0$ it is a nonzero integral character. For
$\beta=0$ we omit the first level.

Let $R_j$ have the columns $R(z_j)$ and $(0,1)^{\mathsf t}$. Outside the removed
sets $\|R_j\|\le C$, $\|R_j^{-1}\|\le Ce^{\eta K}$, and
\[
 R_{j+1}^{-1}B(z_j)R_j
       =\begin{pmatrix}1&c_j\\0&d_j\end{pmatrix},\qquad
 |c_j|\le Ce^{\eta K},\qquad
 d_j=D(z_j)
       \frac{1-\e((z_j)_a)}{1-\e((z_{j+1})_a)} .
\]
The product of the $d_j$ over $[i,k)$ telescopes up to the factors $D(z_j)$. With
$\omega=\tfrac12\log\lambda-\gamma>0$, it is at most
$Ce^{2\eta K+\omega(k-i)}$ by \eqref{e:binary-scalar-products}. The upper right
entry of the product of the triangular matrices is
\[
                  \sum_{j=i}^{k-1}
                       c_j\prod_{l=i}^{j-1}d_l ,
\]
which is at most $Ce^{3\eta K+\omega(k-i)}$. Conjugating back we obtain
\begin{equation}
 \|B(z_{k-1})\cdots B(z_i)\|
       \le Ce^{4\eta K+\omega(k-i)}
                  \qquad(0\le i\le k\le K)
 \label{e:binary-matrix-products}
\end{equation}
outside a set of measure $O(e^{-cK})$ with $c=\min(c_\eta,\eta/2)$.

\begin{proof}[Proof of Theorem~\ref{e:binary}]
If $\sigma$ is irreducible Pisot, the assertion
follows from Theorem~\ref{e:pisot} and
Proposition~\ref{e:line}.
In every other case we use \eqref{e:binary-matrix-products} with a fixed
$0<\eta<\gamma/12$.

\emph{Moments for the power.} Take $K=n$. The integral of $\|B_n\|_{\rm F}$
over the good set is at most $C\lambda^{n/2}e^{-(\gamma-4\eta)n}$. The
complement has measure $O(e^{-cn})$, and
$\int\|B_n\|_{\rm F}^2\le C\lambda^n$ by Parseval's identity, on the torus and on
positive integral lines. By Cauchy--Schwarz the integral over the complement is
$O(\lambda^{n/2}e^{-cn/2})$. This gives the moment bounds with the saving
$\min(\gamma-4\eta,c/2)>0$.

\emph{Words.} For a word output with positive length column $u$, the bound
\eqref{e:binary-matrix-products} on the line $tu$ is the hypothesis of
Proposition~\ref{e:word-transfer}, with Perron root
$\lambda$, $a=4\eta$, and the present $c$ and $\omega$. It gives \eqref{eq:main-word-exception},
for example with
\[
 \epsilon_\pi=\frac{\gamma}{2\log\lambda},\qquad
 \delta_\pi=\min\left(\frac12,\frac c{2\log\lambda}\right).
\]
Theorem~\ref{e:maximal-strict} and Proposition~\ref{e:carrier} give the moments
and the carrier.

\emph{Return to the original substitution.} By primitivity a substitution and
its power $\sigma^{n_0}$ define the same system $X_\pi$, so the assertions on
words hold for the original substitution. For the moments write
$n=n_0m+r$ with $0\le r<n_0$. Then
\[
                 B_n(z)=B_r(M^{n_0m}z)B_{n_0m}(z),
\]
where $M$ and $B_n$ now belong to the original substitution. The first factor
is bounded, and the second is the $m$-th product for the power. The
saving is divided by $n_0$. The bounds for the upper exponents follow from the
moments by the Borel--Cantelli lemma, as after
Proposition~\ref{e:torus-amplification}.
\end{proof}

\subsection{An algorithm for rational savings}
\label{e:algorithm}

\begin{theorem}[Effective savings]\label{e:effective}
There is a terminating algorithm with the following property. Given a
substitution as in Theorem~\ref{e:pisot} or~\ref{e:binary} and a nontrivial word
output $\pi$, it returns positive rational values of $\epsilon_T$,
$\epsilon_\pi$ and $\delta_\pi$ in Theorem~\ref{master:E}, computable constants,
and finite certificates that can be checked by exact rational arithmetic and
outward interval arithmetic. For
each positive integral column $u$ it also returns a rational value of
$\epsilon_u$ in \eqref{eq:main-binary-line}.
\end{theorem}

We do not bound the running time. The savings in the preceding proofs are
explicit functions of finitely many data: an integer $h$, a trigonometric
majorant, and bounds for its frequencies. The data have to satisfy strict
inequalities, which have been proved to be solvable. So we only have to verify
such inequalities by finite computations and to search.

\begin{proof}
\emph{Verification of a majorant.} Let $f$ be a real function on $\mathbb T^m$
with a known Lipschitz constant $L_f$ for the maximum metric, whose values at
rational points can be computed with any prescribed accuracy. Let $P$ be a real
trigonometric polynomial with coefficients in $\mathbb Q(i)$, and let $L_P$ be
a Lipschitz constant computed from its coefficients. Every point of
$\mathbb T^m$ has distance at most $1/(2N)$ from the grid of points with
coordinates in $N^{-1}\mathbb Z/\mathbb Z$. If
\begin{equation}\label{e:integral-certificate}
          P(x)-f(x)>\frac{L_P+L_f}{2N}
\end{equation}
at all points $x$ of the grid, then $P>f$ on $\mathbb T^m$. Conversely, if
$P>f$ on $\mathbb T^m$, then \eqref{e:integral-certificate} holds on the grid for
all large $N$, and rational approximations of $f$ and $P$ of sufficient accuracy
prove it. The polynomials $P$ are uniformly dense in the real continuous
functions, and $\int P$ is the constant coefficient. Therefore, if $\int f<c$,
an enumeration of all pairs $(P,N)$ and all accuracies finds a polynomial $P>f$
with $\int P<c$.

\emph{Irreducible Pisot substitutions.} The function
$f_h=\theta^{-h/2}\|B_h\|_{\rm F}$ has the Lipschitz constant
\[
 2\pi\theta^{-h/2}\sum_{i,j}\sum_k|k|_1 ,
\]
where $k$ runs through the frequencies of $(B_h)_{ij}$, all of which have
coefficient one. We search for $h$, a polynomial $G>f_h$ and a rational
$a_0<1$ with $\int G\le a_0$. The search ends by
Proposition~\ref{e:pisot-witness}. Let $\Gamma$ be the set of frequencies of
$G$. Isolate the eigenvalues $\alpha_1=\theta,\alpha_2,\ldots,\alpha_d$ of $M$
and compute the following numbers.
\begin{itemize}
\item Rational numbers $1<\underline\theta<\theta<\overline\theta$.
\item A positive column $v$ of $\operatorname{adj}(\theta I-M)$, and rational
$c,C>0$ with $c\le|kv|\le C$ for all $k\in\Gamma\setminus\{0\}$. This is
possible, because $kv$ is a nonzero algebraic number. If $\Gamma=\{0\}$, take
$c=C=1$.
\item Integers $g_T,g\ge1$ with $\underline\theta^{hg_T}>1+C/c$ and
$\underline\theta^{hg}>1+3C/c$.
\item With the spectral projections
$E_i=\prod_{j\ne i}(M-\alpha_jI)/(\alpha_i-\alpha_j)$ and
$E_1u=A_uv$, rational numbers $0<\underline A_u\le A_u$,
$\max_{i\ge2}|\alpha_i|<\rho<\underline\theta$ and
$C_u\ge\max_{k\in\Gamma}\sum_{i\ge2}|kE_iu|$, and an integer $j_0$ with
$C_u(\rho/\underline\theta)^{hj_0}\le\underline A_uc/2$.
\end{itemize}
The last item gives \eqref{e:line-growth} with $c_-=A_uc/2$ and $c_+=3A_uC/2$. We
use $-\log a_0\ge1-a_0$,
$\log\theta>(\underline\theta-1)/\underline\theta$ and
$\log\theta<\overline\theta$ in Propositions~\ref{e:torus-amplification}
and~\ref{e:line} and in \eqref{e:pisot-savings}. This shows that the following
rational numbers are admissible:
\begin{gather*}
 \epsilon_T=\frac{1-a_0}{h(2g_T-1)},\qquad
 \epsilon_u=\frac{1-a_0}{h(2g-1)},\qquad
 \gamma=\min\left(\frac{1-a_0}{2h},
        \frac{\underline\theta-1}{4\underline\theta}\right),\\
 \delta_0=\frac{\gamma}{16g},\qquad
 \epsilon_\pi=\frac{\gamma}{2\overline\theta},\qquad
 \delta_\pi=\min\left(\frac12,\frac{\delta_0}{2\overline\theta}\right).
\end{gather*}
The constants in the estimates are finite sums and maxima of quantities already
computed. For the word lengths, compare $u$ from above and below with multiples
of $v$.

\emph{The remaining binary substitutions.} Factor the characteristic polynomial,
and choose $n_0$ with $\lambda=\theta^{n_0}>4$ as in
Section~\ref{e:binary-proof}. For integers $J\ge1$ the function
$f_J=\log\max(|D|,2^{-J})$ has the Lipschitz constant
$2^J\sum_k2\pi|k|_1|D_k|$, where $D_k$ are the coefficients of $D$. On the
torus we search for $J$, a rational $0<\gamma<\tfrac14\log\lambda$ and a
polynomial $Q>f_J$ with $\int Q<\tfrac12\log\lambda-2\gamma$. On circles we search
for $Q(x,y)>f_J(vx+wy)$ such that
\[
 \int_{\mathbb T}Q(x,y)\,dx<\tfrac12\log\lambda-2\gamma
 \qquad\text{for all }y .
\]
The left side is a trigonometric polynomial in $y$, so this inequality can be
verified on a grid as well. The search ends by Step 2 in
Section~\ref{e:binary-proof}.

The coefficients of $Q$ give rational numbers $R$ and $U$ as in Step 2.
Enclosures of the eigenvalues and eigenvectors give $j_0$ and $g$ such that
the frequencies in the table there grow at least by the factor three. Put
\[
 \eta=\frac\gamma{24},\quad \nu=\frac\eta{Rg},\quad
 s=\min\left(\frac1U,\frac{\nu}{3U^2}\right),\quad
 c=\min\left(\frac{s\nu}4,\frac\eta2\right).
\]
Since $e<3$, these numbers are admissible in
\eqref{e:binary-scalar-products}--\eqref{e:binary-matrix-products}. The first
moment for the power has the saving $\min(\gamma-4\eta,c/2)$, which is divided
by $n_0$ for the original substitution. For $\epsilon_\pi$ and $\delta_\pi$
replace $\log\lambda$ by a rational upper bound. The constants are computed as
before.
\end{proof}

\section{Formalization}\label{app:formalization}
The results of this paper are formalized in Lean~4.
Table~\ref{tab:formalization} lists the formal counterparts of the numbered
theorems, propositions, lemmas and corollaries. The names belong to the namespace
\path{GelfondSarnak.Paper} in the file \path{GelfondSarnak/Paper.lean}. All
entries were compiled with Lean~4.34.1 and Mathlib commit
\path{d13f23b723b8a846827a245b89c10fc7d3f11612}. The command
\texttt{\#print axioms} reports only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound} for each of them. No entry
has a hypothesis that stands for an unproved result from the literature.

The external results of Section~\ref{intro:external} are proved in Lean in the
form in which this paper uses them, which is sometimes weaker than the cited
theorem.
\begin{center}
\begin{tabular}{@{}p{.42\textwidth}p{.54\textwidth}@{}}
\toprule
Result & Formal proof\\
\midrule
two-point estimate \cite[Theorem~E.1]{Ringer1} & package of \cite{Ringer1}\\
\cite[Proposition~10.1, Lemmas~11.2, 12.3, 18.2, 18.3]{OAI} & this package\\
\cite[Theorem~1.7]{MR} & this package, in mean square for a fixed interval
 length\\
\cite[Lemma~C.1]{MRT} & this package, divergence for the constant function $1$\\
\cite[Lemma~14]{RV} & this package, for primes\\
Hal\'asz's theorem \cite{Halasz} & this package, qualitative form\\
weak finiteness \cite[Corollary~17]{Barge2018} & this package\\
linear forms in logarithms & this package, three logarithms, following
 \cite{CijsouwWaldschmidt}\\
subspace theorem & library of Stephan \cite{StephanSubspace}\\
Riemann hypothesis for Dirichlet characters & library \cite{OpenAIERH}\\
\bottomrule
\end{tabular}
\end{center}

Theorems~\ref{master:A} to~\ref{master:E} are formalized as stated, and so are
all other entries of Table~\ref{tab:formalization}. In some entries the formal statement is more
general or is written in a different but equivalent form.
Lemmas~\ref{e:overlap-lemma} and~\ref{e:gram} are steps inside the formal proof
of Theorem~\ref{e:period-test} and have no separate entry.

The audit file \path{GelfondSarnak/PaperAudit.lean} prints the types and the
axioms of all entries. Source code, build instructions and verification records
are available at \url{https://github.com/StefanRinger/gelfond-sarnak}.

\begingroup\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}p{.09\textwidth}p{.41\textwidth}p{.46\textwidth}@{}}
\caption{Formal statements.}\label{tab:formalization}\\
\toprule
Number & Lean name & Content\\
\midrule\endfirsthead
\toprule Number & Lean name & Content\\\midrule\endhead
\bottomrule\endfoot
\input{tables/formalization}
\end{longtable}
\endgroup

\begingroup
\raggedright

\endgroup

\end{document}